\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,decorations.pathreplacing,calc}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Felix Hausdorff, Grundzüge der Mengenlehre (1914). Original text with an AI translation into English},
pdfsubject={The book of 1914 on set theory, ordered sets, metric and topological spaces and measure, in German with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Felix Hausdorff},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Hausdorff-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{DE}\csdef{L@en@code}{EN}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Hausdorff}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Hausdorff}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Print\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[1]{\AtKey{\Here-f-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{hausdorff}
\UnitName{de}{V}{Vorwort}
\UnitName{de}{I}{Inhalt}
\UnitName{de}{K1}{Kap. I}
\UnitName{de}{K1-1}{Kap. I, § 1. Der Mengenbegriff}
\UnitName{de}{K1-2}{Kap. I, § 2. Teilmengen, Differenzen}
\UnitName{de}{K1-3}{Kap. I, § 3. Summe und Durchschnitt}
\UnitName{de}{K1-4}{Kap. I, § 4. Prinzip der Dualität}
\UnitName{de}{K1-5}{Kap. I, § 5. Differenzenketten}
\UnitName{de}{K1-6}{Kap. I, § 6. Symmetrische Mengen}
\UnitName{de}{K1-7}{Kap. I, § 7. Ringe und Körper}
\UnitName{de}{K1-8}{Kap. I, § 8. Folgen}
\UnitName{de}{K1-9}{Kap. I, § 9. Folgen von Mengen}
\UnitName{de}{K1-10}{Kap. I, § 10. \(\sigma\)-Systeme und \(\delta\)-Systeme}
\UnitName{de}{K1-11}{Kap. I, § 11. Folgen reeller Zahlen und Funktionen}
\UnitName{de}{K2}{Kap. II}
\UnitName{de}{K2-1}{Kap. II, § 1. Eindeutige Funktionen}
\UnitName{de}{K2-2}{Kap. II, § 2. Summe, Durchschnitt, Produkt, Potenz}
\UnitName{de}{K2-3}{Kap. II, § 3. Die Verknüpfungsgesetze}
\UnitName{de}{K2-4}{Kap. II, § 4. Nichteindeutige Funktionen}
\UnitName{de}{K3}{Kap. III. Kardinalzahlen oder Mächtigkeiten}
\UnitName{de}{K3-1}{Kap. III, § 1. Äquivalenz und Kardinalzahl}
\UnitName{de}{K3-2}{Kap. III, § 2. Vergleichung von Kardinalzahlen}
\UnitName{de}{K3-3}{Kap. III, § 3. Summe, Produkt, Potenz}
\UnitName{de}{K3-4}{Kap. III, § 4. Ungleichungen zwischen Mächtigkeiten}
\UnitName{de}{K3-5}{Kap. III, § 5. Die Mächtigkeiten \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}
\UnitName{de}{K4}{Kap. IV. Geordnete Mengen. Ordnungstypen}
\UnitName{de}{K4-1}{Kap. IV, § 1. Ordnung}
\UnitName{de}{K4-2}{Kap. IV, § 2. Verknüpfungen geordneter Mengen}
\UnitName{de}{K4-3}{Kap. IV, § 3. Die Strecken einer geordneten Menge}
\UnitName{de}{K4-4}{Kap. IV, § 4. Die Stücke einer geordneten Menge}
\UnitName{de}{K4-5}{Kap. IV, § 5. Stetigkeit}
\UnitName{de}{K4-6}{Kap. IV, § 6. Dichte, stetige, zerstreute Mengen}
\UnitName{de}{K4-7}{Kap. IV, § 7. Abzählbare Typen}
\UnitName{de}{K5}{Kap. V. Wohlgeordnete Mengen. Ordnungszahlen}
\UnitName{de}{K5-1}{Kap. V, § 1. Wohlordnung}
\UnitName{de}{K5-2}{Kap. V, § 2. Die Vergleichbarkeit der Ordnungszahlen}
\UnitName{de}{K5-3}{Kap. V, § 3. Transfinite Induktion}
\UnitName{de}{K5-4}{Kap. V, § 4. Potenzen und Produkte}
\UnitName{de}{K5-5}{Kap. V, § 5. Alefs und Zahlenklassen}
\UnitName{de}{K5-6}{Kap. V, § 6. Die Anfangszahlen}
\UnitName{de}{K5-7}{Kap. V, § 7. Der Wohlordnungssatz}
\UnitName{de}{K6}{Kap. VI}
\UnitName{de}{K6-1}{Kap. VI, § 1. Teilweise geordnete Mengen}
\UnitName{de}{K6-2}{Kap. VI, § 2. Element- und Lückencharaktere}
\UnitName{de}{K6-3}{Kap. VI, § 3. Allgemeine Produkte und Potenzen}
\UnitName{de}{K6-4}{Kap. VI, § 4. Das assoziative Gesetz}
\UnitName{de}{K6-5}{Kap. VI, § 5. Beliebige Komplexmengen}
\UnitName{de}{K6-6}{Kap. VI, § 6. Zerlegungen von Produkten}
\UnitName{de}{K6-7}{Kap. VI, § 7. Potenzen mit wohlgeordnetem Argument}
\UnitName{de}{K6-8}{Kap. VI, § 8. Normaltypen}
\UnitName{de}{K6-9}{Kap. VI, § 9. Rationale Ordnungszahlen}
\UnitName{de}{K6-10}{Kap. VI, § 10. Initiale und finale Ordnung}
\UnitName{de}{K6-11}{Kap. VI, § 11. Komplexe reeller Zahlen}
\UnitName{de}{K7}{Kap. VII. Punktmengen in allgemeinen Räumen}
\UnitName{de}{K7-1}{Kap. VII, § 1. Umgebungen}
\UnitName{de}{K7-2}{Kap. VII, § 2. Innere Punkte und Randpunkte}
\UnitName{de}{K7-3}{Kap. VII, § 3. Die \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkte}
\UnitName{de}{K7-4}{Kap. VII, § 4. Divergente, kompakte, konvergente Mengen}
\UnitName{de}{K7-5}{Kap. VII, § 5. Punkt- und Mengenfolgen}
\UnitName{de}{K7-6}{Kap. VII, § 6. Relativbegriffe}
\UnitName{de}{K7-7}{Kap. VII, § 7. Zusammenhang}
\UnitName{de}{K7-8}{Kap. VII, § 8. Dichtigkeit}
\UnitName{de}{K7-9}{Kap. VII, § 9. Mengen reeller Zahlen}
\UnitName{de}{K8}{Kap. VIII. Punktmengen in speziellen Räumen}
\UnitName{de}{K8-1}{Kap. VIII, § 1. Gleichwertige Systeme von Umgebungen}
\UnitName{de}{K8-2}{Kap. VIII, § 2. Das erste Abzählbarkeitsaxiom}
\UnitName{de}{K8-3}{Kap. VIII, § 3. Das zweite Abzählbarkeitsaxiom}
\UnitName{de}{K8-4}{Kap. VIII, § 4. Punktmengen und Ordnungszahlen}
\UnitName{de}{K8-5}{Kap. VIII, § 5. Mengen mit Raumcharakter}
\UnitName{de}{K8-6}{Kap. VIII, Metrische Räume: Entfernungen}
\UnitName{de}{K8-7}{Kap. VIII, § 7. Metrische Räume: Borelsche Mengen}
\UnitName{de}{K8-8}{Kap. VIII, § 8. Metrische Räume: Bedingungen für kompakte Mengen}
\UnitName{de}{K8-9}{Kap. VIII, § 9. Vollständige Räume}
\UnitName{de}{K8-10}{Kap. VIII, § 10. Euklidische Räume}
\UnitName{de}{K8-11}{Kap. VIII, § 11. Die euklidische Ebene}
\UnitName{de}{K9}{Kap. IX. Abbildungen oder Funktionen}
\UnitName{de}{K9-1}{Kap. IX, § 1. Stetige Funktionen}
\UnitName{de}{K9-2}{Kap. IX, § 2. Kurven. Dimensionenzahl}
\UnitName{de}{K9-3}{Kap. IX, § 3. Unstetige Funktionen}
\UnitName{de}{K9-4}{Kap. IX, § 4. Konvergente Folgen von Funktionen}
\UnitName{de}{K9-5}{Kap. IX, § 5. Funktionenklassen}
\UnitName{de}{K9-6}{Kap. IX, § 6. Die Konvergenzpunkte einer Funktionenfolge}
\UnitName{de}{K10}{Kap. X. Inhalte von Punktmengen}
\UnitName{de}{K10-1}{Kap. X, § 1. Das Problem der Inhaltsbestimmung}
\UnitName{de}{K10-2}{Kap. X, § 2. Der Peano-Jordansche Inhalt}
\UnitName{de}{K10-3}{Kap. X, § 3. Das Lebesguesche Maß}
\UnitName{de}{K10-4}{Kap. X, § 4. Beispiele und Anwendungen}
\UnitName{de}{K10-5}{Kap. X, § 5. Das Lebesguesche Integral}
\UnitName{de}{K10-6}{Kap. X, § 6. Differentiation und Integration}
\UnitName{de}{A}{Anhang}
\UnitName{de}{A1}{Anhang, zu Kap. I}
\UnitName{de}{A1-1}{Anhang, zu Kap. I}
\UnitName{de}{A1-6}{Anhang, zu Kap. I}
\UnitName{de}{A1-8}{Anhang, zu Kap. I}
\UnitName{de}{A1-9}{Anhang, zu Kap. I}
\UnitName{de}{A2}{Anhang, zu Kap. II}
\UnitName{de}{A2-1}{Anhang, zu Kap. II}
\UnitName{de}{A3}{Anhang, zu Kap. III}
\UnitName{de}{A3-1}{Anhang, zu Kap. III}
\UnitName{de}{A3-2}{Anhang, zu Kap. III}
\UnitName{de}{A3-4}{Anhang, zu Kap. III}
\UnitName{de}{A3-5}{Anhang, zu Kap. III}
\UnitName{de}{A4}{Anhang, zu Kap. IV}
\UnitName{de}{A4-1}{Anhang, zu Kap. IV}
\UnitName{de}{A4-5}{Anhang, zu Kap. IV}
\UnitName{de}{A4-7}{Anhang, zu Kap. IV}
\UnitName{de}{A5}{Anhang, zu Kap. V}
\UnitName{de}{A5-3}{Anhang, zu Kap. V}
\UnitName{de}{A5-5}{Anhang, zu Kap. V}
\UnitName{de}{A5-7}{Anhang, zu Kap. V}
\UnitName{de}{A6}{Anhang, zu Kap. VI}
\UnitName{de}{A6-2}{Anhang, zu Kap. VI}
\UnitName{de}{A6-3}{Anhang, zu Kap. VI}
\UnitName{de}{A6-10}{Anhang, zu Kap. VI}
\UnitName{de}{A6-11}{Anhang, zu Kap. VI}
\UnitName{de}{A7}{Anhang, zu Kap. VII}
\UnitName{de}{A7-1}{Anhang, zu Kap. VII}
\UnitName{de}{A7-3}{Anhang, zu Kap. VII}
\UnitName{de}{A7-4}{Anhang, zu Kap. VII}
\UnitName{de}{A7-5}{Anhang, zu Kap. VII}
\UnitName{de}{A7-6}{Anhang, zu Kap. VII}
\UnitName{de}{A7-7}{Anhang, zu Kap. VII}
\UnitName{de}{A7-8}{Anhang, zu Kap. VII}
\UnitName{de}{A7-9}{Anhang, zu Kap. VII}
\UnitName{de}{A8}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-3}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-4}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-5}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-6}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-7}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-8}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-9}{Anhang, zu Kap. VIII}
\UnitName{de}{A8-11}{Anhang, zu Kap. VIII}
\UnitName{de}{A9}{Anhang, zu Kap. IX}
\UnitName{de}{A9-1}{Anhang, zu Kap. IX}
\UnitName{de}{A9-2}{Anhang, zu Kap. IX}
\UnitName{de}{A9-4}{Anhang, zu Kap. IX}
\UnitName{de}{A10}{Anhang, zu Kap. X}
\UnitName{de}{A10-1}{Anhang, zu Kap. X}
\UnitName{de}{A10-4}{Anhang, zu Kap. X}
\UnitName{de}{A10-5}{Anhang, zu Kap. X}
\UnitName{de}{R}{Register}
\UnitName{en}{V}{Preface}
\UnitName{en}{I}{Contents of the print}
\UnitName{en}{K1}{Chap. I}
\UnitName{en}{K1-1}{Chap. I, § 1. The Concept of a Set}
\UnitName{en}{K1-2}{Chap. I, § 2. Subsets, Differences}
\UnitName{en}{K1-3}{Chap. I, § 3. Sum and Intersection}
\UnitName{en}{K1-4}{Chap. I, § 4. The Principle of Duality}
\UnitName{en}{K1-5}{Chap. I, § 5. Difference Chains}
\UnitName{en}{K1-6}{Chap. I, § 6. Symmetric Sets}
\UnitName{en}{K1-7}{Chap. I, § 7. Rings and Fields}
\UnitName{en}{K1-8}{Chap. I, § 8. Sequences}
\UnitName{en}{K1-9}{Chap. I, § 9. Sequences of Sets}
\UnitName{en}{K1-10}{Chap. I, § 10. \(\sigma\)-Systems and \(\delta\)-Systems}
\UnitName{en}{K1-11}{Chap. I, § 11. Sequences of Real Numbers and Functions}
\UnitName{en}{K2}{Chap. II}
\UnitName{en}{K2-1}{Chap. II, § 1. Single-Valued Functions}
\UnitName{en}{K2-2}{Chap. II, § 2. Sum, Intersection, Product, Power}
\UnitName{en}{K2-3}{Chap. II, § 3. The Laws of Operation}
\UnitName{en}{K2-4}{Chap. II, § 4. Functions That Are Not Single-Valued}
\UnitName{en}{K3}{Chap. III. Cardinal Numbers, or Cardinalities}
\UnitName{en}{K3-1}{Chap. III, § 1. Equivalence and Cardinal Number}
\UnitName{en}{K3-2}{Chap. III, § 2. Comparison of Cardinal Numbers}
\UnitName{en}{K3-3}{Chap. III, § 3. Sum, Product, Power}
\UnitName{en}{K3-4}{Chap. III, § 4. Inequalities between Cardinalities}
\UnitName{en}{K3-5}{Chap. III, § 5. The Cardinalities \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}
\UnitName{en}{K4}{Chap. IV. Ordered Sets. Order Types}
\UnitName{en}{K4-1}{Chap. IV, § 1. Order}
\UnitName{en}{K4-2}{Chap. IV, § 2. Operations on Ordered Sets}
\UnitName{en}{K4-3}{Chap. IV, § 3. The Segments of an Ordered Set}
\UnitName{en}{K4-4}{Chap. IV, § 4. The Pieces of an Ordered Set}
\UnitName{en}{K4-5}{Chap. IV, § 5. Continuity}
\UnitName{en}{K4-6}{Chap. IV, § 6. Dense, Continuous and Scattered Sets}
\UnitName{en}{K4-7}{Chap. IV, § 7. Countable Types}
\UnitName{en}{K5}{Chap. V. Well-Ordered Sets. Ordinal Numbers}
\UnitName{en}{K5-1}{Chap. V, § 1. Well-Ordering}
\UnitName{en}{K5-2}{Chap. V, § 2. The Comparability of the Ordinal Numbers}
\UnitName{en}{K5-3}{Chap. V, § 3. Transfinite Induction}
\UnitName{en}{K5-4}{Chap. V, § 4. Powers and Products}
\UnitName{en}{K5-5}{Chap. V, § 5. Alephs and Number Classes}
\UnitName{en}{K5-6}{Chap. V, § 6. The Initial Numbers}
\UnitName{en}{K5-7}{Chap. V, § 7. The Well-Ordering Theorem}
\UnitName{en}{K6}{Chap. VI}
\UnitName{en}{K6-1}{Chap. VI, § 1. Partially Ordered Sets}
\UnitName{en}{K6-2}{Chap. VI, § 2. Characters of Elements and Gaps}
\UnitName{en}{K6-3}{Chap. VI, § 3. General Products and Powers}
\UnitName{en}{K6-4}{Chap. VI, § 4. The Associative Law}
\UnitName{en}{K6-5}{Chap. VI, § 5. Arbitrary Sets of Complexes}
\UnitName{en}{K6-6}{Chap. VI, § 6. Decompositions of Products}
\UnitName{en}{K6-7}{Chap. VI, § 7. Powers with Well-Ordered Argument}
\UnitName{en}{K6-8}{Chap. VI, § 8. Normal Types}
\UnitName{en}{K6-9}{Chap. VI, § 9. Rational Ordinal Numbers}
\UnitName{en}{K6-10}{Chap. VI, § 10. Initial and Final Ordering}
\UnitName{en}{K6-11}{Chap. VI, § 11. Complexes of Real Numbers}
\UnitName{en}{K7}{Chap. VII. Point Sets in General Spaces}
\UnitName{en}{K7-1}{Chap. VII, § 1. Neighborhoods}
\UnitName{en}{K7-2}{Chap. VII, § 2. Interior Points and Border Points}
\UnitName{en}{K7-3}{Chap. VII, § 3. The \(\alpha\)-, \(\beta\)- and \(\gamma\)-Points}
\UnitName{en}{K7-4}{Chap. VII, § 4. Divergent, Compact and Convergent Sets}
\UnitName{en}{K7-5}{Chap. VII, § 5. Sequences of Points and of Sets}
\UnitName{en}{K7-6}{Chap. VII, § 6. Relative Concepts}
\UnitName{en}{K7-7}{Chap. VII, § 7. Connectedness}
\UnitName{en}{K7-8}{Chap. VII, § 8. Density}
\UnitName{en}{K7-9}{Chap. VII, § 9. Sets of Real Numbers}
\UnitName{en}{K8}{Chap. VIII. Point Sets in Special Spaces}
\UnitName{en}{K8-1}{Chap. VIII, § 1. Equivalent Systems of Neighborhoods}
\UnitName{en}{K8-2}{Chap. VIII, § 2. The First Axiom of Countability}
\UnitName{en}{K8-3}{Chap. VIII, § 3. The Second Axiom of Countability}
\UnitName{en}{K8-4}{Chap. VIII, § 4. Point Sets and Ordinal Numbers}
\UnitName{en}{K8-5}{Chap. VIII, § 5. Sets with the Character of a Space}
\UnitName{en}{K8-6}{Chap. VIII, § 6. Metric Spaces: Distances and Connectedness}
\UnitName{en}{K8-7}{Chap. VIII, § 7. Metric Spaces: Borel Sets}
\UnitName{en}{K8-8}{Chap. VIII, § 8. Metric Spaces: Conditions for Compact Sets}
\UnitName{en}{K8-9}{Chap. VIII, § 9. Complete Spaces}
\UnitName{en}{K8-10}{Chap. VIII, § 10. Euclidean Spaces}
\UnitName{en}{K8-11}{Chap. VIII, § 11. The Euclidean Plane}
\UnitName{en}{K9}{Chap. IX. Mappings or Functions}
\UnitName{en}{K9-1}{Chap. IX, § 1. Continuous Functions}
\UnitName{en}{K9-2}{Chap. IX, § 2. Curves. Number of Dimensions}
\UnitName{en}{K9-3}{Chap. IX, § 3. Discontinuous Functions}
\UnitName{en}{K9-4}{Chap. IX, § 4. Convergent Sequences of Functions}
\UnitName{en}{K9-5}{Chap. IX, § 5. Classes of Functions}
\UnitName{en}{K9-6}{Chap. IX, § 6. The Points of Convergence of a Sequence of Functions}
\UnitName{en}{K10}{Chap. X. Contents of Point Sets}
\UnitName{en}{K10-1}{Chap. X, § 1. The Problem of Determining Content}
\UnitName{en}{K10-2}{Chap. X, § 2. The Peano–Jordan Content}
\UnitName{en}{K10-3}{Chap. X, § 3. The Lebesgue Measure}
\UnitName{en}{K10-4}{Chap. X, § 4. Examples and Applications}
\UnitName{en}{K10-5}{Chap. X, § 5. The Lebesgue Integral}
\UnitName{en}{K10-6}{Chap. X, § 6. Differentiation and Integration}
\UnitName{en}{A}{Appendix}
\UnitName{en}{A1}{Appendix, on Chap. I}
\UnitName{en}{A1-1}{Appendix, on Chap. I}
\UnitName{en}{A1-6}{Appendix, on Chap. I}
\UnitName{en}{A1-8}{Appendix, on Chap. I}
\UnitName{en}{A1-9}{Appendix, on Chap. I}
\UnitName{en}{A2}{Appendix, on Chap. II}
\UnitName{en}{A2-1}{Appendix, on Chap. II}
\UnitName{en}{A3}{Appendix, on Chap. III}
\UnitName{en}{A3-1}{Appendix, on Chap. III}
\UnitName{en}{A3-2}{Appendix, on Chap. III}
\UnitName{en}{A3-4}{Appendix, on Chap. III}
\UnitName{en}{A3-5}{Appendix, on Chap. III}
\UnitName{en}{A4}{Appendix, on Chap. IV}
\UnitName{en}{A4-1}{Appendix, on Chap. IV}
\UnitName{en}{A4-5}{Appendix, on Chap. IV}
\UnitName{en}{A4-7}{Appendix, on Chap. IV}
\UnitName{en}{A5}{Appendix, on Chap. V}
\UnitName{en}{A5-3}{Appendix, on Chap. V}
\UnitName{en}{A5-5}{Appendix, on Chap. V}
\UnitName{en}{A5-7}{Appendix, on Chap. V}
\UnitName{en}{A6}{Appendix, on Chap. VI}
\UnitName{en}{A6-2}{Appendix, on Chap. VI}
\UnitName{en}{A6-3}{Appendix, on Chap. VI}
\UnitName{en}{A6-10}{Appendix, on Chap. VI}
\UnitName{en}{A6-11}{Appendix, on Chap. VI}
\UnitName{en}{A7}{Appendix, on Chap. VII}
\UnitName{en}{A7-1}{Appendix, on Chap. VII}
\UnitName{en}{A7-3}{Appendix, on Chap. VII}
\UnitName{en}{A7-4}{Appendix, on Chap. VII}
\UnitName{en}{A7-5}{Appendix, on Chap. VII}
\UnitName{en}{A7-6}{Appendix, on Chap. VII}
\UnitName{en}{A7-7}{Appendix, on Chap. VII}
\UnitName{en}{A7-8}{Appendix, on Chap. VII}
\UnitName{en}{A7-9}{Appendix, on Chap. VII}
\UnitName{en}{A8}{Appendix, on Chap. VIII}
\UnitName{en}{A8-3}{Appendix, on Chap. VIII}
\UnitName{en}{A8-4}{Appendix, on Chap. VIII}
\UnitName{en}{A8-5}{Appendix, on Chap. VIII}
\UnitName{en}{A8-6}{Appendix, on Chap. VIII}
\UnitName{en}{A8-7}{Appendix, on Chap. VIII}
\UnitName{en}{A8-8}{Appendix, on Chap. VIII}
\UnitName{en}{A8-9}{Appendix, on Chap. VIII}
\UnitName{en}{A8-11}{Appendix, on Chap. VIII}
\UnitName{en}{A9}{Appendix, on Chap. IX}
\UnitName{en}{A9-1}{Appendix, on Chap. IX}
\UnitName{en}{A9-2}{Appendix, on Chap. IX}
\UnitName{en}{A9-4}{Appendix, on Chap. IX}
\UnitName{en}{A10}{Appendix, on Chap. X}
\UnitName{en}{A10-1}{Appendix, on Chap. X}
\UnitName{en}{A10-4}{Appendix, on Chap. X}
\UnitName{en}{A10-5}{Appendix, on Chap. X}
\UnitName{en}{R}{Index}
\UnitName{de}{T}{Titel und Widmung}
\UnitName{en}{T}{Title page and dedication}

\input{figures}
\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Felix Hausdorff}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1914}\par
\vspace*{9mm}
\noindent{\LARGE\color{Ink}Felix Hausdorff}\par
\vskip 7mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Grundzüge der Mengenlehre\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Principles of Set Theory\par}
\vskip 5mm
\noindent{\large\color{Ink}The edition of 1914, whole\par}
\vskip 6mm\Rule\vskip 5mm
\noindent{\large A textbook for ``anyone who has some power of abstract thought'', as the preface says. It begins with sets, functions and cardinal numbers and goes through ordered sets and ordinal numbers. From Chapter~VII on it is about space. It starts from a few axioms about neighborhoods and goes on to connectedness, metric spaces, Jordan's theorem, continuous mappings, content, measure and the integral. Hausdorff proves everything, writes with irony, and says plainly what nobody knows yet. In the appendix he shows that half of a sphere and a third of it can be congruent. As far as we know, this is the first English translation of the edition of 1914.\par}
\vskip 6mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German, after the print of 1914}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 7mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents, in both languages}\par\smallskip
\Go{en-V}{Preface}\par\smallskip
\Go{en-K1}{Sets and operations on them}\par\smallskip
\Go{en-K7}{Point sets in general spaces}\par\smallskip
\Go{en-K10-1}{The problem of determining content}\par\smallskip
\Go{en-f-469}{Half a sphere, a third of a sphere}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{after}{Notes: quotations and open questions}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{All parts in both languages}
\THead
\DRow{T}{}{Titel und Widmung}{Title page and dedication}
\DRow{V}{V–VI}{Vorwort}{Preface}
\DRow{I}{VII–VIII}{Inhalt}{Contents of the print}
\DRow{K1}{1–31}{I. Mengen und ihre Verknüpfungen: Summe, Durchschnitt, Differenz}{I. Sets and Operations on Them: Sum, Intersection, Difference}
\URow{K1-1}{1–3}{\S~1}{Der Mengenbegriff}{The Concept of a Set}
\URow{K1-2}{3–5}{\S~2}{Teilmengen, Differenzen}{Subsets, Differences}
\URow{K1-3}{5–7}{\S~3}{Summe und Durchschnitt}{Sum and Intersection}
\URow{K1-4}{7–8}{\S~4}{Prinzip der Dualität}{The Principle of Duality}
\URow{K1-5}{8–10}{\S~5}{Differenzenketten}{Difference Chains}
\URow{K1-6}{10–14}{\S~6}{Symmetrische Mengen}{Symmetric Sets}
\URow{K1-7}{14–16}{\S~7}{Ringe und Körper}{Rings and Fields}
\URow{K1-8}{17–19}{\S~8}{Folgen}{Sequences}
\URow{K1-9}{19–23}{\S~9}{Folgen von Mengen}{Sequences of Sets}
\URow{K1-10}{23–25}{\S~10}{\(\sigma\)-Systeme und \(\delta\)-Systeme}{\(\sigma\)-Systems and \(\delta\)-Systems}
\URow{K1-11}{25–31}{\S~11}{Folgen reeller Zahlen und Funktionen}{Sequences of Real Numbers and Functions}
\DRow{K2}{32–45}{II. Mengen und ihre Verknüpfungen: Funktion, Produkt, Potenz}{II. Sets and Operations on Them: Function, Product, Power}
\URow{K2-1}{32–34}{\S~1}{Eindeutige Funktionen}{Single-Valued Functions}
\URow{K2-2}{35–37}{\S~2}{Summe, Durchschnitt, Produkt, Potenz}{Sum, Intersection, Product, Power}
\URow{K2-3}{37–43}{\S~3}{Die Verknüpfungsgesetze}{The Laws of Operation}
\URow{K2-4}{43–45}{\S~4}{Nichteindeutige Funktionen}{Functions That Are Not Single-Valued}
\DRow{K3}{45–69}{III. Kardinalzahlen oder Mächtigkeiten}{III. Cardinal Numbers, or Cardinalities}
\URow{K3-1}{45–47}{\S~1}{Äquivalenz und Kardinalzahl}{Equivalence and Cardinal Number}
\URow{K3-2}{47–51}{\S~2}{Vergleichung von Kardinalzahlen}{Comparison of Cardinal Numbers}
\URow{K3-3}{51–54}{\S~3}{Summe, Produkt, Potenz}{Sum, Product, Power}
\URow{K3-4}{54–59}{\S~4}{Ungleichungen zwischen Mächtigkeiten}{Inequalities between Cardinalities}
\URow{K3-5}{59–69}{\S~5}{Die Mächtigkeiten \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}{The Cardinalities \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}
\DRow{K4}{69–101}{IV. Geordnete Mengen. Ordnungstypen}{IV. Ordered Sets. Order Types}
\URow{K4-1}{69–74}{\S~1}{Ordnung}{Order}
\URow{K4-2}{74–83}{\S~2}{Verknüpfungen geordneter Mengen}{Operations on Ordered Sets}
\URow{K4-3}{83–85}{\S~3}{Die Strecken einer geordneten Menge}{The Segments of an Ordered Set}
\URow{K4-4}{85–90}{\S~4}{Die Stücke einer geordneten Menge}{The Pieces of an Ordered Set}
\URow{K4-5}{90–92}{\S~5}{Stetigkeit}{Continuity}
\URow{K4-6}{92–97}{\S~6}{Dichte, stetige, zerstreute Mengen}{Dense, Continuous and Scattered Sets}
\URow{K4-7}{97–101}{\S~7}{Abzählbare Typen}{Countable Types}
\DRow{K5}{101–139}{V. Wohlgeordnete Mengen. Ordnungszahlen}{V. Well-Ordered Sets. Ordinal Numbers}
\URow{K5-1}{101–102}{\S~1}{Wohlordnung}{Well-Ordering}
\URow{K5-2}{103–112}{\S~2}{Die Vergleichbarkeit der Ordnungszahlen}{The Comparability of the Ordinal Numbers}
\URow{K5-3}{112–117}{\S~3}{Transfinite Induktion}{Transfinite Induction}
\URow{K5-4}{117–121}{\S~4}{Potenzen und Produkte}{Powers and Products}
\URow{K5-5}{122–129}{\S~5}{Alefs und Zahlenklassen}{Alephs and Number Classes}
\URow{K5-6}{129–133}{\S~6}{Die Anfangszahlen}{The Initial Numbers}
\URow{K5-7}{133–139}{\S~7}{Der Wohlordnungssatz}{The Well-Ordering Theorem}
\DRow{K6}{139–209}{VI. Beziehungen zwischen geordneten und wohlgeordneten Mengen}{VI. Relations between Ordered and Well-Ordered Sets}
\URow{K6-1}{139–142}{\S~1}{Teilweise geordnete Mengen}{Partially Ordered Sets}
\URow{K6-2}{142–147}{\S~2}{Element- und Lückencharaktere}{Characters of Elements and Gaps}
\URow{K6-3}{147–158}{\S~3}{Allgemeine Produkte und Potenzen}{General Products and Powers}
\URow{K6-4}{158–161}{\S~4}{Das assoziative Gesetz}{The Associative Law}
\URow{K6-5}{161–167}{\S~5}{Beliebige Komplexmengen}{Arbitrary Sets of Complexes}
\URow{K6-6}{168–172}{\S~6}{Zerlegungen von Produkten}{Decompositions of Products}
\URow{K6-7}{172–180}{\S~7}{Potenzen mit wohlgeordnetem Argument}{Powers with Well-Ordered Argument}
\URow{K6-8}{180–185}{\S~8}{Normaltypen}{Normal Types}
\URow{K6-9}{185–189}{\S~9}{Rationale Ordnungszahlen}{Rational Ordinal Numbers}
\URow{K6-10}{189–194}{\S~10}{Initiale und finale Ordnung}{Initial and Final Ordering}
\URow{K6-11}{194–209}{\S~11}{Komplexe reeller Zahlen}{Complexes of Real Numbers}
\DRow{K7}{209–260}{VII. Punktmengen in allgemeinen Räumen}{VII. Point Sets in General Spaces}
\URow{K7-1}{209–214}{\S~1}{Umgebungen}{Neighborhoods}
\URow{K7-2}{214–219}{\S~2}{Innere Punkte und Randpunkte}{Interior Points and Border Points}
\URow{K7-3}{219–229}{\S~3}{Die \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkte}{The \(\alpha\)-, \(\beta\)- and \(\gamma\)-Points}
\URow{K7-4}{229–233}{\S~4}{Divergente, kompakte, konvergente Mengen}{Divergent, Compact and Convergent Sets}
\URow{K7-5}{233–239}{\S~5}{Punkt- und Mengenfolgen}{Sequences of Points and of Sets}
\URow{K7-6}{240–243}{\S~6}{Relativbegriffe}{Relative Concepts}
\URow{K7-7}{244–249}{\S~7}{Zusammenhang}{Connectedness}
\URow{K7-8}{249–255}{\S~8}{Dichtigkeit}{Density}
\URow{K7-9}{256–260}{\S~9}{Mengen reeller Zahlen}{Sets of Real Numbers}
\DRow{K8}{260–358}{VIII. Punktmengen in speziellen Räumen}{VIII. Point Sets in Special Spaces}
\URow{K8-1}{260–263}{\S~1}{Gleichwertige Systeme von Umgebungen}{Equivalent Systems of Neighborhoods}
\URow{K8-2}{263–268}{\S~2}{Das erste Abzählbarkeitsaxiom}{The First Axiom of Countability}
\URow{K8-3}{268–275}{\S~3}{Das zweite Abzählbarkeitsaxiom}{The Second Axiom of Countability}
\URow{K8-4}{275–284}{\S~4}{Punktmengen und Ordnungszahlen}{Point Sets and Ordinal Numbers}
\URow{K8-5}{284–290}{\S~5}{Mengen mit Raumcharakter}{Sets with the Character of a Space}
\URow{K8-6}{290–304}{\S~6}{Metrische Räume: Entfernungen und Zusammenhang}{Metric Spaces: Distances and Connectedness}
\URow{K8-7}{304–311}{\S~7}{Metrische Räume: Borelsche Mengen}{Metric Spaces: Borel Sets}
\URow{K8-8}{311–317}{\S~8}{Metrische Räume: Bedingungen für kompakte Mengen}{Metric Spaces: Conditions for Compact Sets}
\URow{K8-9}{318–328}{\S~9}{Vollständige Räume}{Complete Spaces}
\URow{K8-10}{328–335}{\S~10}{Euklidische Räume}{Euclidean Spaces}
\URow{K8-11}{335–358}{\S~11}{Die euklidische Ebene}{The Euclidean Plane}
\DRow{K9}{358–399}{IX. Abbildungen oder Funktionen}{IX. Mappings or Functions}
\URow{K9-1}{358–369}{\S~1}{Stetige Funktionen}{Continuous Functions}
\URow{K9-2}{369–382}{\S~2}{Kurven. Dimensionenzahl}{Curves. Number of Dimensions}
\URow{K9-3}{382–384}{\S~3}{Unstetige Funktionen}{Discontinuous Functions}
\URow{K9-4}{384–390}{\S~4}{Konvergente Folgen von Funktionen}{Convergent Sequences of Functions}
\URow{K9-5}{390–396}{\S~5}{Funktionenklassen}{Classes of Functions}
\URow{K9-6}{396–399}{\S~6}{Die Konvergenzpunkte einer Funktionenfolge}{The Points of Convergence of a Sequence of Functions}
\DRow{K10}{399–448}{X. Inhalte von Punktmengen}{X. Contents of Point Sets}
\URow{K10-1}{399–403}{\S~1}{Das Problem der Inhaltsbestimmung}{The Problem of Determining Content}
\URow{K10-2}{403–408}{\S~2}{Der Peano-Jordansche Inhalt}{The Peano–Jordan Content}
\URow{K10-3}{408–417}{\S~3}{Das Lebesguesche Maß}{The Lebesgue Measure}
\URow{K10-4}{417–430}{\S~4}{Beispiele und Anwendungen}{Examples and Applications}
\URow{K10-5}{430–442}{\S~5}{Das Lebesguesche Integral}{The Lebesgue Integral}
\URow{K10-6}{443–448}{\S~6}{Differentiation und Integration}{Differentiation and Integration}
\DRow{A}{449–473}{Anhang: Nachträge und Anmerkungen}{Appendix: Additions and Notes}
\DRow{R}{474–476}{Register}{Index}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{German}{English}
\bookmark[dest=Hausdorff-de-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{T}{1}{Titel und Widmung}{1}
\begingroup\centering\color{Ink}\vspace*{12mm}{\LARGE GRUNDZÜGE\par DER\par MENGENLEHRE\par}\vskip 8mm{\small VON\par}\vskip 4mm{\Large FELIX HAUSDORFF\par}\vskip 3mm{\small O. PROFESSOR DER MATHEMATIK AN DER UNIVERSITÄT GREIFSWALD\par}\vskip 8mm{\small MIT 53 FIGUREN IM TEXT\par}\vskip 18mm{LEIPZIG\par VERLAG VON VEIT \& COMP.\par 1914\par}\vskip 8mm{\footnotesize Druck von Metzger \& Wittig in Leipzig.\par}\vskip 16mm\hbox to\linewidth{\hfil\vbox{\hsize=40mm\Rule}\hfil}\vskip 16mm{\large DEM SCHÖPFER DER MENGENLEHRE\par HERRN GEORG CANTOR\par IN DANKBARER VEREHRUNG\par GEWIDMET\par}\endgroup
\UnitStart{V}{1}{Vorwort}{1}
\NFolio{V}\ChapTitle{Vorwort.}
Das vorliegende Werk will ein Lehrbuch und kein Bericht sein: es versucht die Hauptsachen der Mengenlehre ohne Voraussetzung höherer Vorkenntnisse mit vollständig ausgeführten Beweisen darzustellen und verzichtet dafür auf Vollständigkeit des behandelten Stoffes. Hinsichtlich der thematischen Begrenzung, bei der ja übrigens die Mitwirkung subjektiver Gründe nicht auszuschalten ist, habe ich der Mengenlehre selbst vor ihren Anwendungen den Vorzug gegeben; infolgedessen wird man vielleicht finden, daß den geordneten Mengen zuviel und etwa den reellen Funktionen einer reellen Variablen zuwenig Platz eingeräumt worden sei. Was die Tendenz anbelangt, immer zu beweisen und niemals bloß zu referieren, so ist mir die in dem bekannten \Name{Voltaire}schen Worte bezeichnete Gefahr nicht entgangen; aber in einem Gebiet, wo schlechthin nichts selbstverständlich und das Richtige häufig paradox, das Plausible falsch ist, gibt es außer der lückenlosen Deduktion kaum ein Mittel, sich und den Leser vor Täuschungen zu bewahren. Ich habe, um von dem menschlichen Privileg des Irrtums einen möglichst sparsamen Gebrauch zu machen, nichts ungeprüft übernommen und manches von der Wiedergabe ausgeschlossen, was mir nur auf persönlichen Kredit hin glaubwürdig erschien; aber selbst fertige und im ganzen einwandfreie Darstellungen, die ich meinem Plane einzugliedern hatte, mußte ich häufig einer gründlichen Umarbeitung unterziehen, bis sie sich den mir vorschwebenden Forderungen an Präzision fügten.

Nach diesem Programm glaube ich, daß das Buch von jedem, der über einige Abstraktion des Denkens verfügt, insbesondere oder außerdem von Studierenden der Mathematik in mittleren Semestern mit Erfolg gelesen werden kann; auf der andern Seite würde ich seinen Zweck für verfehlt halten, wenn ich nicht hoffen dürfte, auch den Fachgenossen manches Neue, mindestens in methodischer \NFolio{VI}und formaler Hinsicht, zu bieten. Daß man zerstreute Einzelheiten logisch verkettet und systematisiert, bisherige Resultate von unnötig speziellen und komplizierenden Voraussetzungen befreit, einen Fortschritt in Einfachheit und Allgemeinheit anstrebt, ist schließlich das mindeste, was von dem Bearbeiter eines schon behandelten Stoffes verlangt werden kann. Diesen Anforderungen hoffe ich innerhalb gewisser Grenzen entsprochen und dem Gegenstande wenigstens einige neue Seiten abgewonnen zu haben; um zur Rechtfertigung dieses Anspruches nicht nur auf das Buch als Ganzes zu verweisen, mögen hier etwa die symmetrischen Mengen, die Limesbildungen von Mengenfolgen, die Umgebungstheorie der Punktmengen, die systematische Durchführung der Relativbegriffe, die reduziblen Mengen, die Behandlung des Inhalts von Punktmengen erwähnt werden.

Die Quellenangaben sind in einen Anhang verwiesen, der außerdem einige nicht unwesentliche Nachträge bringt. Ich glaubte jene in Grenzen halten zu dürfen, die man in unserem historisch-philologischen Zeitalter entschieden eng finden wird, und zwar nicht nur aus äußeren Gründen, sondern weil auch eine innere Schwierigkeit bestand, Keime und Anregungen, die sich im Laufe der Darstellung bisweilen erheblich umgeformt hatten, nachträglich zu rekonstruieren. Insbesondere sind durch die Axiomatisierung der Punktmengentheorie viele Sätze über lineare Punktmengen so verwandelt, verallgemeinert, zerlegt und in einem andern Zusammenhang wieder verknüpft worden, daß ein einfaches Zitat kein richtiges Bild geben kann.

Herr J. O. \Name{Müller} (Bonn) hat sich der aufopferungsvollen Mühe unterzogen, eine Korrektur des Buches mitzulesen, und Herr W. \Name{Blaschke} (Prag) den größten Teil der Figuren gezeichnet; beiden Kollegen fühle ich mich zu herzlichem Danke verpflichtet.

\emph{Greifswald}, 15. März 1914.

\Right{\textbf{Felix Hausdorff.}}
\UnitStart{I}{1}{Inhalt}{1}
\NFolio{VII}\ChapTitle{Inhalt.}
\TocChap{\emph{Erstes Kapitel.} \textbf{Mengen und ihre Verknüpfungen: Summe, Durchschnitt, Differenz.}}
\TocLine{K1-1}{§ 1.}{Der Mengenbegriff}{1}
\TocLine{K1-2}{§ 2.}{Teilmengen, Differenzen}{3}
\TocLine{K1-3}{§ 3.}{Summe und Durchschnitt}{5}
\TocLine{K1-4}{§ 4.}{Prinzip der Dualität}{7}
\TocLine{K1-5}{§ 5.}{Differenzenketten}{8}
\TocLine{K1-6}{§ 6.}{Symmetrische Mengen}{10}
\TocLine{K1-7}{§ 7.}{Ringe und Körper}{14}
\TocLine{K1-8}{§ 8.}{Folgen}{17}
\TocLine{K1-9}{§ 9.}{Folgen von Mengen}{19}
\TocLine{K1-10}{§ 10.}{\(\sigma\)-Systeme und \(\delta\)-Systeme}{23}
\TocLine{K1-11}{§ 11.}{Folgen reeller Zahlen und Funktionen}{25}
\TocChap{\emph{Zweites Kapitel.} \textbf{Mengen und ihre Verknüpfungen: Funktion, Produkt, Potenz.}}
\TocLine{K2-1}{§ 1.}{Eindeutige Funktionen}{32}
\TocLine{K2-2}{§ 2.}{Summe, Durchschnitt, Produkt, Potenz}{35}
\TocLine{K2-3}{§ 3.}{Die Verknüpfungsgesetze}{37}
\TocLine{K2-4}{§ 4.}{Nichteindeutige Funktionen}{43}
\TocChap{\emph{Drittes Kapitel.} \textbf{Kardinalzahlen oder Mächtigkeiten.}}
\TocLine{K3-1}{§ 1.}{Äquivalenz und Kardinalzahl}{45}
\TocLine{K3-2}{§ 2.}{Vergleichung von Kardinalzahlen}{47}
\TocLine{K3-3}{§ 3.}{Summe, Produkt, Potenz}{51}
\TocLine{K3-4}{§ 4.}{Ungleichungen zwischen Mächtigkeiten}{54}
\TocLine{K3-5}{§ 5.}{Die Mächtigkeiten \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}{59}
\TocChap{\emph{Viertes Kapitel.} \textbf{Geordnete Mengen. Ordnungstypen.}}
\TocLine{K4-1}{§ 1.}{Ordnung}{69}
\TocLine{K4-2}{§ 2.}{Verknüpfungen geordneter Mengen}{74}
\TocLine{K4-3}{§ 3.}{Die Strecken einer geordneten Menge}{83}
\TocLine{K4-4}{§ 4.}{Die Stücke einer geordneten Menge}{85}
\TocLine{K4-5}{§ 5.}{Stetigkeit}{90}
\TocLine{K4-6}{§ 6.}{Dichte, stetige, zerstreute Mengen}{92}
\TocLine{K4-7}{§ 7.}{Abzählbare Typen}{97}
\TocChap{\emph{Fünftes Kapitel.} \textbf{Wohlgeordnete Mengen. Ordnungszahlen.}}
\TocLine{K5-1}{§ 1.}{Wohlordnung}{101}
\TocLine{K5-2}{§ 2.}{Die Vergleichbarkeit der Ordnungszahlen}{103}
\TocLine{K5-3}{§ 3.}{Transfinite Induktion}{112}
\TocLine{K5-4}{§ 4.}{Potenzen und Produkte}{117}
\TocLine{K5-5}{§ 5.}{Alefs und Zahlenklassen}{122}
\TocLine{K5-6}{§ 6.}{Die Anfangszahlen}{129}
\TocLine{K5-7}{§ 7.}{Der Wohlordnungssatz}{133}
\TocChap{\NFolio{VIII}\emph{Sechstes Kapitel.} \textbf{Beziehungen zwischen geordneten und wohlgeordneten Mengen.}}
\TocLine{K6-1}{§ 1.}{Teilweise geordnete Mengen}{139}
\TocLine{K6-2}{§ 2.}{Element- und Lückencharaktere}{142}
\TocLine{K6-3}{§ 3.}{Allgemeine Produkte und Potenzen}{147}
\TocLine{K6-4}{§ 4.}{Das assoziative Gesetz}{158}
\TocLine{K6-5}{§ 5.}{Beliebige Komplexmengen}{161}
\TocLine{K6-6}{§ 6.}{Zerlegungen von Produkten}{168}
\TocLine{K6-7}{§ 7.}{Potenzen mit wohlgeordnetem Argument}{172}
\TocLine{K6-8}{§ 8.}{Normaltypen}{180}
\TocLine{K6-9}{§ 9.}{Rationale Ordnungszahlen}{185}
\TocLine{K6-10}{§ 10.}{Initiale und finale Ordnung}{189}
\TocLine{K6-11}{§ 11.}{Komplexe reeller Zahlen}{194}
\TocChap{\emph{Siebentes Kapitel.} \textbf{Punktmengen in allgemeinen Räumen.}}
\TocLine{K7-1}{§ 1.}{Umgebungen}{209}
\TocLine{K7-2}{§ 2.}{Innere Punkte und Randpunkte}{214}
\TocLine{K7-3}{§ 3.}{Die \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkte}{219}
\TocLine{K7-4}{§ 4.}{Divergente, kompakte, konvergente Mengen}{229}
\TocLine{K7-5}{§ 5.}{Punkt- und Mengenfolgen}{233}
\TocLine{K7-6}{§ 6.}{Relativbegriffe}{240}
\TocLine{K7-7}{§ 7.}{Zusammenhang}{244}
\TocLine{K7-8}{§ 8.}{Dichtigkeit}{249}
\TocLine{K7-9}{§ 9.}{Mengen reeller Zahlen}{256}
\TocChap{\emph{Achtes Kapitel.} \textbf{Punktmengen in speziellen Räumen.}}
\TocLine{K8-1}{§ 1.}{Gleichwertige Systeme von Umgebungen}{260}
\TocLine{K8-2}{§ 2.}{Das erste Abzählbarkeitsaxiom}{263}
\TocLine{K8-3}{§ 3.}{Das zweite Abzählbarkeitsaxiom}{268}
\TocLine{K8-4}{§ 4.}{Punktmengen und Ordnungszahlen}{275}
\TocLine{K8-5}{§ 5.}{Mengen mit Raumcharakter}{284}
\TocLine{K8-6}{§ 6.}{Metrische Räume: Entfernungen und Zusammenhang}{290}
\TocLine{K8-7}{§ 7.}{Metrische Räume: Borelsche Mengen}{304}
\TocLine{K8-8}{§ 8.}{Metrische Räume: Bedingungen für kompakte Mengen}{311}
\TocLine{K8-9}{§ 9.}{Vollständige Räume}{318}
\TocLine{K8-10}{§ 10.}{Euklidische Räume}{328}
\TocLine{K8-11}{§ 11.}{Die euklidische Ebene}{335}
\TocChap{\emph{Neuntes Kapitel.} \textbf{Abbildungen oder Funktionen.}}
\TocLine{K9-1}{§ 1.}{Stetige Funktionen}{358}
\TocLine{K9-2}{§ 2.}{Kurven. Dimensionenzahl}{369}
\TocLine{K9-3}{§ 3.}{Unstetige Funktionen}{382}
\TocLine{K9-4}{§ 4.}{Konvergente Folgen von Funktionen}{384}
\TocLine{K9-5}{§ 5.}{Funktionenklassen}{390}
\TocLine{K9-6}{§ 6.}{Die Konvergenzpunkte einer Funktionenfolge}{396}
\TocChap{\emph{Zehntes Kapitel.} \textbf{Inhalte von Punktmengen.}}
\TocLine{K10-1}{§ 1.}{Das Problem der Inhaltsbestimmung}{399}
\TocLine{K10-2}{§ 2.}{Der Peano-Jordansche Inhalt}{403}
\TocLine{K10-3}{§ 3.}{Das Lebesguesche Maß}{408}
\TocLine{K10-4}{§ 4.}{Beispiele und Anwendungen}{417}
\TocLine{K10-5}{§ 5.}{Das Lebesguesche Integral}{430}
\TocLine{K10-6}{§ 6.}{Differentiation und Integration}{443}
\TocLast{A}{\emph{Anhang.} \textbf{Nachträge und Anmerkungen}}{449}
\TocLast{R}{\emph{Register}}{474}
\UnitStart{K1}{1}{Kap. I. Mengen und ihre Verknüpfungen: Summe, Durchschnitt, Differenz}{1}
\NFolio{1}\ChapNo{Erstes Kapitel.}
\ChapTitle{Mengen und ihre Verknüpfungen: Summe, Durchschnitt, Differenz.}
\UnitStart{K1-1}{2}{§ 1. Der Mengenbegriff}{2}
\SecTitle{§ 1. Der Mengenbegriff.}
Eine Menge ist eine Zusammenfassung von Dingen zu einem Ganzen, d. h. zu einem neuen Ding. Man wird dies allerdings schwerlich als Definition, sondern nur als anschauliche Demonstration des Mengenbegriffs gelten lassen, die auf einfache Beispiele verweist: wie etwa die Menge der Einwohner einer Stadt, die Menge der Wasserstoffatome in der Sonne. Diese beiden Mengen sind \emph{endlich}, sie bestehen aus einer endlichen, die zweite freilich aus einer ungeheuer großen Anzahl von Gegenständen. Es ist das Verdienst \Name{Georg Cantors}, auch \emph{unendliche}, d. h. nicht endliche Mengen in den Kreis der Betrachtung gezogen und damit, über populäre Vorurteile und philosophische Machtsprüche hinwegschreitend, eine neue Wissenschaft, die Mengenlehre, begründet zu haben; denn eine bloße Theorie der endlichen Mengen wäre ja nichts weiter als Arithmetik und Kombinatorik. Die Menge der natürlichen Zahlen, die Menge der Punkte des Raumes sind die nächstliegenden Beispiele unendlicher Mengen.

Die Mengenlehre ist das Fundament der gesamten Mathematik; Differential- und Integralrechnung, Analysis und Geometrie arbeiten in Wirklichkeit, wenn auch vielleicht in verschleiernder Ausdrucksweise, beständig mit unendlichen Mengen. Über das Fundament dieses Fundamentes, also über eine einwandfreie Grundlegung der Mengenlehre selbst ist eine vollkommene Einigung noch nicht erzielt worden. Die nächstliegenden Schwierigkeiten und Vorurteile dürfen zwar als erledigt gelten: viele anscheinende „Paradoxien des Unendlichen“ sind nur so lange paradox, wie man an der unberechtigten Forderung festhält, daß für endliche und für unendliche Mengen unterschiedslos dieselben Gesetze gelten sollen. Die naturgemäßen Abweichungen zwischen beiden Gebieten bedingen keinen Widerspruch innerhalb des Unendlichen. Dagegen ist eine wirkliche Paradoxie noch nicht befriedigend aufgeklärt, auf die der naive Mengenbegriff, \NFolio{2}mit seiner Zusammenfassung beliebig vieler Elemente zu einer Menge, letzten Endes hinausführt. In einer typischen Form, die allerdings noch der mathematischen Bestimmtheit entbehrt, lautet dies Paradoxon folgendermaßen: wenn es zu jeder Menge von Dingen noch ein weiteres, von ihnen allen verschiedenes Ding gibt, so ist die Gesamtheit aller Dinge offenbar selbst keine Menge. Ein solches System von Dingen, das nicht als Menge aufgefaßt werden kann, bilden, wie wir sehen werden, die (endlichen und unendlichen) Kardinalzahlen oder auch die Ordnungszahlen. Den hiernach notwendigen Versuch, den Prozeß der uferlosen Mengenbildung durch geeignete Forderungen einzuschränken, hat E. \Name{Zermelo} unternommen. Da indessen diese äußerst scharfsinnigen Untersuchungen noch nicht als abgeschlossen gelten können und da eine Einführung des Anfängers in die Mengenlehre auf diesem Wege mit großen Schwierigkeiten verbunden sein dürfte, so wollen wir hier den naiven Mengenbegriff zulassen, dabei aber tatsächlich die Beschränkungen innehalten, die den Weg zu jenem Paradoxon abschneiden.

Wir fassen also irgendwelche Dinge \(a\), \(b, \ldots\), endlich oder unendlich viele, zu einer Menge \(A\) zusammen; diese Dinge heißen die \emph{Elemente} der Menge \(A\). Wir sagen auch, \(a\) gehört zu \(A\), \(a\) liegt in \(A\), \(a\) ist in \(A\) enthalten, oder \(A\) hat das Element \(a\), \(A\) enthält \(a\). Von der Beschaffenheit dieser Elemente sieht die \emph{reine} Mengenlehre gänzlich ab; indessen empfehlen wir dem Leser, sich nach Möglichkeit mathematische Objekte (Punkte, Figuren, Zahlen, Funktionen u. dgl.) darunter vorzustellen.

Zwei Mengen \(A\), \(B\) werden dann und nur dann als gleich betrachtet \((A=B)\), wenn sie genau dieselben Elemente enthalten, wenn also jedes Element der einen auch Element der andern ist. Eine solche Gleichung \(A=B\) kann, wenn sie zwei formal verschieden definierte Mengen identifiziert, recht wohl bedeutenden Erkenntniswert besitzen: wenn man will, könnte man jede noch so tief liegende mathematische Wahrheit in das Gewand einer Mengengleichung kleiden. Z. B. läßt sich der berühmte letzte \Name{Fermat}sche Satz, mag er richtig sein oder nicht, jedenfalls durch die Behauptung ersetzen: die Menge der Primzahlen \(p\), für welche die Gleichung \(x^p+y^p=z^p\) in natürlichen Zahlen \(x\), \(y\), \(z\) auflösbar ist, ist identisch mit der Menge der geraden Primzahlen (beide Mengen bestehen aus der einzigen Zahl 2).

Die aus den Elementen \(a\), \(b, \ldots\) bestehende Menge wird mit
\[A=\{a,b,\ldots\}\]
bezeichnet; die Punkte deuten das Vorhandensein weiterer Elemente an. Die Menge \(\{a,b\}\) besteht aus den zwei Elementen \(a\), \(b\). Die Menge \(\{a\}\), die aus dem einzigen Element \(a\) besteht, ist von diesem \NFolio{3}Element selber zunächst sorgfältig zu unterscheiden, schon aus dem Grunde, weil wir auch Mengen (Systeme) zulassen wollen und müssen, deren Elemente selbst wieder Mengen sind. Die Menge \(a=\{1,2\}\) besteht aus den zwei Elementen 1, 2, die Menge \(\{a\}\) aus dem einzigen Element \(a\). In vielen Fällen ist allerdings die Verschmelzung beider Dinge ganz unbedenklich.

Außer den Mengen, die Elemente haben, lassen wir auch eine Menge \(0\), die \emph{Nullmenge}, zu, die kein Element hat; die Gleichung \(A=0\) bedeutet also, daß auch die Menge \(A\) kein Element hat, \emph{verschwindet}, leer ist.\Fn{Die Ausdrucksweise: „die Menge \(A\) existiert nicht“, können wir nicht akzeptieren. Sie existiert, aber es existieren keine Elemente von ihr.} Auch hierzu ist die analoge Bemerkung zu machen, wie zum allgemeinen Fall: die Gleichung \(A=0\) kann eine bedeutungsvolle Aussage sein, wenn nämlich die Definition der Menge \(A\) ihr Verschwinden nicht unmittelbar erkennen läßt. Der \Name{Fermat}sche Satz behauptet: die Menge der natürlichen Zahlen \(n>2\), für welche die Gleichung \(x^n+y^n=z^n\) in natürlichen Zahlen \(x\), \(y\), \(z\) lösbar ist, ist die Nullmenge.

\UnitStart{K1-2}{2}{§ 2. Teilmengen, Differenzen}{0}
\SecTitle{§ 2. Teilmengen, Differenzen.}
Wenn alle Elemente der Menge \(A\) auch Elemente der Menge \(B\) sind, so sagen wir: \(A\) ist in \(B\) enthalten\Fn{Es ist die Forderung erhoben worden, die Beziehung einer Menge zu ihren Teilmengen und zu ihren Elementen verschieden auszudrücken, z. B. eine Menge \emph{enthält} ihre Teilmengen, \emph{besitzt} ihre Elemente, oder sie \emph{umfaßt} ihre Teilmengen, \emph{enthält} ihre Elemente. Wir halten eine solche Fesselung der Sprache für schwer durchführbar und für überflüssig.}, \(A\) ist eine \emph{Teilmenge} von \(B\), eine Menge \emph{unter} \(B\), oder \(B\) enthält \(A\), \(B\) ist eine Menge \emph{über} \(A\). Wir bringen dies durch eine der beiden Formeln
\[A\subseteqq B \text{ oder } B\supseteqq A\]
zum Ausdruck; wobei die Zeichen \(\subset\) \(\supset\) an die üblichen Zeichen \(<\) \(>\) für kleiner und größer erinnern, aber doch von ihnen unterschieden werden sollen. \emph{Zu den Teilmengen von \(B\) rechnen wir auch die Menge \(B\) selbst und die Nullmenge}: eine wichtige Verabredung, deren Zweckmäßigkeit sich vielfach bewähren wird.

Die Teilmengen der aus 4 Elementen bestehenden Menge \(\{a,\penalty300 b,\penalty300 c,\penalty300 d\}\) sind:
\[\begin{gathered} 0 \\ \{a\}\quad\{b\}\quad\{c\}\quad\{d\} \\ \{a,b\}\quad\{a,c\}\quad\{a,d\}\quad\{b,c\}\quad\{b,d\}\quad\{c,d\} \\ \{a,b,c\}\quad\{a,b,d\}\quad\{a,c,d\}\quad\{b,c,d\} \\ \{a,b,c,d\} \end{gathered}\]
Ihre Anzahl ist \(1+4+6+4+1=16=2^4\).

\NFolio{4}Die Anzahl der Teilmengen mit \(m\) Elementen einer Menge mit \(n\) Elementen ist der Binomialkoeffizient
\[\binom{n}{m}=\frac{n(n-1)(n-2)\ldots(n+1-m)}{1.2.3.\ldots m}, \quad \left(\binom{n}{0}=1\right)\]
und die Anzahl aller Teilmengen einer Menge mit \(n\) Elementen ist
\[\binom{n}{0}+\binom{n}{1}+\binom{n}{2}+\ldots+\binom{n}{n}=(1+1)^n=2^n.\]

Wenn zwei Mengen gleichzeitig Teilmengen voneinander sind, so sind sie identisch, d. h. aus
\[A\subseteqq B, \quad B\subseteqq A\]
folgt
\[A=B.\]
In dieser Gestalt wird sehr häufig die Identität zweier Mengen bewiesen werden.

Wenn \(A\) Teilmenge von \(B\), nicht aber \(B\) Teilmenge von \(A\), die Gleichheit beider Mengen also ausgeschlossen ist, so schreiben wir auch
\[A\subset B \text{ oder } B\supset A;\]
in diesem Falle wird \(A\) gelegentlich als \emph{echte} Teilmenge von \(B\) bezeichnet werden. \(B\) enthält dann also mindestens ein Element, das nicht auch Element von \(A\) ist. Diese Bezeichnung erlaubt auch den Tatbestand auszudrücken, daß eine Menge \(B\) nicht Null sein, also mindestens ein Element besitzen soll, nämlich durch
\[0\subset B \text{ oder } B\supset 0.\]
Wenn \(A\subseteqq B\), so ist entweder \(A\subset B\) oder \(A=B\).

Wenn \(A\subset B\), \(B\subset C\), so ist auch \(A\subset C\); man sagt, daß die durch das Zeichen \(\subset\) ausgedrückte Relation das \emph{transitive} Gesetz befolge. Gleiches gilt von dem Zeichen \(\supset\). Wenn \(A\subseteqq B\subseteqq C\), so nennen wir \(B\) gelegentlich eine Menge \emph{zwischen} \(A\) und \(C\).

Wenn \(A\) Teilmenge von \(B\) ist, so verstehen wir unter
\[B-A\]
die Menge derjenigen Elemente von \(B\), die nicht Elemente von \(A\) sind; wir nennen diese Menge das \emph{Komplement von \(A\) in \(B\)} und haben damit also die \emph{Differenz} zweier Mengen definiert, unter der Voraussetzung, daß der Subtrahend Teilmenge des Minuenden ist. Diese Menge \(B-A\) ist ihrerseits eine Teilmenge von \(B\), die in den extremen Fällen \(0\) oder \(B\) sein kann, wenn nämlich \(A\) mit \(B\) oder \(0\) identisch war, und ihr Komplement ist wieder die ursprüngliche Menge \(A\):
\[B-(B-A)=A.\]

Bei wiederholter Differenzbildung wird stets der Subtrahend als \NFolio{5}Teilmenge des Minuenden angenommen. Z. B. bedeutet
\[C-(B-A)\]
die Menge der Elemente von \(C\), die nicht zu \(B-A\) gehören, wobei also
\[A\subseteqq B, \quad B-A\subseteqq C\]
vorausgesetzt ist.

\UnitStart{K1-3}{2}{§ 3. Summe und Durchschnitt}{0}
\SecTitle{§ 3. Summe und Durchschnitt.}
\(A\) und \(B\) seien zwei beliebige Mengen. Unter ihrer \emph{Summe}
\[S=\gS(A,B)\]
verstehen wir die Menge der Elemente, die mindestens einer der beiden Mengen angehören; unter ihrem \emph{Durchschnitt}
\[D=\gD(A,B)\]
die Menge der Elemente, die beiden Mengen zugleich angehören.\Fn{Die Summe entspricht einem Entweder-oder, der Durchschnitt einem Sowohl-als-auch. In der mathematischen Logik pflegt man Durchschnittsbildung als eine Art Multiplikation aufzufassen.}

Ist z. B. (\Go{de-fig-1}{Fig. 1}) \(A\) die Menge der Punkte des Rechtecks \(abcd\), d. h. aller im Innern und auf dem Rande dieses Rechtecks liegenden Punkte der Zeichnungsebene, ebenso \(B\) die Rechtecksfläche \(pqrs\), so ist ihre Summe die \textbf{T}-förmige von \(agpqhbcda\) umgrenzte Fläche, ihr Durchschnitt die Fläche des kleinen Rechtecks \(ghrs\).

\Figs{\HF{1}}
Wenn die Mengen \(A\), \(B\) kein Element gemein haben, also ihr Durchschnitt die Nullmenge ist \((D=0)\), so nennen wir beide Mengen zueinander \emph{fremd}; in diesem und nur in diesem Falle schreiben wir ihre Summe auch in der Form
\[S=A+B.\]
Wenn \(S=A+B\), so ist \(A=S-B\), und umgekehrt. Sind \(A\), \(B\) endliche Mengen, \(A\) aus \(m\), \(B\) aus \(n\) Elementen bestehend, so besteht \(A+B\) aus \(m+n\) Elementen.

Im allgemeinen Falle ist \(D\) Teilmenge von \(A\) und von \(B\), und diese beiden Mengen Teilmengen von \(S\) \((D\subseteqq A\subseteqq S, \quad D\subseteqq B\subseteqq S)\). Wenn \(A\) Teilmenge von \(B\) ist, so ist \(D=A\), \(S=B\), und umgekehrt zieht eine dieser beiden Gleichungen die andere und die Ungleichung \(A\subseteqq B\) nach sich.

Es ist evident, wie man Summen- und Durchschnittsbildung auf mehr als zwei, selbst auf unendlich viele Mengen zu übertragen hat. Beschränken wir uns zunächst auf den Fall eines Systems \NFolio{6}von endlich vielen Mengen \(A_1\), \(A_2, \ldots, A_m\) (die nicht paarweise verschieden zu sein brauchen).

Die Summe
\[S=\gS(A_1,A_2,\ldots,A_m)=\gS_i A_i \quad (i=1,2,\ldots,m)\]
ist die Menge der Elemente, die mindestens einer Menge \(A_i\) angehören; der Durchschnitt
\[D=\gD(A_1,A_2,\ldots,A_m)=\gD_i A_i\]
die Menge der Elemente, die allen Mengen \(A_i\) zugleich angehören. Nur in dem Falle, daß die Mengen \(A_i\) \emph{paarweise fremd} sind, d. h.
\[\gD(A_i,A_k)=0 \text{ für } i\neq k,\]
schreiben wir die Summe auch in der Gestalt
\[S=A_1+A_2+\ldots+A_m=\sum_i A_i\]
(unter Verwendung des griechischen Summenzeichens \(\sum\) statt des deutschen \(\gS\)).\Fn{Der Index \(i\) unter den Zeichen \(\gS\), \(\gD\), \(\sum\) wird gelegentlich auch wegbleiben können.}

Jede der beiden Verknüpfungen \(\gS\), \(\gD\) befolgt das \emph{kommutative} Gesetz, d. h. die Reihenfolge der Mengen \(A_i\) ist gleichgültig. Sie befolgt ferner das \emph{assoziative} Gesetz, das eine Summe von Summen als Summe, einen Durchschnitt von Durchschnitten als Durchschnitt darzustellen erlaubt und in der Formel
\[\begin{aligned} &\gS[\gS(A_1,A_2,\ldots,A_m),\gS(B_1,B_2,\ldots,B_n),\gS(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gS(A_1,A_2,\ldots,A_m,B_1,B_2,\ldots,B_n,C_1,C_2,\ldots,C_p,\ldots) \end{aligned}\]
sowie einer entsprechenden für Durchschnitte seinen Ausdruck findet. Der Beweis dieser Formeln kann dem Leser überlassen werden. Endlich befolgt \emph{jede} der beiden Verknüpfungen \(\gS\), \(\gD\) \emph{gegenüber der andern} das \emph{distributive} Gesetz, d. h. eine Summe von Durchschnitten ist als Durchschnitt von Summen darstellbar und umgekehrt. Die Formeln dafür sind:
\[\begin{aligned} &\gD[\gS(A_1,A_2,\ldots,A_m),\gS(B_1,B_2,\ldots,B_n),\gS(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gS_{ikl\ldots}[\gD(A_i,B_k,C_l,\ldots)], \end{aligned}\tag{1}\]
\[\begin{aligned} &\gS[\gD(A_1,A_2,\ldots,A_m),\gD(B_1,B_2,\ldots,B_n),\gD(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gD_{ikl\ldots}[\gS(A_i,B_k,C_l,\ldots)], \end{aligned}\tag{2}\]
wobei in den Ausdrücken rechterhand \(i\) die Zahlen \(1\ldots m\), \(k\) die Zahlen \(1\ldots n\), \(l\) die Zahlen \(1\ldots p\) usw. zu durchlaufen hat, die Anzahl der unter dem Summen- resp. Durchschnittszeichen stehenden Mengen also das Produkt der Zahlen \(m\), \(n\), \(p, \ldots\) ist.

\NFolio{7}Wir geben den Beweis der ersten Formel an, deren linke Seite wir zur Abkürzung mit
\[L=\gD({\gS}_A,{\gS}_B,{\gS}_C,\ldots)\]
und deren rechte Seite wir mit \(R\) bezeichnen. Ein Element von \(L\) gehört gleichzeitig zu \({\gS}_A\), zu \({\gS}_B\), zu \({\gS}_C\) usw., also zu mindestens einem \(A_i\), einem \(B_k\), einem \(C_l\) usw., also zu mindestens einem \(\gD(A_i,\penalty300 B_k,\penalty300 C_l,\penalty300 \ldots)\), also zu \(R\); folglich ist \(L\subseteqq R\). Umgekehrt: ein Element von \(R\) gehört zu mindestens einem \(\gD(A_i,\penalty300 B_k,\penalty300 C_l,\penalty300 \ldots)\), also gleichzeitig zu \(A_i\), \(B_k\), \(C_l\) usw., also gleichzeitig zu \({\gS}_A\), \({\gS}_B\), \({\gS}_C\) usw., also zu \(L\); folglich ist \(R\subseteqq L\) und demnach \(L=R\).

Die zweite Formel wäre durch ähnliche Überlegungen zu beweisen, folgt aber auch aus dem in \Go{de-K1-4}{§ 4} zu besprechenden Prinzip der Dualität.

Einige Spezialfälle des distributiven Gesetzes mögen noch angegeben werden. So ist
\[\gD[\gS(A_1,A_2,\ldots,A_m),B]=\gS[\gD(A_1,B),\gD(A_2,B),\ldots,\gD(A_m,B)]\]
und
\[\gS[\gD(A_1,A_2,\ldots,A_m),B]=\gD[\gS(A_1,B),\gS(A_2,B),\ldots,\gS(A_m,B)].\]
Sind die Mengen \(A_i\) paarweise fremd, so sind es auch die Mengen \(\gD(A_i,B)\); in diesem Falle also wird aus der ersten Gleichung
\[\gD(A_1+A_2+\ldots+A_m,B)=\gD(A_1,B)+\gD(A_2,B)+\ldots+\gD(A_m,B).\]

Ist \(A_1\subseteqq B_1\), \(A_2\subseteqq B_2, \ldots, A_m\subseteqq B_m\), so ist
\[\gS_i A_i\subseteqq \gS_i B_i, \quad \gD_i A_i\subseteqq \gD_i B_i.\]

\UnitStart{K1-4}{2}{§ 4. Prinzip der Dualität}{0}
\SecTitle{§ 4. Prinzip der Dualität.}
Sind die Mengen \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\) Teilmengen einer Menge \(M\) und \(\bar{A}_1,\penalty300 \bar{A}_2,\penalty300 \ldots,\penalty300 \bar{A}_m\) ihre Komplemente in \(M\), also
\[M=A_i+\bar{A}_i,\]
so ist
\[\begin{aligned} M&=\gS(A_1,A_2,\ldots,A_m)+\gD(\bar{A}_1,\bar{A}_2,\ldots,\bar{A}_m) \\ &=\gD(A_1,A_2,\ldots,A_m)+\gS(\bar{A}_1,\bar{A}_2,\ldots,\bar{A}_m); \end{aligned}\]
denn die Elemente von \(M\) gehören entweder mindestens einem \(A_i\) oder keinem, d. h. entweder der Summe der \(A_i\) oder dem Durchschnitt der \(\bar{A}_i\) an, und das gleiche gilt, wenn man die \(A_i\) mit den \(\bar{A}_i\) vertauscht. Wir können diese Formeln kurz so aussprechen: das Komplement einer Summe ist der Durchschnitt der Komplemente, das Komplement eines Durchschnitts die Summe der Komplemente. Ist also \(P\) eine Menge, die aus den Mengen \(A_i\) durch wiederholte Summen- und Durchschnittsbildung entsteht, so erhält man ihr Komplement \(\bar{P}\), indem man die \(A_i\) durch ihre Komplemente \(\bar{A}_i\), das Zeichen \(\gS\) durch \(\gD\) und das Zeichen \(\gD\) durch \(\gS\) ersetzt. Da ferner \NFolio{8}aus \(P=Q\), \(P\subset Q\), \(P\supset Q\) resp. \(\bar{P}=\bar{Q}\), \(\bar{P}\supset\bar{Q}\), \(\bar{P}\subset\bar{Q}\) folgt, so bleibt jede Gleichung zwischen Mengen richtig, wenn man alle Mengen durch ihre Komplemente ersetzt und die Zeichen \(\gS\), \(\gD\) vertauscht; jede Ungleichung bleibt richtig, wenn man außerdem noch die Zeichen \(\subset\) \(\supset\) vertauscht. Diesen Sachverhalt, der aus jeder Relation zwischen Mengen eine zweite\Fn{oder eigentlich unendlich viele, da die Komplemente von der Wahl der Menge \(M\) abhängen.} abzuleiten gestattet, kann man als \emph{Dualitätsprinzip} bezeichnen, nach dem bekannten Analogon in der Geometrie. Eine identisch, d. h. für \emph{beliebige} Mengen richtige Relation liefert eine zweite solche auch ohne Übergang zu den Komplementen, also durch bloße Vertauschung der Zeichen \(\gS\), \(\gD\) und eventuell der beiden Ungleichheitszeichen. Z. B. folgt auf diese Weise die zweite Formel des assoziativen oder distributiven Gesetzes unmittelbar aus der ersten. Als Beispiel für eine Ungleichung zitieren wir die einfache \(A\subseteqq\gS(A,B)\), aus der durch Dualität \(A\supseteqq\gD(A,B)\) folgt.

\UnitStart{K1-5}{2}{§ 5. Differenzenketten}{0}
\SecTitle{§ 5. Differenzenketten.}
Die schon in \Go{de-K1-2}{§ 2} erwähnten, durch wiederholte Differenzbildung entstehenden Mengen bezeichnen wir jetzt unter Weglassung der Klammern in folgender Weise:
\[\begin{aligned} A_1-(A_2-A_3)&=A_1-A_2+A_3 \\ A_1-(A_2-A_3+A_4)&=A_1-A_2+A_3-A_4 \end{aligned}\]
usw., definieren also durch Rekursion eine \(m\)-gliedrige \emph{Differenzenkette} vermöge der Formel
\[A_1-A_2+A_3-\ldots\pm A_m=A_1-(A_2-A_3+\ldots\mp A_m).\]
Die Voraussetzung bleibt bestehen, daß der jedesmalige Subtrahend im Minuenden enthalten sein soll. Setzt man
\[A_i-A_{i+1}+\ldots\pm A_m=B_i,\]
so sind die Mengen \(B_i\) durch das Gleichungssystem
\[\left\{\begin{aligned} A_1&=B_1+B_2 \\ A_2&=B_2+B_3 \\ &\ldots \\ A_{m-1}&=B_{m-1}+B_m \\ A_m&=B_m \end{aligned}\right.\tag{1}\]
in der Reihenfolge \(B_m,\penalty300 B_{m-1},\penalty300 \ldots,\penalty300 B_2,\penalty300 B_1\) definiert, vorausgesetzt, daß die Auflösung dieses Systems möglich, d. h. daß \(B_i\subseteqq A_{i-1}\) ist. Ist \(C\) eine weitere Menge und setzt man
\[\gD(A_i,C)=A_i', \quad \gD(B_i,C)=B_i',\] \NFolio{9}so folgt aus der am Schlusse von \Go{de-K1-3}{§ 3} angegebenen speziellen Formel des distributiven Gesetzes, daß das Gleichungssystem (1) auch für die Mengen \(A_i'\), \(B_i'\) gilt; demnach ist wieder
\[B_1'=A_1'-A_2'+A_3'-\ldots\pm A_m'\]
oder
\[\begin{aligned} &\gD(A_1-A_2+A_3-\ldots\pm A_m,C)= \\ &\quad\gD(A_1,C)-\gD(A_2,C)+\gD(A_3 C)-\ldots\pm\gD(A_m,C), \end{aligned}\text{\Sic{h01}}\]
das distributive Gesetz für Differenzenketten.

Gewisse spezielle Differenzenketten befolgen auch das \emph{assoziative} Gesetz. Ist nämlich
\[A_1\supseteqq A_2\supseteqq A_3\supseteqq\ldots\supseteqq A_m,\tag{2}\]
so ist das System (1) sicher auflösbar, da ja \(B_i\subseteqq A_i\subseteqq A_{i-1}\). In diesem Fall ist auch das System
\[\begin{aligned} A_1&=C_1+C_2 \\ A_2&=C_2+C_3 \\ &\ldots \\ A_{i-2}&=C_{i-2}+C_{i-1} \\ A_{i-1}&=C_{i-1}+C_i \\ A_i&=C_i \end{aligned}\]
auflösbar und definiert die \(i\)-gliedrige Differenzenkette
\[C_1=A_1-A_2+A_3-\ldots\pm A_i.\]
Durch Vergleichung mit (1) findet man der Reihe nach (\(i<m\) vorausgesetzt):
\[\begin{aligned} C_i&=B_i+B_{i+1}, \\ C_{i-1}+C_i&=B_{i-1}+B_i \text{ oder } \\ C_{i-1}+B_i+B_{i+1}&=B_{i-1}+B_i \text{ oder } \\ C_{i-1}+B_{i+1}&=B_{i-1}, \\ C_{i-2}+C_{i-1}&=B_{i-2}+B_{i-1} \text{ oder } \\ C_{i-2}+C_{i-1}&=B_{i-2}+C_{i-1}+B_{i+1} \text{ oder } \\ C_{i-2}&=B_{i-2}+B_{i+1} \text{ usw.}, \end{aligned}\]
also
\[B_{i+1}=C_i-B_i=B_{i-1}-C_{i-1}=C_{i-2}-B_{i-2}=\ldots\]
Schließlich folgt für gerades \(i\)
\[B_{i+1}=B_1-C_1, \quad B_1=C_1+B_{i+1},\]
für ungerades \(i\)
\[B_{i+1}=C_1-B_1, \quad B_1=C_1-B_{i+1},\]
also in jedem Falle
\[\begin{aligned} &A_1-A_2+A_3-\ldots\pm A_m= \\ &\quad=(A_1-A_2+\ldots\pm A_i)\mp(A_{i+1}-A_{i+2}+\ldots\pm A_m). \end{aligned}\]
Es ist also die Zerlegung der Glieder der Differenzenkette in zwei Gruppen erlaubt, falls die \(A_i\) der Bedingung (2) genügen. Durch \NFolio{10}wiederholte Anwendung findet man
\[\begin{aligned} A_1-A_2+\ldots\pm A_m&=(A_1-A_2)+(A_3-A_4)+\ldots+(A_{m-1}-A_m) \\ \text{ oder }&=(A_1-A_2)+(A_3-A_4)+\ldots+A_m, \end{aligned}\]
je nachdem \(m\) gerade oder ungerade ist; wobei auch das assoziative Gesetz für Summen zur Anwendung gelangt.

Eine einfache Anwendung der Differenzenketten zeigt, \emph{daß man Durchschnittsbildung auf Summen- und Differenzenbildung zurückführen kann}. Denn ist
\[S=\gS(A,B), \quad D=\gD(A,B)\]
und setzt man
\[A'=A-D, \quad B'=B-D,\]
so ist \(A'\) die Menge der Elemente, die zu \(A\) und nicht zu \(B\) gehören, und analog \(B'\). Dann ist aber offenbar
\[\begin{aligned} S&=A'+B'+D=A+B'=A'+B, \\ D&=A-A'=A-(S-B) \end{aligned}\]
oder
\[D=A-S+B=B-S+A.\]
Dieselben Formeln geben die Bestimmung derjenigen Menge \(A\), die mit einer bekannten Menge \(B\) einen bekannten Durchschnitt und eine bekannte Summe hat, nämlich
\[A=S-B+D;\]
hier ist die rechte Seite eine spezielle Differenzenkette mit assoziativem Gesetz.

\UnitStart{K1-6}{2}{§ 6. Symmetrische Mengen}{0}
\SecTitle{§ 6. Symmetrische Mengen.}
Es seien \(X_1\), \(X_2, \ldots, X_m\) \(m\) beliebige Mengen. Wir kennen bereits Mengen, nämlich Summe und Durchschnitt der \(X_i\), die in kommutativer Weise von den \(X_i\) abhängen, d. h. so, daß sie bei einer beliebigen Änderung der Reihenfolge dieser Mengen ungeändert bleiben. Solche Mengen können nach dem Vorbild der Algebra als \emph{symmetrische} Funktionen von \(X_1\), \(X_2, \ldots, X_m\) bezeichnet werden, und genau wie dort spielen gewisse einfachste unter ihnen eine besondere Rolle, die wir \emph{symmetrische Grundmengen} nennen und folgendermaßen definieren. Es sei (für \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\)) \(U_i\) die Menge derjenigen Elemente, die in genau \(i\) Mengen des Systems \(X_1\), \(X_2, \ldots, X_m\) vorkommen, und
\[A_i=U_i+U_{i+1}+\ldots+U_m\]
die Menge derjenigen Elemente, die in mindestens \(i\) Mengen \(X\) vorkommen; diese Mengen \(A_1\), \(A_2, \ldots, A_m\) sollen die symmetrischen Grundmengen der \(X\) heißen. Offenbar ist \(A_1\supseteqq A_2\supseteqq\ldots\supseteqq A_m\), und \(A_1\) ist die Summe, \(A_m\) der Durchschnitt der Mengen \(X\).

\NFolio{11}Die wesentliche Eigenschaft der symmetrischen Grundmengen ist, daß sie aus den \(X\) durch bloße \emph{Summen- und Durchschnittsbildung} entstehen.\Fn{Dagegen erfordern die \(U_i\) Differenzbildung.} Bedeuten nämlich \(i\), \(k\), \(l, \ldots\) \emph{verschiedene} Zahlen aus der Reihe \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) und setzt man
\[D_i=X_i, \quad D_{ik}=\gD(X_i,X_k), \quad D_{ikl}=\gD(X_i,X_k,X_l),\ldots,\tag{1}\]
so folgt unmittelbar aus der Definition die Darstellung der symmetrischen Grundmengen als \emph{Durchschnittssummen}
\[\left\{\begin{aligned} A_1&=\gS_i D_i=\gS(D_1,D_2,D_3,\ldots), \\ A_2&=\gS_{ik} D_{ik}=\gS(D_{12},D_{13},D_{23},\ldots), \\ A_3&=\gS_{ikl} D_{ikl}=\gS(D_{123},D_{124},\ldots), \\ &\ldots \\ A_m&=D_{12\ldots m}. \end{aligned}\right.\tag{2}\]

Eine zweite Darstellung ergibt sich vermöge des Prinzips der Dualität. Es sei \(M\) eine alle \(X_i\) enthaltende Menge, \(\bar{X}_i=M-X_i\) das Komplement von \(X_i\) in \(M\), ferner \(U_0\) die Menge der Punkte\Sic{h02} von \(M\), die keinem \(X_i\) angehören, also
\[M=U_0+U_1+\ldots+U_m;\]
denn für \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) ist \(U_i\) auch die Menge derjenigen \emph{Elemente von \(M\)}, die in genau \(i\) Mengen \(X\) vorkommen.

Dann ist \(U_{m-i}\) die Menge der Elemente von \(M\), die in genau \(m-i\) Mengen \(X\), also in genau \(i\) Komplementen \(\bar{X}\) enthalten sind, und
\[U_0+U_1+\ldots+U_{m-i}=\bar{A}_{m-i+1} \quad (i=1,2,\ldots,m)\]
die Menge der Elemente, die in mindestens \(i\) Mengen \(\bar{X}\) enthalten sind, also sind \(\bar{A}_m\), \(\bar{A}_{m-1}, \ldots, \bar{A}_1\) in dieser Reihenfolge die symmetrischen Grundmengen der Komplemente. Wendet man auf sie die Darstellung (2) an und nimmt davon die Komplemente, so erhält man für die \(A_i\) folgende Darstellung als \emph{Summendurchschnitte}:
\[S_i=X_i, \quad S_{ik}=\gS(X_i,X_k), \quad S_{ikl}=\gS(X_i,X_k,X_l),\ldots\tag{3}\]
\[\left\{\begin{aligned} A_m&=\gD_i S_i=\gD(S_1,S_2,S_3,\ldots), \\ A_{m-1}&=\gD_{ik} S_{ik}=\gD(S_{12},S_{13},S_{23},\ldots), \\ A_{m-2}&=\gD_{ikl} S_{ikl}=\gD(S_{123},S_{124},\ldots), \\ &\ldots \\ A_1&=S_{12\ldots m} \end{aligned}\right.\tag{4}\]

Ist \(X_1\), \(X_2, \ldots, X_m\) ein System von Mengen mit den symmetrischen Grundmengen \(A_1\), \(A_2, \ldots, A_m\), ferner \(Y_1\), \(Y_2, \ldots, Y_n\) ein zweites \NFolio{12}mit den symmetrischen Grundmengen \(B_1\), \(B_2, \ldots, B_n\), so können wir beide Systeme zu einem System
\[Z_1,Z_2,\ldots,Z_{m+n}=X_1,X_2,\ldots,X_m,Y_1,Y_2,\ldots,Y_n\]
vereinigen. Die symmetrischen Grundmengen \(C_1\), \(C_2, \ldots, C_{m+n}\) dieses Systems lassen sich durch Summen- und Durchschnittsbildung aus den \(A\), \(B\) darstellen (wiederum der Algebra analog). Zu diesem Zweck empfiehlt es sich, die Reihe der symmetrischen Grundmengen nach vorwärts mit Null \((A_{m+1}=A_{m+2}=\ldots=0)\) und nach rückwärts mit
\[A_0=B_0=C_0=M\]
fortzusetzen, wo \(M\) irgend eine die Mengen \(X\), \(Y\) umfassende Menge ist. Hiernach besteht die Gleichung \((i=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\)
\[\left\{\begin{aligned} C_i=\gS[&\gD(A_i,B_0),\gD(A_{i-1},B_1),\gD(A_{i-2},B_2),\ldots, \\ &\gD(A_1,B_{i-1}),\gD(A_0,B_i)], \end{aligned}\right.\tag{5}\]
deren Richtigkeit durch leichte Überlegung einleuchtet. Ein Element der Menge rechts ist nämlich gewiß in einem \(\gD(A_{i-k},B_k)\), also in mindestens \(i-k\) Mengen \(X\) und mindestens \(k\) Mengen \(Y\), also in mindestens \(i\) Mengen \(Z\) enthalten und gehört demnach zu \(C_i\). Umgekehrt, ein Element von \(C_i\) ist in mindestens \(i\) Mengen \(Z\) enthalten. Es sei genau in \(p\) Mengen \(X\) und \(q\) Mengen \(Y\) enthalten, so ist \(p+q\geqq i\). Ist \(q\leqq i\), so ist \(p\geqq i-q\), und das Element ist in \(\gD(A_{i-q},B_q)\) enthalten; ist \(q>i\), so ist es in \(\gD(A_0,B_i)\) enthalten, gehört also jedenfalls zu der Menge rechterhand in (5).

Umgekehrt lassen sich die \(A\) durch die \(B\), \(C\) ausdrücken, aber mit Verwendung von Differenzen. Ist nämlich \(A_{ik}\) die Menge der Elemente, die in mindestens \(i\) Mengen \(X\) und in genau \(k\) Mengen \(Y\) enthalten sind, so ist
\[A_i=A_{i0}+A_{i1}+A_{i2}+\ldots.\]

Andererseits ist
\[A_{ik}=\gD(C_{i+k},B_k-B_{k+1});\]
denn die rechte Seite stellt die Menge der Elemente dar, die in mindestens \(i+k\) Mengen \(Z\) und in genau \(k\) Mengen \(Y\) enthalten sind, und das sind zugleich die Elemente von \(A_{ik}\). Also hat man
\[A_i=\gD(C_i,B_0-B_1)+\gD(C_{i+1},B_1-B_2)+\ldots,\]
oder
\[\left\{\begin{aligned} A_i=C_i&-\gD(C_i,B_1)+\gD(C_{i+1},B_1)-\gD(C_{i+1},B_2)+\ldots \\ &+\gD(C_{i+n-1},B_{n-1})-\gD(C_{i+n-1},B_n)+\gD(C_{i+n},B_n), \end{aligned}\right.\tag{6}\]
wo wir die Klammern weggelassen haben, weil jede der Mengen \NFolio{13}rechterhand die folgende als Teilmenge enthält, also eine spezielle Differenzenkette mit assoziativem Gesetz vorliegt.\Fn{Ein Spezialfall von (6) ist die Bestimmung einer Menge aus ihrer Summe und ihrem Durchschnitt mit einer bekannten Menge (\Go{de-K1-5}{§ 5} am Ende).}

Wir wollen zwei Systeme von Mengen \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) und \(U_1\), \(U_2, \ldots, U_p\) mit denselben symmetrischen Grundmengen \(A_1\), \(A_2, \ldots\) (wobei wir uns der Verabredung für die \(A\) mit Indices \(>m\), \(p\) zu erinnern haben) für den Augenblick \emph{kongruent} nennen und dies durch das Zeichen
\[X_1,X_2,\ldots,X_m\equiv U_1,U_2,\ldots,U_p\tag{\(\alpha\)}\]
andeuten. Aus \((\alpha)\) und
\[Y_1,Y_2,\ldots,Y_n\equiv V_1,V_2,\ldots,V_q\tag{\(\beta\)}\]
folgt dann wegen (5)
\[X_1,\ldots,X_m,Y_1,\ldots,Y_n\equiv U_1,\ldots,U_p,V_1,\ldots,V_q,\tag{\(\gamma\)}\]
umgekehrt aber wegen (6) aus \((\beta)\) und \((\gamma)\) wieder \((\alpha)\).

Also: kongruente Systeme zu kongruenten Systemen hinzugefügt geben kongruente Systeme; kongruente Systeme aus kongruenten Systemen weggelassen geben kongruente Systeme.

Die einfachste Kongruenz ist
\[X+Y\equiv X,Y\]
für den Fall, daß \(X\) und \(Y\) fremd sind; denn sowohl das aus der einen Menge \(X+Y\) bestehende System wie das aus den beiden Mengen \(X\), \(Y\) bestehende hat die symmetrischen Grundmengen \(X+Y,\penalty300 0,\penalty300 0,\penalty300 \ldots\) (bei zwei Mengen besteht das System der symmetrischen Grundmengen aus Summe, Durchschnitt und Nullen). Durch wiederholte Anwendung dieser einfachsten Kongruenz ergibt sich, daß aus den Gleichungen
\[Z_1=X_1+Y_1, \quad Z_2=X_2+Y_2,\ldots, \quad Z_n=X_n+Y_n\tag{7}\]
die Kongruenz
\[Z_1,Z_2,\ldots,Z_n\equiv X_1,X_2,\ldots,X_n,Y_1,Y_2,\ldots,Y_n\]
folgt. Zwischen den symmetrischen Grundmengen \(A\), \(B\), \(C\) der \(X\), \(Y\), \(Z\) bestehen dann die Gleichungen (5), (6); z. B. drückt sich \(A_1\) durch die symmetrischen Mengen \(B\), \(C\) der \(Y\), \(Z\) folgendermaßen aus (mit Beachtung von \(B_i\subseteqq C_i\)):
\[\left\{\begin{aligned} &\gS(Z_1-Y_1,Z_2-Y_2,\ldots,Z_n-Y_n)= \\ &\quad=C_1-\gD(C_1,B_1)+\gD(C_2,B_1)-\gD(C_2,B_2)+\ldots \\ &\quad\quad+\gD(C_n,B_{n-1})-\gD(C_n,B_n) \\ &\quad=C_1-B_1+\gD(C_2,B_1)-B_2+\ldots+\gD(C_n,B_{n-1})-B_n. \end{aligned}\right.\tag{8}\]

\NFolio{14}Endlich machen wir noch folgende Anwendung: wenn
\[\left\{\begin{aligned} &(Z_1-Y_1)+(Z_2-Y_2)+\ldots+(Z_n-Y_n) \\ &\quad=(W_1-V_1)+(W_2-V_2)+\ldots+(W_p-V_p), \end{aligned}\right.\tag{9}\]
so ist
\[Z_1,\ldots,Z_n,V_1,\ldots,V_p\equiv W_1,\ldots,W_p,Y_1,\ldots,Y_n.\tag{10}\]

Setzt man nämlich
\[\begin{gathered} Z_i=X_i+Y_i, \quad W_k=U_k+V_k, \\ P=X_1+X_2+\ldots+X_n=U_1+U_2+\ldots+U_p, \end{gathered}\]
so ist
\[\begin{aligned} Z_1,\ldots,Z_n&\equiv X_1,\ldots,X_n,Y_1,\ldots,Y_n \\ &\equiv P,Y_1,\ldots,Y_n, \end{aligned}\]
ebenso
\[W_1,\ldots,W_p\equiv P,V_1,\ldots,V_p,\]
also durch Vereinigung
\[Z_1,\ldots,Z_n,P,V_1,\ldots,V_p\equiv W_1,\ldots,W_p,P,Y_1,\ldots,Y_n\]
und daraus durch Weglassung von \(P\) (Schluß von \((\beta)\), \((\gamma)\) auf \((\alpha)\)) die Formel (10).

Diese Betrachtungen über symmetrische Mengen werden in der Theorie des \emph{Inhalts} von Punktmengen eine Rolle spielen.

\UnitStart{K1-7}{2}{§ 7. Ringe und Körper}{0}
\SecTitle{§ 7. Ringe und Körper.}
Wir haben im folgenden Mengen zu betrachten, deren Elemente selbst wieder Mengen sind, oder wie wir der Deutlichkeit wegen sagen wollen, \emph{Systeme} von Mengen. Wir bezeichnen diese Systeme mit großen deutschen Buchstaben, die zu ihnen gehörigen Mengen wie bisher mit großen lateinischen; dabei sehen wir von den trivialen Fällen ab, daß das System gar keine Menge oder nur die Nullmenge enthält, schließen also die Systeme \(0\) und \(\{0\}\) aus.

\emph{Ein System von Mengen soll ein Ring}\Fn{Die Ausdrücke Ring und Körper sind der Theorie der algebraischen Zahlen entnommen, auf Grund einer ungefähren Analogie, an die man nicht zu weitgehende Ansprüche stellen möge.} \emph{heißen, wenn Summe und Durchschnitt je zweier Mengen des Systems wieder dem System angehört.} Es gehört dann auch Summe und Durchschnitt endlich vieler Mengen des Systems wieder dem System an.

Wir sind jetzt noch nicht in der Lage, besonders interessante Beispiele geben zu können: als nächstliegendes genüge das System aller Teilmengen einer gegebenen Menge \(M\). Weitere findet der Leser in der Theorie der Punktmengen, z. B. das System aller beschränkten Punktmengen, aller abgeschlossenen Mengen, aller Gebiete.

\NFolio{15}Ist \(\mathfrak{M}\) ein beliebiges System von Mengen, so gibt es sicherlich Ringe über \(\mathfrak{M}\) (d. h. die \(\mathfrak{M}\) als Teilsystem enthalten) und unter diesen einen kleinsten, der nämlich in jedem andern als Teilsystem enthalten ist. Um dies einzusehen, betrachte man, unter evidenter Ausdehnung der Summen- und Durchschnittsbildung auf Systeme von beliebig vielen Mengen, die Summe \(N\) aller Mengen von \(\mathfrak{M}\); das System \(\mathfrak{N}\) aller Teilmengen von \(N\) ist dann ein Ring über \(\mathfrak{M}\). Nun ist, wie aus der Definition folgt, der Durchschnitt beliebig vieler Ringe wieder ein Ring. Der Durchschnitt aller Ringe zwischen\Fn{Die anscheinend einfachere Definition: Durchschnitt aller Ringe über \(\mathfrak{M}\), vermeiden wir, weil die Gesamtheit aller dieser Ringe nicht als Menge aufzufassen ist (\Go{de-K1-1}{§ 1}).} \(\mathfrak{M}\) und \(\mathfrak{N}\) (d. h. aller Ringe \(\supseteqq\mathfrak{M}\) und \(\subseteqq\mathfrak{N}\)) ist also wieder ein Ring über \(\mathfrak{M}\), den wir mit \(\mathfrak{R}=\mathfrak{M}_\varrho\) bezeichnen wollen. Er ist in jedem Ringe \(\mathfrak{R}'\) über \(\mathfrak{M}\) als Teilsystem enthalten; denn der Durchschnitt \(\gD(\mathfrak{R}',\mathfrak{N})\) ist ein Ring zwischen \(\mathfrak{M}\) und \(\mathfrak{N}\), also \(\mathfrak{R}\subseteqq\gD(\mathfrak{R}',\mathfrak{N})\subseteqq\mathfrak{R}'\). \(\mathfrak{R}\) ist also im oben erklärten Sinne \emph{der kleinste Ring über dem System \(\mathfrak{M}\)}.

Dieser kleinste Ring \(\mathfrak{R}\) wird erhalten, indem man alle \emph{Durchschnittssummen}
\[\gS(D_1,D_2,\ldots,D_n)\]
bildet, wo \(D_i\) den Durchschnitt aus endlich vielen Mengen des Systems \(\mathfrak{M}\) bedeutet. Diese Mengen müssen offenbar jedem Ringe über \(\mathfrak{M}\), also auch dem kleinsten Ring angehören; andererseits bilden sie aber selbst schon einen Ring, da nach dem assoziativen Gesetz die Summe, nach dem distributiven der Durchschnitt zweier solcher Mengen wieder von dieser Form ist.

Derselbe Ring wird auch von den \emph{Summendurchschnitten}
\[\gD(S_1,S_2,\ldots,S_n)\]
gebildet, wo \(S_i\) die Summe endlich vieler Mengen von \(\mathfrak{M}\) ist.

\emph{Ein System von Mengen heiße ein Körper, wenn Summe und Differenz von zwei Mengen des Systems wieder dem System angehört.}

Es gehört dann auch der Durchschnitt je zweier Mengen des Systems dem System an; denn setzt man
\[S=\gS(A,B), \quad D=\gD(A,B),\]
so ist (\Go{de-K1-5}{§ 5})
\[D=B-(S-A).\]

Ein Körper ist also jedenfalls ein Ring, aber nicht umgekehrt.

Wie oben erkennt man, daß es über einem gegebenen System \(\mathfrak{M}\) von Mengen einen kleinsten Körper \(\mathfrak{K}=\mathfrak{M}_\varkappa\) gibt, der offenbar \NFolio{16}den kleinsten Ring \(\mathfrak{R}=\mathfrak{M}_\varrho\) enthält und mit \(\mathfrak{R}_\varkappa=\mathfrak{M}_{\varrho\varkappa}\), dem kleinsten Körper über \(\mathfrak{R}\), identisch ist. Um ihn zu bilden, setzen wir also das gegebene System bereits als Ring voraus und fügen ihm, falls sie noch nicht in ihm enthalten ist, die Nullmenge hinzu.

Hier werden wir auf Grund der Betrachtungen über symmetrische Mengen leicht zum Ziele gelangen. Betrachten wir einerseits die \emph{Differenzensummen}
\[S=\gS(X_1-Y_1,X_2-Y_2,\ldots,X_m-Y_m)\]
aus Mengen des Ringes \(\mathfrak{R}\), wo also \(X_i\) und \(Y_i\) \((\subseteqq X_i)\) dem Ringe \(\mathfrak{R}\) angehören sollen, andererseits die \emph{speziellen Differenzenketten}
\[K=A_1-A_2+A_3-\ldots\pm A_n,\]
wo \(A_1\supseteqq A_2\supseteqq\ldots\supseteqq A_n\) und diese Mengen zu \(\mathfrak{R}\) gehören sollen. Dann ist jedes \(K\) ein \(S\), denn nach dem assoziativen Gesetz ist
\[K=(A_1-A_2)+(A_3-A_4)+\ldots;\]
umgekehrt ist jedes \(S\) ein \(K\), denn die Formel (8), \Go{de-K1-6}{§ 6} stellt \(S\) als eine solche Differenzenkette dar, deren Glieder symmetrische Grundmengen der \(X\), \(Y\) oder Durchschnitte aus solchen sind und daher wie die Mengen \(X\), \(Y\) selbst dem Ringe \(\mathfrak{R}\) angehören. Dabei ist wesentlich, daß die symmetrischen Grundmengen nur Summen- und Durchschnitts-, keine Differenzbildung verlangen (\Go{de-K1-6}{§ 6}).

Die Mengen \(S\) oder \(K\) müssen dem kleinsten Körper \(\mathfrak{K}\) angehören; wir zeigen jetzt, daß sie selbst schon einen Körper bilden. Die Summe zweier \(S\) ist ein \(S\); das folgt aus dem assoziativen Gesetz. Ferner ist aber die Differenz \(K-K_1\) zweier \(K\) wieder ein \(K\). Setzen wir nämlich
\[\begin{aligned} K&=A_1-(A_2-A_3+\ldots\mp A_n)=A_1-K_2, \\ K_2&=A_2-A_3+\ldots\mp A_n, \end{aligned}\]
so ist
\[K-K_1=(A_1-K_2)-K_1=A_1-(K_1+K_2)=A_1-K_3,\]
da wir ja schon wissen, daß die Summe zweier \(K\) ein \(K\) ist. Hierbei ist
\[K_3=B_2-B_3+\ldots\mp B_p,\]
wo \(B_2\supseteqq B_3\supseteqq\ldots\supseteqq B_p\) und diese Mengen zu \(\mathfrak{R}\) gehören. Außerdem können wir \(B_2\subseteqq A_1\) annehmen, indem wir andernfalls \(K_3\) durch
\[K_3=\gD(K_3,A_1)=\gD(B_2,A_1)-\gD(B_3,A_1)+\ldots\mp\gD(B_p,A_1)\]
ersetzen, und erhalten demnach \(K-K_1\) wieder als spezielle Differenzenkette
\[K-K_1=A_1-B_2+B_3-\ldots\pm B_p.\]
Die Mengen \(S\) oder \(K\) bilden also einen Körper und folglich den kleinsten Körper \(\mathfrak{R}_\varkappa\).

\UnitStart{K1-8}{2}{§ 8. Folgen}{0}
\NFolio{17}\SecTitle{§ 8. Folgen.}
Ein System von Dingen
\[a_1,a_2,a_3,\ldots,a_n,\ldots,\tag{1}\]
worin also jeder natürlichen Zahl \(1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 n,\penalty300 \ldots\) ein Ding entspricht, heißt eine \emph{Folge}. Die Elemente \(a_n\) der Folge brauchen nicht sämtlich verschieden zu sein. Eine Folge ist also keine Menge; sie bestimmt allerdings eine Menge, nämlich die Menge der verschiedenen in ihr auftretenden Elemente, aber diese Elemente treten in der Folge eventuell mehrfach, vielleicht unendlich oft, und überdies in einer bestimmten Anordnung auf. Eine Folge ist eine \emph{Zuordnung} von Elementen einer Menge zu den natürlichen Zahlen, eine in der Menge der natürlichen Zahlen definierte \emph{Funktion} (vgl. \Go{de-K2}{Kap. II}).

Die Zahl \(n\) heißt der Index oder die Nummer des Elements \(a_n\).

Aus einer Folge erhalten wir durch Permutation andere Folgen mit denselben Elementen in derselben Häufigkeit. Ist nämlich
\[m_1,m_2,m_3,\ldots,m_n,\ldots\]
eine Folge natürlicher Zahlen, worin jede natürliche Zahl genau einmal auftritt, so ist
\[a_{m_1},a_{m_2},a_{m_3},\ldots,a_{m_n},\ldots\]
eine \emph{Permutation} der Folge (1). Lassen wir z. B. jede ungerade Zahl mit der folgenden geraden ihren Platz tauschen, so entsteht die permutierte Folge
\[a_2,a_1,a_4,a_3,\ldots,a_{2n},a_{2n-1},a_{2n+2},a_{2n+1},\ldots\]

Ist
\[p_1,p_2,\ldots,p_n,\ldots\]
eine Folge wachsender natürlicher Zahlen \((p_1<p_2<\ldots)\), so nennen wir die Folge
\[a_{p_1},a_{p_2},\ldots,a_{p_n},\ldots\]
eine \emph{Teilfolge} der Folge (1). Eine Teilfolge der speziellen Gestalt
\[a_p,a_{p+1},a_{p+2},\ldots,\]
worin also die Indices alle natürlichen Zahlen von einer gewissen Zahl \(p\) an sind, heiße ein \emph{Rest} der Folge (1). Z. B. ist
\[a_2,a_4,a_6,\ldots,a_{2n},\ldots\]
oder
\[a_1,a_4,a_9,\ldots,a_{nn},\ldots\]
eine Teilfolge,
\[a_7,a_8,a_9,\ldots,a_{n+6},\ldots\]
ein Rest der Folge (1).

Wenn die Elemente einer Teilfolge von (1) eine gewisse Eigenschaft haben, so sagen wir: \emph{unendlich viele} \(a_n\) haben diese Eigenschaft, oder \(a_n\) hat diese Eigenschaft \emph{unendlich oft}. Wenn die Elemente eines Restes von (1) eine gewisse Eigenschaft haben, so \NFolio{18}sagen wir: \emph{fast alle} \(a_n\) haben diese Eigenschaft, oder \(a_n\) hat \emph{schließlich} diese Eigenschaft.

Z. B. ist in der Folge
\[1,1,2,\frac{1}{2},3,\frac{1}{3},\ldots,n,\frac{1}{n},\ldots\]
unendlich oft \(a_n<\frac{1}{100}\), in der Folge
\[1,\frac{1}{2},\frac{1}{3},\ldots,\frac{1}{n},\ldots\]
ist schließlich \(a_n<\frac{1}{100}\).

Eine Folge \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n,\penalty300 \ldots\) und eine zweite Folge \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n,\penalty300 \ldots\) können wir zu einer einzigen Gesamtfolge vereinigen, z. B. so:
\[a_1,b_1,a_2,b_2,\ldots,a_n,b_n,\ldots\]

Dasselbe gilt offenbar, wenn an Stelle der einen Folge ein endliches System tritt. Ebenso können drei, vier und beliebig viele Folgen zu einer einzigen Folge vereinigt werden. Ja sogar eine \emph{Folge} von \emph{Folgen} kann zu einer einzigen Folge vereinigt werden. Man denke sich nämlich diese Folgen zunächst untereinander geschrieben:
\[\begin{gathered} a_1,a_2\ a_3,a_4,\ldots \\ b_1,b_2,b_3,b_4,\ldots \\ c_1,c_2,c_3,c_4,\ldots \\ d_1,d_2,d_3,d_4,\ldots \\ \ldots \end{gathered}\text{\Sic{h03}}\]
und lese dieses Tableau \emph{diagonal} vom oberen zum linken Rande:
\[a_1; \quad a_2,b_1; \quad a_3,b_2,c_1; \quad a_4,b_3,c_2,d_1;\ldots\]
(hier sind diese Diagonalen durch Semikolons getrennt), womit man eine Gesamtfolge erhält, in der jedes Element der einzelnen Folgen genau einmal auftritt. Man schreibt eine solche Folge von Folgen oder Doppelfolge häufig mit Doppelindices:
\[\begin{gathered} a_{11},a_{12},a_{13},a_{14},\ldots \\ a_{21},a_{22},a_{23},a_{24},\ldots \\ a_{31},a_{32},a_{33},a_{34},\ldots \\ a_{41},a_{42},a_{43},a_{44},\ldots \\ \ldots \end{gathered}\]
und die diagonale Anordnung zu einer einzigen Folge
\[a_{11}; \quad a_{12},a_{21}; \quad a_{13},a_{22},a_{31}; \quad a_{14},a_{23},a_{32},a_{41};\ldots\]
besteht dann darin, daß man die \(a_{mn}\) in erster Linie nach der Summe der Indices \(m+n\), in zweiter Linie nach dem ersten Index \(m\) ordnet; d. h. \(a_{mn}\) steht vor \(a_{pq}\), falls \(m+n<p+q\) oder falls \(m+n=p+q\), \(m<p\). Es ist klar, daß man eine Folge von Doppelfolgen \NFolio{19}oder eine dreifache Folge, deren Elemente mit drei Indices numeriert sind, und ebenso eine Folge von höherer Vielfachheit in gleicher Weise zu einer einfachen Folge anordnen kann.

\UnitStart{K1-9}{2}{§ 9. Folgen von Mengen}{0}
\SecTitle{§ 9. Folgen von Mengen.}
Wenn die Elemente einer Folge
\[X_1,X_2,\ldots,X_i,\ldots\tag{1}\]
Mengen sind, so lassen sich auf eine solche Folge von Mengen die Verknüpfungen übertragen, die wir für ein endliches System von Mengen entwickelt haben. Die Summe
\[\gS_i X_i=\gS(X_1,X_2,\ldots) \quad (i=1,2,\ldots)\]
ist die Menge der Elemente, die in mindestens einem \(X_i\) vorkommen, der Durchschnitt
\[\gD_i X_i=\gD(X_1,X_2,\ldots)\]
die Menge der Elemente, die zugleich in allen \(X_i\) vorkommen. Wenn die \(X_i\) paarweise fremd sind, schreiben wir die Summe auch in der Gestalt
\[\sum_i X_i=X_1+X_2+\ldots\]

Das assoziative Gesetz besagt, daß
\[\begin{gathered} \gS[\gS_i X_i,\gS_i Y_i,\ldots]=\gS_i U_i, \\ \gD[\gD_i X_i,\gD_i Y_i,\ldots]=\gD_i U_i, \end{gathered}\]
wenn \(U_1\), \(U_2, \ldots\) eine Gesamtfolge ist, die aus den Folgen \(X_1\), \(X_2, \ldots\); \(Y_1\), \(Y_2, \ldots\); \(\ldots\) nach Anleitung des \Go{de-K1-8}{§ 8} hergestellt wird; diese Folgen können selbst ein endliches System oder eine Folge bilden, auch können statt ihrer endliche Systeme zugelassen werden. Wenn es sich nur um endliche Systeme in endlicher Anzahl handelt, so ist das Gesamtsystem \(U_1\), \(U_2, \ldots\) auch nur endlich, und wir kommen auf den früheren Fall (\Go{de-K1-3}{§ 3}) zurück. Von dem distributiven Gesetz begnügen wir uns, einen speziellen Fall anzuführen:
\[\begin{aligned} \gD[\gS_i X_i,\gS_k Y_k]&=\gS_{ik}\gD(X_i,Y_k) \\ &=\gS[\gD(X_1,Y_1),\gD(X_1,Y_2),\gD(X_2,Y_1),\ldots] \end{aligned}\]
nebst der entsprechenden Formel, die durch Vertauschung von \(\gS\) mit \(\gD\) entsteht. Der Durchschnitt aus zwei Summen von Folgen ist also wieder als eine solche Summe darstellbar, da die Doppelfolge der Durchschnitte \(\gD(X_i,Y_k)\) sich zu einer einfachen Folge anordnen läßt. Ebenso verhält es sich mit dem Durchschnitt aus drei oder einer endlichen Anzahl solcher Summen; nicht hingegen, wenn \NFolio{20}es sich um eine Folge dieser Summen handelt. In diesem Fall würde das distributive Gesetz die Form annehmen
\[\gD[\gS_i X_i,\gS_k Y_k,\gS_l Z_l,\ldots]=\gS_{ikl\ldots}\gD(X_i,Y_k,Z_l,\ldots),\]
wobei rechterhand aber die Summe über alle \emph{Folgen} natürlicher Zahlen \(i\), \(k\), \(l, \ldots\) zu erstrecken ist; die Menge dieser Folgen aber läßt sich nicht zu einer einfachen Folge anordnen (\Go{de-K3-5}{Kap. III, § 5}). Die zweite Formel des distributiven Gesetzes entspringt auch in diesem Falle aus der ersten durch Dualität (Vertauschung von \(\gS\) und \(\gD\)).

Summe und Durchschnitt genügen außerdem dem kommutativen Gesetz, d. h. bleiben bei Permutation der Folge ungeändert, oder sind \emph{symmetrische} Funktionen der Mengen \(X_i\). Neben ihnen wären wiederum andere Mengen dieser Art und insbesondere die \emph{symmetrischen Grundmengen} der Folge zu betrachten. Nehmen wir eine die sämtlichen Mengen \(X_i\) enthaltende Menge \(M\) zu Hülfe; \(\bar{X}_i\) sei das Komplement von \(X_i\) in \(M\). Für \(p=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) sei dann \(U_p\) die Menge der Elemente von \(M\), die genau in \(p\) Mengen \(X\) (also in unendlich vielen Komplementen \(\bar{X}\)) vorkommen; \(V_p\) die Menge der Elemente von \(M\), die genau in \(p\) Komplementen \(\bar{X}\) (also in unendlich vielen Mengen \(X\)) vorkommen, und \(W\) die Menge der Elemente, die in unendlich vielen Mengen \(X\) und in unendlich vielen Komplementen \(\bar{X}\) vorkommen. Es ist dann
\[M=U_0+U_1+U_2+\ldots+W+V_0+V_1+V_2+\ldots.\]
Weiter ist
\[A_p=U_p+U_{p+1}+\ldots+W+V_0+V_1+V_2+\ldots\]
die Menge der Elemente von \(M\), die in mindestens \(p\) Mengen \(X\) vorkommen;
\[A_\infty=W+V_0+V_1+V_2+\ldots\]
die Menge derer, die in unendlich vielen \(X\) vorkommen;
\[B_\infty=V_0+V_1+V_2+\ldots\]
die Menge derer, die in fast allen \(X\) (\Go{de-K1-8}{§ 8}) vorkommen, und endlich
\[B_p=V_0+V_1+\ldots+V_{p-1} \quad (B_0=0)\]
die Menge derer, die in fast allen \(X\) bis auf höchstens \(p-1\) Ausnahmen vorkommen. Die Mengen \(A_1\), \(A_2, \ldots, A_\infty\), \(B_1\), \(B_2, \ldots, B_\infty\), die von der Wahl der Menge \(M\) übrigens unabhängig sind (während \(A_0=M\)), wollen wir die symmetrischen Grundmengen der \(X\) nennen und in der Reihenfolge
\[A_1,A_2,\ldots,A_\infty,B_\infty,\ldots,B_2,B_1\]
geschrieben denken, in der jede alle folgenden als Teilmengen enthält; \(A_1\) ist die Summe, \(B_1\) der Durchschnitt aller \(X\). Man erkennt sofort, daß
\[\bar{B}_1,\bar{B}_2\ldots,\bar{B}_\infty,\bar{A}_\infty,\ldots,\bar{A}_2,\bar{A}_1\text{\Sic{h04}}\]
die symmetrischen Grundmengen der Komplemente \(\bar{X}\) sind.

\NFolio{21}Auch hier lassen sich die symmetrischen Grundmengen durch bloße Summen- und Durchschnittsbildung aus den \(X\) darstellen. Setzt man wieder für \emph{verschiedene} natürliche Zahlen \(i\), \(k\), \(l, \ldots\)
\[\begin{gathered} D_i=X_i, \quad D_{ik}=\gD(X_i,X_k), \quad D_{ikl}=\gD(X_i,X_k,X_l),\ldots \\ S_i=X_i, \quad S_{ik}=\gS(X_i,X_k), \quad S_{ikl}=\gS(X_i,X_k,X_l),\ldots \end{gathered}\]
so ergibt sich unmittelbar aus der Definition, analog zu \Go{de-K1-6}{§ 6}, (2)
\[\begin{aligned} A_1&=\gS_i D_i=\gS(D_1,D_2,D_3,\ldots) \\ A_2&=\gS_{ik} D_{ik}=\gS(D_{12},D_{13},D_{23},\ldots) \\ A_3&=\gS_{ikl} D_{ikl}=\gS(D_{123},D_{124},\ldots) \\ &\ldots \end{aligned}\]
Wendet man diese Darstellung auf die \(\bar{B}_p\) als symmetrische Grundmengen der \(\bar{X}_i\) an und nimmt davon die Komplemente, so folgt
\[\begin{aligned} B_1&=\gD_i S_i=\gD(S_1,S_2,S_3,\ldots) \\ B_2&=\gD_{ik} S_{ik}=\gD(S_{12},S_{13},S_{23},\ldots) \\ B_3&=\gD_{ikl} S_{ikl}=\gD(S_{123},S_{124},\ldots) \\ &\ldots \end{aligned}\]

Es bleiben noch die beiden Mengen \(A_\infty\), \(B_\infty\) darzustellen, die gerade die wichtigsten sind. \(A_\infty\) war die Menge der Elemente, die \emph{unendlich vielen} \(X\) angehören, \(B_\infty\) die Menge derer, die \emph{fast allen} \(X\) (allen bis auf höchstens endlich viele Ausnahmen) angehören. Nach dem Vorbilde der Analysis (vgl. dazu \Go{de-K1-11}{§ 11}) erscheint es nicht unzweckmäßig, \(A_\infty\) als den \emph{oberen Limes} (limes superior), \(B_\infty\) als den \emph{unteren Limes} (limes inferior) und im Falle der Gleichheit beide als den \emph{Limes} der Mengenfolge zu bezeichnen.\Fn{Diese Limesbegriffe beruhen nur auf der Zugehörigkeit von Elementen zu Mengen; wir werden später andere kennen lernen, die auf gegenseitiger Lage der Elemente beruhen.} Wir schreiben
\[\begin{aligned} A_\infty&=\Limsup_i X_i, \\ B_\infty&=\Liminf_i X_i \end{aligned}\]
und im Falle der Gleichheit beider Mengen (im allgemeinen ist \(A_\infty\supseteqq B_\infty\))
\[A_\infty=B_\infty=\Lim_i X_i;\]
im letzteren Falle heiße die Mengenfolge \emph{konvergent}.\Fn{Der Index \(i\) unter dem Limeszeichen kann gelegentlich wegbleiben.}

\NFolio{22}Zunächst würde sich \(A_\infty\) definitionsgemäß als Summe aller Durchschnitte aus unendlich vielen \(X_i\), \(B_\infty\) dualistisch als Durchschnitt aller Summen aus unendlich vielen \(X_i\) darstellen; auf diese Formeln wollen wir verzichten, da es sich in beiden um ein System von Mengen handelt, das keine Folge bildet. Andererseits ist \(B_\infty\) definitionsgemäß die Summe aller Durchschnitte aus fast allen \(X_i\), \(A_\infty\) dualistisch der Durchschnitt aller Summen aus fast allen \(X_i\); diese Formeln bevorzugen wir und können dabei noch die Vereinfachung hinzufügen, nur \emph{Restfolgen} von (1) in Betracht zu ziehen. Setzt man nämlich
\[\begin{aligned} \Sigma_i&=\gS(X_i,X_{i+1},X_{i+2},\ldots), \\ \Delta_i&=\gD(X_i,X_{i+1},X_{i+2},\ldots), \end{aligned}\]
so ist
\[\begin{aligned} A_\infty&=\gD_i \Sigma_i=\gD(\Sigma_1,\Sigma_2,\Sigma_3,\ldots), \\ B_\infty&=\gS_i \Delta_i=\gS(\Delta_1,\Delta_2,\Delta_3,\ldots). \end{aligned}\]
In der Tat: ein Element, das fast allen \(X_i\) angehört, gehört für ein gewisses \(i\) zu \(\Delta_i\), also zu \(\gS_i \Delta_i\); und ein Element von \(\gS_i \Delta_i\) gehört zu einem \(\Delta_i\), also zu fast allen \(X_i\). Damit ist die Formel für \(B_\infty\) bewiesen, aus der die andere dualistisch folgt.

Wie aus der Definition folgt, bleiben die beiden Mengen \(\Limsup X_i\), \(\Liminf X_i\) bei Permutation der \(X_i\), außerdem aber auch dann noch unverändert, wenn man eine endliche Anzahl von Mengen hinzufügt, wegläßt oder durch andere Mengen ersetzt.

Ist ferner \(Y_1\), \(Y_2, \ldots\) eine Teilfolge von \(X_1\), \(X_2, \ldots\), so ergibt sich
\[\Limsup X_i\supseteqq\Limsup Y_i\supseteqq\Liminf Y_i\supseteqq\Liminf X_i.\]
Denn ein Element, das unendlich vielen \(Y_i\) angehört, gehört auch unendlich vielen \(X_i\) an, und ein Element, das fast allen \(X_i\) angehört, gehört auch fast allen \(Y_i\) an. Wenn insbesondere \(\Lim X_i\) existiert, also die beiden äußeren Mengen der letzten Formel übereinstimmen, so tun es auch die inneren, also existiert auch \(\Lim Y_i\) und zwar \(=\Lim X_i\). Jede Teilfolge einer konvergenten Mengenfolge ist wieder konvergent und hat denselben Limes.

Wir geben einige Beispiele von konvergenten Folgen. Wenn die \(X_i\) eine aufsteigende Folge bilden, d. h.
\[X_1\subseteqq X_2\subseteqq\ldots,\]
so ist
\[\Delta_i=X_i, \quad \Sigma_i\subseteqq\Sigma_{i+1},\]
andererseits allgemein \(\Sigma_i\supseteqq\Sigma_{i+1}\), also \(\Sigma_i=\Sigma_{i+1}=\Sigma_1\). Also ist
\[\begin{gathered} A_\infty=\Sigma_1=\gS(X_1,X_2,\ldots)=B_\infty, \\ \Lim X_i=\gS(X_1,X_2,\ldots). \end{gathered}\] \NFolio{23}Bilden die \(X_i\) eine absteigende Folge \((X_1\supseteqq X_2\supseteqq\ldots)\), so findet man ähnlich
\[\Lim X_i=\gD(X_1,X_2,\ldots).\]
Sind die \(X_i\) paarweise fremd, so ist \(\Lim X_i=0\).

\UnitStart{K1-10}{2}{§ 10. σ-Systeme und δ-Systeme}{0}
\SecTitle{§ 10. \(\sigma\)-Systeme und \(\delta\)-Systeme.}
Wir nannten (\Go{de-K1-7}{§ 7}) ein System von Mengen einen Ring, wenn die Summe und der Durchschnitt zweier (also auch endlich vieler) Mengen des Systems wieder dem System angehört. Wir stellen jetzt die gleiche Forderung für eine \emph{Folge} von Mengen des Systems; aber hier ist es zweckmäßig, sie in zwei einzelne Forderungen für Summe und Durchschnitt zu trennen.

\emph{Ein System von Mengen heiße ein \(\sigma\)-System, wenn die Summe jeder Folge von Mengen des Systems wieder dem System angehört; ein \(\delta\)-System, wenn der Durchschnitt jeder Folge von Mengen des Systems wieder dem System angehört.}

In einem \(\sigma\)-System gehört auch die Summe zweier oder endlich vieler Mengen des Systems dem System an, da man ja
\[\gS(A,B)=\gS(A,B,A,B,A,B,\ldots)\]
schreiben kann; ebenso in einem \(\delta\)-System der Durchschnitt.

Ein Ring oder Körper, der zugleich ein \(\sigma\)-System ist, heiße ein \(\sigma\)-Ring oder \(\sigma\)-Körper, und entsprechend.

Wie in \Go{de-K1-7}{§ 7} überzeugt man sich, daß es zu einem gegebenen Mengensystem \(\mathfrak{M}\) ein kleinstes \(\sigma\)-System resp. \(\delta\)-System gibt, in dem \(\mathfrak{M}\) enthalten ist; wir nennen es \(\mathfrak{M}_\sigma\) resp. \(\mathfrak{M}_\delta\).

Das System \(\mathfrak{M}_\sigma\) wird von den Mengen
\[M_\sigma=\gS_i M_i=\gS(M_1,M_2,\ldots)\]
gebildet, wo die \(M_i\) Mengen des Systems \(\mathfrak{M}\) sind. In der Tat müssen diese Mengen jedem \(\sigma\)-System über \(\mathfrak{M}\) angehören; andererseits bilden sie schon selbst ein \(\sigma\)-System, da nach dem assoziativen Gesetz die Summe einer Folge von Mengen \(M_\sigma\) die Summe einer Doppelfolge von Mengen \(M\), also wieder ein \(M_\sigma\) ist.

Das System \(\mathfrak{M}_\delta\) besteht ebenso aus den Durchschnitten
\[M_\delta=\gD_i M_i=\gD(M_1,M_2,\ldots)\]
aus Folgen von Mengen des Systems \(\mathfrak{M}\).

\emph{Ist \(\mathfrak{R}\) ein Ring, so ist \(\mathfrak{R}_\sigma\) ebenfalls ein Ring} (also ein \(\sigma\)-Ring). Da wir bereits wissen, daß die Summe zweier Mengen aus \(\mathfrak{R}_\sigma\) wieder zu \(\mathfrak{R}_\sigma\) gehört, so ist nur zu zeigen, daß für den Durchschnitt dasselbe gilt. Sind
\[A=\gS_i A_i, \quad B=\gS_k B_k\] \NFolio{24}zwei Mengen aus \(\mathfrak{R}_\sigma\), so ist nach dem distributiven Gesetz
\[\gD(A,B)=\gS_{ik}\gD(A_i,B_k)\]
wieder eine Menge aus \(\mathfrak{R}_\sigma\), da die Durchschnitte \(\gD(A_i,B_k)\) dem Ringe \(\mathfrak{R}\) angehören und eine Doppelfolge bilden.

Die Mengen von \(\mathfrak{R}_\sigma\) können, einfacher als im allgemeinen Falle, als Summen \emph{aufsteigender} Folgen von Mengen aus \(\mathfrak{R}\) dargestellt werden. Denn statt \(\gS_i A_i\) kann man \(\gS_i B_i\) schreiben, wo
\[B_i=\gS(A_1,A_2,\ldots,A_i)\]
wieder dem Ringe \(\mathfrak{R}\) angehört und \(B_1\subseteqq B_2\subseteqq B_3\subseteqq\ldots\) ist.

Ebenso ist \(\mathfrak{R}_\delta\) ein \(\delta\)-Ring und seine Mengen sind die Durchschnitte absteigender Folgen von Mengen aus \(\mathfrak{R}\).

Dagegen braucht, wenn \(\mathfrak{K}\) ein Körper ist, \(\mathfrak{K}_\sigma\) und \(\mathfrak{K}_\delta\) kein Körper zu sein; in der Theorie der Punktmengen werden uns Beispiele dafür begegnen.

\emph{Ein \(\sigma\)-Körper ist zugleich ein \(\delta\)-Körper, aber nicht umgekehrt.}

In der Tat, sei \(\mathfrak{K}\) ein \(\sigma\)-Körper; wir haben zu zeigen, daß der Durchschnitt jeder Folge von Mengen \(B_i\) des Systems \(\mathfrak{K}\) wieder zu \(\mathfrak{K}\) gehört. Es ist erlaubt, diese Folge absteigend anzunehmen \((B_1\supseteqq B_2\supseteqq\ldots)\). Nun sei \(M\) eine zu \(\mathfrak{K}\) gehörige Menge über allen \(B_i\) (z. B. \(B_1\) selbst). Setzen wir
\[M=A_i+B_i,\]
so ist (\Go{de-K1-4}{§ 4})
\[\begin{gathered} M=A+B, \\ A=\gS(A_1,A_2,\ldots), \quad B=\gD(B_1,B_2,\ldots). \end{gathered}\]
Auf Grund der Körpereigenschaft gehören nebst den \(B_i\) auch die \(A_i\) unserem System an, auf Grund der \(\sigma\)-Eigenschaft auch \(A\) und auf Grund der Körpereigenschaft wieder \(B\).

Daß ein \(\delta\)-Körper nicht notwendig ein \(\sigma\)-Körper zu sein braucht, zeigt das Beispiel aller beschränkten Mengen des Raumes. Der obige Beweis kann in umgekehrter Richtung versagen, weil es zwar zu jeder absteigenden, nicht aber zu jeder aufsteigenden Folge von Mengen eines Systems eine sie alle enthaltende Menge \(M\) des Systems geben muß.\Fn{Die Körpereigenschaft ist dem Prinzip der Dualität gegenüber nicht invariant, da der in ihre Definition eingehende Begriff der Differenz die Summe vor dem Durchschnitt bevorzugt. Die Komplemente der Mengen eines Körpers bilden im allgemeinen keinen Körper.} Wenn aber ein \(\delta\)-Körper über jeder aufsteigenden Folge von Mengen eine sie alle umfassende Menge, z. B. wenn er eine größte Menge enthält, so ist er auch ein \(\sigma\)-Körper.

\NFolio{25}Wir haben in diesem Paragraphen \(\sigma\)-Systeme und \(\delta\)-Systeme, in \Go{de-K1-7}{§ 7} Ringe (\(\varrho\)-Systeme) und Körper (\(\varkappa\)-Systeme) erklärt; ein System kann nun mehrere dieser Eigenschaften zugleich haben. Wenn ein System z. B. gleichzeitig \(\sigma\)-System und \(\delta\)-System ist, so möge es ein \((\sigma\delta)\)-System oder \((\delta\sigma)\)-System genannt werden. Ein \((\varrho\sigma)\)-System ist ein \(\sigma\)-Ring, ein \((\varkappa\sigma)\)-System ein \(\sigma\)-Körper. Eine einfache explizite Darstellung der Mengen solcher Systeme, wie wir sie für Ringe, Körper, \(\sigma\)-Systeme und \(\delta\)-Systeme angaben, scheint beim Zusammentreffen zweier von den Eigenschaften \(\varkappa\), \(\sigma\), \(\delta\) nicht vorhanden zu sein. Betrachten wir z. B. das kleinste \((\sigma\delta)\)-System über einem gegebenen System \(\mathfrak{M}\). In dieses System, das wir \(\mathfrak{M}_{(\sigma\delta)}=\mathfrak{M}_{(\delta\sigma)}\) nennen wollen, sind folgende Mengen aufzunehmen: die Mengen \(M_\sigma\), Summen aus Folgen von Mengen \(M\) (des Systems \(\mathfrak{M}\)); die Mengen \(M_{\sigma\delta}\), Durchschnitte aus Folgen von Mengen \(M_\sigma\); die Mengen \(M_{\sigma\delta\sigma}\), Summen aus Folgen von Mengen \(M_{\sigma\delta}\) usw. Diese Mengen bilden der Reihe nach das kleinste \(\sigma\)-System \(\mathfrak{M}_\sigma\) über \(\mathfrak{M}\), das kleinste \(\delta\)-System \(\mathfrak{M}_{\sigma\delta}\) über \(\mathfrak{M}_\sigma\), das kleinste \(\sigma\)-System \(\mathfrak{M}_{\sigma\delta\sigma}\) über \(\mathfrak{M}_{\sigma\delta}\) usw. Aber der Prozeß ist damit nicht beendigt: das ganze System
\[\mathfrak{N}=\gS(\mathfrak{M},\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta},\mathfrak{M}_{\sigma\delta\sigma},\ldots)\]
ist in dem gesuchten System enthalten, weiter aber wieder \(\mathfrak{N}_\sigma\), \(\mathfrak{N}_{\sigma\delta}\), \(\mathfrak{N}_{\sigma\delta\sigma}, \ldots\), die Summe \(\mathfrak{P}\) aller dieser Systeme, sodann \(\mathfrak{P}_\sigma\), \(\mathfrak{P}_{\sigma\delta}\), \(\mathfrak{P}_{\sigma\delta\sigma}, \ldots\), deren Summe \(\mathfrak{Q}\), schließlich die Summe
\[\gS(\mathfrak{M},\mathfrak{N},\mathfrak{P},\mathfrak{Q},\ldots),\]
darüber abermals das kleinste \(\sigma\)-System usw. Wir erhalten damit nach einem Bildungsgesetz, das wir später als das der \emph{wohlgeordneten Mengen} kennen lernen werden, eine Menge von Systemen, die im allgemeinen keine Folge bilden, und deren Gesamtsumme erst das uns vorschwebende System \(\mathfrak{M}_{(\sigma\delta)}\) ergeben würde.

Wie aus \Go{de-K1-9}{§ 9} hervorgeht, ist der \emph{obere Limes} einer Folge von Mengen \(M\) eine Menge \(M_{\sigma\delta}\), der \emph{untere} eine Menge \(M_{\delta\sigma}\).

\UnitStart{K1-11}{2}{§ 11. Folgen reeller Zahlen und Funktionen}{0}
\SecTitle{§ 11. Folgen reeller Zahlen und Funktionen.}
Jede reelle Zahl \(x\) bestimmt die beiden Mengen:\Fn{Die deutschen Buchstaben bedeuten im folgenden Mengen, nicht Mengensysteme.}
\[\begin{aligned} X&=\text{ Menge der reellen Zahlen }<x, \\ \mathfrak{X}&=\text{ Menge der reellen Zahlen }\leqq x. \end{aligned}\]
Wenn die Menge \(W\) der reellen Zahlen in zwei (nichtverschwindende) Teilmengen derart zerlegt ist \((W=U+V)\), daß jede Zahl von \(U\) kleiner als jede Zahl von \(V\) ist, so hat bekanntlich entweder die Menge \(U\) eine größte oder die Menge \(V\) eine kleinste Zahl \(x\); \(U\) ist \NFolio{26}also entweder ein \(\mathfrak{X}\) oder ein \(X\). Diese Eigenschaft, eine Folge der Einführung der irrationalen Zahlen, wird als \emph{Stetigkeit} (im \Name{Dedekind}schen Sinne) der Menge \(W\) bezeichnet; wir werden in der Theorie der geordneten Mengen darauf zurückzukommen haben.

Die Summe beliebig vieler \(U\) ist ein \(U\) oder die ganze Zahlenmenge \(W\), der Durchschnitt beliebig vieler \(U\) ist ein \(U\) oder Null. Die Summe beliebig vieler \(X\) ist ein \(X\) oder \(W\), der Durchschnitt endlich vieler \(X\) ist ein \(X\); der Durchschnitt beliebig vieler \(\mathfrak{X}\) ist ein \(\mathfrak{X}\) oder Null, die Summe endlich vieler \(\mathfrak{X}\) ist ein \(\mathfrak{X}\).

Von den Zahlen \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) sei \(y=\min x_i\) die kleinste, \(z=\max x_i\) die größte. Für die zugehörigen Mengen gilt dann offenbar
\[\begin{gathered} Y=\gD X_i, \quad \mathfrak{Y}=\gD\mathfrak{X}_i, \\ Z=\gS X_i, \quad \mathfrak{Z}=\gS\mathfrak{X}_i. \end{gathered}\]
Betrachten wir sodann eine \emph{Zahlenfolge} \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_i,\penalty300 \ldots\) Wenn sie \emph{nach unten beschränkt} ist, d. h., wenn es Zahlen \(u\) gibt, die kein \(x_i\) übertreffen (\(u\leqq x_i\) für jedes \(i\)), so verschwindet \(\gD\mathfrak{X}_i\) nicht und es gibt eine Zahl \(y_1\), die größte dieser Zahlen \(u\), für welche
\[\mathfrak{Y}_1=\gD\mathfrak{X}_i.\]
Diese Zahl \(y_1\), die zu einer Zahlenfolge in derselben Beziehung steht wie das Minimum zu endlich vielen Zahlen, heißt die \emph{untere Schranke}\Fn{Die Bezeichnungsweise ist die von M. \Name{Pasch}; vgl. auch \Go{de-K7-9}{Kap. VII, § 9}.} der Zahlenfolge \(x_1,x_2,\ldots\) Überdies ist
\[Y_1\subseteqq\gD X_i\subseteqq\gD\mathfrak{X}_i=\mathfrak{Y}_1,\]
der Durchschnitt der Mengen \(X_i\) kann \(Y_1\) oder \(\mathfrak{Y}_1\) sein.

Entsprechend ist für eine nach oben beschränkte Zahlenfolge die obere Schranke \(z_1\) durch
\[Z_1=\gS X_i\subseteqq\gS\mathfrak{X}_i\subseteqq\mathfrak{Z}_1\]
definiert.

Für eine nach unten beschränkte Zahlenfolge sei \(y_i\) die untere Schranke der Restfolge \(x_i,\penalty300 x_{i+1},\penalty300 x_{i+2},\penalty300 \ldots\) Wenn die \(y_i\) eine nach oben beschränkte Folge bilden, so sei \(y\) ihre obere Schranke; \(y\) heißt die \emph{untere Grenze} der Zahlenfolge \(x_1,x_2,\ldots\) und man schreibt
\[y=\liminf x_i.\]
Auf Grund der Formeln für die Schranken hat man
\[\begin{aligned} &Y_i\subseteqq\gD(X_i,X_{i+1},\ldots)\subseteqq\gD(\mathfrak{X}_i,\mathfrak{X}_{i+1},\ldots)=\mathfrak{Y}_i, \\ &Y=\gS Y_i\subseteqq\gS\mathfrak{Y}_i\subseteqq\mathfrak{Y}, \end{aligned}\]
also
\[Y\subseteqq\gS_i\gD(X_i,X_{i+1},\ldots)\subseteqq\gS_i\gD(\mathfrak{X}_i,\mathfrak{X}_{i+1},\ldots)\subseteqq\mathfrak{Y}\]
oder
\[Y\subseteqq\Liminf X_i\subseteqq\Liminf\mathfrak{X}_i\subseteqq\mathfrak{Y}.\] \NFolio{27}Der untere Limes der Mengenfolge \(X_i\) oder \(\mathfrak{X}_i\) bestimmt also die Zahl \(y=\liminf x_i\) in der Weise, daß er mit einer der beiden Mengen \(Y\) oder \(\mathfrak{Y}\) identisch ist.

In gleicher Weise wird für
\[\begin{gathered} z=\limsup x_i: \\ Z\subseteqq\Limsup X_i\subseteqq\Limsup\mathfrak{X}_i\subseteqq\mathfrak{Z}. \end{gathered}\]
Dieser Zusammenhang rechtfertigt auch die Namen, die wir den betreffenden Mengen gegeben haben.

Ist die Zahlenfolge \emph{beschränkt} (nach unten und nach oben), so existieren beide Zahlen \(y\), \(z\). Wenn beide gleich sind, ist die Zahlenfolge konvergent, \(y=z=\lim x_i\); die Folge der Mengen \(X_i\) oder \(\mathfrak{X}_i\) braucht zwar dann nicht konvergent zu sein, aber ihr oberer und unterer Limes können sich höchstens um das eine Element \(y\) unterscheiden. Dagegen folgt aus der Existenz von \(\Lim X_i\) oder \(\Lim\mathfrak{X}_i\) die Konvergenz der Zahlenfolge.

Betrachten wir nunmehr eine in der beliebigen Menge \(T\) definierte \emph{reelle Funktion}, d. h. jedem Element \(t\) von \(T\) sei eine reelle Zahl \(x=x(t)\) zugeordnet (vgl. \Go{de-K2}{Kap. II}). Eine solche Funktion bestimmt\Fn{Sie bestimmt natürlich auch, für jedes \(t\), die Menge der reellen Zahlen \(<x(t)\) und \(\leqq x(t)\); aber deren Betrachtung würde gegenüber der vorigen durchaus nichts Neues ergeben. Statt also, bei festem \(t\), alle \(u\) zu sammeln, die der Bedingung \(u<x(t)\) oder \(u\leqq x(t)\) genügen, sammeln wir bei festem \(u\) alle \(t\).}, für jede reelle Zahl \(u\), die beiden Mengen:
\[\begin{aligned} X(u)&=\text{ Menge derjenigen Elemente }t,\text{ für die }x(t)>u, \\ \mathfrak{X}(u)&=\text{ Menge derjenigen Elemente }t,\text{ für die }x(t)\geqq u. \end{aligned}\]
Zur Veranschaulichung möge man etwa \(T\) als Menge der reellen Zahlen annehmen und die Funktion \(x=x(t)\) in bekannter Weise mittels rechtwinkliger Koordinaten (\(t\) Abszisse, \(x\) Ordinate) als Punktmenge („Kurve“) in der Ebene repräsentieren. Jeder reellen Zahl \(u\) entspricht eine der Abszissenachse parallele Gerade \(x=u\); die oberhalb dieser Geraden liegenden Punkte der Kurve geben, auf die Abszissenachse projiziert, die Menge \(X(u)\) oder \(\mathfrak{X}(u)\), je nachdem man die Schnittpunkte der Kurve mit der Geraden ausschließt oder mitzählt.

\Figs{\HF{2}}
Das System der Mengen \(X(u)\) und \(\mathfrak{X}(u)\), für jedes \(u\), bestimmt seinerseits die Funktion, denn \(\mathfrak{X}(u)-X(u)\) ist die Menge derjenigen \(t\), für die \(x(t)=u\). Übrigens lassen sich die \(X\) durch die \(\mathfrak{X}\) ausdrücken \NFolio{28}und umgekehrt, so daß schon die Kenntnis des einen von beiden Mengensystemen die Funktion bestimmt.\Fn{Die \(X(u)\) oder \(\mathfrak{X}(u)\) können nicht ganz beliebig angenommen werden; wir laden den Leser ein, die notwendigen und hinreichenden Bedingungen aufzustellen.} Wenn nämlich \(k\) alle natürlichen Zahlen durchläuft, so ist
\[\begin{aligned} X(u)&=\gS_k X\left(u+\frac{1}{k}\right)=\gS_k\mathfrak{X}\left(u+\frac{1}{k}\right), \\ \mathfrak{X}(u)&=\gD_k X\left(u-\frac{1}{k}\right)=\gD_k\mathfrak{X}\left(u-\frac{1}{k}\right). \end{aligned}\]
Jedes \(\mathfrak{X}\) ist also Durchschnitt einer Folge von Mengen \(X\) oder ein \(X_\delta\), jedes \(X\) Summe einer Folge von Mengen \(\mathfrak{X}\) oder ein \(\mathfrak{X}_\sigma\). Die Summe beliebig vieler \(X\) (bei festgehaltener Funktion \(x(t)\)) ist ein \(X\) oder die ganze Menge \(T\), der Durchschnitt endlich vieler \(X\) ist ein \(X\); der Durchschnitt beliebig vieler \(\mathfrak{X}\) ist ein \(\mathfrak{X}\) oder Null, die Summe endlich vieler \(\mathfrak{X}\) ist ein \(\mathfrak{X}\).

Betrachten wir nun mehrere, in derselben Menge \(T\) definierte, reelle Funktionen \(x_i(t)\) und zwar sogleich eine Folge solcher Funktionen, von der wir voraussetzen, daß die Zahlen \(x_i(t)\) für jedes \(t\) eine beschränkte Zahlenfolge bilden. Von dieser Zahlenfolge sei \(y_1(t)\) die untere, \(z_1(t)\) die obere Schranke, ferner
\[y(t)=\liminf x_i(t), \quad z(t)=\limsup x_i(t).\]
Die diesen Funktionen entsprechenden Mengen seien \(Y_1(u)\), \(\mathfrak{Y}_1(u)\) usw. Wiederum ist
\[\begin{gathered} Y_1(u)\subseteqq\gD X_i(u)\subseteqq\gD\mathfrak{X}_i(u)=\mathfrak{Y}_1(u), \\ Z_1(u)=\gS X_i(u)\subseteqq\gS\mathfrak{X}_i(u)\subseteqq\mathfrak{Z}_1(u). \end{gathered}\]
Denn wenn \(y_1(t)>u\), so ist, für alle \(i\), \(x_i(t)>u\) (aber nicht umgekehrt); wenn aber \(y_1(t)\geqq u\), so ist, für alle \(i\), \(x_i(t)\geqq u\) und umgekehrt. Wenn ferner \(z_1(t)>u\), so ist, für mindestens ein \(i\), \(x_i(t)>u\) und umgekehrt; ist hingegen, für mindestens ein \(i\), \(x_i(t)\geqq u\), so ist auch \(z_1(t)\geqq u\) (aber nicht umgekehrt).

Auf Grund dieser Gleichungen\Sic{h05} gelangt man genau wie zuvor zu den folgenden
\[\begin{gathered} Y(u)\subseteqq\Liminf X_i(u)\subseteqq\Liminf\mathfrak{X}_i(u)\subseteqq\mathfrak{Y}(u), \\ Z(u)\subseteqq\Limsup X_i(u)\subseteqq\Limsup\mathfrak{X}_i(u)\subseteqq\mathfrak{Z}(u). \end{gathered}\]
Hiermit sind allerdings die Mengen \(Y(u)\) usw. noch nicht bestimmt. Läßt man aber \(k\) wieder alle natürlichen Zahlen durchlaufen, so ist
\[\begin{aligned} Y(u)&=\gS_k Y\left(u+\frac{1}{k}\right)\subseteqq\gS_k\Liminf_i X_i\left(u+\frac{1}{k}\right) \\ &\subseteqq\gS_k\Liminf_i\mathfrak{X}_i\left(u+\frac{1}{k}\right)\subseteqq\gS_k\mathfrak{Y}\left(u+\frac{1}{k}\right)=Y(u), \end{aligned}\] \NFolio{29}also
\[\begin{aligned} Y(u)&=\gS_k\Liminf_i X_i\left(u+\frac{1}{k}\right)=\gS_k\Liminf_i \mathfrak{X}_i\left(u+\frac{1}{k}\right),\\ \mathfrak{Y}(u)&=\gD_k\Liminf_i X_i\left(u-\frac{1}{k}\right)=\gD_k\Liminf_i \mathfrak{X}_i\left(u-\frac{1}{k}\right),\\ Z(u)&=\gS_k\Limsup_i X_i\left(u+\frac{1}{k}\right)=\gS_k\Limsup_i \mathfrak{X}_i\left(u+\frac{1}{k}\right),\\ \mathfrak{Z}(u)&=\gD_k\Limsup_i X_i\left(u-\frac{1}{k}\right)=\gD_k\Limsup_i \mathfrak{X}_i\left(u-\frac{1}{k}\right). \end{aligned}\]
Um den Aufbau dieser Mengen festzustellen, bezeichnen wir alle \(X_i(u)\) mit \(X\), alle \(\mathfrak{X}_i(u)\) mit \(\mathfrak{X}\) und erinnern uns, daß der obere Limes einer Folge von Mengen \(M\) ein \(M_{\sigma\delta}\), der untere ein \(M_{\delta\sigma}\) ist (\Go{de-K1-10}{§ 10}). Danach sind
\[Y(u),\quad \mathfrak{Y}(u),\quad Z(u),\quad \mathfrak{Z}(u)\]
Mengen der Form
\[X_{\delta\sigma},\quad X_{\delta\sigma\delta},\quad X_{\sigma\delta\sigma},\quad X_{\sigma\delta}\]
oder
\[\mathfrak{X}_{\delta\sigma},\quad \mathfrak{X}_{\delta\sigma\delta},\quad \mathfrak{X}_{\sigma\delta\sigma},\quad \mathfrak{X}_{\sigma\delta}.\]
Wir wollen noch für eine Summe zweier Funktionen
\[x_{12}(t)=x_1(t)+x_2(t)\]
die zugehörigen Mengen ermitteln. Die Ungleichung \(x_{12}(t)>u\) ist, für jedes einzelne \(t\), mit der Existenz zweier rationaler Zahlen \(r_1,r_2\) gleichwertig, die den Bedingungen
\[x_1(t)>r_1,\quad x_2(t)>r_2,\quad r_1+r_2>u\]
genügen (man wähle, wenn \(x_1+x_2>u\), erst \(r_1\) und dann \(r_2\) den Ungleichungen \(x_1>r_1>u-x_2\) und \(x_2>r_2>u-r_1\) entsprechend; wenn umgekehrt zwei solche rationalen Zahlen existieren, so ist \(x_1+x_2>u\)). Demnach ist
\[X_{12}(u)=\gS\gD[X_1(r_1),X_2(r_2)],\]
die Summe über alle rationalen Zahlen \(r_1,r_2\) erstreckt, deren Summe \(>u\); man sieht leicht, daß auch
\[X_{12}(u)=\gS\gD[\mathfrak{X}_1(r_1),\mathfrak{X}_2(r_2)].\]
Die Menge \(\mathfrak{X}_{12}(u)\) erhält man am einfachsten durch Betrachtung ihres Komplements \(T-\mathfrak{X}_{12}(u)\), der Menge derjenigen \(t\), wo \(x_{12}(t)<u\); diese Ungleichung ist mit der Existenz zweier rationaler Zahlen gleichwertig, für die
\[x_1(t)<\varrho_1,\quad x_2(t)<\varrho_2,\quad \varrho_1+\varrho_2<u.\]
Man erhält demgemäß
\[T-\mathfrak{X}_{12}(u)=\gS\gD[T-\mathfrak{X}_1(\varrho_1),T-\mathfrak{X}_2(\varrho_2)]\]
oder
\[\mathfrak{X}_{12}(u)=\gD\gS[\mathfrak{X}_1(\varrho_1),\mathfrak{X}_2(\varrho_2)]\] \NFolio{30}und ebenso
\[\mathfrak{X}_{12}(u)=\gD\gS[X_1(\varrho_1),X_2(\varrho_2)],\]
die Durchschnitte über alle rationalen Zahlen \(\varrho_1\), \(\varrho_2\) mit einer Summe \(<u\) erstreckt.

Wenn wir für den Augenblick die Summe und den Durchschnitt \emph{endlich} vieler Mengen \(M\) mit \(M_s,M_d\) bezeichnen, und wenn wir beachten, daß die genannten rationalen Zahlenpaare in eine Folge angeordnet werden können (\Go{de-K3-5}{Kap. III, § 5}), so ist also \(X_{12}\) ein \(X_{d\sigma}\) oder \(\mathfrak{X}_{d\sigma}\), \(\mathfrak{X}_{12}\) ein \(X_{s\delta}\) oder \(\mathfrak{X}_{s\delta}\).

Wir wollen diese Resultate noch etwas vereinfachen. Sagen wir kurz, eine Funktion \(x(t)\) ist von der Klasse \((M,\mathfrak{M})\), wenn jedes \(X(u)\) ein \(M\) und jedes \(\mathfrak{X}(u)\) ein \(\mathfrak{M}\) ist, wobei \(M\) und \(\mathfrak{M}\), die natürlich Teilmengen von \(T\) bedeuten, gewisse Mengensysteme durchlaufen sollen. Nehmen wir jetzt insbesondere an, \emph{daß die \(M\) einen \(\sigma\)-Ring und die \(\mathfrak{M}\) einen \(\delta\)-Ring bilden.}\Fn{Beispielsweise, unter Bezugnahme auf spätere Betrachtungen (\Go{de-K9}{Kap. IX}): die \(M\) seien mit den Relativgebieten in \(T\), die \(\mathfrak{M}\) mit den in \(T\) abgeschlossenen Mengen identisch; die Funktionen der Klasse \((M,\mathfrak{M})\) sind dann die stetigen Funktionen. Hier ist auch die nachherige Annahme erfüllt, daß die \(M\) und \(\mathfrak{M}\) Komplemente von einander sein sollen.} Suchen wir dann für die bisher abgeleiteten Mengen die einfachste Darstellung: z. B. ist \(Y(u)\) ein \(M_{\delta\sigma}\) oder \(\mathfrak{M}_{\delta\sigma}\), da aber \(\mathfrak{M}_\delta\) ein \(\mathfrak{M}\) ist, auch ein \(\mathfrak{M}_\sigma\); \(X_{12}(u)\) ist ein \(M_{d\sigma}=M_\sigma=M\). Man erkennt auf diese Weise: die Summe zweier Funktionen der Klasse \((M,\mathfrak{M})\) ist von derselben Klasse; der untere Limes \(y(t)\) einer Folge von Funktionen der Klasse \((M,\mathfrak{M})\) ist von der Klasse \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\), der obere Limes \(z(t)\) von der Klasse \((M_{\delta\sigma},M_\delta)\). Die Summe zweier unterer Limites ist wieder von der Klasse \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\), da ja auch die \(\mathfrak{M}_\sigma\) einen \(\sigma\)-Ring, die \(\mathfrak{M}_{\sigma\delta}\) einen \(\delta\)-Ring bilden. Der Limes \(x'(t)\) einer konvergenten Folge von Funktionen \(x(t)\) der Klasse \((M,\mathfrak{M})\) ist, da er sowohl ein \(y(t)\) wie ein \(z(t)\) ist, von der Klasse \((\mathfrak{M}_\sigma,M_\delta)\); der Limes \(x''(t)\) einer konvergenten Folge von Funktionen \(x'(t)\) ist von der Klasse \((M_{\delta\sigma},\mathfrak{M}_{\sigma\delta})\) usw.

Nehmen wir noch weiter an, \emph{daß die \(M\) und \(\mathfrak{M}\) Komplemente voneinander seien} (jedes \(T-M\) ist ein \(\mathfrak{M}\), jedes \(T-\mathfrak{M}\) ein \(M\)). Dann ist \(-x(t)\) von der Klasse \((T-\mathfrak{M},T-M)=(M,\mathfrak{M})\), also von derselben Klasse wie \(x(t)\); auch die Differenz zweier solcher Funktionen \(x(t)\) ist von derselben Klasse. Der negative untere Limes \(-y(t)\) ist von derselben Klasse \((T-\mathfrak{M}_{\sigma\delta},T-\mathfrak{M}_\sigma)=(M_{\delta\sigma},M_\delta)\) wie ein oberer Limes; was auch aus der Formel \(-y(t)=\limsup(-x_i(t))\) hervorgeht. Die Summe zweier Funktionen \(z(t)\), oder die Differenz \(z(t)-y(t)\) ist von derselben Klasse \((M_{\delta\sigma},M_\delta)\); insbesondere ist die Menge der Elemente \(t\), wo \(z(t)-y(t)>0\), eine Menge \(M_{\delta\sigma}\). Das heißt \NFolio{31}aber: \emph{die Menge der Elemente \(t\), wo eine Folge von Funktionen der Klasse \((M,\mathfrak{M})\) nicht konvergiert, ist ein \(M_{\delta\sigma}\), also die Menge derer, wo sie konvergiert, ein \(\mathfrak{M}_{\sigma\delta}\).}

Wir hatten dabei allerdings vorausgesetzt, daß die \(x_i(t)\) für jedes \(t\) eine beschränkte Zahlenfolge bilden; diese Einschränkung läßt sich durch eine Abbildung der Menge aller reellen Zahlen auf ein endliches Intervall leicht beseitigen. Ordnen wir z. B. jeder Funktion \(x(t)\) die Funktion
\[\xi(t)=\frac{2}{\pi}\operatorname{arctg}x(t)\quad (-1<\xi(t)<1)\]
zu. Die Menge der Elemente \(t\), wo \(\xi(t)>v\), ist ein \(X(u)\) oder \(T\) oder \(0\); ebenso die Menge der \(t\), wo \(\xi(t)\geqq v\), ein \(\mathfrak{X}(u)\) oder \(T\) oder \(0\). Wenn wir also den Mengen \(M,\mathfrak{M}\) nötigenfalls die beiden Mengen \(T\) und \(0\) hinzufügen, so ist mit \(x(t)\) auch \(\xi(t)\) von der Klasse \((M,\mathfrak{M})\). Ist dann \(x_i(t)\) eine beliebige Folge von Funktionen, so braucht \(y(t)=\liminf x_i(t)\) nicht für jedes \(t\) zu existieren oder es kann, wie man in bekannter Weise zu definieren pflegt, einen der Werte \(\pm\infty\) haben, während \(\eta(t)=\liminf\xi_i(t)\) immer existiert und entweder gleich \(\frac{2}{\pi}\operatorname{arctg}y(t)\) oder aber gleich \(\pm 1\) ist. Entsprechendes gilt für \(z(t)\) und \(\zeta(t)\). Die Konvergenzmenge der \(x_i(t)\) ist also die Konvergenzmenge der \(\xi_i(t)\) mit Ausschluß derjenigen \(t\), wo \(\eta(t)=\zeta(t)=\pm 1\) ist, oder der Durchschnitt der Konvergenzmenge der \(\xi_i(t)\) mit der Menge derjenigen \(t\), wo gleichzeitig \(\eta(t)>-1\) und \(\zeta(t)<1\). Die Ungleichung \(\eta(t)>-1\) ist für eine Menge \(\mathfrak{M}_\sigma\) erfüllt, weil \(\eta(t)\) wie \(y(t)\) von der Klasse \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\) ist; \(\zeta(t)<1\) für eine Menge \(T-M_\delta=\mathfrak{M}_\sigma\); also ist die Konvergenzmenge der Folge \(x_i(t)\) eine Menge \(\gD(\mathfrak{M}_{\sigma\delta},\mathfrak{M}_\sigma,\mathfrak{M}_\sigma)=\mathfrak{M}_{\sigma\delta}\).

Wenn die Mengen \(N\) ein \((\sigma\delta)\)-System bilden und ihre eigenen Komplemente sind\Fn{Diese Voraussetzung trifft auf die im \Name{Lebesgue}schen Sinne meßbaren Mengen zu (\Go{de-K10}{Kap. X}); die Funktionen der Klasse \((N,N)\) sind die „meßbaren“ Funktionen.} (\(T-N\) ist wieder ein \(N\)), so hat eine Folge von Funktionen der Klasse \((N,N)\) als oberen und unteren Limes wieder eine Funktion der Klasse \((N,N)\); im Konvergenzfalle ist der Limes wieder eine solche Funktion; die Menge der Konvergenzstellen ist eine Menge \(N\).

\UnitStart{K2}{1}{Kap. II. Mengen und ihre Verknüpfungen: Funktion, Produkt, Potenz}{1}
\NFolio{32}\ChapNo{Zweites Kapitel.}
\ChapTitle{Mengen und ihre Verknüpfungen: Funktion, Produkt, Potenz.}
\UnitStart{K2-1}{2}{§ 1. Eindeutige Funktionen}{2}
\SecTitle{§ 1. Eindeutige Funktionen.}
Aus zwei verschiedenen Elementen \(a,b\) können wir die Menge oder das \emph{Paar} \(\{a,b\}=\{b,a\}\) zusammensetzen; beide Elemente treten darin symmetrisch, gleichberechtigt auf. Wir können sie aber auch zu einer unsymmetrischen, das eine Element vor dem anderen bevorzugenden Verbindung zusammenfassen: wir können das \emph{geordnete Paar}
\[p=(a,b)\]
bilden, das von dem umgekehrt geordneten
\[p^*=(b,a)\]
unterschieden werden soll. Falls die beiden Elemente gleich sind, können wir sie einerseits zur Menge \(\{a\}\), andererseits zu dem geordneten Paar \((a,a)\) zusammenfassen, das in diesem Fall mit seiner Umkehrung identisch ist. Zwei geordnete Paare \(p=(a,b)\) und \(p'=(a',b')\) gelten dann und nur dann als gleich, wenn \(a=a'\), \(b=b'\).

Die Doppelindices \((i,k)\) an Elementen einer Determinante, die rechtwinkligen Koordinaten \((x,y)\) von Punkten der Ebene sind geordnete Zahlenpaare. Dieser Begriff ist also in der Mathematik fundamental, und die Psychologie würde hinzufügen, daß geordnete, unsymmetrische, selektive Verknüpfung zweier Dinge sogar ursprünglicher ist als ungeordnete, symmetrische, kollektive. Denken, Sprechen, Lesen und Schreiben sind an zeitliche Reihenfolge gebunden, die sich uns aufzwingt, bevor wir von ihr absehen können. Das Wort ist früher da als die Menge seiner Buchstaben, das geordnete Paar \((a,b)\) früher als das Paar \(\{a,b\}\).

Übrigens läßt sich, wenn man will, der Begriff des geordneten Paares auf den Mengenbegriff zurückführen. Sind \(1,2\) zwei voneinander wie von \(a\) und \(b\) verschiedene Elemente, so hat das \emph{Paar von Paaren}
\[\{\{a,1\},\{b,2\}\}\]
genau die formalen Eigenschaften des geordneten Paares \((a,b)\), nämlich Unvertauschbarkeit von \(a\) und \(b\) im Falle der Verschiedenheit beider Elemente. Diese Unsymmetrie wird hier durch die Verknüpfung mit den Elementen \(1,2\) erreicht und kann, da wir nun \NFolio{33}einmal sukzessiv und nicht simultan schreiben, durch die Bezeichnung \((a,b)\) ausgedrückt werden, indem wir das mit \(1\) gepaarte Element an die erste, das mit \(2\) gepaarte an die zweite Stelle setzen.

Aus zwei nichtverschwindenden Mengen \(A,B\) können wir geordnete Paare \(p=(a,b)\) bilden, deren erstes Element \(a\) ein Element von \(A\), deren zweites Element \(b\) ein Element von \(B\) ist. Sind beide Mengen endlich und besteht \(A\) aus \(m\), \(B\) aus \(n\) Elementen, so gibt es \(mn\) solcher Paare\Fn{Wir lassen das Beiwort „geordnet“ im folgenden wieder weg.}; das legt den Gedanken nahe, in dieser Weise allgemein die \emph{Multiplikation} von Mengen zu definieren (\Go{de-K2-2}{§ 2}).

Zuvor betrachten wir eine Menge \(P\) solcher Paare, und zwar von der Beschaffenheit, daß jedes Element \(a\) von \(A\) in einem und nur einem Paare \(p\) von \(P\) als erstes Element auftritt. Jedes Element \(a\) bestimmt auf diese Weise ein und nur ein Element \(b\), nämlich dasjenige, mit dem es zu einem Paare \(p=(a,b)\) verbunden auftritt; dieses durch \(a\) bestimmte, von \(a\) abhängige, dem \(a\) zugeordnete Element bezeichnen wir mit
\[b=f(a)\]
und sagen, daß hiermit \emph{in} \(A\) (d. h. für alle Elemente von \(A\)) eine \emph{eindeutige Funktion} von \(a\) definiert sei. Zwei solche Funktionen \(f(a),f'(a)\) sehen wir dann und nur dann als gleich an, wenn die zugehörigen Paarmengen \(P,P'\) gleich sind, wenn also, für \emph{jedes} \(a\), \(f(a)=f'(a)\) ist.

Umgekehrt ist bei unseren Voraussetzungen ein Element \(b\) entweder mit keinem oder einem oder mehreren (möglicherweise unendlich vielen) Elementen \(a\) zu einem Paare \(p=(a,b)\) verbunden. Ist die Menge \(P\) aber so beschaffen, daß auch jedes Element \(b\) in genau einem Paare als zweites Element auftritt, so bestimmt auch \(b\) ein einziges mit ihm verbundenes Element
\[a=\varphi(b)\]
und wir haben eine zweite, in \(B\) definierte eindeutige Funktion. Diese beiden Funktionen heißen zueinander \emph{invers} oder jede die Umkehrung der anderen, und solche Funktionen werden als \emph{umkehrbar eindeutig} oder eineindeutig bezeichnet. Zwischen endlichen Mengen ist diese Beziehung offenbar nur möglich, wenn beide Mengen gleichviel Elemente haben, und das legt den Gedanken nahe, auch unendlichen Mengen in diesem Falle gleiche Elementenanzahl zuzuschreiben (\Go{de-K3}{Kap. III}). Wir nennen zwei Mengen, zwischen denen eine solche umkehrbar eindeutige Beziehung ihrer Elemente möglich ist, \emph{äquivalent}, in Zeichen:
\[A\sim B\quad\text{ oder }\quad B\sim A.\] \NFolio{34}Jede Menge ist mit sich selbst äquivalent, wie aus der Zuordnung jedes Elementes zu sich selbst \((a=f(a))\) hervorgeht. Die Äquivalenz ist eine \emph{transitive} Beziehung, d. h.
\[\text{aus } A\sim B,\ B\sim C\text{ folgt }A\sim C;\]
denn die umkehrbar eindeutige Beziehung zwischen \(a\) und \(b\), \(b\) und \(c\) vermittelt auch eine solche zwischen \(a\) und \(c\).

Indem wir uns eine eingehendere Betrachtung äquivalenter Mengen für \Go{de-K3}{Kap. III} vorbehalten, lenken wir die Aufmerksamkeit des Lesers vor allem auf die Tatsache, \emph{daß eine unendliche Menge \(A\) mit einer von ihr verschiedenen Teilmenge \(B\) äquivalent sein kann} (und sogar immer mit einer solchen äquivalent ist, wie wir sehen werden). In der allerdings etwas provokanten Form ausgesprochen: \(A\) hat ebenso viele Elemente wie \(B\), ist dies eine jener „Paradoxien des Unendlichen“, an denen der unvorbereitete Intellekt Anstoß nimmt. Z. B. ist die Menge \emph{aller} natürlichen Zahlen \(a\) mit der Menge der \emph{geraden} natürlichen Zahlen äquivalent, wie die umkehrbar eindeutige Beziehung
\[b=2a,\quad a=\frac{1}{2}b\]
erkennen läßt, die der Menge der Paare
\[(1,2)\ (2,4)\ (3,6)\ldots\]
entspricht. Auch die Menge der durch \(1000\) teilbaren natürlichen Zahlen \((1000a)\), der Quadratzahlen \((a^2)\), der \(1000^{\text{ten}}\) Potenzen \((a^{1000})\), der Potenzen von \(1000\) \((1000^a)\), der Zahlen \(a^a\), der Primzahlen usw., so spärlich sie auch in der Menge aller natürlichen Zahlen vertreten sein mögen, sind mit dieser Menge äquivalent. Mengen, die mit der Menge der natürlichen Zahlen äquivalent sind, also in die Gestalt einer \emph{Folge} verschiedener Elemente
\[f(1)\ f(2)\ldots f(a)\ldots\]
gebracht werden können, heißen \emph{abzählbar}.

Zwei Strecken können stets umkehrbar eindeutig, z. B. projektiv, aufeinander bezogen werden und sind also äquivalent, wobei ihre Längen keine Rolle spielen. Eine Strecke und eine beliebig kleine Teilstrecke, ein Kilometer und ein Millimeter, der Sonnenball und ein Wassertropfen haben in diesem Sinn „gleichviel Punkte“.

Die Menge der Punkte \(\mathfrak{x}\) einer Geraden ist mit der Menge der reellen Zahlen \(x\), die Menge der Punkte \(\mathfrak{p}\) einer Ebene mit der Menge der geordneten Zahlenpaare \(p=(x,y)\) äquivalent. Eine eindeutige Funktion \(y=f(x)\) gehört zu einer Menge \(P\) von Paaren \(p\), die entsprechende Menge \(\mathfrak{P}\) der Punkte \(\mathfrak{p}\) ist die „Kurve, die durch die Gleichung \(y=f(x)\) dargestellt wird“.

\UnitStart{K2-2}{2}{§ 2. Summe, Durchschnitt, Produkt, Potenz}{0}
\NFolio{35}\SecTitle{§ 2. Summe, Durchschnitt, Produkt, Potenz.}
Wir ordnen den Elementen \(i\) einer (nichtverschwindenden) Menge \(J\) vermöge einer eindeutigen Funktion Elemente
\[a_i=f(i)\]
zu. Da sich der Ausdruck Funktion für das Folgende gelegentlich weniger gut eignet, wollen wir diese Zuordnung auch einen \emph{Elementenkomplex}\Fn{Sind die \(a_i\) reelle Zahlen, so haben wir einen Zahlenkomplex, den man unter Umständen (nach Einführung geeigneter Rechnungsoperationen) auch eine komplexe Zahl nennt.} nennen; die Menge \(J\) heiße (in Anlehnung an die Sprache der Funktionentheorie) das \emph{Argument} des Komplexes oder der Funktion, und ihr einzelnes Element \(i\) der \emph{Index} des zugeordneten Elements \(a_i\).

Wenn wir einzelne Indices andeuten wollen und demgemäß
\[J=\{i,k,l,\ldots\}\]
schreiben, so würde der Komplex unzweideutig durch die Menge der geordneten Paare
\[\{(i,a_i),(k,a_k),(l,a_l),\ldots\}\tag{1}\]
zu bezeichnen sein; hierbei ist die Reihenfolge gleichgültig. Wenn wir die weniger schleppende Schreibweise
\[(a_i,a_k,a_l,\ldots)\tag{2}\]
anwenden wollen, so ist zu beachten, daß bei einem individuell gegebenen Komplex, dessen Elemente auch ohne Indices oder mit abweichenden Nummern bezeichnet sein können (etwa \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) oder \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\)), die Zuordnung zu den Indices unersichtlich werden kann; wir verabreden deshalb eine \emph{geordnete Schreibweise}, wie wir sie bei den geordneten Paaren und stillschweigend schon in \Go{de-K1}{Kap. I} angewandt haben, indem wir festsetzen, daß die Elemente, die wir angeben, in der Reihenfolge von links nach rechts bestimmten Indices \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\) zugeordnet sein sollen. In dieser geordneten Schreibweise (2) ist also die Reihenfolge nicht mehr gleichgültig; die Komplexe
\[(a,b,c,\ldots)=\{(i,a),(k,b),(l,c),\ldots\}\]
und
\[(b,c,a,\ldots)=\{(i,b),(k,c),(l,a),\ldots\}\]
sind verschieden.\Fn{Die Theorie der geordneten Mengen (\Go{de-K4}{Kap. IV}) ist zur Definition einer geordneten Schreibweise noch nicht erforderlich. Wir ordnen nicht die Menge \(J\), sondern nur die wenigen (zwei oder drei!), jedenfalls endlich vielen Elemente von ihr, die wir angeben, oder noch konkreter: wir ordnen eine Kombination von Schriftzeichen (Buchstaben, Klammern, Punkte, Kommata).}

\NFolio{36}Wenn wir den Indices \(i\) statt einfacher Elemente \emph{Mengen}
\[A_i=F(i)\]
zuordnen, so sprechen wir von einem \emph{Mengenkomplex}
\[(A_i,A_k,A_l,\ldots).\tag{3}\]
Solche Mengenkomplexe haben wir in \Go{de-K1}{Kap. I} bereits behandelt für den Fall, daß \(J\) die Menge der natürlichen Zahlen \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) oder aller natürlichen Zahlen ist.

Wir werden den \emph{Elementenkomplex (2) in dem Mengenkomplex (3)} (unter Voraussetzung desselben Arguments \(J\)) \emph{enthalten} oder zu ihm \emph{gehörig} nennen, wenn, für jedes \(i\), \(a_i\) ein Element von \(A_i\) ist. Ein Mengenkomplex enthält dann und nur dann Elementenkomplexe, wenn keine seiner Mengen die Nullmenge ist.

Für einen Mengenkomplex ergibt sich unmittelbar die schon gelegentlich vorweggenommene Erklärung von \emph{Summe} und \emph{Durchschnitt}. Die Summe
\[\gS_i^J A_i=\gS(A_i,A_k,A_l,\ldots)\]
ist die Menge der Elemente, die in mindestens einem \(A_i\) (d. h. für mindestens einen Index \(i\) in \(A_i\)) vorkommen; der Durchschnitt
\[\gD_i^J A_i=\gD(A_i,A_k,A_l,\ldots)\]
die Menge der Elemente, die zugleich in allen \(A_i\) vorkommen. Sind die \(A_i\) \emph{paarweise fremd}, d. h.
\[\gD(A_i,A_k)=0\text{ für }i\neq k,\]
so schreiben wir die Summe auch in der Gestalt
\[\sum_i^J A_i=A_i+A_k+A_l+\ldots\]
Beispiel: \(i\) sei eine reelle Zahl (\(0\leqq i\leqq 1\)) und \(A_i\) die Menge der reellen Zahlen \(\geqq i\). Die Summe ist \(A_0\), der Durchschnitt \(A_1\).

Jede Menge ist die Summe ihrer aus je einem Element bestehenden Teilmengen:
\[J=\sum_i^J\{i\}=\{i\}+\{k\}+\{l\}+\ldots\]
Die Angabe des Arguments über den Zeichen \(\gS\), \(\gD\) (und nachher \(\gP\)) gestattet, den Index unter diesen Zeichen durch ein beliebiges Symbol zu ersetzen, z. B.
\[\gS_i^J A_i=\gS_k^J A_k.\] \NFolio{37}Indessen kann diese Angabe, wie auch die des Index gelegentlich wegbleiben.

Als das \emph{Produkt}
\[\gP_i^J A_i=A_iA_kA_l\ldots\]
definieren wir die Menge aller \emph{Elementenkomplexe, die in dem Mengenkomplex enthalten sind}, d. h. aller Elementenkomplexe \((a_i,\penalty300 a_k,\penalty300 a_l,\penalty300 \ldots)\), für die jedes \(a_i\) ein Element von \(A_i\) ist; und falls alle Mengen \(A_i\) identisch sind, \(A_i=A\), so definieren wir das Produkt als die \emph{Potenz}
\[\gP_i^J A=A^J\]
mit der Basis \(A\) und dem Exponenten \(J\). Oder also: das Produkt ist die Menge aller eindeutigen Funktionen \(f(i)\), worin, für jedes \(i\), \(f(i)\) Element von \(A_i\) ist; die Potenz die Menge aller eindeutigen Funktionen \(f(i)\), worin, für jedes \(i\), \(f(i)\) Element von \(A\) ist. Bei der Schreibung des Produkts ohne das Zeichen \(\gP\) können auch Multiplikationspunkte verwendet werden.

Ein wichtiges Beispiel für den Potenzbegriff ist das folgende. Die Basis \(A\) bestehe aus zwei Elementen \(1,2\). Jeder Elementenkomplex oder jede eindeutige Funktion \(f(i)\), die nur einen der beiden Werte \(1,2\) annehmen darf, zerlegt \(J\) in zwei komplementäre Teilmengen
\[J=J_1+J_2,\]
worin \(J_1\) die Menge derjenigen \(i\) ist, für die \(f(i)=1\), und \(J_2\) die Menge derer, für die \(f(i)=2\). Umgekehrt bestimmt jede Teilmenge \(J_1\) von \(J\) ihr Komplement \(J_2\) und damit die Funktion \(f(i)\). Die Menge der Funktionen \(f(i)\) oder die Potenz \(\{1,2\}^J\) ist also mit der Menge aller Teilmengen von \(J\) äquivalent.\Fn{Eine endliche Menge aus \(m\) Elementen hat \(2^m\) Teilmengen (vgl. \Go{de-f-4}{S. 4}).}

\UnitStart{K2-3}{2}{§ 3. Die Verknüpfungsgesetze}{0}
\SecTitle{§ 3. Die Verknüpfungsgesetze.}
Zunächst fragen wir, was geschieht, wenn wir das \emph{Argument} durch eine äquivalente Menge ersetzen. Es sei \(J\sim K\), jedem Element \(k\) von \(K\) entspreche umkehrbar eindeutig ein Element \(i=\varphi(k)\) von \(J\), und wir ordnen jetzt dem Element \(k\) die Menge \(B_k=A_i=A_{\varphi(k)}\) zu, wodurch wir zwei Mengenkomplexe \((A_i,\ldots)\) und \((B_k,\ldots)\) mit den Argumenten \(J\) und \(K\) erhalten. Eine ganz einfache Überlegung lehrt, daß Summe und Durchschnitt unverändert bleiben und das Produkt in ein äquivalentes übergeht:
\NFolio{38}\[\left\{\begin{aligned} \gS_k^K B_k&=\gS_i^J A_i,\\ \gD_k^K B_k&=\gD_i^J A_i,\\ \gP_k^K B_k&\sim\gP_i^J A_i. \end{aligned}\right.\tag{1}\]
Vom Produkt ist nicht mehr zu verlangen, da ja Elementenkomplexe mit verschiedenem Argument verschieden sind.

Wir können diese Formeln als die \emph{kommutativen} Gesetze der drei Verknüpfungen bezeichnen und so aussprechen: \emph{zwei Mengenkomplexe mit denselben Mengen in derselben Häufigkeit}\Fn{D. h. die Menge der Indices \(i\), für die \(A_i=X\), ist äquivalent mit der Menge der Indizes \(k\), für die \(B_k=X\), für jede Menge \(X\).} \emph{geben dieselbe Summe, denselben Durchschnitt und äquivalente Produkte.} Sie zeigen, daß Summe und Durchschnitt tatsächlich nur von den Mengen des Komplexes, nicht von ihrer Zuordnung zu den Elementen des Arguments abhängen, wobei sogar auch die Häufigkeit keine Rolle spielt; wir können demgemäß auch bei einer \emph{Menge} von Mengen (wo von Hause aus eine Zuordnung zu einem Argument gar nicht vorliegt) von Summe und Durchschnitt sprechen. Das Produkt hingegen ist von der Zuordnung nicht nur formal, sondern tatsächlich abhängig, und das Zeichen \(ABC\ldots\) stellt je nach der verabredeten Zuordnung zu irgendwelchen Indizes im allgemeinen verschiedene, aber äquivalente Mengen dar. Jedes Produkt \(AB\) ist mit der Menge der geordneten Paare \((a,b)\) äquivalent, worin \(a\) die Menge \(A\) und \(b\) die Menge \(B\) durchläuft.

Auch wenn \(K=J\) ist, also eine umkehrbar eindeutige Abbildung von \(J\) auf sich selbst, eine \emph{Permutation} von \(J\) vorliegt, sind die bezüglichen Produkte im allgemeinen nur äquivalent, nicht identisch.

Prüfen wir zweitens, wie sich \(\gS,\gD,\gP\) bei Ersetzung der Komplexmengen \(A_i\) durch \emph{äquivalente} Mengen \(B_i\) (bei ungeändertem Argument) verhalten. Die einfachsten Beispiele zeigen, daß Summe und Durchschnitt hier nicht einmal in äquivalente Mengen überzugehen brauchen\Fn{Eine Menge von \(4\) und eine Menge von \(3\) Elementen können einen Durchschnitt von \(0\), \(1\), \(2\), \(3\) Elementen und entsprechend eine Summe von \(7\), \(6\), \(5\), \(4\) Elementen haben.}; wenn indessen sowohl die \(A_i\) als die \(B_i\) \emph{paarweise fremd} sind, so sind die Summen äquivalent:
\[\sum_i^J A_i\sim\sum_i^J B_i.\tag{2}\] \NFolio{39}Das Produkt geht in \emph{jedem} Falle in ein äquivalentes über
\[\gP_i^J A_i\sim\gP_i^J B_i.\tag{3}\]
Sind z. B. alle \(A_i\) mit derselben Menge \(A\) äquivalent, so ist ihr Produkt mit der Potenz \(A^J\) äquivalent.

\emph{Die assoziativen Gesetze.} Das Argument sei jetzt selbst eine Summe paarweise fremder (nichtverschwindender) Summanden:
\[J=\sum_m^M J_m.\tag{4}\]
Bevor wir die hieraus entspringenden assoziativen Gesetze angeben, bemerken wir, daß nach (2) \(J\) mit einer Menge \(P\) von geordneten Paaren \((m,n)\) äquivalent ist, worin \(m\) die Menge \(M\) und, bei festem \(m\), \(n\) eine mit \(J_m\) äquivalente Menge \(N_m\) durchläuft. Denn ist \(P_m\) die Menge der Paare mit festem \(m\), so ist
\[P=\sum_m^M P_m,\quad P_m\sim N_m\sim J_m,\]
also \(P\sim J\). Sind insbesondere alle \(J_m\) einer und derselben Menge \(N\) äquivalent, so kann man \(N_m=N\) setzen und erhält:
\[\sum_m^M J_m\sim MN\quad\text{ für }\quad J_m\sim N.\tag{5}\]
Eine Summe paarweise fremder, äquivalenter Summanden ist also einem Produkt äquivalent (wie ein Produkt gleicher Faktoren eine Potenz ist).

Auf Grund der Voraussetzung (4) gelten nun die assoziativen Gesetze
\[\left\{\begin{aligned} \gS_i^J A_i&=\gS_m^M\gS_i^{J_m}A_i,\\ \gD_i^J A_i&=\gD_m^M\gD_i^{J_m}A_i,\\ \gP_i^J A_i&\sim\gP_m^M\gP_i^{J_m}A_i. \end{aligned}\right.\tag{6}\]
Der Zerlegung des Arguments \(J\) in Teilargumente \(J_m\) entspricht nämlich die Zerlegung des Komplexes \(a=(a_i,\ldots)\) in Teilkomplexe \(b_m\), wo \(b_m\) nur die den Elementen von \(J_m\) zugeordneten \(a_i\) zusammenfaßt, und eine Zusammenfassung dieser Teilkomplexe zu einem Gesamtkomplex \(b=(b_m,\ldots)\), der umkehrbar eindeutig dem Komplex \(a\) entspricht. Z. B. für
\[J=\{1,2,3,4,5\}=\{1,2,3\}+\{4,5\}=J_1+J_2\]
ist
\[\begin{aligned} a&=(a_1,a_2,a_3,a_4,a_5),\\ b_1&=(a_1,a_2,a_3),\quad b_2=(a_4,a_5),\\ b&=(b_1,b_2)=((a_1,a_2,a_3),(a_4,a_5)). \end{aligned}\] \NFolio{40}Läßt man jedes \(a_i\) die Menge \(A_i\) durchlaufen (um nur die Produktformel zu beweisen), so durchlaufen \(a\), \(b_m\), \(b\) resp. die Mengen
\[\gP_i^J A_i,\quad B_m=\gP_i^{J_m}A_i,\quad \gP_m^M B_m,\]
und wegen der umkehrbar eindeutigen Beziehung zwischen \(a\) und \(b\) sind die erste und dritte Menge äquivalent.

Eine für manche Zwecke bequemere Schreibweise erhält man, wenn man \(J\) durch eine äquivalente Menge \emph{geordneter Paare} ersetzt (was ja nach (1) im Sinne der Äquivalenz nichts ändert); wir dürfen annehmen, \(J\) sei selbst eine solche Menge und bestehe aus den Paaren \((m,n)\), wo \(m\) die Menge \(M\) und, bei festem \(m\), \(n\) eine Menge \(N_m\) durchläuft; \(J_m\sim N_m\) ist die Menge der Paare mit festem \(m\). Schreiben wir noch kürzer \(mn\) für \((m,n)\) und bezeichnen die diesem Indexpaar oder Doppelindex zugeordnete Menge mit \(A_{mn}\), so ist
\[\left\{\begin{aligned} \gS_{mn}^J A_{mn}&=\gS_m^M\gS_n^{N_m}A_{mn},\\ \gD_{mn}^J A_{mn}&=\gD_m^M\gD_n^{N_m}A_{mn},\\ \gP_{mn}^J A_{mn}&\sim\gP_m^M\gP_n^{N_m}A_{mn}. \end{aligned}\right.\tag{7}\]
Spezialfälle des assoziativen Produktgesetzes sind, nebst Formeln wie
\[(AB)C\sim A(BC)\sim ABC,\]
die assoziativen \emph{Potenzgesetze.} Nimmt man in (6) alle \(A_i=A\), so wird
\[A^J\sim\gP_m^M A^{J_m}\tag{8}\]
oder mit Andeutung einiger Elemente von \(M\) durch Ziffern
\[A^{J_1+J_2+\cdots}\sim A^{J_1}A^{J_2}\ldots.\]
Nimmt man hierin alle \(J_m\) äquivalent, \(J_m\sim N\), so wird
\[A^J\sim A^{MN},\quad \gP_m^M A^{J_m}\sim\gP_m^M A^N=(A^N)^M,\]
\[A^{MN}\sim(A^N)^M.\tag{9}\]
Setzt man in (7) alle \(N_m=N\), so wird
\[\gP_{mn}^J A_{mn}\sim\gP_m^M\gP_n^N A_{mn}.\]

Die linke Seite dieser Formel geht nach dem kommutativen Gesetz in eine äquivalente Menge über, wenn man das Argument \(J\), die Menge der Paare \(i=(m,n)\), durch das äquivalente Argument \(J^*\), \NFolio{41}die Menge der umgekehrten Paare \(i^*=(n,m)\) ersetzt und diesem Paare jetzt die Menge \(A_{mn}\) zuordnet. Man erhält auf diese Weise
\[\gP_n^N\gP_m^M A_{mn}\sim\gP_m^M\gP_n^N A_{mn}\]
und wenn man alle \(A_{mn}\) mit festem \(m\) gleich annimmt (\(A_{mn}=A_m\)):
\[(\gP_m^M A_m)^N\sim\gP_m^M A_m^N\tag{10}\]
oder
\[(A_1A_2\ldots)^N\sim A_1^NA_2^N\ldots\]

\emph{Die distributiven Gesetze.} Während die assoziativen Gesetze sich auf Summen von Summen, Durchschnitte von Durchschnitten, Produkte von Produkten beziehen und diese wieder als Summen, Durchschnitte, Produkte darstellen, also die Form
\[\gS\gS=\gS,\quad \gD\gD=\gD,\quad \gP\gP\sim\gP\]
haben, verknüpfen die distributiven Gesetze je zwei dieser Operationen und gestatten eine Summe von Durchschnitten als Durchschnitt von Summen und umgekehrt, eine Summe von Produkten als Produkt von Summen und umgekehrt, einen Durchschnitt von Produkten als Produkt von Durchschnitten und umgekehrt darzustellen (oder beide wenigstens in Beziehung zu bringen). Wir haben also drei distributive Gesetze, eine Beziehung zwischen
\[\begin{gathered} \gS\gD\text{ und }\gD\gS,\\ \gS\gP\text{ und }\gP\gS,\\ \gD\gP\text{ und }\gP\gD, \end{gathered}\]
und jedes zerfällt in zwei Gesetze, je nachdem wir z. B. \(\gS\gD\) in \(\gD\gS\) umformen wollen oder umgekehrt. Das distributive Gesetz zwischen \(\gS\) und \(\gD\) ist uns in den einfachsten Fällen schon bekannt.

Wir legen die Bezeichnung mit Doppelindices wie in (7) zugrunde. Der Durchschnitt der Mengen
\[S_m=\gS_n^{N_m}A_{mn}\]
besteht aus den Elementen, die für jedes \(m\) mindestens einer Menge \(A_{mn}\) angehören, ist also die Summe aller Durchschnitte
\[\gD_m^M A_{mn},\]
wenn man darin für \(n\) irgend ein Element von \(N_m\) setzt. Wir haben also, wenn wir wieder einige Elemente von \(M\) durch Ziffern andeuten, einen beliebigen dem Mengenkomplex
\[(N_1,N_2,\ldots,N_m,\ldots)\] \NFolio{42}zugehörigen Elementenkomplex
\[q=(n_1,n_2,\ldots,n_m,\ldots)\]
zu nehmen, ihn die Menge
\[Q=\gP_m^M N_m\]
durchlaufen zu lassen und mit dieser Menge als Argument die Summe über alle Durchschnitte
\[\gD_m^M A_{mn_m}\]
zu bilden. Wir erhalten damit, und unter Anwendung der Dualität, die beiden distributiven Formeln
\[\gD_m^M\gS_n^{N_m}A_{mn}=\gS_q^Q\gD_m^M A_{mn_m},\tag{11}\]
\[\gS_m^M\gD_n^{N_m}A_{mn}=\gD_q^Q\gS_m^M A_{mn_m}.\tag{12}\]

Genau ebenso\Fn{Da die distributiven Gesetze zwischen \(\gP\) und \(\gS\), \(\gP\) und \(\gD\) kaum eine Anwendung finden, beschränken wir uns auf eine kurze Angabe.} beweist man die Formeln
\[\gP_m^M\gS_n^{N_m}A_{mn}=\gS_q^Q\gP_m^M A_{mn_m},\tag{13}\]
\[\gP_m^M\gD_n^{N_m}A_{mn}=\gD_q^Q\gP_m^M A_{mn_m}.\tag{14}\]

Man bemerke, daß hierin rechts nur Produkte mit demselben Argument \(M\) wie links auftreten. Wenn wir umgekehrt \(\gS\gP\) oder \(\gD\gP\) umformen wollen, ist es ratsam, sich auf diesen einfachen Fall, daß alle Produkte dasselbe Argument \(M\) haben, zu beschränken. Man findet dann
\[\gS_n^N\gP_m^M A_{mn}\subseteqq\gP_m^M\gS_n^N A_{mn},\tag{15}\]
\[\gD_n^N\gP_m^M A_{mn}=\gP_m^M\gD_n^N A_{mn}.\tag{16}\]

Das Ungleichungszeichen in (15) ist nicht vermeidbar; wir illustrieren die Formeln (13)--(16) durch einfache Beispiele, deren Interpretation wir dem Leser überlassen können.
\[\begin{aligned} &\gS(A,B).\gS(C,D)=\gS(AC,BC,AD,BD),\\ &\gD(A,B).\gD(C,D)=\gD(AC,BC,AD,BD),\\ &\gS(AC,BD)\subseteqq\gS(A,B).\gS(C,D),\\ &\gD(AC,BD)=\gD(A,B).\gD(C,D). \end{aligned}\]

\NFolio{43}Daß sich Durchschnitt und Summe gegenüber dem Produkt verschieden verhalten, daß man also in einer Formel mit den Zeichen \(\gD\), \(\gS\), \(\gP\) nicht \(\gD\) und \(\gS\) vertauschen darf, ist keine Abweichung vom Gesetze der Dualität. Denn dieses beruht auf Komplementbildung; aber das Komplement eines Produktes ist nicht das Produkt der Komplemente, d. h. für
\[M=A_i+B_i\]
ist
\[M^J\supseteqq\gP_i^J A_i+\gP_i^J B_i,\]
im allgemeinen mit Ausschluß des Gleichheitszeichens.

\UnitStart{K2-4}{2}{§ 4. Nichteindeutige Funktionen}{0}
\SecTitle{§ 4. Nichteindeutige Funktionen.}
Wenn wir aus zwei Mengen \(A\), \(B\) eine Menge geordneter Paare \(p=(a,b)\) bilden, so erhalten wir eine eindeutige Funktion \(f(a)\), falls jedes Element \(a\) in genau einem Paare \(p\) als erstes Element auftritt. Lassen wir diese Voraussetzung fallen und wählen die Menge \(P\) beliebig, so kann ein Element \(a\) jetzt in einem Paare \(p\), aber auch in mehreren oder keinem vorkommen; es kann, wie wir uns ausdrückten, mit einem oder mehreren oder keinem Element \(b\) verbunden sein. Bezeichnet \(b=f(a)\) ein mit \(a\) verbundenes Element oder \emph{ein Bild} von \(a\) (nicht \emph{das} Bild), so kann \(a\) ein oder mehrere oder kein Bild \(f(a)\) haben; diese Funktion ist also im allgemeinen nicht eindeutig, sie ist für gewisse Elemente \(a\) nulldeutig (d. h. überhaupt nicht definiert) und für die übrigen ein- oder mehrdeutig. Das gleiche ist über die inverse Funktion \(a=\varphi(b)\) zu sagen, die eins der mit \(b\) verbundenen Elemente \(a\) oder \emph{ein Urbild} von \(b\) bezeichnen soll. Auch die zu einer eindeutigen Funktion inverse Funktion ist im allgemeinen nicht eindeutig.

Indessen bestimmt, bei gegebener Paarmenge \(P\), jede Teilmenge \(X\) von \(A\) eindeutig die Menge
\[F(X)\]
aller Bilder aller Elemente von \(X\); wir nennen dies \emph{die Bildmenge} von \(X\). Ebenso bestimmt jede Teilmenge \(Y\) von \(B\) eindeutig die Menge
\[\Phi(Y)\]
aller Urbilder aller Elemente von \(Y\), \emph{die Urbildmenge} von \(Y\). Insbesondere bestimmt ein einzelnes Element \(a\) die Menge \(F(\{a\})\) seiner Bilder\Fn{Diese Menge einfach mit \(F(a)\) zu bezeichnen, könnte in dem Fall zu Kollisionen führen, daß ein Element von \(A\) zugleich eine Menge wäre, die ein anderes Element enthielte, z. B. wenn \(A\) die Menge der Elemente und Teilmengen einer anderen Menge ist. Man pflegt diesen in praxi allerdings ungewöhnlichen Fall stillschweigend zu ignorieren.} und ein einzelnes Element \(b\) die Menge \(\Phi(\{b\})\) seiner \NFolio{44}Urbilder. Jede Menge \(F(X)\) ist eine Teilmenge von \(B\), kann aber auch Null sein; ebenso ist \(0\subseteqq\Phi(Y)\subseteqq A\).

Wir haben nicht vorausgesetzt, daß alle Elemente von \(A\) Bilder haben; die Menge derer, die Bilder haben, sei \(A_0\), und ebenso sei für \(X\subseteqq A\)
\[X_0=\gD(X,A_0)\]
die Menge der Elemente von \(X\), die Bilder haben. Es ist also \(F(X)=F(X_0)\). Desgleichen sei \(B_0\) und \(Y_0=\gD(Y,B_0)\) die Menge der Elemente von \(B\) und \(Y\), die Urbilder haben, also \(\Phi(Y)=\Phi(Y_0)\).

Offenbar ist
\[\begin{aligned} X_0&\subseteqq\Phi(F(X_0)),\\ Y_0&\subseteqq F(\Phi(Y_0)). \end{aligned}\]

Um z. B. die zweite Formel zu beweisen: ein Element \(b\) von \(Y_0\) hat ein Urbild \(a\) in \(\Phi(Y_0)\), also ist \(b\) ein Bild von \(a\) und gehört zu \(F(\Phi(Y_0))\). Umgekehrt läßt sich nichts schließen: ein Element \(b\) von \(F(\Phi(Y_0))\) hat ein Urbild \(a\) in \(\Phi(Y_0)\), \(a\) hat ein Bild \(b'\) in \(Y_0\), aber \(b\) kann von \(b'\) verschieden sein und braucht nicht zu \(Y_0\) zu gehören. Wenn aber die Funktion \(f(a)\) in \(A_0\) \emph{eindeutig} ist, so ist \(b=b'\); dann tritt also in der zweiten Formel das Gleichheitszeichen ein:
\[Y_0=F(\Phi(Y_0)).\]

Wir können die obigen Formeln in der Gestalt
\[\begin{aligned} \gD(X,A_0)&\subseteqq\Phi(F(X)),\\ \gD(Y,B_0)&\subseteqq F(\Phi(Y)) \end{aligned}\]
schreiben; in der zweiten tritt das Gleichheitszeichen ein, wenn \(f(a)\) in \(A\) \emph{nicht mehrdeutig} (d. h. wenn sie null- oder eindeutig) ist.

Haben wir ein System oder einen Komplex von Mengen \(X_1\), \(X_2\), \(\ldots\) (Teilmengen von \(A\)), und ist
\[X=\gS(X_1,X_2,\ldots),\quad X'=\gD(X_1,X_2,\ldots)\]
ihre Summe und ihr Durchschnitt, so ist
\[\begin{aligned} F(X)&=\gS(F(X_1),F(X_2),\ldots),\\ F(X')&\subseteqq\gD(F(X_1),F(X_2),\ldots). \end{aligned}\]

Ebenso ist für
\[\begin{gathered} Y=\gS(Y_1,Y_2,\ldots),\quad Y'=\gD(Y_1,Y_2,\ldots)\\ \begin{aligned} \Phi(Y)&=\gS(\Phi(Y_1),\Phi(Y_2),\ldots),\\ \Phi(Y')&\subseteqq\gD(\Phi(Y_1),\Phi(Y_2),\ldots). \end{aligned} \end{gathered}\]

Wir beweisen wieder die zweite Formelgruppe; die Summengleichung ist evident. Ist \(a\) ein Element von \(\Phi(Y')\), so hat \(a\) ein Bild \(b\) in \(Y'\), \(b\) gehört zu allen \(Y_i\) und \(a\) zu allen \(\Phi(Y_i)\). Umgekehrt läßt sich wiederum nichts schließen: ist \(a\) ein Element des rechterhand stehenden Durchschnitts, also ein Element von jedem \(\Phi(Y_i)\), \NFolio{45}so hat \(a\) ein Bild \(b_i\) in \(Y_i\), aber diese Bilder können verschieden sein und brauchen nicht zu \(Y'\) zu gehören. Ist jedoch wieder die Funktion \(f(a)\) in \(A_0\) eindeutig, so sind alle \(b_i\) identisch, \(b_i=b\), und \(b\) gehört zu \(Y'\), also \(a\) zu \(\Phi(Y')\). Es gilt also die Formel
\[\Phi(Y')=\gD(\Phi(Y_1),\Phi(Y_2),\ldots),\]
wenn die Funktion \(f(a)\) in \(A_0\) \emph{eindeutig} oder in \(A\) \emph{nicht mehrdeutig} ist. In diesem Fall ist für \(\gD Y_i=0\) also auch \(\gD\Phi(Y_i)=0\); sind insbesondere die \(Y_i\) paarweise fremd, so sind es auch die \(\Phi(Y_i)\) und die Summenformel lautet dann
\[\Phi(Y_1+Y_2+\ldots)=\Phi(Y_1)+\Phi(Y_2)+\ldots\]

\UnitStart{K3}{1}{Kap. III. Kardinalzahlen oder Mächtigkeiten}{1}
\ChapNo{Drittes Kapitel.}
\ChapTitle{Kardinalzahlen oder Mächtigkeiten.}
\UnitStart{K3-1}{2}{§ 1. Äquivalenz und Kardinalzahl}{2}
\SecTitle{§ 1. Äquivalenz und Kardinalzahl.}
Wenn man eine Menge von Äpfeln mit einer Menge von Birnen in bezug auf die Anzahl der Gegenstände \emph{vergleichen} will, so geschieht dies auf dem primitiven Standpunkt in der Weise, daß man einen Apfel mit einer Birne zusammenlegt, dann einen zweiten Apfel mit einer zweiten Birne, und dieses Verfahren bis zu seinem Ende fortsetzt, d. h. bis die eine von beiden Mengen erschöpft ist. Ist damit gleichzeitig auch die andere erschöpft, so haben wir ebenso viele Äpfel wie Birnen. Das ist nun gar nichts anderes als die Bildung einer Menge von \emph{Paaren} \(p=(a,b)\), worin jeder Apfel \(a\) und jede Birne \(b\) in höchstens einem Paar vorkommt; und gelingt es insbesondere die Paarmenge \(P\) so zu bilden, daß jedes \(a\) und jedes \(b\) in genau einem Paare vorkommt, so haben wir gleiche Anzahl von Äpfeln und Birnen oder (\Go{de-K2-1}{Kap. II, § 1}) die \emph{Äquivalenz} beider Mengen \(A\) und \(B\) konstatiert.

Wenn aber die Äpfel und die Birnen sich an verschiedenen Orten befinden und ein Transport der einen Menge zu der anderen mit Schwierigkeiten verknüpft ist, so wird der erfinderische Menschengeist auf der nächsthöheren Stufe sich einer vermittelnden Menge bequem transportabler Gegenstände, seien es Steine, Muscheln, Holzstücke, bedienen und aus den Äquivalenzen \(A\sim C\), \(B\sim C\) die Äquivalenz \(A\sim B\) erschließen. Endlich aber wird auch dieser Erdenrest noch überwunden und an Stelle der vermittelnden Menge tritt ein System gesprochener, geschriebener oder gedachter \emph{Zeichen}, der \NFolio{46}Zahlzeichen \(1,2,\ldots\) Das \emph{Vergleichen} wird damit zum \emph{Zählen}, und äquivalente Mengen erhalten nun eine gemeinsame Eigenschaft, die Anzahl ihrer Elemente.

Diese Bemerkungen, die weder nach der psychologischen noch nach der kulturgeschichtlichen Seite hin irgendwelchen Anspruch erheben wollen, sollen nur verständlich machen, daß die Äquivalenz die natürliche Grundlage der Vergleichung von Mengen ist und daß mit ihrer Hilfe sogar der anscheinend paradoxe Versuch unternommen werden konnte, auch unendliche Mengen zu zählen.

Wir wissen bereits, daß zwei Mengen, die einer dritten äquivalent sind, auch miteinander äquivalent sind, oder daß die Äquivalenz das transitive Gesetz:
\[\text{aus } A\sim B,\ B\sim C\text{ folgt }A\sim C\]
erfüllt. Mengen eines Systems, die einer gegebenen Menge und damit auch untereinander äquivalent sind, haben etwas Gemeinsames, das im Falle endlicher Mengen die Anzahl der Elemente ist und das man auch im allgemeinen Falle die Anzahl oder \emph{Kardinalzahl} oder \emph{Mächtigkeit} nennt. Über die absolute Beschaffenheit dieses neu eingeführten Etwas kann man allerhand verschiedene Auffassungen hegen. G. \Name{Cantor} definiert die Mächtigkeit einer Menge als den Allgemeinbegriff, der durch Abstraktion von der individuellen Beschaffenheit\Fn{und der Anordnung; von dieser brauchen wir nicht abzusehen, da wir die Ordnung gar nicht als ursprünglichen Bestandteil in den Mengenbegriff aufgenommen haben, sondern umgekehrt aus einer Menge erst durch zusätzliche Bestimmungen eine geordnete Menge hervorgehen lassen. Dies illustriert übrigens unsere Bemerkung (\Go{de-f-32}{S. 32}), daß geordnete Mengen psychologisch früher da sind als ungeordnete.} ihrer Elemente entsteht. B. \Name{Russell} definiert sie geradezu als die Gesamtheit oder Klasse „aller“ mit jener Menge äquivalenten Mengen; dies halten wir bei der uferlosen und antinomischen Beschaffenheit dieser Klasse für bedenklich. Wenn wir analoge Beispiele aus anderen Gebieten der Mathematik herbeiziehen, wird die gegenwärtige Situation nicht klarer; denn wenn wir kongruenten Punktpaaren eine gemeinsame „Entfernung“, parallelen Geraden eine gemeinsame „Richtung“, ähnlichen Figuren eine gemeinsame „Form“ beilegen, so können ja diese Begriffe außerdem wirklich durch Strecken, Winkel oder Zahlen präzisiert werden. Andererseits könnte man den Begriff Mächtigkeit freilich entbehren und alles auf die Betrachtung äquivalenter Mengen beschränken, worunter aber die Bequemlichkeit des Ausdrucks erheblich leiden würde. Übrigens ist darauf aufmerksam zu machen, daß die genannten Schwierigkeiten auch schon bei endlichen Mengen bestehen, wo es ja an verschiedenen Auffassungen des Zahlbegriffes \NFolio{47}durchaus nicht mangelt. Wir werden uns einfach auf den formalen Standpunkt stellen und sagen: einem System von Mengen \(A\) ordnen wir eindeutig ein System von Dingen \(\mathfrak{a}\) zu derart, daß äquivalenten Mengen und nur solchen dasselbe Ding entspricht, d. h. daß aus \(A\sim B\) immer \(\mathfrak{a}=\mathfrak{b}\) folgt und umgekehrt. Diese neuen Dinge oder Zeichen nennen wir Kardinalzahlen oder Mächtigkeiten; wir sagen: \(A\) hat die Mächtigkeit \(\mathfrak{a}\), \(A\) ist von der Mächtigkeit \(\mathfrak{a}\), \(\mathfrak{a}\) ist die Mächtigkeit von \(A\), wohl auch (indem wir \(\mathfrak{a}\) als Zahlwort verwenden) \(A\) hat \(\mathfrak{a}\) Elemente.

Ist \(n\) eine natürliche Zahl\Fn{Die vollständige Mengenlehre hat auch die Theorie der endlichen Mengen ab ovo zu entwickeln, also die gewöhnliche Arithmetik und ihre Erweiterungen zu begründen. Wir verzichten bei unserer Darstellung auf diesen Teil des Programms, der ja auch vor und außerhalb der Mengenlehre genügend behandelt worden ist, und setzen das System der natürlichen, ganzen, rationalen, reellen und komplexen Zahlen als bekannt voraus.}, so ordnen wir einer endlichen, aus \(n\) Elementen bestehenden Menge als Mächtigkeit die Zahl \(n\) zu. Der Nullmenge \(0\) ordnen wir die Zahl \(0\) als Mächtigkeit zu.

Der Menge der natürlichen Zahlen \(1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) geben wir die Mächtigkeit \(\aleph_0\) (gesprochen Alef-Null). Die Mengen dieser Mächtigkeit, die also mit der Menge der natürlichen Zahlen äquivalent oder als \emph{Folgen} verschiedener Elemente darstellbar sind, heißen \emph{abzählbar}, wie bereits erwähnt wurde.

Der Menge der reellen Zahlen oder der damit äquivalenten Menge der Punkte einer geraden Linie geben wir die Mächtigkeit \(\aleph\) (Alef), die auch (mit einem später zu rechtfertigenden Ausdruck) die \emph{Mächtigkeit des Kontinuums} genannt wird.

\UnitStart{K3-2}{2}{§ 2. Vergleichung von Kardinalzahlen}{0}
\SecTitle{§ 2. Vergleichung von Kardinalzahlen.}
Wir haben die Gleichheit von Kardinalzahlen durch die Äquivalenz zugehöriger Mengen definiert. Wenn wir nun zwei nicht äquivalente Mengen \(A\), \(B\), also zwei verschiedene Mächtigkeiten \(\mathfrak{a}\), \(\mathfrak{b}\) haben, ist es dann möglich, die eine von ihnen als die größere, die andere als die kleinere zu charakterisieren? Oder, wie man sich ausdrückt, haben die Kardinalzahlen \emph{Größencharakter}?

Wenn wir eine Menge Äpfel und eine Menge Birnen durch Zusammenlegung zu Paaren vergleichen, so waren ja nur drei Fälle möglich. Entweder werden beide Mengen gleichzeitig erschöpft, oder es bleiben Birnen übrig, oder es bleiben Äpfel übrig. Im ersten Fall ist \(A\sim B\), im zweiten ist \(A\) mit einer echten (d. h. von \(B\) verschiedenen) Teilmenge von \(B\), im dritten \(B\) mit einer echten Teilmenge von \(A\) äquivalent. Für die endlichen Anzahlen \(\mathfrak{a}\), \(\mathfrak{b}\) gilt nach \NFolio{48}der bekannten Bedeutung der Zeichen \(<\) (kleiner) und \(>\) (größer) im ersten Fall \(\mathfrak{a}=\mathfrak{b}\), im zweiten \(\mathfrak{a}<\mathfrak{b}\), im dritten \(\mathfrak{a}>\mathfrak{b}\).

Wollte man nach diesem Vorbild stets, falls \(A\) mit einer echten Teilmenge von \(B\) äquivalent ist, \(\mathfrak{a}<\mathfrak{b}\) definieren, so würde man etwas höchst Unzweckmäßiges begehen, nämlich zulassen, daß eine Kardinalzahl kleiner als sie selbst sein könnte. Unsere Beispiele (\Go{de-K2-1}{Kap. II, § 1}) zeigten ja, daß eine Menge recht wohl mit einer ihrer echten Teilmengen äquivalent sein kann, z. B. die Menge der natürlichen Zahlen \(n\) mit der Menge der Quadratzahlen \(n^2\). Diese Eigenschaft kann offenbar nur unendlichen Mengen zukommen und kommt ihnen, wie wir sehen werden (\Go{de-K3-4}{§ 4}), auch stets zu. Wenn wir also den Zeichen \(=\) \(<\) \(>\) die übliche Bedeutung lassen und insbesondere verlangen wollen, daß von den drei Fällen
\[\mathfrak{a}=\mathfrak{b},\quad \mathfrak{a}<\mathfrak{b},\quad \mathfrak{a}>\mathfrak{b}\]
immer nur einer eintreten kann, so werden wir darauf verzichten müssen, jeder echten Teilmenge von \(A\) eine Kardinalzahl \(<\mathfrak{a}\) zu geben; wir müssen das geheiligte Axiom „totum parte majus“ verletzen, wie wir uns überhaupt darauf gefaßt machen müssen, daß die Rechnung mit unendlichen Kardinalzahlen in vielen Punkten von der mit endlichen abweichen wird, ohne daß darin der geringste Einwand gegen diese unendlichen Zahlen zu erblicken wäre.

Wir sind durch die Vergleichung von Mengen darauf geführt worden, neben einer Menge zugleich ihre Teilmengen in Betracht zu ziehen. Bezeichnet \(A'\) irgend eine Teilmenge (\(0\subseteqq A'\subseteqq A\)) von \(A\), \(B'\) eine von \(B\), so sind zwischen den beiden Mengen offenbar vier Beziehungen möglich, von denen eine und nur eine eintreten muß, die also eine „vollständige Disjunktion“ bilden:
\[\text{Es gibt ein }A'\sim B,\text{ und es gibt ein }B'\sim A.\tag{1}\]
\[\text{Es gibt kein }A'\sim B,\text{ aber es gibt ein }B'\sim A.\tag{2}\]
\[\text{Es gibt ein }A'\sim B,\text{ aber es gibt kein }B'\sim A.\tag{3}\]
\[\text{Es gibt kein }A'\sim B,\text{ und es gibt kein }B'\sim A.\tag{4}\]
Der erste Schritt, den wir zu tun haben, besteht im Nachweis der Äquivalenz \(A\sim B\) im Falle (1). Es gilt nämlich der

\textbf{Satz I} (\emph{Äquivalenzsatz}): \emph{Zwei Mengen, von denen jede einer Teilmenge der anderen äquivalent ist, sind selbst äquivalent.}

Es sei also
\[A'\sim B,\quad B'\sim A\]
und die Behauptung lautet:
\[A\sim B.\]
Vermöge der umkehrbar eindeutigen Beziehung, die zwischen \(B\) und \(A'\) \NFolio{49}besteht, wird die Teilmenge \(B'\) von \(B\) auf eine Teilmenge \(A''\) von \(A'\) abgebildet, so daß also
\[A\supseteqq A'\supseteqq A'',\quad A''\sim B'\sim A.\]
Die Behauptung kann in der Form \(A\sim A'\) und damit der ganze Satz in der Form ausgesprochen werden:

Wenn \(A\supseteqq A'\supseteqq A''\) und \(A\sim A''\), so ist auch \(A\sim A'\), oder: ist \(A\) mit einer Teilmenge \(A''\) äquivalent, so ist es auch mit jeder Teilmenge \(A'\) zwischen \(A\) und \(A''\) äquivalent (d. h. die in \(A\) enthalten ist und \(A''\) enthält).

Setzen wir noch
\[A''=P,\quad A'-A''=Q,\quad A-A'=R,\]
so lautet der zu beweisende Satz: ist \(P+Q+R\sim P\), so ist auch \(P+Q\sim P\).

Wir nehmen alle drei Mengen \(P,Q,R\supset 0\) an, da in jedem anderen Falle der Satz trivial ist.

Bei der umkehrbar eindeutigen Abbildung zwischen \(P+Q+R\) und \(P\) wird jeder Teilmenge \(X\) von \(P+Q+R\) eine Teilmenge \(Y=f(X)\) von \(P\) zugeordnet, und nach den Bemerkungen in \Go{de-K2-4}{Kap. II, § 4} ist
\[f(X_1+X_2+\ldots)=f(X_1)+f(X_2)+\ldots\]
Wir haben daher:
\[\begin{gathered} \begin{aligned} P&=f(P+Q+R)=f(P)+f(Q)+f(R)=P_1+Q_1+R_1\\ P_1&=f(P_1+Q_1+R_1)=f(P_1)+f(Q_1)+f(R_1)=P_2+Q_2+R_2\\ P_2&=f(P_2+Q_2+R_2)=f(P_2)+f(Q_2)+f(R_2)=P_3+Q_3+R_3 \end{aligned}\\ \text{usw.,} \end{gathered}\]
wobei
\[P_1=f(P),\quad P_2=f(P_1),\quad P_3=f(P_2),\ldots\]
(und analog für die anderen Mengen) gesetzt ist.

\Figs{\HF{3}}
Hierbei ist \(P\supset P_1\supset P_2\supset\ldots\). Sei nun
\[P_\omega=\gD(P,P_1,P_2,\ldots).\]
Ein Element \(p\) von \(P\) gehört dann entweder allen \(P_n\) (\(n=1,2,\ldots\)) an, also zu \(P_\omega\), oder, wenn nicht, so gibt es eine kleinste Zahl \(n\) derart, daß \(p\) nicht mehr zu \(P_n\), aber noch zu \(P_{n-1}\), also zu
\[P_{n-1}-P_n=Q_n+R_n\] \NFolio{50}gehört (\(P_0=P\) gesetzt). Es ist also
\[\begin{aligned} P&=P_\omega+\sum_n(P_{n-1}-P_n)\\ &=P_\omega+\sum_n(Q_n+R_n). \end{aligned}\]
Nach dem assoziativen Gesetz und dem der Summenäquivalenz folgt daraus
\[\begin{aligned} P&=P_\omega+Q_1+R_1+Q_2+R_2+Q_3+R_3+\ldots\\ &\sim P_\omega+Q+R_1+Q_1+R_2+Q_2+R_3+\ldots\\ &=Q+P, \end{aligned}\]
also \(P\sim P+Q\), was zu beweisen war.

Dieser Beweis ist von F. \Name{Bernstein} gegeben worden. Von demjenigen in der Anmerkung \Go{de-f-47}{S. 47} bezeichneten Standpunkt aus, der auch die Theorie der endlichen Mengen in die Mengenlehre verweist, würde man einen so grundlegenden Satz \emph{vor} der Einführung der natürlichen Zahlenreihe in der folgenden Art nach E. \Name{Zermelo} beweisen. Nennen wir, für den Augenblick, \(X\) eine „normale“ Teilmenge von \(P+Q+R\), wenn sie \(Q\) und ihre Bildmenge \(f(X)\) umfaßt, welche Bedingung wegen \(f(X)\subseteqq P\) durch
\[X\supseteqq f(X)+Q\]
ausgedrückt wird. Man sieht unmittelbar, daß \(X'=f(X)+Q\) wieder eine normale Teilmenge ist, daß der Durchschnitt beliebig vieler normaler Teilmengen wieder normal ist, und daß es normale Teilmengen gibt, z. B. \(P+Q+R\). Ist jetzt \(X\) der Durchschnitt aller normalen Teilmengen, oder die \emph{kleinste} normale Teilmenge, so muß nach dem Gesagten
\[X=f(X)+Q\]
sein, und setzt man mit Rücksicht auf \(f(X)\subseteqq P\)
\[P=Y+f(X),\]
so ist
\[\begin{aligned} P+Q&=Y+f(X)+Q=Y+X\\ &\sim Y+f(X)=P. \end{aligned}\]
Um beide Beweise in Zusammenhang zu bringen, genügt die Bemerkung, daß eine normale Teilmenge ihre eigene Bildmenge, also auch die jeder ihrer Teilmengen enthalten soll; da sie \(Q\) enthalten soll, enthält sie auch \(f(Q)=Q_1\), \(f(Q_1)=Q_2\) usw. und die kleinste normale Teilmenge ist
\[X=Q+Q_1+Q_2+\ldots\]
Nach dem Beweise des Äquivalenzsatzes kehren wir zu der obigen vierfachen Disjunktion zurück.

Im Falle (1) ist also \(\mathfrak{a}=\mathfrak{b}\).

Im Falle (2) definieren wir \(\mathfrak{a}<\mathfrak{b}\).

Im Falle (3) definieren wir \(\mathfrak{a}>\mathfrak{b}\).

\NFolio{51}Hiermit hätten wir zwar erreicht, daß diese drei Beziehungen einander ausschließen, also höchstens eine von ihnen eintreten kann; aber es ist noch nicht erreicht, daß von ihnen wirklich eine eintreten \emph{muß}, denn es ist mit der Möglichkeit des vierten Falles zu rechnen, in welchem uns nichts übrig bliebe, als die beiden Mengen \(A,B\) und ihre Mächtigkeiten für \emph{unvergleichbar} zu erklären (was wir vorläufig durch das Zeichen \(\mathfrak{a}\parallel\mathfrak{b}\) ausdrücken wollen). Bei den endlichen Mengen ist der vierte Fall ausgeschlossen, da die Bildung von Paaren eben zu einem Ende kommen muß und die eine Menge dann auf eine Teilmenge der anderen eineindeutig bezogen ist. Erst später, in der Lehre von den \emph{wohlgeordneten} Mengen, werden wir allgemein zeigen können, daß der vierte Fall überhaupt ausgeschlossen ist und die vierfache Disjunktion also in eine dreifache, in die Trichotomie
\[\mathfrak{a}=\mathfrak{b}\text{ oder }\mathfrak{a}<\mathfrak{b}\text{ oder }\mathfrak{a}>\mathfrak{b}\]
übergeht. Vorläufig können wir uns das höchstens in einer undeutlichen Weise plausibel machen, indem wir sagen: man nehme ein Element \(a_1\) und ein Element \(b_1\), die zu einem Paar \(p_1\) vereinigt werden, dann ein zweites Element \(a_2\) und ein zweites Element \(b_2\), ein drittes Element \(a_3\) und ein drittes Element \(b_3\) usw. Kommt man hierbei nicht zu Ende, kann man also für jede natürliche Zahl \(n\) ein Paar \(p_n=(a_n,b_n)\) bilden, ohne eine der Mengen zu erschöpfen, so muß man das Verfahren weiter fortsetzen. Aber eben diese Fortsetzung über die Folge der natürlichen Zahlen hinaus, bis zur Aufzehrung einer der beiden Mengen, ist hier noch eine ganz nebelhafte Forderung und muß in einer erst später zu präzisierenden Anordnung geschehen.

Ist \(A\) einer Teilmenge von \(B\) äquivalent, tritt also der Fall (1) oder (2) ein, so schreiben wir
\[\mathfrak{a}\leqq\mathfrak{b},\]
welche Formel also bedeutet, daß entweder \(\mathfrak{a}=\mathfrak{b}\) oder \(\mathfrak{a}<\mathfrak{b}\).

Ist
\[\mathfrak{a}=\mathfrak{b},\quad \mathfrak{a}<\mathfrak{b},\quad \mathfrak{a}>\mathfrak{b},\quad (\mathfrak{a}\parallel\mathfrak{b}),\]
so ist
\[\mathfrak{b}=\mathfrak{a},\quad \mathfrak{b}>\mathfrak{a},\quad \mathfrak{b}<\mathfrak{a},\quad (\mathfrak{b}\parallel\mathfrak{a}).\]

Aus \(\mathfrak{a}=\mathfrak{b}\), \(\mathfrak{b}\varrho\mathfrak{c}\) folgt \(\mathfrak{a}\varrho\mathfrak{c}\), wenn \(\varrho\) eine der vier Relationen ist.

Aus \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{b}<\mathfrak{c}\) folgt \(\mathfrak{a}<\mathfrak{c}\) (transitives Gesetz).

\UnitStart{K3-3}{2}{§ 3. Summe, Produkt, Potenz}{0}
\SecTitle{§ 3. Summe, Produkt, Potenz.}
Wir hatten gesehen, daß \(\gS(A,B)\) und \(\gD(A,B)\) bei Ersetzung von \(A,B\) durch äquivalente Mengen ihrerseits nicht in äquivalente Mengen überzugehen brauchen. Wohl aber ist \(A+B\sim A'+B'\), falls \(A\sim A'\), \(B\sim B'\) und \(A\) mit \(B\), \(A'\) mit \(B'\) keine gemeinsamen Elemente hat.

\NFolio{52}Wir definieren daher die Summe \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}\) zweier Kardinalzahlen \(\mathfrak{a}\), \(\mathfrak{b}\) als Mächtigkeit einer Menge \(A+B\), wenn \(A\) und \(B\) irgend zwei \emph{fremde} Mengen von den Mächtigkeiten \(\mathfrak{a}\) und \(\mathfrak{b}\) sind. Nach dem eben bemerkten ist \(\mathfrak{a}+\mathfrak{b}\) nur von \(\mathfrak{a}\) und \(\mathfrak{b}\), nicht von den gewählten Mengen \(A\) und \(B\) abhängig.

Allgemein: sind den Elementen \(i\) einer Menge \(J\) Kardinalzahlen \(\mathfrak{a}_i\) zugeordnet (die also einen Komplex mit dem Argument \(J\) bilden), so verstehen wir unter der \emph{Summe}
\[\sum_i^J\mathfrak{a}_i=\mathfrak{a}_i+\mathfrak{a}_k+\mathfrak{a}_l+\ldots\]
die Mächtigkeit der Mengensumme
\[\sum_i^J A_i=A_i+A_k+A_l+\ldots,\]
wo die \(A_i\) \emph{paarweise fremde} Mengen von den Mächtigkeiten \(\mathfrak{a}_i\) sind. Die Zahlensumme hängt von der Wahl dieser Mengen nicht ab, da die Mengensumme bei Ersetzung der \(A_i\) durch äquivalente, wieder paarweise fremde Mengen in eine äquivalente Summe übergeht. Das kommutative und assoziative Gesetz ist aus \Go{de-K2-3}{Kap. II, § 3} unmittelbar zu entnehmen.

\emph{Beispiele.} In \Go{de-K1-8}{Kap. I, § 8} sahen wir, daß eine Folge mit einer endlichen Menge oder einer Folge sich wieder zu einer Folge vereinigen läßt. Das gibt also die Gleichungen (\(n\) eine natürliche Zahl)
\[\aleph_0+n=\aleph_0+\aleph_0=\aleph_0,\]
die ersten Beispiele jener in Aussicht gestellten Abweichungen zwischen endlichen und unendlichen Zahlen. Das unendliche \(\aleph_0\) wird also durch Hinzufügung des endlichen \(n\) gar nicht vermehrt; aber selbst durch Hinzufügung seiner selbst wird es nicht vergrößert. Aus den weiteren Überlegungen des zitierten Paragraphen oder unter Anwendung des assoziativen Gesetzes finden wir weiter
\[\aleph_0+\aleph_0+\aleph_0=(\aleph_0+\aleph_0)+\aleph_0=\aleph_0+\aleph_0=\aleph_0\]
und allgemein
\[\sum_i^{\{1,\ldots,n\}}\aleph_0=\aleph_0+\aleph_0+\ldots+\aleph_0=\aleph_0.\]
Aber selbst eine \emph{Folge} von Folgen oder endlichen Mengen \(\supset 0\) gibt durch Vereinigung wieder eine Folge. Ordnen wir also jeder natürlichen Zahl \(i\) eine Kardinalzahl \(\mathfrak{a}_i\) zu, die entweder eine natürliche Zahl oder \(=\aleph_0\) ist, so ist
\[\mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots=\aleph_0,\]
z. B.
\[\begin{aligned} 1+1+1+\ldots&=\aleph_0,\\ 2+2+2+\ldots&=\aleph_0,\\ 1+2+3+\ldots&=\aleph_0,\\ \aleph_0+\aleph_0+\aleph_0+\ldots&=\aleph_0. \end{aligned}\]

\NFolio{53}Als \emph{Produkt}
\[\gP_i^J\mathfrak{a}_i=\mathfrak{a}_i\mathfrak{a}_k\mathfrak{a}_l\ldots\]
definieren wir die Mächtigkeit des Mengenprodukts
\[\gP_i^J A_i=A_iA_kA_l\ldots,\]
worin \(A_i\) eine Menge der Mächtigkeit \(\mathfrak{a}_i\) ist. Wiederum ist die Wahl dieser Mengen gleichgültig.

Insbesondere ist \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) die Mächtigkeit jedes Produkts\Fn{mit beliebigem, aus zwei Elementen bestehenden Argument.} \(AB\) oder der Menge der geordneten Paare \((a,b)\).

Die Summe \(\sum_i^J\mathfrak{a}_i\) geht, wenn alle \(\mathfrak{a}_i=\mathfrak{a}\), in das Produkt \(\mathfrak{a}\mathfrak{i}\) über (\(\mathfrak{i}\) die Mächtigkeit von \(J\)).

Wir begnügen uns, bezüglich dieser Tatsachen sowie bezüglich des kommutativen, assoziativen und distributiven Gesetzes (zwischen Summe und Produkt) an die entsprechenden Formeln in \Go{de-K2-3}{Kap. II, § 3} zu erinnern.

Als \emph{Potenz} \(\mathfrak{a}^{\mathfrak{i}}\) definieren wir die Mächtigkeit von \(A^J\), wenn \(A,J\) von der Mächtigkeit \(\mathfrak{a},\mathfrak{i}\) sind --- wobei die Wahl dieser Mengen wieder gleichgültig ist.

Das Produkt \(\gP_i^J\mathfrak{a}_i\) geht, wenn alle \(\mathfrak{a}_i=\mathfrak{a}\), in die Potenz \(\mathfrak{a}^{\mathfrak{i}}\) über.

Aus dem mehrfach zitierten \Go{de-K2-3}{Kap. II, § 3} entnehmen wir die Potenzgesetze:
\[\begin{aligned} \mathfrak{a}^{\mathfrak{b}_1}\cdot\mathfrak{a}^{\mathfrak{b}_2}\ldots&=\mathfrak{a}^{\mathfrak{b}_1+\mathfrak{b}_2+\cdots},\\ (\mathfrak{a}^{\mathfrak{b}})^{\mathfrak{c}}&=\mathfrak{a}^{\mathfrak{b}\mathfrak{c}},\\ \mathfrak{a}_1^{\mathfrak{b}}\cdot\mathfrak{a}_2^{\mathfrak{b}}\ldots&=(\mathfrak{a}_1\mathfrak{a}_2\ldots)^{\mathfrak{b}}. \end{aligned}\]

\emph{Beispiele.}
\[\begin{aligned} 2\aleph_0&=\aleph_0+\aleph_0=\aleph_0,\\ 3\aleph_0&=\aleph_0+\aleph_0+\aleph_0=\aleph_0,\\ n\aleph_0&=\aleph_0+\aleph_0+\ldots+\aleph_0=\aleph_0. \end{aligned}\]

Die Verwandlung einer Doppelfolge in eine einfache gibt
\[\aleph_0\aleph_0=\aleph_0+\aleph_0+\aleph_0+\ldots=\aleph_0,\]
also
\[\aleph_0^2=\aleph_0\aleph_0=\aleph_0,\]
ebenso
\[\begin{aligned} \aleph_0^3&=\aleph_0\aleph_0\aleph_0=\aleph_0,\\ \aleph_0^n&=\aleph_0\aleph_0\ldots\aleph_0=\aleph_0. \end{aligned}\]

Durchläuft \(i\) die natürlichen Zahlen, so ist
\[\gP_i\mathfrak{a}_i=\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\] \NFolio{54}die Mächtigkeit der Menge aller Elementenkomplexe oder Folgen \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\), wo jedes \(a_i\) eine Menge \(A_i\) der Mächtigkeit \(\mathfrak{a}_i\) durchläuft; sind alle diese Mächtigkeiten gleich (\(\mathfrak{a}_i=\mathfrak{a}\)), so entsteht die Potenz
\[\gP_i\mathfrak{a}=\mathfrak{a}\mathfrak{a}\mathfrak{a}\ldots=\mathfrak{a}^{\aleph_0}.\]
Z. B. ist \(2^{\aleph_0}\) die Mächtigkeit der Menge aller Folgen, die aus zwei Elementen, etwa den Ziffern \(0,1\) gebildet sind; \(10^{\aleph_0}\) die der Menge aller Folgen, die aus \(10\) Elementen, etwa den Ziffern \(0,\penalty300 1,\penalty300 \ldots,\penalty300 9\) gebildet sind, oder, wenn man jeder solchen Folge \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\) den Dezimalbruch
\[0{,}a_1a_2a_3\ldots=\frac{a_1}{10}+\frac{a_2}{10^2}+\frac{a_3}{10^3}+\ldots\]
zuordnet, so ist \(10^{\aleph_0}\) die Mächtigkeit der Menge dieser Dezimalbrüche, wobei zwei Dezimalbrüche auch dann noch als verschieden anzusehen sind, wenn sie dieselbe reelle Zahl darstellen (z. B. \(0{,}4999\ldots\) und \(0{,}5000\ldots\)).

Die Mächtigkeit der Menge aller Folgen natürlicher Zahlen ist
\[\aleph_0^{\aleph_0}=\aleph_0\aleph_0\aleph_0\ldots\]

Hat \(A\) die Mächtigkeit \(\mathfrak{a}\), so hat die Menge aller Teilmengen von \(A\) die Mächtigkeit \(2^{\mathfrak{a}}\) (\Go{de-K2-2}{Kap. II, § 2}, Schluß).

\UnitStart{K3-4}{2}{§ 4. Ungleichungen zwischen Mächtigkeiten}{0}
\SecTitle{§ 4. Ungleichungen zwischen Mächtigkeiten.}
Unsere Kenntnisse in bezug auf die Vergleichung von Kardinalzahlen sind noch sehr gering; wir stellen hier die bezüglichen Sätze zusammen.

Zunächst folgt aus der Definition von Summe und Produkt unmittelbar, daß bei gleichem Argument
\[\begin{gathered} \sum_i\mathfrak{a}_i\leqq\sum_i\mathfrak{b}_i,\\ \gP_i\mathfrak{a}_i\leqq\gP_i\mathfrak{b}_i \end{gathered}\]
ist, falls, für jedes \(i\), \(\mathfrak{a}_i\leqq\mathfrak{b}_i\) ist. Selbst wenn, für jedes \(i\), \(\mathfrak{a}_i<\mathfrak{b}_i\) ist, darf in diesen Formeln das Gleichheitszeichen nicht ausgeschlossen werden,\Fn{Vgl. dagegen den Satz IV.} wie für die Summen das Beispiel (\(i=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\))
\[\sum_i 1=\sum_i 2=\aleph_0\]
lehrt; wir werden nachher sehen, daß auch \(\gP_i 2=\gP_i 3\) ist (\Go{de-K3-5}{§ 5}, (1)).

Insbesondere ist
\[\begin{aligned} \mathfrak{a}&=\mathfrak{a}+0\leqq\mathfrak{a}+\mathfrak{b},\\ \mathfrak{a}&=\mathfrak{a}.1\leqq\mathfrak{a}\mathfrak{b}\quad\text{ für }\quad\mathfrak{b}>0. \end{aligned}\]

Ein Produkt verschwindet nur, wenn einer seiner Faktoren verschwindet. Denn der Mengenkomplex \((A_1,A_2,\ldots)\) enthält, wenn alle \(A_i\supset 0\), mindestens einen Elementenkomplex \((a_1,a_2,\ldots)\).

\NFolio{55}Mit Hilfe des assoziativen Gesetzes kann man auch Summen und Produkte verschiedener Argumente vergleichen. Z. B. ist
\[\begin{gathered} \sum_i^{J_1+J_2}\mathfrak{a}_i=\sum_i^{J_1}\mathfrak{a}_i+\sum_i^{J_2}\mathfrak{a}_i\geqq\sum_i^{J_1}\mathfrak{a}_i,\\ \gP_i^{J_1+J_2}\mathfrak{a}_i=\gP_i^{J_1}\mathfrak{a}_i.\gP_i^{J_2}\mathfrak{a}_i\geqq\gP_i^{J_1}\mathfrak{a}_i, \end{gathered}\]
letzteres nur, falls, für jedes Element \(i\) von \(J_2\), \(\mathfrak{a}_i>0\).

Für Potenzen folgt daraus:
\[\mathfrak{a}^{\mathfrak{i}}\leqq(\mathfrak{a}+\mathfrak{b})^{\mathfrak{i}},\quad \mathfrak{a}^{\mathfrak{i}}\leqq\mathfrak{a}^{\mathfrak{i}+\mathfrak{k}}.\]

Weiter beweisen wir jetzt folgende Sätze:

I. \emph{Jede unendliche Mächtigkeit ist \(\geqq\aleph_0\); d. h. jede unendliche Menge enthält eine abzählbare Teilmenge.}

Denn die unendliche Menge \(A\) enthält mindestens ein Element \(a_1\); die Menge \(A_1=A-\{a_1\}\) ist noch unendlich und enthält wieder ein Element \(a_2\), das von \(a_1\) verschieden ist; die Menge
\[A_2=A_1-\{a_2\}=A-\{a_1,a_2\}\]
enthält wieder ein von \(a_1\), \(a_2\) verschiedenes Element \(a_3\) usw. Da für jede natürliche Zahl \(n\) die Menge \(A_n=A-\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\}\) noch unendlich ist und ein weiteres Element \(a_{n+1}\) enthält, so enthält \(A\) die Menge \(\{a_1,a_2,\ldots\}\), die mit der Menge \(\{1,2,\ldots\}\) der natürlichen Zahlen äquivalent ist.\Fn{Hierzu ist der spätere Beweis (\Go{de-K5}{Kap. V}) zu vergleichen, daß jede Menge wohlgeordnet werden kann.}

Mit Rücksicht auf I kann \(\aleph_0\) als \emph{kleinste} unendliche Mächtigkeit bezeichnet werden; man nennt es auch die \emph{erste Mächtigkeit.}

Jede unendliche Teilmenge einer abzählbaren Menge (z. B. die Menge der Primzahlen) ist abzählbar. Denn ihre Mächtigkeit ist \(\leqq\aleph_0\), nach I aber auch \(\geqq\aleph_0\), also nach dem Äquivalenzsatz \(=\aleph_0\).

Jede unendliche Menge \(A\) kann nach dem Obigen in der Gestalt
\[A=B+C\]
dargestellt werden, wo \(C=\{c_1,c_2,\ldots\}\) eine abzählbare Menge ist. Oder jede unendliche Mächtigkeit \(\mathfrak{a}\) kann in der Form
\[\mathfrak{a}=\mathfrak{b}+\aleph_0\]
dargestellt werden. Es folgt daraus für jede natürliche Zahl \(n\)
\[\mathfrak{a}+n=(\mathfrak{b}+\aleph_0)+n=\mathfrak{b}+(\aleph_0+n)=\mathfrak{b}+\aleph_0=\mathfrak{a},\]
ebenso
\[\mathfrak{a}+\aleph_0=(\mathfrak{b}+\aleph_0)+\aleph_0=\mathfrak{b}+(\aleph_0+\aleph_0)=\mathfrak{b}+\aleph_0=\mathfrak{a};\]
jede unendliche Kardinalzahl bleibt also bei Hinzufügung einer endlichen oder von \(\aleph_0\) ungeändert.

\NFolio{56}\emph{Jede unendliche Menge ist einer echten Teilmenge äquivalent.} Z. B. ist ja bei der obigen Zerlegung
\[\begin{aligned} A&=B+\{c_1,c_2,c_3,\ldots\}\\ &\sim B+\{c_2,c_3,c_4,\ldots\}\\ &\sim B+\{c_2,c_4,c_6,\ldots\} \end{aligned}\]
und dergl. Umgekehrt ist eine Menge, die einer echten Teilmenge äquivalent ist, notwendig unendlich, d. h. nicht endlich. Nach dem Vorgang von R. \Name{Dedekind} wird die Äquivalenz mit einer echten Teilmenge bisweilen als \emph{Definition} der unendlichen Mengen gewählt.

Entfernt man von einer unendlichen Menge \(A\) endlich viele Elemente, so bleibt eine mit \(A\) äquivalente Menge. Denn ist
\[\mathfrak{a}=\mathfrak{b}+n,\]
so ist mit \(\mathfrak{a}\) auch \(\mathfrak{b}\) unendlich, also nach dem vorigen
\[\mathfrak{b}=\mathfrak{b}+n=\mathfrak{a}.\]

Entfernt man von einer \emph{unabzählbaren}\Fn{Darunter verstehen wir eine \emph{unendliche}, nicht abzählbare Menge.} Menge \(A\) eine abzählbare Menge, so bleibt eine mit \(A\) äquivalente Menge. Denn ist
\[\mathfrak{a}=\mathfrak{b}+\aleph_0,\]
so ist unter den gemachten Voraussetzungen \(\mathfrak{b}\) unendlich, also
\[\mathfrak{b}=\mathfrak{b}+\aleph_0=\mathfrak{a}.\]

II. \emph{Es ist stets \(2^{\mathfrak{a}}>\mathfrak{a}\), d. h. die Menge der Teilmengen einer Menge \(A\) ist von größerer Mächtigkeit als \(A\) selbst.}

Bezeichnet \(\mathfrak{A}\) das System der Teilmengen von \(A\), so ist zunächst \(A\) einem Teilsystem von \(\mathfrak{A}\) äquivalent, denn jedem Element \(a\) entspricht umkehrbar eindeutig die aus diesem einen Element \(a\) bestehende Teilmenge \(\{a\}\). Jedenfalls ist also \(\mathfrak{a}\leqq 2^{\mathfrak{a}}\).

Daß aber nicht \(\mathfrak{a}=2^{\mathfrak{a}}\) sein kann (also \(\mathfrak{a}<2^{\mathfrak{a}}\) sein muß), zeigen wir so: ist \(\mathfrak{A}'\) ein mit \(A\) äquivalentes System von Teilmengen (\(\mathfrak{A}'\subseteqq\mathfrak{A}\), \(\mathfrak{A}'\sim A\)), so kann \(\mathfrak{A}'\) nicht mit dem ganzen System \(\mathfrak{A}\) identisch sein. In der Tat, es entspreche umkehrbar eindeutig jedem Element \(a\) eine Teilmenge \(A_a\), und die letzteren bilden also das System \(\mathfrak{A}'\). Die Menge
\[B=A-\sum_a^A\gD(\{a\},A_a)\]
ist dann eine Teilmenge von \(A\) und besteht aus denjenigen Elementen \(a\), die nicht Elemente der zugehörigen Menge \(A_a\) sind; d. h. gehört \(a\) zu \(A_a\), so gehört es nicht zu \(B\), und gehört \(a\) nicht zu \(A_a\), so gehört es zu \(B\). Infolgedessen ist \(B\) von jedem \(A_a\) verschieden und gehört dem System \(\mathfrak{A}'\) nicht an.

Hiermit erkennen wir, daß nicht etwa alle unendlichen Mengen \NFolio{57}von gleicher Mächtigkeit sind; das Unendliche ist nicht schlechthin die indifferente Negation des Endlichen, sondern wie dieses der Abstufung fähig. Wir erhalten aus einer unendlichen Mächtigkeit \(\mathfrak{a}\) (z. B. \(\aleph_0\)) der Reihe nach höhere, indem wir bilden
\[\begin{aligned} \mathfrak{a}_1&=2^{\mathfrak{a}}>\mathfrak{a},\\ \mathfrak{a}_2&=2^{\mathfrak{a}_1}>\mathfrak{a}_1,\\ \mathfrak{a}_3&=2^{\mathfrak{a}_2}>\mathfrak{a}_2\text{ usw.} \end{aligned}\]

Übrigens gilt der Satz auch für endliche Kardinalzahlen, z. B.
\[\begin{aligned} 1&=2^0>0,\\ 2&=2^1>1,\\ 4&=2^2>2,\\ 8&=2^3>3\text{ usw.} \end{aligned}\]

III. \emph{Ist \((\mathfrak{a}_i,\mathfrak{a}_k,\ldots)\) ein Komplex von Kardinalzahlen, worin zu jeder Kardinalzahl \(\mathfrak{a}_i\) eine größere \(\mathfrak{a}_k>\mathfrak{a}_i\) vorhanden ist, so ist die Summe}
\[\sum_i\mathfrak{a}_i\]
\emph{größer als jede Zahl des Komplexes.}

In der Tat ist ja
\[\sum_i\mathfrak{a}_i\geqq\mathfrak{a}_k>\mathfrak{a}_i.\]

Das gleiche gilt von einer \emph{Menge} von Kardinalzahlen; eine solche Menge umfaßt also niemals alle Kardinalzahlen, und die Gesamtheit aller Kardinalzahlen kann nicht als Menge angesehen werden (vgl. \Go{de-K1-1}{Kap. I, § 1}).

Danach kommt der Prozeß des Aufsteigens zu immer höheren Mächtigkeiten nie zum Abschluß. Haben wir z. B. aus einer Mächtigkeit \(\mathfrak{a}\) nach der vorhin angegebenen Methode die Folge aufsteigender Mächtigkeiten
\[\mathfrak{a}<\mathfrak{a}_1<\mathfrak{a}_2<\ldots\]
gebildet, so ist
\[\mathfrak{b}=\mathfrak{a}+\mathfrak{a}_1+\mathfrak{a}_2+\ldots\]
eine Mächtigkeit über allen \(\mathfrak{a}_i\), mit der nun wieder \(2^{\mathfrak{b}}>\mathfrak{b}\) usf. gebildet werden kann.

IV. (Satz von J. \Name{König}.) \emph{Sind \((\mathfrak{a}_1,\penalty300 \mathfrak{a}_2,\penalty300 \ldots,\penalty300 \mathfrak{a}_i,\penalty300 \ldots)\) und \((\mathfrak{b}_1,\penalty300 \mathfrak{b}_2,\penalty300 \ldots,\penalty300 \mathfrak{b}_i,\penalty300 \ldots)\) zwei Zahlenkomplexe desselben Arguments und ist, für jedes \(i\), \(\mathfrak{a}_i<\mathfrak{b}_i\), so ist}
\[\sum_i\mathfrak{a}_i<\gP_i\mathfrak{b}_i.\]

Beweis. Die Summe ist die Mächtigkeit einer Menge
\[S=\sum_i A_i=A_1+A_2+\ldots+A_i+\ldots,\] \NFolio{58}wo die \(A_i\) paarweise fremde Mengen der Mächtigkeit \(\mathfrak{a}_i\) sind, das Produkt die Mächtigkeit einer Menge
\[P=\gP_i B_i=B_1B_2\ldots B_i\ldots,\]
wo die \(B_i\) Mengen der Mächtigkeit \(\mathfrak{b}_i\) sind. \(A_i\) ist hierbei einer Teilmenge von \(B_i\) äquivalent, und wegen der Ersetzbarkeit der \(A_i\) oder \(B_i\) durch äquivalente Mengen können wir \(A_i\subset B_i\),
\[B_i=A_i+C_i\]
annehmen, wo \(C_i\supset 0\), weil sonst \(\mathfrak{a}_i=\mathfrak{b}_i\) sein würde.

Die Elemente von \(P\) sind die verschiedenen Elementkomplexe
\[p=(b_1,b_2,\ldots,b_i,\ldots),\]
wo \(\mathfrak{b}_i\)\Sic{h06} die Menge \(B_i\) zu durchlaufen hat.

Zunächst ist nun \(S\) einer Teilmenge von \(P\) äquivalent, also
\[\sum_i\mathfrak{a}_i\leqq\gP_i\mathfrak{b}_i.\]
Dann\Sic{h07} versteht man unter \(c_i\) ein bestimmtes, festes Element von \(C_i\), während \(a_i\) die sämtlichen Elemente von \(A_i\) durchlaufen soll, so bilden die Komplexe
\[\begin{gathered} (a_1,c_2,c_3,\ldots,c_i,\ldots)\\ (c_1,a_2,c_3,\ldots,c_i,\ldots)\\ \ldots\\ (c_1,c_2,c_3,\ldots,a_i,\ldots)\\ \ldots \end{gathered}\]
Mengen, die resp. mit \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_i,\penalty300 \ldots\) äquivalent und paarweise fremd sind, da ja z. B. wegen \(a_1\neq c_1\), \(a_2\neq c_2\) kein Komplex der ersten Zeile mit einem der zweiten Zeile übereinstimmen kann. Die Menge aller dieser Komplexe ist also eine mit
\[A_1+A_2+\ldots+A_i+\ldots=S\]
äquivalente Teilmenge von \(P\).

Daß andererseits nicht \(S\sim P\) sein kann, zeigen wir wieder so: \(Q\) sei eine mit \(S\) äquivalente Teilmenge von \(P\) (\(Q\subseteqq P\), \(Q\sim S\)), dann kann \(Q\) nicht mit der ganzen Menge \(P\) identisch sein. Vermöge der umkehrbar eindeutigen Beziehung zwischen \(S\) und \(Q\) entspricht jedem \(A_i\) eine äquivalente Teilmenge \(Q_i\) von \(Q\), und es ist
\[Q=Q_1+Q_2+\ldots+Q_i+\ldots\]

Es sei \(p=(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_i,\penalty300 \ldots)\) ein zu \(Q_i\) gehöriger Komplex, und wir fassen insbesondere das dem Index \(i\) entsprechende Element \(b_i\) ins Auge. Wegen \(A_i\sim Q_i\) entspricht jedem Element \(a_i\) von \(A_i\) ein solches Element \(b_i\), jedem Element \(a_i'\) von \(A_i\) wieder ein Element \(b_i'\), das von \(b_i\) nicht notwendig verschieden ist. Diese sämtlichen Elemente \(b_i\) bilden also, wenn \(p\) die Menge \(Q_i\) durchläuft, eine Menge \(D_i\) \NFolio{59}\(\subseteqq B_i\)\Sic{h08}), deren Elemente eindeutig, nicht notwendig umkehrbar eindeutig, den Elementen \(a_i\) entsprechen, und deren Mächtigkeit also \(\mathfrak{d}_i\leqq\mathfrak{a}_i\). Setzt man also jetzt
\[B_i=D_i+E_i,\]
so ist \(E_i\supset 0\), da sonst \(\mathfrak{b}_i\leqq\mathfrak{a}_i\) wäre. Wählt man nun endlich aus jeder Menge \(E_i\) beliebig ein Element \(e_i\), so ist
\[(e_1,e_2,\ldots,e_i,\ldots)\]
ein Elementenkomplex, der nicht zu \(Q_i\) gehört, da ein zu \(Q_i\) gehöriger Komplex von der Form
\[(b_1,b_2,\ldots,d_i,\ldots)\]
und \(d_i\neq e_i\) ist. Da dies für jedes \(i\) gilt, so gehört jener Komplex auch nicht zu \(Q=\sum_i Q_i\), und \(Q\) ist demnach nicht mit \(P\) identisch.

Man kann den Satz II als Spezialfall dieses Satzes IV auffassen. In der Tat ist ja
\[\mathfrak{a}=\sum_a^A 1<\gP_a^A 2=2^{\mathfrak{a}},\]
z. B.
\[\aleph_0=1+1+1+\ldots<2.2.2.\ldots=2^{\aleph_0}.\]

Eine andere Anwendung bezieht sich auf die Summe \(\mathfrak{a}=\mathfrak{a}_1+\mathfrak{a}_2+\ldots\) und das Produkt \(\mathfrak{b}=\mathfrak{a}_1\mathfrak{a}_2\ldots\) einer aufsteigenden Folge von Mächtigkeiten, wo
\[0<\mathfrak{a}_1<\mathfrak{a}_2<\ldots.\]
Man hat hier
\[\mathfrak{a}_n<\mathfrak{a}_{n+1}<\mathfrak{a},\]
also
\[\begin{aligned} \mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots&<\mathfrak{a}_2\mathfrak{a}_3\mathfrak{a}_4\ldots=1.\mathfrak{a}_2\mathfrak{a}_3\mathfrak{a}_4\ldots\\ &\leqq\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\leqq\mathfrak{a}\mathfrak{a}\mathfrak{a}\ldots, \end{aligned}\]
d. h.
\[\mathfrak{a}<\mathfrak{b}\leqq\mathfrak{a}^{\aleph_0}.\]
Die Summe ist also kleiner als das Produkt, dieses höchstens gleich der \(\aleph_0\)ten Potenz der Summe.

\UnitStart{K3-5}{2}{§ 5. Die Mächtigkeiten ℵ₀, 2^ℵ₀, 2^2^ℵ₀}{0}
\SecTitle{§ 5. Die Mächtigkeiten \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\).}
Von diesen wichtigsten Mächtigkeiten sind noch einige Worte zu sagen, wobei sich, da wir sie bereits als Beispiele zu allgemeinen Tatsachen zu verwenden hatten, einige Wiederholungen nicht vermeiden lassen.

Die \emph{erste Mächtigkeit} \(\aleph_0\), die der abzählbaren Mengen, kommt allen Mengen zu, die sich als Folgen darstellen lassen, so auch der Summe von zwei, drei oder \(n\) Folgen, einer Folge von Folgen oder Doppelfolge oder dem Produkt von zwei Folgen, dem Produkt \NFolio{60}von drei oder \(n\) Folgen. Wir zitieren noch einige Beispiele außer den genannten.

Die Menge der \emph{ganzen Zahlen}
\[\ldots,-3,-2,-1,0,1,2,3,\ldots\]
ist abzählbar, da sie sich in Gestalt der Folge
\[0,1,-1,2,-2,3,-3,\ldots\]
bringen läßt. Oder auch: sie setzt sich aus der Menge der negativen ganzen Zahlen (die der Menge der positiven äquivalent ist), der Zahl \(0\) und der der positiven ganzen Zahlen zusammen, hat also die Mächtigkeit
\[\aleph_0+1+\aleph_0=\aleph_0.\]

Die Menge der \emph{rationalen Zahlen} ist abzählbar. Betrachten wir etwa die \emph{positiven} rationalen Zahlen \(p/q\) (\(p,q\) natürliche Zahlen ohne gemeinsamen Teiler); sie lassen sich in Gestalt einer Folge schreiben, indem man etwa zunächst nach der Summe von Zähler und Nenner, sodann nach dem Zähler ordnet, d. h. \(p/q\) vor \(p'/q'\) setzt, wenn entweder \(p+q<p'+q'\) oder \(p+q=p'+q'\), \(p<p'\). So entsteht die Folge
\[\frac{1}{1},\frac{1}{2},\frac{2}{1},\frac{1}{3},\frac{3}{1},\frac{1}{4},\frac{2}{3},\frac{3}{2},\frac{4}{1},\frac{1}{5},\frac{5}{1},\ldots\]
Wir können auch sagen: lassen wir jeder rationalen Zahl \(p/q\) das geordnete Zahlenpaar \((p,q)\) entsprechen, so erhalten wir eine unendliche Menge von Zahlenpaaren (nicht alle, weil ja \(p\) und \(q\) teilerfremd sein sollen). Da die Menge \emph{aller} Paare die Mächtigkeit \(\aleph_0\aleph_0=\aleph_0\) hat, so hat jede unendliche Teilmenge von ihr ebenfalls die Mächtigkeit \(\aleph_0\).

Die Menge aller rationalen Zahlen besteht aus den positiven, den negativen und der Zahl \(0\), hat also wieder die Mächtigkeit \(\aleph_0\).

Auch die Menge aller rationalen Zahlen \(r\) eines Intervalls (\(a\leqq r\leqq b\), für \(a<b\)) ist abzählbar, da sie unendlich ist. Wir bringen z. B. die rationalen Zahlen zwischen \(0\) und \(1\) noch auf eine zweite Art in eine Folge, indem wir erst nach den Nennern, sodann nach den Zählern ordnen:
\[\frac{0}{1},\frac{1}{1},\frac{1}{2},\frac{1}{3},\frac{2}{3},\frac{1}{4},\frac{3}{4},\frac{1}{5},\frac{2}{5},\frac{3}{5},\frac{4}{5},\ldots\]
Die Äquivalenz der Menge der ganzen Zahlen mit der doch viel umfassenderen der rationalen Zahlen gehört mit zu den Tatsachen der Mengenlehre, die bei erster Bekanntschaft den Eindruck des Erstaunlichen, ja Paradoxen hervorrufen: namentlich wenn man das geometrische Bild (die Zuordnung zwischen Zahlen und Punkten einer geraden Linie) vor Augen hat und sich einerseits die in endlichen Abständen isoliert liegenden „ganzzahligen“ Punkte, andererseits \NFolio{61}die über die ganze Linie wie ein Staub von mehr als mikroskopischer Feinheit verteilten „rationalen“ Punkte vergegenwärtigt.

Die Menge der \emph{algebraischen} Zahlen ist abzählbar, die ihrerseits wieder unendlich umfassender ist als die der rationalen Zahlen. Die (reelle oder komplexe) algebraische Zahl \(x\) genüge der Gleichung \(n\)ten Grades
\[x^n+r_1x^{n-1}+r_2x^{n-2}+\ldots+r_{n-1}x+r_n=0,\tag{\(\alpha\)}\]
wo \(n\) eine natürliche Zahl und \(r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n\) rationale Zahlen sind. Sie heißt eine algebraische Zahl \(n\)ten Grades, wenn sie einer Gleichung \(n\)ten und nicht niedrigeren Grades genügt; es kann nur eine solche Gleichung niedrigsten Grades von der obigen Form geben, und diese Gleichung ist irreduzibel, d. h. ihre linke Seite nicht in ein Produkt gleichgeformter Ausdrücke niedrigeren Grades zerlegbar. Beschränken wir uns also auf irreduzible Gleichungen, so gehört zu jeder algebraischen Zahl \(x\) eine einzige Gleichung (\(\alpha\)) und zu jeder Gleichung (\(\alpha\)) gehören \(n\) algebraische Zahlen, ihre \(n\) verschiedenen Wurzeln. Ordnen wir nun der Gleichung (\(\alpha\)) den Komplex rationaler Zahlen \((r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n)\) zu. Es gibt im ganzen \(\aleph_0^n=\aleph_0\) solcher Komplexe, darunter unendlich viele, also wieder \(\aleph_0\), die irreduziblen Gleichungen entsprechen; d. h. es gibt \(\aleph_0\) irreduzible Gleichungen \(n\)ten Grades und \(n\cdot\aleph_0=\aleph_0\) algebraische Zahlen \(n\)ten Grades, also endlich
\[\sum_n\aleph_0=\aleph_0+\aleph_0+\aleph_0+\ldots=\aleph_0\]
algebraische Zahlen überhaupt. Die rationalen Zahlen sind die algebraischen Zahlen ersten Grades.

Die Menge aller \emph{endlichen Komplexe}, die aus den Elementen einer endlichen oder abzählbaren Menge \(A\) gebildet werden können, ist abzählbar. Denn die Mächtigkeit der Menge der \(n\)-gliedrigen Komplexe \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) ist \(\mathfrak{a}^n\), wenn \(\mathfrak{a}\) die Mächtigkeit von \(A\), also eine natürliche Zahl oder \(\aleph_0\) ist, und die der Menge aller Komplexe
\[\sum_n\mathfrak{a}^n=\aleph_0.\]
Man sieht, wie man dies auf die vorigen Beispiele anwenden kann; wenn man z. B. die \(n\) Wurzeln der irreduziblen Gleichung (\(\alpha\)) irgendwie numeriert, so kann man ihrer \(k\)ten Wurzel den \((n+1)\) gliedrigen Komplex \((r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n,\penalty300 k)\) zuordnen. Auch auf außermathematische Dinge ist diese Betrachtung häufig übertragen worden. Aus einem „Alphabet“, d. h. einer endlichen Menge von „Buchstaben“, kann man eine abzählbare Menge endlicher Buchstabenkomplexe, d. h. „Worte“ bilden, unter denen sich natürlich auch sinnlose wie abracadabra befinden. Nimmt man zu den Buchstaben weitere Elemente wie \NFolio{62}Interpunktionszeichen, Druckspatien, Ziffern, Noten usw. hinzu, so sieht man, daß auch die Menge aller Bücher, Kataloge, Symphonien, Opern abzählbar ist und abzählbar bleiben würde, wenn man selbst abzählbar viele Zeichen (aber für jeden Komplex nur endlich viele) verwenden wollte. Beschränkt man dagegen, bei endlicher Zeichenzahl, die Komplexe auf eine Maximalzahl von Elementen, indem man etwa Worte von mehr als hundert Buchstaben und Bücher von mehr als einer Million Worten für unstatthaft erklärt, so werden diese Mengen endlich, und wenn man mit \Name{Giordano Bruno} eine unendliche Menge von Weltkörpern annimmt, mit sprechenden, schreibenden und musizierenden Bewohnern, so folgt mit mathematischer Gewißheit, daß auf unendlich vielen dieser Weltkörper dieselbe Oper mit demselben Libretto, denselben Namen des Komponisten, des Textdichters, der Orchestermitglieder und Sänger aufgeführt werden muß.

\emph{Die Mächtigkeit des Kontinuums.} Wir nannten \(\aleph\) die Mächtigkeit der Menge aller reellen Zahlen oder aller Punkte einer Geraden.\Fn{Wir dürfen jetzt wohl, an die Gewohnheiten der analytischen Geometrie anknüpfend, reelle Zahlen \(x\) und Punkte einer Geraden, ebenso geordnete Zahlenpaare \((x,y)\) und Punkte einer Ebene usw. als Synonyma behandeln, obwohl es sich strenggenommen nicht um Identität, sondern nur um Äquivalenz handelt.} Nun wird z. B. durch eine Funktion wie \(y=\operatorname{tg}x\), wo \(x\) das Intervall \(-\frac{\pi}{2}<x<\frac{\pi}{2}\), \(y\) alle reellen Zahlen durchläuft, die ganze Gerade auf eine endliche \emph{Strecke} (ohne Endpunkte) umkehrbar eindeutig abgebildet, und eine leichte Modifikation zeigt, daß die Länge dieser Strecke keine Rolle spielt. Jede noch so kleine Strecke ist also, als Punktmenge, ebenfalls von der Mächtigkeit \(\aleph\), und jede Punktmenge auf der geraden Linie (lineare Punktmenge), die eine Strecke enthält, hat eine Mächtigkeit, die zugleich \(\leqq\aleph\) und \(\geqq\aleph\), also \(=\aleph\) ist.

Bildet man die Summe einer endlichen Menge oder Folge\Fn{z. B. aller Strecken \(n-1<x\leqq n\) (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)), die zusammen die Halbgerade \(x>0\) ergeben.} paarweiser\Sic{h09} fremder Strecken, so erhält man demgemäß
\[\begin{aligned} 2\aleph&=\aleph+\aleph=\aleph,\\ n\aleph&=\aleph+\aleph+\ldots+\aleph=\aleph,\\ \aleph_0\aleph&=\aleph+\aleph+\aleph+\ldots=\aleph. \end{aligned}\]

Wir hatten gesehen, daß die Menge der Dezimalbrüche
\[0{,}a_1a_2a_3\ldots\]
die Mächtigkeit \(10^{\aleph_0}\) hat. Nun entspricht jedem solchen Dezimalbruch eine reelle Zahl \(x\) des Intervalls \(0\leqq x\leqq 1\), umgekehrt jeder \NFolio{63}solchen reellen Zahl ein Dezimalbruch oder zwei (z. B. \(\frac{1}{2}=0{,}4999\ldots\) oder \(=0{,}5000\ldots\)). Ist \(\aleph'\) die Mächtigkeit der Menge derjenigen reellen Zahlen, denen zwei Dezimalbrüche entsprechen (übrigens ist \(\aleph'=\aleph_0\)), so ist also
\[10^{\aleph_0}=\aleph+\aleph'\]
und dies ist einerseits \(\geqq\aleph\), andererseits \(\leqq\aleph+\aleph=\aleph\), also
\[10^{\aleph_0}=\aleph.\]
Da die Tatsache, daß wir zehn Finger haben, offenbar auf die Mengenlehre ohne Einfluß ist, so können wir statt dekadischer Brüche auch dyadische, triadische usw. zur Darstellung der reellen Zahlen verwenden und erhalten also
\[\aleph=2^{\aleph_0}=3^{\aleph_0}=\ldots=(n+1)^{\aleph_0}\tag{1}\]
für jede natürliche Zahl \(n\) (während \(1^{\aleph_0}=1\) ist).

Diese Formel (1), die einen merkwürdigen Zusammenhang zwischen \(\aleph_0\) und \(\aleph\), zwischen der ersten Mächtigkeit und der des Kontinuums enthüllt, ist für die Mengenlehre fundamental und verdient eingehende Betrachtung.

Wir wollen die Darstellung der reellen Zahlen durch dyadische Brüche, die der Formel \(\aleph=2^{\aleph_0}\) entspricht, noch in eine etwas andere Form bringen. Ein dyadischer Bruch
\[x=\frac{d_1}{2}+\frac{d_2}{4}+\frac{d_3}{8}+\ldots,\quad d_i=0\text{ oder }1\]
stellt eine reelle Zahl \(x\) dar (\(0\leqq x\leqq 1\)); umgekehrt gehört zu jeder solchen Zahl \(x\) ein dyadischer Bruch oder zwei, z. B.
\[\frac{1}{2}=\frac{1}{2}+\frac{0}{4}+\frac{0}{8}+\frac{0}{16}+\ldots=\frac{0}{2}+\frac{1}{4}+\frac{1}{8}+\frac{1}{16}+\ldots,\]
genau wie das bei den dekadischen Brüchen der Fall war. Um diese Zweideutigkeit zu beseitigen, vereinbaren wir, nur solche dyadische Brüche zuzulassen, die \emph{unendlich viele} Einsen enthalten; wonach wir uns also in der letzten Formel für die zweite Darstellung zu entscheiden haben. Mit dieser Verabredung liefert jetzt jeder dyadische Bruch eine reelle Zahl \(x\) des Intervalls
\[0<x\leqq 1\]
und umgekehrt jede solche Zahl \(x\) einen dyadischen Bruch.

Schreiben wir dann in der Formel
\[x=\sum_n\frac{d_n}{2^n}\]
nur die Glieder hin, wo \(d_n=1\), und lassen die übrigen mit \(d_n=0\) weg, so erhalten wir
\[x=\left(\frac{1}{2}\right)^{p_1}+\left(\frac{1}{2}\right)^{p_2}+\left(\frac{1}{2}\right)^{p_3}+\ldots,\] \NFolio{64}wobei \(p_1<p_2<p_3<\ldots\) eine Folge wachsender natürlicher Zahlen bedeuten. Endlich formen wir, indem wir
\[a_1=p_1,\quad a_2=p_2-p_1,\quad a_3=p_3-p_2,\ldots\]
setzen, dies in
\[x=\left(\frac{1}{2}\right)^{a_1}+\left(\frac{1}{2}\right)^{a_1+a_2}+\left(\frac{1}{2}\right)^{a_1+a_2+a_3}+\ldots\tag{2}\]
um, wobei die \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) eine Folge natürlicher Zahlen bilden. Da wir von dieser Darstellung öfter Gebrauch zu machen haben, wollen wir sie etwas kürzer mit
\[x=[a_1,a_2,a_3,\ldots]\tag{2}\]
bezeichnen. Jetzt entspricht also jeder reellen Zahl \(x\) zwischen \(0\) (exkl.) und \(1\) (inkl.) umkehrbar eindeutig eine Folge natürlicher Zahlen \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\), und auf Grund der bekannten Mächtigkeit der Menge dieser Folgen erhalten wir die Gleichung
\[\aleph=\aleph_0^{\aleph_0}.\]

Zunächst folgt nun aus (1) nach dem Satze \Go{de-K3-4}{§ 4}, II
\[\aleph=2^{\aleph_0}>\aleph_0,\]
\emph{das Kontinuum (die Menge der reellen Zahlen) ist nicht abzählbar.} Die reellen Zahlen lassen sich also nicht in eine Folge bringen. Um uns diesen wichtigen Sachverhalt noch einmal klar zu machen, wobei wir natürlich nur den Grundgedanken des Beweises von \Go{de-K3-4}{§ 4}, II variieren, zeigen wir, daß es zu jeder Folge reeller Zahlen noch eine weitere, von allen verschiedene reelle Zahl gibt. Sei, etwa in Dezimalbruchform,
\[\begin{gathered}a=0{,}a_1a_2a_3\ldots\\ b=0{,}b_1b_2b_3\ldots\\ c=0{,}c_1c_2c_3\ldots\\ \ldots\end{gathered}\]
eine Folge reeller Zahlen des Intervalls \(0,1\). Wir können dann ohne weiteres einen von allen diesen verschiedenen \emph{Dezimalbruch}
\[x=0{,}x_1x_2x_3\ldots\]
angeben, indem wir nur einfach
\[x_1\neq a_1,\quad x_2\neq b_2,\quad x_3\neq c_3,\ldots\]
wählen, und können durch Vermeidung der Ziffern \(0\) und \(9\) nebenbei dafür sorgen, daß auch dem \emph{Werte} nach \(x\) von \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) verschieden ausfällt.

Nach den Bemerkungen im Anschluß an \Go{de-K3-4}{§ 4}, I bleibt, wenn man von den reellen Zahlen endlich oder abzählbar viele entfernt, immer noch eine Menge der Mächtigkeit \(\aleph\) zurück. Entfernt man die abzählbare Menge der rationalen Zahlen, so bleibt die Menge der \emph{irrationalen}, entfernt man die abzählbare Menge \NFolio{65}der (reellen) algebraischen Zahlen, so bleibt die Menge der \emph{transzendenten} Zahlen; beide Mengen haben die Mächtigkeit \(\aleph\), und es gibt also, sozusagen, unendlich viel mehr irrationale als rationale, unendlich viel mehr transzendente als algebraische Zahlen.

Wir können auch eine einfache Zuordnung zwischen der Menge aller reellen Zahlen \(x\) des Intervalls \(0<x\leqq 1\) und der Menge aller irrationalen Zahlen \(y\) desselben Intervalls \(0<y<1\) angeben, indem wir nämlich der Folge natürlicher Zahlen \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\) einerseits nach (2) die Zahl \(x\), andererseits den \emph{Kettenbruch}
\[y=\cfrac{1}{a_1+\cfrac{1}{a_2+\cfrac{1}{a_3+\ldots}}}\]
zuordnen.

Wir sahen, daß \(\aleph>\aleph_0\). Schon vor vielen Jahren hat G. \Name{Cantor} die Vermutung ausgesprochen, daß \(\aleph\) die auf \(\aleph_0\) nächstfolgende Mächtigkeit sei, d. h. daß jede unabzählbare Menge eine Mächtigkeit \(\geqq\aleph\) habe. Wir werden später eine solche auf \(\aleph_0\) unmittelbar folgende Mächtigkeit, die \emph{zweite Mächtigkeit} \(\aleph_1\), auf anderem Wege kennen lernen. Für diese wissen wir dann, daß \(\aleph\geqq\aleph_1\); die \Name{Cantor}sche Vermutung lautet also, daß \(\aleph=\aleph_1\). Der Beweis oder die Widerlegung dieser Vermutung, das \emph{Kontinuumproblem}, hat bis jetzt allen Bemühungen widerstanden.

Da sich die Punkte der Ebene umkehrbar eindeutig den geordneten Paaren \((x,y)\) reeller Zahlen zuordnen lassen, so hat ihre Menge die Mächtigkeit \(\aleph\aleph=\aleph^2\). In ähnlicher elementarer Weise, wie man die Gerade auf eine Strecke (ohne Endpunkte) eineindeutig abbilden konnte, kann man auch die Ebene auf ein Quadrat, ein Rechteck, einen Kreis (d. h. auf das Innere dieser Flächen) abbilden, und erkennt somit, daß jede ebene Punktmenge, die ein Quadrat enthält, jede \emph{zweidimensionale} Punktmenge (wie wir der Kürze halber sagen wollen, vorbehaltlich späterer eingehender Diskussion des Begriffs Dimension) dieselbe Mächtigkeit \(\aleph^2\) hat. Nun ist aber nach (1) und den Potenzgesetzen
\[\aleph^2=\aleph\aleph=2^{\aleph_0}\cdot 2^{\aleph_0}=2^{\aleph_0+\aleph_0}=2^{\aleph_0}=\aleph,\]
\emph{die Ebene hat also nur dieselbe Mächtigkeit wie die Gerade}, das Quadrat dieselbe wie die Strecke, eine zweidimensionale Punktmenge dieselbe wie eine eindimensionale. Diese ebenfalls höchst paradoxe Entdeckung G. \Name{Cantors}, die den Dimensionenbegriff vollkommen umzustoßen und den Unterschied zwischen Linien und Flächen aufzuheben scheint, wollen wir uns auch noch einmal direkt \NFolio{66}klar machen, wobei wir ja weiter nichts tun, als die obige abstrakte Formel in die entsprechenden Verknüpfungen zwischen Mengen zurückübersetzen.

Benutzen wir die Darstellung (2), so können wir einem geordneten Paar \(p=(x,y)\) von zwei reellen Zahlen
\[\begin{gathered}x=[a_1,a_2,a_3,\ldots]\\ y=[b_1,b_2,b_3,\ldots]\end{gathered}\]
unmittelbar eine dritte Zahl
\[t=[a_1,b_1,a_2,b_2,a_3,b_3,\ldots]\]
zuordnen, die hierdurch (wegen der Eindeutigkeit der Darstellung (2), d. h. der umkehrbar eindeutigen Beziehung zwischen \(x\) und der Zahlenfolge \(a_1,a_2,\ldots\)) eine eindeutige Funktion
\[t=F(p)=f(x,y)\]
von \(p\) oder \(x,y\) wird. Ist umgekehrt
\[t=[c_1,c_2,c_3,c_4,\ldots]\]
gegeben, so erhält man daraus
\[\begin{gathered}x=[c_1,c_3,c_5,\ldots]\\ y=[c_2,c_4,c_6,\ldots]\end{gathered}\]
und es werden \(x,y,p\) eindeutige Funktionen von \(t\):
\[p=\Phi(t),\quad x=\varphi(t),\quad y=\psi(t).\]
Damit ist also eine umkehrbar eindeutige Beziehung zwischen der Strecke
\[0<t\leqq 1\]
und dem (halbberandeten) Quadrat
\[0<x\leqq 1,\quad 0<y\leqq 1\]
hergestellt. Der Übergang zwischen \(x,y\) und \(t\) ist ja nichts anderes als der zwischen einem Paar von Folgen und einer einfachen Folge, also die konkrete Deutung der Formel \(\aleph_0+\aleph_0=\aleph_0\), auf der eben die Gleichung \(\aleph^2=\aleph\) beruhte. Die hier auftretenden „Funktionen“ haben allerdings äußerst geringe Ähnlichkeit mit denen, die der Leser aus den Elementen der Analysis kennt und die ja auch als Punktmenge
\[x=\varphi(t),\quad y=\psi(t)\]
eine „Kurve“, nicht wie hier eine Fläche liefern würden; von Stetigkeit, geschweige Differenzierbarkeit ist keine Rede, und bei dem Versuche, sich ihren Verlauf vorzustellen, versagt die Anschauung.

Wir werden in der Lehre von den Funktionen auf diese Dinge zurückzukommen haben.

\NFolio{67}Daß auch der Raum oder die Menge der Zahlenkomplexe \((x,y,z)\), allgemein der \(n\)-dimensionale Raum oder die Menge der Komplexe \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) reeller Zahlen nur die Mächtigkeit \(\aleph\) hat, ist ja nun gemäß der Formel
\[\aleph^n=\aleph\aleph\ldots\aleph=\aleph\]
nichts Neues. Aber sogar die Menge der \emph{Folgen} reeller Zahlen
\[(x_1,x_2,x_3,\ldots)\]
oder, wenn man so sagen will, der Punkte des \(\aleph_0\)-dimensionalen Raumes hat keine höhere Mächtigkeit, denn es ist ja
\[\aleph^{\aleph_0}=\left(2^{\aleph_0}\right)^{\aleph_0}=2^{\aleph_0\aleph_0}=2^{\aleph_0}=\aleph.\]
Wollen wir auch dies durch eine umkehrbar eindeutige Zuordnung zwischen der Menge jener Folgen und der Menge der reellen Zahlen \(t\) verifizieren, so nehmen wir wieder, unter Beschränkung auf die Intervalle
\[0<x_n\leqq 1,\quad 0<t\leqq 1,\]
die Darstellung (2) zu Hilfe. Aus
\[\begin{gathered}x_1=[a_{11},a_{12},a_{13},\ldots]\\ x_2=[a_{21},a_{22},a_{23},\ldots]\\ x_3=[a_{31},a_{32},a_{33},\ldots]\\ \ldots\end{gathered}\]
erhalten wir dann nach dem früheren \emph{Diagonalverfahren} (\Go{de-f-18}{S. 18}), das eine Doppelfolge in eine einfache verwandelt:
\[\begin{aligned}t&=[a_{11},a_{12},a_{21},a_{13},a_{22},a_{31},\ldots]\\ &=f(x_1,x_2,x_3,\ldots)\end{aligned}\]
als eindeutige Funktion der Folge \((x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 \ldots)\), und umgekehrt aus
\[\begin{gathered}t=[c_1,c_2,c_3,c_4,\ldots]:\\ x_1=[c_1,c_2,c_4,\ldots]=\varphi_1(t)\\ x_2=[c_3,c_5,c_8,\ldots]=\varphi_2(t)\\ x_3=[c_6,c_9,c_{13},\ldots]=\varphi_3(t)\\ \ldots\end{gathered}\]
als eindeutige Funktionen von \(t\).

Bilden \(\mathfrak{a}_1,\penalty300 \mathfrak{a}_2,\penalty300 \mathfrak{a}_3,\penalty300 \ldots\) eine Folge von Mächtigkeiten, die zwischen \(2\) und \(\aleph\) liegen (\(2\leqq\mathfrak{a}_n\leqq\aleph\)), so ist
\[\gP\mathfrak{a}_n=\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots=\aleph;\]
denn dieses Produkt ist zugleich \(\geqq 2^{\aleph_0}=\aleph\) und \(\leqq\aleph^{\aleph_0}=\aleph\). Die Formel gilt auch noch, wenn unendlich viele \(\mathfrak{a}_n\) zwischen \(2\) und \(\aleph\) liegen und die übrigen \(=1\) sind. Z. B. ist
\[1\cdot 2\cdot 3\cdot 4\ldots=\aleph.\] \NFolio{68}Wir konstatieren noch, daß \(\aleph\) sicher nicht die Summe einer aufsteigenden Folge von Mächtigkeiten sein kann, denn für eine solche Summe \(\mathfrak{a}\) gilt nach \Go{de-K3-4}{§ 4}, IV \(\mathfrak{a}<\mathfrak{a}^{\aleph_0}\), während \(\aleph=\aleph^{\aleph_0}\) ist.

\emph{Die Mächtigkeit \(2^{\aleph}\).} Sie ist wieder \(>\aleph\). Nach der Definition ist sie die Mächtigkeit der Menge aller eindeutigen Funktionen \(f(x)\) einer reellen Variablen \(x\), wenn diese Funktion zwei Werte, z. B. \(1\) und \(2\), annehmen kann. Sie ist auch die Mächtigkeit des Systems aller Teilmengen einer Menge von der Mächtigkeit \(\aleph\), z. B. des Systems aller linearen oder ebenen oder räumlichen Punktmengen.

Die Menge aller reellen Funktionen einer reellen Variablen, wo also \(f(x)\) alle reellen Zahlen als Werte annehmen kann, hat auch nur die Mächtigkeit
\[\aleph^{\aleph}=(2^{\aleph_0})^{\aleph}=2^{\aleph_0\aleph}=2^{\aleph}.\]

Auch die Menge von Funktionensystemen
\[\begin{gathered}y_1=f_1(x_1,x_2,\ldots,x_m)\\ y_2=f_2(x_1,x_2,\ldots,x_m)\\ \ldots\\ y_n=f_n(x_1,x_2,\ldots,x_m)\end{gathered}\]
hat nur diese Mächtigkeit. Denn man fasse die Komplexe
\[x=(x_1,x_2,\ldots,x_m),\quad y=(y_1,y_2,\ldots,y_n)\]
als Punkte eines \(m\)- resp. \(n\)-dimensionalen Raumes auf; die Menge der Funktionen \(y=f(x)\) hat die Mächtigkeit \(\aleph^{\aleph}=2^{\aleph}\). Dasselbe gilt auch noch für abzählbar viele reelle Funktionen abzählbar vieler reeller Variabler.

Spezielle Funktionenklassen können natürlich geringere Mächtigkeit haben. So hat, wie wir hier vorwegnehmen, die Menge der \emph{stetigen} Funktionen \(f(x)\) nur die Mächtigkeit \(\aleph\). Denn eine stetige Funktion ist durch ihre Werte \(f(r)\) an den rationalen Stellen \(r\) bestimmt. Da die Menge aller reellen Funktionen \(f(r)\) (auch die mitgerechnet, die keine stetige Funktion \(f(x)\) liefern) die Mächtigkeit \(\aleph^{\aleph_0}=\aleph\) hat, so hat die Menge aller stetigen Funktionen eine Mächtigkeit \(\leqq\aleph\), andererseits auch \(\geqq\aleph\), da schon die stetigen Funktionen \(f(x)=\) constans eine Menge von der Mächtigkeit \(\aleph\) bilden, also schließlich die Mächtigkeit \(\aleph\).

Wir schließen dies Kapitel mit einer Formelzusammenstellung, in der man alle Summen \(\mathfrak{a}+\mathfrak{b}\), Produkte \(\mathfrak{a}\mathfrak{b}\) und Potenzen \(\mathfrak{a}^{\mathfrak{b}}\) beisammen hat, die sich aus einer natürlichen Zahl \(n\), aus \(\aleph_0\) und \(\aleph\) bilden lassen, mit Ausnahme der Kombinationen aus zwei natürlichen Zahlen.
\NFolio{69}\[1^{\aleph_0}=1^{\aleph}=1.\tag{\(\alpha\)}\]
\[n+\aleph_0=n\cdot\aleph_0=\aleph_0^n=\aleph_0+\aleph_0=\aleph_0\cdot\aleph_0=\aleph_0.\tag{\(\beta\)}\]
\[\begin{aligned}(n+1)^{\aleph_0}&=\aleph_0^{\aleph_0}=n+\aleph=n\cdot\aleph=\aleph^n\\ &=\aleph_0+\aleph=\aleph_0\cdot\aleph=\aleph^{\aleph_0}\\ &=\aleph+\aleph=\aleph\cdot\aleph=\aleph.\end{aligned}\tag{\(\gamma\)}\]
\[(n+1)^{\aleph}=\aleph_0^{\aleph}=\aleph^{\aleph}=2^{\aleph}.\tag{\(\delta\)}\]
Soweit diese Formeln noch nicht aufgetreten sind, sind sie mit Anwendung des Äquivalenzsatzes leicht zu beweisen.

\UnitStart{K4}{1}{Kap. IV. Geordnete Mengen. Ordnungstypen}{1}
\ChapNo{Viertes Kapitel.}
\ChapTitle{Geordnete Mengen. Ordnungstypen.}
\UnitStart{K4-1}{2}{§ 1. Ordnung}{2}
\SecTitle{§ 1. Ordnung.}
Unser Ziel, auch unendliche Mengen zu \emph{zählen}, haben wir bisher nur sehr unvollkommen erreicht. Wir haben zwar jeder Menge eine Mächtigkeit oder Kardinalzahl zugewiesen, aber sind noch nicht sicher, daß zwei verschiedene Mächtigkeiten stets miteinander vergleichbar sind, daß die eine die größere und die andere die kleinere ist. Ferner ist das Zählen einer endlichen Menge noch mehr als die bloße Feststellung des Endresultats, daß diese Menge aus so und so vielen Dingen bestehe: während des Zählaktes ordnen wir ja den Elementen selbst Zahlzeichen oder Zahlworte zu. Hieran knüpft sich die doppelte Bedeutung der Zahl als \emph{Ordinalzahl} oder Nummer eines Elements und als \emph{Kardinalzahl} oder Elementenvorrat einer Menge; während wir zählen \(1,\penalty300 2,\penalty300 3,\penalty300 4,\penalty300 5\), benennen wir die einzelnen Gegenstände, um dann im Ergebnis zu konstatieren, daß die Menge aus \(5\) Gegenständen besteht. In beiden Beziehungen fehlt uns für die unendlichen Mengen noch ein Instrument, wie es für die endlichen die \emph{natürliche Zahlenreihe} ist: ein System von Zeichen in festgelegter Reihenfolge, Zeichen, mit denen wir die Elemente einer Menge benennen und deren Anordnung nicht nur in einer Menge das frühere Element von dem späteren, sondern auch bei verschiedenen Mengen die kleinere von der größeren zu unterscheiden gestattet.

Wir werden bei dem Versuch, diese Bemerkungen über den Zählprozeß für unendliche Mengen zu verwerten, schrittweise vorgehen müssen und in erster Linie konstatieren, daß Zählen ein \NFolio{70}Ordnen ist, ein Vorgang, durch den von zwei verschiedenen Elementen das eine \emph{vor} das andere, dieses hinter jenes gereiht wird.

Dieser Prozeß der Ordnung läßt sich nun unmittelbar auf beliebige Mengen übertragen. Wir ordnen eine Menge, indem wir eine Vorschrift geben, nach der von zwei verschiedenen ihrer Elemente, \(a\) und \(b\), das eine als das frühere, das andere als das spätere charakterisiert wird. Soll \(a\) das frühere, \(b\) das spätere sein, so schreiben wir
\[a<b\quad\text{ oder }\quad b>a;\]
wir lesen dies „\(a\) vor \(b\)“, „\(b\) nach \(a\)“, finden es aber entbehrlich, hierfür andere Zeichen als die gewöhnlichen für kleiner und größer zu benutzen. Ist umgekehrt \(b\) das frühere, \(a\) das spätere Element, so ist zu schreiben
\[b<a\quad\text{ oder }\quad a>b.\]
Hierbei ist aber noch eine wichtige Bestimmung zu beachten: wenn \(a\) vor \(b\) und \(b\) vor \(c\) steht, so soll auch \(a\) vor \(c\) stehen, also
\[\text{aus }a<b,b<c\text{ folgt }a<c.\]
Das Zeichen \(<\) (und ebenso \(>\)) soll, wie man sagt, das \emph{transitive} Gesetz befolgen.

Wie kann man eine solche ordnende Vorschrift geben? Nun, die Sache ist uns gar nichts Neues, sondern subsumiert sich unter unseren allgemeinen \emph{Funktionenbegriff}. Wir haben auf der einen Seite die Menge der geordneten Paare
\[p=(a,b),\]
die aus zwei verschiedenen Elementen (\(a\neq b\)) einer Menge gebildet sind und wobei also \(p\) von dem umgekehrten Paar
\[p^*=(b,a)\]
verschieden ist; auf der anderen Seite haben wir eine Menge, aus zwei Elementen bestehend, die diesmal nur in anscheinend sonderbarer Weise mit \(<\) und \(>\) bezeichnet sind. Nun bilden wir eine eindeutige Funktion \(f(p)\), die einen der „Werte“ \(<\) oder \(>\) haben soll, nur daß wir kürzer
\[\begin{gathered}\text{statt }f(p)=<\quad :\quad a<b,\\ \text{statt }f(p)=>\quad :\quad a>b\end{gathered}\]
schreiben, und daß \(f(p)\) nicht völlig willkürlich ist, sondern \(f(p^*)\) immer den anderen Wert als \(f(p)\) haben soll, also \(f(p^*)\neq f(p)\), und überdies das transitive Gesetz gelten soll: wenn \(p=(a,b)\), \(q=(b,c)\), \(r=(a,c)\) und \(f(p)=f(q)\), so ist auch \(f(p)=f(r)\).

Noch übersichtlicher wird dies, wenn wir uns erinnern, daß eine zweiwertige Funktion eine Zerlegung des Arguments in zwei komplementäre Teilmengen bestimmt und umgekehrt. Wir haben \NFolio{71}dann einfach folgendes: es sei eine Menge \(P\) geordneter Paare und ihr Komplement \(P^*\) gegeben, derart, daß \(P+P^*\) die Menge aller geordneten Paare (aus verschiedenen Elementen der Menge \(A\)) ist. Diese Mengen sollen folgenden speziellen Charakter haben:

(\(\alpha\)) von zwei inversen Paaren \(p,p^*\) gehört das eine zu \(P\) und das andere zu \(P^*\),

(\(\beta\)) gehört \(p=(a,b)\) und \(q=(b,c)\) zu \(P\), so auch \(r=(a,c)\).

Drückt man dann die Tatsache, daß \(p=(a,b)\) zu \(P\) resp. zu \(P^*\) gehört, durch
\[a<b\quad\text{ resp. }\quad a>b\]
aus, so bestimmt \(P\) eine Ordnung der Menge \(A\), wie umgekehrt jede Ordnung die Menge \(P\) derjenigen Paare \((a,b)\), für die \(a<b\) ist, damit auch die andere Menge \(P^*\) bestimmt und die Eigenschaften (\(\alpha\)), (\(\beta\)) realisiert. \(P\) heiße die \emph{ordnende Paarmenge} für die geordnete Menge \(A\). Um ein ganz einfaches Beispiel zu geben: wenn wir aus den Paaren der Menge \(\{a,b,c\}\) die folgenden Mengen bilden
\[\begin{aligned}P&:(a,b),(b,c),(a,c)\\ P^*&:(b,a),(c,b),(c,a),\end{aligned}\]
so ist unseren Forderungen (\(\alpha\)), (\(\beta\)) genügt und die Ordnung \(a<b<c\) definiert.

Wir bezeichnen in diesem und den beiden folgenden Kapiteln \emph{geordnete} Mengen mit großen lateinischen Buchstaben; unter der Gleichung \(A=A'\) verstehen wir dann nicht bloß, wie früher, daß beide Mengen dieselben Elemente haben, sondern auch dieselbe Ordnung, d. h. daß die ordnenden Paarmengen \(P,P'\) identisch sind.

Wie man sieht, erfüllt die Menge \(P^*\) genau dieselben Bedingungen wie \(P\). Nimmt man sie statt \(P\) als ordnende Paarmenge, so erhält man die zu \(A\) \emph{invers} geordnete Menge \(A^*\); ist nämlich in \(A\) \(a<b\), so ist in \(A^*\) \(a>b\).

Die Ordnung einer Menge hat mit Zeit, Größe usw. nichts zu schaffen, wenn wir auch die zeitlich oder räumlich klingenden Präpositionen „vor“ und „nach“ verwenden, sondern kann willkürlich festgesetzt werden. Auch Mengen, die wir uns gewöhnlich in einer festen, „natürlichen“ Ordnung denken, können nach Belieben umgeordnet werden. Wir geben einige Beispiele für Ordnung der Menge der natürlichen Zahlen, wobei wir der Kürze wegen (wie wir dies öfter tun werden) die Ordnung nur durch die Reihenfolge des Schreibens andeuten, so daß, für \(a<b\), \(a\) links von \(b\) steht; die beigesetzten Zeichen \(\omega\) usw. werden später ihre Erklärung finden:
\[\begin{array}{ll}(\omega)&1\quad 2\quad 3\quad 4\quad\ldots\\ (\omega^*)&\ldots\quad 4\quad 3\quad 2\quad 1\end{array}\]
\NFolio{72}\[\begin{array}{ll}(\omega+\omega)&1\quad 3\quad 5\quad 7\quad\ldots\quad 2\quad 4\quad 6\quad 8\quad\ldots\\ (\omega+\omega^*)&1\quad 3\quad 5\quad 7\quad\ldots\quad\ldots\quad 8\quad 6\quad 4\quad 2\\ (\omega^*+\omega)&\ldots\quad 8\quad 6\quad 4\quad 2\quad 1\quad 3\quad 5\quad 7\quad\ldots\\ (\omega\omega)&1\quad 2\quad 4\quad\ldots\quad 3\quad 5\quad 8\quad\ldots\quad 6\quad 9\quad 13\quad\ldots\end{array}\]
Zuerst stehen die Zahlen in „natürlicher“ Ordnung, dann umgekehrt; in der dritten Zeile die ungeraden vor den geraden, beide in natürlicher Ordnung; in der vierten und fünften stehen die ungeraden Zahlen in natürlicher, die geraden in umgekehrter Ordnung, das eine Mal die ungeraden vor den geraden, das andere Mal umgekehrt. Die letzte Zeile ist entstanden, indem man die Zahlenfolge nach bekanntem Diagonalverfahren in eine Doppelfolge
\[\begin{array}{rrrrrr}1&2&4&7&11&\ldots\\ 3&5&8&12&\ldots&\\ 6&9&13&\ldots&&\\ 10&14&\ldots&&&\\ 15&\ldots&&&&\\ \ldots&&&&&\end{array}\]
bringt und die Elemente einer Zeile von links nach rechts, die ganzen Zeilen von oben nach unten ordnet.\Fn{Ebenso könnte man z. B. die reellen Zahlen statt in natürlicher Reihenfolge auch so ordnen, daß jede rationale Zahl \emph{vor} jeder irrationalen steht, während die rationalen unter sich und die irrationalen unter sich in natürlicher Ordnung stehen.}

Wir wollen noch auf eine dritte, formal wieder etwas andere Definition der Ordnung verweisen. Die Menge \(P\) der Paare bestimmt (\Go{de-K2-4}{Kap. II, § 4}) die Menge \(F(a)\) derjenigen Elemente \(b\), die als zweite Elemente mit dem ersten Element \(a\) verbunden auftreten; oder die Menge \(F(a)\) derjenigen Elemente von \(A\), die \(>a\). Umgekehrt ist durch Zuordnung einer Teilmenge \(F(a)\) von \(A\) zu jedem Element \(a\) unter geeigneten Bedingungen eine Ordnung definiert, und zwar genügt es folgende Vorschrift zu geben:

Wenn \(b\) Element von \(F(a)\) ist, so ist \(F(b)\) echte Teilmenge von \(F(a)\); für \(a\neq b\) ist entweder \(b\) Element von \(F(a)\) oder \(a\) Element von \(F(b)\).

Drücken wir dann die Tatsache, daß \(b\) Element von \(F(a)\) ist, durch \(a<b\) aus, so folgt: für \(a\neq b\) ist entweder \(a<b\) und \(F(b)\subset F(a)\), oder \(b<a\) und \(F(a)\subset F(b)\), also beide Fälle schließen einander aus. Für \(a<b,b<c\) ist \(c\) Element von \(F(b)\subset F(a)\), also auch \(c\) Element von \(F(a)\) und daher \(a<c\). Das System der Mengen \(F(a)\) definiert also eine Ordnung der Menge \(A\).

Zwei geordnete Mengen \(A,B\) heißen \emph{gleichgeordnet} oder \emph{ähnlich}, in Zeichen
\[A\simeq B\quad\text{ oder }\quad B\simeq A,\] \NFolio{73}wenn es eine umkehrbar eindeutige Beziehung \(b=f(a)\), \(a=\varphi(b)\) zwischen ihnen gibt, bei der die Ordnung entsprechender Elemente dieselbe, d. h. mit \(a<a'\) zugleich \(f(a)<f(a')\) ist.

Z. B. sind die beiden in natürlicher Ordnung genommenen Zahlenfolgen
\[1\quad 2\quad 3\quad 4\quad\ldots\quad\text{ und }\quad 2\quad 3\quad 4\quad 5\quad\ldots\]
ähnlich, da man jeder Zahl \(a\) der ersten die Zahl \(b=a+1=f(a)\) der zweiten zuordnen kann.

Ist \(A\simeq B\), \(B\simeq C\), so ist auch \(A\simeq C\).

Das den ähnlichen Mengen Gemeinsame bezeichnen wir als \emph{Ordnungstypus}, wie wir das den äquivalenten Mengen Gemeinsame als Mächtigkeit bezeichneten. Wir ordnen nämlich jeder Menge \(A\) ein Zeichen \(\alpha\) zu, derart, daß ähnlichen Mengen und nur solchen dasselbe Zeichen entspricht, daß also mit \(A\simeq B\) zugleich \(\alpha=\beta\) und umgekehrt mit \(\alpha=\beta\) zugleich \(A\simeq B\) ist. Dieses Zeichen \(\alpha\) heißt der Ordnungstypus (oder Typus) der Menge \(A\).

Ähnlichkeit bedingt Äquivalenz, aber nicht umgekehrt; aus \(A\simeq B\) folgt \(A\sim B\), aus \(\alpha=\beta\) folgt \(\mathfrak{a}=\mathfrak{b}\). Wir dürfen daher auch sagen, ein Typus \(\alpha\) habe die Mächtigkeit \(\mathfrak{a}\).

Hat \(A\) den Typus \(\alpha\), so soll die invers geordnete Menge \(A^*\) den Typus \(\alpha^*\) haben.

Eine endliche Menge aus \(n\) Elementen (\(n>1\)) kann zwar auf verschiedene Weise geordnet werden, indessen sind die sämtlichen so entstehenden geordneten Mengen einander ähnlich. Bei jeder Anordnung muß es nämlich ein erstes Element geben, das \emph{vor} allen anderen steht; denn in einer Menge ohne erstes Element gibt es zu jedem Element ein früheres, also enthält die Menge eine absteigende Folge \(a_1>a_2>a_3>\ldots\) und ist demnach unendlich. Es gibt also in einer endlichen geordneten Menge \(A\) ein erstes Element \(a_1\), in \(A-\{a_1\}\) wieder ein erstes \(a_2\) usw., d. h. \(A\) erscheint in der Anordnung \(a_1<a_2<\ldots<a_n\) und ist mit der in natürlicher Reihenfolge genommenen Menge der natürlichen Zahlen \(1,\penalty300 2,\penalty300 \ldots,\penalty300 n\) ähnlich. Wir bezeichnen den Typus dieser Zahlenmenge mit \(n\), so daß jede geordnete Menge aus \(n\) Elementen den Typus \(n\) hat. Daß wir hier Kardinalzahl und Ordnungstypus gleich bezeichnen, ist unbedenklich.\Fn{Treten in einer Gleichung unendliche Mengen auf, bei denen ja zwischen Mächtigkeit und Typus unterschieden wird, so sieht man ihr eben dadurch an, ob sie als Gleichung zwischen Typen oder Mächtigkeiten gemeint ist, z. B. \[1+1+1+\ldots=\omega,\quad 1+1+1+\ldots=\aleph_0.\] Treten nur endliche Mengen auf, so ist es gleichgültig, ob man die Zahlen als Typen oder Mächtigkeiten auffaßt.} --- Eine Menge aus einem einzigen Element, die also, \NFolio{74}wie man es nun auffassen will, wegen Mangels an Paaren nicht geordnet werden kann oder eo ipso schon geordnet ist, erhalte den Typus \(1\), die Nullmenge den Typus \(0\).

Den Typus der natürlichen Zahlenmenge in natürlicher Ordnung bezeichnen wir mit \(\omega\), in umgekehrter Ordnung also mit \(\omega^*\).

Im Gegensatz zu den endlichen Mengen kann jede unendliche Menge zu mehreren (unendlich vielen) Mengen von verschiedenen Typen geordnet werden. Die natürliche Zahlenreihe läßt z. B. außer den schon oben angeführten folgende Anordnungen zu, denen wir wieder nachher zu erklärende Typenzeichen beisetzen:
\[\begin{array}{ll}(\omega)&1\quad 2\quad 3\quad 4\quad\ldots\\ (\omega+1)&2\quad 3\quad 4\quad 5\quad\ldots\quad 1\\ (\omega+2)&3\quad 4\quad 5\quad 6\quad\ldots\quad 1\quad 2\\ (\omega+3)&4\quad 5\quad 6\quad 7\quad\ldots\quad 1\quad 2\quad 3\\ \ldots&\end{array}\]
Bei der ersten Anordnung gibt es kein Element, dem nicht unendlich viele nachfolgen, bei der zweiten gibt es ein solches (\(1\)), bei der dritten zwei (\(1,2\)), bei der vierten drei (\(1,2,3\)) usw.; diese Typen sind also alle verschieden. Für eine allgemeine unendliche Menge kann man eine ähnliche Betrachtung anstellen.

\UnitStart{K4-2}{2}{§ 2. Verknüpfungen geordneter Mengen}{0}
\SecTitle{§ 2. Verknüpfungen geordneter Mengen.}
Die geordnete Menge \(A\) prägt auch allen ihren Teilmengen \(A'\) eine bestimmte Ordnung auf, diejenige nämlich, die die Elemente von \(A'\) als Elemente von \(A\) haben, oder die man erhält, wenn man aus der ordnenden Paarmenge \(P\) die Menge \(P'\) derjenigen Paare aussondert, die nur aus Elementen von \(A'\) bestehen. In diesem Sinne kann man auch von der geordneten Summe und dem geordneten Durchschnitt
\[S=\gS(A_1,A_2,\ldots),\quad D=\gD(A_1,A_2,\ldots)\]
geordneter Mengen \(A_i\) sprechen, wenn nämlich alle diese Mengen Teilmengen einer geordneten Menge \(A\) sind.

Eine unendliche Menge kann mit einer echten Teilmenge nicht nur äquivalent, sondern auch ähnlich sein. Z. B. ist die Zahlenreihe \(1\quad 2\quad 3\quad 4\quad\ldots\) in natürlicher Ordnung mit der Menge der Quadratzahlen \(1\quad 4\quad 9\quad 16\quad\ldots\) ähnlich. Die Menge aller reellen Zahlen in natürlicher Ordnung ist der Menge der positiven Zahlen oder der Menge der reellen Zahlen eines Intervalls ohne Endpunkte ähnlich, wie die Funktionen
\[\begin{aligned}y&=\log x\quad(x>0)\\ y&=\operatorname{tg}x\quad\left(-\frac{\pi}{2}<x<\frac{\pi}{2}\right)\end{aligned}\]
lehren.

\NFolio{75}Haben wir dagegen zwei geordnete Mengen \(A,B\), die noch nicht als Teilmengen einer umfassenden geordneten Menge erkannt sind, so ist eine Definition der geordneten Mengen
\[S=\gS(A,B)\quad\text{ und }\quad D=\gD(A,B)\]
im allgemeinen unmöglich. Nur wenn die Anordnung, die \(D\) als Teilmenge von \(A\) empfängt, mit der von \(B\) empfangenen übereinstimmt, ist \(D\) dadurch als geordnete Menge eindeutig definiert; und nur in diesem Falle kann man auch \(S\), im allgemeinen aber auf verschiedene Arten, so ordnen, daß \(A\) und \(B\) als Teilmengen von \(S\) eben die Ordnung empfangen, die sie schon hatten.

Wir wollen uns auf den Fall \(D=0\) beschränken und unter den dann noch möglichen Ordnungen von \(S\) eine bestimmte auszeichnen.

Unter der \emph{Summe} \(A+B\) zweier geordneter, fremder Mengen versteht man die Summe der beiden Mengen \(A,B\) in derjenigen Ordnung, die man erhält, wenn man jedes Element \(a\) vor jedes Element \(b\) setzt, aber die Ordnung der Elemente \(a\) unter sich und die der Elemente \(b\) unter sich bestehen läßt.

Anders ausgedrückt: man vereinigt die ordnenden Paarmengen von \(A\) und \(B\) und fügt noch die Menge der Paare \((a,b)\) hinzu. Man sieht unmittelbar: wenn \(A\simeq A'\), \(B\simeq B'\), und wenn \(A\) mit \(B\), \(A'\) mit \(B'\) fremd ist, so ist
\[A+B\simeq A'+B'.\]
Dies berechtigt, die Summe \(\alpha+\beta\) zweier Typen als Typus der Summe \(A+B\) zu definieren, wenn \(A,B\) zwei fremde Mengen vom Typus \(\alpha,\beta\) sind.

\emph{Hier gilt das kommutative Gesetz nicht mehr}; die geordneten Mengen \(B+A\) und \(A+B\) sind, obwohl als Mengen schlechthin aus denselben Elementen zusammengesetzt, verschieden und im allgemeinen auch nicht ähnlich (\(\beta+\alpha\neq\alpha+\beta\)).

Wir schließen sofort die Definition einer Summe mit beliebigem Argument an. Den Elementen \(i\) einer \emph{geordneten} Menge \(J\) weisen wir \emph{paarweise fremde}, geordnete Mengen \(A_i\) zu und verstehen dann unter der \emph{Summe}
\[S=\sum_i^J A_i\]
die Summe der Mengen \(A_i\) in folgender Anordnung: zwei Elemente von \(A_i\) behalten in \(S\) die Ordnung, die sie in \(A_i\) hatten; hingegen ist für ein Element \(a_i\) von \(A_i\) und ein Element \(a_k\) von \(A_k\) (\(i\neq k\))
\[a_i\lessgtr a_k\text{ in }S,\text{ je nachdem }i\lessgtr k\text{ in }J.\]
Die ordnende Paarmenge von \(S\) entsteht also durch Vereinigung \NFolio{76}aller ordnenden Paarmengen der \(A_i\) und Hinzufügung der Paare \((a_i,a_k)\) für \(i<k\).

Hier gilt wieder das \emph{assoziative Gesetz}, nämlich für
\[J=\sum_m^M J_m\]
ist
\[\sum_i^J A_i=\sum_m^M\sum_i^{J_m}A_i.\]
In der Tat, bezeichnen wir die linke und rechte Seite der letzten Formel mit \(L\) und \(R\), so ist die Identität der Elemente beider Mengen schon bekannt. Um die Identität der Ordnung einzusehen, unterscheiden wir für zwei verschiedene Elemente \(a,b\) folgende Fälle:

(1) Sie gehören derselben Menge \(A_i\) an: ihre Ordnung ist dann in \(L\) und \(R\) dieselbe wie in \(A_i\).

(2) Sie gehören verschiedenen Mengen \(A_i\) an, \(a\) zu \(A_i\) und \(b\) zu \(A_k\). Die Ordnung von \(a,b\) in \(L\) ist dieselbe wie die von \(i,k\) in \(J\). Dieser Fall spaltet sich in zwei Unterfälle:

(21) Die Indices \(i,k\) gehören derselben Menge \(J_m\) an. Die Ordnung von \(a,b\) ist in \(R\) dieselbe wie die von \(i,k\) in \(J_m\), und diese ist auch die Ordnung von \(i,k\) in \(J\).

(22) Die Indices \(i,k\) gehören verschiedenen Mengen \(J_m\) an, \(i\) zu \(J_m\) und \(k\) zu \(J_n\). Die Ordnung von \(a,b\) in \(R\) ist dieselbe wie die von \(m,n\) in \(M\), also dieselbe wie die Ordnung von \(i,k\) in \(J\).

Spezielle Fälle des assoziativen Gesetzes sind
\[A+(B+C)=(A+B)+C=A+B+C.\]

Ein \emph{kommutatives} Gesetz gilt nicht; schon wenn wir die Zuordnung der \(A_i\) zu den \(i\) beibehalten und nur aus \(J\) eine andere Menge \(J'\) mit denselben Elementen in anderer Ordnung bilden, sind die geordneten Mengen
\[\sum_i^J A_i\text{ und }\sum_i^{J'}A_i\]
verschieden und im allgemeinen unähnlich. Nur die Ersetzung von \(J\) durch eine \emph{ähnliche} Menge \(K\) ist statthaft: bezeichnet \(i=\varphi(k)\) eine umkehrbar eindeutige, ähnliche Abbildung von \(J\) auf \(K\), und ordnen wir dem Element \(k\) die Menge \(B_k=A_{\varphi(k)}\) zu, so ist
\[\sum_k^K B_k=\sum_i^J A_i.\]
Ferner geht die Summe
\[\sum_i^J A_i\]
bei Ersetzung der \(A_i\) durch \emph{ähnliche}, wieder paarweise fremde \NFolio{77}Mengen in eine \emph{ähnliche} Summe über; dies berechtigt, als Typensumme
\[\sum_i^J\alpha_i\]
den Typus der Mengensumme
\[\sum_i^J A_i\]
zu definieren, wo die \(A_i\) paarweise fremde Mengen vom Typus \(\alpha_i\) sind.

Wenn wir in
\[\sum_i^J A_i\]
einige Indices hervorheben und demgemäß die Summe unter Verwendung von Pluszeichen schreiben wollen, so soll für die Reihenfolge der Indices in \(J\) wie die der Summanden die Schreibweise von links nach rechts maßgebend sein; wir würden also, um auszudrücken, daß \(i<k<l\), schreiben:
\[\begin{gathered}J=\{\ldots,i,\ldots,k,\ldots,l,\ldots\},\\ \sum_i^J A_i=\ldots+A_i+\ldots+A_k+\ldots+A_l+\ldots\end{gathered}\]
Die Punkte deuten die eventuelle Anwesenheit weiterer Elemente vor \(i\), zwischen \(i\) und \(k\) usw. an; das Fehlen solcher Punkte würde also bezeichnen, daß etwa \(i\) das erste, \(k\) das auf \(i\) unmittelbar folgende Element von \(J\) ist usw.

\emph{Beispiele.} \(\omega\) war der Typus der natürlichen Zahlenmenge in natürlicher Ordnung. Setzen wir dieser ein Element \(0\) voran, so entsteht der Typus \(1+\omega\) der Menge \(\{0,\penalty300 1,\penalty300 2,\penalty300 \ldots\}\), die aber der natürlichen Zahlenreihe ähnlich ist. Also haben wir
\[1+\omega=\omega\]
und ebenso, etwa nach dem assoziativen Gesetz,
\[\begin{gathered}2+\omega=(1+1)+\omega=1+(1+\omega)=1+\omega=\omega,\\ n+\omega=\omega.\end{gathered}\]
Setzen wir dagegen der Zahlenreihe ein Element nach, so entsteht der Typus \(\omega+1\) der Menge \(\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 0\}\), die ein letztes Element hat und der Zahlenreihe demnach nicht ähnlich ist, also ist \(\omega+1\neq\omega\) und
\[\omega+1\neq 1+\omega,\]
was die Ungültigkeit des kommutativen Gesetzes beleuchtet. Die geordneten Mengen auf \Go{de-f-74}{S. 74} von den Typen \(\omega,\penalty300 \omega+1,\penalty300 \omega+2,\penalty300 \omega+3,\penalty300 \ldots\) sind sämtlich verschieden. Auf \Go{de-f-71}{S. 71}, 72 haben wir Mengen der Typen \(\omega,\penalty300 \omega^*,\penalty300 \omega+\omega,\penalty300 \omega+\omega^*,\penalty300 \omega^*+\omega\) angegeben, die, wie man sich leicht klar macht, ebenfalls untereinander und von den Typen \(\omega+n\) \NFolio{78}verschieden sind. \(\omega^*+\omega\) ist der Typus der Reihe der ganzen Zahlen
\[\ldots,-3,-2,-1,0,1,2,3,\ldots\]
in natürlicher Ordnung.

Ordnen wir jeder natürlichen Zahl \(i\) eine natürliche Zahl \(\alpha_i\) zu, so ist
\[\sum_i\alpha_i=\alpha_1+\alpha_2+\alpha_3+\ldots=\omega;\]
denn wir können als Mengen \(A_i\) die folgenden Mengen natürlicher Zahlen wählen:
\[\begin{aligned}A_1&=\{1,\ldots,\alpha_1\}\\ A_2&=\{\alpha_1+1,\ldots,\alpha_1+\alpha_2\}\\ A_3&=\{\alpha_1+\alpha_2+1,\ldots,\alpha_1+\alpha_2+\alpha_3\}\\ &\ldots\end{aligned}\]
wonach \(\sum_i A_i\) einfach die natürliche Zahlenreihe wird. Z. B. ist
\[\begin{gathered}1+1+1+\ldots=\omega,\\ 2+2+2+\ldots=\omega,\\ 1+2+3+\ldots=\omega.\end{gathered}\]

\emph{Produkte endlich vieler Faktoren.} Als das Produkt zweier Mengen \(A,B\) hatten wir im wesentlichen\Fn{Eigentlich war eine Zuordnung zu einem zweigliedrigen Argument, etwa \(\{1,2\}\), zu verabreden: wir dachten uns diese durch geordnete Schreibweise ausgedrückt.} die Menge der geordneten Paare \((a,b)\) definiert, wo \(a\) die Menge \(A\), \(b\) die Menge \(B\) durchläuft. Um im Falle geordneter Mengen auch das Produkt zu ordnen, bietet sich ein Verfahren dar, das man mit glücklichem Ausdruck die \emph{lexikographische} Anordnung genannt hat. Die Reihenfolge der Worte in einem Lexikon ist ja die, daß man die Worte zunächst nach der alphabetischen Reihenfolge der ersten Buchstaben ordnet, bei Übereinstimmung dieser nach der Reihenfolge der zweiten Buchstaben, bei Gleichheit auch dieser nach der Reihenfolge der dritten Buchstaben usw. Übertragen wir dies auf unsere Paare \((a,b)\), worin \(a\) das erste, \(b\) das zweite Element ist, so werden wir also definieren:
\[(a,b)<(a',b'),\]
wenn entweder
\[a<a'\text{ in }A\]
oder
\[a=a',\quad b<b'\text{ in }B.\]
Das so geordnete Produkt bezeichnen wir mit \(BA\); es ist von der Menge \(AB\) der lexikographisch geordneten Paare \((b,a)\) zu unterscheiden, mit der es äquivalent, aber im allgemeinen nicht ähnlich \NFolio{79}ist.\Fn{Die Reihenfolge der Faktoren ist natürlich konventionell; G. \Name{Cantor} selbst hat die Bezeichnungsweise gewechselt und wir haben uns hier an seine zweite, auch sonst ziemlich allgemein akzeptierte Schreibart angeschlossen. Es wäre übrigens auch möglich, \(AB\) als geordnete Menge der Paare \((a,b)\) zu definieren, die aber dann „antilexikographisch“ nicht nach dem ersten, sondern nach dem letzten differierenden Element zu ordnen wäre, d. h. so, daß \((a,b)<(a',b')\), wenn entweder \(b<b'\) oder \(b=b'\), \(a<a'\). Diese Modifikation wäre für die spätere Ausdehnung des Produktbegriffs weniger zweckmäßig.} Auch bei der Multiplikation geordneter Mengen gilt also kein kommutatives Gesetz. Ersetzen wir \(A,B\) durch \emph{ähnliche} Mengen \(A',B'\), so geht auch das Produkt \(BA\) in ein \emph{ähnliches} \(B'A'\) über. Dies berechtigt, als Produkt \(\beta\alpha\) zweier Typen den Typus des Produkts \(BA\) zu definieren, wenn \(A,B\) irgend zwei Mengen von den Typen \(\alpha,\beta\) sind.

Ist \(P\) irgend eine Menge geordneter Paare \((a,b)\), wobei \(a\) eine Menge \(A\) und, bei festem \(a\), \(b\) eine Menge \(B_a\) durchläuft, so können wir, falls \(A\) und jedes \(B_a\) geordnet ist, auch die Menge \(P\) lexikographisch ordnen.\Fn{Die verschiedenen \(B_a\) brauchen nicht einer und derselben geordneten Menge anzugehören.} Ist \(P_a\) die Menge der Paare mit festem \(a\), so ist offenbar
\[P=\sum_a^A P_a,\quad P_a\simeq B_a.\]
Wenn alle \(B_a=B\) sind, so ist \(P=BA\); bezeichnet man die Typen von \(A,B\) mit \(\alpha,\beta\), so ist also
\[\sum_a^A\beta=\beta\alpha,\]
die Summe gleicher Summanden \(\beta\), über ein Argument vom Typus \(\alpha\), gibt das Produkt \(\beta\alpha\). Diese Beziehung zwischen Summe und Produkt ist nützlich, um sich die Bedeutung der Reihenfolge der Faktoren in einem Produkt einzuprägen: \(\beta\alpha\) wird erhalten, indem man für jedes Element von \(A\) eine Menge vom Typus \(\beta\) setzt, „\(\beta\) in \(\alpha\) einsetzt“.

Aus dem assoziativen Summengesetz folgt für die oben erklärte Menge \(P\):
\[\sum_a^A P_a=\sum_i^J\sum_a^{A_i}P_a,\text{ falls }A=\sum_i^J A_i\]
und insbesondere für Gleichheit aller \(B_a=B\):
\[BA=\sum_i^J BA_i\]
oder
\[B\sum_i^J A_i=\sum_i^J BA_i.\] \NFolio{80}Ein Produkt, dessen \emph{letzter} (zweiter) Faktor eine Summe ist, kann also in eine Summe von Produkten aufgelöst werden: das ist der Teil des \emph{distributiven} Gesetzes zwischen Summe und Produkt, der bei geordneten Mengen bestehen bleibt. Insbesondere ist
\[B(A_1+A_2)=BA_1+BA_2.\]
Die Mengen \((B_1+B_2)A\) und \(B_1A+B_2A\) sind dagegen zwar als ungeordnete Mengen identisch, aber als geordnete verschieden und im allgemeinen unähnlich (hierzu wie zur Ungültigkeit des kommutativen Gesetzes vgl. die späteren Beispiele).

Analog definieren wir das Produkt aus einer endlichen Faktorenzahl.\Fn{Selbst, wenn es sich um eine \emph{Folge} von Mengen handelt, wäre das lexikographische Verfahren noch anwendbar. Wir verschieben diesen Fall indessen bis zur Entwicklung des allgemeinen Produktbegriffs (\Go{de-K6-3}{Kap. VI, § 3}).} Wir ordnen den Zahlen \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) die Mengen \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\) zu, bilden also einen Mengenkomplex \((A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m)\) und ordnen die Menge der zugehörigen Elementenkomplexe \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) lexikographisch, nämlich
\[(a_1,a_2,\ldots,a_m)<(b_1,b_2,\ldots,b_m),\]
wenn entweder
\[a_1<b_1\text{ in }A_1,\]
oder
\[a_1=b_1,\quad a_2<b_2\text{ in }A_2,\]
oder
\[a_1=b_1,\quad a_2=b_2,\quad a_3<b_3\text{ in }A_3\text{ usw.}\]
Auch der Ausdruck: Ordnung nach den ersten differierenden Elementen oder \emph{nach ersten Differenzen} ist geeignet, das Wesen dieser Anordnung zu bezeichnen.

Das in dieser Weise geordnete Produkt \(\gP A_i\) bezeichnen wir mit
\[A_mA_{m-1}\cdots A_2A_1\]
und seinen Typus, der nur von den Typen \(\alpha_i\) der Mengen \(A_i\) abhängt, mit
\[\alpha_m\alpha_{m-1}\cdots\alpha_2\alpha_1.\]
Das kommutative Gesetz gilt nicht, wohl aber das \emph{assoziative}, von dem wir uns auf einen Spezialfall beschränken können, aus dem die allgemeine Formel, da es sich nur um endliche Faktorenzahl handelt, abgeleitet werden kann. Es ist nämlich
\[(CB)A\simeq C(BA)\simeq CBA\]
und demnach
\[(\gamma\beta)\alpha=\gamma(\beta\alpha)=\gamma\beta\alpha;\]
denn der Komplex \((a,b,c)\), das geordnete Paar \((p,\penalty300 c)=\left((a,\penalty300 b),\penalty300 c\right)\), dessen erstes Element selbst ein geordnetes Paar \(p=(a,b)\) ist, und das \NFolio{81}geordnete Paar \((a,\penalty300 q)=\left(a,\penalty300 (b,\penalty300 c)\right)\) entsprechen einander umkehrbar eindeutig, und die lexikographische Anordnung ist in allen drei Fällen dieselbe, wenn \(a,\penalty300 b,\penalty300 c,\penalty300 p,\penalty300 q\) resp. die Mengen \(A,\penalty300 B,\penalty300 C,\penalty300 BA,\penalty300 CB\) durchlaufen.

Das \emph{distributive} Gesetz gestattet wiederum nur die Auflösung des \emph{letzten Faktors}, z. B.
\[CB\sum_i^J A_i=\sum_i^J CBA_i.\]
Wir fügen noch die leicht einzusehenden Formeln für \emph{Umkehrung} einer Summe oder eines Produkts hinzu. Es ist
\[\left(\sum_i^J A_i\right)^*=\sum_i^{J^*}A_i^*,\]
z. B.
\[(A_1+A_2)^*=A_2^*+A_1^*,\]
und
\[\begin{gathered}(BA)^*=B^*A^*,\\ (CBA)^*=C^*B^*A^*\quad\text{ usw.}\end{gathered}\]
Bei der Summe sind also nicht nur die Summanden, sondern auch das Argument, d. h. die Reihenfolge der Summanden umzukehren; beim Produkt sind nur die Faktoren, nicht ihre Reihenfolge umzukehren.

Auf Grund der Definitionen, die für Summe und Produkt von Mächtigkeiten einerseits, von Ordnungstypen andererseits gegeben worden sind, hat der Typus \(\sum_i\alpha_i\) die Mächtigkeit \(\sum_i\mathfrak{a}_i\), wenn \(\mathfrak{a}_i\) die Mächtigkeit des Typus \(\alpha_i\) ist, und das Produkt \(\beta\alpha\) die Mächtigkeit \(\mathfrak{b}\mathfrak{a}=\mathfrak{a}\mathfrak{b}\), wenn \(\mathfrak{a},\mathfrak{b}\) die Mächtigkeiten der Typen \(\alpha,\beta\) sind.

Eine Definition des geordneten Produkts im Falle eines allgemeinen Arguments können wir erst später geben, ebenso auch die Definition einer \emph{Potenz} mit beliebiger geordneter Basis und geordnetem Exponenten. Indessen hat es natürlich kein Bedenken, schon jetzt \(\alpha\alpha=\alpha^2\), \(\alpha\alpha\alpha=\alpha^3\) usw. zu schreiben.

\emph{Beispiele.} Es ist
\[\begin{aligned}2\omega&=2+2+2+\ldots=\omega,\\ \omega 2&=\omega+\omega.\end{aligned}\]
Ist nämlich \(A=\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots\}\) die natürliche Zahlenreihe vom Typus \(\omega\), \(B=\{1,2\}\) eine Menge von zwei Elementen, also vom Typus \(2\), so ist \(\beta\alpha=2\omega\) der Typus der lexikographisch geordneten Menge von Paaren \((a,b)\), hingegen \(\alpha\beta=\omega 2\) der Typus der lexikographisch geordneten \NFolio{82}Menge von Paaren \((b,a)\). Die erste Menge \(BA\) besteht aus den Paaren
\[(1,1)(1,2)(2,1)(2,2)(3,1)(3,2)\ldots\]
in der hier angegebenen Reihenfolge (von links nach rechts), die zweite Menge \(AB\) aus den Paaren
\[(1,1)(1,2)(1,3)\ldots(2,1)(2,2)(2,3)\ldots.\]
Die erste Menge ist der natürlichen Zahlenreihe ähnlich, die zweite nicht, also ist
\[2\omega\neq\omega 2\]
(Ungültigkeit des kommutativen Gesetzes). Eben daraus folgt auch
\[(1+1)\omega=2\omega=\omega\neq\omega+\omega=1\omega+1\omega,\]
ein Beispiel für die Ungültigkeit des distributiven Gesetzes bezüglich des ersten Faktors.

Ebenso ist für jede natürliche Zahl \(n\)
\[\begin{aligned}n\omega&=n+n+n+\ldots=\omega,\\ \omega n&=\omega+\omega+\ldots+\omega,\end{aligned}\]
und die Typen \(\omega n\) sind allesamt verschieden, da eine Menge vom Typus \(\omega n\) genau \(n\) Elemente \emph{ohne unmittelbaren Vorgänger} (\Go{de-K4-3}{§ 3}) besitzt.

Der Typus
\[\omega^2=\omega\omega=\omega+\omega+\omega+\ldots\]
ist der der lexikographisch geordneten Paarmenge
\[(1,1)(1,2)(1,3)\ldots(2,1)(2,2)(2,3)\ldots(3,1)(3,2)(3,3)\ldots\ldots,\]
also einer Folge (vom Typus \(\omega\)) von Folgen des Typus \(\omega\). Eine Menge dieses Typus ist auch die letzte in der Zusammenstellung \Go{de-f-72}{S. 72}.

Weiter ist z. B.
\[\omega+\omega^2=\omega(1+\omega)=\omega\omega=\omega^2,\]
während
\[\omega^2+\omega=\omega(\omega+1)\]
ein neuer Typus ist.

Nach dem assoziativen Summengesetz ist
\[\begin{aligned}(\omega+\omega)\omega&=(\omega+\omega)+(\omega+\omega)+(\omega+\omega)+\ldots\\ &=\omega+\omega+\omega+\omega+\ldots=\omega^2,\end{aligned}\]
oder nach dem assoziativen Produktgesetz
\[(\omega+\omega)\omega=(\omega 2)\omega=\omega(2\omega)=\omega\omega=\omega^2.\]
Hingegen ist
\[\omega(\omega+\omega)=\omega\omega 2=\omega^2 2=\omega^2+\omega^2\]
ein neuer Typus.

Wir haben hier mehrfach die Verschiedenheit von Typen behauptet, ohne sie ausführlich zu begründen, was gelegentlich bei der Theorie \NFolio{83}der Ordnungszahlen (\Go{de-K5}{Kap. V}) nachgeholt werden wird. Die bisherigen Fälle subsumieren sich größtenteils unter den allgemeineren, daß zwei \emph{Polynome} der Form
\[\omega^n a_0+\omega^{n-1}a_1+\ldots+\omega^2a_{n-2}+\omega a_{n-1}+a_n,\]
worin der „Grad“ \(n\) eine natürliche Zahl, die „Koeffizienten“ \(a_0\ldots a_n\) ganze Zahlen \(\geqq 0\) und \(a_0>0\) ist, nur dann gleich sind, wenn der Grad und die Koeffizienten beiderseits übereinstimmen.

Kehrt man die Menge \(\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 0\}\) um, so entsteht \(\{0,\penalty300 \ldots,\penalty300 3,\penalty300 2,\penalty300 1\}\), also ist
\[(\omega+1)^*=1+\omega^*=1^*+\omega^*,\]
nicht etwa \(=\omega^*+1\), welches \(=(1+\omega)^*=\omega^*\) ist.

Ebenso ist
\[(\omega+\omega)^*=\omega^*+\omega^*,\]
also
\[(\omega 2)^*=\omega^*2=\omega^*2^*,\]
nicht etwa \(=2^*\omega^*=(2\omega)^*=\omega^*\).

Die Umkehrung von
\[\omega\omega=\omega+\omega+\omega+\ldots\]
ist
\[\omega^*\omega^*=\ldots+\omega^*+\omega^*+\omega^*.\]

\UnitStart{K4-3}{2}{§ 3. Die Strecken einer geordneten Menge}{0}
\SecTitle{§ 3. Die Strecken einer geordneten Menge.}
Jedes Element \(a\) der geordneten Menge \(A\) bestimmt die Menge \(A^a\) der ihm vorhergehenden und die Menge \(A_a\) der ihm folgenden Elemente, wobei im Sinne geordneter Addition
\[A=A^a+\{a\}+A_a\]
ist; wir nennen \(A^a\) die zu \(a\) gehörige \emph{Anfangsstrecke} und \(A_a\) die \emph{Endstrecke}. Wenn \(A^a=0\) ist, so ist \(a\) das erste Element (Anfangselement) von \(A\) und umgekehrt: natürlich braucht \(A\) kein erstes Element zu haben. Entsprechendes gilt von \(A_a\) und dem etwaigen letzten Element. Das erste oder letzte Element bezeichnen wir als ein \emph{Randelement}; \(A\) kann zwei Randelemente oder eins oder keins haben. Eine nichtverschwindende Menge ohne Randelemente heiße \emph{offen}; eine offene Menge ist jedenfalls unendlich.

Zwei Elemente \(a<b\) von \(A\) bestimmen die Menge
\[A_a^b=\gD(A_a,A^b)\]
der Elemente, die gleichzeitig \(>a\) und \(<b\) oder \emph{zwischen} \(a\) und \(b\) liegen; wir nennen sie die zu \(a,b\) gehörige \emph{Mittelstrecke}. Es ist
\[A=A^a+\{a\}+A_a^b+\{b\}+A_b.\]
Ist \(A_a^b=0\), so daß also kein Element zwischen \(a\) und \(b\) liegt, so heißen diese Elemente \emph{benachbart} (konsekutiv), \(a\) der \emph{unmittel-} \NFolio{84}\emph{bare Vorgänger} von \(b\), \(b\) der \emph{unmittelbare Nachfolger} von \(a\). Mengen ohne benachbarte Elemente (die Nullmenge und Mengen aus einem Element ausgeschlossen) heißen \emph{dicht}; eine dichte Menge ist jedenfalls unendlich. Zwischen zwei Elementen einer dichten Menge liegen unendlich viele weitere Elemente.

Die Mengen der reellen oder rationalen oder irrationalen Zahlen in natürlicher Ordnung sind dicht.

Anfangs-, End- und Mittelstrecken heißen zusammen \emph{Strecken}. Wir rechnen ihnen also die bestimmenden Elemente nicht zu; soll dies geschehen, so werden wir gelegentlich von \emph{Intervallen} sprechen.

Wir geben die Anfangs- und Endstrecken einer \emph{Summe} und eines \emph{Produkts} an. Ist
\[A=\sum_i^J A_i,\]
\(a_i\) ein Element von \(A_i\), und gelten die Zerlegungen
\[\begin{gathered}A_i=B_i+\{a_i\}+C_i,\\ J=K+\{i\}+L,\end{gathered}\]
(also \(K\) die zu \(i\) gehörige Anfangsstrecke von \(J\), \(B_i\) die zu \(a_i\) gehörige Anfangsstrecke von \(A_i\), ebenso \(L\) und \(C_i\) die bezüglichen Endstrecken), so ist nach dem assoziativen Gesetz
\[A=\sum_k^K A_k+B_i+\{a_i\}+C_i+\sum_l^L A_l,\]
also
\[\sum_k^K A_k+B_i,\quad C_i+\sum_l^L A_l\]
die durch \(a_i\) bestimmte Anfangs- resp. Endstrecke von \(A\).

Für ein Produkt
\[A=A_mA_{m-1}\cdots A_2A_1,\]
d. h. die lexikographisch geordnete Menge der Elementkomplexe
\[a=(a_1,a_2,\ldots,a_{m-1},a_m)\]
bestimmt sich die durch \(a\) bewirkte Zerlegung \(A=B+\{a\}+C\) aus den Zerlegungen
\[A_i=B_i+\{a_i\}+C_i\quad(i=1,2,\ldots,m)\]
auf folgende Art, die wir der einfachen Schreibweise wegen an einem Produkt von drei Faktoren illustrieren. Zunächst ist nach dem distributiven Gesetz
\[A_3A_2A_1=A_3A_2B_1+A_3A_2\{a_1\}+A_3A_2C_1.\]
In der mittleren Menge kann man, da der letzte Faktor aus einem Element besteht, die zugehörigen Komplexe also ein festes Anfangselement \NFolio{85}\(a_1\) haben, ersichtlich auf den vorletzten Faktor das distributive Gesetz anwenden und erhält
\[A_3A_2\{a_1\}=A_3B_2\{a_1\}+A_3\{a_2\}\{a_1\}+A_3C_2\{a_1\},\]
ebenso
\[A_3\{a_2\}\{a_1\}=B_3\{a_2\}\{a_1\}+\{a_3\}\{a_2\}\{a_1\}+C_3\{a_2\}\{a_1\}.\]
Die mittlere Menge der letzten Formel besteht nunmehr aus dem einen Komplex \(a=(a_1,a_2,a_3)\); dieser bestimmt also in \(A\) die Anfangsstrecke
\[B=A_3A_2B_1+A_3B_2\{a_1\}+B_3\{a_2\}\{a_1\}\]
und die Endstrecke
\[C=C_3\{a_2\}\{a_1\}+A_3C_2\{a_1\}+A_3A_2C_1.\]
Die entsprechende Typenzerlegung ist:
\[\begin{aligned}\alpha&=\alpha_3\alpha_2\alpha_1,\\ \alpha_i&=\beta_i+1+\gamma_i,\quad\alpha=\beta+1+\gamma:\\ \beta&=\alpha_3\alpha_2\beta_1+\alpha_3\beta_2+\beta_3,\\ \gamma&=\gamma_3+\alpha_3\gamma_2+\alpha_3\alpha_2\gamma_1.\end{aligned}\]
Es ist leicht, diese Formeln auch unmittelbar aus der lexikographischen Ordnung zu gewinnen.

\UnitStart{K4-4}{2}{§ 4. Die Stücke einer geordneten Menge}{0}
\SecTitle{§ 4. Die Stücke einer geordneten Menge.}
Ist \(a\) ein Element, \(M\) eine nichtverschwindende Teilmenge von \(A\), so drücken wir durch
\[a<M\quad\text{ oder }\quad M>a\]
aus, daß \(a\) jedem Element \(m\) von \(M\) vorangeht; analog ist \(a>M\) oder \(M<a\) zu erklären. Für zwei nichtverschwindende Teilmengen \(M,N\) bedeute
\[M<N\quad\text{ oder }\quad N>M,\]
daß jedes Element \(m\) jedem Element \(n\) vorangeht.\Fn{Damit dies nicht zu Kollisionen mit den bereits definierten Elementbeziehungen \(a\lessgtr b\) führe, wollen wir voraussetzen, daß kein Element von \(A\) zugleich Teilmenge von \(A\) sei, oder wenigstens, daß von zwei verschiedenen Elementen von \(A\) nie zugleich das eine eine Menge und das andere ein Element dieser Menge sei. Sollte dann \(m\) zugleich Element und nichtverschwindende Teilmenge \(M\) von \(A\) sein, so ist \(m=M=\{m\}\), und die Relationen \(a<m\) und \(a<M\) widersprechen einander nicht. Dem Leser wird die gemachte Voraussetzung so selbstverständlich erscheinen, daß er schon ihre Erwähnung für überflüssig hält (vgl. \Go{de-f-43}{S. 43} Anm.); der Verzicht auf sie würde im folgenden eine umständlichere und weniger suggestive Bezeichnungsweise bedingen.}

Eine nichtverschwindende Teilmenge \(M\) von \(A\) bestimmt drei weitere Teilmengen von \(A\):
\NFolio{86}\[\begin{aligned}A^M&=\text{ Menge der Elemente }x<M,\\ A_M&=\text{ Menge der Elemente }z>M,\\ |M|&=\text{ Menge der übrigen Elemente }y.\end{aligned}\]
Zu den \(y\) gehören die Elemente von \(M\) selbst, es ist also \(|M|\) von Null verschieden, wogegen eine der ersten beiden Mengen oder beide auch verschwinden können. Soweit diese Elemente vorhanden sind, ist stets \(x<y<z\), und es gilt also die Summenformel
\[A=A^M+|M|+A_M,\]
analog der Zerlegung von \(A\) durch ein Element.

Ist z. B. \(A\) die Menge der reellen Zahlen in natürlicher Ordnung, \(M\) die Menge der rationalen Zahlen \(>0\) und \(<1\), so ist
\[\begin{aligned}A^M&\text{ die Menge der reellen Zahlen }\leqq 0,\\ A_M&\text{ die Menge der reellen Zahlen }\geqq 1,\\ |M|&\text{ die Menge der reellen Zahlen }>0\text{ und }<1.\end{aligned}\]
Wenn \(A^M=0\), wenn es also kein Element \(x<M\) gibt, so könnte man \(M\) (analog zu einem Anfangselement) eine Anfangsmenge von \(A\) nennen; wir wollen lieber sagen: \emph{\(A\) ist mit \(M\) koinitial.} Wenn \(A_M=0\), wenn es also kein Element \(z>M\) gibt, so sagen wir: \emph{\(A\) ist mit \(M\) konfinal.}\Fn{Wir haben also, was der Leser beachten möge, hiermit einseitige Relationen einer Menge zu einer nicht verschwindenden Teilmenge definiert; der Ausdruck „\(A\) ist mit \(M\) koinitial oder konfinal“ setzt stillschweigend \(A\supseteqq M\supset 0\) voraus. Natürlich könnte man auch eine symmetrische Definition geben: die beiden nichtverschwindenden Teilmengen \(M,N\) heißen koinitial, wenn \(A^M=A^N\). Obwohl dies den Sprachgebrauch weniger beengen würde, haben wir es vorteilhafter gefunden, bei der Definition des Textes zu bleiben.} Z. B. ist die Menge der reellen Zahlen mit der Menge der natürlichen Zahlen konfinal, weil keine reelle Zahl größer ist als sämtliche natürliche Zahlen, und mit der Menge der ganzen Zahlen sowohl koinitial als konfinal. Alles, was von der einen der beiden Relationen koinitial und konfinal gesagt ist, ist mit den entsprechenden Vertauschungen (z. B. der Zeichen \(\lessgtr\)) auch auf die andere zu übertragen.

Wir können dem Leser den Beweis der \emph{Transitivität} dieser Relationen überlassen:

I. \emph{Ist \(A\) mit \(B\), \(B\) mit \(C\) koinitial, so ist auch \(A\) mit \(C\) koinitial.}

II. \emph{Ist \(A\supseteqq B\supseteqq C\) und \(A\) mit \(C\) koinitial, so ist auch \(A\) mit \(B\) und \(B\) mit \(C\) koinitial.}

Wenn \(M\) kein letztes, aber \(A_M\) ein erstes Element \(z\) hat (\(z\) also das erste Element \(>M\) ist), so schreibt man
\[z=\limsup M\] \NFolio{87}und nennt \(z\) einen \emph{oberen Limes}; \(z\) ist zugleich oberer Limes der Anfangsstrecke \(A^z\) und aller Mengen, mit denen diese konfinal ist. Entsprechend ist ein unterer Limes
\[x=\liminf M\]
dadurch definiert, daß \(A^M\) ein letztes Element \(x\) und \(M\) kein erstes Element hat. Die Elemente von \(A\) zerfallen hiernach in vier Arten: sie sind entweder nur obere Limites oder nur untere oder beides oder keins von beiden. Z. B. ist in der Menge der reellen oder rationalen Zahlen jedes Element beiderseitiger Limes; in der Menge
\[\left\{\frac{0}{1},\frac{1}{2},\frac{2}{3},\frac{3}{4},\ldots,1\right\}\]
ist nur \(1\) oberer Limes.

Zwei nichtverschwindende Teilmengen \(M,N\) von \(A\), für die \(M<N\), bestimmen die Menge
\[A_M^N=\gD(A_M,A^N)\]
aller Elemente, die zugleich \(>M\) und \(<N\), also zwischen \(M\) und \(N\) liegen. Offenbar gilt die Summenformel
\[A=A^M+|M|+A_M^N+|N|+A_N\]
analog der Zerlegung von \(A\) durch zwei Elemente; zugleich ist
\[\begin{aligned}A^N&=A^M+|M|+A_M^N,\\ A_M&=A_M^N+|N|+A_N.\end{aligned}\]
Wenn \(A_M^N=0\), also zwischen \(M\) und \(N\) kein Element liegt, so heißen diese beide\Sic{h10} Teilmengen \emph{benachbart}; z. B. sind in der Menge der reellen Zahlen die Menge der rationalen Zahlen \(<0\) und die Menge der rationalen Zahlen \(\geqq 0\) benachbart. Für benachbarte Teilmengen \(M<N\) ist
\[A=A^N+A_M.\]

Unter einem \emph{Stück} einer geordneten Menge \(A\) verstehen wir eine Teilmenge \(M\), die zugleich mit zwei Elementen jedes zwischen ihnen liegende Element enthält (wenn also \(a<b\) zu \(M\) gehören, soll \(A_a^b\subset M\) sein). Wir rechnen zu den Stücken auch die Nullmenge und die aus einem einzigen Element bestehenden Teilmengen.

Ist \(M\) ein nichtverschwindendes Stück, so muß jedes Element von \(A-M\) entweder \(<M\) oder \(>M\) sein, wie unmittelbar aus der Definition folgt. Demnach ist
\[A=A^M+M+A_M,\]
die früher definierte Menge \(|M|\) ist hier mit \(M\) identisch. Zu jedem Stück \(M\) ist also eine Summendarstellung \(A=P+M+Q\) möglich (auch für \(M=0\), wo diese Darstellung allerdings nicht eindeutig \NFolio{88}bestimmt ist); umgekehrt ist evident, daß bei dieser wie bei jeder Summendarstellung \(A=\sum A_i\) jeder Summand ein Stück ist.

Der Durchschnitt beliebig vieler Stücke ist wieder ein Stück. Die Summe zweier fremder Stücke, deren keins Null ist, ist nur dann ein Stück, wenn die beiden Summanden benachbart sind; die Summe zweier Stücke mit gemeinsamen Elementen ist immer ein Stück. Die Summe beliebig vieler Stücke, die paarweise mindestens ein Element gemein haben, ist jedenfalls ein Stück.

\emph{Anfangsstück} von \(A\) nennen wir eine Teilmenge \(M\), die zu jedem Element gleichzeitig jedes frühere Element enthält (wenn \(a\) zu \(M\) gehört, soll \(A^a\subset M\) sein); entsprechend ist ein \emph{Endstück} zu erklären. Die Nullmenge betrachten wir sowohl als Anfangs- wie als Endstück. Für ein nichtverschwindendes Anfangsstück resp. Endstück gilt
\[A=M+A_M\quad\text{ resp. }\quad A=A^M+M,\]
d. h. eine Summendarstellung \(A=M+Q\) resp. \(A=P+M\) (auch für \(M=0\) gilt das gleiche); umgekehrt ist der erste resp. letzte Summand einer Summe \(A\) ein Anfangsstück resp. Endstück von \(A\).

Anfangs- und Endstücke sind spezielle Fälle von Stücken; Strecken sind spezielle Fälle von Stücken, insbesondere Anfangsstrecken von Anfangsstücken, Endstrecken von Endstücken. Summe und Durchschnitt beliebig vieler Anfangsstücke (Endstücke) ist wieder ein solches. Von zwei verschiedenen Anfangsstücken (Endstücken) ist das eine eine Teilmenge des anderen.

Die oben definierten Mengen \(A^M\), \(A_M\), \(|M|\), \(A_M^N\) sind sämtlich Stücke von \(A\). Die Menge \(|M|\) ist das Stück, das mit \(M\) zugleich koinitial und konfinal ist; \(A^M+|M|\) ist das Anfangsstück, das mit \(M\) konfinal ist, \(|M|+A_M\) das mit \(M\) koinitiale Endstück. Bei benachbarten Mengen \(M<N\) ist \(A^N\) mit \(M\) konfinal, \(A_M\) mit \(N\) koinitial.

Wir geben wieder die Anfangs- und Endstücke einer \emph{Summe} und eines \emph{Produkts}, d. h. die Zerlegungen
\[A=B+C\]
an (\(B\) und \(C\) seien von Null verschieden). Der Kürze halber bemerken wir voraus: für eine nichtverschwindende Teilmenge \(A'\) von \(A\) ist
\[A'=\gD(A',B)+\gD(A',C)=B'+C';\]
sind \(B',C'\) beide von Null verschieden, so sagen wir, daß \(A'\) zerlegt wird, andernfalls, daß \(A'\) unzerlegt bleibt. Ist nun
\[A=\sum_i^J A_i,\]
wobei wir zur Vermeidung nutzloser Weitläufigkeiten alle Summanden \NFolio{89}\(\supset 0\) annehmen, so bleibt \emph{entweder} jeder Summand unzerlegt und dann ist
\[\begin{gathered}J=K+L,\\ B=\sum_k^K A_k,\quad C=\sum_l^L A_l;\end{gathered}\]
\emph{oder} ein Summand \(A_i\) (und nur einer) wird zerlegt, und dann ist
\[\begin{gathered}J=K+\{i\}+L,\quad A_i=B_i+C_i,\\ B=\sum_k^K A_k+B_i,\quad C=C_i+\sum_l^L A_l.\end{gathered}\]
Für ein Produkt, bei dem wir uns wieder auf drei Faktoren
\[A=A_3A_2A_1\]
beschränken wollen, ist zu unterscheiden: \emph{entweder} bleibt die Menge der Komplexe \((a_1,a_2,a_3)\) mit festem \(a_1\) stets unzerlegt, \emph{oder} eine dieser Mengen wird zerlegt, aber die Menge der Komplexe mit festem \(a_1\) und \(a_2\) bleibt stets unzerlegt, \emph{oder} auch eine von diesen Mengen wird zerlegt. Je nachdem haben wir: entweder
\[\begin{gathered}A_1=B_1+C_1,\\ B=A_3A_2B_1,\quad C=A_3A_2C_1;\end{gathered}\]
oder
\[\begin{gathered}A_1=B_1+\{a_1\}+C_1,\quad A_2=B_2+C_2,\\ B=A_3A_2B_1+A_3B_2\{a_1\},\quad C=A_3C_2\{a_1\}+A_3A_2C_1;\end{gathered}\]
oder
\[\begin{gathered}A_1=B_1+\{a_1\}+C_1,\quad A_2=B_2+\{a_2\}+C_2,\quad A_3=B_3+C_3,\\ B=A_3A_2B_1+A_3B_2\{a_1\}+B_3\{a_2\}\{a_1\},\\ C=C_3\{a_2\}\{a_1\}+A_3C_2\{a_1\}+A_3A_2C_1.\end{gathered}\]
Wir schließen hier noch die Definition der \emph{relativen Dichtigkeit} an. Die Beziehungen koinitial und konfinal können wir auch so definieren: die (nichtverschwindende) Menge \(A\) ist mit \(M\) koinitial, wenn es zu jedem Element \(a\) von \(A\) ein Element \(m\) von \(M\) derart gibt, daß \(m\leqq a\), oder wenn jedes \emph{Anfangsintervall} \(A^a+\{a\}\) mindestens ein Element von \(M\) enthält. \(A\) ist mit \(M\) konfinal, wenn es zu jedem \(a\) ein \(m\geqq a\) gibt, oder wenn jedes \emph{Endintervall} \(\{a\}+A_a\) mindestens ein Element von \(M\) enthält. Nach dieser Analogie definieren wir (allerdings mit verändertem sprachlichem Ausdruck) für eine aus mindestens zwei Elementen bestehende Menge \(A\): die Menge \(M\subseteqq A\) heißt \emph{in \(A\) dicht}, wenn es zu jedem Elementpaar \(a<b\) von \(A\) ein Elementpaar \(m<n\) von \(M\) derart gibt, daß \(a\leqq m<n\leqq b\), oder wenn jedes \emph{Mittelintervall} \(\{a\}+A_a^b+\{b\}\) mindestens zwei Elemente von \(M\) enthält. Hier gelten wiederum die \emph{Transitivitätssätze}:

\NFolio{90}III. \emph{Ist \(C\) in \(B\), \(B\) in \(A\) dicht, so ist auch \(C\) in \(A\) dicht.}

IV. \emph{Ist \(A\supseteqq B\supseteqq C\) und \(C\) in \(A\) dicht, so ist auch \(C\) in \(B\) und \(B\) in \(A\) dicht.}

Für eine (absolut) \emph{dichte} Menge \(A\) können wir einfacher sagen: \(M\) ist in \(A\) dicht, wenn zwischen zwei Elementen von \(A\) stets ein Element von \(M\) liegt. Z. B. ist die Menge der rationalen Zahlen in der Menge der reellen Zahlen dicht.

\UnitStart{K4-5}{2}{§ 5. Stetigkeit}{0}
\SecTitle{§ 5. Stetigkeit.}
Eine Zerlegung in zwei nichtverschwindende Stücke
\[A=P+Q\]
möge ein \emph{Sprung} heißen, wenn \(P\) ein letztes Element und \(Q\) ein erstes hat; ein \emph{Schnitt}, wenn \(P\) ein letztes und \(Q\) kein erstes, oder umgekehrt \(P\) kein letztes und \(Q\) ein erstes Element hat; eine \emph{Lücke}, wenn weder \(P\) ein letztes noch \(Q\) ein erstes Element hat.

Von zwei benachbarten Teilmengen \(M<N\) sagen wir, daß sie die Zerlegung
\[A=A^N+A_M=P+Q\]
bestimmen (\(P\) das mit \(M\) konfinale Anfangsstück, \(Q\) das mit \(N\) koinitiale Endstück). Sie bestimmen einen Sprung, wenn \(M\) ein letztes Element \(m\) und \(N\) ein erstes \(n\) hat, wobei \(m,n\) benachbarte Elemente sind; einen Schnitt, wenn \(M\) ein letztes Element \(m=\liminf N\) und \(N\) kein erstes, oder \(M\) kein letztes und \(N\) ein erstes Element \(n=\limsup M\) hat; eine Lücke, wenn weder \(M\) ein letztes noch \(N\) ein erstes Element hat.

Eine \emph{dichte} Menge war eine Menge ohne benachbarte Elemente, d. h. ohne Sprünge. Ihre Zerlegungen sind also Schnitte oder Lücken. Die Menge der rationalen Zahlen z. B. ist dicht; ihre Schnitte sind, wenn \(r\) eine rationale Zahl ist,
\[P=A^r+\{r\},\quad Q=A_r\]
und
\[P=A^r,\quad Q=\{r\}+A_r.\]
Sie hat aber auch Lücken; ist nämlich \(i\) eine irrationale Zahl und \(P\) die Menge der rationalen Zahlen \(<i\), \(Q\) die der rationalen Zahlen \(>i\), so liefert \(P+Q\) eine Lücke. Ähnliches gilt von der Menge der irrationalen Zahlen.

Eine Menge (die Nullmenge und die aus einem Element bestehenden Mengen ausgeschlossen), die weder Sprünge noch Lücken hat, bei der also jede Zerlegung ein Schnitt ist, heißt (im \Name{Dedekind}schen Sinne) \emph{stetig}; eine stetige Menge ist also dicht und lückenlos. Die Menge aller reellen Zahlen ist stetig\Fn{Daher die Namen Zahlenkontinuum, Mächtigkeit des Kontinuums.}; durch Einführung \NFolio{91}der irrationalen Zahlen in der \Name{Dedekind}schen Art sind ja eben die Lücken der Menge der rationalen Zahlen ausgefüllt. Dieses Verfahren läßt sich in folgender Weise auf eine beliebige dichte Menge übertragen.

Von zwei verschiedenen Anfangsstücken einer Menge \(A\) ist, wie wir schon bemerkten, das eine eine (echte) Teilmenge des anderen; hierdurch erscheinen diese Anfangsstücke selbst geordnet, indem wir von zweien dasjenige als das „frühere“ definieren, das Teilmenge des anderen ist. Die so geordnete Menge der Anfangsstücke hat aber stets benachbarte Elemente, nämlich \(A^a\) und \(A^a+\{a\}\), d. h. Anfangsstrecke und Anfangsintervall von \(A\), die zu einem Element \(a\) gehören.

Nehmen wir jetzt \(A\) als \emph{offene, dichte} Menge an und beschränken uns auf diejenigen Anfangsstücke \(P\), die von \(0\) und \(A\) verschieden sind und \emph{kein letztes Element haben}; diese \(P\) bilden eine geordnete Menge \(\mathfrak{P}\), von der wir zeigen wollen, daß sie offen, dicht und \emph{stetig} ist, und daß sie eine in \(\mathfrak{P}\) dichte, mit \(A\) ähnliche Teilmenge \(\mathfrak{A}\) enthält. In der Tat: jedem \(P\) entspricht ein von \(0\) und \(A\) verschiedenes Endstück \(Q\) (\(A=P+Q\)); dieses hat entweder ein erstes Element \(a\), in welchem Falle \(P=A^a\) eine Anfangsstrecke und \(P+Q\) ein Schnitt ist, oder es hat kein erstes Element und \(P+Q\) ist eine Lücke. Die schnittbestimmenden \(P\), die Anfangsstrecken, entsprechen vermöge \(P=A^a\) umkehrbar eindeutig den Elementen \(a\) von \(A\) und haben dieselbe Ordnung, bilden also eine mit \(A\) ähnliche Menge \(\mathfrak{A}\subseteqq\mathfrak{P}\); die lückenbestimmenden \(P\) bilden das Komplement \(\mathfrak{B}=\mathfrak{P}-\mathfrak{A}\). Ist nun \(P\) eins unserer Anfangsstücke, \(p\) ein Element von \(P\), so ist \(A^p\subset P\), woraus folgt, daß \(\mathfrak{P}\) kein erstes Element hat (und mit \(\mathfrak{A}\) koinitial ist); ist ferner \(q\) ein Element von \(Q=A-P\) und zwar nicht etwa das erste (\(Q\) hat immer unendlich viele Elemente, da \(A\) offen ist), so ist \(P\subset A^q\), also hat \(\mathfrak{P}\) kein letztes Element (und ist mit \(\mathfrak{A}\) konfinal). \(\mathfrak{P}\) ist also eine \emph{offene} Menge. Ist \(P_1\subset P_2\) und \(p\) ein Element von \(P_2-P_1\), aber nicht das erste, so ist \(P_1\subset A^p\subset P_2\); dies besagt, daß \(\mathfrak{P}\) \emph{dicht} und \(\mathfrak{A}\) in \(\mathfrak{P}\) \emph{dicht} ist. Endlich sei
\[\mathfrak{P}=\mathfrak{P}_1+\mathfrak{P}_2\]
eine Zerlegung von \(\mathfrak{P}\) in zwei nichtverschwindende Stücke, für deren Elemente also durchweg \(P_1\subset P_2\) gilt. Die Summe \(P\) aller Mengen \(P_1\) ist wieder ein Anfangsstück von \(A\), und zwar wie diese von \(0\) und \(A\) verschieden und ohne letztes Element; \(P\) ist also Element von \(\mathfrak{P}\). Dabei ist, wie unmittelbar ersichtlich, \(P_1\subseteqq P\subseteqq P_2\); \(P\) ist also, wenn es ein \(P_1\) ist, das letzte, und wenn es ein \(P_2\) ist, das erste. Die Zerlegung \(\mathfrak{P}=\mathfrak{P}_1+\mathfrak{P}_2\) ist demnach jedenfalls keine Lücke; die Menge \(\mathfrak{P}\) ist dicht und lückenlos, also stetig.

\NFolio{92}Wir können diesem Verfahren, freilich mit Preisgabe der eindeutigen Bestimmtheit, eine etwas anschaulichere Fassung geben: wir verschaffen uns eine zu \(A\) fremde Menge \(B\), die mit der Menge \(\mathfrak{B}\) der lückenbestimmenden Anfangsstücke \(P\) äquivalent ist, und übertragen die Ordnung von \(\mathfrak{P}=\mathfrak{A}+\mathfrak{B}\)\Fn{Die Summen sind hier nur im Sinne der Addition ungeordneter Mengen zu verstehen; die Elemente von \(\mathfrak{A}\) und \(\mathfrak{B}\) liegen ja durcheinander.} auf die äquivalente Menge \(A+B\), wobei die eineindeutige Beziehung zwischen \(A\) und \(\mathfrak{A}\) durch die Zusammengehörigkeit von \(a\) und \(A^a\) gegeben ist. Die Menge \(A+B\) entsteht dann aus \(A\) durch \emph{Ausfüllung der Lücken}, d. h. indem man in jede Lücke \(P+Q\) ein Element \(b\) einschiebt (\(P<b<Q\)), wodurch die \(b\) gegenüber den \(a\) und auch untereinander geordnet werden.

Ist \(A\) die Menge der rationalen Zahlen, so ist \(B\) die der irrationalen, \(A+B\) die der reellen Zahlen. Was die Elemente \(b\) eigentlich „sind“, bleibt dabei freilich unentschieden, ist aber auch gleichgültig, da es nur auf ihre Ordnung zu den \(a\) und untereinander (und auf ihre Rechengesetze) ankommt; übrigens kann man auch die Anfangsstücke \(P\) selber „reelle Zahlen“ nennen, die schnittbestimmenden rationale reelle Zahlen, die lückenbestimmenden irrationale reelle Zahlen, und dann, auf die Gefahr einer Verwechselung zwischen \(a\) und \(A^a\) hin, die Weglassung des Beiworts „reell“ verabreden.

\UnitStart{K4-6}{2}{§ 6. Dichte, stetige, zerstreute Mengen}{0}
\SecTitle{§ 6. Dichte, stetige, zerstreute Mengen.}
Wir wollen zunächst die Bedingungen aufsuchen, unter denen eine Summe
\[A=\sum_i^J A_i\]
\emph{dicht} ist. Um wieder triviale Weitläufigkeiten zu vermeiden, nehmen wir die Summanden \(A_i\) sämtlich als von Null verschieden an.

Zunächst darf kein Summand Nachbarelemente enthalten; jedes \(A_i\) muß also entweder dicht sein oder aus einem einzigen Element bestehen.

Enthält ferner das Argument zwei benachbarte Elemente \(i<k\), so darf nicht gleichzeitig \(A_i\) ein letztes und \(A_k\) ein erstes Element haben.

Diese Bedingungen sind auch hinreichend. Die erste sichert die Existenz eines Elementes zwischen \(a\) und \(b\), wenn \(a,b\) derselben Menge \(A_i\) angehören; die zweite, wenn \(a\) und \(b\) verschiedenen Mengen \(A_i,A_k\) angehören. Beide Bedingungen sind u. a. erfüllt, wenn alle \(A_i\) und \(J\) dicht sind, oder, bei beliebigem \(J\), wenn alle \(A_i\) dicht \NFolio{93}sind und kein letztes Element haben (gleichviel ob sie ein erstes haben oder nicht), oder wenn sie dicht sind und kein erstes Element haben. Also: \emph{Eine Summe dichter Mengen über ein dichtes Argument ist selbst eine dichte Menge; eine Summe dichter Mengen, die kein letztes (erstes) Element haben, ist eine dichte Menge.}

Läßt man die Summanden ähnlich werden, so folgt, daß ein (von Null verschiedenes) Produkt \(BA\) dicht ist, wenn beide Faktoren dicht sind, oder wenn der erste Faktor \(B\) dicht ist und kein letztes (erstes) Element hat. Die Übertragung auf ein Produkt von beliebig vielen Faktoren liegt auf der Hand.

\emph{Beispiele.} Man bezeichnet den Typus der (natürlich geordneten) Menge der \emph{rationalen} Zahlen mit \(\eta\), der \emph{reellen} Zahlen mit \(\lambda\). Beide sind offen und dicht, \(\lambda\) auch stetig. Einfache lineare und projektive Transformationen zeigen, daß diese Typen umkehrbar sind (\(\eta^*=\eta\), \(\lambda^*=\lambda\)); daß \(\lambda\) auch der Typus einer Strecke reeller Zahlen ist (der Menge der Zahlen \(x<a\), \(x>a\), \(a<x<b\)), \(\eta\) der Typus einer Strecke rationaler Zahlen (\(x<a\) usw. für rationale \(x,a,b\)). \(1+\lambda\) und \(\lambda+1\) sind die Typen einseitig offener Intervalle,
\[\vartheta=1+\lambda+1\]
der Typus eines Intervalls mit Endpunkten (\(a\leqq x\leqq b\) für \(a<b\)). Durch Aneinanderreihen von Strecken resp. Intervallen erhält man Formeln wie diese
\[\begin{aligned}\lambda&=\lambda+1+\lambda,\\ 1+\lambda&=1+\lambda+1+\lambda=(1+\lambda)2=(1+\lambda)n\\ &=1+\lambda+1+\lambda+1+\lambda+\ldots=(1+\lambda)\omega,\\ \lambda+1&=(\lambda+1)2=(\lambda+1)n=(\lambda+1)\omega^*,\\ \lambda&=(\lambda+1)\omega=(1+\lambda)\omega^*\end{aligned}\]
und dieselben für \(\eta\).

Dagegen sind die Typen \(\lambda+\lambda=\lambda 2\), \(\lambda n\), \(\lambda\omega\) untereinander und von \(\lambda\) verschieden, da sie eine resp. \(n-1\) resp. unendlich viele Lücken haben. Alle diese Typen sind nach unseren allgemeinen Bemerkungen dicht, ebenso \(\lambda\eta\), \((1+\lambda)\eta\), \((\lambda+1)\eta\), \(\vartheta\eta\), \(\lambda^2\), \(\eta^2\) usw. Hingegen sind \(2\lambda\), \(\vartheta 2=1+\lambda+2+\lambda+1\) u. dgl. undicht.

Wir fragen zweitens, wann eine Summe
\[A=\sum_i^J A_i\]
mit nichtverschwindenden Summanden \emph{stetig} ist. Nach den Formeln in \Go{de-K4-4}{§ 4} gibt es zwei Arten von Zerlegungen \(A=B+C\) in zwei nichtverschwindende Stücke. Bei den Zerlegungen der Form
\NFolio{94}\[\begin{gathered}J=K+\{i\}+L,\quad A_i=B_i+C_i,\\ B=\sum_k^K A_k+B_i,\quad C=C_i+\sum_l^L A_i,\end{gathered}\text{\Sic{h11}}\]
wo \(B_i,C_i\) von Null verschieden sind, muß, damit \(B+C\) ein Schnitt in \(A\) sei, \(B_i+C_i\) ein Schnitt in \(A_i\) sein. \emph{Also muß jeder Summand entweder stetig sein oder aus einem einzigen Element bestehen.}

Bei den Zerlegungen
\[\begin{gathered}J=K+L,\\ B=\sum_k^K A_k,\quad C=\sum_l^L A_l\end{gathered}\]
(\(K,L\supset 0\)) sind folgende Fälle zu unterscheiden:

(\(\alpha\)) \(K\) hat kein letztes, \(L\) kein erstes Element. Dann würde auch \(B\) kein letztes, \(C\) kein erstes Element haben. Dieser Fall ist also auszuschließen: \emph{das Argument muß lückenfrei sein.}

(\(\beta\)) \(K\) hat ein letztes Element \(k_0\), \(L\) kein erstes. Da dann auch \(C\) kein erstes Element hat, muß \(B\) ein letztes, d. h. \(A_{k_0}\) ein letztes Element haben.

(\(\gamma\)) \(K\) hat kein letztes Element, \(L\) ein erstes \(l_0\). Hier muß \(A_{l_0}\) ein erstes Element haben.

(\(\delta\)) \(K\) hat ein letztes Element \(k_0\), \(L\) ein erstes \(l_0\). Dann muß \(A_{k_0}\) ein letztes und \(A_{l_0}\) kein erstes, oder \(A_{k_0}\) kein letztes und \(A_{l_0}\) ein erstes Element haben.

Diese notwendigen und hinreichenden Bedingungen sind etwas verwickelt. Einfache, hinreichende Bedingungen erhalten wir, wenn wir den Fall (\(\delta\)) ausschließen: dann ist \(J\) stetig (von dem trivialen Fall abgesehen, daß \(J\) nur ein Element hat), und da jedes Element \(i\) von \(J\) die Rolle von \(k_0\) oder \(l_0\) übernehmen kann, muß \(A_i\) ein erstes und ein letztes Element haben. Also:

\emph{Eine Summe über ein stetiges Argument ist stetig, wenn jeder Summand entweder aus einem Element besteht oder eine stetige Menge mit zwei Randelementen ist.}

Lassen wir alle Summanden ähnlich werden, so ergibt sich: ein Produkt \(BA\) ist stetig, wenn \(A\) und \(B\) stetig sind und \(B\) ein erstes und ein letztes Element hat.

Z. B. ist der Typus \(\vartheta=1+\lambda+1\) stetig, also auch \(\vartheta\lambda\), ferner \(\vartheta^2\), und da dieser wieder ein erstes und letztes Element hat, auch \(\vartheta^2\cdot\vartheta=\vartheta^3\) und allgemein \(\vartheta^n\) für jede natürliche Zahl \(n\).

Dagegen ist \(\lambda+\lambda=\lambda 2\) unstetig, denn eben diese Zerlegung \(\lambda+\lambda\) bestimmt eine Lücke; es ist der Typus der reellen Zahlenmenge nach Weglassung einer Zahl, z. B. der negativen und positiven \NFolio{95}Zahlen ohne Null. Auch \(\lambda^2\) ist unstetig, denn da dies ein offener Typus ist, so bestimmt die Zerlegung
\[\lambda^2=\lambda(\lambda+1+\lambda)=\lambda^2+(\lambda+\lambda^2)\]
eine Lücke. Auch \(\lambda^n\) ist ein unstetiger Typus.

Wir nennen eine Menge \emph{zerstreut}, wenn sie keine dichte Teilmenge enthält. Insbesondere sind die endlichen Mengen (zu denen wir auch die Nullmenge rechnen) zerstreut. Jede Teilmenge einer zerstreuten Menge ist selbst zerstreut.

Fragen wir wieder, unter welchen Bedingungen eine Summe
\[A=\sum_i^J A_i\]
mit nichtverschwindenden Summanden \emph{zerstreut} ist. Die Summanden müssen, als Teilmengen von \(A\), zerstreut sein; desgleichen das Argument, denn \(A\) enthält eine mit \(J\) ähnliche Teilmenge, bestehend aus je einem Element aller Mengen \(A_i\).

Umgekehrt ist dies auch hinreichend: \emph{eine Summe zerstreuter Mengen über ein zerstreutes Argument ist selbst eine zerstreute Menge.} Bei dem Beweis dieser Behauptung können wir die Annahme \(A_i\supset 0\) fallen lassen. Soll \(B\) eine dichte Teilmenge von
\[A=\sum_i^J A_i\]
sein, wo \(J\) und die \(A_i\) zerstreut sind, so schreiben wir
\[B_i=\gD(A_i,B),\quad B=\sum_i^J B_i\]
und indem wir nur diejenigen Indices beibehalten, wo \(B_i\supset 0\):
\[B=\sum_k^K B_k.\]
Nach unseren anfänglichen Bedingungen für die Dichtigkeit einer Summe müssen die \(B_k\) dicht sein oder nur ein Element enthalten. Da sie als Teilmengen von \(A_k\) nicht dicht sein können, so müssen sie aus einem Element bestehen:
\[B=\sum_k^K\{b_k\}\simeq K.\]
\(B\) kann also nicht dicht sein, da \(K\) nicht dicht ist, als Teilmenge von \(J\). Damit ist die Behauptung bewiesen.

Wir können hiermit einen für den Aufbau geordneter Mengen wichtigen Satz beweisen, nämlich:

\emph{Jede geordnete Menge ist entweder zerstreut oder die Summe zerstreuter Mengen über ein dichtes Argument.}

\NFolio{96}\(A\) sei eine beliebige geordnete Menge. Wir wollen einmal vorübergehend ein Element \(a\) mit \(b\) \emph{kongruent} nennen (\(a\equiv b\)), wenn

entweder \(b=a\)

oder, für \(b>a\), die Mittelstrecke \(A_a^b\) zerstreut ist

oder, für \(b<a\), die Mittelstrecke \(A_b^a\) zerstreut ist.\Fn{Insbesondere dürfen diese Mittelstrecken auch Null sein.} Zunächst folgt aus \(a\equiv b\) auch \(b\equiv a\).

Ist ferner \(a\equiv b\), \(b\equiv c\), so ist auch \(a\equiv c\). Um das zu zeigen, können wir alle drei Elemente als verschieden annehmen, ferner \(a<c\) (indem wir andernfalls alle drei Kongruenzen umdrehen); für \(b\) sind dann die drei Lagen
\[b<a<c,\quad a<b<c,\quad a<c<b\]
möglich. Im ersten und dritten Fall schließen wir, daß \(A_a^c\) als Teilmenge von \(A_b^c\) resp. \(A_a^b\) zerstreut ist. Im zweiten Fall ist die Summeneigenschaft zu benutzen und zu schließen, daß
\[A_a^c=A_a^b+\{b\}+A_b^c\]
als Summe dreier zerstreuter Mengen wieder zerstreut ist.

Wir vereinigen jetzt alle mit einem gegebenen Element \(a\) kongruenten Elemente zu einer Menge \(A(a)\), die jedenfalls das Element \(a\) selbst enthält. Ist \(b\) irgend ein von \(a\) verschiedenes Element von \(A(a)\), so ist \(A(b)=A(a)\), denn es ist \(a\equiv b\), und alle mit \(b\) kongruenten Elemente sind auch mit \(a\) kongruent und umgekehrt. Zwei solche Mengen, die ein Element gemein haben, sind also identisch.

Jede Menge \(A(a)\) ist selbst eine \emph{zerstreute} Menge. Denn enthielte sie eine dichte Teilmenge \(B\), und sind \(b<c\) zwei Elemente von \(B\), so wäre auch \(B_b^c\) dicht, während dies doch eine Teilmenge der zerstreuten Menge \(A_b^c\) ist.

Endlich ist \(A(a)\) ein \emph{Stück} von \(A\). Denn sind \(b<c\) zwei ihrer Elemente, \(d\) ein Element zwischen beiden, so ist \(A_b^d\) als Teilmenge von \(A_b^c\) zerstreut, also \(d\equiv b\equiv a\); \(d\) gehört zu \(A(a)\).

Zwei verschiedene Mengen \(A(a),A(b)\) haben, wie oben bemerkt, kein Element gemein; ist \(a<b\), so gehen alle Elemente von \(A(a)\) allen von \(A(b)\) voran \(\left(A(a)<A(b)\right)\). Nehmen wir aus jeder Menge \(A(a)\) je ein Element heraus, so bilden diese eine Teilmenge \(J\) von \(A\), und es ist
\[A=\sum_i^J A(i).\]
Entweder besteht nun \(J\) aus einem einzigen Element, dann ist \(A\) selbst zerstreut. Wenn nicht, so kann \(J\) keine Nachbarelemente \(i<k\) \NFolio{97}enthalten; sonst wäre nämlich \(A(i)+A(k)\) zerstreut, also auch \(A_i^k\), folglich \(i\equiv k\), während doch \(i\), \(k\) inkongruent vorausgesetzt waren. In diesem Fall ist also \(J\) dicht, \(A\) eine Summe zerstreuter Mengen mit dichtem Argument.

\UnitStart{K4-7}{2}{§ 7. Abzählbare Typen}{0}
\SecTitle{§ 7. Abzählbare Typen.}
Die Menge der Typen einer bestimmten Mächtigkeit \(\mathfrak{a}\) nennen wir eine \emph{Typenklasse} und bezeichnen sie mit \(T(\mathfrak{a})\). Die Typenklassen endlicher Mächtigkeit bestehen aus nur einem Typus: \(T(0)\) aus dem Typus \(0\), \(T(n)\) aus dem Typus \(n\). Von der Klasse \(T(\aleph_0)\) der abzählbaren Typen kennen wir schon viele verschiedene Vertreter; wir zeigen jetzt, daß sie unendlich viele Typen enthält und zwar, daß sie von der \emph{Mächtigkeit des Kontinuums} ist.

Zunächst ist jede Typenklasse \(T(\mathfrak{a})\) von der Mächtigkeit \(\leqq 2^{\mathfrak{a}\mathfrak{a}}\). Betrachten wir nämlich der Reihe nach die Mengen mit folgenden Elementen:

\((\alpha)\) die verschiedenen Typen der Mächtigkeit \(\mathfrak{a}\);

\((\beta)\) die im Typus verschiedenen Ordnungen einer Menge \(A\) von der Mächtigkeit \(\mathfrak{a}\);

\((\gamma)\) alle Ordnungen der Menge \(A\);

\((\delta)\) alle Paarmengen (\Go{de-K4-1}{§ 1}) \(P\), die eine Ordnung von \(A\) hervorrufen;

\((\varepsilon)\) alle Paarmengen \(P\) aus geordneten Paaren \((a,b)\) mit \(a\neq b\);

\((\zeta)\) alle Paarmengen \(P\) aus geordneten Paaren \((a,b)\).

Hier ist \(\alpha\sim\beta\subseteqq\gamma\sim\delta\subseteqq\varepsilon\subseteqq\zeta\), und \(\zeta\) ist das System der Teilmengen der Menge aller geordneten Paare. Diese Menge aller Paare hat die Mächtigkeit \(\mathfrak{a}\mathfrak{a}=\mathfrak{a}^2\), die Menge \(\zeta\) also die Mächtigkeit \(2^{\mathfrak{a}\mathfrak{a}}\), und unsere gesuchte Menge eine Mächtigkeit \(\leqq 2^{\mathfrak{a}\mathfrak{a}}\).

Die Klasse \(T(\aleph_0)\) hat demnach eine Mächtigkeit
\[\leqq 2^{\aleph_0\aleph_0}=2^{\aleph_0}=\aleph.\]
Wir zeigen, daß sie auch eine Mächtigkeit \(\geqq\aleph\) hat, also genau \(\aleph\).

Zu diesem Zweck betrachten wir etwa, wenn \(a=(a_1,a_2,\ldots)\) eine Folge natürlicher Zahlen ist, den Typus
\[\alpha=\sum_i(a_i+\eta)=a_1+\eta+a_2+\eta+a_3+\eta+\ldots\]
der Menge
\[\begin{aligned} A=\{1,2,\ldots,a_1\}+R_1+{}&\{a_1+1,\ldots,a_1+a_2\}+R_2+{}\\ &\{a_1+a_2+1,\ldots,a_1+a_2+a_3\}+R_3+\ldots, \end{aligned}\]
wobei alle \(R_i\) der Menge der rationalen Zahlen ähnlich und untereinander sowie mit der Menge \(J\) der natürlichen Zahlen fremd sein sollen. \(A\) ist also eine bestimmte Anordnung der aus \(J\) und
\[R=R_1+R_2+R_3+\ldots\] \NFolio{98}gebildeten Summe \(J+R\) (aber nicht in der Ordnung \(J+R\) oder \(R+J\)).

Wir behaupten, daß die Zahlenfolgen \(a\) und diese Mengen \(A\) oder ihre Typen \(\alpha\) einander umkehrbar eindeutig entsprechen, d. h. daß zwei verschiedenen Zahlenfolgen auch verschiedene Typen entsprechen, oder daß \(A\) mit
\[B=\{1,2,\ldots,b_1\}+R_1+\{b_1+1,\ldots,b_1+b_2\}+R_2+\ldots\]
nur dann ähnlich sein kann, wenn \(a_1=b_1\), \(a_2=b_2\), \(a_3=b_3,\ldots\). Nehmen wir also die beiden geordneten Mengen \(A\) und \(B\), die ja aus denselben Elementen bestehen, ähnlich an. Die Elemente von \(R\) haben sowohl in \(A\) als auch in \(B\) kein benachbartes Element, während die Elemente von \(J\) in beiden geordneten Mengen mindestens ein benachbartes Element haben. Die Abbildung \(b=f(a)\) kann also nur so geschehen, daß die Mengen \(R\), \(J\) einzeln auf sich selber abgebildet werden, d. h. \(f(r)\) ein \(r\) und \(f(i)\) ein \(i\) ist. Auf Grund der Ähnlichkeit ist die letzte Beziehung nur so möglich, daß
\[f(1)=1, f(2)=2, \ldots, f(i)=i, \ldots\]
ist.

Andererseits müssen die Elemente von \(J\), die in \(A\) keinen unmittelbaren Nachfolger haben, auf ebensolche in \(B\) abgebildet werden. Diese Elemente sind, der Reihe nach,
\[\begin{aligned} &\text{in } A\text{: } a_1,a_1+a_2,a_1+a_2+a_3,\ldots,\\ &\text{in } B\text{: } b_1,b_1+b_2,b_1+b_2+b_3,\ldots \end{aligned}\]
Also folgt:
\[\begin{aligned} b_1&=f(a_1)=a_1,\\ b_1+b_2&=f(a_1+a_2)=a_1+a_2, b_2=a_2 \end{aligned}\]
usw.

Hiernach enthält, da die Typen \(\alpha\) abzählbar sind, \(T(\aleph_0)\) eine mit der Menge aller Folgen natürlicher Zahlen äquivalente Teilmenge; demnach ist die Mächtigkeit dieser Typenklasse \(\geqq\aleph_0^{\aleph_0}=\aleph\) und mithin genau \(=\aleph\).

Natürlich könnte man statt der obigen Typen \(\alpha\) andere wählen; wir laden den Leser ein, es z. B. mit
\[\sum_i(a_i+\omega^*+\omega)=a_1+\omega^*+\omega+a_2+\omega^*+\omega+\ldots\]
zu versuchen.

\emph{Abzählbare dichte Typen.} Wir kennen deren vier, nämlich
\[\eta, 1+\eta, \eta+1, 1+\eta+1,\]
und es ist nun eine sehr bemerkenswerte Tatsache (zu der für höhere Mächtigkeiten kein Analogon oder nur ein sehr beschränktes existiert), daß es weitere abzählbare dichte Typen nicht gibt, daß \NFolio{99}insbesondere jeder \emph{offene} abzählbare dichte Typus \(=\eta\) ist. Wir beweisen nämlich die beiden Sätze:

I. \emph{Eine offene dichte Menge enthält zu jeder abzählbaren Menge eine ähnliche Teilmenge.}

II. \emph{Zwei offene dichte abzählbare Mengen sind ähnlich.}

\(B\) sei eine offene dichte Menge, \(A\) eine beliebig geordnete abzählbare Menge, die wir also in Gestalt einer Folge
\[A=\{a_1,a_2,a_3,\ldots\}\]
bringen können, wobei die Rangordnung der \(a_i\) in \(A\) aber nicht die der Indices zu sein braucht.

Dem \(a_1\) ordnen wir ein beliebiges Element \(b_1\) von \(B\) zu. Dem \(a_2\) müssen wir ein Element \(b_2\) zuordnen, das \(\lessgtr b_1\) ist, je nachdem \(a_2\lessgtr a_1\) ist; solche Elemente \(b_2\) existieren sicher, da \(b_1\) weder das erste noch das letzte Element von \(B\) ist, und wir denken uns eins von ihnen gewählt. Sodann ist dem \(a_3\) ein \(b_3\) zuzuordnen, das zu \(b_1,b_2\) dieselbe Rangordnung hat wie \(a_3\) zu \(a_1,a_2\); auch solche \(b_3\) existieren sicher, sei es, daß \(a_3\) zwischen \(a_1\) und \(a_2\) liegt oder beiden vorangeht oder beiden nachfolgt, da ja in \(B\) kein Element das erste oder letzte und keine zwei Elemente benachbart sind.

Man sieht hier schon den Umstand, auf den es ankommt und der die unbegrenzte Fortsetzung des Verfahrens sichert. Angenommen, wir hätten bereits zu \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) passende Bilder \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) bestimmt. Das nächste Element \(a_{n+1}\) liegt entweder zwischen zweien der Elemente \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) oder geht allen voraus oder folgt allen nach: in jedem Fall kann man ein Element \(b_{n+1}\) in entsprechender Lage zu den \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) wählen, da \(B\) kein erstes und kein letztes Element und keine benachbarten Elemente hat. Demnach ist es möglich, jedem Element \(a_i\) ein passendes \(b_i\) zuzuordnen; \(A\) ist mit einer Teilmenge von \(B\) ähnlich (I).

Um weiter II zu beweisen, nehmen wir zwei offene, dichte, abzählbare Mengen
\[\begin{aligned} A&=\{a_1,a_2,a_3,\ldots\}\\ B&=\{b_1,b_2,b_3,\ldots\} \end{aligned}\]
(die Indices der \(b\) haben jetzt nicht dieselbe Bedeutung wie soeben) und wenden das geschilderte Verfahren so an, daß wir \emph{abwechselnd} einem \(a_i\) ein \(b_k\) und einem \(b_k\) ein \(a_i\) zuordnen, dabei aber durch Vorgehen in der Reihenfolge der Indices dafür sorgen, daß von beiden Mengen kein Element übergangen wird. Wir ordnen also dem \(a_1=a'\) irgend ein Element \(b'\) zu; sodann sei \(b''\) unter den noch freien \(b_k\), d. h. in der Menge \(B-\{b'\}\), das mit niedrigstem Index (z. B. wenn \(b'=b_1\) gewählt war, \(b''=b_2\); in jedem anderen \NFolio{100}Falle \(b''=b_1\)), und ihm ordnen wir ein \(a''\) zu, das zu \(a'\) dieselbe Ordnung hat wie \(b''\) zu \(b'\). Dann sei \(a'''\) unter den noch freien \(a_i\), d. h. in der Menge \(A-\{a',a''\}\), das mit niedrigstem Index und \(b'''\) ein passendes Bild dazu, danach wieder \(b''''\) das niedrigste noch unabgebildete \(b_k\) und \(a''''\) ein passendes Bild usw. Die Existenz passender Bilder\Fn{Man kann auch für diese noch festsetzen, daß man unter den in Betracht kommenden \(a_i\), \(b_k\) immer das mit niedrigstem Index wählen solle, und dadurch die Abbildung vollkommen fixieren.} ist durch die Offenheit und Dichtigkeit beider Mengen verbürgt, und die Wahl der niedrigsten Indices schließt das Übergehen eines Elements aus; man sieht ja, daß nach den ersten \(2n\) Schritten die Elemente \(a_1,\ldots,a_n\) und \(b_1,\ldots,b_n\) sicher abgebildet sind. Also ist \(A\) mit \(B\) ähnlich, womit II bewiesen ist.

Da nun jede dichte Menge nach Abtrennung etwaiger Randelemente eine offene dichte Menge übrig läßt, so gibt es nur die vier oben aufgeführten abzählbaren dichten Typen.

Daraus folgen Formeln wie diese:
\[\begin{aligned} \eta&=\eta+\eta=\eta2=\eta n\\ &=\eta+\eta+\eta+\ldots=\eta\omega. \end{aligned}\]
Allgemein ist \(\eta\alpha=\eta\), wenn \(\alpha\) ein \emph{abzählbarer} Typus ist. Denn alle diese Typen sind nach \Go{de-K4-6}{§ 6} dicht, ferner offen und abzählbar.

Ebenso ist, wie wir schon wissen,
\[\begin{aligned} \eta&=\eta+1+\eta,\\ 1+\eta&=(1+\eta)2=(1+\eta)n=(1+\eta)\omega; \end{aligned}\]
allgemein ist \((1+\eta)\alpha=1+\eta\) oder \(=\eta\), je nachdem \(\alpha\) ein erstes Element hat oder nicht.

\((1+\eta+1)n\) ist nur für \(n=1\) dicht; \((1+\eta+1)\alpha\) nur, wenn \(\alpha\) dicht ist, und zwar ist dann \((1+\eta+1)\alpha=\alpha\).

Wir werden später zu den Sätzen I, II zwar ein Analogon für höhere Mächtigkeiten kennen lernen (\Go{de-K6-8}{Kap. VI, § 8}), aber nur unter Hinzufügung weiterer Forderungen außer der Dichtigkeit. Daß es z. B. in der Typenklasse \(T(\aleph)\) sicher unendlich viele offene dichte Typen gibt, lehren schon die Beispiele
\[\lambda, \lambda2=\lambda+\lambda, \lambda3=\lambda+\lambda+\lambda, \ldots,\]
von denen der erste Typus keine, der zweite eine, der dritte zwei \emph{Lücken} enthält usw.

Abzählbare \emph{stetige} Typen gibt es überhaupt nicht; denn stetige Typen sind ja dicht, und die vier abzählbaren dichten Typen sind unstetig.

Wir können sogar noch mehr sagen. Eine offene dichte \NFolio{101}Menge \(A\) enthält nach I eine Teilmenge \(B\), die mit der Menge der rationalen Zahlen ähnlich ist. Ist \(B=P+Q\) eine Zerlegung von \(B\), die eine Lücke definiert, so muß, wenn \(A\) stetig sein soll, zwischen \(P\) und \(Q\) \emph{mindestens} ein Element von \(A\) liegen; denn wenn \(P\), \(Q\) in \(A\) benachbart wären, würden sie auch dort eine Lücke \(A=A^Q+A_P\) bestimmen. \(A\) enthält also eine Teilmenge \(C\), die aus \(B\) durch Ausfüllung der Lücken entsteht, d. h. mit der Menge der reellen Zahlen ähnlich ist. Andererseits sieht man noch: wenn \(B\) in \(A\) dicht ist, so kann zwischen \(P\) und \(Q\) auch nur \emph{höchstens} ein Element von \(A\) liegen. Das gibt den Satz:

III. \emph{Jede stetige Menge enthält eine Teilmenge, die mit der Menge der reellen Zahlen ähnlich ist. Jede offene stetige Menge, in der eine abzählbare Menge dicht ist, ist mit der Menge der reellen Zahlen ähnlich.}

Die Typen \(\vartheta=1+\lambda+1\) und \(\vartheta^2\) sind, wie wir sahen (\Go{de-f-94}{S. 94}), beide stetig, aber verschieden. In \(\vartheta\) ist nämlich eine abzählbare Teilmenge dicht, in \(\vartheta^2\) gibt es keine solche. Denn \(\vartheta^2\) ist der Typus der lexikographisch geordneten Menge von reellen Zahlenpaaren \((a,b)\); eine in dieser Menge dichte Teilmenge muß für jedes \(a\) mindestens ein Paar enthalten (sogar eine solche Menge von Paaren, die in der Menge aller Paare mit diesem bestimmten \(a\) dicht ist), ist also von der Mächtigkeit des Kontinuums. Der Beweis, daß alle Potenzen \(\vartheta^n\) verschiedene Typen sind, ist nicht ganz so einfach.

\UnitStart{K5}{1}{Kap. V. Wohlgeordnete Mengen. Ordnungszahlen}{1}
\ChapNo{Fünftes Kapitel.}
\ChapTitle{Wohlgeordnete Mengen. Ordnungszahlen.}
\UnitStart{K5-1}{2}{§ 1. Wohlordnung}{2}
\SecTitle{§ 1. Wohlordnung.}
Bei dem Versuch (\Go{de-K4-1}{Kap. IV, § 1}), die Eigenschaften der natürlichen Zahlenreihe auf unendliche Mengen zu übertragen, haben wir zunächst das Moment der \emph{Ordnung} berücksichtigt. Die Zahlenreihe ist aber eine sehr spezielle geordnete Menge, und ihre Funktion als Instrument zum Zählen knüpft sich gerade an eine solche spezielle Eigenschaft, daß nämlich, wenn man bis \(n\) gezählt hat, nunmehr eine nächstfolgende Zahl \(n+1\) an die Reihe kommt. Anders ausgedrückt: wir haben hier eine geordnete Menge \(A\) von der Beschaffenheit, daß bei jeder Zerlegung \(A=P+Q\) das Endstück \(Q\) (falls es Elemente enthält) ein \emph{erstes} Element hat. Diese Eigenschaft übertragen wir auf beliebige Mengen. Eine geordnete Menge \(A\) \NFolio{102}heiße \emph{wohlgeordnet} und ihr Ordnungstypus eine \emph{Ordnungszahl, wenn jedes von Null verschiedene Endstück ein erstes Element hat.}

Wir können auch sagen: \emph{\(A\) ist wohlgeordnet, wenn jede von Null verschiedene Teilmenge \(A'\) ein erstes Element hat.} Diese Bedingung ist ja offenbar hinreichend, aber auch notwendig; denn (\Go{de-K4-4}{Kap. IV, § 4}) \(A'\) bestimmt das mit ihm koinitiale Endstück, dessen erstes Element auch das erste Element von \(A'\) ist. Es ist in der Definition eingeschlossen, daß auch \(A\) selbst ein erstes Element haben muß. Jedes \emph{Anfangsstück} der wohlgeordneten Menge ist, wenn nicht \(A\) selbst, eine \emph{Anfangsstrecke}, denn dann hat \(A-A'\) ein erstes Element \(a\) und es ist \(A'=A^a\).

Jede endliche Menge ist wohlgeordnet; wir betrachten auch die Nullmenge als wohlgeordnet. \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) sind also Ordnungszahlen.

Die natürliche Zahlenreihe ist wohlgeordnet, also auch \(\omega\) ist eine Ordnungszahl. Das Gleiche gilt von \(\omega+n\), \(\omega+\omega\) u. dgl., während die Typen \(\omega^*,\eta,\lambda\) keine Ordnungszahlen sind. In einer wohlgeordneten Menge gibt es keine Teilmenge vom Typus \(\omega^*\) (auch dies könnte als Definition genommen werden).

Jede Teilmenge einer wohlgeordneten Menge ist wohlgeordnet.

\emph{Eine Summe wohlgeordneter Mengen über ein wohlgeordnetes Argument ist wohlgeordnet.} Denn ist
\[A=\sum_i^J A_i,\]
wo \(J\) und die \(A_i\) wohlgeordnet sind, so hat \(A\), falls \(\supset 0\), ein erstes Element. Ist nämlich \(K\) die Menge der Indices \(i\), für die \(A_i\supset 0\), so ist
\[A=\sum_k^K A_k;\]
nun hat \(K\) ein erstes Element \(k_0\) (als Teilmenge von \(J\)) und \(A_{k_0}\) ein erstes Element, das denn auch das erste Element von \(A\) ist. Jede Teilmenge \(A'\) von \(A\) ist wieder eine solche Summe
\[A'=\sum_i^J\gD(A_i,A')=\sum_i^J A_i',\]
wo \(J\) und die \(A_i'(\subseteqq A_i)\) wohlgeordnet sind, und hat also, falls \(\supset 0\), ein erstes Element; demnach ist \(A\) wohlgeordnet.

Läßt man die Summanden ähnlich werden, so folgt: \emph{ein Produkt wohlgeordneter Mengen ist wohlgeordnet.}

Eine Summe von Ordnungszahlen mit wohlgeordnetem Argument und ein Produkt von Ordnungszahlen ist also wieder eine Ordnungszahl. Beispiele: \(\omega+n\), \(\omega+\omega\), \(\omega n\), \(\omega\omega=\omega^2\), \(\omega^n\),
\[\sum_n\omega^n=\omega+\omega^2+\omega^3+\ldots\text{ usw.}\]

\UnitStart{K5-2}{2}{§ 2. Die Vergleichbarkeit der Ordnungszahlen}{0}
\NFolio{103}\SecTitle{§ 2. Die Vergleichbarkeit der Ordnungszahlen.}
Jedes Element \(x\) einer von \(0\) verschiedenen wohlgeordneten Menge \(A\) bestimmt die Anfangsstrecke
\[X=A^x\]
der Elemente \(<x\) und das Endintervall
\[A-X=\{x\}+A_x\]
der Elemente \(\geqq x\); wir nennen hier (im Anschluß an die \Name{Cantor}schen Bezeichnungen) \(X\) auch den durch \(x\) bestimmten \emph{Abschnitt}, \(A-X\) den durch \(x\) bestimmten \emph{Rest} von \(A\). Es ist stets \(A\supset X\). Ist \(x\) das erste Element von \(A\), so ist \(X=0\), \(A-X=A\).

I. \emph{Eine wohlgeordnete Menge ist niemals einem ihrer Abschnitte ähnlich.}

Dieser Satz ist ein Spezialfall des folgenden:

II. \emph{Ist \(a'=f(a)\) eine ähnliche Abbildung der wohlgeordneten Menge \(A\) auf eine ihrer Teilmengen \(A'\), so kann kein Element auf ein früheres abgebildet werden, d. h. niemals \(f(a)<a\) sein.}

Gäbe es nämlich solche Elemente, für die \(f(a)<a\) wäre, so würde die Menge dieser Elemente, als von \(0\) verschiedene Teilmenge von \(A\), ein erstes Element \(a\) haben. Danach wäre
\[a'=f(a)<a,\quad a'<a,\]
wegen der Ähnlichkeit der Abbildung also
\[f(a')<f(a),\quad f(a')<a'\]
und im Widerspruch zur Annahme gäbe es vor \(a\) ein noch früheres Element \(a'\) von der genannten Eigenschaft.

Aus dem hiermit bewiesenen Satz II folgt I unmittelbar; denn sollte \(a'=f(a)\) eine ähnliche Abbildung von \(A\) auf \(A'=A^x\) sein, so müßte ja \(f(x)\) zu \(A'\) gehören, also \(f(x)<x\) sein.

Wir definieren jetzt für zwei Ordnungszahlen \(\alpha,\beta\) die Beziehung
\[\alpha<\beta\text{ oder }\beta>\alpha\tag{1}\]
(\(\alpha\) ist kleiner als \(\beta\), \(\beta\) ist größer als \(\alpha\)), wenn die Menge \(A\) vom Typus \(\alpha\) einem Abschnitt der Menge \(B\) vom Typus \(\beta\) ähnlich ist. Offenbar kommt es auf die Mengen \(A,B\) selber nicht an: sie können durch ähnliche ersetzt werden.

Aus \(\alpha<\beta\), \(\beta<\gamma\) folgt \(\alpha<\gamma\); denn ist \(A\) einem Abschnitt von \(B\), \(B\) einem Abschnitt von \(C\) ähnlich, so ist \(A\) einem Abschnitt eines Abschnittes von \(C\), also einem Abschnitt von \(C\) ähnlich. Das Zeichen \(<\) (und ebenso \(>\)) befolgt das transitive Gesetz.

Aus I folgt nun sofort, daß niemals \(\alpha<\alpha\) ist, d. h. die Relationen \(\alpha<\beta\) und \(\alpha=\beta\) schließen einander aus. Ebenso schließen einander die Relationen \(\alpha>\beta\) und \(\alpha=\beta\) aus.

\NFolio{104}Ferner schließen die Relationen \(\alpha<\beta\) und \(\alpha>\beta\) einander aus; denn aus \(\alpha<\beta\), \(\beta<\alpha\) würde \(\alpha<\alpha\) folgen (nach dem transitiven Gesetz).

Von den drei Relationen zwischen Ordnungszahlen
\[\alpha\gtreqqless\beta\]
kann also höchstens eine eintreten. Wir zeigen jetzt, daß auch eine davon eintreten muß, daß also zwei Ordnungszahlen stets vergleichbar sind.

Wir führen hier eine im folgenden durchweg festgehaltene Bezeichnung ein:
\[W(\alpha)=\text{ Menge der Ordnungszahlen }<\alpha.\]
Zunächst zeigen wir, daß jede wohlgeordnete (von Null verschiedene) Menge \(A\) vom Typus \(\alpha\) mit \(W(\alpha)\) ähnlich ist. Jedem Element \(x\) von \(A\) entspricht ein Abschnitt \(X\) und eine Ordnungszahl \(\xi<\alpha\), wobei, für \(x<x'\), \(x\) ein Element von \(X'\), also \(X\) ein Abschnitt von \(X'\) und \(\xi<\xi'\) ist. Andererseits entspricht jeder Ordnungszahl \(\xi\), die kleiner als \(\alpha\) ist, mindestens ein Abschnitt \(X\) von \(A\), und nach dem soeben Festgestellten auch nicht mehr als einer. Durch die Zuordnung zwischen \(x\) und dem Typus \(\xi\) des zugehörigen Abschnitts wird also die Menge \(A\) auf die Menge \(W(\alpha)\) aller Ordnungszahlen \(<\alpha\) ähnlich abgebildet, d. h. \(W(\alpha)\) ist wohlgeordnet und vom Typus \(\alpha\). Zu beachten ist, daß zu \(W(\alpha)\) die Zahl \(0\), als Typus des zum ersten Element von \(A\) gehörigen Abschnitts, mitzurechnen ist. Diese Zuordnung berechtigt uns, die Menge \(A\) mit Hilfe von Indices in der Gestalt
\[A=\{a_0,a_1,\ldots,a_\xi,\ldots\}\]
zu schreiben, wobei jeder Zahl \(\xi(<\alpha)\) eindeutig umkehrbar ein Element \(a_\xi\) entspricht und die Ordnung der Elemente in \(A\) mit der Größenordnung ihrer Indices identisch ist (\(a_\xi\lessgtr a_\eta\) für \(\xi\lessgtr\eta\)).

Für eine natürliche Zahl \(n\) ist \(W(n)=\{0,\penalty300 1,\penalty300 \ldots,\penalty300 n-1\}\), denn dem \(p^{\text{ten}}\) Element der Menge \(A\) \((p=1,\penalty300 2,\penalty300 \ldots,\penalty300 n)\) entspricht als Abschnitt die Menge der \(p-1\) vorhergehenden Elemente, also die Ordnungszahl \(p-1\). \(W(n)\) ist vom Typus \(n\). Ebenso ist
\[W(\omega)=\{0,1,2,\ldots\},\]
denn ist \(A\) vom Typus \(\omega\), etwa die natürliche Zahlenreihe, so entspricht ihrem \(p^{\text{ten}}\) Element wieder die Ordnungszahl \(p-1\). \(W(\omega)\) ist vom Typus \(\omega\).

\(W(0)\) ist \(=0\) zu setzen, d. h. die Nullmenge, während \(W(1)\) die aus der einen Zahl \(0\) bestehende Menge \(\{0\}\) ist.

Mit Hilfe der Mengen \(W(\alpha)\) ist nun der Vergleichbarkeitsbeweis einfach zu führen. Jeder Abschnitt von \(W(\alpha)\) ist durch ein Element \(\xi\) von \(W(\alpha)\) bestimmt, besteht also aus allen Zahlen \(<\alpha\), die zugleich \NFolio{105}\(<\xi\) sind, also wegen \(\xi<\alpha\) aus allen Zahlen \(<\xi\), und ist folglich mit \(W(\xi)\) identisch. Jedes Anfangsstück von \(W(\alpha)\) ist \(W(\alpha)\) selbst oder ein Abschnitt, d. h. ist ein \(W(\xi)\) mit \(\xi\leqq\alpha\). Dies vorausgeschickt, seien \(\alpha\) und \(\beta\) zwei Ordnungszahlen. Der Durchschnitt \(D=\gD\left(W(\alpha),W(\beta)\right)\) ist ein Anfangsstück beider Mengen, da zugleich mit einer Zahl \(\xi\) auch jede Zahl \(<\xi\) zu \(D\) gehört. Demnach ist \(D=W(\delta)\) mit \(\delta\leqq\alpha\), \(\delta\leqq\beta\). Das gibt die vier Fälle:
\[\begin{aligned} &\delta=\alpha,\quad\delta=\beta:\alpha=\beta,\\ &\delta<\alpha,\quad\delta=\beta:\alpha>\beta,\\ &\delta=\alpha,\quad\delta<\beta:\alpha<\beta,\\ &\delta<\alpha,\quad\delta<\beta. \end{aligned}\]
Aber der vierte Fall ist ausgeschlossen, weil dann \(\delta\) zugleich zu \(W(\alpha)\) und \(W(\beta)\), also zu \(D=W(\delta)\) gehören würde, während diese Menge nur die Zahlen \(<\delta\) umfaßt.

Damit ist der Vergleichbarkeitssatz bewiesen:

III. \emph{Zwei Ordnungszahlen \(\alpha,\beta\) sind stets vergleichbar, d. h. es besteht zwischen ihnen eine und nur eine der drei Relationen}
\[\alpha<\beta,\quad\alpha=\beta,\quad\alpha>\beta.\]
Ist insbesondere \(A\subseteqq B\), so ist \(\alpha\leqq\beta\). Dann\Sic{h12} wäre \(\alpha>\beta\), \(B\) also einem Abschnitt \(B'\) von \(A\) ähnlich, der durch das Element \(x\) bestimmt ist, so würde bei der ähnlichen Abbildung \(b'=f(b)\) von \(B\) auf \(B'\) im Widerspruch zu II \(f(x)<x\) sein.

Natürlich kann \(A\subset B\) und dennoch \(\alpha=\beta\) sein, da \(A\) keinem Abschnitt von \(B\) ähnlich zu sein braucht. Z. B. haben die unendlichen Teilmengen der natürlichen Zahlenreihe alle den Typus \(\omega\).

IV. \emph{Jede Menge von Ordnungszahlen ist, wenn diese Zahlen der Größe nach geordnet werden, eine wohlgeordnete Menge.}

Eine nichtverschwindende Menge \(W\) von Ordnungszahlen hat ein erstes Element; denn ist \(\alpha\) eine zu \(W\) gehörige Zahl und noch nicht die kleinste, so hat \(\gD\left(W,W(\alpha)\right)\) als von Null verschiedene Teilmenge der wohlgeordneten Menge \(W(\alpha)\) eine kleinste Zahl, und diese ist die kleinste Zahl von \(W\). Da von jeder Teilmenge von \(W\) das Gleiche gilt, so ist \(W\) wohlgeordnet und kann, falls sie vom Typus \(\beta\) ist, in der Gestalt
\[W=\{\alpha_0,\alpha_1,\ldots,\alpha_\eta,\ldots\}\quad(\eta<\beta)\tag{2}\]
geschrieben werden, wobei die Größenordnung der Zahlen \(\alpha_\eta\) zugleich die ihrer Indices ist.

Zu jeder Ordnungszahl gibt es größere. Sind \(A,C\) wohlgeordnet \NFolio{106}und fremd, \(C\) von Null verschieden, so ist \(A\) ein Abschnitt von \(A+C\), also
\[\alpha+\gamma>\alpha\text{ für }\gamma>0;\]
umgekehrt ist jede Zahl \(\beta>\alpha\) in dieser Form \(\beta=\alpha+\gamma\) darstellbar, denn ist \(A\) einem Abschnitt \(A'\) von \(B\) ähnlich, so ist \(B=A'+C\). Da \(C\) mindestens ein Element haben muß, so ist \(\alpha+1\) die \emph{nächstgrößere} Zahl über \(\alpha\).

Auch zu jeder Menge \(W\) von Ordnungszahlen gibt es größere Ordnungszahlen.\Fn{Die Gesamtheit \emph{aller} Ordnungszahlen ist also keine Menge (\Go{de-K1-1}{Kap. I, § 1}).} Für die Menge (2) ist z. B.
\[\alpha=\sum_\eta(\alpha_\eta+1)\]
eine Zahl \(>W\); denn es ist, für jedes \(\eta\), \(\alpha\geqq\alpha_\eta+1>\alpha_\eta\). Unter den Zahlen \(>W\) gibt es eine kleinste, denn wenn \(\alpha\) noch nicht die kleinste ist, so hat die Menge der Zahlen von \(W(\alpha)\), die \(>W\) sind, eine kleinste Zahl, und diese ist die gesuchte. Der Leser wird übrigens leicht feststellen können, daß die kleinste Zahl \(\sigma>W\) der Typus der Menge ist
\[W(\sigma)=\gS_\eta W(\alpha_\eta+1).\]

Eine Ordnungszahl \(\lambda>0\) ohne unmittelbaren Vorgänger nennt man eine \emph{Limeszahl}; sie ist der Typus einer nichtverschwindenden Menge \(W(\lambda)\) ohne letztes Element. Die kleinste Limeszahl ist \(\omega\). Hat die nichtverschwindende Menge \(W\) von Ordnungszahlen kein letztes Element, so ist die nächstgrößere Zahl eine Limeszahl, die man mit\Fn{Im Sinne von \Go{de-K4-4}{Kap. IV, § 4} sollte \(\limsup W\) geschrieben werden; indessen sind bei wohlgeordneten Mengen untere Limites nie vorhanden.}
\[\lambda=\lim W\]
oder bei der Schreibart (2) auch mit
\[\lambda=\lim_\eta\alpha_\eta=\lim_\eta^{W(\beta)}\alpha_\eta\]
bezeichnet (wobei auch \(\beta\) eine Limeszahl ist). Jede Limeszahl \(\lambda\) ist Limes von \(W(\lambda)\) und denjenigen Mengen, mit denen \(W(\lambda)\) \emph{konfinal} ist. Z. B. ist \(\omega\) Limes der Menge \(W(\omega)\) aller endlichen Zahlen \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu,\penalty300 \ldots\), aber auch jeder unendlichen Menge von endlichen Zahlen \(\alpha_0<\alpha_1<\alpha_2<\ldots\), also \(\omega=\lim\nu=\lim\alpha_\nu\).

Zwischen \emph{Summe} und \emph{Limes} besteht folgende Beziehung. Ist jeder Zahl \(\eta<\beta\) eine Ordnungszahl \(\delta_\eta\) zugeordnet, so betrachte man die Summen \((\alpha_0=0)\)
\[\alpha_\eta=\sum_\xi^{W(\eta)}\delta_\xi,\quad\alpha_\beta=\sum_\eta^{W(\beta)}\delta_\eta,\] \NFolio{107}also
\[\begin{gathered} \alpha_1=\delta_0,\quad\alpha_2=\delta_0+\delta_1,\quad\alpha_3=\delta_0+\delta_1+\delta_2,\ldots\\ \alpha_\omega=\delta_0+\delta_1+\delta_2+\ldots,\quad\alpha_{\omega+1}=\delta_0+\delta_1+\delta_2+\ldots+\delta_\omega,\ldots \end{gathered}\]
Allgemein ist dann \(\alpha_\beta\) die kleinste Zahl, die \(\geqq\alpha_{\eta+1}\) für jedes \(\eta\). Daß in der Tat \(\alpha_\beta\geqq\alpha_{\eta+1}\), ist evident, und daß \(\alpha_\beta\) die kleinste dieser Zahlen ist, folgt aus der in \Go{de-K4-3}{Kap. IV, § 3} gegebenen Formel für die Abschnitte (Anfangsstrecken) einer Summe, wonach jede Zahl \(<\alpha_\beta\) von der Form \(\alpha_\eta+\delta_\eta'\) ist (\(\delta_\eta'\) ein Abschnitt von \(\delta_\eta\)), also ein Abschnitt von \(\alpha_\eta+\delta_\eta=\alpha_{\eta+1}\) und demgemäß \(<\alpha_{\eta+1}\) für ein bestimmtes \(\eta\).

Ist insbesondere jedes \(\delta_\eta>0\), so ist \(\alpha_\xi<\alpha_\eta\) für \(\xi<\eta\); ist außerdem \(\beta\) eine Limeszahl, so ist eine Zahl \(\geqq\alpha_{\eta+1}\) auch \(>\alpha_\eta\) (für jedes \(\eta\)) und umgekehrt, also ist in diesem Fall
\[\alpha_\beta=\lim\alpha_\eta,\]
die ganze Summe Limes der Menge ihrer „Partialsummen“. Z. B. gilt für \(\beta=\omega\) die Formel
\[\delta_0+\delta_1+\delta_2+\ldots=\lim_\nu(\delta_0+\delta_1+\ldots+\delta_\nu),\]
die der Definition der Summe einer konvergenten Reihe in der Analysis ähnlich ist. Beispielsweise erhält man für \(\delta_\nu=\omega^\nu\) \((\delta_0=1)\)
\[\begin{gathered} \delta_0+\delta_1=1+\omega=\omega,\\ \delta_0+\delta_1+\delta_2=\omega+\omega^2=\omega(1+\omega)=\omega^2\text{ usw.},\\ 1+\omega+\omega^2+\omega^3+\ldots=\lim_\nu\omega^\nu. \end{gathered}\]
Wir stellen hier noch einige für die Rechnung mit Ordnungszahlen wichtige Formeln zusammen.

(A) \emph{Ungleichungen.} Aus \(\alpha<\beta\) folgt:
\[\begin{aligned} \mu+\alpha&<\mu+\beta,\\ \alpha+\mu&\leqq\beta+\mu,\\ \mu\alpha&<\mu\beta\text{ für }\mu>0,\\ \alpha\mu&\leqq\beta\mu. \end{aligned}\]
Denn wenn \(\alpha<\beta\), so ist \(\beta=\alpha+\gamma\) \((\gamma>0)\) und vice versa, wie wir schon gesehen haben; folglich
\[\begin{aligned} \mu+\beta&=\mu+\alpha+\gamma>\mu+\alpha,\\ \mu\beta&=\mu\alpha+\mu\gamma>\mu\alpha, \end{aligned}\]
letzteres nur, wenn \(\mu\gamma>0\), also \(\mu>0\). Zu einer Ungleichung darf also links ein Summand resp. ein von Null verschiedener Faktor gesetzt werden. Bei Anbringung eines rechten Summanden oder Faktors kann auf Grund der Teilmengeneigenschaft nur auf \(\leqq\) geschlossen werden, nicht auf \(<\); als Beispiele dienen
\[1+\omega=2+\omega,\quad 1\omega=2\omega.\]

\NFolio{108}Die Umkehrung dieser Aussagen liefert:
\[\begin{array}{llllll} \text{Aus }&\mu+\alpha<\mu+\beta&\text{ oder }&\alpha+\mu<\beta+\mu&\text{ folgt }&\alpha<\beta.\\ \text{Aus }&\mu+\alpha=\mu+\beta&&&\text{ folgt }&\alpha=\beta.\\ \text{Aus }&\mu\alpha<\mu\beta&\text{ oder }&\alpha\mu<\beta\mu&\text{ folgt }&\alpha<\beta.\\ \text{Aus }&\mu\alpha=\mu\beta&\text{ und }&\mu>0&\text{ folgt }&\alpha=\beta. \end{array}\]

Aus \(\alpha+\mu=\beta+\mu\) folgt \(\alpha=\beta\) nur für endliches \(\mu\) (durch wiederholten Schluß von \(\alpha+1=\beta+1\) auf \(\alpha=\beta\)); für unendliches \(\mu\geqq\omega\) ist \(\alpha+\mu=\alpha+1+\mu=\alpha+2+\mu=\ldots\). Aus \(\alpha\mu=\beta\mu\) folgt \(\alpha=\beta\) nur, wenn \(\mu=\nu+1\) weder \(0\) noch eine Limeszahl ist; denn nehmen wir \(\alpha\leqq\beta\) an, so ist \(\alpha\nu+\alpha=\beta\nu+\beta\geqq\alpha\nu+\beta\), also \(\alpha\geqq\beta\) und demnach \(\alpha=\beta\). Für \(\mu=0\) hingegen ist immer \(\alpha\mu=\beta\mu\) und für eine Limeszahl \(\mu=\omega\pi\) (vgl. \Go{de-f-109}{S. 109}) \(\alpha\mu=\alpha2\mu=\alpha3\mu=\ldots\).

(B) \emph{Subtraktion.} Ist \(\beta>\alpha\), so kann man, wie wir gesehen haben, \(\beta=\alpha+\xi\) setzen, und die Zahl \(\xi\) ist dadurch eindeutig definiert (aus \(\alpha+\xi=\alpha+\xi'\) folgt \(\xi=\xi'\)). Diese eindeutige Auflösung der Gleichung
\[\alpha+\xi=\beta\]
für \(\beta>\alpha\) bezeichnen wir mit
\[\xi=-\alpha+\beta\]
(nicht \(\beta-\alpha\)), so daß
\[\alpha+(-\alpha+\beta)=\beta;\]
wir dehnen dies auch auf den Fall \(\beta=\alpha\) aus und haben dann \(\xi=0\) zu setzen. \(\xi\) ist der Typus der Menge \(W(\beta)-W(\alpha)\).

Dagegen hat die Gleichung
\[\eta+\alpha=\beta\]
selbst unter der jedenfalls notwendigen Voraussetzung \(\beta\geqq\alpha\) nicht immer eine Auflösung \(\eta\); z. B. ist die Gleichung \(\eta+1=\omega\) unlösbar, da \(\omega\) der Typus einer Menge ohne letztes Element ist. Wenn sie auflösbar ist, so folgt aus dem oben Gesagten, daß sie für endliches \(\alpha\) eine einzige, für unendliches \(\alpha\) unendlich viele Lösungen hat, nämlich neben \(\eta\) jedenfalls auch \(\eta+1\), \(\eta+2,\ldots\) Falls die Gleichung lösbar ist, so bezeichnen wir ihre \emph{kleinste} Lösung mit
\[\eta=\beta-\alpha,\]
so daß
\[(\beta-\alpha)+\alpha=\beta.\]
Insbesondere ist der unmittelbare Vorgänger einer Zahl \(\beta\), wenn sie einen hat, mit \(\beta-1\), der etwaige unmittelbare Vorgänger dieser Zahl mit \(\beta-2\) zu bezeichnen usw.

(C) \emph{Division.} Ist \(\alpha>0\), \(\beta>0\), so ist jede Zahl \(\zeta<\alpha\beta\) in der Form
\[\zeta=\alpha\eta+\xi\quad(\xi<\alpha,\eta<\beta)\] \NFolio{109}darstellbar. Das folgt aus der in \Go{de-K4-3}{Kap. IV, § 3} angegebenen Darstellung für die Abschnitte (Anfangsstrecken) eines Produkts.

Ist \(\alpha>0\), so ist jede Ordnungszahl \(\zeta\) in der Form
\[\zeta=\alpha\eta+\xi\quad(\xi<\alpha)\tag{3}\]
darstellbar. Denn ist \(\beta\) irgend eine Zahl \(>\zeta\), also \(\zeta<\beta=1\cdot\beta\leqq\alpha\beta\), so tritt der ebengenannte Fall ein.

Es kommt noch hinzu, daß \(\xi,\eta\) durch \(\alpha,\zeta\) eindeutig bestimmt sind. Denn wenn
\[\alpha\eta+\xi=\alpha\eta'+\xi'\quad(\xi<\alpha,\xi'<\alpha),\]
so muß zunächst \(\eta=\eta'\) sein, denn wäre etwa \(\eta<\eta'\), so wäre
\[\alpha\eta+\xi<\alpha\eta+\alpha=\alpha(\eta+1)\leqq\alpha\eta'\leqq\alpha\eta'+\xi'.\]
Aus \(\alpha\eta+\xi=\alpha\eta+\xi'\) folgt dann \(\xi=\xi'\).

Die Formel (3) ist der entsprechenden bei endlichen Zahlen ganz analog; gewissermaßen ist \(\eta\) der Quotient, \(\xi\) der Rest der Division von \(\zeta\) durch \(\alpha\).

Z. B. ist \((\alpha=2)\) jede Zahl in einer der beiden Formen \(2\eta\), \(2\eta+1\) darstellbar, also „gerade“ oder „ungerade“; oder \((\alpha=\omega)\) jede Zahl ist in der Form \(\omega\eta+\nu\) \((\nu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\) darstellbar, eine Limeszahl folglich in der Form \(\omega\eta\).

Man kann dieses Verfahren fortsetzen und erhält so eine dem \emph{Euklidischen Algorithmus} oder der Kettenbruchentwicklung für rationale Zahlen analoge Formelkette. Zwei Zahlen \(\alpha_0,\alpha_1\) \((\alpha_1>0)\) bestimmen nach dem Obigen zwei Zahlen \(\eta_1,\alpha_2\) so, daß
\[\alpha_0=\alpha_1\eta_1+\alpha_2\quad(\alpha_1>\alpha_2).\]
Ist noch \(\alpha_2>0\), so bestimmen \(\alpha_1,\alpha_2\) wieder zwei Zahlen \(\eta_2,\alpha_3\) so, daß
\[\alpha_1=\alpha_2\eta_2+\alpha_3\quad(\alpha_2>\alpha_3).\]
Ist auch noch \(\alpha_3>0\), so erhält man wieder
\[\alpha_2=\alpha_3\eta_3+\alpha_4\quad(\alpha_3>\alpha_4)\text{ usw.}\]
Wegen \(\alpha_1>\alpha_2>\alpha_3>\ldots\) muß der Prozeß nach einer endlichen Anzahl von Schritten zu Ende kommen, da es keine Menge von Ordnungszahlen gibt, die den Typus \(\omega^*\) hat (jede Menge von Ordnungszahlen ist wohlgeordnet). Es muß also für eine natürliche Zahl \(n\) sich ergeben
\[\begin{aligned} \alpha_{n-2}&=\alpha_{n-1}\eta_{n-1}+\alpha_n\quad(\alpha_{n-1}>\alpha_n>0),\\ \alpha_{n-1}&=\alpha_n\eta_n. \end{aligned}\]

\NFolio{110}Beispiel: für \(\alpha_0=\omega3+7\), \(\alpha_1=\omega2+5\) findet man:
\[\begin{aligned} \omega3+7&=(\omega2+5)\cdot1&&+(\omega+7),\\ \omega2+5&=(\omega+7)\cdot1&&+(\omega+5),\\ \omega+7&=(\omega+5)\cdot1&&+2,\\ \omega+5&=2\cdot(\omega+2)&&+1,\\ 2&=1\cdot2. \end{aligned}\]

Wir kommen auf diesen Kettenbruchprozeß später zurück (\Go{de-K6-9}{Kap. VI, § 9}).

(D) \emph{Limesformeln.} Ist \(W=\{\alpha_0,\penalty300 \alpha_1,\penalty300 \ldots,\penalty300 \alpha_\eta,\penalty300 \ldots\}\) eine der Größe nach geordnete Menge von Ordnungszahlen ohne letztes Glied, ihr Typus \(\beta\) also eine Limeszahl, so ist
\[\lim_\eta(\mu+\alpha_\eta)=\mu+\lim_\eta\alpha_\eta,\tag{4}\]
\[\lim_\eta\mu\alpha_\eta=\mu\cdot\lim_\eta\alpha_\eta\quad(\mu>0).\tag{5}\]

Beweis. Es sei \(\alpha_\beta=\lim\alpha_\eta\), also die erste auf alle Zahlen von \(W\) folgende Zahl. Zunächst ist, wenn \(\xi<\eta<\beta\), \(\alpha_\xi<\alpha_\eta\), also
\[\begin{aligned} \mu+\alpha_\xi&<\mu+\alpha_\eta,\\ \mu\alpha_\xi&<\mu\alpha_\eta\quad(\text{für }\mu>0); \end{aligned}\]
die Zahlen \(\mu+\alpha_\eta\) und, für \(\mu>0\), die Zahlen \(\mu\alpha_\eta\) bilden also wieder eine Menge (vom Typus \(\beta\)) von Ordnungszahlen. Ferner ist
\[\mu+\alpha_\beta>\mu+\alpha_\eta;\]
die Zahl \(\mu+\alpha_\beta\) ist also größer als alle Zahlen \(\mu+\alpha_\eta\). Sie ist aber die kleinste Zahl dieser Eigenschaft, denn soll eine Zahl \(>\mu+\alpha_\eta\) sein, für jedes \(\eta\), also jedenfalls \(>\mu\), so können wir sie in der Form \(\mu+\alpha\) annehmen, und dann folgt aus \(\mu+\alpha>\mu+\alpha_\eta\), daß \(\alpha>\alpha_\eta\), also \(\alpha\geqq\alpha_\beta\), demnach \(\mu+\alpha\geqq\mu+\alpha_\beta\).

Ebenso ist, für \(\mu>0\),
\[\mu\alpha_\beta>\mu\alpha_\eta.\]
Daß \(\mu\alpha_\beta\) wieder die kleinste Zahl dieser Art ist, folgt so: jede Zahl \(\zeta\) kann nach (3) in der Form
\[\zeta=\mu\alpha+\nu\quad(\nu<\mu)\]
angenommen werden. Soll \(\zeta>\mu\alpha_\eta\) sein, so folgt
\[\mu\alpha_\eta<\mu\alpha+\nu<\mu(\alpha+1),\]
also \(\alpha+1>\alpha_\eta\), folglich \(\alpha+1\geqq\alpha_\beta\). Da \(\alpha_\beta\) Limeszahl ist, so ist hier das Gleichheitszeichen ausgeschlossen, also \(\alpha+1>\alpha_\beta\), \(\alpha\geqq\alpha_\beta\) und
\[\zeta\geqq\mu\alpha\geqq\mu\alpha_\beta.\]
Damit sind die fraglichen Formeln bewiesen.

Die Nachsetzung des Summanden resp. Faktors \(\mu\) in diesen \NFolio{111}Formeln ist schon aus dem Grunde unzulässig, weil die Zahlen \(\alpha_\eta+\mu\) und \(\alpha_\eta\mu\) gar nicht mehr eine wohlgeordnete Menge ohne letztes Glied zu bilden brauchen.

Beispiele: durchläuft \(\nu\) die endlichen Ordnungszahlen \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots\), so ist
\[\lim\nu=\omega,\]
also
\[\begin{aligned} \lim(\omega+\nu)&=\omega+\omega=\omega2,\\ \lim(\omega2+\nu)&=\omega2+\omega=\omega3,\\ \lim\omega\nu&=\omega\omega=\omega^2\text{ usw.} \end{aligned}\]

Wir schließen diesen Paragraphen mit einer Darstellung des \emph{Anfangs der Zahlenreihe}, d. h. der Menge \(W(\alpha)\) für hinlänglich großes \(\alpha\). Zunächst kommen die endlichen Zahlen
\[0,1,2,\ldots\]
Auf diese folgt, als Typus der Menge dieser Zahlen, die Zahl \(\omega\), der dann \(\omega+1\), \(\omega+2\) usw. folgen, also
\[\omega,\omega+1,\omega+2,\ldots\]
Auf diese Zahlen folgt, als Typus der Menge
\[\{0,1,2,\ldots,\omega,\omega+1,\omega+2,\ldots\},\]
die aus zwei Folgen besteht, die Zahl \(\omega+\omega=\omega2\) und demnach
\[\omega2,\omega2+1,\omega2+2,\ldots\]
Auf diese wieder folgt, als Typus einer aus drei Folgen bestehenden Menge, die Zahl \(\omega3\), also
\[\omega3,\omega3+1,\omega3+2,\ldots\text{ usw.}\]
Die Menge aller dieser Folgen, eine Folge von Folgen, hat den Typus
\[\omega+\omega+\omega+\ldots=\omega\omega=\omega^2,\]
und dies ist die erste auf alle Zahlen \(\omega\nu_1+\nu_0\) (\(\nu_0,\nu_1\) endlich) folgende Zahl, aber auch die erste auf alle Zahlen \(\omega\nu\) folgende Zahl.

Der weitere Fortgang in der Reihe der Ordnungszahlen vollzieht sich immer nach dem Prinzip, daß \(\alpha\) der Typus der Menge \(W(\alpha)\) aller vorangehenden Zahlen ist. Wir deuten noch die nächsten Schritte an. Auf \(\omega^2\) folgen unmittelbar \(\omega^2+1,\penalty300 \omega^2+2,\penalty300 \ldots,\penalty300 \omega^2+\omega\) usw., also die Zahlen
\[\omega^2+\omega\nu_1+\nu_0\]
in derselben Reihenfolge wie vor \(\omega^2\) die Zahlen \(\omega\nu_1+\nu_0\). Die Menge aller dieser Zahlen und der vorhergehenden besteht jetzt aus zwei Doppelfolgen vom Typus \(\omega^2\), hat also den Typus \(\omega^2+\omega^2=\omega^22\). Es folgen also nunmehr die Zahlen
\[\omega^22+\omega\nu_1+\nu_0,\] \NFolio{112}dann die Zahlen
\[\omega^23+\omega\nu_1+\nu_0\text{ usw.},\]
und auf alle bisherigen Zahlen
\[\omega^2\nu_2+\omega\nu_1+\nu_0\quad(\nu_0,\nu_1,\nu_2\text{ endlich})\]
folgt als Limes der Typus einer Folge von Doppelfolgen, also
\[\omega^2+\omega^2+\omega^2+\ldots=\omega^2\omega=\omega^3,\]
der Typus einer dreifachen Folge und zugleich, beispielsweise, die erste auf alle Zahlen \(\omega^2\nu\) folgende Zahl \((\lim\omega^2\nu=\omega^2\omega=\omega^3)\).

Den Anfang von \(W(\alpha)\) bei hinreichend großem \(\alpha\) machen also die \emph{Polynome} in \(\omega\)
\[\omega^m\nu_m+\omega^{m-1}\nu_{m-1}+\ldots+\omega^2\nu_2+\omega\nu_1+\nu_0\]
mit endlichen Koeffizienten \(\nu_0\nu_1\ldots\nu_m\). Die nächste auf alle diese folgende Zahl, oder der Limes der Menge \(\{\omega,\penalty300 \omega^2,\penalty300 \omega^3,\penalty300 \ldots\}\) ist in der bisherigen Form nicht ausdrückbar und verlangt, wenn man nicht bei einer Darstellung wie
\[\omega+\omega^2+\omega^3+\ldots\]
bleiben will, die Einführung eines neuen Zeichens. Durch die in \Go{de-K5-4}{§ 4} zu besprechende Definition von \emph{Produkten} und \emph{Potenzen} kann diese Einführung an eine spätere Stelle verschoben und für die jetzt in Betracht kommende Zahl noch das Zeichen \(\omega^\omega\) verwandt werden.

\UnitStart{K5-3}{2}{§ 3. Transfinite Induktion}{0}
\SecTitle{§ 3. Transfinite Induktion.}
Der Leser wird an dieser Stelle gern einen kurzen Blick rückwärts tun und der genialen Schöpfung G. \Name{Cantors}, dem System der Ordnungszahlen, seine Bewunderung nicht versagen. Die letzten Betrachtungen über den Anfang dieses Systems zeigen, daß die paradox scheinende Idee, über die endliche Zahlenreihe hinaus den Zählprozeß fortzusetzen, wirklich ausführbar ist, und zwar nicht in einer nebelhaften Weise mit fragwürdigen Unendlichkeitssymbolen wie \(\infty\), sondern nach einem präzisen Gesetz, das an jeder Stelle des Zahlensystems die nunmehr folgende Zahl als Typus der Menge aller vorangehenden Zahlen eindeutig bestimmt. Für die wohlgeordneten Mengen ist damit auch das Postulat erfüllt, daß der Zählprozeß nicht nur die ganze Menge, sondern auch ihre Elemente „zählen“, ihnen nämlich bestimmte Zahlzeichen als Nummern oder Indices zuordnen solle; denn die Elemente einer wohlgeordneten Menge \(A\) vom Typus \(\alpha\) werden eben durch die Zahlen der Menge \(W(\alpha)\) in diesem Sinne gezählt, d. h. umkehrbar eindeutig repräsentiert.

Die Tragweite dieser Theorie der Ordnungszahlen werden wir noch an vielen Stellen kennen zu lernen haben. Hier muß zunächst auf eine weitgehende Analogie mit der Reihe der endlichen Zahlen \NFolio{113}(als die wir, der formalen Übereinstimmung wegen, die der natürlichen Zahlen einschließlich \(0\), also die Reihe \(\nu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) betrachten) hingewiesen werden, nämlich auf die Anwendbarkeit des sogenannten \emph{vollständigen Induktionsschlusses}. Der Leser kennt aus zahllosen Beispielen den \emph{Schluß von \(\nu\) auf \(\nu+1\)}, der besagt: eine Aussage \(f(\nu)\) bezüglich der endlichen Zahl \(\nu\) ist für jedes \(\nu\) richtig, falls \(f(0)\) richtig ist und falls aus der Richtigkeit von \(f(\nu)\) auf die von \(f(\nu+1)\) geschlossen werden kann. Im Gebiete der endlichen und unendlichen Ordnungszahlen gilt nun ein ähnliches Schlußverfahren, nämlich:\Fn{Eine Aussage (z. B. \(\alpha+1>\alpha\)) kann sich auf \emph{jede} Ordnungszahl beziehen, obwohl die Gesamtheit aller Ordnungszahlen keine widerspruchfreie Menge ist; dasselbe gilt von einer Funktion von \(\alpha\).}

\emph{Eine Aussage \(f(\alpha)\) bezüglich der Ordnungszahl \(\alpha\) ist für jedes \(\alpha\) richtig, sobald \(f(0)\) richtig ist und sobald aus der Richtigkeit aller \(f(\xi)\) für \(\xi<\alpha\) auf die Richtigkeit von \(f(\alpha)\) geschlossen werden kann.}

In der Tat, wäre etwa \(f(\beta)\) unrichtig, so ist die Menge derjenigen Zahlen von \(W(\beta+1)\) (d. h. der Zahlen \(\leqq\beta\)), für die \(f(\alpha)\) unrichtig ist, von Null verschieden und hat als Menge von Ordnungszahlen ein erstes Element \(\alpha\); es wäre also \(\alpha\) die kleinste Zahl, für die \(f(\alpha)\) unrichtig ist. Hier ist \(\alpha>0\), da \(f(0)\) als richtig angenommen war. Für alle Zahlen \(\xi<\alpha\) ist \(f(\xi)\) richtig, daraus sollte aber vorausgesetztermaßen die Richtigkeit von \(f(\alpha)\) folgen, und die Annahme, \(f(\alpha)\) sei unrichtig, ist also zu verwerfen.

Wir werden diesen vollständigen Induktionsschluß im Gebiete der endlichen und unendlichen Ordnungszahlen (transfinite Induktion) häufig anzuwenden haben.

Wir können aber nicht nur induktiv \emph{schließen}, sondern auch induktiv \emph{definieren}. Bedeutet \(f(\alpha)\) jetzt nicht eine Aussage hinsichtlich \(\alpha\), sondern ein der Zahl \(\alpha\) zugeordnetes Ding, eine \emph{Funktion} von \(\alpha\) (z. B. kann \(f(\alpha)\) wieder eine durch \(\alpha\) bestimmte Ordnungszahl sein, etwa \(f(\alpha)=\alpha^2\), oder eine durch \(\alpha\) bestimmte Menge wie etwa \(f(\alpha)=W(\alpha)\) u. dgl.), so lautet das induktive Definitionsverfahren:

\emph{\(f(\alpha)\) ist für jedes \(\alpha\) definiert, sobald \(f(0)\) definiert ist und sobald vermöge der Definition aller \(f(\xi)\) für \(\xi<\alpha\) auch \(f(\alpha)\) definiert ist.}

Es ist evident, wie man den Wortlaut dieser Sätze abzuändern hat, wenn man die Behauptung \(f(\alpha)\) oder die Funktion \(f(\alpha)\) nur für die Zahlen \(\alpha\geqq\beta\) (statt \(\alpha\geqq0\)) beweisen resp. definieren will; man hat dann \(f(\beta)\), statt \(f(0)\), als richtig resp. definiert anzunehmen.

Wir wollen von der transfiniten Induktion eine Anwendung \NFolio{114}machen, von der im folgenden mehrfach besondere Fälle auftreten werden. Jeder Ordnungszahl \(\alpha\) sei bereits eine zweite Ordnungszahl \(f(\alpha)\) zugeordnet. Die hiermit definierte Funktion \(f(\alpha)\) heiße eine \emph{Normalfunktion}\Fn{Man könnte sie auch eine monotone \emph{stetige} Funktion nennen, nach Analogie der Stetigkeitsbedingung \(f(\lim x)=\lim f(x)\) für reelle Funktionen einer reellen Variablen.}, wenn sie \emph{monoton wächst}, d. h.
\[f(\alpha)<f(\beta)\text{ für }\alpha<\beta,\]
und wenn sie der \emph{Limesbedingung} genügt
\[f(\alpha)=\lim f(\xi)\text{ für }\alpha=\lim\xi,\]
wobei \(\xi\) die Menge \(W(\alpha)\) oder eine Teilmenge, mit der \(W(\alpha)\) konfinal ist, zu durchlaufen hat. Nach \Go{de-K5-2}{§ 2}, (A) (D) sind z. B. \(f(\alpha)=\mu+\alpha\) und \(f(\alpha)=\mu\alpha\) (letztere für \(\mu>0\)) Normalfunktionen.

Auf Grund der Monotonie ist stets
\[f(\alpha)\geqq\alpha;\]
denn gäbe es ein \(f(\alpha)<\alpha\), so würde vermöge der Funktion \(\xi'=f(\xi)\) die Menge \(W(\alpha+1)\) auf eine Teilmenge von \(W(\alpha)\) ähnlich abgebildet werden, im Widerspruch gegen den Satz \Go{de-K5-2}{§ 2}, II.

Andererseits folgt aber auf Grund der Limeseigenschaft, daß nicht durchweg \(f(\alpha)>\alpha\) sein kann, sondern daß es Zahlen \(\alpha\) geben muß, und sogar unendlich viele, für die \(f(\alpha)=\alpha\). Wir wollen diese Zahlen \emph{kritische} Zahlen für die Normalfunktion \(f(\alpha)\) nennen; diejenigen, wo \(f(\alpha)>\alpha\), gewöhnliche Zahlen. Ist nämlich \(\alpha_0\) eine gewöhnliche Zahl, so bilden wir
\[\alpha_1=f(\alpha_0),\quad\alpha_2=f(\alpha_1),\quad\alpha_3=f(\alpha_2),\ldots\]
Es ist dann, weil \(f(\alpha)\) monoton wächst und \(\alpha_0\) eine gewöhnliche Zahl ist:
\[\begin{aligned} &\alpha_0<\alpha_1,\quad f(\alpha_0)<f(\alpha_1),\\ &\alpha_1<\alpha_2,\quad f(\alpha_1)<f(\alpha_2),\\ &\alpha_2<\alpha_3,\quad f(\alpha_2)<f(\alpha_3)\text{ usw.} \end{aligned}\]
Bilden wir jetzt den Limes
\[\alpha=\lim\alpha_\nu=\lim\alpha_{\nu+1},\]
so folgt auf Grund der Limeseigenschaft der Normalfunktionen
\[f(\alpha)=\lim f(\alpha_\nu)=\lim\alpha_{\nu+1}=\alpha.\]
Demnach ist \(\alpha\) eine kritische Zahl, übrigens die kleinste kritische Zahl \(>\alpha_0\); denn soll \(\beta=f(\beta)\) und \(\beta>\alpha_0\) sein, so folgt \(f(\beta)>f(\alpha_0)\), also \(\beta>\alpha_1\), dann \(f(\beta)>f(\alpha_1)\), also \(\beta>\alpha_2\) usw., also \(\beta\geqq\lim\alpha_\nu\).

Dieses Raisonnement zeigt überdies, daß es über jeder Menge von kritischen Zahlen eine größere kritische Zahl gibt; denn ist \(K\) \NFolio{115}eine Menge kritischer Zahlen und \(\alpha_0\) eine Zahl, die allen Zahlen von \(K\) folgt, so ist \(\alpha_0\) entweder selbst kritisch oder, wenn es eine gewöhnliche Zahl ist, so liefert das obige Verfahren eine kritische Zahl \(\alpha>\alpha_0\).

Der Limes einer Menge kritischer Zahlen ist wieder eine kritische Zahl; denn ist \(\alpha_\beta=\lim_\eta\alpha_\eta\) \((\eta<\beta)\) und sind die \(\alpha_\eta\) kritische Zahlen, so ist
\[f(\alpha_\beta)=\lim_\eta f(\alpha_\eta)=\lim_\eta\alpha_\eta=\alpha_\beta.\]

Wir definieren nunmehr durch transfinite Induktion eine Funktion \(\varkappa_\alpha=g(\alpha)\) auf folgende Weise: \(\varkappa_0\) sei die kleinste kritische Zahl für die Normalfunktion \(f(\alpha)\), und für \(\alpha>0\) sei \(\varkappa_\alpha\) die kleinste kritische Zahl, die auf alle kritischen Zahlen \(\varkappa_\xi\) (für \(\xi<\alpha\)) folgt. Jede kritische Zahl erhält damit einen Index, nämlich den Typus der Menge aller vorhergehenden kritischen Zahlen. Es ist evident, daß die Funktion \(g(\alpha)\) wieder eine Normalfunktion ist; ihr Wachstum mit wachsendem Index folgt aus der Definition, und für \(\alpha=\lim\xi\) ist \(\varkappa_\alpha=\lim\varkappa_\xi\), denn die rechte Seite ist eine kritische Zahl und die kleinste Zahl \(>\varkappa_\xi\), also die kleinste kritische Zahl \(>\varkappa_\xi\). Also ist wieder \(g(\alpha)\geqq\alpha\), es gibt abermals für diese Normalfunktion kritische Zahlen \(\alpha=g(\alpha)\), und daraus entspringt eine dritte Normalfunktion \(h(\alpha)\) usw.

\emph{Beispiele.} Ist \(\mu\) eine feste Ordnungszahl, so ist \(f(\alpha)=\mu+\alpha\) eine Normalfunktion. Nehmen wir \(\mu>0\) an (für \(\mu=0\), \(f(\alpha)=\alpha\) sind alle Zahlen kritisch), so ist \(f(0)>0\), die Zahl \(0\) also gewöhnlich. Die kleinste kritische Zahl ist der Limes von
\[f(0)=\mu,f(\mu)=\mu2,f(\mu2)=\mu3,\ldots,\]
d. h. die Zahl \(\mu\omega\); in der Tat ist
\[f(\mu\omega)=\mu+\mu\omega=\mu(1+\omega)=\mu\omega.\]
Von da an sind alle Zahlen kritisch, wie man leicht sieht, also
\[\varkappa_\alpha=g(\alpha)=\mu\omega+\alpha.\]
Die Funktion \(f(\alpha)=\alpha+\mu\), \(\mu>0\) vorausgesetzt, gibt stets \(f(\alpha)>\alpha\); woraus zu schließen ist, daß sie keine Normalfunktion ist. In der Tat braucht \(f(\alpha)\) weder monoton zu wachsen noch ist die Limeseigenschaft vorhanden (z. B. für \(\mu=1\) ist \(f(\omega)=\omega+1\) nicht der Limes der Zahlen \(f(0),\penalty300 f(1),\penalty300 f(2),\penalty300 \ldots=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)).

Ist \(\mu>0\), so ist auch \(f(\alpha)=\mu\alpha\) eine Normalfunktion. Lassen wir den trivalen\Sic{h13} Fall \(\mu=1\) beiseite, wo alle Zahlen kritisch sind, und nehmen \(\mu>1\) an, so ist die Zahl \(0\) kritisch, weil \(f(0)=0\); die \NFolio{116}Zahl \(1\) ist gewöhnlich, weil \(f(1)=\mu>1\), und die erste kritische Zahl \(>1\) erhält man also als Limes\Fn{Unter Vorwegnahme der Potenzdefinition des nächsten Paragraphen würde dieser Limes mit \(\mu^\omega\) zu bezeichnen sein, wonach sich tatsächlich ergibt \[f(\mu^\omega)=\mu\cdot\mu^\omega=\mu^{1+\omega}=\mu^\omega.\]} der Folge
\[1,f(1)=\mu,f(\mu)=\mu^2,f(\mu^2)=\mu^3,\ldots\]
Nennen wir diese erste von \(0\) verschiedene kritische Zahl \(\varkappa\) (also \(\varkappa_0=0\), \(\varkappa_1=\varkappa\)), so können wir alle kritischen Zahlen leicht bestimmen. Nach \Go{de-K5-2}{§ 2} (C) ist jede Zahl \(\alpha\) in der Form
\[\alpha=\varkappa\eta+\xi\quad(\xi<\varkappa)\]
darstellbar. Daraus folgt
\[f(\alpha)=\mu(\varkappa\eta+\xi)=\mu\varkappa\eta+\mu\xi=\varkappa\eta+\mu\xi.\]
Nun ist für \(0<\xi<\varkappa\) die Zahl \(\xi\) gewöhnlich, also \(\mu\xi>\xi\), folglich
\[f(\alpha)>\varkappa\eta+\xi=\alpha.\]
Also kann \(\alpha\) nur für \(\xi=0\) kritisch sein, d. h. die kritischen Zahlen müssen von der Form \(\varkappa\eta\) sein, welche Bedingung auch hinreicht. Also ist
\[\varkappa_\alpha=g(\alpha)=\varkappa\alpha,\]
die kritischen Zahlen sind \(0,\penalty300 \varkappa,\penalty300 \varkappa2,\penalty300 \varkappa3,\penalty300 \ldots\)

Die Funktion \(f(\alpha)=\alpha\mu\), \(\mu>1\), ist keine Normalfunktion, da für \(\alpha>0\) stets \(f(\alpha)>\alpha\) ist.

Die Funktion \(f(\alpha)=\alpha^2\) ist ebenfalls keine, da für \(\alpha>1\) stets \(f(\alpha)>\alpha\) ist.

Allgemeinere Normalfunktionen erhalten wir durch \emph{Iteration} einer Funktion, die selbst keine Normalfunktion ist. Sei jeder Ordnungszahl \(\alpha\) eine zweite Ordnungszahl \(\varphi(\alpha)>\alpha\) zugeordnet. Wir definieren dann durch Induktion die Funktion \(f(\alpha)\) folgendermaßen: \emph{\(f(0)\) sei eine beliebig gegebene Ordnungszahl, und für \(\alpha>0\) sei \(f(\alpha)\) die kleinste Zahl, die \(\geqq\varphi\left(f(\xi)\right)\) für jedes \(\xi<\alpha\).}

Für \(\alpha<\beta\) hat man
\[\varphi\left(f(\beta)\right)>f(\beta)\geqq\varphi\left(f(\alpha)\right)>f(\alpha);\]
\(f(\alpha)\) und \(\varphi\left(f(\alpha)\right)\) sind also monoton wachsende Funktionen. Danach ist für eine Zahl \(\alpha+1\) mit unmittelbarem Vorgänger
\[f(\alpha+1)=\varphi\left(f(\alpha)\right);\]
denn für \(\xi<\alpha+1\) (d. h. \(\xi\leqq\alpha\)) ist \(\varphi\left(f(\xi)\right)\leqq\varphi\left(f(\alpha)\right)\). Dagegen ist für eine Limeszahl \(\alpha\)
\[f(\alpha)=\lim_\xi f(\xi)\quad(\xi<\alpha),\]
\(f(\alpha)\) also eine Normalfunktion. Denn nach Definition soll
\[f(\alpha)\geqq\varphi\left(f(\xi)\right)=f(\xi+1)>f(\xi)\] \NFolio{117}sein, \(f(\alpha)\) muß also alle \(f(\xi)\) übertreffen. Umgekehrt, eine Zahl, die alle \(f(\xi)\) übertrifft, übertrifft auch alle \(f(\xi+1)\) (da \(\xi+1\) mit \(\xi\) zu \(W(\alpha)\) gehört), ist also sicher \(\geqq\varphi\left(f(\xi)\right)\). Unter diesen Zahlen ist \(\lim f(\xi)\) die kleinste, also stimmt \(f(\alpha)\) mit diesem Limes überein.

Den Anfang der \(f(\alpha)\) bilden, wenn wir kürzer \(f(\alpha)=\beta_\alpha\) schreiben, die Zahlen
\[\begin{gathered} \beta_0,\beta_1=\varphi(\beta_0),\beta_2=\varphi(\beta_1),\beta_3=\varphi(\beta_2),\ldots\\ \beta_\omega=\lim\beta_\nu,\beta_{\omega+1}=\varphi(\beta_\omega),\ldots \end{gathered}\]

Wenn die erzeugende Funktion \(\varphi(\alpha)\) die Ungleichung \(\varphi(\alpha)>\alpha\) nicht durchweg, sondern erst für \(\alpha\geqq\alpha_0\) erfüllt, so muß man auch \(f(0)\geqq\alpha_0\) wählen; im übrigen bleibt alles unverändert.

Wählen wir z. B. als erzeugende Funktion \(\varphi(\alpha)=\alpha+\mu\) für \(\mu>0\) und \(f(0)=0\), so wird
\[\beta_0=0,\beta_1=\mu,\beta_2=\mu2,\ldots,\beta_\omega=\mu\omega,\beta_{\omega+1}=\mu(\omega+1),\ldots\]
allgemein \(f(\alpha)=\mu\alpha\); Multiplikation ist hier also durch iterierte Addition gewonnen. Dies zeigt den Weg, Potenzierung durch iterierte Multiplikation zu definieren.

\UnitStart{K5-4}{2}{§ 4. Potenzen und Produkte}{0}
\SecTitle{§ 4. Potenzen und Produkte.}
Wir haben, für den Fall ungeordneter Mengen, Potenzen und Produkte als Mengen von Elementkomplexen definiert; für den Fall geordneter Mengen beschränkten wir uns, um diese Mengen von Elementkomplexen lexikographisch anordnen zu können, auf den Fall von Produkten aus endlich vielen Faktoren. Im nächsten Kapitel werden wir auch geordnete Produkte unendlich vieler Faktoren definieren, als lexikographisch geordnete \emph{Teilmengen} jener Komplexmengen (die sich als ganzes im allgemeinen nicht lexikographisch ordnen lassen). Anscheinend ganz selbständig und isoliert steht die in diesem Paragraphen zu gebende Erklärung von Produkten und Potenzen von Ordnungszahlen; im nächsten Kapitel werden wir sie aber als Spezialfall in das allgemeine System einreihen. Wir haben diese Bemerkung vorausgeschickt, um den Leser von vornherein vor einem Fehlschluß bezüglich der \emph{Mächtigkeiten} zu warnen: während nach unseren Definitionen der Typus \(\alpha+\beta\) die Mächtigkeit \(\mathfrak{a}+\mathfrak{b}\), der Typus \(\alpha\beta\) die Mächtigkeit \(\mathfrak{a}\mathfrak{b}\) hat (falls \(\alpha,\beta\) die Mächtigkeiten \(\mathfrak{a},\mathfrak{b}\) haben), wird die Potenz \(\alpha^\beta\), die wir jetzt definieren, keineswegs die Mächtigkeit \(\mathfrak{a}^{\mathfrak{b}}\) haben --- was sich auf dem jetzigen Standpunkt so erklärt, daß wir augenblicklich mit jenen Komplexmengen überhaupt nicht operieren, und im nächsten Kapitel dahin erklären wird, daß die Menge vom Typus \(\alpha^\beta\) nur ein Teil jener Komplexmenge von der Mächtigkeit \(\mathfrak{a}^{\mathfrak{b}}\) ist. Z. B. werden wir \(2^\omega=\omega\) haben, während \(2^{\aleph_0}>\aleph_0\) ist.

\NFolio{118}Wir definieren zunächst die \emph{Potenz} \(\mu^\alpha\), indem wir sie bei fester Basis \(\mu\) als Funktion des Exponenten \(\alpha\) ansehen, durch Induktion, indem wir \(\mu^\alpha\) durch die sämtlichen \(\mu^\xi\) für \(\xi<\alpha\) ausdrücken. Mit Ausschließung trivialer Fälle nehmen wir die Basis \(>1\) an.\Fn{\(1^\alpha\) wäre \(=1\), \(0^\alpha\) für \(\alpha>0\) jedenfalls \(=0\) zu definieren; bezüglich \(0^0\) scheint jeder der beiden Werte \(0\) und \(1\) zulässig. Diese Definitionen haben natürlich nur den Zweck, die unten folgenden Potenzformeln allgemeingültig zu machen.} Wir definieren dann \(\mu^0=1\) und, für \(\alpha>0\), \emph{\(\mu^\alpha\) als die kleinste Zahl \(\geqq\mu^\xi\cdot\mu\).}

Dies ist also (vgl. den Schluß von \Go{de-K5-3}{§ 3}) ein Spezialfall der Erzeugung einer Normalfunktion \(f(\alpha)\) durch Iteration einer Funktion \(\varphi(\alpha)>\alpha\). Setzen wir nämlich \(\varphi(\alpha)=\alpha\mu\), mit \(\mu>1\), so ist \(\varphi(\alpha)>\alpha\) wenigstens für \(\alpha\geqq1\); definieren wir also \(f(0)=1\) und \(f(\alpha)\) als kleinste Zahl \(\geqq f(\xi)\cdot\mu\), so stimmt \(f(\alpha)\) mit dem soeben erklärten \(\mu^\alpha\) überein. Die Potenzierung wird durch iterierte Multiplikation erklärt.

Da \(\mu^\alpha\) eine Normalfunktion ist, so haben wir
\[\mu^\alpha<\mu^\beta\text{ für }\alpha<\beta,\tag{1}\]
\[\mu^\alpha=\lim\mu^\xi\text{ für }\alpha=\lim\xi,\tag{2}\]
wobei \(\xi\) die Menge \(W(\alpha)\) oder eine Teilmenge, mit der \(W(\alpha)\) konfinal ist, zu durchlaufen hat; wir schreiben ausführlicher
\[\mu^{\alpha_\beta}=\lim_\eta\mu^{\alpha_\eta}\text{ für }\alpha_\beta=\lim_\eta\alpha_\eta.\tag{3}\]
Endlich ist für eine Zahl mit Vorgänger
\[\mu^{\alpha+1}=\mu^\alpha\cdot\mu.\tag{4}\]

\emph{Beispiele.} Es ist stets
\[\mu^1=\mu^0\cdot\mu=\mu,\quad\mu^2=\mu^1\cdot\mu=\mu\cdot\mu,\quad\mu^3=\mu^2\cdot\mu=\mu\cdot\mu\cdot\mu,\ldots,\]
wovon wir ja schon Gebrauch gemacht haben.

\(\mu^\omega\) ist der Limes über der Menge dieser Zahlen, z. B.
\[\begin{aligned} 2^\omega&=\lim2^\nu=\omega,\text{ ebenso }\omega=3^\omega=4^\omega=\ldots;\\ \omega^\omega&=\lim\omega^\nu=\omega+\omega^2+\omega^3+\ldots \end{aligned}\]
Weiter ist \(\mu^{\omega+1}=\mu^\omega\cdot\mu\), z. B.
\[\begin{aligned} 2^{\omega+1}&=2^\omega\cdot2=\omega\cdot2=\omega+\omega,\\ \omega^{\omega+1}&=\omega^\omega\cdot\omega=\omega^\omega+\omega^\omega+\omega^\omega+\ldots \end{aligned}\]

Es gelten die \emph{Potenzregeln}
\[\mu^\alpha\cdot\mu^\beta=\mu^{\alpha+\beta},\quad(\mu^\alpha)^\beta=\mu^{\alpha\beta},\tag{5}\]
die sich als Spezialfälle des assoziativen Gesetzes der Multiplikation auffassen lassen; da das kommutative Gesetz nicht gilt, so ist die bei endlichen Zahlen giltige Regel
\[\mu^\alpha\cdot\nu^\alpha=(\mu\nu)^\alpha\] \NFolio{119}hier nicht richtig (z. B. sind schon \(\mu^2\nu^2=\mu\mu\nu\nu\) und \((\mu\nu)^2=\mu\nu\mu\nu\) im allgemeinen verschieden).

Wir beweisen die Potenzregeln wieder durch Induktion, indem wir zeigen, daß sie für \(\beta>0\) richtig sind, falls sie für jedes \(\eta<\beta\) richtig sind (für \(\beta=0\) sind sie richtig). Statt dabei auf die allgemeine Definition der Potenz zurückzugreifen, können wir auch die Formeln (2), (3) und (4) benutzen.

Hat \(\beta=\gamma+1\) einen unmittelbaren Vorgänger \(\gamma=\beta-1\), so ist
\[\begin{gathered} \mu^\alpha\cdot\mu^\beta=\mu^\alpha\cdot\mu^{\gamma+1}=\mu^\alpha\cdot\mu^\gamma\cdot\mu=\mu^{\alpha+\gamma}\cdot\mu=\mu^{\alpha+\gamma+1}=\mu^{\alpha+\beta},\\ (\mu^\alpha)^\beta=(\mu^\alpha)^{\gamma+1}=(\mu^\alpha)^\gamma\cdot\mu^\alpha=\mu^{\alpha\gamma}\cdot\mu^\alpha=\mu^{\alpha\gamma+\alpha}=\mu^{\alpha(\gamma+1)}=\mu^{\alpha\beta}; \end{gathered}\]
bei dem Beweis der zweiten Formel wird schon die erste benutzt.

Ist \(\beta\) Limeszahl, \(\beta=\lim\eta\), so ist
\[\begin{aligned} \mu^\alpha\cdot\mu^\beta&=\mu^\alpha\cdot\lim\mu^\eta=\lim\mu^\alpha\cdot\mu^\eta=\lim\mu^{\alpha+\eta}\\ &=\mu^{\lim(\alpha+\eta)}=\mu^{\alpha+\lim\eta}=\mu^{\alpha+\beta}; \end{aligned}\]
und für \(\alpha>0\) (die Potenzregeln sind für \(\alpha=0\) trivial)
\[(\mu^\alpha)^\beta=\lim(\mu^\alpha)^\eta=\lim\mu^{\alpha\eta}=\mu^{\lim\alpha\eta}=\mu^{\alpha\cdot\lim\eta}=\mu^{\alpha\beta}.\]

Um ein \emph{Produkt} von Ordnungszahlen zu definieren, denken wir uns jeder Ordnungszahl \(\alpha\) wieder eine Ordnungszahl \(\mu_\alpha\) zugeordnet und sehen das zu definierende Produkt
\[\prod_\xi^{W(\alpha)}\mu_\xi=\mu_0\mu_1\ldots\mu_\xi\ldots\]
als eine Funktion von \(\alpha\) an, welche Zahl wir auch den Exponenten des Produkts nennen (nicht das Argument). Diese Funktion \(f(\alpha)\), für die ersten Zahlen also
\[f(1)=\mu_0,\quad f(2)=\mu_0\mu_1,\quad f(3)=\mu_0\mu_1\mu_2,\ldots\]
definieren wir durch Induktion als erste Zahl \(\geqq f(\xi)\cdot\mu_\xi\) für alle \(\xi<\alpha\). Der Leser wird sich leicht überzeugen, daß, analog zu (2) und (4),
\[f(\alpha+1)=f(\alpha)\cdot\mu_\alpha\]
und, falls alle Faktoren \(>1\) sind, für eine Limeszahl \(\alpha\)
\[f(\alpha)=\lim_\xi f(\xi)\]
ist. Das assoziative Gesetz für diese Multiplikation zu entwickeln verzichten wir, da wir es später allgemein zu beweisen haben werden (\Go{de-K6-4}{Kap. VI, § 4}).

\emph{Beispiele}:
\[\begin{gathered} 2\cdot2\cdot2\ldots=\lim2^\nu=2^\omega=\omega,\\ 1\cdot2\cdot3\cdot4\ldots=\lim\nu!=\omega,\\ \omega\cdot\omega\cdot\omega\ldots=\lim\omega^\nu=\omega^\omega,\\ \omega\omega\omega\ldots\omega\omega\omega\ldots=\omega^{\omega+\omega}=\omega^{\omega2}=\omega^\omega\cdot\omega^\omega=(\omega^\omega)^2,\\ \omega^\omega\cdot\omega^\omega\cdot\omega^\omega\ldots=(\omega^\omega)^\omega=\omega^{\omega\omega}=\omega^{\omega^2}\text{ usw.} \end{gathered}\]

\NFolio{120}Mit Hilfe der Potenzen einer Basis \(\beta>1\) läßt sich jede Ordnungszahl in ähnlicher Weise ausdrücken wie etwa bei der üblichen dezimalen Darstellung jede endliche Zahl durch die Potenzen von \(10\). Unter den Potenzen von \(\beta\) sei \(\beta^\alpha\) die erste, die \(>\zeta\) (solche gibt es, da \(f(\alpha)=\beta^\alpha\) eine Normalfunktion, also \(\beta^\alpha\geqq\alpha\) und demnach z. B. \(\beta^{\zeta+1}\geqq\zeta+1>\zeta\) ist). Hierbei kann \(\alpha\) keine Limeszahl sein, sonst wäre für \(\xi<\alpha\) auch \(\xi+1<\alpha\), also
\[\beta^\xi<\beta^{\xi+1}\leqq\zeta<\beta^\alpha,\]
\(\zeta\) also eine Zahl zwischen \(\beta^\xi\) und \(\beta^\alpha\) (für jedes \(\xi\)), während doch \(\beta^\alpha=\lim\beta^\xi\) die erste Zahl nach allen \(\beta^\xi\) ist. Also ist, wenn wir den Fall \(\alpha=0\), \(\zeta=0\) ausschließen, \(\alpha\) eine Zahl mit unmittelbarem Vorgänger. Ersetzen wir sie durch \(\alpha+1\), so ist demgemäß durch \(\zeta>0\) eine Zahl \(\alpha\) eindeutig bestimmt derart, daß
\[\beta^\alpha\leqq\zeta<\beta^{\alpha+1}.\]
Als Zahl \(<\beta^\alpha\cdot\beta\) läßt sich \(\zeta\) (\Go{de-K5-2}{§ 2}, (C)) in der Gestalt
\[\zeta=\beta^\alpha\eta+\zeta_1\quad(\eta<\beta,\zeta_1<\beta^\alpha)\]
ausdrücken, wobei \(\eta\) und \(\zeta_1\) ebenfalls durch \(\zeta\) eindeutig bestimmt sind. Ist \(\zeta_1=0\), so ist die Entwicklung beendet; ist \(\zeta_1>0\), so bestimmt \(\zeta_1\) wieder drei Zahlen \(\alpha_1,\eta_1,\zeta_2\) derart, daß
\[\begin{aligned} &\beta^{\alpha_1}\leqq\zeta_1<\beta^{\alpha_1+1},\\ &\zeta_1=\beta^{\alpha_1}\eta_1+\zeta_2\quad(\eta_1<\beta,\zeta_2<\beta^{\alpha_1}); \end{aligned}\]
ist noch \(\zeta_2>0\), so erhält man weiter
\[\begin{aligned} &\beta^{\alpha_2}\leqq\zeta_2<\beta^{\alpha_2+1},\\ &\zeta_2=\beta^{\alpha_2}\eta_2+\zeta_3\quad(\eta_2<\beta,\zeta_3<\beta^{\alpha_2})\text{ usw.} \end{aligned}\]
Dabei ist
\[\zeta\geqq\beta^\alpha>\zeta_1\geqq\beta^{\alpha_1}>\zeta_2\geqq\beta^{\alpha_2}>\ldots,\]
also
\[\begin{aligned} &\zeta>\zeta_1>\zeta_2>\ldots,\\ &\alpha>\alpha_1>\alpha_2>\ldots \end{aligned}\]
und \(\eta,\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \ldots\) sind \(>0\). Da es keine Ordnungszahlenmenge vom Typus \(\omega^*\) gibt, so muß das Verfahren nach einer endlichen Reihe von Schritten zu einem letzten von \(0\) verschiedenen
\[\zeta_n=\beta^{\alpha_n}\eta_n\]
führen, und wir haben damit für \(\zeta\) die Darstellung gewonnen
\[\zeta=\beta^\alpha\eta+\beta^{\alpha_1}\eta_1+\beta^{\alpha_2}\eta_2+\ldots+\beta^{\alpha_n}\eta_n,\]
wobei
\[\alpha>\alpha_1>\alpha_2>\ldots>\alpha_n(\geqq0)\]
und
\[0<\eta,\eta_1,\eta_2,\ldots,\eta_n<\beta;\] \NFolio{121}die Koeffizienten \(\eta\) wie die Exponenten \(\alpha\) sind durch \(\zeta\) eindeutig bestimmt. So ist z. B. mit der Basis \(\beta=2\) jede Zahl \(>0\) in der Gestalt
\[\zeta=2^\alpha+2^{\alpha_1}+2^{\alpha_2}+\ldots+2^{\alpha_n},\]
mit der Basis \(\omega\) in der Gestalt
\[\zeta=\omega^\alpha\nu+\omega^{\alpha_1}\nu_1+\omega^{\alpha_2}\nu_2+\ldots+\omega^{\alpha_n}\nu_n\]
mit \emph{natürlichen} Koeffizienten \((=1,\penalty300 2,\penalty300 3,\penalty300 \ldots)\) darstellbar.

Indessen kann der Fall eintreten, daß man bei dieser Darstellung die Zahl \(\zeta\) gar nicht durch kleinere Zahlen ausdrücken kann, sondern daß der erste Exponent wieder \(\zeta\) selbst wird: \(\zeta=\beta^\zeta\). Das geschieht, wenn \(\zeta\) eine \emph{kritische} Zahl für die \emph{Normalfunktion} \(f(\alpha)=\beta^\alpha\) ist (immer \(\beta>1\) vorausgesetzt). Da \(f(0)=1>0\) ist, für jedes \(\beta\), so ist die Zahl \(0\) immer gewöhnlich, und die erste kritische Zahl ist der Limes der Folge
\[f(0)=1,f(1)=\beta,f(\beta)=\beta^\beta,f(\beta^\beta)=\beta^{\beta^\beta},\ldots\]
Für \(\beta=2\) ist die erste kritische Zahl demnach \(\omega=2^\omega\); ebenso für \(\beta=3,4,\ldots\). Für \(\beta=\omega\) ist sie der Limes von
\[1,\omega,\omega^\omega,\omega^{\omega^\omega},\ldots\]
und für diese Zahl \(\varkappa\) würde \(\varkappa=\omega^\varkappa\) die Darstellung mit der Basis \(\omega\) sein, wobei also der Exponent wieder \(\varkappa\) selbst ist.\Fn{Diese kritischen Zahlen für die Normalfunktion \(f(\alpha)=\omega^\alpha\) nennt G. \Name{Cantor} \emph{Epsilonzahlen.}} Diese Zahl macht als erste nach \(\omega\) die Einführung eines neuen Zeichens notwendig, während sich alle früheren mit Hilfe der Verknüpfungsgesetze, Potenzierung eingeschlossen, durch \(\omega\) ausdrücken lassen; wir sahen früher, daß ohne Potenzierung bereits \(\omega^\omega\) ein neues Zeichen verlangen würde. Im übrigen wissen wir, daß durch Bildung \emph{endlicher Komplexe} von Zeichen eines endlichen oder abzählbaren Zeichensystems immer nur eine abzählbare Menge von Dingen bezeichnet werden kann, selbst wenn man mehrere Alphabete, Ziffern auf, über und unter der Zeile (Exponenten und Indices), Punkte, Kommata, Klammern, Striche, Spatien usw. als Zeichen zuläßt; hat man also mit einem gegebenen Zeichensystem alle bezeichenbaren Ordnungszahlen gebildet, so verlangt die erste nichtbezeichnete, z. B. größere Ordnungszahl die Einführung eines neuen Zeichens.

Man beachte, daß wir hier nur von endlichen Komplexen der Zeichen des Systems gesprochen haben. Sobald wir Folgen und deren Limeselemente, Summen unendlich vieler Summanden u. dgl. einführen, braucht die Menge der bezeichneten Dinge nicht mehr abzählbar zu sein; die Tatsache aber, daß im Fall einer so bezeichneten Zahlenmenge die nächstgrößere Ordnungszahl ein neues Zeichen fordert, bleibt natürlich bestehen.

\UnitStart{K5-5}{2}{§ 5. Alefs und Zahlenklassen}{0}
\NFolio{122}\SecTitle{§ 5. Alefs und Zahlenklassen.}
Unter einer \emph{Kardinalzahl} wollen wir jetzt, vorübergehend, nur die Mächtigkeit einer wohlgeordneten Menge verstehen.\Fn{Wir haben früher Kardinalzahl und Mächtigkeit als Synonyma behandelt, und der Unterschied, den wir augenblicklich machen, wird nach dem Beweis des Wohlordnungssatzes (\Go{de-K5-7}{§ 7}) auch wieder verschwinden.} Zu den Kardinalzahlen gehören die natürlichen Zahlen (und Null) als Mächtigkeiten endlicher Mengen; die Mächtigkeiten unendlicher wohlgeordneter Mengen werden nach dem ersten Buchstaben des hebräischen Alphabets als \emph{Alefs} bezeichnet. Ein solches Alef ist uns bereits bekannt, nämlich die Mächtigkeit \(\aleph_0\) der Menge der natürlichen Zahlen, und wir wissen, daß dies die kleinste unendliche Mächtigkeit überhaupt, um so mehr also das kleinste Alef ist.

Es seien \(A,B\) zwei wohlgeordnete Mengen mit den Typen \(\alpha,\beta\) und den Mächtigkeiten \(\mathfrak{a},\mathfrak{b}\). Auf Grund der Vergleichbarkeit der Ordnungszahlen sind drei Fälle möglich:

\emph{entweder} ist \(\alpha=\beta\), \(A\) mit \(B\) ähnlich; dann ist auch \(A\) mit \(B\) äquivalent, also \(\mathfrak{a}=\mathfrak{b}\).

\emph{oder} es ist \(\alpha<\beta\), \(A\) einem Abschnitt von \(B\) ähnlich, also \(A\) einer Teilmenge von \(B\) äquivalent, folglich \(\mathfrak{a}\leqq\mathfrak{b}\).

\emph{oder} es ist \(\alpha>\beta\), \(B\) einem Abschnitt von \(A\) ähnlich, \(B\) einer Teilmenge von \(A\) äquivalent, folglich \(\mathfrak{a}\geqq\mathfrak{b}\).

In jedem Falle sind also die beiden Kardinalzahlen \(\mathfrak{a}\) und \(\mathfrak{b}\) \emph{vergleichbar} (\Go{de-K3-2}{Kap. III, § 2}). Wir haben ja die Vergleichbarkeit irgend zweier beliebiger Mächtigkeiten bisher nicht beweisen können; jetzt ist uns der Weg dazu gezeigt: sobald wir (\Go{de-K5-7}{§ 7}) bewiesen haben, daß jede Menge wohlgeordnet werden kann, daß also jede Mächtigkeit eine Kardinalzahl ist, wird diese Lücke ausgefüllt sein.

Die Zusammenstellung:
\[\begin{array}{llll} \text{aus }&\alpha<\beta,&\alpha=\beta,&\alpha>\beta\\ \text{folgt }&\mathfrak{a}\leqq\mathfrak{b},&\mathfrak{a}=\mathfrak{b},&\mathfrak{a}\geqq\mathfrak{b} \end{array}\]
liefert umgekehrt:
\[\begin{array}{lll} \text{aus }&\mathfrak{a}<\mathfrak{b},&\mathfrak{a}>\mathfrak{b}\\ \text{folgt }&\alpha<\beta,&\alpha>\beta, \end{array}\]
während aus \(\mathfrak{a}=\mathfrak{b}\) nichts folgt, d. h. in diesem Falle immer noch jede der drei Relationen \(\alpha\lesseqqgtr\beta\) möglich ist. Z. B. kennen wir bereits eine große Menge verschiedener Ordnungszahlen
\[\omega,\omega+1,\omega+2,\ldots,\omega2,\omega3,\ldots,\omega^2,\omega^3,\ldots,\]
die allesamt die gleiche Mächtigkeit \(\aleph_0\) haben.

Die Menge aller verschiedenen Ordnungszahlen von einer gegebenen Mächtigkeit \(\mathfrak{a}\) bezeichnen wir mit \(Z(\mathfrak{a})\) und nennen sie eine \NFolio{123}\emph{Zahlenklasse}; es ist dies also eine Teilmenge der \emph{Typenklasse} \(T(\mathfrak{a})\), die ihrerseits alle verschiedenen Ordnungstypen dieser Mächtigkeit \(\mathfrak{a}\) umfaßt (\Go{de-K4-7}{Kap. IV, § 7}). Z. B. gehören die soeben genannten Ordnungszahlen der Zahlenklasse \(Z(\aleph_0)\) an, während die Typenklasse \(T(\aleph_0)\) auch noch die Typen nicht wohlgeordneter Mengen, z. B. \(\omega^*\) und \(\eta\) enthält. Sollte etwa (was aber nachher ausgeschlossen werden wird) \(\mathfrak{a}\) keine Kardinalzahl, also die Mächtigkeit einer Menge sein, die auf keine Weise wohlgeordnet werden kann, so wäre \(Z(\mathfrak{a})\) die Nullmenge.

\emph{Jede Menge \(K\) von Kardinalzahlen ist, der Größe nach geordnet, eine wohlgeordnete Menge.} Denn sind \(\mathfrak{a},\mathfrak{b},\ldots\) die Elemente von \(K\), ferner \(A,B,\ldots\) irgendwelche wohlgeordnete Mengen dieser Mächtigkeiten und \(\alpha,\beta,\ldots\) deren Typen, so folgt aus \(\mathfrak{a}\lessgtr\mathfrak{b}\) auch \(\alpha\lessgtr\beta\); die Menge \(K\) ist also der Menge der Ordnungszahlen \(\alpha,\beta,\ldots\) ähnlich und nach \Go{de-K5-2}{§ 2} wohlgeordnet. Insbesondere gibt es in \(K\) eine kleinste Kardinalzahl.

Zu jeder Kardinalzahl \(\mathfrak{a}\) gibt es eine größere, insbesondere eine nächstgrößere. Bei dem Beweis dieser Behauptung dürfen wir nicht einfach auf das frühere Resultat \(2^{\mathfrak{a}}>\mathfrak{a}\) verweisen, solange wir noch nicht wissen, daß auch \(2^{\mathfrak{a}}\) eine Kardinalzahl ist. Wir schließen daher so: es sei \(\beta\) die nächstgrößere Ordnungszahl (\Go{de-f-106}{S. 106}) über der Zahlenklasse \(Z(\mathfrak{a})\); \(\mathfrak{b}\) sei die Mächtigkeit von \(\beta\), und \(\alpha\) irgend eine Ordnungszahl von der Mächtigkeit \(\mathfrak{a}\). Aus \(\beta>\alpha\) folgt dann \(\mathfrak{b}\geqq\mathfrak{a}\); da aber nicht \(\mathfrak{b}=\mathfrak{a}\) sein kann, weil sonst \(\beta\) noch zu \(Z(\mathfrak{a})\) gehören würde, so ist \(\mathfrak{b}>\mathfrak{a}\). Damit ist \(\mathfrak{b}\) als eine Kardinalzahl von der gewünschten Eigenschaft erwiesen; überdies ist es die kleinste. Denn soll \(\mathfrak{c}\) Kardinalzahl einer wohlgeordneten Menge (vom Typus \(\gamma\)) und \(>\mathfrak{a}\) sein, so folgt \(\gamma>\alpha\) für jedes \(\alpha\), also \(\gamma\geqq\beta\) und demnach \(\mathfrak{c}\geqq\mathfrak{b}\).

Über jeder Menge \(K\) von Kardinalzahlen gibt es eine größere, insbesondere eine nächstgrößere. Wir können \(K\), als der Größe nach wohlgeordnete Menge vom Typus \(\beta\), in der Gestalt
\[K=\{\mathfrak{a}_0,\mathfrak{a}_1,\ldots,\mathfrak{a}_\eta,\ldots\}\quad(\eta<\beta)\]
schreiben. Gibt es in \(K\) eine größte Kardinalzahl \(\mathfrak{a}_{\beta-1}\), so ist die nächste hierauf folgende Kardinalzahl auch die kleinste Kardinalzahl über \(K\). Hat \(K\) kein letztes Element und ist \(\alpha_\eta\) eine Ordnungszahl von der Mächtigkeit \(\mathfrak{a}_\eta\), so bilden die Ordnungszahlen \(\alpha_\eta\) ihrerseits eine Menge vom Typus \(\beta\). Der Limes dieser Zahlen sei
\[\alpha_\beta=\lim_\eta\alpha_\eta\]
und \(\mathfrak{a}_\beta\) die zugehörige Mächtigkeit. Dann ist, für jedes \(\eta<\beta\),
\[\alpha_\beta>\alpha_{\eta+1},\mathfrak{a}_\beta\geqq\mathfrak{a}_{\eta+1}>\mathfrak{a}_\eta,\]
also \(\mathfrak{a}_\beta\) wirklich größer als alle Elemente von \(K\). Zugleich ist \(\mathfrak{a}_\beta\) die \NFolio{124}kleinste Kardinalzahl dieser Art, denn soll \(\mathfrak{a}\) Kardinalzahl einer wohlgeordneten Menge vom Typus \(\alpha\) und \(\mathfrak{a}>\mathfrak{a}_\eta\) sein für jedes \(\eta\), so ist auch \(\alpha>\alpha_\eta\), also \(\alpha\geqq\alpha_\beta\) und \(\mathfrak{a}\geqq\mathfrak{a}_\beta\). Wir schreiben auch hier, wie bei den Ordnungszahlen,
\[\mathfrak{a}_\beta=\lim\mathfrak{a}_\eta.\]

Wir weisen nunmehr jeder Ordnungszahl ein Alef zu, d. h. definieren durch transfinite Induktion eine Funktion \(f(\alpha)=\aleph_\alpha\) folgendermaßen: \(\aleph_0\) sei das uns längst bekannte kleinste Alef, die Mächtigkeit der abzählbaren Mengen, und, für \(\alpha>0\), \(\aleph_\alpha\) das kleinste Alef über allen \(\aleph_\xi\) \((\xi<\alpha)\). Jedes Alef erhält auf diese Weise einen Index, nämlich den Typus der Menge aller vorangehenden Alefs. Es ist
\[\aleph_\alpha<\aleph_\beta\text{ für }\alpha<\beta\]
und
\[\aleph_\alpha=\lim\aleph_\xi\text{ für }\alpha=\lim\xi,\]
wobei \(\xi\) die Menge \(W(\alpha)\) oder eine Teilmenge, mit der \(W(\alpha)\) konfinal ist, zu durchlaufen hat. Die Funktion \(\aleph_\alpha\) hat also die beiden analogen Eigenschaften wie eine \emph{Normalfunktion}. Auf das erste Alef \(\aleph_0\) folgt als nächstgrößeres \(\aleph_1\), dann als nächstgrößeres \(\aleph_2\) usw., auf alle Alefs mit endlichen Indices als nächstgrößeres \(\aleph_\omega=\lim\aleph_\nu\), dann \(\aleph_{\omega+1},\penalty300 \aleph_{\omega+2},\penalty300 \ldots,\penalty300 \aleph_{\omega2}\) usw.

Jede Mächtigkeit, die kleiner als eine Kardinalzahl ist, ist selbst eine Kardinalzahl; denn eine wohlgeordnete Menge erteilt auch allen ihren Teilmengen eine Wohlordnung. Auf Grund dieser Bemerkung können wir sagen, daß \(\aleph_\alpha\) nicht nur \emph{das} auf alle \(\aleph_\xi\) \((\xi<\alpha)\) nächstfolgende \emph{Alef}, sondern \emph{eine} auf alle \(\aleph_\xi\) nächstfolgende \emph{Mächtigkeit} ist in dem Sinne, daß es keine Mächtigkeit zwischen allen \(\aleph_\xi\) und \(\aleph_\alpha\) gibt; denn eine solche Mächtigkeit wäre ja wieder ein Alef. Solange wir die Vergleichbarkeit aller Mächtigkeiten noch nicht bewiesen haben, dürfen wir allerdings nicht \(\aleph_\alpha\) \emph{die} auf alle \(\aleph_\xi\) nächstfolgende Mächtigkeit nennen, da es von solchen mehrere, untereinander unvergleichbare geben könnte.

Insbesondere ist \(\aleph_{\alpha+1}\) eine auf \(\aleph_\alpha\) unmittelbar folgende Mächtigkeit; im Gegensatz dazu ließ uns die früher gefundene Ungleichung \(2^{\mathfrak{a}}>\mathfrak{a}\) völlig im Ungewissen, ob zwischen diesen beiden Mächtigkeiten noch eine weitere existiert. Im einfachsten Fall ist die Frage, ob es eine Mächtigkeit zwischen \(\aleph_0\) und \(2^{\aleph_0}\) gibt, ja nichts anderes als das Kontinuumproblem (\Go{de-K3-5}{Kap. III, § 5}).

Die Zahlenklasse \(Z(\aleph_\alpha)\) der Ordnungszahlen von der Mächtigkeit \(\aleph_\alpha\) hat eine kleinste Zahl \(\omega_\alpha\), die wir die \emph{Anfangszahl} dieser Zahlenklasse oder die zu \(\aleph_\alpha\) gehörige Anfangszahl nennen; der Index \(\alpha\) der Anfangszahl \(\omega_\alpha\) gibt zugleich den Typus der Menge \NFolio{125}aller vorhergehenden Anfangszahlen. Die kleinste unendliche Ordnungszahl \(\omega\) ist die Anfangszahl der Zahlenklasse \(Z(\aleph_0)\), wäre also auch mit \(\omega_0\) zu bezeichnen; dann folgen die Anfangszahlen
\[\omega_1,\omega_2,\ldots,\omega_\omega,\omega_{\omega+1}\text{ usw.}\]
Es ist leicht einzusehen, daß der Limes einer Menge von Anfangszahlen wieder eine Anfangszahl, die Funktion \(f(\alpha)=\omega_\alpha\) also eine \emph{Normalfunktion} ist. Die Zahlenklasse \(Z(\aleph_\alpha)\) besteht aus den Zahlen \(\mu\), für welche
\[\omega_\alpha\leqq\mu<\omega_{\alpha+1};\]
mit Benutzung unserer durchgängigen Bezeichnung \(W(\alpha)\) für die Menge der Ordnungszahlen \(<\alpha\) haben wir
\[Z(\aleph_\alpha)=W(\omega_{\alpha+1})-W(\omega_\alpha),\]
woraus umgekehrt im Sinne der Addition geordneter Mengen folgt:
\[W(\omega_{\alpha+1})=W(\omega_\alpha)+Z(\aleph_\alpha).\tag{1}\]
Ferner ist
\[W(\omega_\alpha)=W(\omega_0)+\sum_\xi^{W(\alpha)}Z(\aleph_\xi),\tag{2}\]
denn alle Zahlen von \(W(\omega_\alpha)\) haben eine Mächtigkeit \(<\aleph_\alpha\), sind also entweder endlich oder von einer der Mächtigkeiten \(\aleph_\xi\) für \(\xi<\alpha\). Danach ist z. B.
\[W(\omega_1)=W(\omega_0)+Z(\aleph_0),\]
d. h. \(W(\omega_1)\) besteht aus den endlichen Zahlen und den Ordnungszahlen der Mächtigkeit \(\aleph_0\), oder \(\omega_1\) ist der Typus, \(\aleph_1\) die Mächtigkeit der Menge der Zahlen
\[0,1,2,\ldots,\omega,\omega+1,\ldots,\omega2,\ldots,\omega^2,\ldots\]
Das Schema dürfte die Zusammenfassung der Zahlen zu Zahlenklassen und die im Zahlensystem durch die Anfangszahlen bewirkten Einschnitte einigermaßen illustrieren.\Fn{G. \Name{Cantor} nennt \(Z(\aleph_0)\) die zweite, \(Z(\aleph_1)\) die dritte Zahlenklasse usw., indem er alle endlichen Zahlen zur ersten Zahlenklasse rechnet. Nach unserer Definition bildet jede endliche Zahl \(\nu\) für sich eine Zahlenklasse \(Z(\nu)\), und wir haben der Reihe nach die Klassen \(Z(0),\penalty300 Z(1),\penalty300 Z(2),\penalty300 \ldots,\penalty300 Z(\aleph_0),\penalty300 Z(\aleph_1),\penalty300 \ldots\)}

\Figs{\HS}
\NFolio{126}Nach (1) ist \(Z(\aleph_\alpha)\) ein \emph{Rest} (vgl. \Go{de-f-103}{S. 103}) von \(W(\omega_{\alpha+1})\) und hat den Typus \(-\omega_\alpha+\omega_{\alpha+1}\), ferner eine Mächtigkeit \(\leqq\aleph_{\alpha+1}\) (\(W(\omega_\alpha)\) hat den Typus \(\omega_\alpha\) und die Mächtigkeit \(\aleph_\alpha\)). Wir werden sofort zeigen, daß auch \(Z(\aleph_\alpha)\) den Typus \(\omega_{\alpha+1}\) und die Mächtigkeit \(\aleph_{\alpha+1}\) hat.

Wir sahen gelegentlich (\Go{de-f-109}{S. 109}), daß jede Limeszahl \(\alpha\) in der Form \(\omega\beta\) darstellbar ist; für die betreffenden Mächtigkeiten folgt daraus
\[\mathfrak{a}=\aleph_0\mathfrak{b},\quad\aleph_0\mathfrak{a}=\aleph_0\aleph_0\mathfrak{b}=\aleph_0\mathfrak{b}=\mathfrak{a},\]
also bleibt die Mächtigkeit jeder Limeszahl bei Multiplikation mit \(\aleph_0\) ungeändert.

Andererseits ist jede Anfangszahl Limeszahl; denn wäre \(\omega_\alpha=\beta+1\), so müßte \(\beta\) von geringerer Mächtigkeit als \(\beta+1\) sein, während doch jede unendliche Mächtigkeit \(\mathfrak{b}=\mathfrak{b}+1\) ist. Demgemäß gilt für jedes Alef
\[\aleph_0\aleph_\alpha=\aleph_\alpha\tag{3}\]
und um so mehr, nach dem Äquivalenzsatz,
\[\begin{aligned} n\aleph_\alpha&=\aleph_\alpha\quad(n=1,2,3,\ldots)\\ \aleph_\alpha+\aleph_\alpha&=\aleph_\alpha\\ \aleph_\alpha+\mathfrak{b}&=\aleph_\alpha\quad(\mathfrak{b}\leqq\aleph_\alpha) \end{aligned}\]
Aus dieser letzten Formel ist der Schluß zu ziehen:
\[\mathfrak{x}+\mathfrak{y}<\aleph_\alpha\text{ für }\mathfrak{x}<\aleph_\alpha,\mathfrak{y}<\aleph_\alpha.\tag{4}\]
Denn \(\mathfrak{x},\mathfrak{y}\) sind Kardinalzahlen, also jedenfalls vergleichbar; sei etwa \(\mathfrak{x}\geqq\mathfrak{y}\). Ist dann \(\mathfrak{x}\) ein Alef \(=\aleph_\xi\) \((\xi<\alpha)\), so folgt nach der letzten Formel
\[\mathfrak{x}+\mathfrak{y}=\aleph_\xi+\mathfrak{y}=\aleph_\xi<\aleph_\alpha;\]
ist \(\mathfrak{x}\), also auch \(\mathfrak{y}\) endlich, so ist auch \(\mathfrak{x}+\mathfrak{y}\) endlich, also
\[\mathfrak{x}+\mathfrak{y}<\aleph_0\leqq\aleph_\alpha.\]
Zerlegen wir jetzt \(W(\omega_\alpha)\) irgendwie in einen Abschnitt und einen Rest, d. h. setzen wir
\[\omega_\alpha=\xi+\eta\quad(\eta>0)\]
und entsprechend
\[\aleph_\alpha=\mathfrak{x}+\mathfrak{y}.\]
Wegen \(\xi<\omega_\alpha\) und wegen des Charakters der Anfangszahlen ist \(\mathfrak{x}<\aleph_\alpha\); dann muß aber \(\mathfrak{y}=\aleph_\alpha\) sein, da für \(\mathfrak{y}<\aleph_\alpha\) nach (4) auch \(\mathfrak{x}+\mathfrak{y}<\aleph_\alpha\) wäre. Also ist \(\eta\geqq\omega_\alpha\) und zugleich \(\eta\leqq\omega_\alpha\), also \(\eta=\omega_\alpha\), d. h. jeder Rest von \(W(\omega_\alpha)\) hat ebenfalls\Fn{Diese Eigenschaft, ihren Resten gleich zu sein, kommt nicht allein den Anfangszahlen zu, sondern sämtlichen Potenzen der Basis \(\omega\) und nur diesen. Den Beweis, auf Grund der \Go{de-f-120}{S. 120} gezeigten Einschaltung einer Ordnungszahl zwischen zwei Potenzen von \(\omega\), wollen wir dem Leser überlassen.} den Typus \(\omega_\alpha\).

\NFolio{127}Nach (1) hat also, wie angekündigt, \(Z(\aleph_\alpha)\) den Typus \(\omega_{\alpha+1}\) und die Mächtigkeit \(\aleph_{\alpha+1}\); z. B. hat die Menge aller Ordnungszahlen
\[\omega,\omega+1,\ldots,\omega2,\ldots,\omega^2,\ldots\]
von der Mächtigkeit \(\aleph_0\) den Typus \(\omega_1\) und die Mächtigkeit \(\aleph_1\).

Da \(Z(\aleph_0)\) Teilmenge von \(T(\aleph_0)\) ist, welche Typenklasse nach \Go{de-K4-7}{Kap. IV, § 7} die Mächtigkeit des Kontinuums hat, so folgt
\[2^{\aleph_0}\geqq\aleph_1;\]
die Frage, ob hier das Gleichheitszeichen gilt, ist das Kontinuumproblem.

Aus (2) folgt noch
\[\omega_\alpha=\omega_0+\sum_\xi^{W(\alpha)}\omega_{\xi+1},\tag{5}\]
\[\aleph_\alpha=\aleph_0+\sum_\xi^{W(\alpha)}\aleph_{\xi+1}.\tag{6}\]

Wir haben bereits in (3) eine Alefgleichung nebst mehreren Folgerungen kennen gelernt; die wichtigste solche Gleichung
\[\aleph_\alpha^2=\aleph_\alpha\cdot\aleph_\alpha=\aleph_\alpha,\tag{7}\]
welche besagt, \emph{daß das Quadrat jedes Alefs ihm selbst gleich ist}, müssen wir jetzt beweisen. Wir bedienen uns wieder der transfiniten Induktion. Für \(\alpha=0\) ist die Gleichung (7) richtig; wir zeigen, daß sie für \(\alpha\) richtig ist, falls sie für alle \(\xi<\alpha\) richtig ist. Der Beweis ist eine unmittelbare Übertragung jenes Diagonalverfahrens, mit dem wir eine Doppelfolge in eine einfache Folge verwandelten und damit die Gleichung \(\aleph_0\aleph_0=\aleph_0\) bewiesen. Wir betrachten die Menge \(P\) aller geordneten Paare \((\xi,\eta)\), wo \(\xi<\eta<\omega_\alpha\); ordnen wir sie lexikographisch, so ist \(P=\sum_\xi P_\xi\), wenn \(P_\xi\) die Menge der Paare mit festem \(\xi\), also die Menge der Paare
\[(\xi,\xi+1)(\xi,\xi+2)\ldots(\xi,\eta)\ldots\quad(\xi<\eta<\omega_\alpha)\]
bedeutet. Diese Menge ist mit \(W(\omega_\alpha)-W(\xi+1)\) ähnlich, d. h. mit einem Rest von \(W(\omega_\alpha)\), hat also den Typus \(\omega_\alpha\); \(P\) hat den Typus \(\sum_\xi\omega_\alpha=\omega_\alpha\omega_\alpha=\omega_\alpha^2\) und die Mächtigkeit \(\aleph_\alpha^2\). Andererseits sei \(Q\) die lexikographisch geordnete Menge der umgekehrten Paare \((\eta,\xi)\), also \(Q=\sum_\eta Q_\eta\), wo \(Q_\eta\) die Menge der Paare mit festem \(\eta\), d. h. der Paare
\[(\eta,0)(\eta,1)\ldots(\eta,\xi)\ldots\quad(\xi<\eta)\]
bedeutet \((Q_0=0)\). Diese Menge ist mit \(W(\eta)\) ähnlich, also vom Typus \(\eta\), und \(Q\) vom Typus \(\sum_\eta\eta\), welche Summe nach \Go{de-f-107}{S. 107} der Limes ihrer Partialsummen
\[\beta_\eta=\sum_\xi^{W(\eta)}\xi\leqq\sum_\xi^{W(\eta)}\eta=\eta^2\] \NFolio{128}ist. Nun ist aber \(\eta^2<\omega_\alpha\); denn vom Falle eines endlichen \(\eta\) abgesehen, wo diese Ungleichung trivial ist, hat \(\eta\) eine Mächtigkeit \(\aleph_\beta<\aleph_\alpha\), \(\eta^2\) die Mächtigkeit \(\aleph_\beta^2=\aleph_\beta<\aleph_\alpha\), weil zum Zwecke der Induktion \(\aleph_\beta\) gleich seinem Quadrat angenommen war. Also ist jedes \(\beta_\eta<\omega_\alpha\), der Limes dieser Zahlen \(\beta_\eta\) also \(\leqq\omega_\alpha\), \(Q\) ist von einem Typus \(\leqq\omega_\alpha\) und einer Mächtigkeit \(\leqq\aleph_\alpha\). Aber \(Q\) ist mit \(P\) äquivalent und von der Mächtigkeit \(\aleph_\alpha^2\geqq\aleph_\alpha\), demnach \(\aleph_\alpha^2=\aleph_\alpha\) (\(Q\) ist also, beiläufig, vom Typus \(\omega_\alpha\)).

Die hiermit bewiesene Gleichung liefert nach dem assoziativen Gesetz auch
\[\aleph_\alpha^n=\aleph_\alpha\]
für jede natürliche Zahl \(n\). Bezüglich weiterer Potenzen von \(\aleph_\alpha\) sind wir noch ohne jede Kenntnis. Nehmen wir z. B. den Exponenten \(\aleph_0\), so gibt es zweifellos unendlich viele Alefs, für die
\[\aleph_\alpha^{\aleph_0}>\aleph_\alpha.\]
Ein solches ist schon \(\aleph_0\); ferner \(\aleph_\omega\), denn nach (6) ist
\[\aleph_\omega=\aleph_0+\aleph_1+\aleph_2+\aleph_3+\ldots\]
und für die Summe
\[\mathfrak{a}=\mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots\]
einer aufsteigenden Folge von Mächtigkeiten haben wir \Go{de-f-59}{S. 59} gesehen, daß \(\mathfrak{a}<\mathfrak{a}^{\aleph_0}\). Das Gleiche gilt, wie unmittelbar einleuchtet, für jedes Alef, das der Limes oder die Summe einer aufsteigenden Folge von Alefs (d. h. einer Alefmenge vom Typus \(\omega\)) ist. Andererseits gibt es auch unendlich viele Mächtigkeiten, für die \(\mathfrak{a}^{\aleph_0}=\mathfrak{a}\); eine solche ist z. B. die Mächtigkeit des Kontinuums \(\mathfrak{a}=2^{\aleph_0}\) und allgemein jede Potenz \(\mathfrak{a}=\mathfrak{b}^{\aleph_0}\). Lassen wir also vorwegnehmend auch diese Mächtigkeiten als Alefs gelten, so gibt es auch unendlich viele Alefs, für die
\[\aleph_\alpha^{\aleph_0}=\aleph_\alpha.\]
Die Frage, ob \(\aleph_1\) zur einen oder anderen Kategorie gehört, ob also
\[\aleph_1^{\aleph_0}>\aleph_1\text{ oder }\aleph_1^{\aleph_0}=\aleph_1,\]
ist wieder das Kontinuumproblem, denn wegen \(\aleph_1\leqq2^{\aleph_0}\) ist
\[2^{\aleph_0}\leqq\aleph_1^{\aleph_0}\leqq(2^{\aleph_0})^{\aleph_0}=2^{\aleph_0},\]
also \(\aleph_1^{\aleph_0}\) die Mächtigkeit des Kontinuums.

Aus der Formel (7) erfahren wir auch näheres über den \emph{Umfang} der Zahlenklassen \(Z(\aleph_\alpha)\) oder der Mengen \(W(\omega_{\alpha+1})\). Wir können den Satz aussprechen:

I. \emph{Eine Summe von Ordnungszahlen \(<\omega_{\alpha+1}\) über ein Argument \(<\omega_{\alpha+1}\) ist selbst noch \(<\omega_{\alpha+1}\).}

\NFolio{129}Sei \(\beta<\omega_{\alpha+1}\) und jeder Zahl \(\eta<\beta\) eine Ordnungszahl \(\mu_\eta<\omega_{\alpha+1}\) zugeordnet. Die Summe \(\mu=\sum_\eta\mu_\eta\) mit dem Argument \(W(\beta)\) ist dann, wie behauptet wird, auch noch \(<\omega_{\alpha+1}\). Wenn \(\mathfrak{m}\), \(\mathfrak{m}_\eta\), \(\mathfrak{b}\) die Mächtigkeiten von \(\mu\), \(\mu_\eta\), \(\beta\) sind, so ist \(\mathfrak{b}<\aleph_{\alpha+1}\), also \(\mathfrak{b}\leqq\aleph_\alpha\) und ebenso \(\mathfrak{m}_\eta\leqq\aleph_\alpha\). Demnach ist
\[\mathfrak{m}=\sum_\eta\mathfrak{m}_\eta\leqq\sum_\eta\aleph_\alpha=\aleph_\alpha\cdot\mathfrak{b}\leqq\aleph_\alpha^2=\aleph_\alpha<\aleph_{\alpha+1},\]
also wirklich \(\mu<\omega_{\alpha+1}\).

Eine unmittelbare Folge davon ist:

II. \emph{Ist \(W\) eine Menge, vom Typus \(\beta<\omega_{\alpha+1}\), von Ordnungszahlen \(<\omega_{\alpha+1}\), so ist die nächstgrößere Zahl über \(W\) immer noch \(<\omega_{\alpha+1}\).}

Denn ist \(W=\{\mu_0,\penalty300 \mu_1,\penalty300 \ldots,\penalty300 \mu_\eta,\penalty300 \ldots\}\), so ist die nächstgrößere Zahl über \(W\) höchstens gleich \(\sum(\mu_\eta+1)<\omega_{\alpha+1}\), da ja neben \(\mu_\eta\) auch \(\mu_\eta+1\) kleiner als \(\omega_{\alpha+1}\) ist.

Wir können auch sagen: unter den angegebenen Voraussetzungen ist \(W(\omega_{\alpha+1})\) mit seiner Teilmenge \(W\) niemals \emph{konfinal}.

Z. B. enthält die Menge \(W(\omega_1)\) mit jeder Zahl \(\mu\) auch die nächstgrößere \(\mu+1\), und mit jeder Zahlenmenge \(\{\mu_0,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\)\Sic{h14} vom Typus \(\omega\) auch ihren Limes \(\mu_\omega=\lim\mu_\nu\); dasselbe gilt auch von der Zahlenklasse \(Z(\aleph_0)\). Die Menge \(W(\omega_2)\) oder die Zahlenklasse \(Z(\aleph_1)\) hat dieselben Eigenschaften, enthält aber außerdem mit jeder Zahlenmenge vom Typus \(\omega_1\) auch noch deren Limes; usw.

Anders als die Mengen \(W(\omega_{\alpha+1})\) können sich die Mengen \(W(\omega_\alpha\)\Sic{h15} verhalten. Z. B. enthält die Menge \(W(\omega_\omega)\) die Zahlen \(\omega_0,\penalty300 \omega_1,\penalty300 \omega_2,\penalty300 \ldots\), die eine Menge vom Typus \(\omega\) bilden, nicht aber deren Limes \(\omega_\omega\). Die Anfangszahl \(\omega_\omega\) ist „singulär“ (\Go{de-K5-6}{§ 6}).

\UnitStart{K5-6}{2}{§ 6. Die Anfangszahlen}{0}
\SecTitle{§ 6. Die Anfangszahlen.}
Wir beweisen zunächst den wichtigen Satz:

I. \emph{Jede geordnete Menge von der Mächtigkeit \(\aleph_\alpha\) ist mit einer wohlgeordneten Teilmenge vom Typus \(\leqq\omega_\alpha\) konfinal.}\Fn{Wir wollen auch sagen: die Menge \(A\) ist mit dem Typus \(\beta\) konfinal, wenn \(A\) mit einer Menge vom Typus \(\beta\) konfinal ist; der Typus \(\alpha\) ist mit dem Typus \(\beta\) konfinal, wenn eine (also jede) Menge vom Typus \(\alpha\) mit einer Menge vom Typus \(\beta\) konfinal ist.}

Bevor wir den Satz beweisen, einige Beispiele:

Hat die Menge ein letztes Element, so ist sie mit der aus diesem letzten Element bestehenden Teilmenge konfinal; die Menge ist mit \(1\) konfinal. Die Menge der rationalen Zahlen, von der \NFolio{130}Mächtigkeit \(\aleph_0\), ist mit der Menge der natürlichen Zahlen, der Typus \(\eta\) also mit \(\omega=\omega_0\) konfinal. Die Menge der reellen Zahlen, deren Mächtigkeit (unter Vorwegnahme des Wohlordnungssatzes) ein unbekanntes \(\aleph_\alpha>\aleph_0\) ist, ist ebenfalls mit der Menge der natürlichen Zahlen vom Typus \(\omega<\omega_\alpha\) konfinal. Die Menge \(W(\omega_\omega)\), von der Mächtigkeit \(\aleph_\omega\), ist mit der Teilmenge der Anfangszahlen \((\omega_0,\penalty300 \omega_1,\penalty300 \omega_2,\penalty300 \ldots)\) vom Typus \(\omega<\omega_\omega\) konfinal.

Unsere geordnete Menge \(A\), von der Mächtigkeit \(\aleph_\alpha\), also mit \(W(\omega_\alpha)\) äquivalent, läßt sich in der Form
\[A=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\omega_\alpha)\]
schreiben, wobei die Ordnung der Elemente in \(A\) nicht notwendig mit der Größenordnung der Indices übereinstimmt. Es kann also, für \(\xi<\eta\), \(a_\xi\lessgtr a_\eta\) sein. Ist speziell \(a_\xi<a_\eta\), und ist dies, bei einem bestimmten \(\eta\), für alle \(\xi<\eta\) der Fall, so nennen wir für den Augenblick \(a_\eta\) ein ausgezeichnetes Element; ein ausgezeichnetes Element ist also ein solches, das in \(A\) nach allen Elementen mit kleinerem Index steht. Das Element \(a_0\) rechnen wir ebenfalls zu den ausgezeichneten Elementen. Sei nun \(B\) die Menge der ausgezeichneten Elemente. Diese Elemente haben die Ordnung ihrer Indices; \(B\) ist also wohlgeordnet und von einem Typus \(\leqq\omega_\alpha\). Wir behaupten, daß \(A\) mit \(B\) konfinal ist, d. h. daß kein Element von \(A\) auf alle Elemente von \(B\) folgt. Gäbe es nämlich solche, so sei unter ihnen \(a_\eta\) das mit kleinstem Index. Für \(\xi<\eta\) ist dann stets \(a_\xi<a_\eta\), denn wäre \(a_\xi>a_\eta\) für irgend ein \(\xi\), so würde schon \(a_\xi\) auf alle Elemente von \(B\) folgen. Daraus ergibt sich aber der Widerspruch, daß \(a_\eta\) ein ausgezeichnetes Element ist, während es doch auf alle Elemente von \(B\) folgen, also nicht zu \(B\) gehören sollte. Hiermit ist der Satz I bewiesen.

Eine Ordnungszahl \(>0\), die mit einer kleineren konfinal ist, nennen wir \emph{singulär}; eine solche, die mit keiner kleineren konfinal ist, \emph{regulär}.

Jede endliche Zahl \(>0\), wie überhaupt jeder Typus einer Menge mit letztem Element, ist mit \(1\) konfinal, und \(1\) ist also die einzige \emph{endliche} reguläre Zahl.

\emph{Jede unendliche reguläre Ordnungszahl ist eine Anfangszahl.} Denn ist \(\alpha\) von der Mächtigkeit \(\aleph_\xi\) und \(>\omega_\xi\), so ist \(\alpha\) nach dem Satze I mit einer Zahl \(\beta\leqq\omega_\xi<\alpha\) konfinal, also singulär. Unter den Zahlen von \(Z(\aleph_\xi)\) kann also höchstens die Anfangszahl \(\omega_\xi\) regulär sein.

Daß umgekehrt nicht jede Anfangszahl regulär ist, haben wir an \(\omega_\omega\) gesehen, welche Zahl mit \(\omega\) konfinal, also singulär ist. Indessen gilt:

\NFolio{131}\emph{Jede Anfangszahl, deren Index keine Limeszahl ist, ist regulär.} Daß \(\omega_0=\omega\) mit keiner kleineren, also endlichen Zahl konfinal sein kann, ist ja evident, da \(W(\omega)\) kein letztes Element hat. Andererseits besagt der Satz \Go{de-K5-5}{§ 5}, II, daß \(W(\omega_{\alpha+1})\) mit keiner Teilmenge \(W\) von kleinerem Typus, also \(\omega_{\alpha+1}\) mit keiner kleineren Ordnungszahl konfinal ist: \(\omega_{\alpha+1}\) ist regulär.

Bezüglich der Anfangszahlen mit Limesindex ist daran zu erinnern, daß \(\omega_\alpha\) eine Normalfunktion ist (\Go{de-f-125}{S. 125}); für eine Limeszahl \(\alpha=\lim\xi\) ist also \(\omega_\alpha=\lim\omega_\xi\) und \(W(\omega_\alpha)\) mit der Menge \(\{\omega_0,\penalty300 \omega_1,\penalty300 \ldots,\penalty300 \omega_\xi,\penalty300 \ldots\}\) vom Typus \(\alpha\) konfinal. \emph{Jede Anfangszahl \(\omega_\alpha\) mit Limesindex ist mit ihrem Index \(\alpha\) konfinal.} Demnach ist sie singulär, falls \(\omega_\alpha>\alpha\), und könnte nur regulär sein, wenn \(\omega_\alpha=\alpha\), d. h. wenn \(\alpha\) eine \emph{kritische} Zahl für die Normalfunktion \(\omega_\alpha\) ist. Die erste dieser kritischen Zahlen ist nach \Go{de-K5-3}{§ 3} der Limes der Zahlen
\[\omega=\omega_0,\quad \omega'=\omega_\omega,\quad \omega''=\omega_{\omega'},\ldots,\]
da 0 keine kritische Zahl \((\omega_0>0)\) ist, und diese Zahl \(\varkappa=\omega_\varkappa\) ist, obwohl von einer unvorstellbar großen Mächtigkeit, doch noch singulär, da sie als Limes einer Folge mit \(\omega\) konfinal ist. Wenn es also reguläre Anfangszahlen mit Limesindex gibt (und es ist bisher nicht gelungen, in dieser Annahme einen Widerspruch zu entdecken), so ist die kleinste unter ihnen von einer so exorbitanten Größe, daß sie für die üblichen Zwecke der Mengenlehre kaum jemals in Betracht kommen wird.

Unter den Ordnungszahlen, mit denen eine geordnete Menge \(A\) konfinal ist\Fn{Vorläufig, vor dem Beweis des Wohlordnungssatzes, wäre noch die Möglichkeit zuzulassen, daß es solche Ordnungszahlen nicht gibt. Für jede Menge, die wohlgeordnet werden kann, ist die Existenz solcher Zahlen durch den Satz I gesichert.}, ist eine die kleinste; diese muß regulär sein, denn wäre sie mit einer kleineren Zahl konfinal, so wäre \(A\) auch mit dieser konfinal (\Go{de-K4-4}{Kap. IV, § 4}, I). \(A\) ist also mit einer regulären Zahl konfinal; falls ohne letztes Element, mit einer regulären Anfangszahl.

Andererseits kann \(A\) nicht zugleich mit zwei verschiedenen regulären Zahlen konfinal sein. Ist nämlich \(A\) zugleich mit der Anfangszahl \(\omega_\gamma\) und mit \(\beta<\omega_\gamma\) konfinal, so ist, wie wir sofort zeigen werden, \(\omega_\gamma\) mit \(\beta\) konfinal; dann kann \(A\) aber nicht zugleich mit einer regulären Anfangszahl \(\omega_\gamma\) und einer kleineren Zahl \(\beta\), also nicht zugleich mit zwei regulären Zahlen konfinal sein. Um die ausgesprochene Behauptung zu beweisen, nehmen wir an, daß \(A\) mit einer Teilmenge \(B\) vom Typus \(\beta\) und mit einer Teilmenge \(C\) \NFolio{132}vom Typus \(\omega_\gamma\) konfinal ist. Die Summe \(S=\gS(B,C)\) ist dann ebenfalls mit \(B\) und \(C\) konfinal; sie ist offenbar wohlgeordnet und von einem Typus \(\geqq\omega_\gamma\). Es ist aber leicht zu sehen, daß \(S\) wie \(C\) vom Typus \(\omega_\gamma\) ist. Sei \(S'\) der durch ein Element \(s\) bestimmte Abschnitt von \(S\) und
\[B'=\gD(B,S'),\quad C'=\gD(C,S'),\quad S'=\gS(B',C').\]
Da \(S\) mit \(B\) konfinal ist, so gibt es Elemente \(b\geqq s\); ist \(b\) das erste dieser Elemente, so ist \(B'\) der durch \(b\) bestimmte Abschnitt von \(B\). Also sind \(B'\) und \(C'\) Abschnitte von \(B\) und \(C\), ihre Typen kleiner als \(\beta\) und \(\omega_\gamma\) oder beide kleiner als \(\omega_\gamma\), ihre Mächtigkeiten \(<\aleph_\gamma\), die Summe ihrer Mächtigkeiten nach \Go{de-K5-5}{§ 5}, (4) also wieder \(<\aleph_\gamma\). Demnach hat auch jeder Abschnitt von \(S\) eine Mächtigkeit \(<\aleph_\gamma\) und der Typus von \(S\) kann nicht \(>\omega_\gamma\) sein, ist also \(=\omega_\gamma\). Da \(S\) mit \(B\) konfinal ist, so ist \(\omega_\gamma\) mit \(\beta\) konfinal, w. z. b. w.

Wir haben damit den Satz gewonnen:

II. \emph{Jede geordnete Menge} (die wohlgeordnet werden kann) \emph{ist mit einer und nur einer regulären Ordnungszahl konfinal; falls sie kein letztes Element hat, mit einer und nur einer regulären Anfangszahl.}

Dieser Satz ist für die Analysis geordneter Mengen von großer Tragweite. Speziell auf wohlgeordnete Mengen angewandt, ordnet er jeder von 0 verschiedenen Ordnungszahl \(\alpha\) diejenige reguläre Zahl \(\leqq\alpha\) zu, mit der \(\alpha\) konfinal ist. Ist \(\alpha\) mit 1 konfinal, so hat \(W(\alpha)\) ein letztes Element oder \(\alpha\) einen unmittelbaren Vorgänger \(\alpha-1\). Ist \(\alpha\) mit der regulären Anfangszahl \(\omega_\xi\) konfinal, so ist \(W(\alpha)\) mit einer Teilmenge vom Typus \(\omega_\xi\) konfinal; \(\alpha\) ist also der Limes einer Menge vom Typus \(\omega_\xi\) oder kürzer ein \(\omega_\xi\)-\emph{Limes}, eine \(\omega_\xi\)-\emph{Zahl}. Jede Zahl der Zahlenklasse \(Z(\aleph_\alpha)\) ist entweder mit 1 oder mit einer regulären Anfangszahl \(\leqq\omega_\alpha\) konfinal. So sind z. B. die Zahlen von \(Z(\aleph_0)\) entweder Zahlen mit unmittelbarem Vorgänger oder \(\omega\)-Zahlen, die Zahlen von \(Z(\aleph_1)\) entweder Zahlen mit unmittelbarem Vorgänger oder \(\omega\)-Zahlen oder \(\omega_1\)-Zahlen usw., womit die Bemerkungen über den Umfang der Zahlenklassen am Schlusse von \Go{de-K5-5}{§ 5} zu vergleichen sind. Den dortigen Sätzen I, II entsprechen hier, für beliebige reguläre Anfangszahlen, die folgenden:

III. \emph{Ist \(\omega_\alpha\) eine reguläre Anfangszahl und \(W\) eine Menge, vom Typus \(\beta<\omega_\alpha\), von Ordnungszahlen \(<\omega_\alpha\), so ist die nächstgrößere Zahl über \(W\) immer noch \(<\omega_\alpha\).}

Dies ist ja nur eine Umschreibung der Tatsache, daß \(W(\omega_\alpha)\) nicht mit \(W\), \(\omega_\alpha\) nicht mit \(\beta\) konfinal ist.

IV. \emph{Eine Summe von Ordnungszahlen \(<\omega_\alpha\) über ein} \NFolio{133}\emph{Argument \(<\omega_\alpha\) ist selbst noch \(<\omega_\alpha\), wenn \(\omega_\alpha\) eine reguläre Anfangszahl ist.}

Denn ist \(\beta<\omega_\alpha\) und jeder Zahl \(\eta<\beta\) eine Ordnungszahl \(\mu_\eta<\omega_\alpha\) zugeordnet (diese brauchen nicht die Rangordnung ihrer Indices zu haben, auch nicht paarweise verschieden zu sein), so ist die Menge \(W\) der verschiedenen \(\mu_\eta\), der Größe nach geordnet, von einem Typus \(\beta'\), der höchstens dieselbe Mächtigkeit \(\mathfrak{b}\) wie \(\beta\) hat, also \(\beta'<\omega_\alpha\). Die nächstgrößere Zahl \(\mu\) über \(W\) ist nach III immer noch \(<\omega_\alpha\) und hat eine Mächtigkeit \(\mathfrak{m}<\aleph_\alpha\). Danach ist \(\sum_\eta\mu_\eta\leqq\sum_\eta\mu=\mu\beta\); die Mächtigkeit \(\mathfrak{m}\mathfrak{b}\) dieses Produkts ist (von dem trivialen Fall der Endlichkeit beider Faktoren abgesehen) entweder \(\leqq\mathfrak{m}^2=\mathfrak{m}<\aleph_\alpha\) oder \(\leqq\mathfrak{b}^2=\mathfrak{b}<\aleph_\alpha\). Also ist \(\mu\beta<\omega_\alpha\) und erst recht \(\sum\mu_\eta<\omega_\alpha\).

Der Satz IV gilt aber auch \emph{nur} für reguläre Anfangszahlen, von einem trivialen Ausnahmefall abgesehen; d. h. wenn \(\alpha>2\) und jede Summe von Zahlen \(<\alpha\) über ein Argument \(<\alpha\) selber \(<\alpha\) ist, so ist \(\alpha\) eine reguläre Anfangszahl.\Fn{Für \(\alpha=2\) ist das Argument vom Typus 1 und die beiden möglichen Summen 0 und 1 sind tatsächlich \(<2\). Für \(\alpha=0\) oder 1 hat der Satz überhaupt keinen Sinn.} Hat nämlich \(\alpha\) einen unmittelbaren Vorgänger \(\alpha-1\), so ist eine der möglichen Summen
\[(\alpha-1)+(\alpha-1)>(\alpha-1)+1=\alpha.\]
Ist \(\alpha\) Limeszahl und mit \(\beta<\alpha\) konfinal, so ist \(W(\alpha)\) mit einer Teilmenge \(W\) vom Typus \(\beta\) konfinal, und die Summe aller Zahlen von \(W\) ist größer als jede Zahl von \(W\), also \(\geqq\lim W=\alpha\).

\UnitStart{K5-7}{2}{§ 7. Der Wohlordnungssatz}{0}
\SecTitle{§ 7. Der Wohlordnungssatz.}
\textbf{Jede Menge kann wohlgeordnet werden.}

G. \Name{Cantor} hat diesen Satz als „Denkgesetz“ ausgesprochen, aber erst E. \Name{Zermelo} hat zwei strenge Beweise gegeben.

Man pflegte sich früher den Satz etwa so plausibel zu machen. Aus der unendlichen Menge \(A\) greife man willkürlich ein Element heraus, das man mit \(a_0\) bezeichne, dann aus \(A-\{a_0\}\) ein Element \(a_1\), aus \(A-\{a_0,a_1\}\) ein weiteres Element \(a_2\) usf. Dies ist für jede endliche Zahl möglich. Wenn die Menge \(\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) noch nicht die ganze Menge \(A\) ist, so läßt sich aus \(A-\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) ein weiteres Element \(a_\omega\) auswählen, wenn damit \(A\) noch nicht erschöpft ist, ein Element \(a_{\omega+1}\) usw. Dies Verfahren muß einmal ein Ende nehmen, denn über der Menge \(W\) der Ordnungszahlen, denen man Elemente von \(A\) zuordnen kann, gibt es größere Zahlen, und diesen kann man also keine Elemente von \(A\) mehr zuordnen. Man kann nun \NFolio{134}leicht zeigen (s. u.), daß dann auch alle Elemente von \(A\) verbraucht sind, also \(A\) mit \(W\) äquivalent ist.

Wir können die meisten Bedenken, die gegen dieses Raisonnement vorgebracht worden sind, nicht teilen. Indessen bedarf die eben genannte Menge \(W\) jedenfalls einer vorsichtigeren Definition: da man von der Menge aller Ordnungszahlen nicht sprechen darf, so darf man auch nicht ohne weiteres voraussetzen, daß alle Ordnungszahlen, welche eine bestimmte Eigenschaft haben, eine Menge bilden. Ferner hat das Verfahren in der oben angegebenen Form einen unerwünschten Anschein von \emph{zeitlichem} Ablauf, von dem man natürlich abstrahieren muß; in praxi wäre es ja für das menschliche Denken unmöglich, das Element \(a_\omega\) erst dann auszuwählen, nachdem man schon unendlich viele Elemente \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\) ausgewählt und an diese Sukzession von Wahl- oder Denkakten, deren jeder eine Minimalzeit erfordert, unendlich lange Zeit verschwendet hätte. An solche praktischen, psychologischen Bedingungen darf man sich nicht klammern: das Element \(a_\omega\) ist im Sinne der transfiniten Induktion durch die Menge \(W_\omega=\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) der vorhergehenden Elemente bestimmt, als irgend ein Element von \(A-W_\omega\), und jeden einzelnen Bestimmungsakt wie deren Reihenfolge parallel der Reihenfolge der Ordnungszahlen hat man sich gänzlich zeitlos zu denken. Zur Unterstützung dieser zeitlosen Auffassung hat E. \Name{Zermelo} den glücklichen Gedanken gehabt, von vornherein aus \emph{jeder} von Null verschiedenen Teilmenge \(A'\) von \(A\) eins ihrer Elemente
\[a'=f(A')\]
auszuwählen, so daß man also, sozusagen, mit dieser Auswahl nicht wartet, ob und bis die Menge \(A'\) einmal an die Reihe kommt, sondern für jede Menge, ob sie daran kommt oder nicht, das aus ihr zu wählende Element prae limine bereit hat. Das System sukzessiver Wahlakte ist damit durch ein, in der Praxis des Denkens natürlich ebenso unausführbares System simultaner Wahlakte ersetzt.

Hiernach gestaltet sich der Beweis des Wohlordnungssatzes folgendermaßen. Jeder von Null verschiedenen Teilmenge \(A'\) von \(A\) wird ein zu ihr gehöriges Element \(a'=f(A')\) eindeutig zugeordnet; wir nennen dies das \emph{ausgezeichnete} Element von \(A'\). Auch die Menge \(A\) selbst hat ein ausgezeichnetes Element \(f(A)\).

Ferner sei \(Z\) die Menge aller Typen\Fn{Gegen diese Menge ist nichts einzuwenden; sie ist die Summe aller Zahlenklassen \(Z(\mathfrak{x})\) für \(\mathfrak{x}\leqq\mathfrak{a}\), wenn \(\mathfrak{a}\) die Mächtigkeit von \(A\) ist.} wohlordnungsfähiger Teilmengen von \(A\) und \(\zeta\) die kleinste nicht zu \(Z\) gehörige Zahl. Ist \(\eta\) eine Zahl von \(Z\) und \(\xi<\eta\), so ist offenbar auch \(\xi\) eine Zahl von \(Z\); \NFolio{135}umgekehrt ist also jede Zahl \(>\zeta\) ebenfalls nicht zu \(Z\) gehörig, während jede Zahl \(<\zeta\) nach Definition zu \(Z\) gehört. Demgemäß ist \(Z=W(\zeta)\). Da die Menge \(A\) selbstverständlich \(\supset 0\) angenommen wird, also Teilmengen vom Typus 1 hat, so ist \(\zeta\geqq 2\) (für unendliches \(A\) ist leicht einzusehen, daß \(\zeta\) Limeszahl ist).

Wir ordnen nun allen Elementen \(\alpha\) von \(Z\) oder einem Teil davon Elemente \(a_\alpha\) von \(A\) in folgender, durch transfinite Induktion bestimmter Weise zu:

Der Zahl 0 entspreche das Element \(a_0=f(A)\).

Ist \(\alpha>0\), ist jeder Zahl \(\xi<\alpha\) ein Element \(a_\xi\) zugeordnet und ist die Menge \(W_\alpha\) dieser Elemente nicht mit \(A\) identisch, so sei
\[a_\alpha=f(A-W_\alpha)=f(A_\alpha),\]
wobei \(A=W_\alpha+A_\alpha\) gesetzt ist. Ist hingegen \(W_\alpha=A\) oder ist einer Zahl \(\xi\) kein Element von \(A\) zugeordnet, so werde auch der Zahl \(\alpha\) kein Element von \(A\) zugeordnet.\Fn{Wenn man will, kann man ein von allen Elementen von \(A\) verschiedenes Element \(b\) hinzunehmen und in dem Falle, daß der Zahl \(\alpha\) kein Element von \(A\) entspricht, \(a_\alpha=b\) setzen, womit die Funktion \(a_\alpha\) für alle Zahlen \(\alpha\) von \(Z\) definiert ist.}

Hiermit ist für jede Zahl \(\alpha\) von \(Z\) entschieden, ob ihr ein Element von \(A\) entspricht oder nicht, und im ersten Falle ist dieses Element \(a_\alpha\) eindeutig bestimmt. Aus unseren Vorschriften geht ferner hervor, daß, wenn der Zahl \(\alpha\) ein Element \(a_\alpha\) entspricht, auch jeder kleineren Zahl \(\xi\) ein Element \(a_\xi\) entspricht und daß \(a_\alpha\neq a_\xi\) ist, da ja \(a_\xi\) zu \(W_\alpha\) und \(a_\alpha\) zum Komplement \(A-W_\alpha\) gehört.

Sei jetzt \(W\) die Menge derjenigen Zahlen von \(Z\), denen Elemente von \(A\) entsprechen, und \(\alpha\) die kleinste nicht zu \(W\) gehörige Zahl. Es ist also \(W\subseteqq Z\) und \(\alpha\leqq\zeta\). Jede Zahl \(>\alpha\) gehört dann ebenfalls nicht zu \(W\), woraus analog wie bei \(Z\) hervorgeht, daß \(W=W(\alpha)\). Jeder Zahl \(\xi<\alpha\) entspricht ein Element \(a_\xi\) und für \(\xi<\eta<\alpha\) ist \(a_\xi\neq a_\eta\). Gibt man den Elementen \(a_\xi\) die Ordnung ihrer Indices, so wird \(W_\alpha=\{a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_\xi,\penalty300 \ldots\}\) eine wohlgeordnete Teilmenge von \(A\) vom Typus \(\alpha\); da wir angenommen hatten, daß \(\zeta\) nicht mehr Typus einer wohlgeordneten Teilmenge von \(A\) ist, so muß \(\alpha<\zeta\) sein. Ferner ist dann \(W_\alpha=A\), denn für \(W_\alpha\subset A\) würde auch noch der Zahl \(\alpha\) das Element \(a_\alpha=f(A-W_\alpha)\) zuzuordnen sein. Hierdurch ist also \(A\) als wohlgeordnete Menge vom Typus \(\alpha\) dargestellt, w. z. b. w.

Der erste Beweis von \Name{Zermelo} verläuft in der Hauptsache ähnlich wie der soeben vorgetragene, vermeidet indessen die anfängliche Einführung der Menge \(Z\) und die Definition von \(a_\alpha\) durch \NFolio{136}transfinite Induktion. Hier wird so geschlossen: es gibt jedenfalls wohlgeordnete Teilmengen von \(A\)
\[W_\alpha=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad (\xi<\alpha)\]
von der Art, daß \(a_\xi=f(A-W_\xi)\), insbesondere \(a_0=f(A)\); die Summe aller dieser \(W_\alpha\) ist wieder eine solche Menge und mit \(A\) identisch. Wir begnügen uns mit dieser Charakteristik, wollen uns aber nicht versagen, den zweiten \Name{Zermelo}schen Beweis hier zu reproduzieren, weil er den großen Vorzug hat, von der Theorie der Ordnungszahlen überhaupt nichts vorauszusetzen. Zum besseren Verständnis schicken wir voraus, daß er die Menge in einer ähnlichen Weise, wie sie \Go{de-K4-1}{Kap. IV, § 1} erwähnt wurde, durch Aufstellung des Systems ihrer \emph{Reste} oder Endstücke ordnet.

I. Aus jeder von 0 verschiedenen Teilmenge \(A\) von \(M\) wird ein Element \(a=f(A)\), das \emph{ausgezeichnete} Element von \(A\), gewählt. Die Menge
\[A'=A-\{f(A)\},\]
die nach Weglassung des ausgezeichneten Elements aus \(A\) übrig bleibt, nennen wir den \emph{Nachfolger} von \(A\).

II. Ein System \(\mathfrak{S}\) von Teilmengen von \(M\) heißt eine \emph{Kette}, wenn

1. \(M\) selbst zu \(\mathfrak{S}\) gehört,

2. der Nachfolger \(A'\) einer zu \(\mathfrak{S}\) gehörigen Menge \(A\) wieder zu \(\mathfrak{S}\) gehört,

3. der Durchschnitt beliebig vieler Mengen von \(\mathfrak{S}\) wieder zu \(\mathfrak{S}\) gehört.

Es gibt gewiß Ketten, z. B. ist das System aller Teilmengen von \(M\) eine solche.

Der Durchschnitt beliebig vieler Ketten ist offenbar selbst eine Kette. Der Durchschnitt aller Ketten heiße die \emph{kleinste Kette} \(\mathfrak{K}\). Wenn also von einem Teilsystem \(\mathfrak{K}'\subseteqq\mathfrak{K}\) sich herausstellt, daß es eine Kette ist, so muß \(\mathfrak{K}'=\mathfrak{K}\) sein.

III. Ein Element \(A\) von \(\mathfrak{K}\) heiße ein \emph{normales} Element, wenn es alle sonstigen Elemente \(B\) von \(\mathfrak{K}\) entweder als Teilmengen enthält oder als Teilmenge in ihnen enthalten ist, wenn also entweder \(A\supset B\) oder \(A\subset B\). Es gibt gewiß normale Elemente, z. B. \(M\). Unterscheiden wir in bezug auf ein normales Element \(A\) die übrigen Elemente von \(\mathfrak{K}\) als die Elemente \(U\supset A\) und \(V\subset A\).

IV. Der Nachfolger \(U'\) jedes Elements \(U\) ist \(\supseteqq A\).

Sonst müßte nämlich \(U'\subset A\) sein (da \(U'\) Element von \(\mathfrak{K}\), also \(\supeqsub A\) ist), und aus \(U\supset A\supset U'\) würde folgen, daß \(U-U'\) aus mindestens zwei Elementen bestünde, während diese Menge doch nur aus dem einen Element \(f(U)\) besteht.

\NFolio{137}V. Diejenigen Elemente von \(\mathfrak{K}\), die \(\supseteqq A\), und diejenigen, die \(\subseteqq A'\), bilden zusammen eine Kette \(\mathfrak{K}'\).

Die Behauptung setzt \(A\supset 0\) voraus. Unser System \(\mathfrak{K}'\) besteht aus den Elementen \(U\), aus \(A\) und aus denjenigen Elementen \(W\) unter den \(V\), die \(\subseteqq A'\). Es ist zu zeigen, daß \(\mathfrak{K}'\) eine Kette ist, also die Eigenschaften in II hat.

1. \(M\) ist \(\supseteqq A\), also ein \(U\) oder \(A\).

2. \(U'\) ist \(\supseteqq A\) nach IV, also ein \(U\) oder \(A\).

\(A'\) ist ein \(W\).

\(W'\subset W\subseteqq A'\) ist ein \(W\).

3. Der Durchschnitt beliebig vieler Elemente von \(\mathfrak{K}'\) ist, sobald unter ihnen ein \(W\) vorkommt, selbst ein \(W\), sonst ein \(U\) oder \(A\).

Damit ist die Behauptung bewiesen. Da nun \(\mathfrak{K}'\subseteqq\mathfrak{K}\), so ist \(\mathfrak{K}'=\mathfrak{K}\), d. h.

VI. Ist \(A\) ein normales Element \(\supset 0\), so sind alle Elemente von \(\mathfrak{K}\) entweder \(\supseteqq A\) oder \(\subseteqq A'\), also \(\supeqsub A'\). Der Nachfolger eines normalen Elements ist wieder normal.

VII. Der Durchschnitt beliebig vieler normaler Elemente ist wieder normal.

Es sei \(D=\gD(A_1,A_2,\ldots)=\gD_i A_i\) der Durchschnitt einer beliebigen Menge von normalen Elementen, \(B\) ein beliebiges Element von \(\mathfrak{K}\). Für jedes \(i\) ist \(B\supeqsub A_i\). Entweder ist, für mindestens ein \(i\), \(B\supseteqq A_i\), dann ist auch \(B\supseteqq D\). Oder es ist, für jedes \(i\), \(B\subset A_i\), dann ist auch \(B\subseteqq D\). Also ist \(D\) normal.

Aus VI, VII und der Tatsache, daß \(M\) normal ist, folgt, daß alle normalen Elemente von \(\mathfrak{K}\) wieder eine Kette \(\mathfrak{K}'\subseteqq\mathfrak{K}\) bilden; abermals ist also \(\mathfrak{K}'=\mathfrak{K}\), mit anderen Worten:

VIII. Alle Elemente von \(\mathfrak{K}\) sind normal; für zwei Elemente \(A,B\) von \(\mathfrak{K}\) ist also stets eine der Relationen \(A\subeqsup B\) erfüllt.

Hierdurch wird \(\mathfrak{K}\) geordnet; wir wollen von zwei verschiedenen Elementen dasjenige als das spätere definieren, das als Teilmenge im andern enthalten ist, also \(A\lessgtr B\) für \(A\supsub B\). Die umfassendste Menge \(M\) ist also das erste Element von \(\mathfrak{K}\).

IX. Diese Ordnung ist eine Wohlordnung. Wir haben zu beweisen, daß jedes Endstück von \(\mathfrak{K}\), wenn es überhaupt Elemente hat, ein erstes Element hat. Sei \(\mathfrak{K}=\mathfrak{U}+\mathfrak{V}\); \(U\) und \(V\) bezeichnen Elemente von \(\mathfrak{U}\) und \(\mathfrak{V}\), und es sei \(U<V\), also \(U\supset V\). Nach Annahme gibt es wirklich Elemente \(V\) und ebenso können wir die Existenz von Elementen \(U\) voraussetzen, da sonst \(M\) das erste Element von \(\mathfrak{V}=\mathfrak{K}\) wäre. Es sei \(D\) der Durchschnitt aller \(U\), also \(D\supseteqq V\) für jedes \(V\). Ist \(D\) selbst ein \(V\), so ist es das erste \(V\). Ist \(D\) ein \(U\), also noch \(D\supset V\), so ist \(D\) das letzte \(U\). Dann ist der \NFolio{138}Nachfolger \(D'\) ein \(V\), und zwar das erste, denn gäbe es ein früheres \(V\supset D'\), so würde aus \(D\supset V\supset D'\) folgen, daß \(D-D'\) aus mindestens zwei Elementen bestünde, während diese Menge ja nur das eine Element \(f(D)\) hat. Also hat \(\mathfrak{V}\) ein erstes Element (\(D\) oder \(D'\)).

X. Es besteht eine umkehrbar eindeutige Beziehung zwischen den Elementen von \(M\) und den von 0 verschiedenen Elementen von \(\mathfrak{K}\), so daß durch die Wohlordnung von \(\mathfrak{K}\) auch \(M\) wohlgeordnet wird.

Jedes Element \(A\supset 0\) von \(\mathfrak{K}\) bestimmt sein ausgezeichnetes Element \(a=f(A)\). Für \(A\neq B\) ist \(a\neq b\), denn ist etwa \(A\supset B\), so ist \(B\subseteqq A'\) und \(b\) gehört zu \(A'\), \(a\) hingegen nicht. Einem Element \(a\) von \(M\) kann also höchstens ein Element \(A\) von \(\mathfrak{K}\) derart entsprechen, daß \(a=f(A)\). Umgekehrt aber entspricht jedem \(a\) wirklich ein solches \(A\). Ist nämlich \(A=F(a)\) der Durchschnitt aller Mengen von \(\mathfrak{K}\), die das Element \(a\) enthalten (zu denen z. B. \(M\) gehört), so muß \(a=f(A)\) sein, da sonst \(A'\subset A\) wäre und doch noch \(a\) enthalten würde. Die Relationen \(a=f(A)\), \(A=F(a)\) ordnen also jedem \(a\) umkehrbar eindeutig ein Element \(A\supset 0\) von \(\mathfrak{K}\) zu.

Definieren wir also \(a<b\) für \(A\supset B\) \(\left(A=F(a),B=F(b)\right)\), so wird hierdurch die Menge \(M\) wohlgeordnet. Für \(a<b\) ist \(b\) Element von \(B\), also auch von \(A\). Ist umgekehrt \(a\neq b\) und \(b\) Element von \(A\), so ist \(A\supset B\) (denn für \(A\subset B\) wäre \(A\subseteqq B'\), \(b\) nicht Element von \(A\)) und \(a<b\). Die Menge \(A=F(a)\) stellt sich also, nach geschehener Wohlordnung von \(M\), als Menge der Elemente \(\geqq a\) heraus, d. h. als der zu \(a\) gehörige Rest, und umgekehrt ihr ausgezeichnetes Element \(a=f(A)\) als das erste Element von \(A\).

Um Mißverständnisse zu vermeiden, ist darauf aufmerksam zu machen, daß für eine beliebige, nicht zu \(\mathfrak{K}\) gehörige Teilmenge \(A\) von \(M\) ihr ausgezeichnetes Element \(a=f(A)\) nach der Wohlordnung nicht das erste Element von \(A\) zu sein braucht.

Mit dem Wohlordnungssatze ist nun endlich die erwünschte Einfachheit im Aufbau der Mengenlehre erreicht. Alle unendlichen Mächtigkeiten sind jetzt als Alefs und alle Mächtigkeiten als paarweise vergleichbar erkannt; \(\aleph_{\alpha+1}\) ist \emph{die} (nicht mehr bloß: eine) auf \(\aleph_\alpha\) nächstfolgende Mächtigkeit, z. B. \(\aleph_1\) die zweite unendliche Mächtigkeit. Die wirkliche Ausführung einer Wohlordnung mit Hilfe eines wirklich angegebenen Systems ausgezeichneter Elemente \(a=f(A)\) entzieht sich allerdings noch vollständig unserer Fähigkeit; man überlege sich z. B. im einfachsten Fall, dem der Wohlordnung des Kontinuums (der Menge der reellen Zahlen), durch welches allgemeine Gesetz man aus \emph{jeder} Menge reeller Zahlen ein Element herausgreifen solle. Infolgedessen darf man sich nicht wundern, daß wir von dem Ziel, das Kontinuum wirklich wohlzuordnen und \NFolio{139}seiner Mächtigkeit ihren richtigen Platz unter den Alefs anzuweisen, anscheinend noch sehr weit entfernt sind (vgl. \Go{de-K10-4}{Kap. X, § 4}).

Ein Beispiel, das wir dem Leser zur Übung vorschlagen: aus jeder Menge natürlicher Zahlen werde als ausgezeichnetes Element die Zahl gewählt, die die wenigsten Primfaktoren hat und unter denen mit gleicher Anzahl der Primfaktoren die kleinste ist. Die Menge der natürlichen Zahlen wird hierdurch nach dem Typus \(\omega^2\) wohlgeordnet.

\UnitStart{K6}{1}{Kap. VI. Beziehungen zwischen geordneten und wohlgeordneten Mengen}{1}
\ChapNo{Sechstes Kapitel.}
\ChapTitle{Beziehungen zwischen geordneten und wohlgeordneten Mengen.}
\UnitStart{K6-1}{2}{§ 1. Teilweise geordnete Mengen}{2}
\SecTitle{§ 1. Teilweise geordnete Mengen.}
Nehmen wir an, zwischen je zwei verschiedenen Elementen \(a,b\) einer Menge \(A\) bestehe jetzt nicht mehr, wie bei geordneten Mengen, eine und nur eine von zwei Beziehungen \((a<b,a>b)\), sondern eine und nur eine von \emph{drei} Beziehungen
\[a<b,\quad a>b,\quad a\parallel b,\]
die wir lesen wollen: \(a\) vor \(b\), \(a\) nach \(b\), \(a\) unvergleichbar mit \(b\). Von den beiden ersten setzen wir dieselben Eigenschaften wie im Falle geordneter Mengen voraus, was für die dritte Beziehung notwendig ihre Symmetrie zur Folge hat, d. h.
\[\begin{aligned}&\text{aus }a<b,\quad a>b,\quad a\parallel b\text{ folgt resp. }b>a,\quad b<a,\quad b\parallel a;\\&\text{aus }a<b,\quad b<c\text{ folgt }a<c\text{ (transitives Gesetz).}\end{aligned}\]

Eine solche Menge heiße eine \emph{teilweise geordnete} Menge; die geordneten Mengen sind Spezialfälle der teilweise geordneten, nämlich wenn Paare unvergleichbarer Elemente nicht existieren (wozu auch der Fall zu rechnen ist, daß die Menge nur ein Element hat). Wir können auch die partielle Ordnung durch \emph{Paarmengen} definieren, indem wir die Menge aller geordneten Paare \(p=(a,b)\) von verschiedenen Elementen in drei Bestandteile \(P,P^*,Q\) spalten mit den Vorschriften:

Von zwei inversen Paaren \((a,b)\) und \((b,a)\) gehört \emph{entweder} das eine zu \(P\) und das andere zu \(P^*\), \emph{oder} beide gehören zu \(Q\); gehören die Paare \((a,b)\) und \((b,c)\) zu \(P\), so gehört auch \((a,c)\) zu \(P\). Bezeichnet man dann die Zugehörigkeit eines Paares \((a,b)\) zu \NFolio{140}\(P,P^*,Q\) resp. durch \(a<b\), \(a>b\), \(a\parallel b\), so sind die obigen Bedingungen erfüllt.

Eine teilweise geordnete Menge \(A\) hat (vollständig) \emph{geordnete Teilmengen}, z. B. mindestens die aus einem Element bestehenden. Eine geordnete Teilmenge, die in keiner andern geordneten Teilmenge als echte Teilmenge enthalten ist, also nicht durch Hinzunahme anderer Elemente zu einer geordneten Teilmenge erweitert werden kann, nennen wir eine \emph{größte geordnete Teilmenge}. Die Existenz solcher werden wir zu beweisen haben.

Jede nicht verschwindende Teilmenge \(B\) von \(A\) bestimmt auch hier die Menge \(A^B\) der Elemente \(<B\) (die allen Elementen von \(B\) vorangehen) und die Menge \(A_B\) der Elemente \(>B\). Ist \(A^B=0\) resp. \(A_B=0\), so nennen wir wieder \(A\) mit \(B\) koinitial resp. konfinal, wobei allerdings von den Sätzen I, II in \Go{de-K4-4}{Kap. IV, § 4} nur der zweite unbeschränkte Gültigkeit behält; der erste läßt sich so modifizieren:

I. \emph{Ist \(B\) eine geordnete Teilmenge von \(A\) und \(A\) mit \(B\), \(B\) mit \(C\) koinitial, so ist auch \(A\) mit \(C\) koinitial.}

Denn zu jedem Element \(b\) gibt es ein Element \(c\leqq b\) (wäre \(B\) nicht geordnet, so würden wir nur schließen dürfen, daß es ein \(c\) gibt, das \(=b\) oder \(<b\) oder \(\parallel b\) ist); wäre also \(a<c\) für jedes \(c\), so wäre auch \(a<b\) für jedes \(b\).

Ist \(B\) eine größte geordnete Teilmenge von \(A\), so ist \(A\) mit \(B\) sowohl koinitial als konfinal.

Um nun die Existenz größter geordneter Teilmengen von \(A\) zu beweisen, nehmen wir den Wohlordnungssatz zu Hilfe, dessen Verfahren wir hier folgendermaßen spezialisieren (\Go{de-K5-7}{Kap. V, § 7}): als ausgezeichnetes Element \(a'=f(A')\) einer von Null verschiedenen Teilmenge \(A'\) von \(A\) wählen wir, \emph{wenn möglich}, ein solches, das mit allen Elementen von \(B'=A-A'\) \emph{vergleichbar} ist (\(a'\lessgtr b'\) in der zugrunde liegenden partiellen Ordnung von \(A\)); ist kein solches Element \(a'\) vorhanden, so wählen wir irgend ein anderes. Durch diese Wahl der ausgezeichneten Elemente wird eine Wohlordnung
\[A=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\]
bestimmt, bei der
\[\begin{aligned}a_0&=f(A),\\a_\alpha&=f(A_\alpha)=f(A-B_\alpha),\\B_\alpha&=\{a_0,\ldots,a_\xi,\ldots\}\quad (\xi<\alpha).\end{aligned}\]
Wenn nun \(A\) nicht selber eine vollständig geordnete Menge ist, so muß es ein erstes Element \(a_\alpha\) geben, das nicht mit allen früheren vergleichbar ist (\(a_\alpha\parallel a_\xi\) für mindestens ein \(\xi<\alpha\)). Dagegen ist, für \(\xi<\eta<\alpha\), \(a_\eta\) mit \(a_\xi\) vergleichbar, die Menge \(B_\alpha\) also eine geordnete \NFolio{141}Teilmenge von \(A\) und zwar eine größte geordnete Teilmenge, denn wäre \(B_\alpha\) erweiterungsfähig, gäbe es also in \(A_\alpha=A-B_\alpha\) Elemente, die mit allen Elementen von \(B_\alpha\) vergleichbar sind, so wäre nach unserer Vorschrift \(a_\alpha\) ein solches Element.

Wir haben damit für eine teilweise geordnete Menge \(A\) die Existenz größter geordneter Teilmengen \(B\) bewiesen; natürlich kann es deren verschiedene geben.\Fn{Wenn die Vergleichbarkeit transitiv ist, d. h. zwei mit einem dritten vergleichbare Elemente auch untereinander vergleichbar sind, so zerfällt \(A\) in paarweise fremde Summanden, deren jeder eine größte geordnete Teilmenge ist.} Es ist ferner evident, daß es zu einer gegebenen geordneten Teilmenge \(C\) von \(A\) auch mindestens eine größte geordnete Teilmenge \(B\) von \(A\) gibt, die ihrerseits \(C\) als Teilmenge enthält: um zu einer solchen zu gelangen, gebe man bezüglich der ausgezeichneten Elemente außer der obigen noch die weitere Vorschrift, daß sie, wenn möglich, der Menge \(C\) angehören sollen.

Ist \(B\) eine größte geordnete Teilmenge von \(A\) und \(B\) mit \(C\) konfinal, so ist auch \(A\) mit \(C\) konfinal (Satz I). Wir wissen aus \Go{de-K5-6}{Kap. V, § 6}, II, daß \(B\) mit gewissen Ordnungszahlen, darunter mit einer regulären Zahl, konfinal ist; auch eine teilweise geordnete Menge ist also mit Ordnungszahlen, insbesondere mit regulären Zahlen konfinal, sie kann aber, im Gegensatz zu einer vollständig geordneten Menge, mit verschiedenen regulären Zahlen konfinal sein.\Fn{Ist z. B. \(A=B+C\), \(B\) eine geordnete Menge vom Typus \(\omega\), \(C\) eine geordnete Menge vom Typus \(\omega_1\), und läßt man diesen Mengen in \(A\) ihre Ordnung, während man jedes Element \(b\) mit jedem Element \(c\) unvergleichbar annimmt, so ist \(A\) sowohl mit \(B\) als mit \(C\), daher sowohl mit \(\omega\) als auch mit \(\omega_1\) konfinal.}

Um eine Anwendung dieser Betrachtungen zu geben, der später noch andere folgen sollen, nehmen wir eine \emph{geordnete} Menge \(M\) von mindestens zwei Elementen und deren Elementpaare \(p=(a,b)\) für \(a<b\). Die Menge \(P\) dieser Paare ordnen wir teilweise, indem wir folgende Vorschrift geben: es sei \(p<p'\), wenn
\[a<a'<b'<b,\]
also wenn \(a'\) und \(b'\) zwischen \(a\) und \(b\) liegen; \(p>p'\), wenn \(p'<p\); in jedem andern Falle \(p\parallel p'\) (falls \(p,p'\) verschieden sind, d. h. nicht gleichzeitig \(a=a'\), \(b=b'\) ist). Ist \(Q\) eine geordnete Teilmenge von \(P\), vom Typus \(\alpha\), so sieht man unmittelbar, daß die linken Elemente \(a\) der Paare \(p=(a,b)\) der Menge \(Q\) eine Teilmenge \(A\) von \(M\) vom Typus \(\alpha\), die rechten Elemente \(b\) eine Teilmenge \(B\) vom inversen Typus \(\alpha^*\) bilden, während zugleich \(A<B\), jedes Element von \(A\) jedem Element von \(B\) vorangeht. Ist speziell \(P\) mit \(Q\) konfinal, so \NFolio{142}heißt das so viel, wie daß es zwischen allen Elementen \(a\) und allen Elementen \(b\) \emph{höchstens} ein Element von \(M\) gibt; denn aus zwei solchen ließe sich ein Paar bilden, das auf alle Paare von \(Q\) folgt. Dabei kann man, wie oben gezeigt, \(Q\) als wohlgeordnet und insbesondere \(\alpha\) als reguläre Zahl annehmen, also \(\alpha=1\) oder \(\alpha=\omega_\xi\), wo \(\omega_\xi\) eine reguläre Anfangszahl \(\leqq\omega_\mu\) und \(\aleph_\mu\) die Mächtigkeit von \(M\) (also, wegen \(\aleph_\mu^2=\aleph_\mu\), auch von \(P\)) ist. Für \(\alpha=1\) existiert also ein Paar von Elementen in \(M\), zwischen denen ein oder kein weiteres Element liegt, d. h. es existieren benachbarte Elemente. Für \(\alpha=\omega_\xi\) sind die Mengen \(A<B\), von den Typen \(\omega_\xi\) und \(\omega_\xi^*\), \emph{entweder} benachbart und bestimmen also eine Lücke, die wir konform mit einem späteren Sprachgebrauch (\Go{de-K6-2}{§ 2}) eine \(\omega_\xi\omega_\xi^*\)-Lücke nennen und als eine \emph{symmetrische Lücke} bezeichnen, zum Unterschied von \(\omega_\xi\omega_\eta^*\)-Lücken mit \(\omega_\xi\neq\omega_\eta\). \emph{Oder} zwischen \(A\) und \(B\) liegt ein einziges Element
\[c=\limsup A=\liminf B,\]
das analog ein \(\omega_\xi\omega_\xi^*\)-Limes oder \(\omega_\xi\omega_\xi^*\)-Element oder ein \emph{symmetrischer Limes} zu nennen ist. Da \(P\) mit verschiedenen regulären Zahlen konfinal sein kann, so können bei derselben Menge \(M\) verschiedene dieser Fälle gleichzeitig auftreten. Jedenfalls gilt, wenn wir die endlichen Mengen beiseite lassen, der Satz:

II. \emph{In jeder geordneten Menge von der Mächtigkeit \(\aleph_\alpha\) gibt es benachbarte Elemente oder symmetrische Lücken (\(\omega_\xi\omega_\xi^*\)-Lücken) oder symmetrische Limites (\(\omega_\xi\omega_\xi^*\)-Elemente), wo \(\omega_\xi\) eine reguläre Anfangszahl \(\leqq\omega_\alpha\) ist.}

In einer dichten Menge gibt es symmetrische Lücken oder Limites, in einer stetigen symmetrische Limites. Z. B. ist in der Menge der reellen Zahlen, in natürlicher Ordnung, jedes Element \(\omega\omega^*\)-Element; in der Menge der rationalen Zahlen gibt es, außer den \(\omega\omega^*\)-Elementen, auch \(\omega\omega^*\)-Lücken. In einer wohlgeordneten Menge gibt es keine Teilmengen vom Typus \(\omega_\xi^*\), also von den oben genannten drei Dingen nur benachbarte Elemente.

\UnitStart{K6-2}{2}{§ 2. Element- und Lückencharaktere}{0}
\SecTitle{§ 2. Element- und Lückencharaktere.}
Nach \Go{de-K5-6}{Kap. V, § 6} ist jede geordnete Menge \(M\) mit einer und nur einer regulären Zahl \(\varrho\) konfinal; \(\varrho\) ist entweder 1 (wenn die Menge ein letztes Element hat) oder eine reguläre Anfangszahl \(\omega_\xi\). Die invers geordnete Menge \(M^*\) ist ebenfalls mit einer und nur einer regulären Zahl \(\sigma\) (\(\sigma=1\) oder \(\sigma=\omega_\eta\)) konfinal, d. h. \(M\) selbst ist mit dem inversen Typus \(\sigma^*\) koinitial. Die beiden regulären Zahlen \(\varrho,\sigma\) sind durch \(M\) eindeutig bestimmt.

\NFolio{143}Diese Bemerkung kann zu speziellerer Analyse geordneter Mengen nutzbar gemacht werden. Zerlegen wir die geordnete Menge \(A\) irgendwie in zwei von 0 verschiedene Stücke
\[A=P+Q,\]
so ist \(P\) mit einer regulären Zahl \(\varrho\) konfinal, \(Q\) mit dem inversen Typus \(\sigma^*\) einer regulären Zahl \(\sigma\) koinitial; wir nennen dann das Typenpaar \((\varrho,\sigma^*)\) den \emph{Charakter} dieser Zerlegung \(A=P+Q\). Z. B. hat die Zerlegung der natürlich geordneten Menge der reellen Zahlen
\[P=\text{ Menge der Zahlen }\leqq 0,\quad Q=\text{ Menge der Zahlen }>0\]
den Charakter \((1,\omega^*)\), da \(P\) ein letztes Element hat und \(Q\) mit \(\omega^*\) (z. B. mit der Menge der reellen Zahlen \(1>\frac{1}{2}>\frac{1}{3}>\ldots\)) koinitial ist. Die Zerlegung
\[P=\text{ Menge der Zahlen }<0,\quad Q=\text{ Menge der Zahlen }\geqq 0\]
hat den Charakter \((\omega,1)\).

Hat die Zerlegung \(P+Q\) den Charakter \((\varrho,\sigma^*)\), so ist \(P\) mit einer Menge \(P'\) vom Typus \(\varrho\) konfinal, \(Q\) mit einer Menge \(Q'\) vom Typus \(\sigma^*\) koinitial; die Mengen \(P'<Q'\) sind dann benachbart.

Sind umgekehrt \(P'<Q'\) benachbarte Teilmengen, so bestimmen sie nach \Go{de-K4-4}{Kap. IV, § 4} eine Zerlegung \(A=P+Q\), worin \(P\) mit \(P'\) konfinal, \(Q\) mit \(Q'\) koinitial ist. Hat diese Zerlegung den Charakter \((\varrho,\sigma^*)\), so ist auch \(P'\) mit \(\varrho\) konfinal, \(Q'\) mit \(\sigma^*\) koinitial.

Ein \emph{Sprung} ist vom Charakter \((1,1)\), ein \emph{Schnitt} vom Charakter \((\omega_\xi,1)\) oder \((1,\omega_\eta^*)\), eine \emph{Lücke} vom Charakter \((\omega_\xi,\omega_\eta^*)\).

In analoger Weise können wir den \emph{Elementen} der Menge \(A\) Charaktere beilegen. Ist \(a\) ein Element von \(A\), aber weder das erste noch das letzte, so betrachten wir die Zerlegung
\[A=P+\{a\}+Q,\]
wobei \(P\) die durch \(a\) bestimmte Anfangsstrecke, \(Q\) die Endstrecke und beide Mengen von Null verschieden sind. Ist dann \(P\) mit \(\varrho\) konfinal, \(Q\) mit \(\sigma^*\) koinitial (\(\varrho,\sigma\) reguläre Zahlen), so sagen wir, das Element \(a\) sei vom \emph{Charakter} \((\varrho,\sigma^*)\).

Ein Element mit unmittelbarem Vorgänger und Nachfolger ist vom Charakter \((1,1)\). Ein Element, das nur oberer Limes ist, ist vom Charakter \((\omega_\xi,1)\), ein Element, das nur unterer Limes ist, vom Charakter \((1,\omega_\eta^*)\). Ein Element, das beides ist, ist vom Charakter \((\omega_\xi,\omega_\eta^*)\).

Analog wie oben können wir an Stelle von \(P,Q\) die Mengen \(P',Q'\) setzen, wenn \(P\) mit \(P'\) konfinal, \(Q\) mit \(Q'\) koinitial ist.

Die Ausdrücke \(\varrho\sigma^*\)-Zerlegung, \(\varrho\sigma^*\)-Element, \(\omega_\xi\omega_\eta^*\)-Lücke, \(\omega_\xi\omega_\eta^*\)-Limes sind wohl unmittelbar verständlich.

\NFolio{144}Für \(\varrho=\sigma\) sprechen wir von \emph{symmetrischen} Zerlegungen, Elementen usw. Eine symmetrische Zerlegung ist entweder ein Sprung oder eine symmetrische Lücke vom Charakter \((\omega_\xi,\omega_\xi^*)\), ein symmetrisches Element hat entweder zwei Nachbarn oder ist ein symmetrischer Limes vom Charakter \((\omega_\xi,\omega_\xi^*)\).

Ist die Anfangsstrecke \(P\) von \(a\) mit \(\omega_\xi\) konfinal, gleichviel wie sich \(Q\) verhält (das auch 0 sein kann\Fn{Wollten wir bei den Charakteren auch die bisher ausgeschlossenen Fälle \(P=0\), \(Q=0\) berücksichtigen, so wäre dann \(\varrho=0\), \(\sigma=0\) zu setzen; wir sehen lieber davon ab, erteilen also dem etwaigen Anfangs- oder Endelement der Menge keinen Charakter.}), so nennen wir, wie früher, \(a\) einen \(\omega_\xi\)-Limes oder ein \(\omega_\xi\)-Element; ist \(Q\) mit \(\omega_\eta^*\) koinitial, einen \(\omega_\eta^*\)-Limes oder ein \(\omega_\eta^*\)-Element.

Sei \(A\) eine \emph{offene dichte} Menge. Jedes Element hat dann einen Charakter \((\omega_\xi,\omega_\eta^*)\), und unter den Zerlegungen ziehen wir nur die Lücken in Betracht. Wir haben dann also nur Charaktere aus regulären Anfangszahlen gebildet zu berücksichtigen und schreiben dafür etwas bequemer
\[c_{\xi\eta}=(\omega_\xi,\omega_\eta^*).\]
Die Menge der Elementcharaktere nennen wir \(U\), die Menge der Lückencharaktere (die im Fall einer stetigen Menge Null ist) \(V\); das Mengenpaar \((U,V)\) bezeichnen wir als \emph{Spezies} und die Summe beider Mengen
\[W=\gS(U,V)\]
als \emph{Geschlecht} der Menge \(A\). Hiermit ist also eine Einteilung der offenen dichten Mengen nach dem Geschlecht und eine weitere Unterteilung nach der Spezies gegeben.

Für die Menge der reellen Zahlen z. B. ist, da jedes Element vom Charakter \((\omega,\omega^*)=c_{00}\) ist und Lücken nicht existieren,
\[U=\{c_{00}\},\quad V=0,\quad W=\{c_{00}\}.\]
Für die Menge der rationalen Zahlen ist
\[U=\{c_{00}\},\quad V=\{c_{00}\},\quad W=\{c_{00}\};\]
beide Mengen haben also dasselbe Geschlecht, aber verschiedene Spezies. Die Menge der irrationalen Zahlen hat dieselbe Spezies wie die der rationalen Zahlen.

Wir stellen noch einige Typen mit den zugehörigen Mengen \(U,V,W\) zusammen (\(\eta\) Typus der Menge der rationalen Zahlen), indem wir die Verifikation dem Leser überlassen:
\[\begin{array}{rlll}\eta(\omega_1+\omega_1^*):&U=\{c_{00}\},&V=\{c_{00},c_{11}\},&W=\{c_{00},c_{11}\}.\\\eta\omega_1+1+\eta\omega_1^*:&U=\{c_{00},c_{11}\},&V=\{c_{00}\},&W=\{c_{00},c_{11}\}.\\\eta\omega_2:&U=\{c_{00}\},&V=\{c_{00},c_{10}\},&W=\{c_{00},c_{10}\}.\\\eta\omega_2+1+\eta\omega_2^*:&U=\{c_{00},c_{22}\},&V=\{c_{00},c_{01},c_{10}\},&W=\{c_{00},c_{01},c_{10},c_{22}\}.\end{array}\]

\NFolio{145}Die Charakterenmengen \(U,V,W\) sind nun nicht ganz beliebige Mengen, sondern müssen gewissen Bedingungen genügen. Z. B. kann \(W\) nicht etwa aus dem einen Element \(c_{11}\) bestehen. Es gäbe dann nämlich, je nachdem \(c_{11}\) Lücken- oder Elementcharakter ist, eine der beiden Zerlegungen
\[A=P+Q,\quad A=P+\{a\}+Q,\]
wo \(P\) mit \(\omega_1\) konfinal und \(Q\) mit \(\omega_1^*\) koinitial ist. Ist \(P\) mit der Menge
\[\{a_0,a_1,\ldots,a_\omega,\ldots\}\]
vom Typus \(\omega_1\) konfinal, so ist deren Abschnitt
\[\{a_0,a_1,\ldots\}\]
vom Typus \(\omega\) eine Teilmenge von \(A\), auf deren Elemente sicher noch weitere (z. B. \(a_\omega\)) folgen, und die also, je nachdem ein erstes oder kein erstes Element darauf folgt, zu einem Element oder einer Lücke vom Charakter \((\omega,\omega_\eta^*)=c_{0\eta}\) führen müßte. Das gleiche gilt von \(Q\), und \(W\) kann also nicht den Charakter \(c_{11}\) enthalten, ohne auch mindestens einen Charakter \(c_{0\eta}\) und einen Charakter \(c_{\xi 0}\) zu enthalten.

Allgemein sieht man auf die gleiche Weise: kommt in \(W\) ein Charakter \(c_{\alpha\beta}\) vor, und ist \(\omega_\xi\) irgend eine reguläre Anfangszahl \(<\omega_\alpha\), so muß \(W\) mindestens einen Charakter \(c_{\xi\eta}\) enthalten; ist \(\omega_\eta\) eine reguläre Anfangszahl \(<\omega_\beta\), so muß \(W\) mindestens einen Charakter \(c_{\xi\eta}\) enthalten.

Ist umgekehrt \(\omega_\alpha\) die kleinste reguläre Anfangszahl, für die kein Charakter \(c_{\alpha\beta}\) in \(W\) vorkommt (während für jede reguläre Anfangszahl \(\omega_\xi<\omega_\alpha\) ein Charakter \(c_{\xi\eta}\) vorhanden ist), so kommt auch für größere reguläre Anfangszahlen kein entsprechender Charakter in \(W\) vor, und das gleiche gilt für die kleinste reguläre Anfangszahl \(\omega_\beta\), zu der kein Charakter \(c_{\alpha\beta}\) in \(W\) vorkommt. Bildet man für alle regulären Anfangszahlen \(\omega_\xi<\omega_\alpha\), \(\omega_\eta<\omega_\beta\) die Charaktere \(c_{\xi\eta}\) und ordnet sie in ein Tableau
\[\begin{array}{ccccc}c_{00}&c_{01}&\ldots&c_{0\eta}&\ldots\\c_{10}&c_{11}&\ldots&c_{1\eta}&\ldots\\.&.&\ldots&.&\ldots\\c_{\xi 0}&c_{\xi 1}&\ldots&c_{\xi\eta}&\ldots\\.&.&\ldots&.&\ldots\end{array}\]
so muß \(W\) aus jeder Zeile und Spalte dieses Tableaus mindestens ein Element enthalten.

Außerdem aber verlangt der Satz \Go{de-K6-1}{§ 1}, II die Existenz symmetrischer Charaktere; \(W\) muß also auch aus der „Hauptdiagonale“
\[c_{00}\quad c_{11}\quad\ldots\quad c_{\zeta\zeta}\quad\ldots\]
des Tableaus mindestens ein Element enthalten.

\NFolio{146}Es läßt sich zeigen, daß diese Bedingungen für \(W\) nicht nur notwendig, sondern auch hinreichend sind; d. h. wenn \(W\) aus jeder Zeile, aus jeder Spalte und aus der Hauptdiagonale des obigen Tableaus mindestens ein Element enthält und \(U,V\) zwei Mengen sind, deren Summe \(\gS(U,V)=W\) und von denen natürlich \(U\) von 0 verschieden ist, so gibt es sicher offene dichte Mengen von der Spezies \((U,V)\) und dem Geschlecht \(W\). Wir verzichten darauf, den ziemlich komplizierten Beweis zu geben, und werden uns später mit der Konstruktion einiger besonders interessanter Mengen, augenblicklich mit einer Abzählung begnügen.

Für ein Geschlecht \(W\) mit \(\mathfrak{w}\) Charakteren\Fn{D. h. \(W\) hat als Charakterenmenge die Mächtigkeit \(\mathfrak{w}\), die endlich oder ein Alef sein kann. Die im folgenden auftretende Bezeichnung \(\mathfrak{a}-1\) bedarf wohl keiner Erklärung, obwohl wir Subtraktion von Mächtigkeiten sonst nicht definiert haben.} existieren \(3^{\mathfrak{w}}-1\) Spezies. Denn setzt man
\[\begin{gathered}\gD(U,V)=W_0,\\U=W_0+W_1,\quad V=W_0+W_2,\\W=W_0+W_1+W_2,\end{gathered}\]
so ist die Menge aller Zerlegungen \(W=W_0+W_1+W_2\), bis auf die eine \(W=0+0+W\), der Menge aller zulässigen Paare \((U,V)\) äquivalent; die Menge aller Zerlegungen einschließlich der ausgeschiedenen hat aber die Mächtigkeit \(3^{\mathfrak{w}}\).

Bei gegebenen Zahlen \(\alpha,\beta\) mit den Mächtigkeiten \(\mathfrak{a},\mathfrak{b}\) hat die Menge der Spezies eine Mächtigkeit
\[s(\alpha,\beta)\geqq 3^{\mathfrak{a}\mathfrak{b}}-1.\]
Denn das ganze obige Tableau, mit \(\mathfrak{a}\mathfrak{b}\) Charakteren\Fn{Es gibt ebenso viele Anfangszahlen wie reguläre Anfangszahlen \(<\omega_\alpha\).}, ist jedenfalls eins der zulässigen Geschlechter. Ist also auch nur eine der Zahlen \(\alpha,\beta\) unendlich, so ist die Menge der Spezies mindestens von der Mächtigkeit des Kontinuums.

Die Menge der Geschlechter hat eine Mächtigkeit
\[g(\alpha,\beta)\geqq 2^{(\mathfrak{a}-1)(\mathfrak{b}-1)}.\]
Denn die erste Zeile und Spalte des Tableaus plus einer beliebigen Teilmenge des übrig bleibenden Tableaus ist ebenfalls ein zulässiges Geschlecht. Ist von den Zahlen \(\alpha,\beta\) die eine unendlich, die andere \(>1\), so ist also auch die Menge der Geschlechter mindestens von der Mächtigkeit des Kontinuums. Ist \(\alpha=1\) oder \(\beta=1\), so besteht das Tableau aus nur einer Zeile oder Spalte und es gibt nur ein Geschlecht.

\NFolio{147}In den niedrigsten Fällen gibt es folgende Geschlechter:
\[\begin{array}{lllll}\alpha=1,\beta=1.&W=\{c_{00}\}&\text{mit}&3^1-1=2&\text{Spezies}\\\alpha=1,\beta=2.&W=\{c_{00},c_{01}\}&\Dito&3^2-1=8&\Dito\\\alpha=2,\beta=1.&W=\{c_{00},c_{10}\}&\Dito&3^2-1=8&\Dito\\\alpha=2,\beta=2.&W=\{c_{00},c_{11}\}&\Dito&3^2-1=8&\Dito\\&W=\{c_{00},c_{01},c_{10}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{01},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{10},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{01},c_{10},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{01},c_{10},c_{11}\}&\Dito&3^4-1=80&\Dito\end{array}\]
Also entsprechen diesen 4 Fällen
\[\begin{array}{rrrrrrl}&g(\alpha,\beta)=&1,&1,&1,&6&\text{Geschlechter}\\\text{mit}&s(\alpha,\beta)=&2,&8,&8,&192&\text{Spezies.}\end{array}\]
Von Mengen, deren Element- und Lückencharaktere sich aus \(\omega\) und \(\omega_1\), den beiden niedrigsten Anfangszahlen, zusammensetzen, gibt es also bereits 9 Geschlechter mit 210 Spezies, und diese Zahlen wachsen bei Zulassung höherer Charaktere äußerst rasch.

Es ist noch folgendes zu beachten. Haben die Zahlen \(\alpha,\beta\) die bisherige Bedeutung, so kann die Menge \(A\) mit keiner Ordnungszahl \(>\omega_\alpha\) konfinal sein, da sie sonst eine Teilmenge vom Typus \(\omega_\alpha\) mit noch weiteren darauf folgenden Elementen enthielte, welche Teilmenge einen Element- oder Lückencharakter \(c_{\alpha\eta}\) bedingen würde. \(A\) ist also mit einer regulären Anfangszahl \(\leqq\omega_\alpha\) konfinal und mit dem Inversen einer regulären Anfangszahl \(\leqq\omega_\beta\) koinitial, wobei indessen das Gleichheitszeichen nicht auszuschließen ist; z. B. ist der Typus \(\eta\omega_1\) (\(\eta\) Typus der Menge der rationalen Zahlen) vom Geschlecht \(W=\{c_{00}\}\), aber mit \(\omega_1\) konfinal.

\UnitStart{K6-3}{2}{§ 3. Allgemeine Produkte und Potenzen}{0}
\SecTitle{§ 3. Allgemeine Produkte und Potenzen.}
Die Theorie der wohlgeordneten Mengen setzt uns nun auch in den Stand, die bisher auf eine endliche Zahl von Faktoren beschränkte Produktbildung geordneter Mengen zu verallgemeinern. Dies ist ebenso im Interesse der Systematik wünschenswert, wie es als Mittel zur Konstruktion von Ordnungstypen unentbehrlich ist.

Wie in \Go{de-K2-2}{Kap. II, § 2}, wo es sich um ungeordnete Mengen handelte, weisen wir jedem Element \(i\) (\emph{Index}) einer von Null verschiedenen geordneten Menge \(J\), des \emph{Arguments}
\[J=\{\ldots,i,\ldots,k,\ldots,l,\ldots\}\quad (i<k<l)\] \NFolio{148}eine von Null verschiedene geordnete Menge \(A_i\) zu und erhalten damit einen \emph{Mengenkomplex}
\[(\ldots,A_i,\ldots,A_k,\ldots,A_l,\ldots).\]
Weisen wir jedem Index \(i\) ein zu \(A_i\) gehöriges Element \(a_i\) zu, so erhalten wir einen dem obigen Mengenkomplex angehörigen \emph{Elementenkomplex}
\[a=(\ldots,a_i,\ldots,a_k,\ldots,a_l,\ldots).\]
Die Menge \(A\) dieser Elementenkomplexe, die allerdings zunächst ungeordnet ist, war als das Produkt
\[A=\gP_i^J A_i\]
der Mengen \(A_i\) definiert worden.

Wir erinnern nochmals an die \emph{lexikographische} Ordnung, die wir im Falle eines endlichen \(J\) dem Produkt geben konnten. Bezeichnen wir die Elemente von \(J\) mit \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\), so hatten wir zwischen zwei verschiedenen Elementenkomplexen
\[a=(a_1,a_2,\ldots,a_m)\text{ und }b=(b_1,b_2,\ldots,b_m),\]
wo \(a_i\) und \(b_i\) Elemente von \(A_i\) sind, die Ordnung \(a\lessgtr b\) festgesetzt, wenn
\[\begin{aligned}\text{entweder }&a_1\lessgtr b_1,\\\text{oder }&a_1=b_1,\quad a_2\lessgtr b_2,\\\text{oder }&a_1=b_1,\quad a_2=b_2,\quad a_3\lessgtr b_3\text{ usw.}\end{aligned}\]
Mit andern Worten: ist \(i\) der erste Index, für den \(a_i\neq b_i\) (während also, für \(h<i\), \(a_h=b_h\) ist), so soll \(a\lessgtr b\) sein, je nachdem (in \(A_i\)) \(a_i\lessgtr b_i\) ist; wir geben den Elementkomplexen die Ordnung ihrer ersten verschiedenen Elemente, wir ordnen sie „nach ersten Differenzen.“

Es ist vielleicht zweckmäßig, darauf aufmerksam zu machen, daß es hierbei durchaus nicht darauf ankommt, ob zwei zu verschiedenen Indices gehörige Mengen \(A_i,A_k\) gemeinsame Elemente haben oder nicht, und ob zwischen den Elementen \(a_i,a_k\) eine Ordnung besteht oder nicht; nur die Ordnung von Elementen \(a_i,b_i\) derselben Menge \(A_i\) ist auf die lexikographische Ordnung der Elementenkomplexe von Einfluß. Auch im folgenden gilt dasselbe.

Diese lexikographische Ordnung läßt sich nun zwar auf den allgemeinen Fall übertragen, aber --- die Menge \(A\) der Elementenkomplexe wird dadurch im allgemeinen nur zu einer \emph{teilweise} geordneten Menge (\Go{de-K6-1}{§ 1}). Wenn zwei verschiedene Elementkomplexe eine erste Differenzstelle haben, d. h. wenn ein „kritischer“ Index \(i\) existiert, für den \(a_i\neq b_i\), während, für \(h<i\), \(a_h=b_h\) ist, so können \NFolio{149}wir \(a\lessgtr b\) definieren, je nachdem \(a_i\lessgtr b_i\). Es ist evident, daß aus \(a<b\) zugleich \(b>a\) folgt. Auch das transitive Gesetz
\[\text{aus }a<b,\quad b<c\text{ folgt }a<c\]
ist sofort zu beweisen. Ist nämlich
\[\begin{aligned}&a_i<b_i,\quad a_h=b_h\text{ für }h<i,\\&b_l<c_l,\quad b_k=c_k\text{ für }k<l,\end{aligned}\]
so ist
\[\begin{aligned}\text{für }i\leqq l:\quad&a_i<b_i,\quad b_i\leqq c_i,\text{ also }a_i<c_i,\\&a_h=b_h,\quad b_h=c_h,\text{ also }a_h=c_h\text{ für }h<i;\\\text{für }i\geqq l:\quad&a_l\leqq b_l,\quad b_l<c_l,\text{ also }a_l<c_l,\\&a_k=b_k,\quad b_k=c_k,\text{ also }a_k=c_k\text{ für }k<l.\end{aligned}\]
In jedem Fall ist also \(a<c\), und der kritische Index für \(a,c\) ist der frühere von den beiden kritischen Indices für \(a,b\) und \(b,c\), falls diese verschieden sind; andernfalls mit ihnen identisch.

Wenn aber die Menge der Indices, für die \(a_i\neq b_i\), kein erstes Element hat, so hätten wir \(a\) und \(b\) lexikographisch unvergleichbar (\(a\parallel b\)) zu nennen, und die Menge der Elementenkomplexe wird also im allgemeinen nur teilweise geordnet.

Wir wollen diese teilweise geordnete Menge wie früher die ungeordnete mit
\[A=\gP_i^J A_i\]
bezeichnen. Hier ist aber hinsichtlich der Reihenfolge der Faktoren eine zwar unbequeme, doch unvermeidliche Verabredung zu treffen. Wir sahen, daß im Falle eines endlichen
\[J=\{1,2,\ldots,m\}\]
das lexikographisch geordnete Produkt nicht mit \(A_1A_2\ldots A_m\), sondern mit
\[A_m\ldots A_2A_1\]
bezeichnet werden muß, wenn wir die übliche Schreibweise von Produkten respektieren und doch die lexikographische Ordnung nicht durch die antilexikographische, nach letzten Differenzen, ersetzen wollen (diese hätte den großen Nachteil, daß wir im folgenden statt von wohlgeordneten Mengen von deren Inversionen zu sprechen hätten). Demgemäß müssen wir uns auch jetzt bei expliziter Schreibweise die Reihenfolge der Faktoren im Produkt umgekehrt wie die Reihenfolge der Indices im Argument denken; wenn wir also, wie oben, einige Indices ersichtlich machen (\(i<k<l\)), so ist
\[A=\gP_i^J A_i=\ldots A_l\ldots A_k\ldots A_i\ldots\] \NFolio{150}zu setzen. Ist z. B. \(J\) wohlgeordnet, vom Typus \(\iota\), und speziell
\[J=W(\iota)=\{0,1,\ldots,\eta,\ldots\}\quad (\eta<\iota),\]
so ist
\[\gP_\eta^{W(\iota)}A_\eta=\ldots A_\eta\ldots A_1A_0.\]
Um diese Unbequemlichkeit einigermaßen zu mildern, führen wir neben dem Argument \(J\) das inverse Argument oder den \emph{Exponenten}
\[E=J^*=\{\ldots,l,\ldots,k,\ldots,i,\ldots\}\]
ein und bezeichnen das Produkt, indem wir neben dem Zeichen \(\gP\) noch \(\prod\) verwenden, mit
\[\gP_i^J A_i=\prod_i^E A_i,\]
so daß die Reihenfolge der Faktoren dieselbe ist wie die der Indices im Exponenten.

Sind alle Faktoren gleich (\(A_i=M\)), so bezeichnen wir dementsprechend die entstehende Potenz mit
\[M^{J^*}=M^E.\]

Es hindert uns nichts, auch bei teilweise geordneten Mengen in derselben Weise wie bei geordneten Ähnlichkeit zu definieren und von ihren Typen zu sprechen, wie wir vorübergehend tun wollen. Man sieht, daß bei Ersetzung der Faktoren durch ähnliche Mengen das Produkt in ein ähnliches übergeht, sein Typus also nur von den Typen \(\alpha_i\) der \(A_i\) abhängt; demgemäß bezeichnen wir den Typus des Produkts mit
\[\alpha=\gP_i^J\alpha_i=\prod_i^E\alpha_i=\ldots\alpha_l\ldots\alpha_k\ldots\alpha_i\ldots\]
Auch die Ersetzung des Arguments durch eine ähnliche Menge in dem \Go{de-f-76}{S. 76} präzisierten Sinne ändert den Typus des Produkts nicht. Der Typus der Potenz hängt demgemäß nur vom Typus \(\mu\) der Basis \(M\) und vom Typus \(\iota\) des Arguments \(J\) oder vom Typus \(\varepsilon=\iota^*\) des Exponenten \(E\) ab und ist mit
\[\mu^{\iota^*}=\mu^\varepsilon\]
zu bezeichnen.

Fragen wir zunächst, wann diese Typen wirklich Ordnungstypen, Typen vollständig geordneter Mengen sind. Wenn alle \(A_i\) aus mindestens zwei Elementen bestehen, so kann man zu jeder nicht verschwindenden Teilmenge \(K\) von \(J\) zwei Elementenkomplexe \(a,b\) angeben, die sich an den Indices von \(K\) und sonst nirgends unterscheiden (d. h. \(K\) ist die Menge der \(i\), für die \(a_i\neq b_i\)). Wenn also \(a,b\) stets lexikographisch vergleichbar sein sollen, so muß jedes \(K\) ein \NFolio{151}erstes Element haben, d. h. \emph{das Argument \(J\) wohlgeordnet sein}\Fn{Wenn auch Faktoren mit nur einem Element vorkommen, so müssen die Indices der übrigen eine wohlgeordnete Teilmenge von \(J\) bilden. Der Fall, daß ein Faktor und damit das Produkt verschwindet, bleibt natürlich ausgeschlossen.}, was umgekehrt auch hinreicht. Im Falle wohlgeordneten Arguments läßt sich also das ganze Produkt und die ganze Potenz lexikographisch ordnen, und die genannten Typen sind Ordnungstypen, die auch die entsprechende Mächtigkeit (bei der auf die Ordnung der Faktoren nichts ankommt)
\[\gP_i^J\mathfrak{a}_i=\ldots\mathfrak{a}_l\ldots\mathfrak{a}_k\ldots\mathfrak{a}_i\ldots=\ldots\mathfrak{a}_i\ldots\mathfrak{a}_k\ldots\mathfrak{a}_l\ldots\]
resp. \(\mathfrak{m}^{\mathfrak{i}}=\mathfrak{m}^{\mathfrak{e}}\) haben. Wir nennen sie \emph{Vollprodukte} und \emph{Vollpotenzen}; sie sind, wie schon durch die Bezeichnungsweise angedeutet wird, nicht mit denen in \Go{de-K5-4}{Kap. V, § 4} definierten zu verwechseln; diese letzteren haben, wie sich zeigen wird, gerade umgekehrt einen wohlgeordneten \emph{Exponenten}, während wir jetzt ein wohlgeordnetes \emph{Argument} voraussetzen.

\emph{Beispiele.} Die Potenz \(\omega^{\omega^*}\) mit der Basis \(\omega\) und dem Argument \(\omega\) ist der Typus der Menge der Elementkomplexe
\[a=(a_0,a_1,a_2,\ldots)\]
in lexikographischer Ordnung, wo jedes \(a_\eta\) die Menge der natürlichen Zahlen durchläuft. Ordnen wir in derselben Weise wie \Go{de-K3-5}{Kap. III, § 5} diesem Elementenkomplex oder dieser Folge natürlicher Zahlen die reelle Zahl
\[x=\left(\frac{1}{2}\right)^{a_0}+\left(\frac{1}{2}\right)^{a_0+a_1}+\left(\frac{1}{2}\right)^{a_0+a_1+a_2}+\ldots\]
zu, wobei \(0<x\leqq 1\) und umgekehrt jeder solchen Zahl \(x\) eindeutig eine Zahlenfolge \(a\) entspricht, so erkennt man leicht, daß die lexikographische Ordnung der \(a\) die umgekehrte ist wie die natürliche Ordnung der \(x\) (für \(a<b\) ist \(x>y\)). Da die Menge der Zahlen \(x\) in natürlicher Ordnung den Typus \(\lambda+1\) hat (\(\lambda\) der Typus der Menge der reellen Zahlen oder einer offenen Zahlenstrecke), so ist
\[\omega^{\omega^*}=(\lambda+1)^*=1+\lambda^*=1+\lambda.\]
Das Produkt
\[\ldots\omega^*\omega\omega^*\omega=\gP_\eta^{W(\omega)}\alpha_\eta\quad\begin{aligned}&(\alpha_0=\alpha_2=\alpha_4=\ldots=\omega,\\&\alpha_1=\alpha_3=\alpha_5=\ldots=\omega^*)\end{aligned}\]
ist der Typus der lexikographisch geordneten Menge der Elementenkomplexe
\[a=(a_0,-a_1,a_2,-a_3,\ldots),\]
wo die \(a_\eta\) wiederum natürliche Zahlen in natürlicher Ordnung sind. Wir ordnen der Zahlenfolge \(a\) jetzt eindeutig den Kettenbruch
\[x=a_0+1:a_1+1:a_2+1:a_3+\ldots\] \NFolio{152}zu, der eine irrationale Zahl \(x>1\) darstellt; umgekehrt läßt sich jede irrationale Zahl \(x>1\) auf eine und nur eine Weise in einen solchen Kettenbruch entwickeln und bestimmt daher eindeutig eine Zahlenfolge \(a\). Die lexikographische Ordnung der \(a\) ist dieselbe wie die natürliche Ordnung der \(x\) (für \(a<b\) ist \(x<y\)). Das obige Produkt ist daher der Typus der Menge der irrationalen Zahlen \(>1\) oder auch aller irrationalen Zahlen.

Schon diese Beispiele zeigen, wie sich der Kreis der in Produkt- oder Potenzform darstellbaren Typen auf unserem jetzigen Standpunkt erweitert.

Gehen wir nun zu dem allgemeinen Fall über, daß das Produkt nur teilweise geordnet ist. Es liegt nahe, dann die \emph{größten geordneten Teilmengen} (\Go{de-K6-1}{§ 1}) in Betracht zu ziehen; indessen gibt es deren mehrere, im allgemeinen unendlich viele, und wir werden uns zwar nicht bei der lexikographischen, aber bei einer verwandten Anordnung davon überzeugen, wie wenig allgemeines man von diesen Teilmengen aussagen kann (\Go{de-K6-10}{§ 10}). Es empfiehlt sich daher, spezielle geordnete Teilmengen von größerer Bestimmtheit aus der Gesamtmenge \(A\) auszusondern und als Produkte zu definieren. Daß man auf diese Weise bei gegebenem Argument und gegebenen Faktoren mehrere, von noch weiteren Zusatzbestimmungen abhängige Produkte erhält, ist bei der lexikographischen Ordnung und ihren Abarten unvermeidlich, und an deren Stelle etwas Besseres zu setzen, ist noch nicht gelungen. Auf der andern Seite kann man in der Mehrdeutigkeit der Produktbildung sogar einen Vorzug sehen, da sie den Kreis der in Produktform darstellbaren Typen erweitert.

Schicken wir voraus: für zwei Elementkomplexe \(a,b\) sei \(J_{ab}\) die Menge derjenigen Indices \(i\), wo \(a_i\neq b_i\), und \(K_{ab}=J-J_{ab}\) das Komplement, also die Menge derjenigen \(i\), wo \(a_i=b_i\). Da aus \(a_i=b_i\), \(b_i=c_i\) auch \(a_i=c_i\) folgt, so ist
\[\gD(K_{ab},K_{bc})\subseteqq K_{ac},\]
also umgekehrt
\[\gS(J_{ab},J_{bc})\supseteqq J_{ac}.\]
Zwei Elementkomplexe \(a,b\) sind nun lexikographisch vergleichbar (\(a\lesseqqgtr b\)), wenn \(J_{ab}\), falls von 0 verschieden, ein erstes Element hat, und diese Bedingung ist reichlich erfüllt, wenn wir sogar \(J_{ab}\) als \emph{wohlgeordnet} annehmen. Nennen wir in diesem Fall die beiden Elementenkomplexe \(a\) und \(b\) \emph{kongruent} und schreiben
\[a\equiv b,\quad b\equiv a;\]
zwei Elementkomplexe sind also kongruent, wenn sie sich nur an einer wohlgeordneten Menge von Indices unterscheiden.

\NFolio{153}\emph{Hier gilt nun das transitive Gesetz}, das für die lexikographische Vergleichbarkeit schlechthin nicht gilt\Fn{Es kann z. B. \(a<b\), \(b>c\) und \(a\parallel c\) sein.}:
\[\text{aus }a\equiv b,\quad b\equiv c\text{ folgt }a\equiv c.\]
Denn sind \(J_{ab},J_{bc}\) wohlgeordnete Teilmengen von \(J\), so ist es auch ihre Summe und deren Teilmenge \(J_{ac}\).

Sammeln wir also alle mit einem gegebenen Elementenkomplex \(a\) kongruenten zu einer Menge, die wir \((A,a)\) nennen wollen, so sind alle Komplexe dieser Menge untereinander kongruent; für \(a\equiv b\) ist \((A,a)=(A,b)\), und zwei verschiedene Mengen \((A,\penalty300 a),\penalty300 (A,\penalty300 b)\) haben kein Element gemein, so daß die ganze Menge \(A\) in eine Summe solcher Bestandteile \((A,a)\) zerfällt.

Da alle Komplexe der Menge \((A,a)\) paarweise vergleichbar sind, so ist sie eine geordnete Teilmenge von \(A\); überdies ist sie eine \emph{größte} geordnete Teilmenge. Um dies zu zeigen, bemerken wir voraus, daß jede geordnete Menge \(M\) in zwei Komplemente \(P,Q\) zerlegt werden kann, wo \(P\) wohlgeordnet und \(Q\) ohne erstes Element ist (die Möglichkeiten \(P=0\) und \(Q=0\) sind mit zu rechnen). Zu einer solchen Zerlegung gelangt man z. B., indem man \(Q\) als Summe aller Teilmengen (\(\supseteqq 0\)) ohne erstes Element definiert; dann hat offenbar \(Q\) selber kein erstes Element und \(P=M-Q\) kann keine von 0 verschiedene Teilmenge ohne erstes Element mehr haben, ist also wohlgeordnet.

Ist hiernach \(x\) ein nicht mit \(a\) kongruenter Elementenkomplex, so zerlegen wir die nicht wohlgeordnete Menge \(J_{ax}\) in der angegebenen Weise in \(P\) und \(Q\), wobei \(Q\) von 0 verschieden ausfällt. Wir definieren dann einen Elementenkomplex \(b\) dadurch, daß für die zu \(P\) gehörigen Indices \(b_i=x_i\), sonst überall \(b_i=a_i\) sein soll. Dann ist, wie leicht zu sehen,
\[J_{ab}=P,\quad J_{bx}=Q,\]
also \(b\equiv a\) und \(b\parallel x\), so daß \(x\) mit mindestens einem Komplex von \((A,a)\) unvergleichbar, diese geordnete Menge also nicht erweiterungsfähig ist.

Eine solche größte geordnete Teilmenge \((A,a)\) nennen wir nun auch ein Produkt und zwar ein \emph{Maximalprodukt}; wir sagen, daß dies Produkt zum \emph{Hauptkomplex} \(a\) gehört, dessen Elemente \(a_i\) wir die \emph{Hauptelemente} der zugehörigen Mengen \(A_i\) nennen. Jeder Wahl der Hauptelemente oder des Hauptkomplexes entspricht ein bestimmtes Maximalprodukt, während umgekehrt jeder zu \((A,a)\) gehörige Komplex als Hauptkomplex angesehen werden kann. Zur \NFolio{154}ausführlicheren Bezeichnung empfiehlt es sich, entweder nach dem Schema \((A,a)\) der ausführlich geschriebenen Menge \(A\) den Hauptkomplex \(a\) oder auch den einzelnen Faktoren \(A_i\) ihre Hauptelemente \(a_i\) beizufügen, also zu schreiben
\[\begin{aligned}(A,a)&=(\gP_i^J A_i,a)=\gP_i^J(A_i,a_i)\\&=(\ldots A_k\ldots A_i\ldots,a)=\ldots(A_k,a_k)\ldots(A_i,a_i)\ldots,\end{aligned}\]
wobei noch \(\prod_i^E\) für \(\gP_i^J\) geschrieben werden kann.

Von \emph{Maximalpotenzen} wollen wir in dem allgemeinen Fall (\(A_i=M\))
\[\begin{aligned}(M^{J^*},a)&=\gP_i^J(M,a_i)\\&=\ldots(M,a_k)\ldots(M,a_i)\ldots\end{aligned}\]
nicht sprechen, da diese Mengen nur beschränkten Potenzcharakter haben würden, sondern nur dann, wenn auch für alle Indices das Hauptelement dasselbe Element der Basis ist (\(a_i=m\)), also ein spezieller, „konstanter“ Hauptkomplex
\[a=(\ldots,m,\ldots,m,\ldots)\]
vorliegt, und in diesem Fall die Potenz auch mit
\[(M,m)^{J^*}=(M,m)^E\]
bezeichnen.

Um auch eine geeignete Bezeichnung für die Typen dieser Mengen zu finden, beachte man, daß das Produkt \((A,a)\) in ein ähnliches übergeht, wenn man die Faktoren \(A_i\) durch ähnliche Mengen \(A_i'\) und dementsprechend den Elementenkomplex \(a\) durch den Elementenkomplex \(a'\) ersetzt, dessen Elemente \(a_i'\) die Bilder der Elemente \(a_i\) bei der ähnlichen Abbildung von \(A_i\) auf \(A_i'\) sind. Daraus folgt, daß der Typus von \((A,a)\) nur von den durch die Zerlegung der Mengen
\[A_i=B_i+\{a_i\}+C_i\]
bewirkten Typenzerlegungen
\[\alpha_i=\beta_i+1+\gamma_i\]
(\(\beta_i\) der Typus der durch \(a_i\) bestimmten Anfangsstrecke \(B_i\), \(\gamma_i\) der der Endstrecke \(C_i\)) oder von dem Komplex dieser sämtlichen Zerlegungen abhängt. Dies führt darauf, den Produkttypus mit
\[\begin{aligned}\gP_i^J(\beta_i+1+\gamma_i)&=\prod_i^E(\beta_i+1+\gamma_i)\\&=\ldots(\beta_l+1+\gamma_l)\ldots(\beta_k+1+\gamma_k)\ldots(\beta_i+1+\gamma_i)\ldots\end{aligned}\]
und den Typus der Potenz mit
\[(\pi+1+\varrho)^{\iota^*}=(\pi+1+\varrho)^\varepsilon\] \NFolio{155}zu bezeichnen, wo \(\mu=\pi+1+\varrho\) die durch das Hauptelement \(m\) bewirkte Zerlegung des Typus von \(M=P+\{m\}+R\) ist. Eventuellen Zweideutigkeiten muß man hier durch Klammersetzung vorbeugen, z. B. sind die beiden Zerlegungen
\[\omega+2+\omega^*=\omega+1+(1+\omega^*)=(\omega+1)+1+\omega^*\]
zu unterscheiden.

Das wichtigste Beispiel für die Maximalprodukte liefert der Fall, daß der \emph{Exponent} \(E=J^*\) wohlgeordnet ist. Hier ist die Menge \(J_{ab}\) für zwei kongruente Elementenkomplexe wohlgeordnet, die inverse Menge \(J_{ab}^*\) aber auch; folglich ist sie endlich. Betrachten wir z. B. den Typus \((\pi+1+\varrho)^\omega\). Hier ist \(E\) vom Typus \(\omega\) und kann speziell als
\[W(\omega)=\{0,1,2,\ldots\},\]
also
\[J=\{\ldots,2,1,0\}\]
gewählt werden, und wir haben unter den lexikographisch geordneten Elementenkomplexen
\[(\ldots,x_2,x_1,x_0)\]
diejenigen zusammen zu stellen, die sich von
\[(\ldots,m,m,m)\]
nur an einer endlichen Anzahl von Stellen unterscheiden. Wieder sei \(M=P+\{m\}+R\) und mit \(x_i,y_i,z_i\) bezeichnen wir beliebige Elemente von \(M,P,R\). Unsere Potenzmenge zerfällt dann (vgl. die allgemeinen Betrachtungen in \Go{de-K6-5}{§ 5}) in Stücke, von denen wir Repräsentanten angeben:
\[\begin{gathered}\vdots\\(\ldots,m,y_3,x_2,x_1,x_0),\\(\ldots,m,m,y_2,x_1,x_0),\\(\ldots,m,m,m,y_1,x_0),\\(\ldots,m,m,m,m,y_0),\\(\ldots,m,m,m,m,m),\\(\ldots,m,m,m,m,z_0),\\(\ldots,m,m,m,z_1,x_0),\\(\ldots,m,m,z_2,x_1,x_0),\\(\ldots,m,z_3,x_2,x_1,x_0),\\\vdots\end{gathered}\]
An den durch Punkte bezeichneten Stellen der Komplexe stehen Hauptelemente \(m\); jeder Komplex geht den Komplexen der folgenden Zeilen voraus, und die Komplexe jeder Zeile (wenn \(x_i,y_i,z_i\) die Mengen \(M,P,R\) durchlaufen) sind natürlich lexikographisch zu ordnen. \NFolio{156}Hierbei entstehen Mengen, die mit endlichen Produkten ähnlich sind, z. B. ist die Menge der Komplexe der ersten Zeile mit der Menge der Komplexe \((y_3,\penalty300 x_2,\penalty300 x_1,\penalty300 x_0)\) oder mit dem Produkt \(M\cdot M\cdot M\cdot P\) ähnlich und hat den Typus \(\mu^3\pi\). So erhalten wir die Formel
\[\begin{aligned}(\pi+1+\varrho)^\omega=\ldots&+\mu^3\pi+\mu^2\pi+\mu\pi+\pi\\&+1+\varrho+\mu\varrho+\mu^2\varrho+\mu^3\varrho+\ldots\end{aligned}\]
Ist insbesondere \(\pi=0\), also das Hauptelement das erste der Basis, so ist
\[(0+1+\varrho)^\omega=1+\varrho+\mu\varrho+\mu^2\varrho+\mu^3\varrho+\ldots\]
Ist, noch spezieller, \(\mu=1+\varrho\) eine Ordnungszahl, so ist auch diese Potenz eine Ordnungszahl und zwar, für \(\mu>1\) (\(\varrho>0\)), der Limes (vgl. \Go{de-f-107}{S. 107}) der Zahlen
\[\begin{aligned}&1,\\&1+\varrho=\mu,\\&1+\varrho+\mu\varrho=\mu+\mu\varrho=\mu^2,\\&1+\varrho+\mu\varrho+\mu^2\varrho=\mu^2+\mu^2\varrho=\mu^3\text{ usw.,}\end{aligned}\]
also das \Name{Cantor}sche \(\mu^\omega\) (\Go{de-K5-4}{Kap. V, § 4}). Wir werden nachher (\Go{de-K6-6}{§ 6}) allgemein beweisen, daß die Maximalpotenzen mit wohlgeordnetem Exponenten, wohlgeordneter Basis und deren erstem Element als Hauptelement nichts anderes als die damals definierten \Name{Cantor}schen Potenzen sind, und das Analoge für Produkte.

Wir könnten uns mit den erhaltenen Maximalprodukten, deren Bildungsweise man als durchaus einfach und natürlich anerkennen wird, begnügen; aber es empfiehlt sich, noch weiter zu gehen und gewisse Teilmengen der \((A,a)\) als \emph{Partialprodukte} zu definieren, die dann im allgemeinen nicht mehr größte geordnete Teilmengen der Gesamtmenge \(A\) sein werden. Hierzu leitet uns gerade das letzte Beispiel, wo sich die \(J_{ab}\) als \emph{endlich} herausstellten. Wir können ja jetzt einfach \emph{verlangen}, daß die \(J_{ab}\) endlich sein sollen, also die Kongruenzforderung verschärfen; wenn wir diese neue Forderung durch die Schreibweise
\[a\equiv b\quad (\omega)\]
andeuten, so ist wieder das transitive Gesetz gültig, weil aus der Endlichkeit von \(J_{ab}\) und \(J_{bc}\) sich auch die von \(J_{ac}\subseteqq\gS(J_{ab},J_{bc})\) ergibt. Diese Bemerkung führt auf den allgemeinen Ansatz, für eine \emph{Ordnungszahl} \(\mu\)
\[a\equiv b\quad (\mu)\]
zu definieren\Fn{gesprochen: \(a\) kongruent \(b\) für \(\mu\).}, wenn die Menge \(J_{ab}\) der Indices, wo sich \(a\) und \(b\) unterscheiden, \emph{wohlgeordnet und von einem Typus \(<\mu\) ist.} \NFolio{157}Indessen ist hier, wenn das transitive Gesetz gelten soll, nicht jede Wahl von \(\mu\) zulässig; welche \(\mu\) zulässig sind, hängt auch noch vom Typus des Arguments \(J\) ab. Allgemein und unabhängig von \(J\) sind u. a. die \emph{Anfangszahlen} zulässig; denn sind \(J_{ab}\) und \(J_{bc}\) von einem Typus \(<\omega_\xi\), also von einer Mächtigkeit \(<\aleph_\xi\), so trifft dasselbe für ihre Summe und für \(J_{ac}\) zu. Um aber später den Beweis des assoziativen Gesetzes zu sichern, beschränken wir uns noch weiter auf \emph{reguläre} Anfangszahlen \(\omega_\xi\). Sammeln wir alle mit einem gegebenen Elementkomplex \(a\) für \(\omega_\xi\) kongruenten Komplexe, die also auch untereinander für \(\omega_\xi\) kongruent sind, so erhalten wir eine geordnete Teilmenge \((A,a)_\xi\) von \(\mathfrak{P}\)\Sic{h16}, die wir ein Partialprodukt mit dem Hauptkomplex \(a\) vom \emph{Grade} \(\xi\) nennen; \emph{wir hängen die Gradzahl \(\xi\) auch an die obigen ausführlichen Bezeichnungen von \((A,a)\) rechts unten an.} Für \(\xi<\eta\) ist \((A,a)_\xi\) Teilmenge von \((A,a)_\eta\). Der kleinste Grad 0 entspricht der Forderung \emph{endlicher} Mengen \(J_{ab}\). Bei hinlänglich großem \(\xi\) geht das Partialprodukt in das Maximalprodukt mit demselben Hauptkomplex über; ist nämlich \(J\) von der Mächtigkeit \(\aleph_\beta\), so ist \emph{jede} wohlgeordnete Teilmenge von \(J\) von einem Typus \(<\omega_{\beta+1}\) und \((A,a)_{\beta+1}=(A,a)\); indessen kann dies schon für einen früheren Grad eintreten. Bei wohlgeordnetem Exponenten ist schon \((A,a)_0=(A,a)\). Endlich ist hervorzuheben, daß bei wohlgeordnetem Argument zwar nur ein einziges Maximalprodukt \((A,a)=A\) existiert, das gleich dem Vollprodukt ist, wohl aber auch hier verschiedene Partialprodukte niederer Grade existieren können.

Als Beispiel betrachten wir die Potenz
\[(0+1+1)_0^{\omega^*}\]
mit einer Basis aus zwei Elementen (die wir \(0,1\) nennen), von denen das erste das Hauptelement ist, mit wohlgeordnetem Argument vom Typus \(\omega\) und vom Grade 0. Man erhält diesen Typus, indem man unter den Elementkomplexen
\[a=(a_0,a_1,a_2,\ldots)\quad (a_i=0\text{ oder }1)\]
diejenigen nimmt, die nur endlich viele Einsen enthalten. Indem man dieser Zahlenfolge den dyadischen Bruch
\[x=\frac{a_0}{2}+\frac{a_1}{4}+\frac{a_2}{8}+\ldots\]
zuordnet, der eine dyadisch rationale Zahl \(\geqq 0\) und \(<1\) darstellt, und beachtet, daß umgekehrt jedem solchen \(x\) eindeutig ein \(a\) entspricht, daß ferner die natürliche Ordnung der \(x\) mit der lexikographischen der \(a\) übereinstimmt, findet man
\[(0+1+1)_0^{\omega^*}=1+\eta,\] \NFolio{158}denn die Menge der \(x\) ist abzählbar, dicht und hat ein erstes, aber kein letztes Element (\Go{de-K4-7}{Kap. IV, § 7}).

Die nächste Partialpotenz ist die Vollpotenz
\[(0+1+1)_1^{\omega^*}=2^{\omega^*},\]
denn jede Teilmenge von \(J\) ist vom Typus \(\leqq\omega<\omega_1\); diese Potenz ist der Typus der lexikographisch geordneten Menge aller \(a\). Hier entspricht jedem \(a\) als dyadischer Bruch eine reelle Zahl \(x\) (\(0\leqq x\leqq 1\)); umgekehrt entsprechen den dyadisch rationalen Zahlen \(x\) zwischen 0 und 1 (beide exklusive) zwei benachbarte Elementkomplexe, z. B. der Zahl \(\frac{1}{2}\) die beiden Komplexe
\[(0,1,1,1,\ldots)\text{ und }(1,0,0,0,\ldots),\]
den dyadisch irrationalen Zahlen zwischen \(0,1\) und den beiden Zahlen \(0,1\) selbst nur ein \(a\). Die Potenz \(2^{\omega^*}\) ist also der Typus einer Menge, die man aus der Menge der reellen Zahlen \(0\leqq x\leqq 1\) erhält, wenn man jede der Zahlen
\[\frac{1}{2},\frac{1}{4},\frac{3}{4},\frac{1}{8},\frac{3}{8},\frac{5}{8},\frac{7}{8},\ldots\]
durch ein Paar benachbarter Elemente ersetzt denkt.

\UnitStart{K6-4}{2}{§ 4. Das assoziative Gesetz}{0}
\SecTitle{§ 4. Das assoziative Gesetz.}
Es ist jetzt die naheliegende Frage zu beantworten, mit welchem Rechte wir die verschiedenen in \Go{de-K6-3}{§ 3} definierten Mengen Produkte und Potenzen nennen. In erster Linie handelt es sich um den Nachweis des assoziativen Gesetzes, nämlich darum, daß man, ohne den Typus eines Produkts zu ändern, das Argument in Stücke zerlegen, die Faktoren dieser Stücke zu Zwischenprodukten zusammenfassen und aus diesen wieder ein neues Produkt zusammensetzen kann --- allerdings mit bestimmten Vorschriften bezüglich der Hauptelemente der Zwischenprodukte und unter Voraussetzung gleichen Grades aller Produkte.

Zerlegen wir das Argument \(J\) in eine Summe
\[J=\sum_k^K J_k\]
mit dem zweiten Argument \(K\) und lauter von Null verschiedenen, paarweise fremden Summanden. Jeder Elementenkomplex mit den Elementen \(a_i\) bestimmt dann, wenn wir nur die Indices \(i\) betrachten, die zu \(J_k\) gehören, einen Teilkomplex \(b_k\), und die Zuordnung dieser \(b_k\) zu den Indices \(k\) liefert einen neuen Komplex \(b\), der sich von \(a\) eben nur durch die Zusammenfassung der Elemente in Zwischenkomplexe \NFolio{159}unterscheidet.\Fn{Vgl. die entsprechenden Bemerkungen beim Beweis des assoziativen Gesetzes für ungeordnete Produkte in \Go{de-K2-3}{Kap. II, § 3} (\Go{de-f-39}{S. 39}).} Läßt man die \(a_i\) die Mengen \(A_i\) durchlaufen, so durchläuft \(a\) das Produkt \(\gP_i^J A_i\), \(b_k\) das Produkt \(\gP_i^{J_k}A_i\), \(b\) das Produkt dieser Produkte
\[\gP_k^K\gP_i^{J_k}A_i,\]
dessen Äquivalenz mit \(\gP_i^J A_i\) wir bereits als das assoziative Gesetz für ungeordnete Produkte kennen.

Es seien jetzt \(a\) und \(x\) zwei Komplexe, \(b\) und \(y\) die ihnen entsprechenden neuen Komplexe; \(J'\) die Menge der Indices \(i\), für die \(a_i\neq x_i\). Wir haben dann
\[J'=\sum_k^K J_k',\quad J_k'=\gD(J',J_k),\]
und \(J_k'\) ist die Menge der zu \(J_k\) gehörigen Indices \(i\), wo \(a_i\neq x_i\), an denen sich also die Komplexe \(b_k\) und \(y_k\) unterscheiden. Ist \(J_k'=0\), so ist \(b_k=y_k\) und umgekehrt. Die Menge \(K'\) der zweiten Indices \(k\), wo \(J_k'\supset 0\), ist also die Menge der Stellen \(k\), wo \(b_k\neq y_k\), und es ist
\[J'=\sum_k^{K'}J_k'.\]
Aus dieser Darstellung erkennen wir sofort:

Ist \(J'\) wohlgeordnet und von einem Typus \(<\omega_\xi\) (\(\omega_\xi\) eine reguläre Anfangszahl), so sind auch die \(J_k'\) und \(K'\) wohlgeordnet und \(<\omega_\xi\). Umgekehrt: sind alle \(J_k'\) und \(K'\) wohlgeordnet und \(<\omega_\xi\), so ist auch \(J'\) wohlgeordnet und \(<\omega_\xi\). Diese Umkehrung folgt aus dem Satze \Go{de-K5-6}{Kap. V, § 6}, IV, dessen Diskussion nun auch verständlich macht, warum wir uns auf reguläre Anfangszahlen \(\omega_\xi\) beschränken mußten.

Lassen wir \(x\) jetzt also nur die Menge
\[\gP_i^J(A_i,a_i)_\xi=(\gP_i^J A_i,a)_\xi\tag{1}\]
der für \(\omega_\xi\) mit \(a\) kongruenten Komplexe durchlaufen, so durchläuft \(y_k\) nur die Menge
\[B_k=\gP_i^{J_k}(A_i,a_i)_\xi=(\gP_i^{J_k}A_i,b_k)_\xi\tag{2}\]
der für \(\omega_\xi\) mit \(b_k\) kongruenten Teilkomplexe, und \(y\) nur die Menge
\[\gP_k^K(B_k,b_k)_\xi=(\gP_k^K B_k,b)_\xi\tag{3}\] \NFolio{160}der für \(\omega_\xi\) mit \(b\) kongruenten Komplexe. Die beiden Produkte (1) und (3) sind also äquivalent und überdies ähnlich, da die lexikographische Ordnung der \(x\), wie unmittelbar aus der obigen Formel für \(J'\) zu schließen ist, dieselbe ist wie die lexikographische Ordnung der \(y\), falls auch die \(y_k\) lexikographisch geordnet werden.

Das ist das allgemeine assoziative Gesetz, dem also als nähere Bestimmung des ursprünglich angegebenen Wortlauts hinzuzufügen ist, daß die Hauptkomplexe \(b_k\) der Zwischenprodukte \(B_k\) bei dem zweiten Produkt als Hauptelemente \(b_k\) der Faktoren \(B_k\) figurieren, und daß alle Produkte von gleichem Grade zu wählen sind.

Wir notieren einige Spezialfälle. Besteht \(K\) nur aus zwei Elementen 1, 2, so ist das zweite Produkt das Vollprodukt \(B_2B_1\), also für \(J=J_1+J_2\)
\[\gP_i^J(A_i,a_i)_\xi\simeq\gP_i^{J_2}(A_i,a_i)_\xi\cdot\gP_i^{J_1}(A_i,a_i)_\xi.\]
Wenn \(J\) ein erstes Element hat, so kann man hiernach den letzten Faktor des Produkts abtrennen und findet auch für allgemeine Produkte das distributive Gesetz bestätigt (\Go{de-K4-2}{Kap. IV, § 2}).

Setzt man alle \(A_i=M\), \(a_i=m\), so daß es sich um Potenzen der Basis \(M\) mit dem Hauptelement \(m\) handelt, und führt die Exponenten ein
\[\begin{gathered}F=K^*,\quad E_k=J_k^*,\\E=J^*=(\sum_k^K J_k)^*=\sum_k^F E_k,\end{gathered}\]
so wird
\[\begin{gathered}(M,m)_\xi^E\simeq\prod_k^F(B_k,b_k)_\xi,\\B_k=(M,m)_\xi^{E_k}.\end{gathered}\tag{4}\]
Speziell für \(J=J_1+J_2\), \(E=E_2+E_1\)
\[(M,m)_\xi^E\simeq(M,m)_\xi^{E_2}\cdot(M,m)_\xi^{E_1},\tag{5}\]
so daß also, ohne Änderung des Typus, Potenzen multipliziert werden, indem man die Exponenten (oder die Argumente, diese aber in umgekehrter Reihenfolge) addiert.

Setzt man in (4) alle \(J_k\) oder \(E_k\) \emph{ähnlich} voraus,
\[J_k\simeq H,\quad E_k\simeq D,\quad D=H^*,\]
so wird
\[B_k\simeq(M,m)_\xi^D=N,\]
wobei der Hauptkomplex \(b_k\) dem Hauptkomplex \(n\) dieser Potenz \(N\) entspricht, der aus lauter Hauptelementen \(m\) besteht. Demgemäß wird
\[\prod_k^F(B_k,b_k)_\xi\simeq(N,n)_\xi^F,\] \NFolio{161}und da \(E=\sum_k^F E_k\simeq DF\) wird, so folgt schließlich
\[(M,m)_\xi^{DF}\simeq(N,n)_\xi^F,\quad N=(M,m)_\xi^D.\tag{6}\]
Eine Potenz wird also potenziert, indem man die Exponenten (oder Argumente) multipliziert; wobei aber die Wahl des Hauptelementes von \(N\) zu beachten ist.

Wir haben damit die Analoga zu den Potenzformeln in \Go{de-K2-3}{Kap. II, § 3} entwickelt; eine der Formel (10) entsprechende kommutative Formel kann selbstverständlich nicht gelten.

\UnitStart{K6-5}{2}{§ 5. Beliebige Komplexmengen}{0}
\SecTitle{§ 5. Beliebige Komplexmengen.}
Um mit Hilfe unserer Produkte (und Potenzen) Mengen vorgeschriebener Art zu bilden, müssen wir diese Produkte noch eingehender untersuchen, namentlich feststellen, mit welchen Mengen sie konfinal und koinitial und welches die Charaktere ihrer Zerlegungen sind (\Go{de-K6-2}{§ 2}). Diese Untersuchung wird allgemeiner und zugleich einfacher, wenn wir eine ganz beliebige \emph{lexikographisch geordnete} Menge \(A\) von Komplexen
\[x=(\ldots,x_i,\ldots)\]
mit dem Argument \(J\) betrachten, wo \(x_i\) die Menge \(A_i\) durchläuft, also eine beliebige geordnete Teilmenge des ganzen Produkts \(\gP_i^J A_i\). Für zwei verschiedene Komplexe \(x,y\) von \(A\) wird also nur die lexikographische Vergleichbarkeit vorausgesetzt: d. h. die Menge der Stellen, wo \(x_i\neq y_i\), hat ein erstes Element \(i\) und es ist
\[\begin{aligned}&x_h=y_h\text{ für }h<i,\quad x_i\neq y_i,\\&x\lessgtr y\text{ für }x_i\lessgtr y_i.\end{aligned}\]
Wir nennen diese erste Differenzstelle wieder den \emph{kritischen Index} zwischen \(x\) und \(y\) und bezeichnen ihn mit
\[i=f(x,y)\text{ für }x<y.\]
Wir hatten festgestellt, daß für \(x<y<z\)
\[f(x,z)\leqq f(x,y),\quad f(x,z)\leqq f(y,z)\]
ist und in mindestens einer dieser Formeln das Gleichheitszeichen gilt.

Damit ist zunächst die durch ein bestimmtes Element \(x\) von \(A\) bewirkte Zerlegung
\[A=Y+\{x\}+Z\tag{1}\]
leicht darzustellen. Die zu \(Y\) gehörigen Komplexe \(y\) (\(y<x\)) scheiden sich nach dem kritischen Index \(i=f(y,x)\), und es sei \(Y^{(i)}\) die Menge der \(y\), für die \(f(y,x)=i\), natürlich \(Y^{(i)}=0\), wenn es kein solches \(y\) gibt. Da dann aus \(y\leqq y'\) immer \(f(y,x)\leqq f(y',x)\), aus \(f(y,x)>f(y',x)\) \NFolio{162}also \(y>y'\) folgt, so ist \(Y\) die Summe der Mengen \(Y^{(i)}\) in der Reihenfolge ihrer Indices. Für die \(z\) gilt Analoges, aber mit Zeichenumkehr; \(Z\) ist also die Summe der \(Z^{(i)}\) in umgekehrter Reihenfolge ihrer Indices oder in der Reihenfolge, welche die Indices in dem \emph{Exponenten} \(J^*=E\) haben. Danach ist
\[Y=\sum_i^J Y^{(i)},\quad Z=\sum_i^{J^*}Z^{(i)}.\tag{2}\]
Dieselben Formeln gelten, wenn \(x\) ein \emph{nicht zu \(A\) gehöriger}, aber mit allen Komplexen von \(A\) lexikographisch vergleichbarer Komplex ist, wobei nur an Stelle von (1) die Formel
\[A=Y+Z\tag{3}\]
tritt; \(Y\) ist die Menge der zu \(A\) gehörigen Komplexe \(y\), für die \(y<x\), \(Y^{(i)}\) derer, für die \(f(y,x)=i\), und entsprechend sind \(Z,Z^{(i)}\) erklärt.

Nach diesen Vorbemerkungen müssen wir die allgemeinste Form der Zerlegungen (3) von \(A\) in zwei Stücke feststellen, die wir beide von Null verschieden annehmen. Wir verabreden folgende Bezeichnung: ist \(G\) eine nichtverschwindende Teilmenge von \(J\), so sei
\[x_G=(\ldots,x_g,\ldots)\]
ein Komplex, der nur den Indices \(g\) von \(G\) Elemente \(x_g\) von \(A_g\) zuordnet, \(x_G\) also ein Element des Produkts \(\gP_g^G A_g\). Für \(G\subset J\) ist \(x_G\) nur ein \emph{Teilkomplex}, der im allgemeinen in verschiedenen Weisen zu einem \emph{vollen Komplex} \(x\) ergänzt werden kann (für \(G=J\) ist \(x_G=x\) schon ein voller Komplex). Die Menge der Komplexe von \(A\), die an den Stellen \(g\) die vorgeschriebenen Elemente \(x_g\) tragen (also der Komplexe \(u\), für die \(u_G=x_G\)), bezeichnen wir mit \([x_G]\).

Speziell verstehen wir jetzt unter \(G\) ein \emph{Anfangsstück} von \(J\). Es ist evident, daß für zwei Komplexe \(u<v\) von \(A\) auch die \emph{Anfangskomplexe} \(u_G,v_G\) lexikographisch vergleichbar sind und \(u_G\leqq v_G\) ist. Diese Anfangskomplexe von \(A,Y,Z\) bilden also wieder lexikographisch geordnete Komplexmengen \(A_G,Y_G,Z_G\), wobei \(y_G\leqq z_G\). Es können also die Mengen \(Y_G,Z_G\) höchstens ein Element gemein haben; haben sie eins gemein, so bezeichnen wir es mit \(x_G\) und nennen \(G\) etwa für den Augenblick ein \emph{ausgezeichnetes} Anfangsstück. Dann ist natürlich \(x_G\) das letzte \(y_G\) und das erste \(z_G\), \(y_G\leqq x_G\leqq z_G\). Der Leser mache sich diese Verhältnisse an der Zerlegung eines Lexikons in zwei Bände klar, wo man nach den gemeinsamen Anfangsbuchstaben der letzten Worte des ersten Bandes \NFolio{163}und der ersten Worte des zweiten Bandes zu fragen hat, um die Trennungsstelle beider Bände zu fixieren.

Ist \(F\) ein nichtverschwindendes Anfangsstück \(\subset G\) und \(G\) ein ausgezeichnetes Anfangsstück, so ist auch \(F\) eins, und zwar ist der Anfangskomplex \(x_F\) der Anfang von \(x_G\).

Bilden wir jetzt die Menge \(H\) aller Elemente von \(J\), die in mindestens einem ausgezeichneten Anfangsstück vorkommen, oder die Summe aller ausgezeichneten Anfangsstücke. Wir machen zunächst die allgemeinere Annahme \(H\supset 0\), setzen also die Existenz ausgezeichneter Anfangsstücke \(G\) voraus. Als Summe von Anfangsstücken ist \(H\) wieder ein Anfangsstück. Jedem Index \(h\) von \(H\) ist, da er zu einem \(G\) gehört, ein Element \(x_h\) (das für alle solche \(G\) dasselbe ist) zugeordnet, nämlich das entsprechende Element von \(x_G\). Der Komplex
\[x_H=(\ldots,x_h,\ldots)\]
dieser Elemente ist wieder mit allen entsprechenden Anfangskomplexen \(y_H,z_H\) lexikographisch vergleichbar und
\[y_H\leqq x_H\leqq z_H.\]
Denn wenn etwa nicht \(y_H=x_H\), also an irgend einer Stelle \(y_h\neq x_h\) ist, und \(G\) ein den Index \(h\) enthaltendes ausgezeichnetes Anfangsstück ist, so ist \(y_G\neq x_G\), also \(y_G<x_G\); die erste Differenzstelle der beiden letzten Komplexe ist auch die erste Differenzstelle zwischen \(y_H\) und \(x_H\), und zugleich \(y_H<x_H\).

Wir erhalten jetzt folgende Darstellung: die Komplexe \(y\) scheiden sich zunächst nach dem kritischen Index \(f(y_H,x_H)\), und es sei \(Y^{(h)}\) die Menge derer, für die \(f(y_H,x_H)=h\); dazu kommt noch eventuell, und zwar allen andern folgend, die Menge \(\bar{Y}\) derjenigen, für die \(y_H=x_H\). Analoges gilt für \(Z\). So wird
\[Y=\sum_h^H Y^{(h)}+\bar{Y},\quad Z=\bar{Z}+\sum_h^{H^*}Z^{(h)}.\tag{4}\]
Setzen wir noch
\[\bar{A}=\bar{Y}+\bar{Z}=[x_H],\tag{5}\]
das ist die Menge der mit \(x_H\) beginnenden Komplexe von \(A\).

Anscheinend ist hiermit nichts gewonnen, sondern nur die Zerlegung (3) auf (5) zurückgeführt; indessen ist leicht zu sehen, daß diese letzte einen ganz einfachen Charakter hat. Wir unterscheiden, ob eine der Mengen \(\bar{Y},\bar{Z}\) verschwindet oder nicht.

Wenn eine der genannten Mengen verschwindet, so kann sein
\[\bar{Y}=\bar{Z}=\bar{A}=0\tag{6}\] \NFolio{164}oder \(\bar{A}\) von Null verschieden und
\[\bar{Y}=0,\quad \bar{Z}=\bar{A}\tag{7}\]
oder
\[\bar{Y}=\bar{A},\quad \bar{Z}=0.\tag{8}\]
Hierzu bemerken wir: wenn \(\bar{Y}=0\) ((6) oder (7)), so ist
\[Y=\sum_h^H Y^{(h)}=\sum_h^{H_0}Y^{(h)},\]
wenn \(H_0\) die Menge der \(h\) bedeutet, denen nichtverschwindende \(Y^{(h)}\) entsprechen, also die Menge der wirklich vorhandenen Indices \(f(y_H,x_H)\). Es ist leicht zu sehen, daß dann \(H\) mit \(H_0\) konfinal ist und beide Mengen kein letztes Element haben. Denn für jedes \(h\) gibt es ein ausgezeichnetes Anfangsstück \(G\), dem es angehört und dazu ein \(y\) mit \(y_G=x_G\); da aber \(y_H<x_H\) (nicht \(=x_H\)), so ist \(f(y_H,x_H)>h\), es gibt also zu jedem \(h\) ein \(h_0>h\). Eine entsprechende Bemerkung ist über \(Z\) zu machen, falls \(\bar{Z}\) verschwindet.

Seien nun \(\bar{Y}\) und \(\bar{Z}\) beide von Null verschieden, so daß \(\bar{A}\) von der Zerlegung mit betroffen wird. Sind \(y,z\) zwei zugehörige Komplexe, für die also \(y_H=z_H=x_H\), so ist der kritische Index \(f(y,z)\) ein Element \(k\) des Endstücks \(K=J-H\) (\(J=H+K\)); es muß dann aber \(k\) das erste Element von \(K\) sein, da andernfalls sich noch weitere gemeinsame Anfangselemente ergäben und \(J^k\supset H\) noch ein ausgezeichnetes Anfangsstück wäre. Dieser Fall bedingt also, daß \(K\) ein erstes Element \(k\) hat und für die Komplexe von \(\bar{Y}\) und \(\bar{Z}\) \(f(y,z)=k\), also
\[y=(\ldots,x_h,\ldots,y_k,\ldots)\text{ und }z=(\ldots,x_h,\ldots,z_k,\ldots)\]
mit \(y_k<z_k\) ist. Wenn wir, für ein beliebiges Element \(a_k\) von \(A_k\), die Menge der mit
\[(\ldots,x_h,\ldots,a_k)=(x_H,a_k)\]
beginnenden Komplexe von \(A\) oder \(\bar{A}\) wieder durch Einschließung in eckige Klammern bezeichnen, so ist also
\[\bar{Y}=\sum_{a_k}^{Y_k}[x_H,a_k],\quad \bar{Z}=\sum_{a_k}^{Z_k}[x_H,a_k],\tag{9}\]
wobei
\[A_k=Y_k+Z_k\tag{10}\]
eine Zerlegung des Produktfaktors \(A_k\) in zwei von 0 verschiedene Stücke ist (die wegen der Möglichkeit des Verschwindens einiger Summanden in (9) im allgemeinen noch auf verschiedene Weise so gewählt werden können, daß alle wirklich vorkommenden \(y_k\) zu \(Y_k\) und alle wirklich vorkommenden \(z_k\) zu \(Z_k\) gehören).

\NFolio{165}Hier reiht sich endlich noch der bisher ausgeschlossene Fall an, daß gar kein ausgezeichnetes Anfangsstück existiert; man sieht dann, daß schon für das ganze \(J\) der zuletzt für \(K\) festgestellte Fall eintreten, also \(J\) ein erstes Element \(k\) besitzen und \(f(y,z)=k\) sein muß, womit wir die Zerlegung
\[Y=\sum_{a_k}^{Y_k}[a_k],\quad Z=\sum_{a_k}^{Z_k}[a_k]\tag{9'}\]
erhalten.

Wir geben für die damit beendigte Diskussion der Zerlegungen ein Beispiel, wo \(A\) aus Komplexen \(u=(u_0,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_\omega)\) mit dem Argument \(J=W(\omega+1)\) vom Typus \(\omega+1\) besteht; die Elemente sind Zahlen in natürlicher Ordnung. Dann bestehe \(Y\) aus den (von oben nach unten geordneten) Komplexen
\[\begin{gathered}(0,u,u,u,\ldots,u)\\(1,0,u,u,\ldots,u)\\(1,1,0,u,\ldots,u)\\(1,1,1,0,\ldots,u)\\\ldots\end{gathered}\]
wo die mit \(u\) bezeichneten Elemente keine Rolle spielen und beliebig (auch verschieden) gewählt werden können, \(Z\) aus den Komplexen
\[\begin{gathered}\ldots\\(1,1,1,2,\ldots,u)\\(1,1,2,u,\ldots,u)\\(1,2,u,u,\ldots,u)\\(2,u,u,u,\ldots,u).\end{gathered}\]

Hier ist, für jede natürliche Zahl \(n\), \(G=W(n)\) ein ausgezeichnetes Anfangsstück mit \(x_G=(1,\penalty300 1,\penalty300 \ldots,\penalty300 1)\); weiter ist \(H=W(\omega)\) und
\[x_H=(1,1,1,\ldots),\]
wobei zugleich der Fall (6) eintritt. Nimmt man in unsere Komplexmenge noch Komplexe auf, die mit \(x_H\) beginnen, so können diese, den Fällen (7), (8), (9) entsprechend, sämtlich zu \(Z\) oder sämtlich zu \(Y\) gerechnet oder auf beide Mengen verteilt werden.

Eine ähnliche Diskussion haben wir noch für die Zerlegungen \(A=A+0=0+A\) anzustellen, zur Beantwortung der Frage, mit welchen Mengen \(A\) konfinal und koinitial ist. Wir beschränken uns auf \(A=A+0\).

Ist wieder \(G\supset 0\) ein Anfangsstück von \(J\) und betrachten wir die Menge der Anfangskomplexe \(y_G\) für die Komplexe \(y\) von \(A\), so kann es sein, daß diese (lexikographisch geordnete) Menge ein \emph{letztes} \NFolio{166}Element \(x_G\) hat; wir nennen dann wieder \(G\) ein ausgezeichnetes Anfangsstück. Nehmen wir wieder zunächst an, daß es solche \(G\) gebe, so gelangen wir wie vorhin zu ihrer Summe \(H\) und einem Komplex \(x_H\) derart, daß stets \(y_H\leqq x_H\), ferner zu der Darstellung
\[A=\sum_h^H A^{(h)}+\bar{A},\quad \bar{A}=[x_H],\tag{10}\]
wo \(A^{(h)}\) die Menge der Komplexe \(y\) von \(A\) ist, für die \(f(y_H,x_H)=h\), und \(\bar{A}\) die Menge derer, die mit \(x_H\) beginnen \((y_H=x_H)\). Wir setzen wieder \(J=H+K\).

Hat \(A\) ein letztes Element \(x\), so ist \(J\) selbst ein ausgezeichnetes Anfangsstück, \(H=J\), \(x_H=x\), und \(\bar{A}\) besteht aus dem einen Element \(x\).

Hat \(A\) kein letztes Element, so kann \(\bar{A}\) Null oder von Null verschieden sein. Ist \(\bar{A}=0\), so haben wir
\[A=\sum_h^H A^{(h)}=\sum_h^{H_0}A^{(h)},\tag{11}\]
wo in der letzten Schreibung die nichtverschwindenden Summanden hervorgehoben sind, also \(H_0\) die Menge der wirklich vorhandenen kritischen Indices \(f(y_H,x_H)\) ist. Genau wie vorhin ergibt sich, daß \(H\) mit \(H_0\) konfinal und jede dieser Mengen ohne letztes Element ist. Danach ist, wie wir im Interesse eines nachher auszusprechenden Satzes hervorheben, in diesem Fall \(A\) mit einer zu \(H_0\subseteqq J\) ähnlichen Menge konfinal.\Fn{Eine Summe \(\sum_i^J A_i\) mit nichtverschwindenden Summanden ist, wenn \(J\) kein letztes Element hat, mit einer zu \(J\) ähnlichen Menge konfinal (eine solche erhält man, wenn man aus jedem \(A_i\) ein Element auswählt); andernfalls ist sie natürlich mit dem letzten Summanden konfinal.}

Ist \(\bar{A}\) von Null verschieden (und ohne letztes Element), so ist sicher \(K\) von Null verschieden, da zwei Komplexe von \(\bar{A}\) einen nicht zu \(H\) gehörigen kritischen Index haben. Wir müssen hier noch unterscheiden, ob \(K\) ein erstes Element hat oder nicht.

Hat \(K\) ein erstes Element \(k\), so ist wieder, analog zu (9),
\[\bar{A}=\sum_{a_k}^{A_k}[x_H,a_k]=\sum_{a_k}^{A_{k0}}[x_H,a_k],\tag{12}\]
und die Menge \(A_{k0}\) der Elemente \(a_k\), denen nichtverschwindende Summanden entsprechen, kann kein letztes Element haben, da sonst \(H+\{k\}\) ein ausgezeichnetes Anfangsstück wäre; \(A\) ist also jetzt mit einer zu \(A_{k0}\subseteqq A_k\) ähnlichen Menge konfinal.

Hat \(K\) kein erstes Element, so sei \(x\) ein beliebiger Komplex von \(\bar{A}\) und \(K_0\) die Menge der kritischen Indices \(f(x,z)\) für \(z>x\). \NFolio{167}Dann ist (wie übrigens auch im vorigen Falle) \(K\) mit \(K_0\) koinitial; denn andernfalls hätte \(K\) ein nichtverschwindendes Anfangsstück \(L\), in dem kein \(f(x,z)\) liegt, es würde also \(z_{H+L}=x_{H+L}\) und \(H+L\) ein ausgezeichnetes Anfangsstück von \(J\) sein. Demnach hat \(K_0\) kein erstes Element, die umgekehrte Menge \(K_0^*\) kein letztes, und aus der Darstellung (1) mit
\[Z=\sum_i^{J^*}Z^{(i)}=\sum_i^{K_0^*}Z^{(i)}\tag{13}\]
folgt jetzt, daß \(A\) mit einer zu \(K_0^*\subseteqq J^*\) ähnlichen Menge konfinal ist.

Schließlich ist wieder in dem bisher beiseite gelassenen Fall, daß gar kein ausgezeichnetes Anfangsstück existiert, evident, daß dann für das ganze Argument \(J\) einer der zuletzt für \(K\) festgestellten Fälle eintreten muß; entweder hat also \(J\) ein erstes Element \(k\) und es ist
\[A=\sum_k^{A_k}[a_k]\text{\Sic{h17}}\tag{12'}\]
oder \(J\) hat kein erstes Element und die Formel (13) tritt in Kraft. Unsere letzte Diskussion hat also den Satz ergeben:

\emph{Eine beliebige lexikographisch geordnete Komplexmenge mit dem Argument \(J\) und den Faktoren \(A_i\)} (d. h. eine geordnete Teilmenge des Produkts \(\gP_i^J A_i\)) \emph{ist stets mit einer Menge konfinal, die mit einer Teilmenge entweder des Arguments \(J\) oder des Exponenten \(J^*=E\) oder eines Faktors \(A_i\) ähnlich ist.}

Man kann darin ohne sonstige Änderung das Wort konfinal durch koinitial ersetzen.

Natürlich können mehrere dieser drei Fälle gleichzeitig eintreten, z. B. alle drei, wenn \(A\) ein letztes Element hat.

Wir geben wieder drei einfache Beispiele, wo \(A\) vom Typus \(\omega\) und im Falle \((\alpha)\) mit dem Argument \(W(\omega)\), im Falle \((\beta)\) mit dem Exponenten \(W(\omega)\), im Falle \((\gamma)\) mit einem Faktor \(W(\omega)\) ähnlich ist.
\[\begin{array}{ccc}(\alpha)&(\beta)&(\gamma)\\(0,0,0,0,\ldots)&(\ldots,0,0,0,0)&(7,2,0,\ldots)\\(1,0,0,0,\ldots)&(\ldots,0,0,0,1)&(7,2,1,\ldots)\\(1,1,0,0,\ldots)&(\ldots,0,0,1,0)&(7,2,2,\ldots)\\(1,1,1,0,\ldots)&(\ldots,0,1,0,0)&(7,2,3,\ldots)\\(1,1,1,1,\ldots)&(\ldots,1,0,0,0)&(7,2,4,\ldots)\\\ldots&\ldots&\ldots\end{array}\]
Der Komplex \(x_H\) ist bei \((\alpha)\) \((1,\penalty300 1,\penalty300 1,\penalty300 1,\penalty300 \ldots)\), bei \((\gamma)\) \((7,2)\), bei \((\beta)\) ist kein ausgezeichnetes Anfangsstück vorhanden.

\UnitStart{K6-6}{2}{§ 6. Zerlegungen von Produkten}{0}
\NFolio{168}\SecTitle{§ 6. Zerlegungen von Produkten.}
Die Betrachtungen des vorigen Paragraphen lassen sich nun leicht auf den Fall anwenden, daß die Menge \(A\) ein Produkt
\[A=\gP_i^J(A_i,a_i)_\xi\]
vom Grade \(\xi\) mit dem Hauptkomplex \(a=(\ldots,a_i,\ldots)\) ist, also aus nur solchen und allen solchen Komplexen \(x\) besteht, die mit \(a\) für \(\omega_\xi\) kongruent sind. Alle Mengen, die in den Formeln des \Go{de-K6-5}{§ 5} auftraten, sind von einer der folgenden drei Formen:

\((\alpha)\) \([x_H]=\) Menge der Komplexe von \(A\) mit gegebenem Anfang \(x_H=(\ldots,x_h,\ldots)\), wo \(H\) ein nichtverschwindendes Anfangsstück von \(J\) ist.

\((\beta)\) \(Y^{(h)}=\) Menge der Komplexe \(y\) von \(A\), für die \(y_H<x_H\) und der kritische Index \(f(y_H,x_H)=h\) ist;

\((\gamma)\) \(Z^{(h)}=\) Menge der Komplexe \(z\) von \(A\), für die \(z_H>x_H\) und der kritische Index \(f(x_H,z_H)=h\) ist.

Diese Mengen sind übrigens wohldefiniert (nur vielleicht Null), wenn man auch über \(x_H\) gar nichts voraussetzt; um aber zwecklose Allgemeinheit zu vermeiden, nehmen wir in den Fällen \((\beta)\) und \((\gamma)\) an, daß für jedes Element \(h\) von \(H\) mindestens ein Komplex in \(A\) vorhanden sei, der an den Stellen \(\leqq h\) mit \(x_H\) übereinstimmt. Bezeichnet man die Menge dieser Stellen mit \(G\), die der Stellen \(i>h\) mit \(L\), setzt also
\[J=G+L,\quad G=J^h+\{h\},\quad L=J_h,\tag{1}\]
so wird also \([x_G]\) von Null verschieden angenommen.

Alle diese Mengen resp. ihre Typen sind nun einfach anzugeben. Zur Abkürzung setzen wir für eine nichtverschwindende Teilmenge \(K\) von \(J\)
\[A(K)=\gP_k^K(A_k,a_k)_\xi;\tag{2}\]
das ist also das Produkt nur über die Faktoren \(A_k\) erstreckt, oder die Menge der lexikographisch geordneten Teilkomplexe
\[u_K=(\ldots,u_k,\ldots),\]
die mit \(a_K\) für \(\omega_\xi\) kongruent sind. Um nicht Ausnahmefälle immer besonders erwähnen zu müssen, definieren wir, für \(K=0\), \(A(0)\) als eine Menge aus einem einzigen Element oder vom Typus 1, ähnlich wie eine Potenz mit dem Exponenten 0 gleich 1 gesetzt wird.

\((\alpha)\) Einen mit \(x_H\) beginnenden Komplex in \(A\) gibt es nur, wenn \(x_H\) mit \(a_H\) für \(\omega_\xi\) kongruent ist. Also ist
\[[x_H]=0\quad\text{ für }x_H\not\equiv a_H(\omega_\xi),\]
d. h. sobald die Menge der Differenzstellen zwischen \(x_H\) und \(a_H\) \NFolio{169}nicht wohlgeordnet und \(<\omega_\xi\) ist; sei es nun, daß sie wohlgeordnet und \(\geqq\omega_\xi\) oder nicht einmal wohlgeordnet ist.

Ist aber \(x_H\equiv a_H(\omega_\xi)\), so gibt es in \(A\) Komplexe, die mit \(x_H\) beginnen, und zwar bilden sie ein Produkt wie \(A\) selbst, nur daß die Faktoren \(A_h\) durch Mengen \(\{x_h\}\) ersetzt sind, die aus je einem festen Element bestehen. Setzt man
\[J=H+K,\]
so lehrt die Anwendung des assoziativen Gesetzes, daß dies Produkt mit \(\gP_k^K(A_k,a_k)\)\Sic{h18} ähnlich ist, also
\[[x_H]\simeq A(K)\text{ für }x_H\equiv a_H(\omega_\xi).\]
Die zunächst stillschweigend gemachte Voraussetzung \(K\supset 0\) ist nach der obigen Verabredung entbehrlich, da für \(K=0\) \((H=J)\) \(x_H=x\) ein voller zu \(A\) gehöriger Komplex wird, also beide Seiten der Formel sich auf Mengen mit einem Element reduzieren.

\((\beta)\) Die Mengen \(Y^{(h)}\) und \(Z^{(h)}\) hängen von den durch die Elemente \(x_h\) bewirkten Zerlegungen
\[A_h=Y_h+\{x_h\}+Z_h\]
ab. Da wir, mit den Bezeichnungen (1), \([x_G]\supset 0\), also \(x_G\equiv a_G(\omega_\xi)\) angenommen haben, so besteht die Menge \(Y^{(h)}\) aus den Komplexen, die an den Stellen vor \(h\) mit \(x_H\) übereinstimmen, an der Stelle \(h\) ein (zu \(Y_h\) gehöriges) Element \(y_h<x_h\) tragen und des weiteren beliebig verlaufen, natürlich unter der Einschränkung \(y\equiv a(\omega_\xi)\). Die Menge dieser \(y\) bildet wieder ein Produkt wie \(A\), worin nur \(A_h\) durch \(Y_h\) und die früheren Faktoren durch Mengen aus einem Element ersetzt sind. Nach dem assoziativen Gesetz erhält man also
\[Y^{(h)}\simeq A(L)\cdot Y_h=A(J_h)\cdot Y_h,\]
wobei der erste Faktor ein Produkt über die zu \(h\) gehörige \emph{Endstrecke} \(J_h\) ist. Der zweite Faktor kann natürlich verschwinden (wenn \(x_h\) das erste Element von \(A_h\) ist) und damit auch \(Y^{(h)}\) zum Verschwinden bringen.

\((\gamma)\) Ebenso ist
\[Z^{(h)}\simeq A(L)\cdot Z_h=A(J_h)\cdot Z_h.\]

Für die Typen dieser Mengen sind die entsprechenden kleinen griechischen Buchstaben zu verwenden. Der Typus des ganzen Produkts war, wenn wir wie früher die durch die Hauptelemente bewirkten Zerlegungen mit
\[A_i=B_i+\{a_i\}+C_i\]
bezeichnen, gleich
\[\alpha=\gP_i^J(\beta_i+1+\gamma_i)_\xi\] \NFolio{170}gesetzt worden; für die Teilprodukte ist
\[\alpha(K)=\gP_k^K(\beta_k+1+\gamma_k)_\xi\text{ resp. }\alpha(0)=1.\tag{3}\]
Nach den Formeln in \Go{de-K6-5}{§ 5} und den jetzt gewonnenen hat nunmehr jede Zerlegung
\[\alpha=\eta+\zeta\]
in zwei von Null verschiedene Summanden folgende Form. Es entspricht ihr ein Anfangsstück \(H\) von \(J=H+K\) mit den Zerlegungen
\[\alpha_h=\eta_h+1+\zeta_h\]
und dann ist
\[\begin{aligned}\eta&=\sum_h^H\alpha(J_h)\eta_h+\overline{\eta},\\\zeta&=\overline{\zeta}+\sum_h^{H^*}\alpha(J_h)\zeta_h,\end{aligned}\]
wobei \emph{entweder}
\[\overline{\eta}=\overline{\zeta}=0\quad\text{ für }x_H\not\equiv a_H(\omega_\xi),\tag{a}\]
\emph{oder} für \(x_H\equiv a_H(\omega_\xi)\) einer der folgenden drei Fälle eintritt:
\[\overline{\eta}=0,\quad\overline{\zeta}=\alpha(K);\tag{b}\]
\[\overline{\eta}=\alpha(K),\quad\overline{\zeta}=0;\tag{c}\]
\[\overline{\eta}=\alpha(J_k)\eta_k,\quad\overline{\zeta}=\alpha(J_k)\zeta_k.\tag{d}\]
Der letzte Fall setzt \(k\) als erstes Element von \(K\) und eine Zerlegung
\[\alpha_k=\eta_k+\zeta_k\]
in zwei von Null verschiedene Summanden voraus. Endlich kann hierbei noch \(H=0\) und
\[\eta=\alpha(J_k)\eta_k,\quad\zeta=\alpha(J_k)\zeta_k\]
sein, mit \(k\) als erstem Element von \(J\).

Wir hatten bemerkt, daß im Falle \(\overline{\eta}=0\)
\[\eta=\sum_h^H\alpha(J_h)\eta_h=\sum_h^{H_0}\alpha(J_h)\eta_h\]
(letztere Schreibweise mit nichtverschwindenden Summanden) ist, wobei \(H\) mit \(H_0\) konfinal und ohne letztes Element ist; da hierbei \(\eta\) mit dem Typus von \(H_0\) konfinal ist, so sind also, für \(\overline{\eta}=0\), \(\eta\) und \(H\) mit derselben regulären Anfangszahl konfinal. Für \(\overline{\zeta}=0\) sind \(\zeta^*\) und \(H\) mit derselben regulären Anfangszahl konfinal.

Der Fall \(\overline{\eta}=\overline{\zeta}=0\) setzt \(x_H\not\equiv a_H(\omega_\xi)\) voraus. Da aber für jedes Anfangsintervall \(G=\{\ldots,h\}\) von \(H\) noch \(x_G\equiv a_G(\omega_\xi)\) ist, so muß die Menge \(H_{ax}\) der Stellen, wo \(x_i\neq a_i\), wohlgeordnet und vom Typus \(\omega_\xi\) sein; denn jeder ihrer Abschnitte ist wohlgeordnet und \(<\omega_\xi\), sie selbst also wohlgeordnet und \(\leqq\omega_\xi\), in diesem Falle also \(=\omega_\xi\). Überdies ist, wie leicht einzusehen, \(H\) mit \(H_{ax}\) konfinal, \NFolio{171}also \(H\) mit \(\omega_\xi\) konfinal, demnach \(\eta\) und \(\zeta^*\) mit \(\omega_\xi\) konfinal, so daß dieser Fall stets eine Lücke vom Charakter \(c_{\xi\xi}\) definiert.

Für die durch einen vollen Komplex \(x\equiv a(\omega_\xi)\) bewirkte Zerlegung schreiben wir lieber, wie schon früher,
\[\begin{gathered}\alpha=\eta+1+\zeta,\\\eta=\sum_i^J\alpha(J_i)\eta_i,\quad\zeta=\sum_i^{J^*}\alpha(J_i)\zeta_i.\end{gathered}\]
Insbesondere bewirkt der Hauptkomplex \(a\) die Zerlegung
\[\begin{aligned}\alpha&=\beta+1+\gamma\\&=\sum_i^J\alpha(J_i)\beta_i+1+\sum_i^{J^*}\alpha(J_i)\gamma_i,\end{aligned}\]
die man in gewissem Sinne als eine \emph{Rekursionsformel} für Produkte ansehen kann, da das ganze Produkt \(\alpha=\alpha(J)\) auf Teilprodukte über Endstrecken \(\alpha(J_i)\) zurückgeführt wird; freilich ist dies cum grano salis zu verstehen, da ja \(J_i\) sozusagen nicht einfacher als \(J\) selbst ist und z. B. alle \(J_i\) mit \(J\) ähnlich sein können.

Es gibt aber einen wichtigen Fall, in dem die Rekursionsformel wirklich als solche wirkt, nämlich den Fall eines \emph{wohlgeordneten Exponenten}, der seinerseits wieder den Fall der \emph{\Name{Cantor}schen Produkte} (\Go{de-K5-4}{Kap. V, § 4}) als Spezialfall einschließt. Machen wir folgende Annahmen:

(A) Der Exponent \(E=J^*\) ist wohlgeordnet.

Wir können dann den Grad \(\xi\) weglassen, da die Produkte aller Grade mit dem Maximalprodukt übereinstimmen. Führen wir statt der Argumente die Exponenten ein, wobei der Endstrecke \(J_i\) als inverse Menge die Anfangsstrecke oder der Abschnitt \(E^i\) entspricht, und das Produktzeichen \(\gP\) durch \(\prod\) zu ersetzen ist, so hat man
\[\begin{aligned}\beta&=\sum_i^{E^*}\prod_k^{E^i}(\beta_k+1+\gamma_k)\cdot\beta_i,\\\gamma&=\sum_i^{E}\prod_k^{E^i}(\beta_k+1+\gamma_k)\cdot\gamma_i.\end{aligned}\]
Sei \(E\) vom Typus \(h\) und speziell\Fn{Um nicht neue Buchstaben einzuführen, verstehen wir also jetzt unter \(h>i>k\) Ordnungszahlen.}
\[\begin{aligned}E&=W(h)=\{0,1,\ldots,i,\ldots\},\quad(i<h)\\E^i&=W(i)=\{0,1,\ldots,k,\ldots\}.\quad(k<i)\end{aligned}\]
Indem wir die Zerlegungen \(\beta_i+1+\gamma_i\) als gegeben ansehen, wollen \NFolio{172}wir die auftretenden Produkte in ihrer Abhängigkeit vom Exponenten kurz mit
\[f(i)=\Pi_k^{W(i)}(\beta_k+1+\gamma_k)=(\beta_0+1+\gamma_0)(\beta_1+1+\gamma_1)\ldots(\beta_k+1+\gamma_k)\ldots,\]
das ganze Produkt analog mit \(f(h)\) bezeichnen. Wir haben also
\[\begin{gathered}f(h)=\beta+1+\gamma,\\\beta=\sum_i^{W(h)^*}f(i)\beta_i,\quad\gamma=\sum_i^{W(h)}f(i)\gamma_i\end{gathered}\]
oder
\[\begin{aligned}\beta&=\ldots+f(i)\beta_i+\ldots+f(1)\beta_1+f(0)\beta_0,\\\gamma&=f(0)\gamma_0+f(1)\gamma_1+\ldots+f(i)\gamma_i+\ldots\end{aligned}\]
(wobei \(f(0)=1\)).

(B) Alle Hauptelemente sind die ersten Elemente ihrer Mengen.

Es sind also alle \(\beta_i=0\) und es handelt sich um die Produkte
\[f(i)=\Pi_k^{W(i)}(0+1+\gamma_k)=(0+1+\gamma_0)(0+1+\gamma_1)\ldots(0+1+\gamma_k)\ldots\]
Dann ist auch \(\beta=0\) und
\[f(h)=1+\sum_i^{W(h)}f(i)\gamma_i.\tag{4}\]

(C) Alle Faktoren sind wohlgeordnet.

Die \(\alpha_i=1+\gamma_i\) sind also Ordnungszahlen. Durch Induktion folgt aus (4), daß dann auch die Produkte \(f(h)\) Ordnungszahlen sind. Ferner ist nach den Betrachtungen \Go{de-f-107}{S. 107} \(f(h)\) die erste Zahl, die \(\geqq\) sämtlichen Zahlen
\[\begin{aligned}1+\sum_k^{W(i+1)}f(k)\gamma_k&=1+\sum_k^{W(i)}f(k)\gamma_k+f(i)\gamma_i\\&=f(i)+f(i)\gamma_i=f(i)\alpha_i\end{aligned}\]
ist, und dies ist genau die Definition der \Name{Cantor}schen Produkte
\[\Pi_i^{W(h)}\alpha_i=\alpha_0\alpha_1\ldots\alpha_i\ldots\]

Also: \emph{die \Name{Cantor}schen Produkte sind Maximalprodukte mit wohlgeordnetem Exponenten, wohlgeordneten Faktoren und deren ersten Elementen als Hauptelementen.}

Speziell: \emph{die \Name{Cantor}schen Potenzen sind Maximalpotenzen mit wohlgeordnetem Exponenten, wohlgeordneter Basis und deren erstem Element als Hauptelement.}

\UnitStart{K6-7}{2}{§ 7. Potenzen mit wohlgeordnetem Argument}{0}
\SecTitle{§ 7. Potenzen mit wohlgeordnetem Argument.}
Der Fall wohlgeordneten Arguments ist das Gegenstück zum Fall eines wohlgeordneten Exponenten. Während dieser nur Produkte \NFolio{173}vom Grade 0 zuläßt, die gleichzeitig Maximalprodukte sind, bietet jener wie der allgemeine Fall beliebigen Arguments in den Produkten verschiedener Grade (die schließlich bei hinlänglich hohem Grade Vollprodukte werden) eine reichere Auswahl konstruierbarer Typen; dementsprechend ist allerdings auch die Diskussion in viele Einzelfälle verzweigt. Hier eröffnet sich auch die Möglichkeit, \emph{dichte} Mengen aus undichten, ja zerstreuten Faktoren zu bilden, z. B. aus endlichen oder aus solchen, die aus wohlgeordneten Mengen und deren Umkehrungen zusammengesetzt sind; denn dazu müssen jedenfalls Argumente ohne letztes Element verwendet werden.\Fn{Hat das Argument ein letztes Element \(l\), so ist das Produkt \(A\) nach dem assoziativen Gesetz mit \(A_l\cdot A'\) ähnlich, wo \(A_l\) der dem Index \(l\) entsprechende Faktor ist, hat also Stücke, die mit \(A_l\) ähnlich sind, und kann, falls \(A_l\) nicht aus einem Element besteht, nur dicht sein, wenn \(A_l\) dicht ist.} Wir können sogar gewisse \emph{Homogenitätseigenschaften} erzielen, wie wir sie an der Menge der reellen oder rationalen Zahlen beobachten und von dort auf den Raum der Geometrie übertragen, Eigenschaften, die aussagen, daß diese Gebilde gewisse Transformationen gestatten. Für allgemeine geordnete Mengen, deren Elemente nicht wie Zahlen solchen Verknüpfungen wie Addition usw. unterworfen werden können, müssen wir erst einmal sagen, was wir unter homogen verstehen wollen. Wir nennen eine von Null verschiedene Menge \emph{homogen, wenn sie mit allen ihren Strecken ähnlich ist.} Offenbar genügt dazu die Bedingung, daß sie mit allen ihren Anfangs- und Endstrecken ähnlich ist; denn dann ist sie auch mit allen Endstrecken von Anfangsstrecken (oder umgekehrt), d. h. mit allen Mittelstrecken ähnlich. Die Typen \(\eta\) und \(\lambda\) (der Menge der rationalen und reellen Zahlen) sind die einfachsten Beispiele homogener Typen. Es versteht sich von selbst, daß eine homogene Menge weder ein erstes noch letztes Element noch benachbarte Elemente hat, also offen und dicht ist. Allgemeiner wollen wir noch eine Menge aus mehr als zwei Elementen \emph{isomer} nennen, \emph{wenn alle ihre Mittelstrecken ähnlich sind.} Eine isomere Menge ist dicht, braucht aber nicht offen zu sein. Jede Mittelstrecke einer isomeren Menge ist homogen. Isomere Typen sind z. B. \(1+\eta\), \(1+\eta+1\), \(\eta\omega_1\), \((1+\lambda)\omega_1\) u. dgl.

Wir wollen unsere Betrachtung nur unter verschiedenen spezialisierenden Voraussetzungen durchführen. Zunächst beschränken wir uns auf \emph{Potenzen}
\[A=(M,m)_\xi^{J^*};\]
der Typus \(\mu\) der Basis \(M\) erfahre durch irgend ein Element die Zerlegung
\[\mu=\pi+1+\varrho,\] \NFolio{174}insbesondere durch das Hauptelement \(m\) und durch irgend ein Element \(n\neq m\) die Zerlegungen
\[\mu=\pi_m+1+\varrho_m,\quad\mu=\pi_n+1+\varrho_n.\]
Das Argument \(J\) nehmen wir vom Typus einer regulären Anfangszahl \(\omega_\sigma\) an und zwar direkt
\[J=W(\omega_\sigma)=\{0,1,\ldots,i,\ldots\}\quad(i<\omega_\sigma),\]
so daß die Potenz vom Typus ist
\[\alpha=(\pi_m+1+\varrho_m)_\xi^{\omega_\sigma^*}.\]
Wenn dabei \(\omega_\sigma<\omega_\xi\) wäre, so würde es sich um eine Vollpotenz handeln, die weniger Interesse bietet; wir setzen daher \(\omega_\sigma\geqq\omega_\xi\) voraus.

Da jedes Endstück \(K\) von \(J\), falls es nicht verschwindet, wieder vom Typus \(\omega_\sigma\) ist\Fn{Wir erwähnten schon \Go{de-f-126}{S. 126}, daß diese Eigenschaft nicht allein den Anfangszahlen zukommt.}, so ist für ein solches \(\alpha(K)=\alpha\), insbesondere für jede Endstrecke \(\alpha(J_i)=\alpha\). Für die durch einen Komplex \(x\) von \(A\) bewirkte Zerlegung erhalten wir also
\[\begin{gathered}\alpha=\eta+1+\zeta,\\\eta=\sum_i^J\alpha\eta_i=\alpha\sum_i^J\eta_i,\quad\zeta=\sum_i^{J^*}\alpha\zeta_i=\alpha\sum_i^{J^*}\zeta_i,\end{gathered}\tag{1}\]
wobei \(\mu=\eta_i+1+\zeta_i\) die durch \(x_i\) bewirkte Zerlegung ist. Insbesondere bewirkt der Hauptkomplex \(a=(m,m,\ldots)\) die Zerlegung
\[\begin{gathered}(\eta_i=\pi_m,\quad\zeta_i=\varrho_m)\\\alpha=\alpha\pi_m\omega_\sigma+1+\alpha\varrho_m\omega_\sigma^*,\end{gathered}\tag{2}\]
die hier allerdings keine „Rekursionsformel“ mehr ist (vgl. \Go{de-f-171}{S. 171}).

Unter den sonstigen Zerlegungen betrachten wir zunächst solche durch einen Teilkomplex
\[x_H=(n,n,\ldots),\]
wo \(H=W(\omega_\xi)\) und alle \(x_h=n\neq m\) sind. Da \(x_H\) mit \(a_H=(m,m,\ldots)\) nicht für \(\omega_\xi\) kongruent ist, also kein mit \(x_H\) beginnender Komplex in \(A\) existiert, während für jedes Anfangsintervall \(G=W(h+1)\) noch \(x_G\equiv a_G(\omega_\xi)\) ist, so bestimmt \(x_H\) die Zerlegung analog zu (2)
\[\alpha=\alpha\pi_n\omega_\xi+\alpha\varrho_n\omega_\xi^*.\tag{3}\]
Hieraus folgt z. B.
\[\alpha\pi_n+\alpha=\alpha\pi_n(1+\omega_\xi)+\alpha\varrho_n\omega_\xi^*=\alpha,\]
dasselbe gilt aber nach (2) auch von \(\pi_m\). So erhält man für jedes \(\pi\) und ebenso jedes \(\varrho\)
\[\alpha(\pi+1)=\alpha(1+\varrho)=\alpha.\tag{4}\] \NFolio{175}Überdies ist nach dem assoziativen Gesetz \(\alpha=\alpha\mu\); ist \(\nu\) der Typus irgend einer Mittelstrecke \(M_p^r\), also \(\mu=\pi_p+1+\nu+1+\varrho_r\), so folgt daraus noch
\[\alpha(1+\nu+1)=\alpha.\tag{5}\]
\(\alpha\) bleibt also nach (4) und (5) bei Multiplikation mit jedem geschlossenen \emph{Intervall} der Basis (Strecke plus Endpunkten) unverändert.

Ist \(\pi\) von Null verschieden, so kann man setzen \(\pi=\pi'+1+\nu'\) und findet
\[\alpha\pi=\alpha(\pi'+1)+\alpha\nu'=\alpha+\alpha\nu'\]
oder für eine beliebige Mittelstrecke \(\nu\)
\[\alpha\pi=\alpha(1+\nu+1)+\alpha\nu'=\alpha(1+\nu)+\alpha\pi.\]
Es ist also, wenn \(\nu\) eine beliebige Mittelstrecke, \(\pi\) eine nichtverschwindende Anfangsstrecke, \(\varrho\) eine nichtverschwindende Endstrecke bedeutet,
\[\alpha\pi=\alpha(1+\nu+\pi),\quad\alpha\varrho=\alpha(\varrho+\nu+1).\tag{6}\]

Ist ferner \(\omega_\tau\) eine reguläre Anfangszahl \(<\omega_\xi\), so folgt aus (3) ähnlich wie soeben, wegen \(\omega_\tau+\omega_\xi=\omega_\xi\),
\[\alpha\pi_n\omega_\tau+\alpha=\alpha\pi_n(\omega_\tau+\omega_\xi)+\alpha\varrho_n\omega_\xi^*=\alpha.\]
Wir schließen daraus, daß von den niedrigsten Fällen \(\omega_\xi=\omega_0\) und \(\omega_\xi=\omega_1\) abgesehen, \(\alpha\) sicher nicht homogen sein kann, wenn \(m\) das erste Element der Basis \(M\) ist. Denn dann ist der Hauptkomplex \(a\) das erste Element der Potenz \(A\) \((\pi_m=0,\ \alpha=1+\alpha\varrho_m\omega_\sigma^*)\) und die eben gefundene Zerlegung
\[\alpha=\alpha\pi_n\omega_\tau+1+\alpha\varrho_m\omega_\sigma^*\]
zeigt, daß es Elemente von \(A\) gibt, deren Anfangsstrecke mit \(\omega_\tau\) konfinal ist\Fn{Man wende die Anmerkung \Go{de-f-166}{S. 166} auf ein Produkt an. Hier ist \(\pi_n\) ja sicher von 0 verschieden.}, also \(\omega_\tau\)-Elemente für jedes reguläre \(\omega_\tau<\omega_\xi\). Das widerstreitet für \(\omega_\xi>\omega_1\) der Homogenität, die doch gleiche Charaktere aller Elemente fordert. (Nur in den Fällen \(\omega_\xi=\omega_0,\omega_1\) ist auch \(m\) als erstes oder letztes Element der Basis brauchbar, und man kann mit Hilfe unserer Potenzen oder ihrer Mittelstrecken homogene Typen konstruieren, deren Elemente einen der Charaktere \(c_{00}\), \(c_{01}\), \(c_{10}\), \(c_{11}\) haben, wie ich andernorts ausgeführt habe.)

Wir nehmen also jetzt weiter an, \emph{daß} \(m\) \emph{weder das erste noch das letzte Element der Basis sei.} In (1) sind nun, weil \(x\equiv a(\omega_\xi)\) sein muß, alle \(x_i=m\), \(\eta_i=\pi_m\), \(\zeta_i=\varrho_m\) bis auf eine Menge von Stellen, die vom Typus \(<\omega_\xi\leqq\omega_\sigma\) ist; insbesondere sind auch bis auf eine solche Ausnahmemenge \(\eta_i\), \(\zeta_i\) von Null verschieden und daher \(\eta\) mit \(\omega_\sigma\) konfinal, \(\zeta\) mit \(\omega_\sigma^*\) koinitial. \emph{Jedes Element} \NFolio{176}\emph{unserer Menge \(A\) hat also denselben symmetrischen Charakter \(c_{\sigma\sigma}\).}

Sodann ergibt sich jetzt durch folgende Schlüsse die \emph{Isomerie} von \(A\). In (1) bilden die nichtverschwindenden \(\eta_i\) eine Menge vom Typus \(\omega_\sigma\) und wir können daher, mit Ersetzung des Argumentes durch ein ähnliches, sämtliche \(\eta_i\) von Null verschieden annehmen. Dann ist nach (6), wenn \(\nu\) eine beliebige, festgewählte Mittelstrecke von \(\mu\) bedeutet (man kann z. B. \(\nu=0\) setzen, wenn die Basis benachbarte Elemente hat)
\[\alpha\eta_i=\alpha(1+\nu+\eta_i).\]
Der Anfang der Summe \(\sum_i^J\alpha\eta_i\) ist demnach, weil \(\alpha(\eta_i+1)=\alpha\),
\[\begin{aligned}\sum_i^{W(\omega)}\alpha\eta_i&=\alpha(1+\nu+\eta_0+1+\nu+\eta_1+1+\nu+\eta_2+\ldots)\\&=\alpha(1+\nu+1+\nu+1+\nu+\ldots)\\&=\alpha(1+\nu)\omega\end{aligned}\]
und die ganze Summe, die ja nach dem assoziativen Gesetz in lauter solche Teilsummen mit den Argumenten \(W(i\omega+\omega)-W(i\omega)\)\Sic{h19} zerlegt werden kann, ergibt sich so gleich \(\alpha(1+\nu)\omega\omega_\sigma\) oder
\[\sum_i^J\alpha\eta_i=\alpha(1+\nu)\omega_\sigma\]
(was auch für \(\omega_\sigma=\omega\) richtig bleibt). Man sieht, daß hier die \(\eta_i\) eliminiert sind und daß alle Anfangsstrecken und Endstrecken von \(\alpha\) die gleichen Typen
\[\beta=\alpha(1+\nu)\omega_\sigma,\quad\gamma=\alpha(\nu+1)\omega_\sigma^*\tag{7}\]
haben. Danach sind auch die Mittelstrecken als Endstrecken von Anfangsstrecken (oder umgekehrt) leicht darzustellen. Eine Endstrecke des Produkts \(\alpha\alpha'\alpha''\) hat den allgemeinen Typus \(\gamma+\alpha\gamma'+\alpha\alpha'\gamma''\), wo \(\gamma,\gamma',\gamma''\) Endstrecken von \(\alpha,\alpha',\alpha''\) sind.\Fn{Vgl. \Go{de-K4-3}{Kap. IV, § 3}; natürlich sind das Spezialfälle der in diesem Kapitel, \Go{de-K6-6}{§ 6} gegebenen Formeln.} Wendet man dies auf \(\beta\) an, dessen Faktoren \(\alpha,1+\nu,\omega_\sigma\) die Endstrecken \(\gamma,\nu',\omega_\sigma\) haben, so ergibt sich als Typus der Mittelstrecken von \(A\)
\[\begin{aligned}&\gamma+\alpha\nu'+\alpha(1+\nu)\omega_\sigma\\=&\gamma+\alpha\nu'+\beta\\=&\gamma+\alpha(\nu+1)+\alpha\nu'+\alpha(1+\nu)+\beta\\=&\gamma+\alpha(\nu+1+\nu'+1+\nu)+\beta\\=&\gamma+\alpha(\nu+1+\nu)+\beta\\=&\gamma+\alpha\nu+\beta,\end{aligned}\]
womit also auch das variable \(\nu'\) noch eliminiert ist. \(\alpha\) ist also ein \NFolio{177}isomerer, sein Mittelstreckentypus \(\gamma+\alpha\nu+\beta\) ein homogener Typus, der mit \(\omega_\sigma\) konfinal, mit \(\omega_\sigma^*\) koinitial ist und lauter \(c_{\sigma\sigma}\)-Elemente hat.

Auf Homogeneität von \(\alpha\) selbst ist im allgemeinen nicht zu rechnen. Wenn die Basis kein letztes Element hat, so ist \(\alpha=\alpha\mu\) mit \(\mu\) konfinal oder mit der regulären Anfangszahl konfinal, mit der \(\mu\) konfinal ist; hat sie ein letztes Element \(n\neq m\), so ist nach (3) \(\alpha=\alpha\pi_n\omega_\xi\) mit \(\omega_\xi\) konfinal. Ebenso ist \(\alpha\) entweder mit \(\mu\) oder mit \(\omega_\xi^*\) koinitial. Zur Homogeneität von \(\alpha\) ist erforderlich, daß es mit \(\omega_\sigma\) konfinal und mit \(\omega_\sigma^*\) koinitial ist.

Wenn die Basis ein erstes und letztes Element hat (die beide vom Hauptelement verschieden sind), so kann man unter dem \(\nu\) der letzten Formeln insbesondere die von diesen beiden eingeschlossene Mittelstrecke verstehen, also \(\mu=1+\nu+1\) setzen. Aus (3) erhält man, wenn man \(n\) mit dem letzten oder ersten Element identifiziert,
\[\alpha=\alpha(1+\nu)\omega_\xi=\alpha(\nu+1)\omega_\xi^*.\]
Ist dann insbesondere noch \(\omega_\sigma=\omega_\xi\), so wird nach (7) \(\alpha=\beta=\gamma\), also \(\alpha\) homogen.

Bleiben wir bei dem isomeren \(\alpha\), das mit \(\omega_\delta\) konfinal und mit \(\omega_\varepsilon^*\) koinitial sei, wo die regulären Anfangszahlen \(\omega_\delta\), \(\omega_\varepsilon\) wie oben zu bestimmen sind. Wir müssen noch die \emph{Lückencharaktere} von \(\alpha\) ermitteln. Alle Zerlegungen
\[\alpha=\eta+\zeta\]
in zwei nichtverschwindende Summanden sind nach \Go{de-f-170}{S. 170} von der Form
\[\eta=\sum_h^H\alpha\eta_h+\overline{\eta},\quad\zeta=\overline{\zeta}+\sum_h^{H^*}\alpha\zeta_h,\]
wobei einer der vier Fälle möglich ist:
\[\overline{\eta}=0,\quad\overline{\zeta}=0;\tag{a}\]
\[\overline{\eta}=0,\quad\overline{\zeta}=\alpha\text{ oder }1;\tag{b}\]
\[\overline{\eta}=\alpha\text{ oder }1,\quad\overline{\zeta}=0;\tag{c}\]
\[\overline{\eta}=\alpha\eta_k,\quad\overline{\zeta}=\alpha\zeta_k\quad(\eta_k+\zeta_k=\mu).\tag{d}\]

Der Fall (a) gibt, wie wir sahen, eine \(c_{\xi\xi}\)-Lücke (\Go{de-f-171}{S. 171} oben).

Der Fall (b) gibt für \(H=J\), \(\overline{\zeta}=1\) die Zerlegung durch ein Element, die wir jetzt beiseite lassen. Für \(H\subset J\), \(\overline{\zeta}=\alpha\) ist \(H\) mit einer regulären Anfangszahl \(\omega_\tau<\omega_\sigma\) konfinal und mit derselben ist \(\eta\) konfinal. Da \(\zeta\) dann mit \(\alpha\) und mit \(\omega_\varepsilon^*\) koinitial ist, so gibt dies eine \(c_{\tau\varepsilon}\)-Lücke \((\tau<\sigma)\).

Der Fall (c) gibt ebenso eine \(c_{\delta\tau}\)-Lücke.

Daß diese Lücken, die auftreten können, auch wirklich auftreten, wird z. B. durch die Formeln
\[\alpha=\alpha\pi_n\omega_\xi+\alpha\varrho_n\omega_\xi^*=\alpha\pi_m\omega_\tau+\alpha=\alpha+\alpha\varrho_m\omega_\tau^*\] \NFolio{178}angezeigt (die beiden letzten aus (2) folgend). Die erste gibt allerdings nur eine \(c_{\xi\xi}\)-Lücke, wenn \(\pi_n\) und \(\varrho_n\) von 0 verschieden sind, und versagt also in dem einen Fall, daß die Basis aus nur drei Elementen besteht, mit dem mittleren als Hauptelement. Man kann aber statt des Komplexes
\[x_H=(n,n,\ldots),\quad H=W(\omega_\xi),\]
der zu jener Formel (3) geführt hat, etwa
\[x_H=(m,n,m,n,\ldots,m,n,\ldots)\]
wählen, indem man also \(x_{2h}=m\), \(x_{2h+1}=n\) setzt (vgl. \Go{de-f-109}{S. 109}), und erhält dann
\[\alpha=\alpha(\pi_m+\pi_n)\omega_\xi+\alpha(\varrho_n+\varrho_m)\omega_\xi^*\]
mit sicher von 0 verschiedenen Gliedern.

Der Fall (d) endlich gibt noch weitere Lücken. \(\eta_k\) kann ein letztes Element haben oder mit einer regulären Anfangszahl \(\omega_\varphi\) konfinal sein, \(\zeta_k\) ein erstes Element haben oder mit \(\omega_\psi^*\) koinitial sein. Man sieht unmittelbar, daß den Charakteren
\[(1,1),\quad(\omega_\varphi,1),\quad(1,\omega_\psi^*),\quad(\omega_\varphi,\omega_\psi^*)\]
der Zerlegung \(\mu=\eta_k+\zeta_k\) die Charaktere
\[(\omega_\delta,\omega_\varepsilon^*),\quad(\omega_\varphi,\omega_\varepsilon^*),\quad(\omega_\delta,\omega_\psi^*),\quad(\omega_\varphi,\omega_\psi^*)\]
der Zerlegung \(\alpha=\eta+\zeta\) entsprechen, also Lücken mit den Charakteren \(c_{\delta\varepsilon}\), \(c_{\varphi\varepsilon}\), \(c_{\delta\psi}\), \(c_{\varphi\psi}\). Dies gibt die Möglichkeit, beliebig vorgeschriebene Lücken in die Potenz hineinzubringen dadurch, daß man sie der Basis einpflanzt, was z. B. durch Aufnahme eines Summanden \(\omega_\varphi+\omega_\psi^*\) geschehen kann.

Fassen wir die erhaltenen Resultate zusammen. Die Potenz mit der Basis \(\mu\)
\[\alpha=(\pi+1+\varrho)_\xi^{\omega_\sigma^*},\quad\mu=\pi+1+\varrho,\]
worin \(\pi,\varrho\) von Null verschieden und \(\omega_\sigma\geqq\omega_\xi\) (beides reguläre Anfangszahlen) angenommen ist, ist \emph{isomer} mit \(c_{\sigma\sigma}\)-Elementen. Sie ist mit \(\omega_\delta\) konfinal und mit \(\omega_\varepsilon^*\) koinitial; hierbei ist \(\omega_\delta=\omega_\xi\), wenn die Basis \(\mu\) ein letztes Element hat, andernfalls diejenige reguläre Anfangszahl, mit der \(\mu\) konfinal ist; ebenso \(\omega_\varepsilon=\omega_\xi\), wenn \(\mu\) ein erstes Element hat, andernfalls diejenige reguläre Anfangszahl, mit der \(\mu^*\) konfinal ist. Die Potenz \(\alpha\) enthält sicher Lücken mit den Charakteren \(c_{\xi\xi}\), \(c_{\tau\varepsilon}\), \(c_{\delta\tau}\), wenn \(\omega_\tau\) eine beliebige reguläre Anfangszahl \(<\omega_\sigma\) ist; außerdem Lücken mit den Charakteren \(c_{\delta\varepsilon}\), \(c_{\varphi\varepsilon}\), \(c_{\delta\psi}\), \(c_{\varphi\psi}\), wenn die Basis resp. benachbarte Elemente, \(\omega_\varphi\)-Elemente, \(\omega_\psi^*\)-Elemente, \(c_{\varphi\psi}\)-Lücken besitzt.

Der denkbar einfachste Fall ist nun wohl der, daß die Basis \NFolio{179}nicht mehr als die notwendige Anzahl von \emph{drei} Elementen hat und daß \(\omega_\sigma=\omega_\xi\). Wir erhalten so die Potenz
\[\alpha=(1+1+1)_\xi^{\omega_\xi^*}.\]
Hier ist \(\omega_\sigma=\omega_\delta=\omega_\varepsilon=\omega_\xi\); \(\alpha\) wird jetzt, wie wir sahen, \emph{homogen} mit lauter \(c_{\xi\xi}\)-Elementen. Die Lückencharaktere sind \(c_{\xi\xi}\), \(c_{\tau\xi}\), \(c_{\xi\tau}\) für jedes reguläre \(\omega_\tau<\omega_\xi\); alle andern Möglichkeiten fallen fort. Wir wollen diesen Typus den der regulären Anfangszahl \(\omega_\xi\) entsprechenden \emph{homogenen Normaltypus} nennen und mit
\[\eta_\xi=(1+1+1)_\xi^{\omega_\xi^*}\tag{8}\]
bezeichnen. Man erhält ihn, indem man aus drei Elementen \(l<m<n\) diejenigen Elementkomplexe
\[x=(x_0,x_1,\ldots,x_i,\ldots)\quad(i<\omega_\xi)\]
mit dem Argument \(W(\omega_\xi)\) bildet, wo von einem Index an schließlich durchweg \(x_i=m\), und diese Komplexe lexikographisch ordnet.

Die \emph{Mächtigkeit} dieser Normaltypen ist nicht schwer zu bestimmen (ähnliche Betrachtungen sind übrigens auch im allgemeinen Falle anwendbar). Es sei \(h\) eine Ordnungszahl \(<\omega_\xi\) und \(\mathfrak{h}\) ihre Mächtigkeit oder die der Menge \(W(h)\). Bilden wir alle Komplexe, für die
\[x_g=l\text{ oder }n\text{ für }g<h,\quad x_i=m\text{ für }i\geqq h,\]
so gehören diese alle unserer Potenz an; ihre Menge hat die Mächtigkeit \(2^{\mathfrak{h}}\) und zwei solche Mengen, zu verschiedenen \(h\) gehörig, sind fremd. Demnach gilt, die Summe über \(W(\omega_\xi)\) erstreckt, für die Mächtigkeit \(\mathfrak{y}_\xi\) von \(\eta_\xi\) jedenfalls
\[\mathfrak{y}_\xi\geqq\sum_h 2^{\mathfrak{h}}.\]
Andererseits, bilden wir die Komplexe mit
\[x_g=l,m,n\text{ für }g<h,\quad x_i=m\text{ für }i\geqq h,\]
so hat deren Menge die Mächtigkeit \(3^{\mathfrak{h}}\), und die Summe aller dieser Mengen, die aber nicht mehr paarweise fremd sind, gibt alle Komplexe der Potenz. Demnach ist
\[\mathfrak{y}_\xi\leqq\sum_h 3^{\mathfrak{h}}.\]
Für \(\xi=0\) ist
\[\begin{aligned}\mathfrak{y}_0&\geqq 1+2+2^2+2^3+\ldots=\aleph_0,\\\mathfrak{y}_0&\leqq 1+3+3^2+3^3+\ldots=\aleph_0;\end{aligned}\]
also \(\mathfrak{y}_0=\aleph_0\). Da \(\eta_0\) hiernach ein abzählbarer, dichter, offener Typus ist, so ist \(\eta_0\) mit dem Typus \(\eta\) der Menge der rationalen Zahlen identisch.

Für unendliches \(\mathfrak{h}\) ist
\[2^{\mathfrak{h}}=2^{\aleph_0\mathfrak{h}}=(2^{\aleph_0})^{\mathfrak{h}}=(3^{\aleph_0})^{\mathfrak{h}}=3^{\aleph_0\mathfrak{h}}=3^{\mathfrak{h}},\] \NFolio{180}und da, wie wir soeben sahen, auch die über endliche \(\mathfrak{h}\) erstreckten Summen \(\sum 2^{\mathfrak{h}}\), \(\sum 3^{\mathfrak{h}}\) übereinstimmen, so ist stets
\[\mathfrak{y}_\xi=\sum_h 2^{\mathfrak{h}}\quad(h<\omega_\xi)\tag{9}\]
Wir drücken für den Fall, daß \(\omega_\xi>\omega_0\) keine Limeszahl als Index hat\Fn{Über etwaige reguläre Anfangszahlen mit Limesindex vgl. \Go{de-f-131}{S. 131}.}, \(\mathfrak{y}_\xi\) noch etwas einfacher aus. Schreiben wir dann \(\xi+1\) für \(\xi\), so ist
\[\mathfrak{y}_{\xi+1}=\sum_h 2^{\mathfrak{h}}\quad(h<\omega_{\xi+1}).\]
Beachten wir nur das eine Glied \(h=\omega_\xi\), so ist
\[\mathfrak{y}_{\xi+1}\geqq 2^{\aleph_\xi}.\]
Andererseits ist, für jedes \(h<\omega_{\xi+1}\), \(\mathfrak{h}<\aleph_{\xi+1}\), also \(\mathfrak{h}\leqq\aleph_\xi\), demnach
\[\mathfrak{y}_{\xi+1}\leqq\sum_h 2^{\aleph_\xi}=\aleph_{\xi+1}\cdot 2^{\aleph_\xi}.\]
Da weiter \(2^{\aleph_\xi}>\aleph_\xi\), also \(\geqq\aleph_{\xi+1}\), so ist
\[\mathfrak{y}_{\xi+1}\leqq 2^{\aleph_\xi}\cdot 2^{\aleph_\xi}=2^{\aleph_\xi},\]
also
\[\mathfrak{y}_{\xi+1}=2^{\aleph_\xi}.\tag{10}\]
Wir haben also die Normaltypen
\[\eta_0,\eta_1,\eta_2,\ldots,\eta_{\omega+1},\ldots\]
mit den Mächtigkeiten
\[\aleph_0,2^{\aleph_0},2^{\aleph_1},\ldots,2^{\aleph_\omega},\ldots\]

\UnitStart{K6-8}{2}{§ 8. Normaltypen}{0}
\SecTitle{§ 8. Normaltypen.}
Wir haben uns noch klar zu machen, inwiefern die Normaltypen als natürliche Übertragung des Typus \(\eta\) (der Menge der rationalen Zahlen) auf höhere Mächtigkeit anzusehen sind. Es gelten nämlich von ihnen Sätze analog denen in \Go{de-K4-7}{Kap. IV, § 7}, insbesondere ein Satz, der aussagt, daß unter gewissen Bedingungen eine Menge sicher vom Normaltypus ist.

Wir verallgemeinern oder verschärfen zunächst den Begriff der \emph{offenen dichten} Menge in geeigneter Weise. Daß eine solche kein letztes und kein erstes Element und keine benachbarten Elemente hat, können wir auch so ausdrücken: sie ist mit keiner \emph{endlichen} Teilmenge konfinal oder koinitial und hat kein Paar benachbarter \emph{endlicher} Teilmengen. Ist nun \(\aleph_\xi\) irgend ein (nicht notwendig reguläres, d. h. zu einer regulären Anfangszahl \(\omega_\xi\) gehöriges) Alef, so können wir die Forderung stellen, daß \emph{eine Menge mit keiner Teilmenge von einer Mächtigkeit \(<\aleph_\xi\) konfinal} \NFolio{181}\emph{oder koinitial sein und kein Paar benachbarter Teilmengen, die beide \(<\aleph_\xi\) sind, enthalten soll: eine solche Menge heiße eine \(\eta_\xi\)-Menge.} Die offenen dichten Mengen sind hiernach als \(\eta_0\)-Mengen oder \(\eta\)-Mengen zu bezeichnen. Wie man sieht, stellt unsere Forderung eine mit wachsendem \(\xi\) zunehmende Verschärfung vor: eine \(\eta_\xi\)-Menge ist zugleich \(\eta_\tau\)-Menge für jedes \(\tau<\xi\), z. B. ist eine \(\eta_2\)-Menge eine spezielle \(\eta_1\)-Menge und diese wieder eine spezielle \(\eta_0\)-Menge. Es folgt übrigens aus der Definition, daß für ein \emph{singuläres} \(\aleph_\xi\) eine \(\eta_\xi\)-Menge zugleich eine \(\eta_{\xi+1}\)-Menge ist; denn eine Menge, mit der sie konfinal ist, kann dann auch nicht von der Mächtigkeit \(\aleph_\xi\) sein, da diese dann wieder mit einer wohlgeordneten Menge \(\leqq\omega_\xi\), also wegen des singulären Charakters von \(\omega_\xi\) mit einer Menge \(<\omega_\xi\) und demnach \(<\aleph_\xi\) konfinal wäre (und ebenso für koinitiale und benachbarte Teilmengen). Wir beschränken uns demgemäß wieder auf reguläres \(\aleph_\xi\).

Bei allen Zerlegungen einer \(\eta_\xi\)-Menge muß von den beiden regulären Zahlen \(\varrho\), \(\sigma\), die ihren Charakter \((\varrho,\sigma^*)\) bilden, mindestens eine von der Mächtigkeit \(\geqq\aleph_\xi\) sein. Da ein Elementcharakter \(c_{\alpha\beta}\) zwei Zerlegungen mit den Charakteren \((\omega_\alpha,1)\) und \((1,\omega_\beta^*)\) bedingt, so müssen beide Indices (\(\alpha\) und \(\beta\)) \(\geqq\xi\) sein; bei einem Lückencharakter \(c_{\gamma\delta}\) muß mindestens einer der Indices (\(\gamma\) oder \(\delta\)) \(\geqq\xi\) sein. Sind umgekehrt diese Bedingungen erfüllt, so ist vielleicht nicht die Menge selbst (da ja noch die Konfinalitäts- und Koinitialitätsbedingung zu erfüllen bleibt), sicher aber jede ihrer Mittelstrecken eine \(\eta_\xi\)-Menge.

Bei dem am Schlusse von \Go{de-K6-7}{§ 7} konstruierten Normaltypus \(\eta_\xi\) ist jeder Elementcharakter \(c_{\xi\xi}\), die Lückencharaktere sind
\[c_{0\xi},c_{\xi0},c_{1\xi},c_{\xi1},\ldots,c_{\tau\xi},c_{\xi\tau},\ldots,c_{\xi\xi}\quad(\tau<\xi);\]
danach ist \(\eta_\xi\) ein \(\eta_\xi\)-Typus.

Es gelten nun folgende beiden Sätze, die mit denen in \Go{de-K4-7}{Kap. IV, § 7} zu vergleichen sind:

I. \emph{Eine \(\eta_\xi\)-Menge enthält zu jeder Menge von der Mächtigkeit \(\aleph_\xi\) eine ähnliche Teilmenge.}

II. \emph{Zwei \(\eta_\xi\)-Mengen von der Mächtigkeit \(\aleph_\xi\) sind ähnlich.}

Bevor wir sie beweisen, bemerken wir dazu: es ist natürlich evident, daß eine \(\eta_\xi\)-Menge mindestens von der Mächtigkeit \(\aleph_\xi\) sein muß. Ob es \(\eta_\xi\)-Mengen von der niedrigsten Mächtigkeit \(\aleph_\xi\) gibt, ist für \(\xi>0\) noch vollkommen unbekannt (einen \(\eta_0\)-Typus von der Mächtigkeit \(\aleph_0\) gibt es, nämlich \(\eta_0=\eta\)); der Satz II sagt nur, daß, wenn es welche gibt, sie alle einen und denselben Typus haben müssen. Es wird sich dann weiter herausstellen, daß dieser Typus \NFolio{182}der Normaltypus \(\eta_\xi\) sein muß; da nun \(\eta_{\xi+1}\) die Mächtigkeit \(2^{\aleph_\xi}\) hat, so gibt es \(\eta_{\xi+1}\)-Mengen von der Mächtigkeit \(\aleph_{\xi+1}\) dann und nur dann, wenn \(2^{\aleph_\xi}=\aleph_{\xi+1}\). Diese Gleichung ist aber durchaus problematisch, ihr niedrigster Fall \(2^{\aleph_0}=\aleph_1\) ist die \Name{Cantor}sche Kontinuumhypothese.

Zu I ist noch zu bemerken: daß überhaupt eine Menge existiert, die Teilmengen aller Typen von der Mächtigkeit \(\aleph_\xi\) enthält, ist an sich nichts Wunderbares, da man zu diesem Zweck ja nur die Summe aller Typen der Typenklasse \(T(\aleph_\xi)\) zu bilden braucht. Wichtig ist nur, daß man schon mit einer \(\eta_\xi\)-Menge, z. B. mit dem Normaltypus \(\eta_\xi\) und dessen Mächtigkeit ausreicht (jene Summe würde, wie wir beiläufig ohne Beweis bemerken, die Mächtigkeit \(2^{\aleph_\xi}\) von \(\eta_{\xi+1}\) haben), und ferner, wenn man sich der Definition von \(\eta_\xi\) erinnert, \emph{daß man jede geordnete Menge als lexikographisch geordnete Menge von Komplexen mit wohlgeordnetem Argument und wohlgeordneten Faktoren darstellen kann} (sogar schon als Teilmenge einer Potenz mit der Basis 3 und einer regulären Anfangszahl als Argument).

Der Beweis der Sätze I und II verläuft dem in \Go{de-K4-7}{Kap. IV, § 7} so völlig analog, daß wir uns kurz fassen können. \(A\) sei eine beliebig geordnete Menge von der Mächtigkeit \(\aleph_\xi\), also von der Ordnung abgesehen in der Form
\[A=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\quad(\alpha<\omega_\xi)\]
darstellbar, und \(B\) eine \(\eta_\xi\)-Menge. Wir ordnen dem \(a_0\) ein beliebiges Element \(b_0\) von \(B\) zu und zeigen induktiv, daß man unter Erhaltung der Ordnung jedem \(a_\alpha\) ein \(b_\alpha\) zuordnen kann, wenn dies für alle Zahlen \(<\alpha\) bereits geschehen. Die Menge \(A_\alpha=\{a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_\lambda,\penalty300 \ldots\}\) \((\lambda<\alpha)\) wird durch das Element \(a_\alpha\) in zwei Stücke \(A_\alpha=A_\alpha'+A_\alpha''\) zerlegt; \(A_\alpha'\) ist die Menge der Elemente von \(A_\alpha\), die vor \(a_\alpha\) liegen, \(A_\alpha''\) die Menge derer, die nach \(a_\alpha\) folgen. Eins dieser Stücke kann 0 sein. Das Bild \(B_\alpha\) zerfällt entsprechend in \(B_\alpha'+B_\alpha''\), und das Bild \(b_\alpha\) des Elementes \(a_\alpha\) ist so zu wählen, daß es zwischen \(B_\alpha'\) und \(B_\alpha''\) fällt, eventuell der ganzen Menge \(B_\alpha\) vorangeht oder nachfolgt. Ein solches Element ist aber stets in \(B\) vorhanden, da die Mengen \(B_\alpha\), \(B_\alpha'\), \(B_\alpha''\) von einer Mächtigkeit \(<\aleph_\xi\) sind, also \(B\) mit \(B_\alpha\) weder konfinal noch koinitial ist und \(B_\alpha'\), \(B_\alpha''\) auch nicht benachbart sind. Damit ist I bewiesen.

Sind ferner
\[\begin{aligned}A&=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\quad(\alpha<\omega_\xi)\\B&=\{b_0,b_1,\ldots,b_\beta,\ldots\}\quad(\beta<\omega_\xi)\end{aligned}\]
zwei \(\eta_\xi\)-Mengen von der Mächtigkeit \(\aleph_\xi\), so wenden wir wieder \NFolio{183}alternierende Abbildung an. Wir ordnen jeder Ordnungszahl \(\gamma<\omega_\xi\) ein Paar \(a^\gamma,b^\gamma\) zu, das wir induktiv durch die Mengen
\[\begin{aligned}A^\gamma&=\{a^0,a^1,\ldots,a^\lambda,\ldots\}\\B^\gamma&=\{b^0,b^1,\ldots,b^\lambda,\ldots\}\end{aligned}\quad(\lambda<\gamma)\]
der bereits gepaarten Elemente so definieren: \(a^{2\gamma}\) sei in der Menge \(A-A^{2\gamma}\) das Element \(a_\alpha\) mit niedrigstem Index und \(b^{2\gamma}\) ein Element, das zu den Elementen von \(B^{2\gamma}\) dieselbe Ordnung hat wie \(a^{2\gamma}\) zu den Elementen von \(A^{2\gamma}\); umgekehrt sei \(b^{2\gamma+1}\) in der Menge \(B-B^{2\gamma+1}\) das Element \(b_\beta\) mit niedrigstem Index und \(a^{2\gamma+1}\) ein wie soeben definiertes passendes Bild. (Den Anfang macht \(a^0=a_0\) und ein beliebiges Element \(b^0\)). Die Existenz solcher Bilder ist gesichert, weil \(A\) und \(B\) \(\eta_\xi\)-Mengen sind, und die Definition von \(a^{2\gamma}\) und \(b^{2\gamma+1}\) schließt das Übergehen eines Elementes aus; man kann beiläufig leicht zeigen, daß \(a_\alpha\) in \(A^{2\alpha+1}\) und \(b_\beta\) in \(B^{2\beta+2}\) vorkommen muß. Also wird \(A\) auf \(B\) ähnlich abgebildet und II ist bewiesen.

Man kann noch die Abbildung (bei gegebener Wohlordnung von \(A\) und \(B\) in der obigen Gestalt) dadurch vollkommen willkürfrei machen, daß man auch für die Bilder \(b^{2\gamma},a^{2\gamma+1}\) die verfügbaren Elemente mit kleinstem Index wählt; das gleiche ist beim Beweise des Satzes I durch eine präliminarische Wohlordnung von \(B\) zu erreichen.

Weiter gilt noch der Satz:

III. \emph{Jede \(\eta_\xi\)-Menge enthält eine Teilmenge vom Normaltypus \(\eta_\xi\).}

Dies ist für \(\xi=0\) eine bloße Folge von I, da \(\eta_0\) abzählbar ist; für \(\xi>0\), wo wir nicht wissen, ob \(\eta_\xi\) die Mächtigkeit \(\aleph_\xi\) hat, ist es eine wesentliche Ergänzung, auf Grund deren wir sofort behaupten können: der Normaltypus \(\eta_\xi\) hat als \(\eta_\xi\)-Typus die kleinste denkbare Mächtigkeit, und wenn es einen \(\eta_\xi\)-Typus der Mächtigkeit \(\aleph_\xi\), also nach II nur einen einzigen, gibt, so ist dies notwendig der Normaltypus \(\eta_\xi\).

\(A\) sei eine Menge vom Normaltypus \(\eta_\xi\) und \(B\) eine \(\eta_\xi\)-Menge. Wir erinnern uns der Darstellung von \(A\) (\Go{de-K6-7}{§ 7}) als Menge der Komplexe
\[x=(x_0,x_1,\ldots,x_\alpha,\ldots)\quad(\alpha<\omega_\xi)\]
mit dem Argument \(W(\omega_\xi)\), wobei jedes \(x_\alpha\) eins von drei Elementen \(l<m<n\) und von einem gewissen Index an durchweg \(x_\alpha=m\) ist. Die kleinste Ordnungszahl \(\alpha\), die die Eigenschaft hat, daß, für \(\beta\geqq\alpha\), \(x_\beta=m\) ist, werde mit \(\alpha=\varphi(x)\) bezeichnet, und die Menge derjenigen Komplexe von \(A\), für die \(\varphi(x)=\alpha\), mit \(A_\alpha\); dann ist
\[A=\sum_\alpha A_\alpha=A_0+A_1+\ldots+A_\alpha+\ldots\quad(\alpha<\omega_\xi),\]
welche Formel im Sinne der Addition ungeordneter Mengen zu verstehen \NFolio{184}ist. Die Menge \(A_0\) besteht aus dem einen Komplex \((m,\penalty300 m,\penalty300 m,\penalty300 \ldots)\), die Menge \(A_1\) aus den beiden \((l,\penalty300 m,\penalty300 m,\penalty300 \ldots)\) und \((n,\penalty300 m,\penalty300 m,\penalty300 \ldots)\), die Menge \(A_2\) aus den sechs Komplexen, die mit \(ll\), \(ln\), \(ml\), \(mn\), \(nl\), \(nn\) beginnen usw. Die Menge
\[A^\alpha=A_0+A_1+\ldots+A_\alpha\]
besteht dann aus allen Komplexen, für die \(x_\beta=m\) für \(\beta\geqq\alpha\), während die den Indices vor \(\alpha\) entsprechenden Elemente alle drei Werte \(l\), \(m\), \(n\) durchlaufen können; die auf das Argument \(W(\alpha)\) beschränkten Anfangskomplexe dieser Komplexe durchlaufen also die Vollpotenz mit der Basis \(\{l,m,n\}\) und dem Argument \(W(\alpha)\), und es ist demnach \(A^\alpha\) vom Typus \(3^{\alpha^*}\) (für \(\alpha=0\) vom Typus 1). Auf Grund des Satzes in \Go{de-K6-5}{§ 5} (\Go{de-f-167}{S. 167}) schließen wir daraus sofort, daß jede (nichtverschwindende) Teilmenge von \(A^\alpha\) mit einer Menge von der Mächtigkeit \(<\aleph_\xi\) konfinal und mit einer ebensolchen koinitial ist. Denn sie ist mit einer Menge konfinal, die mit einer Teilmenge eines Faktors oder des Arguments oder des Exponenten ähnlich ist; die Faktoren sind vom Typus 3, der Exponent vom Typus \(\alpha^*\), und deren Teilmengen \((\supset 0)\) haben stets ein letztes Element. Unsere Menge ist also entweder mit 1 oder mit einer Ordnungszahl \(\leqq\alpha<\omega_\xi\) konfinal, und damit ist die Behauptung bewiesen.

Nunmehr ist der Beweis von III genau wie der von I zu führen. Wir denken uns die einzelnen Mengen \(A_\alpha\) wohlgeordnet und damit auch eine Wohlordnung der Menge
\[A=A_0+A_1+\ldots+A_\alpha+\ldots\]
herbeigeführt, in der die Summanden in der Reihenfolge ihrer Indices stehen. Wir zeigen induktiv, daß man unter Erhaltung der Rangordnung jedem Komplex \(x\) von \(A\) ein Element von \(B\) zuordnen kann, wenn dies für die (in der Wohlordnung) vorangehenden Komplexe bereits geschehen ist.\Fn{Den Anfang macht der eine Komplex von \(A_0\), dem ein beliebiges Element von \(B\) zuzuordnen ist.} Deren Menge \(A(x)\) wird durch \(x\) in zwei Summanden \(A'(x)+A''(x)\) zerlegt (mit Rücksicht auf die Rangordnung in der geordneten Menge \(A\)), deren einer auch verschwinden kann, und wenn \(B(x)\), \(B'(x)\), \(B''(x)\) die entsprechenden Bilder sind, so hat man als Bild von \(x\) ein Element von \(B\) zu suchen, das zwischen \(B'(x)\) und \(B''(x)\) liegt, resp. im Falle des Verschwindens eines der Summanden ein Element vor oder nach \(B(x)\). Die Existenz solcher Elemente ist aber sicher. Denn gehört \(x\) etwa dem Summanden \(A_\alpha\) an, so sind \(B(x)\), \(B'(x)\), \(B''(x)\) Bilder gewisser Teilmengen von \(A^\alpha\), also im Fall des Nichtverschwindens mit Mengen \(<\aleph_\xi\) konfinal und koinitial, so daß \(B\) als \(\eta_\xi\)-Menge mit \(B(x)\) weder konfinal noch koinitial \NFolio{185}ist und die Mengen \(B'(x)\), \(B''(x)\) auch nicht benachbart sein können. \(A\) läßt sich also auf eine Teilmenge von \(B\) ähnlich abbilden.

Die Betrachtungen dieses Paragraphen zeigen, daß wirklich die Normaltypen für höhere Mächtigkeiten genau dieselbe Rolle spielen wie der Typus \(\eta\) der Menge der rationalen Zahlen für die Mächtigkeit \(\aleph_0\), soweit man bei den ungelösten Mächtigkeitsproblemen eine solche Übertragung überhaupt wagen kann.

\UnitStart{K6-9}{2}{§ 9. Rationale Ordnungszahlen}{0}
\SecTitle{§ 9. Rationale Ordnungszahlen.}
Anhangsweise wollen wir noch eine vollkommen andersgeartete Verallgemeinerung der Menge der positiven rationalen Zahlen auf höhere Mächtigkeit zur Sprache bringen. Verstehen wir unter \(\alpha\), \(\beta\) zwei Ordnungszahlen \(>0\), so liegt es nahe, daraus ein geordnetes Paar \(\alpha|\beta\) zu bilden, worin \(\alpha\) der \emph{Zähler}, \(\beta\) der \emph{Nenner} heißen möge, und diesen Paaren in ähnlicher Weise wie den Paaren natürlicher Zahlen durch geeignete Definitionen von Gleichheit und Verschiedenheit, Größenordnung und Verknüpfungen (Addition usw.) den Charakter von gebrochenen oder rationalen Ordnungszahlen aufzuprägen, unter denen die \Name{Cantor}schen Ordnungszahlen als ganze rationale Ordnungszahlen mit dem Nenner 1 einen Spezialfall bilden. Nun hat die Definition geeigneter Verknüpfungen allerdings ihre Schwierigkeiten, aber Gleichheit, Verschiedenheit und Rangordnung lassen sich zwanglos erklären, wenn man sich des \Name{Euklid}ischen Algorithmus für Ordnungszahlen (\Go{de-K5-2}{Kap. V, § 2}) oder der \emph{Kettenbruchentwicklung} erinnert. Beschränken wir uns auf Paare, wo der Zähler größer ist als der Nenner, und schreiben dafür \(\alpha|\alpha_1\) \((\alpha>\alpha_1)\). Die Zahlen \(\alpha,\alpha_1\) bestimmen eindeutig das Formelsystem
\[\left\{\begin{aligned}\alpha&=\alpha_1\xi_1+\alpha_2\\\alpha_1&=\alpha_2\xi_2+\alpha_3\\&\ldots\\\alpha_{m-2}&=\alpha_{m-1}\xi_{m-1}+\alpha_m\\\alpha_{m-1}&=\alpha_m\xi_m\end{aligned}\right.\tag{1}\]
worin \(m\) eine natürliche Zahl,
\[\alpha>\alpha_1>\alpha_2>\ldots>\alpha_{m-1}>\alpha_m\geqq 1,\tag{2}\]
\[\xi_1,\xi_2,\ldots,\xi_{m-1}\geqq 1,\quad\xi_m>1.\tag{3}\]
D. h. sie bestimmen den „Quotienten“ \(\xi_1\) und den „Rest“ \(\alpha_2\) der „Division von \(\alpha\) durch \(\alpha_1\)“; dann den Quotienten \(\xi_2\) und den Rest \(\alpha_3\) der Division von \(\alpha_1\) durch \(\alpha_2\) usf. bis zum letzten nicht verschwindenden Rest \(\alpha_m\), für den die letzte Division von \(\alpha_{m-1}\) durch \(\alpha_m\) „aufgeht“. Sie bestimmen also den Komplex der Quotienten
\[\xi=(\xi_1,\xi_2,\ldots,\xi_m),\tag{4}\] \NFolio{186}dessen Elemente Ordnungszahlen \(\geqq 1\), die letzte \(\xi_m>1\), sind, und wir werden in erster Linie zwei Zahlenpaare \(\alpha|\alpha_1\) und \(\beta|\beta_1\) als gleich definieren, wenn sie denselben Quotientenkomplex bestimmen.\Fn{Zwei Komplexe \(\xi=(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m)\) und \(\eta=(\eta_1,\penalty300 \eta_2,\penalty300 \ldots,\penalty300 \eta_n)\) sind natürlich dann und nur dann gleich, wenn \(m=n\) und \(\xi_1=\eta_1,\penalty300 \xi_2=\eta_2,\penalty300 \ldots,\penalty300 \xi_m=\eta_m\).}

Man sieht nun, daß zu jedem Komplex \(\xi\) mit den Bedingungen (3) verschiedene Paare \(\alpha|\alpha_1\) gehören. Multipliziert man z. B. die Gleichungen (1) links mit einer beliebigen Ordnungszahl \(\mu>0\), so ist
\[\mu\alpha=\mu(\alpha_1\xi_1+\alpha_2)=\mu\alpha_1\cdot\xi_1+\mu\alpha_2\]
und \(\mu\alpha>\mu\alpha_1>\mu\alpha_2\), woraus sich durch Fortsetzung ergibt, daß das Paar \(\mu\alpha|\mu\alpha_1\) denselben Komplex \(\xi\) hat wie das Paar \(\alpha|\alpha_1\) und ihm also gleichzusetzen ist; man darf Zähler und Nenner links mit derselben Zahl multiplizieren, den „Bruch erweitern“. Andererseits sieht man durch Rückwärtslesen von (1), daß durch Angabe des Quotientenkomplexes \(\xi\) und des \emph{letzten Restes} \(\alpha_m\) die Zahlen \(\alpha_{m-1},\penalty300 \ldots,\penalty300 \alpha_2,\penalty300 \alpha_1,\penalty300 \alpha\) bestimmt sind.\Fn{Der letzte Rest \(\alpha_m\) ist, wie sich der Leser klar machen möge, der „größte gemeinsame linke Teiler“ von \(\alpha\) und \(\alpha_1\).} Gleiche Zahlenpaare, d. h. solche mit gleichem \(\xi\), können sich also nur durch das zugehörige \(\alpha_m\) unterscheiden. Unter ihnen heben wir das der Annahme \(\alpha_m=1\) entsprechende \emph{reduzierte Paar} \(\varrho|\varrho_1\) hervor, das also durch die Gleichungen
\[\left\{\begin{aligned}\varrho&=\varrho_1\xi_1+\varrho_2\\\varrho_1&=\varrho_2\xi_2+\varrho_3\\&\ldots\\\varrho_{m-2}&=\varrho_{m-1}\xi_{m-1}+1\\\varrho_{m-1}&=\xi_m\end{aligned}\right.\tag{5}\]
definiert ist; man sieht dann, daß \(\alpha=\alpha_m\varrho\), \(\alpha_1=\alpha_m\varrho_1\) ist. Zahlenpaare sind also gleich, wenn sie zu demselben reduzierten Paar gehören, und entstehen aus diesem durch Erweiterung.

Die Analogie mit den natürlichen Rationalzahlen geht aber noch weiter und erlaubt auch eine Größenordnung verschiedener Zahlenpaare zu definieren. Denken wir daran: bei einer gewöhnlichen Kettenbruchentwicklung
\[\frac{\alpha}{\alpha_1}=\xi_1+\cfrac{1}{\xi_2+\cfrac{1}{\xi_3+\ldots}}\]
bewirkt eine Vergrößerung des ersten Quotienten \(\xi_1\) eine Vergrößerung des Bruches; eine Vergrößerung des zweiten Quotienten \(\xi_2\) bewirkt, bei unverändertem \(\xi_1\), eine Verkleinerung des Bruches bis zu dem für \(\lim\xi_2=\infty\) eintretenden Grenzwert \(\xi_1\); eine Vergrößerung des dritten Quotienten, ohne Änderung der beiden ersten, bewirkt wieder \NFolio{187}eine Vergrößerung des Bruches bis zu dem für \(\lim\xi_3=\infty\) eintretenden Grenzwerth\Sic{h20} \(\xi_1+\frac{1}{\xi_2}\) usw. Wir werden danach zwei verschiedene Komplexe \(\xi\), \(\eta\) in der folgenden Weise ordnen. Verstehen wir unter \(\infty\) ein Element (z. B. eine Ordnungszahl), das allen in \(\xi\) und \(\eta\) auftretenden Ordnungszahlen \emph{nachfolgt}, so ergänzen wir zunächst
\[\begin{aligned}\xi&=(\xi_1,\xi_2,\ldots,\xi_m)=(\xi_1,\xi_2,\ldots,\xi_m,\infty,\infty,\infty,\ldots)\\\eta&=(\eta_1,\eta_2,\ldots,\eta_n)=(\eta_1,\eta_2,\ldots,\eta_n,\infty,\infty,\infty,\ldots)\end{aligned}\]
zu Komplexen mit der Menge aller natürlichen Zahlen als Argument und definieren dann \(\xi<\eta\), wenn
\[\begin{array}{rl}\text{entweder }&\xi_1<\eta_1\\\text{oder }&\xi_1=\eta_1,\quad\xi_2>\eta_2\\\text{oder }&\xi_1=\eta_1,\quad\xi_2=\eta_2,\quad\xi_3<\eta_3\quad\text{ usw.}\end{array}\]
Daß aus \(\xi<\eta\), \(\eta<\zeta\) stets \(\xi<\zeta\) folgt, ist leicht zu beweisen. Danach haben z. B. die folgenden Komplexe die Rangordnung, in der sie geschrieben sind:
\[(2)(2,\omega)(2,3)(2,2)(2,1,2)(2,1,3)(2,1,\omega)(3)\ldots\]
Irgend eine Menge von Komplexen \(\xi\) wird durch diese Festsetzungen zu einer geordneten Menge. Natürlich ist dies ein Spezialfall von lexikographischer Ordnung, woran durch den Umstand nichts geändert wird, daß \(\xi\) und \(\eta\), bei erster Differenzstelle \(n\), für gerades \(n\) die umgekehrte Ordnung wie \(\xi_n\) und \(\eta_n\) haben. Ist \(W\) die Menge der in allen Komplexen \(\xi\) auftretenden Elemente \(\xi_1,\xi_2,\ldots\), das Element \(\infty\) mitgerechnet, so ist unsere Komplexmenge Teilmenge des (über die Menge der natürlichen Zahlen als Argument erstreckten) Vollprodukts
\[\gP_i^J A_i=\ldots A_4A_3A_2A_1,\]
wobei
\[A_1=A_3=\ldots=W,\quad A_2=A_4=\ldots=W^*,\]
sogar spezieller des Produkts vom Grade 0
\[\gP_i^J(A_i,\infty)_0\]
mit dem Hauptelement \(\infty\) für jeden Faktor. Sie umfaßt aber niemals alle Komplexe dieses Produkts, sondern nur solche, wo zuerst Nebenelemente \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m\) (deren letztes überdies \(>1\)) stehen und dann das Hauptelement \(\infty\) ununterbrochen auftritt, während das Produkt auch Komplexe wie \((\infty,\penalty300 2,\penalty300 \infty,\penalty300 \infty,\penalty300 \ldots)\) enthält, in denen auf ein Hauptelement noch Nebenelemente folgen.

\NFolio{188}Bilden wir speziell, für eine reguläre Anfangszahl \(\omega_\sigma\), alle Zahlenpaare \(\alpha|\alpha_1\) mit \(1\leqq\alpha_1<\alpha<\omega_\sigma\) oder alle Komplexe (4), die mit Beachtung der Ungleichungen (3) aus Zahlen von \(W(\omega_\sigma)\) gebildet sind, so ist deren geordnete Menge \(A\) als Verallgemeinerung der Menge der rationalen Zahlen \(>1\) anzusehen. Wir können die Haupteigenschaften von \(A\) leicht feststellen.

Es gibt keinen Komplex, der alle Komplexe
\[(2)(3)\ldots(\alpha)\ldots\quad(\alpha<\omega_\sigma)\]
überträfe; \(A\) ist also mit der Menge dieser Komplexe oder mit \(\omega_\sigma\) konfinal. Ebenso ist \(A\) mit der Menge der Komplexe
\[(1,2)(1,3)\ldots(1,\alpha)\ldots\]
oder mit \(\omega_\sigma^*\) koinitial.

Jedes Element \(\xi\) ist \(\omega_\sigma\)-Element oder \(\omega_\sigma^*\)-Element. Denn \(\xi=(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m)\) ist jedenfalls Limes der Menge der Komplexe
\[(\xi,2)(\xi,3)\ldots(\xi,\alpha)\ldots,\]
wobei \((\xi,\alpha)\) für \((\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m,\penalty300 \alpha)\) gesetzt ist. Diese Menge ist für gerades \(m\) vom Typus \(\omega_\sigma\) und hat \(\xi\) zum oberen Limes, für ungerades \(m\) ist sie vom Typus \(\omega_\sigma^*\) und hat \(\xi\) zum unteren Limes.

Ist \(\xi_m\) keine Limeszahl, also mit unmittelbarem Vorgänger \(\xi_m-1\geqq 1\) versehen, so setze man
\[\xi'=(\xi_1,\xi_2,\ldots,\xi_{m-1},\xi_m-1),\]
welches übrigens möglicherweise (für \(\xi_m=2\)) kein Komplex unserer Menge ist, und betrachte die Menge der Komplexe
\[(\xi',1,2)(\xi',1,3)\ldots(\xi',1,\alpha)\ldots,\]
die für gerades \(m\) vom Typus \(\omega_\sigma^*\), für ungerades \(m\) vom Typus \(\omega_\sigma\) ist und beide Male \(\xi\) zum (unteren resp. oberen) Limes hat. Die Komplexe \(\xi\), wo \(\xi_m\) keine Limeszahl ist, sind also Elemente vom Charakter \(c_{\sigma\sigma}\).

Ist \(\xi_m\) Limeszahl und mit der regulären Anfangszahl \(\omega_\tau<\omega_\sigma\) konfinal, so setze man
\[\xi''=(\xi_1,\xi_2,\ldots,\xi_{m-1})\]
und betrachte die Menge der Komplexe
\[(\xi'',2)(\xi'',3)\ldots(\xi'',\beta)\ldots\quad(\beta<\xi_m),\]
die für gerades \(m\) vom Typus \(\xi_m^*\), für ungerades vom Typus \(\xi_m\) ist und wieder \(\xi\) zum Limes hat.\Fn{Für \(m=1\) ist natürlich die Menge der Komplexe \((2)(3)\ldots(\beta)\ldots\) zu nehmen.} Ist also \(\xi_m\) Limeszahl und mit \(\omega_\tau\) konfinal, so hat \(\xi\) für gerades \(m\) den Charakter \(c_{\sigma\tau}\), für ungerades den Charakter \(c_{\tau\sigma}\).

Die Elementcharaktere von \(A\) sind also
\[c_{0\sigma}c_{\sigma0}c_{1\sigma}c_{\sigma1}\cdots c_{\tau\sigma}c_{\sigma\tau}\cdots c_{\sigma\sigma}\quad(\tau<\sigma),\] \NFolio{189}dieselben, die nach \Go{de-f-181}{S. 181} als Lückencharaktere in dem Normaltypus \(\eta_\sigma\) auftreten.

Die Lücken von \(A\) sind sämtlich vom Charakter \(c_{00}\), wie man durch eine Anwendung der allgemeinen Zerlegungsformeln von \Go{de-K6-5}{§ 5} erkennt, die wir dem Leser überlassen wollen.

Man kann den Charakter eines Zahlenpaars \(\alpha|\alpha_1\) auch aus der reduzierten Darstellung erkennen. Nach (1) ist \(\alpha\) mit \(\alpha_2\), \(\alpha_2\) mit \(\alpha_4\) usw. konfinal, ebenso \(\alpha_1\) mit \(\alpha_3\), \(\alpha_3\) mit \(\alpha_5\) usw. Bei geradem \(m\) ist also \(\alpha\) mit \(\alpha_m\), \(\alpha_1\) mit \(\alpha_{m-1}\) konfinal, bei ungeradem \(\alpha\) mit \(\alpha_{m-1}\) und \(\alpha_1\) mit \(\alpha_m\). In der reduzierten Darstellung ist \(\alpha_m=1\), \(\alpha_{m-1}=\xi_m\), also eine der beiden Zahlen \(\alpha\), \(\alpha_1\) mit 1 und die andere mit \(\xi_m\) konfinal. Demnach folgt: ist in der reduzierten Darstellung weder Zähler noch Nenner eine Limeszahl, so hat das Paar den Charakter \(c_{\sigma\sigma}\); ist der Zähler eine Limeszahl (mit \(\omega_\tau<\omega_\sigma\) konfinal), so hat das Paar den Charakter \(c_{\tau\sigma}\); ist der Nenner eine, so hat das Paar den Charakter \(c_{\sigma\tau}\). Z. B. haben für \(\sigma=1\) die Paare \(3|2\), \(\omega|1\), \(\omega+1|\omega\) die Charaktere \(c_{11}\), \(c_{01}\), \(c_{10}\).

Die Menge \(A\) ist nicht homogen, da sie verschiedene Elementcharaktere besitzt; nichtsdestoweniger hat sie einige der Homogenität ähnliche Eigenschaften, z. B. daß der Typus einer Mittelstrecke nur von den Charakteren der einschließenden Elemente abhängt; wir verzichten darauf einzugehen.

Es ist evident, wie man den Paaren \(\alpha|\beta\) mit \(\alpha>\beta\) links noch die Paare \(\alpha|\alpha=1|1\) und die Paare \(\alpha|\beta\) mit \(\alpha<\beta\) anzureihen hat, um die Menge \(A\) zu einem Analogon der Menge aller positiven Rationalzahlen zu vervollständigen.

\UnitStart{K6-10}{2}{§ 10. Initiale und finale Ordnung}{0}
\SecTitle{§ 10. Initiale und finale Ordnung.}
Die lexikographische Ordnung, an die wir uns bisher ausschließlich gehalten haben, entbehrt trotz ihrer natürlichen Einfachheit nicht einer gewissen Willkür und läßt sich durch andere Ordnungsprinzipien ersetzen. So könnte man, um Komplexe \(a=(\ldots,a_i,\ldots)\) mit dem Argument \(J\) zu ordnen, folgendes verabreden: wenn \(J\) ein nichtverschwindendes \emph{Anfangsstück} \(H\) hat, für dessen Elemente \(h\)
\[\text{stets }a_h\leqq b_h,\quad\text{ aber nicht stets }a_h=b_h\]
ist, so soll \(a<b\) gelten, und \(a>b\) soll mit \(b<a\) gleichbedeutend sein. Man überzeugt sich sofort, daß diese \emph{initiale Ordnung} das transitive Gesetz befolgt und die lexikographische als Spezialfall enthält; aber auch sie vermag eine beliebige Komplexmenge im allgemeinen nur teilweise zu ordnen.

Eine Modifikation hiervon, die wir auch noch als initiale Ordnung bezeichnen wollen, die aber nicht mehr als Verallgemeinerung \NFolio{190}der lexikographischen Ordnung angesehen werden kann, besteht darin, daß wir in der obigen Forderung das Zeichen \(\leqq\) zu \(<\) verschärfen. Wenn also ein von Null verschiedenes Anfangsstück \(H\) des Arguments existiert, wo durchweg
\[a_h<b_h,\]
so soll \(a<b\) sein.

Es bleibt uns dabei unbenommen, den Fall, daß weder \(a<b\), noch \(a>b\) ist, noch in anderer Weise zu zerlegen, als wir dies bisher getan haben (in \(a=b\) und \(a\parallel b\), \Go{de-K6-1}{§ 1}). Für Anwendungszwecke empfiehlt es sich, den Fall auszuzeichnen, daß in einem nichtverschwindenden Anfangsstück \(H\) von \(J\) durchweg
\[a_h=b_h\]
ist. Wir wollen in diesem Fall, statt ein neues Zeichen einzuführen, geradezu \(a=b\) definieren, womit wir also (nur in diesem Paragraphen) dem Gleichheitszeichen zwischen Komplexen einen neuen, erweiterten Sinn beilegen. Die Berechtigung hierzu liegt in der Gültigkeit gewisser formaler Gesetze, die wir nun einmal vom Gleichheitszeichen unter allen Umständen verlangen, und die wir sofort aufstellen werden. Zuvor verabreden wir noch für den vierten Fall, daß weder \(a<b\), noch \(a=b\), noch \(a>b\), das frühere, jetzt in engerem Sinne zu verstehende Zeichen \(a\parallel b\), und nennen dann \(a\) mit \(b\) unvergleichbar, in den drei ersten Fällen \(a\) mit \(b\) vergleichbar. Wir definieren also
\[\left\{\begin{aligned}&a<b,\quad\text{ wenn in }H\quad a_h<b_h,\\&a=b,\quad\text{ wenn in }H\quad a_h=b_h,\\&a>b,\quad\text{ wenn in }H\quad a_h>b_h,\\&a\parallel b\quad\text{ in jedem andern Fall.}\end{aligned}\right.\tag{1}\]
Dabei ist unter \(H\) ein nichtverschwindendes Anfangsstück von \(J\) verstanden.

Die formalen Gesetze dieser vier Zeichen (von denen \(\varrho\) ein beliebiges bedeute) sind:
\[a=a.\tag{2}\]
\[\begin{array}{rl}\text{Aus }&a<b,\quad a=b,\quad a>b,\quad a\parallel b\\\text{folgt }&b>a,\quad b=a,\quad b<a,\quad b\parallel a.\end{array}\tag{3}\]
\[\left\{\begin{array}{clcl}\text{Aus }&a=b,\quad b\varrho c&\text{ folgt }&a\varrho c,\\\Dito&a\varrho b,\quad b=c&\Dito&a\varrho c,\\\Dito&a<b,\quad b<c&\Dito&a<c,\\\Dito&a>b,\quad b>c&\Dito&a>c.\end{array}\right.\tag{4}\]
Aus ihnen, deren leichten Beweis wir dem Leser überlassen, geht auch die Zulässigkeit des Gleichheitszeichens hervor.

\NFolio{191}Statt von der lexikographischen Ordnung (nach ersten Differenzen) hätten wir nun auch von der antilexikographischen nach letzten Differenzen ausgehen und diese zu entsprechenden \emph{finalen Ordnungen} verallgemeinern oder modifizieren können; offenbar ändert sich dadurch an allem Bisherigen nichts weiter, als daß wir unter \(H\) ein nichtverschwindendes \emph{Endstück} des Arguments \(J\) zu verstehen haben. Für Anwendungen ziehen wir das Schema der finalen Ordnung vor, wie es durch die Definitionen (1) erklärt ist (\(H\supset 0\) ein Endstück von \(J\)).

Ein Produkt \(\gP_i^J A_i\) wird hierdurch wieder zu einer im allgemeinen nur teilweise geordneten Menge. Eine geordnete Teilmenge ist dadurch definiert, daß für je zwei verschiedene (d. h. nicht identische, also nicht im früheren, engeren Sinne gleiche) Komplexe \(a,b\) von ihr eine der Relationen \(a\lessgtr b\) bestehen soll; sie darf also auch von jeder Klasse gleicher Komplexe höchstens ein Element enthalten, und sie darf keine unvergleichbaren Elemente enthalten. Der Begriff einer \emph{größten geordneten Teilmenge} ist wie in \Go{de-K6-1}{§ 1} zu erklären, und man hätte eine Reihe Probleme vor sich wie bei der lexikographischen Ordnung, nämlich besonders interessante geordnete Teilmengen und eventuell größte geordnete Teilmengen auf ihren Typus zu untersuchen.

Wir begnügen uns mit einem einzigen sehr speziellen Beispiel, weil es das Modell abgibt für eine Anzahl Probleme der Analysis, die vielfach, aber ohne definitiven Erfolg behandelt worden sind.

Das Argument \(J\) sei die Menge der natürlichen Zahlen, und unsere Komplexe\Fn{\(a\equiv b\) bedeute, daß \(a\) und \(b\) im engeren Sinne gleich sind, also durchweg \(a_n=b_n\).}
\[a\equiv(a_1,a_2,\ldots,a_n,\ldots)\]
sollen reelle Zahlen \(a_n\) zu Elementen haben, also einfach Folgen reeller Zahlen sein. Bei finaler Ordnung ist also
\[a<b,\quad a=b,\quad a>b\]
zu definieren, wenn \emph{schließlich} (d. h. von einem gewissen Index an)
\[a_n<b_n,\quad a_n=b_n,\quad a_n>b_n\]
ist, und \(a\parallel b\) in jedem andern Falle. Die Menge aller reellen Zahlenfolgen hat, wie wir wissen, die Mächtigkeit des Kontinuums \(\aleph^{\aleph_0}=\aleph\).

Hieraus ergibt sich nun ein sehr einfacher Satz:

I. \emph{Zu jeder höchstens abzählbaren Menge von Zahlenfolgen gibt es eine größere und eine kleinere Zahlenfolge. Zu zwei höchstens abzählbaren Mengen von Zahlenfolgen,} \NFolio{192}\emph{falls jede Zahlenfolge der einen jeder Zahlenfolge der andern vorangeht, gibt es eine zwischen beiden Mengen liegende Zahlenfolge.}

Es sei \(F=(a,\penalty300 b,\penalty300 c,\penalty300 \ldots)\) eine Folge von Komplexen oder Zahlenfolgen.\Fn{Sollte es sich nur um eine endliche Menge handeln, so denke man sich eine der Zahlenfolgen unendlich oft gesetzt.} Wählen wir dann eine Zahlenfolge \(x\) gemäß den Ungleichungen
\[\begin{aligned}x_1&>a_1,\\x_2&>a_2,b_2,\\x_3&>a_3,b_3,c_3\text{ usw.}\end{aligned}\]
so ist \(x>a\), \(x>b\), \(x>c,\ldots\) Ebenso kann man ein \(x\) angeben, das allen Elementen von \(F\) vorangeht.

Ferner seien \(F\) und \(G=(p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) zwei solche Folgen, und jedes Element von \(F\) gehe jedem Element von \(G\) voran, also
\[a,b,c,\ldots<p,q,r,\ldots\]
Man kann demgemäß eine Reihe wachsender natürlicher Zahlen \(\lambda<\mu<\nu<\pi<\ldots\) so bestimmen, daß
\[\begin{aligned}a_n&<p_n&&\text{ für }n\geqq\lambda,\\a_n,b_n&<p_n,q_n&&\text{ für }n\geqq\mu,\\a_n,b_n,c_n&<p_n,q_n,r_n&&\text{ für }n\geqq\nu\text{ usw.}\end{aligned}\]

Wählt man dann eine Zahlenfolge \(x\) gemäß den Ungleichungen
\[\begin{aligned}a_n&<x_n<p_n&&\text{ für }\lambda\leqq n<\mu,\\a_n,b_n&<x_n<p_n,q_n&&\text{ für }\mu\leqq n<\nu,\\a_n,b_n,c_n&<x_n<p_n,q_n,r_n&&\text{ für }\nu\leqq n<\pi\text{ usw.,}\end{aligned}\]
so ist \(a<x<p\), \(b<x<q\), \(c<x<r,\ldots\) oder \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots<x<p,\penalty300 q,\penalty300 r,\penalty300 \ldots\), \(x\) liegt zwischen den Elementen von \(F\) und \(G\).

Für eine \emph{größte geordnete} Menge von Zahlenfolgen folgt aus I unmittelbar, daß sie mit keiner Menge von der Mächtigkeit \(\leqq\aleph_0\) konfinal oder koinitial sein kann und daß in ihr zwei Mengen von der Mächtigkeit \(\leqq\aleph_0\) niemals benachbart sein können. Sie ist also (\Go{de-K6-8}{§ 8}) eine \(\eta_1\)-Menge, von welchem Begriff wir hier somit eine wichtige Anwendung erhalten. Da sie eine Menge vom Normaltypus \(\eta_1\) und der Mächtigkeit \(2^{\aleph_0}=\aleph\) enthält und ihrerseits in der Menge aller Zahlenfolgen von der Mächtigkeit \(\aleph\) enthalten ist, so ist sie genau von der Mächtigkeit des Kontinuums.

Damit ist freilich alles Wesentliche erschöpft, was wir über diese Mengen wissen. Wenn das Kontinuum von der zweiten Mächtigkeit \(\aleph_1\) ist, so sind alle solche Mengen vom Normaltypus \(\eta_1\). \NFolio{193}Die noch offene Kontinuumfrage einerseits und die erhebliche Unbestimmtheit in der Konstruktion solcher größter geordneter Mengen andererseits beschränken unsere Kenntnisse auf dieses Minimum.

Wir haben unser Beispiel absichtlich so formuliert, daß die Verbindung mit der Theorie der geordneten Mengen gewahrt blieb und eine allgemeine Untersuchung final geordneter Komplexmengen nach demselben Verfahren leicht durchgeführt werden kann. Andererseits, wenn es sich um reelle Komplexe (Komplexe, deren Elemente reelle Zahlen sind) handelt, so kann man natürlich spezielle Eigenschaften der reellen Zahlen, z. B. ihre Verknüpfungen durch die vier Spezies, ins Spiel ziehen und damit den Boden der allgemeinen Mengenlehre verlassen. Dies tun wir schon, wenn wir an der Definition der finalen Rangordnung die kleine Umformung anbringen, daß wir \(a\lesseqqgtr b\) definieren, wenn die Differenzen \(a_n-b_n\) schließlich \(\lesseqqgtr 0\) werden; denn von einer Differenz kann bei Elementen einer beliebigen geordneten Menge nicht gesprochen werden. Wir tun es ebenso, wenn wir, unter Beschränkung auf Folgen positiver Zahlen, \(a\lesseqqgtr b\) definieren, falls der Quotient \(a_n/b_n\) schließlich \(\lesseqqgtr 1\) wird. Auf diesem Standpunkt lassen sich natürlich noch viele andere Ordnungen definieren, von denen wir eine in der Literatur besonders häufige hervorheben und durch eingeklammerte Ordnungszeichen andeuten wollen: man sagt, unter Beschränkung auf Folgen positiver Zahlen, daß
\[a(<)b,\quad a(=)b,\quad a(>)b,\]
wenn
\[\lim\frac{a_n}{b_n}=0,\quad\lim\frac{a_n}{b_n}\neq 0,\quad\lim\frac{b_n}{a_n}=0,\]
während man \(a(\parallel)b\) definiert, wenn weder \(\lim\frac{a_n}{b_n}\) noch \(\lim\frac{b_n}{a_n}\) existiert. Sei es, daß man diese „infinitäre“ Ordnung direkt untersucht, sei es, daß man sie auf unsere finale Ordnung zurückführt\Fn{Z. B. bedeutet \(a(<)b\), daß für jede natürliche Zahl \(m\) die Zahlenfolge \(ma\equiv(ma_1,ma_2,\ldots)\) final kleiner als die Zahlenfolge \(b\) ist.}, erkennt man leicht, daß sich nichts Wesentliches ändert und insbesondere der Satz I mit seinen Konsequenzen bestehen bleibt. Der Leser übersieht jetzt, daß alle Probleme, die sich auf Graduierung des schließlichen Verlaufs von Zahlenfolgen beziehen, sei es ihres Null- oder Unendlichwerdens, ihrer Konvergenz oder Divergenz u. dgl., in der Hauptsache sich dem Schema unseres obigen Beispiels fügen, und daß die eigentümlichen Schwierigkeiten dieser Probleme auf der eventuellen Unvergleichbarkeit und unserer geringen Bekanntschaft mit der Struktur der größten geordneten Mengen beruhen. Genau dasselbe gilt, wenn man die Zahlenfolgen durch Funktionen \NFolio{194}einer reellen Variablen ersetzt, und die Untersuchungen über Wachstum von Funktionen, Konvergenz und Divergenz uneigentlicher bestimmter Integrale usw. zeigen ebenfalls denselben Typus wie unsere obige Betrachtung über finale Ordnung von Zahlenfolgen.

\UnitStart{K6-11}{2}{§ 11. Komplexe reeller Zahlen}{0}
\SecTitle{§ 11. Komplexe reeller Zahlen.}
Wenn wir Komplexe \(a=(\ldots,a_i,\ldots)\) mit dem Argument \(J\) betrachten und voraussetzen, daß die Elemente \(a_i\) \emph{reelle Zahlen} sind, so lassen sich, wie wir in \Go{de-K6-10}{§ 10} hervorhoben, die Verknüpfungen reeller Zahlen auch auf diese Zahlenkomplexe übertragen, wenigstens zum Teil. So liegt es nahe, die Summe resp. Differenz zweier Komplexe als Komplex der Summen resp. Differenzen zu definieren:
\[\left\{\begin{aligned}a+b&=(\ldots,a_i+b_i,\ldots,a_k+b_k,\ldots)\\a-b&=(\ldots,a_i-b_i,\ldots,a_k-b_k,\ldots).\end{aligned}\right.\tag{1}\]
Das Analoge könnte auch noch für das Produkt geschehen, also
\[ab=(\ldots,a_ib_i,\ldots,a_kb_k,\ldots),\]
für den Quotienten
\[\frac{a}{b}=\left(\ldots,\frac{a_i}{b_i},\ldots,\frac{a_k}{b_k},\ldots\right)\]
indessen nur dann, wenn kein Element \(b_i\) Null ist. Die Division ist damit also nur sehr unvollkommen definiert, denn das Ideal wäre doch, nur einen einzigen Komplex, den Nullkomplex \((\ldots,\penalty300 0,\penalty300 \ldots,\penalty300 0,\penalty300 \ldots)\), der aus lauter Nullen besteht, als Divisor ausschließen zu müssen, während hier schon alle Komplexe, die auch nur eine Null enthalten, auszuschließen sind. Aus diesem Grunde und noch anderen spielt die soeben definierte Multiplikation und Division keine hervorragende Rolle, und man hat sich nach geeigneteren Definitionen umgesehen. Wir erinnern den Leser hier nur an die Multiplikation und Division von Zahlenpaaren \(a=(a_1,a_2)\):
\[\begin{aligned}ab&=(a_1b_1-a_2b_2,\quad a_1b_2+a_2b_1),\\\frac{a}{b}&=\left(\frac{a_1b_1+a_2b_2}{b_1^2+b_2^2},\quad\frac{a_2b_1-a_1b_2}{b_1^2+b_2^2}\right)\text{ für }b\neq(0,0),\end{aligned}\]
die in der Tat nur die Division durch das Nullpaar \((0,0)\) ausschließt und ersichtlich nichts anderes ist, als die Multiplikation und Division der gewöhnlichen komplexen Zahlen \(a_1+ia_2\): in dieser Weise, als Paare reeller Zahlen, werden ja die komplexen Zahlen nach dem Vorgang von R. \Name{Hamilton} heute in allen Lehrbüchern und Vorlesungen definiert. Wir erinnern weiter daran, daß es noch ein System von reellen Zahlenkomplexen mit vier Elementen, die \Name{Hamilton}schen Quaternionen \(a=(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\) gibt, zwischen denen sich ebenfalls eine allerdings nichtkommutative Multiplikation mit \NFolio{195}entsprechenden Divisionen definieren läßt, mit alleiniger Ausschließung der Division durch \((0,\penalty300 0,\penalty300 0,\penalty300 0)\). Nach einem Satze von G. \Name{Frobenius} sind die reellen Zahlen, die gewöhnlichen komplexen Zahlen und die Quaternionen die einzigen Systeme von Zahlenkomplexen mit endlichem Argument, die nur die Division durch den Nullkomplex ausschließen.\Fn{Natürlich sind hierbei gewisse Bedingungen hinzuzufügen, denen die Verknüpfungen unterworfen werden.} Sieht man von dieser Forderung wieder ab, so gibt es schon im Falle endlichen Argumentes sehr viele und verschiedene Arten, Multiplikation und Division (bei nichtkommutativer Multiplikation zwei Divisionen) zu definieren. Die Theorie der Systeme komplexer Zahlen, in der diese Fragen behandelt werden, liegt uns hier natürlich fern, und darum werden wir auf unserm Standpunkt darauf verzichten müssen, auch die Multiplikation und Division von Zahlenkomplexen in den Kreis unserer allgemeinen Betrachtung zu ziehen.

Statt dessen heben wir ein anderes Moment hervor, das der \emph{Ordnung}, das wieder in der eben erwähnten Theorie von geringerer Bedeutung ist. Wir kehren dabei zur \emph{lexikographischen} Ordnung zurück. Wenn wir dann eine geordnete Menge von Zahlenkomplexen mit der durch (1) definierten Addition und Subtraktion betrachten, den Nullkomplex \((\ldots,\penalty300 0,\penalty300 \ldots,\penalty300 0,\penalty300 \ldots)\) einfach mit 0 bezeichnen und einen Komplex \(a>0\) positiv, einen Komplex \(a<0\) negativ nennen, so stellt sich schon im Fall von Zahlenpaaren eine Erscheinung ein, die im Gebiete der reellen Zahlen nicht auftritt: es kann nämlich ein positives Element \(a\) nicht nur größer sein als ein positives Element \(b\), sondern auch größer als jedes Vielfache von \(b\), d. h. größer als \(b+b\), \(b+b+b,\ldots\). Das ist z. B. der Fall mit \(a=(1,0)\) und
\[b=(0,1),\quad b+b=(0,2),\quad b+b+b=(0,3),\ldots.\]
Ein solches System nennt man \emph{nichtarchimedisch}; indem man üblicherweise den Tatbestand, daß ein positives Element nach genügend häufiger Vervielfachung jedes andere positive Element übertrifft, als das \emph{Axiom des \Name{Archimedes}} bezeichnet. Man kann das obige Verhalten von \(a\) und \(b\) auch dadurch charakterisieren, daß man \(a\) unendlich groß gegen \(b\), \(b\) unendlich klein gegen \(a\) nennt.

Man sieht unmittelbar, daß im Falle eines beliebigen Argumentes \(J\) von den positiven Komplexen \(a,b\) stets \(a\) unendlich groß gegen \(b\) wird, sobald der kritische Index (die erste Differenzstelle) zwischen \(a\) und dem Nullkomplex dem kritischen Index zwischen \(b\) und dem Nullkomplex vorangeht. Denn sind \(i,k\) diese kritischen \NFolio{196}Indices und \(i<k\), so ist \(a_h=0\) für \(h<i\), \(a_i>0\), während die Komplexe \(b\), \(b+b\), \(b+b+b,\ldots\) an allen Stellen \(\leqq i\) Nullen tragen, also lexikographisch \(<a\) sind.

Um diese Frage noch etwas eingehender zu behandeln, sehen wir zunächst von unseren Komplexen ab und definieren ein \emph{Größensystem} als eine \emph{geordnete} Menge, zwischen deren Elementen (Größen) eine folgenden Bedingungen genügende \emph{Addition} definiert ist:

Je zwei Elemente \(\alpha\), \(\beta\) des Systems bestimmen eindeutig ein drittes Element \(\alpha+\beta\) des Systems. Diese Addition ist kommutativ und assoziativ:
\[\beta+\alpha=\alpha+\beta,\quad(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma).\]
Sie ist eindeutig umkehrbar, also zwei Elemente \(\alpha\), \(\beta\) des Systems bestimmen eindeutig ein drittes Element \(\beta-\alpha\) des Systems, für welches
\[\alpha+(\beta-\alpha)=\beta.\]
Endlich soll aus \(\alpha<\beta\) stets \(\gamma+\alpha<\gamma+\beta\) folgen. Eine solche Addition heiße kurz eine \emph{normale} Addition.

Es ist stets \(\alpha-\alpha=\beta-\beta\); dieses Element des Systems wird mit 0 bezeichnet, so daß, für jedes Element \(\alpha\), \(\alpha+0=\alpha\) ist.

Das Element \((\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)\) wird auch mit \(\alpha+\beta+\gamma\) bezeichnet, und analog für jede endliche Zahl von Summanden. Man schreibt
\[1\alpha=\alpha,\quad 2\alpha=\alpha+\alpha,\quad 3\alpha=\alpha+\alpha+\alpha,\ldots;\]
ferner wird\Fn{Hier ist 0 links die Zahl 0, rechts das Element 0 des Größensystems; diese Zweideutigkeit ist unschädlich.} \(0\alpha=0\), \(-\alpha=0-\alpha\) und für jede natürliche Zahl \(n\)
\[(-n)\alpha=-(n\alpha)=0-(n\alpha)\]
gesetzt, womit \(m\alpha\) für jede ganze Zahl \(m\) definiert ist. Jede ganzzahlige lineare Verbindung \(m_1\alpha_1+m_2\alpha_2+\ldots+m_n\alpha_n\) von Elementen des Systems ist wieder ein Element des Systems.

Aus \(\alpha<\beta\) folgt
\[2\alpha=\alpha+\alpha<\alpha+\beta<\beta+\beta=2\beta,\]
und ebenso \(n\alpha<n\beta\) für jede natürliche Zahl \(n\). Aus \(n\alpha=n\beta\) folgt also umgekehrt \(\alpha=\beta\); demnach gibt es zu einem Element \(\gamma\) des Systems höchstens ein Element \(\alpha\) derart, daß \(n\alpha=\gamma\). Wenn ein solches im System vorhanden ist, so bezeichnen wir es mit \(\alpha=\frac{1}{n}\gamma\). Wenn nicht, so läßt sich das Größensystem stets zu einem solchen erweitern, in dem auch jeder Bruchteil eines jeden Elements \NFolio{197}vorkommt. Denn man bilde aus den Elementen des Systems und den natürlichen Zahlen die Paare \((\alpha,p)\) und definiere
\[(\alpha,p)\lesseqqgtr(\beta,q)\quad\text{ für }\quad q\alpha\lesseqqgtr p\beta,\]
ferner
\[(\alpha,p)+(\beta,q)=(q\alpha+p\beta,pq),\]
so bilden, wie leicht zu sehen, diese Paare wieder ein Größensystem, in dem zu jedem Element \((\alpha,p)\) auch der \(n^{\text{te}}\) Teil \((\alpha,pn)\) vorhanden ist; den Elementen \(\alpha\) des alten Systems entsprechen umkehrbar eindeutig, unter Erhaltung von Addition und Ordnung, die Paare \((\alpha,1)\) des neuen. Wir wollen zur Vereinfachung gleich das ursprüngliche System als ein solches mit Teilbarkeit der Elemente annehmen. Dann ist für jedes Element \(\alpha\) auch \(\frac{1}{n}\alpha\) definiert, ebenso für jede rationale Zahl \(r=\frac{m}{n}\) mit positivem Nenner
\[r\alpha=m\beta,\quad\beta=\frac{1}{n}\alpha.\]
Jede rationalzahlige lineare Verbindung \(r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n\) von Elementen des Systems ist wieder ein Element des Systems.

Sind \(\alpha,\beta\) zwei positive Elemente \((\alpha>0,\beta>0)\), so sind drei Fälle möglich:

\emph{Entweder} ist, für jede natürliche Zahl \(n\), \(n\alpha<\beta\). Dann heißt \(\alpha\) unendlich klein gegen \(\beta\), wofür wir \(\alpha(<)\beta\) schreiben; insbesondere ist dann auch \(\alpha<\beta\).

\emph{Oder} für jede natürliche Zahl \(n\) ist \(\alpha>n\beta\). Dann heißt \(\alpha\) unendlich groß gegen \(\beta\), geschrieben \(\alpha(>)\beta\). Dieser Fall, wo \(\alpha>\beta\), schließt den vorigen aus.

\emph{Oder} drittens, es tritt keiner der beiden ersten Fälle ein; \(\alpha\) heiße endlich gegen \(\beta\), geschrieben \(\alpha(=)\beta\). Es gibt also dann natürliche Zahlen \(p,q\) derart, daß \(p\alpha\geqq\beta\) und \(\alpha\leqq q\beta\), von denen die eine gleich 1 angenommen werden kann.

Wenn die beiden ersten Fälle niemals eintreten, so ist das System archimedisch, andernfalls nichtarchimedisch.

Für Elemente \(\alpha,\beta\), die positiv oder negativ (aber nicht Null) sind, wollen wir \(\alpha(\lesseqqgtr)\beta\) definieren, je nachdem für ihre \emph{Beträge} \(|\alpha|(\lesseqqgtr)|\beta|\) ist; unter dem Betrag \(|\alpha|\) verstehen wir das positive von den beiden Elementen \(\pm\alpha\). Das Element 0 können wir, wenn wir wollen, als unendlich klein gegen jedes andere Element definieren oder auch von der Vergleichung ausschließen.

Die formalen Gesetze dieser Zeichen sind dieselben wie gewöhnlich. Aus den transitiven Gesetzen schließt man: alle gegen ein Element \(\alpha\neq 0\) endlichen Elemente sind auch gegeneinander endlich; wird ihre Menge als eine \emph{Größenklasse} \(K(\alpha)\) bezeichnet, \NFolio{198}so haben zwei verschiedene Größenklassen kein Element gemein; ist \(\alpha\) unendlich klein gegen \(\beta\), so ist jedes Element der Klasse \(K(\alpha)\) unendlich klein gegen jedes Element der Klasse \(K(\beta)\). Sagt man in diesem Fall, daß die Klasse \(K(\alpha)\) der Klasse \(K(\beta)\) vorangehe oder daß \(K(\alpha)\) die niedere, \(K(\beta)\) die höhere Klasse sei, so bilden die Klassen eine geordnete Menge, die im Fall eines nichtarchimedischen Systems aus mindestens zwei Elementen besteht, während ein archimedisches nur eine Klasse liefert.\Fn{Das Element 0 rechnen wir keiner Klasse zu.} Die Summe aller Klassen ist die Menge der von 0 verschiedenen Größen des Systems.

Prüfen wir auf Grund dieser Festsetzungen unsere Komplexmengen mit dem Argument \(J\), so zeigt sich unmittelbar, daß wir, und zwar noch in verschiedener Weise, nichtarchimedische Größensysteme erhalten, deren Klassenmenge mit dem \emph{Exponenten} \(E=J^*\) ähnlich ist. Die Ordnung soll, wie gesagt, lexikographisch und Addition nebst Subtraktion durch (1) definiert sein. Das Größensystem, das wir aus Komplexen bilden wollen, muß jedenfalls, wenn \(a\) eins seiner Elemente ist, den Komplex \(a-a\), d. h. den Nullkomplex \(0=(\ldots,0,\ldots)\) enthalten; um dann eine \emph{geordnete} Menge zu konstruieren, verfahren wir nach den Prinzipien in \Go{de-K6-3}{§ 3} und bilden zunächst die Menge \(A\) aller mit 0 kongruenten Komplexe \(a\), derer also, für welche die Menge der Indices, wo \(a_i\neq 0\), eine wohlgeordnete Teilmenge von \(J\) ist. Das ist also nichts anderes als die Maximalpotenz
\[A=(M,0)^{J^*}\]
mit der Menge \(M\) der reellen Zahlen als Basis und der Zahl 0 als Hauptelement. Da aus \(a\equiv 0\), \(b\equiv 0\) auch \(a\pm b\equiv 0\) folgt, so ist im System \(A\) eine unseren Forderungen genügende Addition definiert, eine normale Addition also, da offenbar mit \(a<b\) zugleich \(c+a<c+b\) ist. Ist \(f(a)\) der kritische Index zwischen \(a\) und dem Nullkomplex und etwa \(a>b>0\), so ist \(f(a)\leqq f(b)\); wir wiesen bereits darauf hin, daß für \(f(a)<f(b)\) gewiß \(b\) unendlich klein gegen \(a\) ist, wovon offenbar auch die Umkehrung gilt. Allgemein, für zwei von 0 verschiedene Komplexe, ist also \(a(\lesseqqgtr)b\), je nachdem \(f(a)\gtreqqless f(b)\); jedem Index \(i\) entspricht also eine Größenklasse \(K_i\), nämlich die Menge aller Komplexe \(a\), für die \(f(a)=i\), und diese Klassen haben die umgekehrte Rangordnung der Indices in \(J\) oder dieselbe Rangordnung wie die Indices in \(J^*=E\). Die Klassenmenge ist daher mit \(E\) ähnlich, und man sieht, daß man nichtarchimedische Größensysteme mit beliebig vorgeschriebenem Typus ihrer Klassenmenge bilden kann.

Die Maximalpotenz ist aber nicht das einzige System dieser \NFolio{199}Art. Auch Teilpotenzen vom Grade \(\xi\) leisten dasselbe, d. h. die Menge
\[A_\xi=(M,0)_\xi^{J^*}\]
aller Komplexe \(a\), die für die reguläre Anfangszahl \(\omega_\xi\) mit dem Nullkomplex kongruent sind, ist wieder ein Größensystem mit einer Klassenmenge \(\simeq E\). Das beruht darauf, daß aus \(a\equiv 0(\omega_\xi)\), \(b\equiv 0(\omega_\xi)\) wieder \(a\pm b\equiv 0(\omega_\xi)\) folgt.

Weiter kann auch die Basis noch verändert werden; es genügt, statt der Menge der reellen Zahlen die der rationalen Zahlen oder der Zahlen \(r_1+r_2\sqrt{2}\) (\(r_1,r_2\) beliebige rationale Zahlen) u. dgl. zu wählen. Das allgemeinste für \(M\) zulässige System reeller Zahlen muß offenbar so beschaffen sein, daß in ihm Addition und Subtraktion und, falls wir Teilbarkeit der Komplexe verlangen, auch die Division durch natürliche Zahlen ausführbar ist. Ist \(X\) eine beliebige Menge reeller Zahlen und verstehen wir unter \(\mu X\) den Inbegriff der Zahlen, die als ganzzahlige lineare Verbindungen
\[m_1x_1+m_2x_2+\ldots+m_nx_n\]
von endlich vielen Zahlen \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) der Menge \(X\) darstellbar sind, unter \(\varrho X\) den Inbegriff der Zahlen, die ebenso als rationalzahlige lineare Verbindungen
\[r_1x_1+r_2x_2+\ldots+r_nx_n\]
darstellbar sind, so muß demnach \(M=\mu M\), resp. \(M=\varrho M\) sein. Dazu ist notwendig, daß \(M\) ein System der Form \(\mu X\), resp. \(\varrho X\) sei; dies ist aber auch hinreichend, da \(\mu\mu X=\mu X\) und \(\varrho\varrho X=\varrho X\) ist. Es ist also für \(M\) irgend ein System \(\mu X\) resp. \(\varrho X\) zulässig, bei beliebiger\Fn{Natürlich soll \(X\) weder die Nullmenge sein noch aus der einzigen Zahl \(0\) bestehen.} Menge \(X\); und schließlich kann man auch die Komplexelemente \(a_i\) verschiedene Mengen \(A_i\) dieser Art durchlaufen lassen, also von Potenzen zu Produkten übergehen. Allgemein also ist zu sagen, daß jene Maximalpotenz \(A=(M,0)^E\) (mit der Menge der reellen Zahlen als Basis und der Zahl \(0\) als Hauptelement) und geeignete Teilmengen von ihr Größensysteme mit einer Klassenmenge \(\simeq E\) liefern.

Es ist interessant und wirft ein neues Licht auf unseren Produkt- und Potenzbegriff, daß umgekehrt, wie H. \Name{Hahn} bewiesen hat, die zuletzt genannten Größensysteme auch die allgemeinsten ihrer Art sind, oder präziser: \emph{man kann jedes Größensystem mit einer Klassenmenge \(\simeq E\) auf eine Teilmenge der Maximalpotenz \((M,0)^E\) umkehrbar eindeutig unter Erhaltung von Rangordnung und Addition abbilden.} Wenn also \NFolio{200}ein beliebiges Größensystem vorliegt, dessen Klassenmenge zu \(E\) ähnlich ist, so kann man seinen Größen \(\alpha,\beta,\ldots\) Komplexe \(a,b,\ldots\) mit dem Argument \(J=E^*\) zuordnen, die sämtlich mit dem Nullkomplex kongruent sind, d. h. nur an einer wohlgeordneten Teilmenge von \(J\) nichtverschwindende Elemente aufweisen, und zwar so, daß mit \(\alpha\lessgtr\beta\) zugleich \(a\lessgtr b\) ist und daß der Größe \(\alpha+\beta\) der Komplex \(a+b\) entspricht.

Um dies zu beweisen, nehmen wir wieder das Größensystem \(\Gamma\) derart an, daß es unbeschränkte Teilung seiner Elemente gestattet (wenn der Satz für ein solches gilt, gilt er natürlich auch für jedes Teilsystem von \(\Gamma\)). Ist \(\Delta\) eine beliebige Teilmenge von \(\Gamma\), so bezeichnen wir die Menge der Größen, die sich als rationalzahlige lineare Verbindungen
\[r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n\]
von endlich vielen Größen \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n\) aus \(\Delta\) darstellen lassen, mit \(\varrho\Delta\), analog einer vorhin angewandten Bezeichnung. Ist ebenso \(D\) eine beliebige Menge von Komplexen, so bedeute \(\varrho D\) die Menge der Komplexe
\[r_1a_1+r_2a_2+\ldots+r_na_n,\]
die aus endlich vielen Komplexen \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) von \(D\) mit rationalen Koeffizienten zusammengesetzt sind.\Fn{Natürlich ist, für \(a=(\ldots,\penalty300 a_i,\penalty300 \ldots,\penalty300 a_k,\penalty300 \ldots)\), unter \(ta\) der Komplex \((\ldots,\penalty300 ta_i,\penalty300 \ldots,\penalty300 ta_k,\penalty300 \ldots)\) zu verstehen, wobei \(t\) irgend eine reelle Zahl sein kann.}

Wir nennen die Größen \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n\) \emph{abhängig}, wenn eine Relation
\[r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n=0\]
zwischen ihnen besteht, deren rationale Koeffizienten (die man hier auch ganzzahlig annehmen kann) nicht sämtlich verschwinden; andernfalls \emph{unabhängig}. Eine Größenmenge \(\Delta\subseteqq\Gamma\) heißt unabhängig, wenn je \(n\) verschiedene ihrer Größen unabhängig sind (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)). Es ist evident, daß es \emph{größte unabhängige} Teilmengen von \(\Gamma\) gibt; der Beweis dafür ist genau ebenso wie der für die Existenz größter geordneter Teilmengen einer teilweise geordneten Menge (\Go{de-K6-1}{§ 1}) zu führen, nämlich: man wende das \Name{Zermelo}sche Wohlordnungsverfahren in der Weise an, daß als ausgezeichnetes Element von \(\Gamma'\), \emph{wenn möglich}, ein Element von \(\Gamma-\varrho\Gamma''\) (\(\Gamma''=\Gamma-\Gamma'\)) gewählt wird. Hierdurch wird eine Wohlordnung
\[\Gamma=\{\alpha_0,\alpha_1,\ldots\}\]
definiert. Da \(\Gamma\) selbst kein unabhängiges System ist, so gibt es ein erstes Element \(\alpha_\lambda\), das als rationalzahlige lineare Verbindung \NFolio{201}vorangehender Elemente (d. h. solcher mit kleineren Indices) darstellbar ist. Die Menge dieser vorangehenden Elemente
\[\Delta=\{\alpha_0,\alpha_1,\ldots,\alpha_\xi,\ldots\}\quad(\xi<\lambda)\tag{2}\]
ist dann unabhängig; sie ist ferner eine größte unabhängige Teilmenge, denn \(\alpha_\lambda\) ist das ausgezeichnete Element von \(\Gamma-\Delta\), sollte also als Element von \(\Gamma-\varrho\Delta\) gewählt werden, wenn möglich, d. h. wenn diese Menge von Null verschieden ist. Da \(\alpha_\lambda\) aber dieser Menge nicht (sondern der Menge \(\varrho\Delta\)) angehört, so muß sie \(0\) sein; demnach ist \(\Gamma=\varrho\Delta\), und jede Größe des Systems ist also durch Größen aus \(\Delta\) linear mit rationalen Koeffizienten ausdrückbar. Wir nennen eine solche größte unabhängige Teilmenge \(\Delta\) eine \emph{Basis} von \(\Gamma\). Es ist klar, daß die Darstellung einer beliebigen Größe \(\alpha\) durch die Größen der Basis, abgesehen von Hinzufügung oder Weglassung von Gliedern mit verschwindenden Koeffizienten, nur auf eine Weise möglich ist; d. h. schreibt man
\[\alpha=\sum r_\xi\alpha_\xi,\tag{3}\]
wobei aber nur eine endliche Anzahl von Koeffizienten \(r_\xi\) von \(0\) verschieden ist, so sind die \(r_\xi\) durch \(\alpha\) eindeutig bestimmt, da sich andernfalls durch Subtraktion eine Abhängigkeit zwischen den Größen der Basis ergeben würde.

Unser Problem, die Größenmenge \(\Gamma\) unter Erhaltung von Addition und Ordnung auf eine Komplexmenge \(C\) abzubilden, vereinfacht sich durch Einführung einer Basis \(\Delta\) wesentlich. Wir brauchen nur den Größen der Basis Komplexe zuzuordnen, deren Menge
\[D=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\lambda)\tag{4}\]
unabhängig ist, und dann der Größe (3) den Komplex
\[a=\sum_\xi r_\xi a_\xi\tag{5}\]
entsprechen zu lassen. Für \(\alpha\neq\beta\) ist dann auch \(a\neq b\), und der Größe \(\alpha+\beta\) entspricht der Komplex \(a+b\). Wenn wir ferner jeden Komplex \(a_\xi\equiv 0\) wählen, so ist auch \(a\equiv 0\). Damit wäre also \(\Gamma\) eindeutig umkehrbar und mit Erhaltung der Addition auf eine Teilmenge \(C\) jener Maximalpotenz \(A=(M,0)^E\) abgebildet, falls \(J=E^*\) das Argument der Komplexe ist. Was die Erhaltung der Ordnung, die Ähnlichkeit der Abbildung betrifft, so ist zu bemerken: zunächst genügt es, daß jeder positiven Größe ein positiver Komplex, jeder negativen Größe ein negativer Komplex entspricht, denn dann folgt aus \(\alpha-\beta\lessgtr 0\) auch \(a-b\lessgtr 0\), aus \(\alpha\lessgtr\beta\) also \(a\lessgtr b\). Ist ferner \NFolio{202}in der Darstellung (3) \(\eta\) die größte Ordnungszahl, der ein nichtverschwindender Koeffizient \(r_\eta\) entspricht, so ist (\(\xi<\eta\))
\[\alpha=\sum_\xi r_\xi\alpha_\xi+r_\eta\alpha_\eta=r_\eta(\alpha_\eta-\beta),\]
wobei
\[\beta=-\sum_\xi\frac{r_\xi}{r_\eta}\alpha_\xi\]
eine aus Größen der Menge
\[\Delta_\eta=\{\alpha_0,\alpha_1,\ldots,\alpha_\xi,\ldots\}\quad(\xi<\eta)\tag{6}\]
gebildete rationalzahlige lineare Verbindung, also eine Größe aus \(\varrho\Delta_\eta\) ist. Das Vorzeichen von \(\alpha\) ist, je nachdem \(r_\eta\) positiv oder negativ ist, dasselbe oder das entgegengesetzte wie das von \(\alpha_\eta-\beta\). Da für die entsprechenden Komplexe dasselbe gilt, so folgt: um die Abbildung ähnlich zu machen, genügt es, daß \(a_\eta-b\) dasselbe Zeichen wie \(\alpha_\eta-\beta\) habe, wo \(b\) der der Größe \(\beta\) entsprechende Komplex aus \(\varrho D_\eta\) und
\[D_\eta=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\eta)\tag{7}\]
ist, d. h. es genügt, jeder Größe \(\alpha_\eta\) der Basis einen Komplex \(a_\eta\) zuzuordnen, der zu allen Komplexen \(b\) der Menge \(\varrho D_\eta\) dieselbe Ordnung hat wie \(\alpha_\eta\) zu den Größen \(\beta\) der Menge \(\varrho\Delta_\eta\). Es ist also induktiv zu zeigen, daß eine solche Wahl für \(\eta\) möglich ist, wenn sie für jedes \(\xi<\eta\) bereits geglückt, d. h. die Menge \(\varrho D_\eta\) auf \(\varrho\Delta_\eta\) ähnlich abgebildet ist. Die oben noch aufgestellte Bedingung der Unabhängigkeit der Menge \(D\) ist bei diesem Verfahren von selber gesichert und braucht also nicht weiter beachtet zu werden.

Dagegen spezialisieren wir die Abbildung noch durch die folgende Vorschrift. Die Klassenmenge des Größensystems war mit \(J^*\) ähnlich angenommen; es entspricht also jedem Index \(i\) eine Größenklasse \(K_i\), wobei aber die Klassen die umgekehrte Ordnung wie die Indices in \(J\) haben. Den Klassenindex einer Größe \(\alpha\neq 0\) des Systems bezeichnen wir mit \(f(\alpha)\), wobei also \(i=f(\alpha)\) besagt, daß \(\alpha\) zur Klasse \(K_i\) gehört. Es ist \(f(\alpha)\lesseqqgtr f(\beta)\), je nachdem \(\alpha(\gtreqqless)\beta\). Andererseits soll, für einen Komplex \(a\neq 0\), \(f(a)\) wie bisher den kritischen Index von \(a\) mit dem Komplex \(0\) bedeuten; \(f(a)=i\) besagt also, daß \(a_i\) das erste nichtverschwindende Element von \(a\) ist. Die Abbildung soll dann die Forderung \(f(\alpha)=f(a)\) erfüllen, einer Größe der Klasse \(K_i\) soll ein Komplex mit dem kritischen Index \(i\) entsprechen; wir werden sofort zeigen, daß man diese Bedingung erfüllen kann.

Bezüglich der Wahl der Basis sind noch mancherlei spezielle Annahmen gestattet. So können wir alle Basisgrößen positiv annehmen; ferner ist, wenn \(\beta_\eta\) irgend eine Größe aus \(\varrho\Delta_\eta\) bedeutet, leicht einzusehen, daß auch die Größen \(\alpha_\eta-\beta_\eta\) eine Basis bilden. Endlich kann man erreichen, daß \(\Delta\) eine vorgegebene unabhängige \NFolio{203}Größenmenge \(\Delta'\) als Teilmenge und sogar als Abschnitt enthält (indem man, wie in \Go{de-K6-1}{§ 1}, bei der Wohlordnung vorschreibt, daß das ausgezeichnete Element von \(\Gamma'\), wenn möglich, zu \(\Delta'\) gehören soll).

Wählt man aus jeder Klasse \(K_i\) ein positives Element \(\varepsilon_i\), so bilden diese offenbar ein unabhängiges\Fn{Gehören \(\alpha\) und \(\beta\) zu einer Klasse, so gehört \(\alpha+\beta\) zur selben oder zu einer niederen Klasse; ist hingegen \(\beta\) unendlich klein gegen \(\alpha\), so gehört \(\alpha+\beta\) zur selben Klasse wie \(\alpha\). Ist \(\alpha(>)\beta(>)\gamma(>)\ldots\), so ist \(\alpha+\beta+\gamma+\ldots(=)\alpha\). Größen verschiedener Klassen sind danach stets unabhängig.} Größensystem \(\Delta'\); wir lassen \(\Delta\) mit dem Abschnitt \(\Delta'\) beginnen. Wir ordnen ferner der Größe \(\varepsilon_i\) den Komplex \(e_i\) zu, \emph{der an der Stelle \(i\) die Zahl Eins und sonst lauter Nullen trägt}; die Menge dieser „Einheitskomplexe“ sei \(D'\). Es ist evident, daß die Menge \(\varrho\Delta'\) auf die Menge \(\varrho D'\) ähnlich abgebildet wird; denn die Größe
\[r_i\varepsilon_i+r_k\varepsilon_k+\ldots+r_l\varepsilon_l,\]
wo \(i<k<\ldots<l\) in \(J\) vorausgesetzt sei und die Koeffizienten nicht verschwinden, gehört zur Klasse \(K_i\) und hat das Vorzeichen von \(r_i\), dasselbe Vorzeichen hat aber auch der zugeordnete Komplex
\[r_ie_i+r_ke_k+\ldots+r_le_l,\]
der an den Stellen \(i,\penalty300 k,\penalty300 \ldots,\penalty300 l\) die Elemente \(r_i,\penalty300 r_k,\penalty300 \ldots,\penalty300 r_l\) und sonst lauter Nullen trägt. Hiermit ist auch erreicht, daß bei der ähnlichen Abbildung (falls sie überhaupt möglich ist oder soweit sie möglich ist) die oben gestellte Forderung \(f(\alpha)=f(a)\) realisiert wird. Denn ist \(\alpha\), das wir als positiv voraussetzen dürfen, ein Element der Klasse \(K_i\), also \(\alpha(=)\varepsilon_i\), so gibt es zwei positive rationale Zahlen \(r,s\) derart, daß \(r\varepsilon_i<\alpha<s\varepsilon_i\); da dann auch \(re_i<a<se_i\) ist, so ist der kritische Index \(f(a)\) gleichzeitig \(\leqq f(re_i)=i\) und \(\geqq f(se_i)=i\), also gleich \(i\).

Nach diesem Anfang der Abbildung gestaltet sich nun der Induktionsbeweis für die Möglichkeit ihrer Fortsetzung\Fn{wobei also \(\eta\) bereits so groß angenommen wird, daß \(\Delta'\subseteqq\Delta_\eta\).} folgendermaßen. Es sei bereits \(\varrho\Delta_\eta\) auf \(\varrho D_\eta\) ähnlich abgebildet, wobei also jeder Größe \(\beta\) der ersten Menge ein Komplex \(b\equiv 0\) der zweiten entspricht und \(f(\beta)=f(b)\) ist. Wir zeigen, daß man dann auch der Basisgröße \(\alpha_\eta\) einen Komplex \(a_\eta\equiv 0\) zuordnen kann, der zu den Komplexen \(b\) dieselbe Ordnung hat wie \(\alpha_\eta\) zu den Größen \(\beta\). Schreiben wir kurz \(\alpha\) für \(\alpha_\eta\) und \(a\) für \(a_\eta\). Es sind zwei Fälle zu unterscheiden:

I. \emph{Unter den Klassen aller Größen \(\alpha-\beta\)} (wobei \(\beta\) seine Menge \(\varrho\Delta_\eta\) durchläuft) \emph{sei eine niedrigste \(K_i\).}

Es ist also stets \(\alpha-\beta(\geqq)\varepsilon_i\) und, für ein bestimmtes \(\beta_0\), \NFolio{204}\(\alpha-\beta_0(=)\varepsilon_i\). Indem wir, nach der obigen Bemerkung, \(\alpha\) durch \(\alpha-\beta_0\) ersetzen, können wir erreichen, daß \(\alpha\) selbst von der niedrigsten Klasse \(K_i\), also
\[\alpha-\beta(\geqq)\varepsilon_i(=)\alpha\]
wird; überdies setzen wir \(\alpha\) positiv voraus. Unter \(r\) verstehen wir eine willkürliche positive rationale Zahl.

Da infolge des Anfangs unserer Abbildung \(r\varepsilon_i\) ein \(\beta\), also niemals \(\alpha=r\varepsilon_i\) ist, so ist \(\alpha\lessgtr r\varepsilon_i\). Es kann weder stets \(\alpha<r\varepsilon_i\), d. h. \(\alpha(<)\varepsilon_i\), noch stets \(\alpha>r\varepsilon_i\) sein, und wir erhalten also eine Einteilung der \(r\) in zwei Klassen derart, daß
\[u\varepsilon_i<\alpha<v\varepsilon_i\]
und \(u<v\). Es kann kein größtes \(u\) geben, denn für dieses \(u\) und jedes \(r\) wäre
\[\begin{gathered}u\varepsilon_i<\alpha<(u+r)\varepsilon_i,\\0<\alpha-u\varepsilon_i<r\varepsilon_i,\end{gathered}\]
also \(\alpha-u\varepsilon_i(<)\varepsilon_i\), während doch stets \(\alpha-\beta(\geqq)\varepsilon_i\) sein soll. Ebenso gibt es keine kleinste Zahl \(v\). Die genannte Einteilung bestimmt also eine irrationale Zahl \(q\) derart, daß \(u<q<v\), und nun ordnen wir der Größe \(\alpha\) den Komplex
\[a=qe_i\]
zu, der an der Stelle \(i\) die Zahl \(q\) und sonst lauter Nullen hat, also mit dem Nullkomplex kongruent ist.

Daß \(a\) zu den Komplexen \(b\) die richtige Ordnung hat, ist leicht einzusehen. Sei etwa \(\beta\) eine Größe \(<\alpha\). Für die oben genannten Zahlen \(u\) kann dann nicht stets \(u\varepsilon_i<\beta\) sein, denn aus
\[u\varepsilon_i<\beta<\alpha<v\varepsilon_i\]
würde
\[0<\alpha-\beta<(v-u)\varepsilon_i,\]
also \(\alpha-\beta(<)\varepsilon_i\) folgen. Es gibt also sicher eine Zahl \(u\) derart, daß \(u\varepsilon_i\geqq\beta\). Da die Größen \(\beta\), nach Annahme, durch die zugehörigen Komplexe \(b\) ähnlich abgebildet werden, so ist \(ue_i\geqq b\), außerdem \(qe_i>ue_i\), also \(qe_i>b\) oder \(a>b\). Ebenso folgt aus \(\alpha<\beta\) zugleich \(a<b\).

II. \emph{Unter den Klassen der Größen \(\alpha-\beta\) sei keine niedrigste.}

Oder unter den Klassenindices \(f(\alpha-\beta)\) ist kein letzter. Wir bezeichnen die Menge dieser Klassenindices etwa mit \(K\), mit
\[H=\gS_k^K J^k\]
die Summe der zugehörigen Anfangsstrecken von \(J\) oder die Menge der Indices \(h\), zu denen es einen späteren Klassenindex \(k=f(\alpha-\beta)>h\) \NFolio{205}gibt. \(H\) ist mit \(K\) konfinal, ohne letztes Element und ist ein Anfangsstück \(\subseteqq J\). Wir haben hier ein ähnliches Raisonnement wie in \Go{de-K6-5}{§ 5} für das gleichbezeichnete Anfangsstück \(H\) anzustellen.

Ist nämlich \(h\) ein Element von \(H\), \(\beta\) eine Größe, für die \(f(\alpha-\beta)>h\) und \(b\) der zugehörige Komplex, so behaupten wir, daß \(b\) an der Stelle \(h\) ein nur von dieser, nicht von \(b\) abhängiges festes Element \(a_h\) trägt, oder daß für zwei verschiedene solche Größen \(\beta\) und \(\beta'\) die zugehörigen Komplexe \(b\) und \(b'\) an der Stelle \(h\) übereinstimmen. In der Tat seien \(f(\alpha-\beta)\) und \(f(\alpha-\beta')\) beide \(>h\). Da die Summe oder Differenz zweier Größen nie von höherer Klasse als beide Größen sein kann, so ist für die Größe \(\alpha-\beta-(\alpha-\beta')=\beta'-\beta\) mindestens eine der beiden Ungleichungen
\[f(\beta'-\beta)\geqq f(\alpha-\beta)\text{ oder }\geqq f(\alpha-\beta')\]
erfüllt, also sicher \(f(\beta'-\beta)>h\). Für die zugehörigen Komplexe ist, da \(\beta'-\beta\) zur Menge \(\varrho\Delta_\eta\) gehört und also bereits sein richtiges Bild \(b'-b\) erhalten hat, \(f(b'-b)=f(\beta'-\beta)>h\), also wirklich \(b_h'=b_h\). Wir bezeichnen diese nur von \(h\) abhängige reelle Zahl mit \(a_h\).

Diese Zahlen \(a_h\) bilden einen Anfangskomplex \(a_H=(\ldots,a_h,\ldots)\), der offenbar mit dem entsprechenden Anfange des Nullkomplexes kongruent ist. Denn ist \(G=\{\ldots,h\}\) ein Anfangsintervall von \(H\), so gibt es eine Größe \(\beta\) mit \(f(\alpha-\beta)>h\), und für den zugehörigen Komplex \(b\) ist demnach
\[b_i=a_i\text{ für }i\leqq h,\]
also \(a_G=b_G\). Da nun \(b\equiv 0\) vorausgesetzt war, so ist die Menge der Stellen in \(G\), wo \(a_i\neq 0\), wohlgeordnet; danach ist auch die Menge der Stellen in \(H\), wo \(a_i\neq 0\), wohlgeordnet, da jeder ihrer Abschnitte wohlgeordnet ist. Ergänzen wir, indem wir für die Stellen von \(J-H\) lauter Nullen hinzufügen, \(a_H\) zu einem vollen Komplex \(a\), so ist dieser mit \(0\) kongruent; ihn ordnen wir der Größe \(\alpha\) als Bild zu.

Daß \(a\) zu den Komplexen \(b\) die richtige Ordnung hat, ergibt sich folgendermaßen. Da unter den Klassenindices \(f(\alpha-\beta)\) kein letzter ist, so gehören sie zu dem Anfangsstück \(H\). Es sei \(\beta\) irgend eine Größe (aus \(\varrho\Delta_\eta\)) und \(f(\alpha-\beta)=h\); dann gibt es sicher auch eine Größe \(\beta'\) mit \(f(\alpha-\beta')>h\). Hiernach ist \(\alpha-\beta'\) unendlich klein gegen \(\alpha-\beta\), und die Differenz
\[(\alpha-\beta)-(\alpha-\beta)=\beta'-\beta\text{\Sic{h21}}\]
gehört demzufolge derselben Klasse wie \(\alpha-\beta\) an und hat dasselbe Vorzeichen wie diese Größe; es ist \(f(\beta'-\beta)=h\) und \(\beta'\gtrless\beta\) für \(\alpha\gtrless\beta\). Die zu \(\beta,\beta'\) gehörigen Komplexe seien \(b,b'\). Wegen \(f(\alpha-\beta')>h\) ist, nach der Bestimmung der Zahlen \(a_i\),
\[a_i=b_i'\text{ für }i\leqq h.\] \NFolio{206}Wegen \(f(b'-b)=f(\beta'-\beta)=h\) ist
\[b_i'=b_i\text{ für }i<h,\quad b_h'\neq b_h,\]
also
\[a_i=b_i\text{ für }i<h,\quad a_h\neq b_h,\]
und zwar ist das Vorzeichen von \(a_h-b_h=b_h'-b_h\) dasselbe wie das von \(\beta'-\beta\) (weil die Abbildung der \(\beta\) auf die \(b\) ähnlich angenommen war) und also dasselbe wie das von \(\alpha-\beta\). Demnach ist lexikographisch \(a\gtrless b\), je nachdem \(\alpha\gtrless\beta\).

Damit ist der Beweis des \Name{Hahn}schen Satzes vollendet.

Zum Schluß kommen wir noch einmal auf die \emph{Multiplikation} in Größensystemen zurück, auf deren allgemeine Behandlung wir ja verzichten wollten; wir möchten nur auf eine spezielle, der Multiplikation von \emph{Potenzreihen} nachgebildete Produktdefinition hinweisen, die alle gewöhnlichen Multiplikationsgesetze befolgt und auch, bis auf die Division durch Null, eine eindeutige Umkehrung zuläßt. Legen wir als Größensystem die Maximalpotenz \((M,0)^E\), d. h. die Menge aller aus reellen Zahlen\Fn{Man könnte sich wieder auf die Menge der rationalen Zahlen oder sonstige geeignete Zahlenmengen beschränken.} gebildeten, mit \(0\) kongruenten Komplexe vom Argument \(J=E^*\) zugrunde und nehmen jetzt an, daß \emph{das Argument selber ein Größensystem mit normaler Addition} ist. Wir definieren dann das Produkt \(c=ab\) zweier Komplexe als denjenigen Komplex, der an der Stelle \(l\) die Zahl
\[c_l=\sum a_ib_k\quad(i+k=l)\tag{8}\]
trägt, wo also die Summe über alle Paare von Indices zu erstrecken ist, deren Summe \(l\) ist.

Um die Zulässigkeit dieser Definition zu erweisen, haben wir zunächst zu zeigen, das\Sic{h22} jede dieser Summen in Wahrheit nur endlich viele nichtverschwindende Glieder hat. Zunächst braucht \(i\) nur die wohlgeordnete Menge der Indices zu durchlaufen, wo \(a_i\neq 0\), ebenso \(k\) nur die wohlgeordnete Menge der Indices, wo \(b_k\neq 0\). Wegen der Eigenschaften der normalen Addition folgt aber aus
\[i+k=i'+k',\quad i<i'\]
umgekehrt \(k>k'\); die Menge der Indices \(k\), die nichtverschwindende Glieder der Summe liefern, ist also der Menge der entsprechenden Indices \(i\) umgekehrt ähnlich, also gleichzeitig wohlgeordnet und invers wohlgeordnet, d. h. endlich. Damit ist für jedes \(l\) die reelle Zahl \(c_l\) definiert.

Ferner ist zu zeigen, daß mit \(a\) und \(b\) auch \(c\equiv 0\) ist oder daß die Menge der Stellen \(l\), wo \(c_l\neq 0\), wohlgeordnet ist. Jedem solchen \(l\) \NFolio{207}entspricht mindestens ein Paar Indices \(i\) und \(k\), für die \(i+k=l\) und \(a_i,b_k\) von \(0\) verschieden sind. Gäbe es nun eine absteigende Folge solcher \(l\), also eine Folge
\[i_1+k_1>i_2+k_2>i_3+k_3>\ldots,\]
wobei die \(i_n\) und \(k_n\) je einer wohlgeordneten Teilmenge von \(J\) angehören, so haben die Indices \(i_n\) ein Minimum \(i_p\), ferner die Indices \(i_{p+n}\) ein Minimum \(i_q\), die Indices \(i_{q+n}\) ein Minimum \(i_r\) usw., es gibt also eine Folge wachsender natürlicher Zahlen derart, daß
\[i_p+k_p>i_q+k_q>i_r+k_r>\ldots,i_p\leqq i_q\leqq i_r\leqq\ldots.\]
Daraus würde aber \(k_p>k_q>k_r>\ldots\) folgen im Widerspruch dazu, daß auch die \(k_n\) einer wohlgeordneten Menge angehören.

Wir überlassen dem Leser den Nachweis, daß diese Multiplikation kommutativ, assoziativ und gegenüber der Addition distributiv ist.

Ein Produkt, das den Nullkomplex als Faktor enthält, ist selbst der Nullkomplex. Umgekehrt, wenn \(a\) und \(b\) von \(0\) verschieden sind, so ist auch \(c=ab\) von \(0\) verschieden. Führt man nämlich die kritischen Indices (gegenüber dem Nullkomplex) \(f(a)=i_0\) und \(f(b)=k_0\) ein und setzt \(l_0=i_0+k_0\), so ist für \(i+k=l<l_0\) mindestens eine der Ungleichungen \(i<i_0,k<k_0\) erfüllt, also entweder \(a_i\) oder \(b_k\) Null und daher auch \(c_l=0\). Für \(l=l_0\) hingegen ist \(c_{l_0}=a_{i_0}b_{k_0}\neq 0\); also ist \(c\neq 0\) und zwar \(f(c)=l_0\) oder \(f(ab)=f(a)+f(b)\). Auch hier also, wie bei der Multiplikation gewöhnlicher Zahlen, verschwindet ein Produkt dann und nur dann, wenn ein Faktor verschwindet. Daher zieht, unter Beachtung des distributiven Gesetzes, die Gleichung \(ab=ab'\) für \(a\neq 0\) die Gleichung \(b=b'\) nach sich, und die Gleichung \(ab=c\) kann, bei gegebenem \(a\neq 0\) und \(c\), höchstens eine Auflösung \(b=\frac{c}{a}\) haben.

Die oben erwähnten Einheitskomplexe (\Go{de-f-203}{S. 203}) befolgen die Regel \(e_ie_k=e_{i+k}\), als ob sie Potenzen einer festen Basis mit den Indices als Exponenten wären. Der zum Index \(0\) (der Null des Größensystems \(J\)) gehörige Komplex \(e_0\), die „Haupteinheit“, spielt die Rolle der Zahl \(1\), indem stets \(ae_0=e_0a=a\) ist.

Wir haben noch zu zeigen, daß die Gleichung \(ab=c\) für \(a\neq 0\) stets eine (und nur eine) Auflösung \(b\) hat. Ist \(f(a)=i\), also \(a=a_ie_i+\ldots\) (wobei unter \(p+\ldots\) die Summe \(p+q\) aus \(p\) und einem Komplex von niederer Klasse, also mit \(f(q)>f(p)\), verstanden werden soll), so multiplizieren wir die Gleichung \(ab=c\) mit \(\frac{1}{a_i}e_{-i}\), wodurch sie in eine Gleichung \(a'b=c'\) mit \(a'=e_0+\ldots\) übergeht. Die zweite Gleichung zieht umgekehrt die erste nach sich. Wir können also gleich von vornherein \(f(a)=0\) und \(a=e_0+\ldots\) annehmen.

\NFolio{208}Betrachten wir nun die Menge aller Komplexe \(y\), für die \(c-ay\) von Null verschieden ist, und die Menge der zugehörigen Indices \(f(c-ay)\) oder Klassen. Wieder ist zu unterscheiden, ob unter diesen Klassen eine niedrigste ist oder nicht, also unter den Indices ein größter oder nicht. Ist eine niedrigste Klasse \(K_i\) vorhanden und \(y\) ein Komplex, für den
\[\begin{aligned}f(c-ay)&=i,\\c-ay&=z_ie_i+\ldots,\end{aligned}\]
so folgt aus
\[a\cdot z_ie_i=z_ie_i+\ldots,\]
daß \(c-a(y+z_ie_i)\) von niederer Klasse als \(e_i\) oder aber Null ist. Da das erste der über \(y\) gemachten Annahme widerspricht, so muß das zweite eintreten, also \(a(y+z_ie_i)=c\) oder \(b=y+z_ie_i\) die Auflösung unserer Gleichung.

Ist keine niedrigste unter den genannten Klassen vorhanden, so ist die Menge \(K\) der Indices \(k=f(c-ay)\) ohne letztes Element und es sei wieder \(H\) die Menge aller Vorgänger von Elementen \(k\) (vgl. \Go{de-f-204}{S. 204}). Ist \(h\) ein Element von \(H\), so gibt es ein \(y\), wofür \(f(c-ay)>h\), und wieder behaupten wir, daß alle diese \(y\) an der Stelle \(h\) ein festes Element \(b_h\) tragen. Denn sind \(y\) und \(y'\) verschieden und \(f(c-ay)\) und \(f(c-ay')\) beide \(>h\), dann ist nach genau demselben Schluß wie oben für die Differenz beider Komplexe \(f(a(y'-y))>h\), und da die linke Seite \(=f(a)+f(y'-y)=f(y'-y)\), so ist \(f(y'-y)>h\), \(y_h'=y_h\). Setzen wir diesen gemeinsamen Wert \(=b_h\), so erhalten wir durch Sammlung dieser Elemente und Hinzufügung von Nullen für die Indices von \(J-H\) wieder einen Komplex \(b\), dessen Kongruenz mit \(0\) wie oben zu beweisen ist. Wir behaupten, daß dieser Komplex \(b\) die Gleichung \(c=ab\) erfüllt. Andernfalls wäre nämlich \(b\) selbst ein \(y\), und \(f(c-ab)=h\) ein Element von \(H\). Es gäbe dann ein \(y\), für das \(f(c-ay)>h\), und da \(c-ay\) unendlich klein gegen \(c-ab\) ist, so würde die Differenz beider von derselben Klasse wie \(c-ab\) sein, d. h. \(f(a(y-b))=h\) und \(f(y-b)=h\), also \(y_h\neq b_h\), während doch, nach der Bestimmung von \(b_h\), aus \(f(c-ay)>h\) \(y_h=b_h\) folgen sollte. Man kann das auch so wenden, daß man zeigt: \(c-ab\) müßte, wenn \(\neq 0\), von kleinerer Klasse als alle \(c-ay\) und doch \(b\) selbst ein \(y\) sein.

Als Beispiel für Größensysteme mit Multiplikation empfehlen wir dem Leser, sich den einfachsten Fall klar zu machen, daß das Argument \(J\) die Menge der ganzen Zahlen \(\ldots,\penalty300 -2,\penalty300 -1,\penalty300 0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) ist; unsere Komplexe \(a\equiv 0\) haben also die Form
\[a=(\ldots,0,0,a_i,a_{i+1},a_{i+2},\ldots)\quad(a_i\neq 0)\]
mit höchstens einer endlichen Zahl von nichtverschwindenden \NFolio{209}Elementen mit negativen Indices, und verhalten sich hinsichtlich der vier Spezies wie Potenzreihen
\[a_ix^i+a_{i+1}x^{i+1}+a_{i+2}x^{i+2}+\ldots.\]
Wählt man als Argument die Menge der rationalen oder reellen Zahlen, so verhalten sich die Komplexe wie Potenzreihen mit rationalen oder reellen Exponenten, wobei die Glieder mit nichtverschwindenden Koeffizienten aber immer, der Größe der Exponenten nach geordnet, eine wohlgeordnete Menge bilden (die in diesem Fall endlich oder abzählbar ist). Wählt man als Argument eine lexikographisch geordnete Menge von Zahlenpaaren, so verhalten sich die Komplexe wie Potenzreihen zweier Variabler \(x,y\); und so kann man fortfahren. Nichtarchimedische Größensysteme dieser Art sind von G. \Name{Veronese}, T. \Name{Levi-Cività}, D. \Name{Hilbert} u. a. namentlich zu Untersuchungen über die Grundlagen der Geometrie vielfach aufgestellt worden.

\UnitStart{K7}{1}{Kap. VII. Punktmengen in allgemeinen Räumen}{1}
\ChapNo{Siebentes Kapitel.}
\ChapTitle{Punktmengen in allgemeinen Räumen.}
\UnitStart{K7-1}{2}{§ 1. Umgebungen}{2}
\SecTitle{§ 1. Umgebungen.}
In der Anwendung auf die Punktmengen des Raumes, in der Klärung und Verschärfung der geometrischen Grundbegriffe hat die Mengenlehre ihre schönsten Triumphe gefeiert, die selbst von denjenigen zugestanden werden, die sich der abstrakten Mengenlehre gegenüber skeptisch verhalten.

Wir haben uns zunächst über die Stellung der Punktmengentheorie im System der allgemeinen Mengenlehre klar zu werden. Man kann eine Menge rein als System ihrer Elemente behandeln, ohne daß Beziehungen zwischen diesen Elementen in Frage kommen; das ist der Standpunkt, den wir in den ersten drei Kapiteln dieses Buches eingenommen haben. Zweitens aber kann man Relationen zwischen den Elementen in Betracht ziehen, und dafür gibt die Theorie der geordneten Mengen, der die drei folgenden Kapitel gewidmet waren, ein fundamentales Beispiel. Hier handelte es sich, für je zwei Elemente, um eine der drei Beziehungen \(a\lesseqqgtr b\), und wir konnten das so auffassen, daß eine Funktion \(f(a,b)\) der (geordneten) Paare der Menge gegeben sei, eine Funktion, die allerdings nur drei (bei Beschränkung auf Paare verschiedener Elemente nur zwei) \NFolio{210}Werte annehmen konnte. Bei den teilweise geordneten Mengen kam noch eine vierte Relation oder ein vierter möglicher Funktionswert hinzu. Nun steht einer Verallgemeinerung dieser Vorstellung nichts im Wege, und wir können uns denken, daß eine beliebige Funktion der Paare einer Menge definiert, d. h. jedem Paar \((a,b)\) von Elementen einer Menge \(M\) ein bestimmtes Element \(n=f(a,b)\) einer zweiten Menge \(N\) zugeordnet sei. In noch weiterer Verallgemeinerung können wir eine Funktion der Elementtripel, Elementfolgen, Elementkomplexe, Teilmengen u. dgl. von \(M\) in Betracht ziehen. Eine ganz allgemein gehaltene Theorie dieser Art würde natürlich erhebliche Komplikationen bedingen und wenig positive Ausbeute liefern. Zu den speziellen Beispielen aber, die ein erhöhtes Interesse beanspruchen, gehört neben der Theorie der geordneten Mengen gerade die Lehre von den Punktmengen im Raume, und zwar ist die grundlegende Beziehung hier wieder eine Funktion der Elementpaare, nämlich die \emph{Entfernung} zweier Punkte: eine Funktion, die aber jetzt unendlich vieler Werte fähig ist. So angesehen, subsumiert sich die Theorie der Punktmengen mitsamt der Theorie der geordneten Mengen unter das allgemeine Schema einer Lehre von solchen Mengen, in denen \emph{binäre Relationen}, Relationen zwischen je zwei Elementen der Menge, definiert sind.

Andererseits ist dies nicht die einzig mögliche Auffassung. Auf Grund des Begriffs Entfernung läßt sich z. B. der Begriff einer \emph{konvergenten Punktfolge} und ihres \emph{Limes} definieren, und diesen Begriff kann man wieder, mit Ausschaltung des Begriffs Entfernung, zum Fundament der Punktmengentheorie wählen. Es würde sich dann formal um eine Menge \(M\) handeln, in der eine Funktion \(f(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n,\penalty300 \ldots)\) der \emph{Elementfolgen} definiert, nämlich gewissen Folgen (den konvergenten) ein Element von \(M\) selbst (der Limes) zugeordnet ist.

Drittens lassen sich auf Grund der Entfernung jedem Punkt gewisse Teilmengen des Raumes zuordnen, die wir \emph{Umgebungen} dieses Punktes nennen; und wieder läßt sich dieses System der Umgebungen zur Grundlage der ganzen Theorie machen, mit Elimination des Begriffs Entfernung. Hier wird also eine Menge \(M\) unter dem Gesichtspunkt einer Zuordnung zwischen Elementen und Teilmengen betrachtet; wir haben übrigens gezeigt (\Go{de-K4-1}{Kap. IV, § 1}), daß man auch die Ordnung einer Menge durch ein passendes System von Teilmengen definieren kann.

Eine Theorie der räumlichen Punktmengen würde nun, vermöge der zahlreichen mitspielenden Eigenschaften des gewöhnlichen Raumes, natürlich einen sehr speziellen Charakter tragen, und wenn man sich von vornherein auf diesen einzigen Fall festlegen wollte, \NFolio{211}so würde man für Punktmengen einer Geraden, einer Ebene, einer Kugel usw. jedesmal eine neue Theorie zu entwickeln haben. Die Erfahrung hat gezeigt, daß man diesen Pleonasmus vermeiden und eine allgemeinere Theorie aufstellen kann, die nicht nur die genannten Fälle, sondern auch noch andere Mengen (\Name{Riemann}sche Flächen, Räume von endlich und unendlich vielen Dimensionen, Kurven- und Funktionenmengen u. a.) umfaßt. Und zwar ist dieser Gewinn an Allgemeinheit nicht etwa mit einer erhöhten Komplikation, sondern gerade umgekehrt mit einer erheblichen Vereinfachung verbunden, indem wir, wenigstens für die Grundzüge der Theorie, nur von ganz wenigen und einfachen Voraussetzungen (Axiomen) Gebrauch zu machen haben. Endlich sichern wir uns auf diesem logisch-deduktiven Wege vor den Irrtümern, zu denen die sogenannte \emph{Anschauung} uns verleiten möchte; diese angebliche Erkenntnisquelle --- deren heuristischen Wert natürlich niemand bestreiten wird --- hat sich gerade in den subtileren Fragen der Mengenlehre so oft als unzureichend und unzuverlässig erwiesen, daß man ihren scheinbaren Evidenzen nur nach vorsichtiger Prüfung trauen darf.

Welchen der drei oben genannten Grundbegriffe Entfernung, Limes, Umgebung man zur Basis der Betrachtung wählen will, ist bis zu einem gewissen Grade Geschmacksache. Mit Hilfe von Entfernungen kann man, wie gesagt, Umgebungen und Limites definieren, mit Hilfe von Umgebungen Limites, aber im allgemeinen nicht Entfernungen, mit Hilfe von Limites im allgemeinen weder Umgebungen noch Entfernungen. Danach scheint die Entfernungstheorie die speziellste, die Limestheorie die allgemeinste zu sein; auf der andern Seite bringt der Limesbegriff sofort eine Beziehung zum Abzählbaren (zu Elementfolgen) in die Theorie hinein, worauf die Umgebungstheorie verzichtet. Wir ziehen aus verschiedenen Gründen vor, die grundlegenden Betrachtungen dieses Kapitels auf die \emph{Umgebungen} zu stützen und die beiden andern Begriffe erst später zur Mitwirkung heranzuziehen; um aber dem Leser sogleich ein konkretes Bild zu erwecken, beginnen wir mit den speziellen Umgebungen, die durch Entfernungen definiert sind.

Unter einem \emph{metrischen Raume} verstehen wir eine Menge \(E\), in der je zwei Elementen (Punkten) \(x,y\) eine reelle nichtnegative Zahl, ihre \emph{Entfernung} \(\overline{xy}\geqq 0\) zugeordnet ist; und zwar verlangen wir überdies die Gültigkeit der folgenden

\Center{\textbf{Entfernungsaxiome:}}
\((\alpha)\) \textbf{(Symmetrieaxiom). Es ist stets \(\overline{yx}=\overline{xy}\).}

\((\beta)\) \textbf{(Koinzidenzaxiom). Es ist \(\overline{xy}=0\) dann und nur dann, wenn \(x=y\).}

\((\gamma)\) \textbf{(Dreiecksaxiom). Es ist stets \(\overline{xy}+\overline{yz}\geqq\overline{xz}\).}

\NFolio{212}Speziell bezeichnen wir als \emph{euklidischen \(n\)-dimensionalen Zahlenraum} \(E_n\) die Menge der Komplexe reeller Zahlen
\[x=(x_1,x_2,\ldots,x_n),\]
worin die Entfernung durch
\[\overline{xy}=\sqrt{(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2}\geqq 0\]
definiert ist, und als \emph{euklidischen \(n\)-dimensionalen Raum} einen metrischen Raum, dessen Elemente \(\xi,\eta,\ldots\) sich den eben genannten Zahlenkomplexen \(x,y,\ldots\) umkehrbar eindeutig und \emph{entfernungstreu} (\(\overline{\xi\eta}=\overline{xy}\)) zuordnen lassen. Man nennt dann \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) die rechtwinkligen Koordinaten des Punktes \(\xi\). Der Leser weiß aus den Elementen der analytischen Geometrie, daß eine solche Abbildung, wenn überhaupt, auf unendlich viele Weisen möglich und wie der Übergang von einer zur andern (Koordinatentransformation) zu bewerkstelligen ist. Er weiß ferner, daß den niedrigsten Fällen (\(n=1,2,3\)) gewisse Objekte der Anschauung (Gerade, Ebene, Raum) entsprechen, und daß man den hierdurch vermittelten Parallelismus zwischen arithmetischen und geometrischen Tatsachen zu einer auch mehrdimensionale Räume umfassenden geometrischen Ausdrucksweise weitergebildet hat. Wir werden uns übrigens im Fall euklidischer Räume häufig an das anschauliche Vorbild der Ebene halten. Die meisten Tatsachen der Punktmengenlehre in euklidischen Räumen gelten für alle Dimensionenzahlen unterschiedslos; auf gegenteilige Fälle, wo z. B. die eindimensionalen (linearen) Punktmengen eine Sonderstellung einnehmen, ist ausdrücklich hingewiesen.

Denken wir uns für einen euklidischen Raum eine bestimmte Abbildung (Koordinatenwahl) festgehalten, so werden wir von der üblichen Freiheit Gebrauch machen, den Punkt \(\xi\) mit seinem Bildkomplex \(x\) oder den euklidischen Raum mit dem Zahlenraum einfach zu identifizieren. Gewisse Begriffe, so nach Definition der Begriff Entfernung und der sogleich einzuführende Begriff Umgebung, sind vom Koordinatensystem unabhängig; andere sind es nicht, z. B. die häufig zu benutzende Scheidung in \emph{rationale} Punkte, deren sämtliche Koordinaten rational sind, und \emph{irrationale} Punkte mit mindestens einer irrationalen Koordinate. Die Menge der rationalen Punkte hat die Mächtigkeit \(\aleph_0^n=\aleph_0\), ist also abzählbar.

In einem metrischen Raume \(E\) verstehen wir unter \emph{einer Umgebung} \(U_x\) des Punktes \(x\) die Menge der Punkte \(y\), deren Entfernung von \(x\) kleiner als eine bestimmte positive Zahl \(\varrho\) ist (\(\overline{xy}<\varrho\)). Eine solche Umgebung hängt vom \emph{Mittelpunkt} \(x\) und vom \emph{Radius} \(\varrho\) ab; ein Punkt \(x\) hat, wenn man den Radius variiert, \NFolio{213}unendlich viele Umgebungen, die aber als Punktmengen im allgemeinen nicht alle verschieden zu sein brauchen. Auf der geraden Linie \(E_1\) ist \(U_x\) eine \emph{Strecke} (ohne Endpunkte) mit dem Mittelpunkt \(x\) und der Länge \(2\varrho\); in der Ebene \(E_2\) ist \(U_x\) das Innere eines \emph{Kreises} (ohne Peripherie) mit dem Mittelpunkt \(x\) und dem Radius \(\varrho\); im Raume \(E_3\) ebenso das Innere einer \emph{Kugel}, und diesen Namen überträgt man auch auf den Fall eines \(n\)-dimensionalen euklidischen und eines metrischen Raumes.

Diese \emph{sphärischen} Umgebungen, wie wir sie nennen wollen, haben nun eine Reihe von Eigenschaften, von denen wir zunächst nur ganz wenige brauchen. Dabei ändern wir, wie vorhin angekündigt, unseren Standpunkt dahin, daß wir von den Entfernungen, mit deren Hilfe wir Umgebungen definiert haben, absehen und die genannten Eigenschaften demgemäß als Axiome an die Spitze stellen.

Unter einem \emph{topologischen}\Fn{Der Ausdruck ist in einem verwandten Sinne bereits üblich; wir wollen damit andeuten, daß es sich um Dinge handelt, die ohne Maß und Zahl ausdrückbar sind.} Raum verstehen wir eine Menge \(E\), worin den Elementen (Punkten) \(x\) gewisse Teilmengen \(U_x\) zugeordnet sind, die wir Umgebungen von \(x\) nennen, und zwar nach Maßgabe der folgenden

\Center{\textbf{Umgebungsaxiome:}}
(A) \textbf{Jedem Punkt \(x\) entspricht mindestens eine Umgebung \(U_x\); jede Umgebung \(U_x\) enthält den Punkt \(x\).}

(B) \textbf{Sind \(U_x\), \(V_x\) zwei Umgebungen desselben Punktes \(x\), so gibt es eine Umgebung \(W_x\), die Teilmenge von beiden ist (\(W_x\subseteqq\gD(U_x,V_x)\)).}

(C) \textbf{Liegt der Punkt \(y\) in \(U_x\), so gibt es eine Umgebung \(U_y\), die Teilmenge von \(U_x\) ist (\(U_y\subseteqq U_x\)).}

(D) \textbf{Für zwei verschiedene Punkte \(x,y\) gibt es zwei Umgebungen \(U_x\), \(U_y\) ohne gemeinsamen Punkt (\(\gD(U_x,U_y)=0\)).}

Der Nachweis, daß die sphärischen Umgebungen in einem metrischen Raume diese Axiome erfüllen, ist sehr einfach; wir wollen ihn dennoch ausführen.

(A) Die Menge \(U_x\) der Punkte \(y\), für die \(\overline{xy}<\varrho\), enthält jedenfalls den Punkt \(x\). Sie braucht übrigens wirklich keinen weiteren Punkt zu enthalten (\(x\) kann ein „isolierter Punkt“ von \(E\) sein, \Go{de-K7-3}{§ 3}) und zwei Umgebungen mit verschiedenen Radien brauchen nicht verschieden zu sein.

(B) Von zwei Umgebungen mit verschiedenen Radien ist die mit kleinerem Radius Teilmenge der andern. In jedem Falle kann für \(W_x\) eine der beiden Mengen \(U_x,V_x\) selbst genommen werden.

\NFolio{214}(C) Hat \(U_x\) den Radius \(\varrho\) und liegt \(y\) in \(U_x\) (\(\overline{xy}<\varrho\)), so wähle man die positive Zahl \(\sigma\leqq\varrho-\overline{xy}\). Die Umgebung \(U_y\) mit dem Radius \(\sigma\) ist dann in \(U_x\) enthalten, d. h. aus \(\overline{yz}<\sigma\) folgt \(\overline{xz}<\varrho\), weil nach dem Dreiecksaxiom
\[\overline{xz}\leqq\overline{xy}+\overline{yz}<\overline{xy}+\sigma\leqq\varrho.\]
Hierbei ist wesentlich, daß \(U_x\) durch \(\overline{xy}<\varrho\) (nicht \(\leqq\varrho\)), also z. B. im Fall der euklidischen Ebene als Kreisfläche ohne Peripherie definiert ist.

(D) Ist \(x\neq y\), also \(\overline{xy}>0\), so wähle man die positive Zahl \(\varrho\leqq\frac{1}{2}\overline{xy}\). Die Umgebungen \(U_x,U_y\) mit den Radien \(\varrho\) haben dann keinen Punkt gemein, denn für einen solchen Punkt \(z\) wäre
\[\overline{xy}\leqq\overline{xz}+\overline{yz}<2\varrho\]
im Widerspruch zur Wahl von \(\varrho\).

Damit ist die Behauptung bewiesen und ein metrischer Raum als spezieller topologischer Raum erkannt. Wir werden uns später mehrfach überzeugen, daß die Gültigkeit der Umgebungsaxiome keineswegs ein Privileg der sphärischen Umgebungen ist. Hier genüge ein Beispiel, das zugleich zeigt, wie man die \emph{geordneten} Mengen nach demselben Formalismus wie die Punktmengen behandeln kann: ist \(E\) eine geordnete, der Einfachheit wegen offene Menge (d. h. ohne erstes und letztes Element), so verstehe man unter einer Umgebung von \(x\) jede das Element \(x\) enthaltende \emph{Mittelstrecke} \(E_a^b\), d. h. für \(a<x<b\) die Menge der Elemente \(y\), für die \(a<y<b\). Diese Umgebungen erfüllen unsere Axiome, während sich Entfernungen im allgemeinen nicht definieren lassen.

In diesem Kapitel setzen wir also nur die Umgebungsaxiome, d. h. einen topologischen Raum voraus. Die Beispiele allerdings, mit denen wir die allgemeine Theorie illustrieren und die wir, um einer Vermischung vorzubeugen, durch kleineren Druck auszeichnen, sind dem euklidischen Raume resp. der Ebene oder der geraden Linie entnommen.

\UnitStart{K7-2}{2}{§ 2. Innere Punkte und Randpunkte}{0}
\SecTitle{§ 2. Innere Punkte und Randpunkte.}
Ist jetzt \(A\) eine Punktmenge, d. h. eine Teilmenge von \(E\), so nennen wir einen Punkt \(x\) einen \emph{inneren Punkt} von \(A\), wenn es eine zu \(A\) gehörige Umgebung \(U_x\) gibt. Auf Grund des Umgebungsaxioms (A) gehört dann \(x\) selbst zu \(A\). Ein Punkt von \(A\), der kein innerer Punkt ist, heißt ein \emph{Randpunkt} von \(A\). Die Menge \(A_i\) der inneren Punkte von \(A\) wird auch das \emph{Innere} von \(A\), die Menge \(A_r\) der Randpunkte der \emph{Rand} von \(A\) genannt, und es gilt die Zerlegung in Inneres und Rand
\[A=A_i+A_r.\tag{1}\]

\KlA
\NFolio{215}\emph{Beispiele}: \(A\) sei die von einem Kreise in der Ebene \(E\) eingeschlossene Fläche, die Peripherie mitgerechnet. Dann sind die Peripheriepunkte Randpunkte, die übrigen innere Punkte.

\(A\) sei die Menge der \emph{rationalen} Punkte der Ebene \(E\) (vgl. \Go{de-f-212}{S. 212}). Da jedes \(U_x\) auch irrationale Punkte enthält, so hat \(A\) gar keine inneren Punkte; es ist \(A_i=0\), \(A_r=A\).

\(A\) sei die Halbebene über der Abszissenachse (\(y>0\)). Jeder Punkt ist innerer Punkt, also \(A_i=A\), \(A_r=0\).

\KlE
Die Beispiele zeigen, daß \(A_i\) oder \(A_r\) auch Null sein können. Eine Menge ohne Randpunkte, deren sämtliche Punkte also innere Punkte sind, nennen wir ein \emph{Gebiet}.\Fn{Dies deckt sich nicht mit dem üblichen durch \Name{Weierstrass} eingeführten Sprachgebrauch, der von einem Gebiet auch noch Zusammenhang (\Go{de-K7-7}{§ 7}) fordert. Ein \Name{Weierstrass}sches Gebiet ist für uns ein zusammenhängendes Gebiet, und unser Gebiet würde nach der gebräuchlichen Terminologie im allgemeinen eine Gebietsmenge oder Summe von Gebieten sein. Der Begriff einer Menge ohne Randpunkte ist aber so fundamental, daß er entschieden ein eigenes Substantiv verdient.} Ein Gebiet \(A\) ist also durch \(A_r=0\) oder \(A_i=A\) definiert. Umgekehrt heiße eine Menge ohne innere Punkte eine \emph{Randmenge} (\(A_i=0\), \(A_r=A\)). Die Nullmenge rechnen wir sowohl zu den Gebieten wie zu den Randmengen (\(A_i=A_r=A=0\)).

\KlA
\emph{Beispiele.} Die obere Halbebene (\(y>0\)) ist ein Gebiet, desgleichen das Innere eines Kreises, eines Quadrats, einer Ellipse, ohne die Punkte des Umfanges. Die Peripherie eines Kreises, die Menge der rationalen Punkte, die Menge der irrationalen Punkte sind Randmengen.

\KlE
\emph{Der ganze Raum \(E\) und jede Umgebung \(U_x\) ist ein Gebiet.} Das ist unmittelbare Konsequenz der Axiome (A) und (C).

Wenn \(A\subseteqq B\), so ist \(A_i\subseteqq B_i\); denn ein innerer Punkt von \(A\) ist auch innerer Punkt von \(B\) (\(U_x\subseteqq A\subseteqq B\)).\Fn{Natürlich können aber auch Randpunkte von \(A\) innere Punkte von \(B\) sein.} Wir bezeichnen diese einfache Eigenschaft, weil wir uns öfter auf sie berufen müssen, als \emph{Kogredienz} (von \(A_i\) mit \(A\)); d. h. wenn den Mengen \(A,B,\ldots\) eines Mengensystems andere Mengen \(A',B',\ldots\) zugeordnet sind und dabei aus \(A\subseteqq B\) auch \(A'\subseteqq B'\) folgt, so nennen wir \(A'\) mit \(A\) kogredient.

\emph{Jede Teilmenge einer Randmenge ist wieder eine Randmenge} (aus \(A\subseteqq B\), \(B_i=0\) folgt \(A_i=0\)).

\emph{Iteration.} Wenn wir die Zerlegung in Inneres und Rand wiederholen und dies durch doppelte Indices andeuten, so folgt
\[\left\{\begin{aligned}A_{ii}&=A_i,&A_{ir}&=0,\\A_{ri}&=0,&A_{rr}&=A_r\end{aligned}\right.\tag{2}\]
oder in Worten: \emph{das Innere einer beliebigen Menge ist ein} \NFolio{216}\emph{Gebiet, der Rand einer beliebigen Menge ist eine Randmenge.}

Denn ist \(x\) innerer Punkt von \(A\), so gibt es eine Umgebung \(U_x=U\subseteqq A\); da \(U\) ein Gebiet ist, so ist \(U=U_i\subseteqq A_i\) (wegen der Kogredienz), also \(x\) innerer Punkt von \(A_i\). Demnach ist \(A_i\subseteqq A_{ii}\subseteqq A_i\), womit \(A_{ii}=A_i\) folgt. --- Ferner folgt aus \(A_r\subseteqq A\) wegen der Kogredienz \(A_{ri}\subseteqq A_i\), andererseits \(A_{ri}\subseteqq A_r\), also \(A_{ri}\subseteqq\gD(A_i,A_r)=0\).

\emph{Verhalten zu Summe und Durchschnitt.} Sind \(A,B,\ldots\) die Mengen eines beliebigen, endlichen oder unendlichen Mengenkomplexes,
\[S=\gS(A,B,\ldots),\quad D=\gD(A,B,\ldots)\]
ihre Summe und ihr Durchschnitt, so folgt aus der Kogredienz unmittelbar
\[S_i\supseteqq\gS(A_i,B_i,\ldots),\quad D_i\subseteqq\gD(A_i,B_i,\ldots).\tag{3}\]
Darüber hinaus gilt für zwei (oder endlich viele) Mengen und ihren Durchschnitt
\[D=\gD(A,B):\]
\[D_i=\gD(A_i,B_i).\tag{4}\]
In der Tat: ein Punkt \(x\), der zu \(\gD(A_i,B_i)\) gehört, hat eine Umgebung \(U_x\subseteqq A\) und eine Umgebung \(V_x\subseteqq B\). Nach dem Umgebungsaxiom (B) gibt es eine Umgebung \(W_x\), die in \(\gD(U_x,V_x)\), also in \(D\) als Teilmenge enthalten ist, folglich ist \(x\) innerer Punkt von \(D\). Demnach ist
\[\gD(A_i,B_i)\subseteqq D_i\]
und in Verbindung mit der zweiten Formel (3) folgt das Gleichheitszeichen.

I. \emph{Die Summe beliebig vieler und der Durchschnitt endlich vieler Gebiete ist wieder ein Gebiet.}

Ist nämlich \(A_i=A\), \(B_i=B\), \(\ldots\), so folgt aus der ersten Formel (3) \(S_i\supseteqq S\), und da allgemein \(S_i\subseteqq S\), so ist \(S_i=S\), also auch \(S\) ein Gebiet. Aus (4) folgt ferner \(D_i=D\), also ist im Falle endlich vieler Mengen auch \(D\) ein Gebiet.

Daß der Durchschnitt beliebig vieler Randmengen wieder eine Randmenge ist, ist trivial, denn jede Teilmenge einer Randmenge ist ja schon eine Randmenge.

Neben (3) erhalten wir auch entsprechende Formeln für die Ränder, nämlich
\[S_r\subseteqq\gS(A_r,B_r,\ldots,),\quad D_r\supseteqq\gD(A_r,B_r,\ldots).\text{\Sic{h23}}\tag{5}\]
Denn: ein Punkt von \(S_r\) gehört zu \(S\), also zu mindestens einem Summanden, etwa zu \(A\); er kann aber nicht zu \(A_i\) gehören, da er sonst zu \(S_i\) gehören würde, gehört also zu \(A_r\) und zu \(\gS(A_r,B_r,\ldots)\). Ferner: ein Punkt von \(\gD(A_r,B_r,\ldots)\) gehört zu \(D\), aber nicht zu \(D_i\), da er sonst Punkt von \(A_i\) und nicht von \(A_r\) wäre, also gehört er zu \(D_r\).

\NFolio{217}Der Durchschnitt \emph{aller} Umgebungen von \(x\) besteht allein aus dem Punkt \(x\),
\[\{x\}=\gD(U_x,V_x,\ldots),\tag{6}\]
wie auf Grund des Axioms (D) leicht nachzuweisen ist. Auch ein geeignetes Teilsystem von solchen Umgebungen (z. B. in einem metrischen Raume die mit den Radien \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\)) kann dieselbe Eigenschaft haben.

Nach I ist die Summe beliebig vieler Umgebungen ein Gebiet. Umgekehrt läßt sich aber auch jedes von Null verschiedene Gebiet als Summe von Umgebungen darstellen. Ist nämlich \(G\) ein solches Gebiet und sind \(U_x,V_y,\ldots\) \emph{alle} in \(G\) enthaltenen Umgebungen (\(U_x\subseteqq G\), \(V_y\subseteqq G\), \(\ldots\)), so ist
\[G=\gS(U_x,V_y,\ldots).\tag{7}\]
In der Tat ist, wenn die Menge rechts mit \(\mathfrak{S}\) bezeichnet wird, zunächst \(\mathfrak{S}\subseteqq G\). Andererseits ist aber auch \(G\subseteqq\mathfrak{S}\); denn ist \(x\) ein Punkt von \(G\), so gibt es eine Umgebung \(U_x\subseteqq G\), und nach Definition ist dann \(U_x\subseteqq\mathfrak{S}\), \(x\) ein Punkt von \(\mathfrak{S}\). Hiermit ist die obige Gleichung bewiesen; auch ein geeignetes Teilsystem der in \(G\) enthaltenen Umgebungen kann dieselbe Eigenschaft haben.

\KlA
Die Menge der inneren Punkte beliebig vieler Kreise, gleichviel wie diese Kreise zueinander liegen, ist also ein Gebiet und zwar das allgemeinste Gebiet (der Ebene). Nach I ist, wenn zwei Kreise einander schneiden, auch das Innere des entstehenden Kreisbogenzweiecks ein Gebiet.

Daß eine der Formel (4) entsprechende Formel für \(S=\gS(A,B)\) nicht gilt, lehrt ein Beispiel wie dieses: zwei mit einer Seite aneinandergelegte Quadrate \(A,B\) (die Umfänge mitgerechnet) bilden ein Rechteck \(S\), dessen Inneres außer den inneren Punkten von \(A\) und \(B\) auch noch die Punkte der gemeinsamen Seite, bis auf deren Endpunkte, enthält.

Die Formel (6) zeigt, daß der Durchschnitt unendlich vieler, und zwar schon abzählbar vieler Gebiete kein Gebiet zu sein braucht.

Die Summe auch nur zweier Randmengen braucht keine Randmenge zu sein. Die Menge der rationalen und die der irrationalen Punkte geben als Summe das Gebiet \(E\).

\KlE
Wir machen im Anschluß an den Satz I noch eine einfache Bemerkung, auf die wir im folgenden wiederholt zurückkommen werden. Wenn ein System von Mengen \(M\) (wie hier das System der Gebiete) die Eigenschaft hat, daß die \emph{Summe} beliebig vieler Mengen des Systems wieder dem System angehört, so läßt sich in bezug auf eine beliebige Menge \(A\), die mindestens ein \(M\) als Teilmenge enthält, die \emph{größte in \(A\) enthaltene Menge} \(M\) definieren. Die Summe aller Mengen \(M\subseteqq A\) ist nämlich selbst ein \(M\), das Teilmenge von \(A\) ist, und enthält jedes solche \(M\) seinerseits als Teilmenge. \NFolio{218}So würde man hier das größte in \(A\) enthaltene Gebiet \(M\) definieren können, indessen ist dieses nichts neues, sondern einfach das Innere von \(A\). Denn aus \(M\subseteqq A\), \(M_i=M\) folgt \(M\subseteqq A_i\); andererseits ist \(A_i\) selbst ein Gebiet, also \(M\supseteqq A_i\), und demnach \(M=A_i\).

Wenn andererseits ein System von Mengen \(M\) (wie das der Randmengen) die Eigenschaft hat, daß der \emph{Durchschnitt} beliebig vieler Mengen des Systems wieder dem System angehört, so läßt sich für eine Menge \(A\), die in mindestens einem \(M\) als Teilmenge enthalten ist, die \emph{kleinste, \(A\) enthaltende Menge} \(M\) definieren. Denn der Durchschnitt aller Mengen \(M\supseteqq A\) ist selbst eine solche und in jeder andern als Teilmenge enthalten. So kann man, wenn \(A\) in einer Randmenge enthalten, also selbst Randmenge ist, die kleinste Randmenge \(\supseteqq A\) definieren, die aber natürlich \(A\) selbst ist; ein weniger triviales Beispiel werden wir in den abgeschlossenen Mengen (\Go{de-K7-3}{§ 3}) kennen lernen. Die Gebiete haben die Durchschnittseigenschaft nicht; der Durchschnitt aller Gebiete \(\supseteqq A\) ist (wie aus dem Axiom (D) leicht folgt) \(A\) selbst, also im allgemeinen kein Gebiet.

Ist \(A\) eine Punktmenge, \(B\) ihr Komplement, also
\[\left\{\begin{aligned}E&=A+B\\&=A_i+A_r+B_i+B_r,\end{aligned}\right.\tag{8}\]
so werden die inneren Punkte von \(B\) gelegentlich auch als \emph{äußere} Punkte für \(A\) oder von \(A\) bezeichnet. Die Randpunkte von \(A\) und von \(B\) werden \emph{Grenzpunkte} von \(A\) (also auch von \(B\)) genannt, und die Menge dieser Grenzpunkte
\[A_g=A_r+B_r=B_g\tag{9}\]
heißt die \emph{Grenze} von \(A\) oder von \(B\). Die Grenze einer Menge ist also die Summe ihres Randes und des Randes der Komplementärmenge.\Fn{Der Sprachgebrauch verschiedener Autoren in bezug auf Randpunkte, Grenzpunkte, Häufungspunkte, Verdichtungspunkte ist leider sehr schwankend.} Ein Gebiet z. B. hat keinen (von \(0\) verschiedenen) Rand, wohl aber im allgemeinen eine Grenze, nämlich den Rand des Komplements.

\KlA
\emph{Beispiele.} Eine Kreisperipherie \(K\) zerlegt die Ebene in das Innere \(J\) und das Äußere \(L\) (\(E=J+K+L\)). Ist \(K=K_1+K_2\) irgend eine Zerlegung von \(K\) in zwei fremde Mengen, so sei \(A=J+K_1\), also \(B=L+K_2\). Hier ist
\[\begin{gathered}A_i=J,\quad A_r=K_1,\quad B_i=L,\quad B_r=K_2,\\A_g=B_g=K_1+K_2=K,\end{gathered}\]
die Kreisperipherie also die Grenze beider Mengen.

\NFolio{219}\(A\) sei die Menge der rationalen, \(B\) die der irrationalen Punkte. Hier ist
\[\begin{gathered}A_i=0,\quad A_r=A,\quad B_i=0,\quad B_r=B,\\A_g=B_g=A+B=E,\end{gathered}\]
die Grenze beider Mengen ist die ganze Ebene.

\KlE
Die Grenze einer \emph{Summe} oder eines \emph{Durchschnitts} von Mengen steht mit den Grenzen der einzelnen Mengen im allgemeinen in keinem einfachen Zusammenhang. Handelt es sich indessen um Gebiete \(G_1,G_2,\ldots\), deren Summe und Durchschnitt
\[G=\gS(G_1,G_2,\ldots),\quad G'=\gD(G_1,G_2,\ldots)\]
sei (wobei wir im Fall unendlich vieler Gebiete ausdrücklich voraussetzen, daß auch \(G'\) ein Gebiet sei), und werden die Komplemente dieser Gebiete mit dem Buchstaben \(F\), die Grenzen mit \(H\) bezeichnet, so ist
\[F=\gD(F_1,F_2,\ldots),\quad F'=\gS(F_1,F_2,\ldots)\]
und nach der Formel (5)
\[H\supseteqq\gD(H_1,H_2,\ldots),\quad H'\subseteqq\gS(H_1,H_2,\ldots).\tag{10}\]
Eine etwas inhaltreichere Formel für \(H\) erhält man im Fall \emph{paarweise fremder} Gebiete
\[G=G_1+G_2+G_3+\ldots.\]
Hier ist
\[F_1=F+G_2+G_3+\ldots,\]
und die Randpunkte von \(F_1\) sind, da die Punkte von \(G_2,G_3,\ldots\) innere Punkte der rechtsstehenden Menge sind, auch Randpunkte von \(F\), also \(H_1\subseteqq H\) und demnach
\[H\supseteqq\gS(H_1,H_2,\ldots).\tag{11}\]

\UnitStart{K7-3}{2}{§ 3. Die α-, β-, γ-Punkte}{0}
\SecTitle{§ 3. Die \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkte.}
\(A\) sei wieder eine beliebige Punktmenge, und \(x\) ein Punkt von \(E\). Wir definieren:

\emph{\(x\) heißt ein \(\alpha\)-Punkt (Berührungspunkt) von \(A\), wenn in jeder Umgebung \(U_x\) mindestens ein Punkt von \(A\) liegt;}

\emph{\(x\) heißt ein \(\beta\)-Punkt (Häufungspunkt) von \(A\), wenn in jeder Umgebung \(U_x\) unendlich viele Punkte von \(A\) liegen;}

\emph{\(x\) heißt ein \(\gamma\)-Punkt (Verdichtungspunkt) von \(A\), wenn in jeder Umgebung \(U_x\) unabzählbar unendlich viele Punkte von \(A\) liegen.}\Fn{Im Rahmen einer allgemein gehaltenen Theorie sind dies nur die ersten drei Glieder einer Skala, die der Skala der Alefs entspricht. Man würde also fortfahren können: \(x\) heißt ein \(\beta\)-, \(\gamma\)-, \(\delta\)-, \(\ldots\) Punkt von \(A\), wenn in jeder Umgebung \(U_x\) mindestens \(\aleph_0,\penalty300 \aleph_1,\penalty300 \aleph_2,\penalty300 \ldots\) Punkte von \(A\) liegen. Im euklidischen Raume würden wir mit der Wahrscheinlichkeit zu rechnen haben, daß alle Mengen \(A_\delta\) und die folgenden Null sind, so daß diese allgemeine Theorie kein positives Ergebnis vor der speziellen voraus hätte. Dagegen müßte man z. B. für eine Umgebungstheorie der geordneten Mengen (\Go{de-f-214}{S. 214}) auch die Verdichtungspunkte höherer Ordnung in Betracht ziehen.}

\NFolio{220}Die Mengen dieser Punkte sollen resp. mit
\[A_\alpha,\quad A_\beta,\quad A_\gamma\]
bezeichnet werden. G. \Name{Cantor} nennt \(A_\beta\) die \emph{Ableitung} von \(A\), und neuerdings hat man \(A_\gamma\) als den \emph{Kern} von \(A\) bezeichnet, welchen Ausdruck wir aber in anderem Sinne brauchen werden. Die Menge \(A_\alpha\) ist bisher wenig beachtet worden, zum Schaden der formalen Einfachheit.

\KlA
\emph{Beispiele.} Ist \(A\) die Menge der rationalen Punkte der Ebene \(E\), so ist
\[A_\alpha=A_\beta=E,\quad A_\gamma=0.\]

Ist \(A\) die Menge der irrationalen Punkte, so ist
\[A_\alpha=A_\beta=A_\gamma=E.\]

Haben \(J,K,L\) die Bedeutung wie \Go{de-f-218}{S. 218}, und ist \(A=J+K_1\), so ist
\[A_\alpha=A_\beta=A_\gamma=J+K.\]

Ist \(A\) die Menge der ganzzahligen Punkte (Punkte mit ganzzahligen Koordinaten), so ist
\[A_\alpha=A,\quad A_\beta=A_\gamma=0.\]

Ist \(A\) die Menge der Punkte, deren Koordinaten die Reziproken ganzer Zahlen sind (also von der Form \(\frac{1}{m}\), wo \(m\) eine ganze Zahl \(\gtrless 0\) ist), und bedeutet \(a\) den Anfangspunkt des Koordinatensystems, so ist
\[A_\alpha=A+\{a\},\quad A_\beta=\{a\},\quad A_\gamma=0.\]

\KlE
Jeder Punkt der Menge \(A\) selbst ist zugleich \(\alpha\)-Punkt, da seine Umgebungen ihn selbst enthalten. Andererseits ist klar, daß ein \(\beta\)-Punkt zugleich \(\alpha\)-Punkt, ein \(\gamma\)-Punkt zugleich \(\beta\)-Punkt ist. Demnach haben wir
\[A_\alpha\supseteqq A,\quad A_\alpha\supseteqq A_\beta\supseteqq A_\gamma.\tag{1}\]
Genauer haben wir außer diesen Ungleichungen noch die Gleichung
\[A_\alpha=\gS(A,A_\beta).\tag{2}\]
Nach (1) ist nämlich \(A_\alpha\supseteqq\gS(A,A_\beta)\); wir haben also zu zeigen, daß umgekehrt auch \(A_\alpha\subseteqq\gS(A,A_\beta)\), daß also ein Punkt \(x\), der weder zu \(A\) noch zu \(A_\beta\) gehört, auch nicht zu \(A_\alpha\) gehört. Da der Punkt \(x\) nicht zu \(A_\beta\) gehören soll, so hat er eine Umgebung \(U_0\), die nur endlich viele Punkte \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m\) von \(A\) enthält (sollte \(U_0\) keinen Punkt von \(A\) enthalten, so wäre die Behauptung schon bewiesen). \NFolio{221}Da \(x\) auch kein Punkt von \(A\) sein soll, so ist \(a_1\neq x\), und nach dem Axiom (D) gibt es eine Umgebung \(U_1\) von \(x\), die den Punkt \(a_1\) nicht enthält; analog definieren wir \(U_2,\ldots,U_m\). Nach dem Axiom (B) gibt es eine Umgebung
\[U\subseteqq\gD(U_0,U_1,U_2,\ldots,U_m);\]
dieser Durchschnitt, also auch \(U\), enthält keinen Punkt von \(A\), folglich ist \(x\) kein \(\alpha\)-Punkt von \(A\), und die Gleichung (2) ist bewiesen.

Setzen wir noch
\[A_h=\gD(A,A_\beta);\tag{3}\]
dies ist also die Menge derjenigen Punkte von \(A\) selbst, die zugleich Häufungspunkte sind. Die Vergleichung von (2) und (3) lehrt:
\[A_\alpha-A=A_\beta-A_h\]
ist die Menge derjenigen Häufungspunkte von \(A\), die nicht zu \(A\) selbst gehören, und
\[A_\alpha-A_\beta=A-A_h\]
ist die Menge derjenigen Punkte von \(A\), die nicht Häufungspunkte sind. Diese Punkte von \(A\) nennt man \emph{isolierte} Punkte; nach dem Beweis der Formel (2) gibt es zu einem isolierten Punkt \(a\) eine Umgebung \(U_a\), die keinen Punkt von \(A\) außer \(a\) selbst enthält, womit sich der Name erklärt. Bezeichnen wir noch die Menge der isolierten Punkte\Fn{Der Buchstabe \(i\) ist schon für innere Punkte vergriffen.} mit \(A_j\), so ist also
\[A=A_h+A_j,\quad A_\alpha=A_\beta+A_j.\tag{4}\]

Wir gehen nun dazu über, spezielle Kategorien von Mengen nach dem Verhalten von \(A\) zu \(A_\beta\) zu definieren (zwischen \(A\) und \(A_\alpha\) besteht ja immer die Relation \(A\subseteqq A_\alpha\)). Im allgemeinen ist keine dieser Mengen Teilmenge der andern, d. h. es gibt Häufungspunkte, die nicht zu \(A\) gehören, und Punkte von \(A\), die keine Häufungspunkte (sondern isolierte Punkte) sind. Die Mengen, wo eine der drei Relationen \(A\subeqsup A_\beta\) besteht, werden folgendermaßen benannt: die Menge \(A\) heißt

\Center{\emph{abgeschlossen}, wenn \(A\supseteqq A_\beta\),}
\Center{\emph{insichdicht}\Fn{Wir schreiben dies in einem Wort, um einer Verwechselung vorzubeugen: später werden wir eine Menge in einer anderen Menge dicht nennen unter Bedingungen, nach denen jede Menge in sich selber dicht ist. Wenn wir nicht die Abweichungen vom \Name{Cantor}schen Sprachgebrauch auf das Mindestmaß einschränken wollten, würden wir eine insichdichte Menge lieber eine \emph{gehäufte} Menge nennen.}, wenn \(A\subseteqq A_\beta\),}
\Center{\emph{perfekt}, wenn \(A=A_\beta\).}
\noindent Also: die Menge \(A\) ist abgeschlossen, wenn sie ihre Häufungspunkte \NFolio{222}enthält; insichdicht, wenn jeder ihrer Punkte Häufungspunkt ist; perfekt, wenn beides der Fall ist. Diese Ungleichungen lassen sich sämtlich durch Gleichungen ersetzen.

Ist die Menge abgeschlossen, \(A\supseteqq A_\beta\), so ist nach (2) \(A_\alpha=A\). Ist umgekehrt \(A=A_\alpha\), so ist nach (1) \(A\supseteqq A_\beta\).

Ist die Menge insichdicht, \(A\subseteqq A_\beta\), so ist nach (2) \(A_\alpha=A_\beta\). Ist umgekehrt \(A_\alpha=A_\beta\), so ist nach (1) \(A\subseteqq A_\beta\).

Also können diese Mengen auch durch die Gleichungen definiert werden: \(A\) heißt

\Center{\emph{abgeschlossen}, wenn \(A=A_\alpha\),}
\Center{\emph{insichdicht}, wenn \(A_\alpha=A_\beta\),}
\Center{\emph{perfekt}, wenn \(A=A_\beta(=A_\alpha)\).}
Auch mit Hilfe der in (3) definierten Menge \(A_h\) können diese Eigenschaften erklärt werden. Für eine abgeschlossene Menge ist \(A_h=A_\beta\); für eine insichdichte Menge \(A_h=A\), also \(A_j=0\), eine insichdichte Menge hat keine isolierten Punkte. Dies gibt den Anlaß, noch eine vierte spezielle Eigenschaft als Gegenstück zur Insichdichtheit zu definieren: die Menge \(A\) heißt \emph{isoliert}, wenn sie nur aus isolierten Punkten besteht, also mit der Menge ihrer Häufungspunkte keinen Punkt gemein hat (\(\gD(A,A_\beta)=0\)). Um also dieses Begriffspaar noch einmal gegenüber zu stellen, so heißt die Menge \(A\)

\Center{\emph{insichdicht}, wenn \(A_j=0\), \(A=A_h\),}
\Center{\emph{isoliert}, wenn \(A_h=0\), \(A=A_j\).}
\noindent Wir haben wieder ausdrücklich hervorzuheben, daß wir das Verschwinden einer der definierten Mengen nicht ausschließen. So nennen wir eine Menge, zu der überhaupt keine Häufungspunkte existieren (\(A_\beta=0\)), insbesondere jede \emph{endliche} Menge, abgeschlossen und isoliert. Die Nullmenge wäre danach gleichzeitig als abgeschlossen, insichdicht, perfekt und isoliert zu bezeichnen; in \Go{de-K7-2}{§ 2} erschien sie auch als Gebiet und als Randmenge.\Fn{Die Behandlung der Nullmenge ist natürlich Geschmacksache; wie man sich auch dazu stelle, wird man gelegentliche Schwerfälligkeiten nicht vermeiden können. Dagegen halten wir es unter allen Umständen für unzweckmäßig, etwa die endlichen Mengen nicht mit zu den abgeschlossenen Mengen zu rechnen, wie dies mehrfach üblich ist.}

\KlA
\emph{Beispiele} (vgl. \Go{de-f-220}{S. 220}). Die Menge der rationalen wie der irrationalen Punkte ist insichdicht, aber nicht abgeschlossen. Die Menge der ganzzahligen Punkte ist abgeschlossen und isoliert. Die Menge \(J+K_1\) (Kreisinneres plus einem Teil der Peripherie \(K\)) ist insichdicht, aber für \(K_1\subset K\) nicht abgeschlossen; die Menge \(J+K\) ist auch abgeschlossen, also perfekt. Ist \(a\) ein Punkt außerhalb des Kreises, so ist die Menge \NFolio{223}\(J+K+\{a\}\) abgeschlossen, aber nicht insichdicht; die Menge ihrer isolierten Punkte ist \(\{a\}\).

\KlE
\emph{Kogredienz.} Wenn \(A\subseteqq B\), so ist auch
\[A_\alpha\subseteqq B_\alpha,\quad A_\beta\subseteqq B_\beta,\quad A_\gamma\subseteqq B_\gamma,\]
wie unmittelbar aus der Definition folgt, und aus der mittleren Formel und \(A\subseteqq B\) selbst ergibt sich noch vermöge Durchschnittsbildung
\[A_h\subseteqq B_h.\]
Die Mengen \(A_\alpha,\penalty300 A_\beta,\penalty300 A_\gamma,\penalty300 A_h\) (nicht \(A_j\)) sind also mit \(A\) kogredient. Jede Teilmenge einer isolierten Menge ist wieder isoliert.

\emph{Iteration.} Wendet man auf die erhaltenen Mengen dieselben Prozesse noch einmal an und bezeichnet dies durch Doppelindices (z. B. \(A_{\alpha\beta}\) ist die Menge der \(\beta\)-Punkte von \(A_\alpha\)), so gilt\Fn{Weitere Formeln dieser Art können wir erst im folgenden Kapitel angeben (\Go{de-f-270}{S. 270}).}
\[A_{\alpha\alpha}=A_\alpha,\quad A_{\beta\alpha}=A_\beta,\quad A_{\gamma\alpha}=A_\gamma,\tag{5}\]
\[A_{\alpha\beta}=A_\beta.\tag{5'}\]
Um die Formeln (5) zu beweisen, nehmen wir an, \(x\) sei ein \(\alpha\)-Punkt von \(A_\alpha\), resp. \(A_\beta\), resp. \(A_\gamma\), und zeigen, daß \(x\) dann auch Punkt dieser Mengen ist. Jede Umgebung \(U_x\) enthält mindestens einen Punkt \(y\) von \(A_\alpha\), resp. \(A_\beta\), resp. \(A_\gamma\), und nach dem Axiom (C) gibt es eine Umgebung \(U_y\subseteqq U_x\). \(U_y\) enthält dann mindestens einen, resp. unendlich viele, resp. unabzählbar viele Punkte von \(A\), und das Gleiche gilt also von \(U_x\), womit \(x\) als Punkt von \(A_\alpha\), resp. \(A_\beta\), resp. \(A_\gamma\) erwiesen ist. Daraus folgt
\[A_{\alpha\alpha}\subseteqq A_\alpha,\quad A_{\beta\alpha}\subseteqq A_\beta,\quad A_{\gamma\alpha}\subseteqq A_\gamma\]
und in Verbindung mit der allgemeinen Relation \(M\subseteqq M_\alpha\) das Gleichheitszeichen. Die Formeln (5) besagen:

\emph{Die Mengen \(A_\alpha,A_\beta,A_\gamma\) sind stets abgeschlossen.}

Um (5') zu beweisen, nehmen wir an, \(x\) sei ein \(\beta\)-Punkt von \(A_\alpha\) und \(U_x\) eine beliebige Umgebung. \(U_x\) enthält unendlich viele Punkte von \(A_\alpha\). Sind diese allesamt Punkte von \(A\), so enthält \(U_x\) unendlich viele Punkte von \(A\). Gehört einer von ihnen, \(y\), nicht zu \(A\), so gehört er nach (2) zu \(A_\beta\); es gibt dann eine Umgebung \(U_y\subseteqq U_x\), die unendlich viele Punkte von \(A\) enthält. Auch in diesem, also in jedem Fall enthält \(U_x\) unendlich viele Punkte von \(A\), \(x\) ist ein \(\beta\)-Punkt von \(A\). Danach ist \(A_{\alpha\beta}\subseteqq A_\beta\), andererseits wegen der Kogredienz (weil \(A_\alpha\supseteqq A\)) auch \(A_{\alpha\beta}\supseteqq A_\beta\), womit (5') bewiesen ist.

Die Menge \(A_\beta\) ist also die Menge der Häufungspunkte nicht nur von \(A\), sondern auch von \(A_\alpha\). Ist \(A\) insichdicht, so ist \(A_\alpha\) perfekt, und umgekehrt.

\NFolio{224}Auch für die Spaltung in Häufungspunkte und isolierte Punkte gelten gewisse Iterationsformeln, nämlich
\[A_{jh}=0,\quad A_{jj}=A_j.\tag{6}\]
Denn wegen \(A_j\subseteqq A\) ist \(A_{j\beta}\subseteqq A_\beta\),
\[A_{jh}=\gD(A_j,A_{j\beta})\subseteqq\gD(A_j,A_\beta)=0.\]
Die Menge \(A_j\) der isolierten Punkte einer beliebigen Menge ist also selbst eine isolierte Menge. Dagegen ist nicht etwa \(A_{hj}=0\) und \(A_h\) im allgemeinen keine insichdichte Menge; denn die Punkte von \(A_h\) sind zwar Häufungspunkte von \(A\), brauchen aber keine Häufungspunkte von \(A_h\) (Häufungspunkte von Häufungspunkten) zu sein.

\emph{Verhalten zu Summe und Durchschnitt.} Sind wieder \(A,B,\ldots\) Mengen eines endlichen oder unendlichen Komplexes und
\[S=\gS(A,B,\ldots),\quad D=\gD(A,B,\ldots),\]
so folgt aus der Kogredienz
\[\left\{\begin{aligned}S_\alpha&\supseteqq\gS(A_\alpha,B_\alpha,\ldots),&D_\alpha&\subseteqq\gD(A_\alpha,B_\alpha,\ldots)\\S_\beta&\supseteqq\gS(A_\beta,B_\beta,\ldots),&D_\beta&\subseteqq\gD(A_\beta,B_\beta,\ldots)\\S_\gamma&\supseteqq\gS(A_\gamma,B_\gamma,\ldots),&D_\gamma&\subseteqq\gD(A_\gamma,B_\gamma,\ldots)\end{aligned}\right.\tag{7}\]
Für zwei (oder endlich viele) Mengen und ihre Summe \(S=\gS(A,B)\) gilt aber das Gleichheitszeichen:
\[S_\alpha=\gS(A_\alpha,B_\alpha),\quad S_\beta=\gS(A_\beta,B_\beta),\quad S_\gamma=\gS(A_\gamma,B_\gamma).\tag{8}\]
Um die erste dieser Gleichungen zu beweisen, haben wir nach (7) zu zeigen, daß \(S_\alpha\subseteqq\gS(A_\alpha,B_\alpha)\) ist, oder daß ein Punkt, der weder zu \(A_\alpha\) noch zu \(B_\alpha\) gehört, auch nicht zu \(S_\alpha\) gehört; und entsprechend für die beiden andern Formeln.

Gehört \(x\) weder zu \(A_\alpha\) noch zu \(B_\alpha\), so gibt es eine Umgebung \(U_x\), die \emph{keinen Punkt} von \(A\) enthält, und eine Umgebung \(V_x\), die \emph{keinen Punkt} von \(B\) enthält. Der Durchschnitt \(\gD(U_x,V_x)\) enthält dann nach dem Axiom (B) wieder eine Umgebung von \(x\) als Teilmenge und diese enthält \emph{keinen Punkt} von \(S\), also gehört \(x\) auch nicht zu \(S_\alpha\).

Ersetzt man hierin den Index \(\alpha\) durch \(\beta\), resp. \(\gamma\), und die gesperrt gedruckten Worte \emph{keinen Punkt} durch die Worte \emph{höchstens endlich viele Punkte} resp. \emph{höchstens abzählbar viele Punkte}, so hat man den Beweis der beiden andern Formeln.

Aus der Kogredienz von \(A_h\) mit \(A\) folgt noch weiter
\[S_h\supseteqq\gS(A_h,B_h,\ldots),\quad D_h\subseteqq\gD(A_h,B_h,\ldots)\tag{9}\]
und daraus (analog wie in \Go{de-K7-2}{§ 2} die Formel (5) aus (3) folgt)
\[S_j\subseteqq\gS(A_j,B_j,\ldots),\quad D_j\supseteqq\gD(A_j,B_j,\ldots).\tag{10}\]

\NFolio{225}Aus diesen Summen- und Durchschnittsformeln ergeben sich wieder verschiedene Sätze:

I. \emph{Der Durchschnitt beliebig vieler und die Summe endlich vieler abgeschlossener Mengen ist wieder abgeschlossen.}

II. \emph{Die Summe beliebig vieler insichdichter Mengen ist wieder insichdicht.}

\emph{Beweis von} I. Ist \(A_\beta\subseteqq A\), \(B_\beta\subseteqq B\), \(\ldots\), so folgt aus (7)
\[D_\beta\subseteqq\gD(A_\beta,B_\beta,\ldots)\subseteqq\gD(A,B,\ldots)=D,\]
also ist auch \(D\) abgeschlossen. Für zwei Mengen (oder endlich viele) folgt aus (8)
\[S_\beta=\gS(A_\beta,B_\beta)\subseteqq\gS(A,B)=S,\]
also ist auch \(S\) abgeschlossen.

Oder: ist \(A_\alpha=A\), \(B_\alpha=B\), \(\ldots\), so ist nach (7) \(D_\alpha\subseteqq D\), andererseits immer \(D_\alpha\supseteqq D\), also \(D_\alpha=D\), und nach (8) \(S_\alpha=S\).

\emph{Beweis von} II. Ist \(A_\beta\supseteqq A\), \(B_\beta\supseteqq B\), \(\ldots\), so ist nach (7)
\[S_\beta\supseteqq\gS(A_\beta,B_\beta,\ldots)\supseteqq\gS(A,B,\ldots)=S,\]
also auch \(S\) insichdicht.

Oder: ist \(A_j=B_j=\ldots=0\), so ist nach (10) auch \(S_j=0\).

Der Durchschnitt beliebig vieler isolierter Mengen ist wieder isoliert, was aber trivial ist, denn schon jede Teilmenge einer isolierten Menge ist isoliert.

\KlA
Die Summe unendlich vieler abgeschlossener Mengen braucht nicht abgeschlossen zu sein, nicht einmal die Summe abzählbar vieler. Auf der geraden Linie ist die Menge der Punkte mit den Abszissen \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\) nicht abgeschlossen; aber sie ist die Summe abzählbar vieler abgeschlossener Mengen, nämlich solcher, die aus je einem Punkt bestehen.

Der Durchschnitt auch nur zweier insichdichter Mengen braucht nicht insichdicht zu sein. Z. B. sind die geraden Linien der Ebene insichdichte Punktmengen; der Durchschnitt zweier sich schneidender Geraden besteht nur aus dem Schnittpunkt, ist also keine insichdichte Menge.

Die Summe auch nur zweier isolierter Mengen braucht nicht isoliert zu sein. Die lineare Punktmenge, bestehend aus den Punkten \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\), ist isoliert; die Menge, die aus dem einen Punkt \(0\) besteht, ist isoliert; die Summe beider ist nicht isoliert, da sie den zur Menge gehörigen Häufungspunkt \(0\) hat.

\KlE
Nach den Sätzen I, II und mit Rücksicht auf die in \Go{de-K7-2}{§ 2} gemachten Bemerkungen kann man folgende Mengen definieren:

\emph{Die kleinste abgeschlossene Menge \(\supseteqq A\).} Da \(A\) stets Teilmenge einer abgeschlossenen Menge (z. B. \(E\)) ist, so existiert \NFolio{226}diese Menge jedenfalls; sie ist aber nichts Neues, sondern mit \(A_\alpha\) identisch. Denn nennt man sie \(M\), so folgt aus \(M\supseteqq A\): \(M=M_\alpha\supseteqq A_\alpha\); andererseits, weil \(A_\alpha\) selbst abgeschlossen ist, \(M\subseteqq A_\alpha\), demnach \(M=A_\alpha\).

\emph{Die größte insichdichte Teilmenge von \(A\).} Auch diese existiert stets, da \(A\) wenigstens die insichdichte Teilmenge \(0\) hat. Sie ist von großer Wichtigkeit in der Theorie der Punktmengen; wir nennen sie den \emph{Kern} von \(A\) und bezeichnen sie mit \(A_k\). Ihre Punkte heißen \emph{Kernpunkte}, die übrigen Punkte von \(A\) \emph{separierte} Punkte, deren Menge \(A_s\) der \emph{separierte Bestandteil} von \(A\). Wir erhalten damit noch eine Zerlegung außer den bisherigen:
\[A=A_k+A_s.\tag{11}\]
\emph{Dabei ist der Kern \(A_k\) die Summe aller insichdichten Teilmengen von \(A\).}

Ist \(A\) selbst insichdicht, so ist \(A_k=A\), \(A_s=0\).

Enthält \(A\) keine insichdichte Teilmenge (außer \(0\)), so ist \(A_k=0\), \(A_s=A\). Eine solche Menge heißt \emph{separiert}.

Offenbar gelten die Iterationsformeln
\[\left\{\begin{aligned}A_{kk}&=A_k,&A_{ks}&=0,\\A_{sk}&=0,&A_{ss}&=A_s.\end{aligned}\right.\tag{12}\]

Denn \(A_k\) ist insichdicht, also mit seinem Kern identisch. Andererseits ist \(A_{sk}\) insichdicht, also \(A_k+A_{sk}\) nach II eine insichdichte Teilmenge von \(A\); da \(A_k\) aber die größte solche Teilmenge ist, so muß \(A_{sk}=0\) sein. Es folgt daraus, daß der separierte Bestandteil einer beliebigen Menge stets eine separierte Menge ist.

Zu der Spaltung in Häufungspunkte und isolierte Punkte verhält sich die jetzt betrachtete folgendermaßen. Jede insichdichte Teilmenge von \(A\) ist auch Teilmenge von \(A_h\), denn aus
\[B\subseteqq A,\quad B\subseteqq B_\beta\subseteqq A_\beta\]
folgt
\[B\subseteqq\gD(A,A_\beta)=A_h.\]
Der Kern von \(A\) ist also auch Kern von \(A_h\), folglich auch von \(A_{hh}\), von \(A_{hhh}\) usw.; umgekehrt gehören zu den separierten Punkten von \(A\) nicht nur die isolierten (Menge \(A_j\)), sondern auch die isolierten Punkte von \(A_h\) (\(A_{hj}\)), von \(A_{hh}\) (\(A_{hhj}\)) usw. Wir haben also, wenn wir endliche Iterationen dieser Spaltung in Betracht ziehen:
\[\begin{aligned}A_k&\subseteqq\gD(A,A_h,A_{hh},A_{hhh},\ldots)\\A_s&\supseteqq A_j+A_{hj}+A_{hhj}+A_{hhhj}+\ldots.\end{aligned}\]
In \Go{de-K8-4}{Kap. VIII, § 4} werden wir sehen, wie die \emph{unendlich} fortgesetzte \NFolio{227}Abspaltung der isolierten Punkte schließlich den Kern übrig läßt.\Fn{G. \Name{Cantor} nennt \(A_h\) die Kohärenz, \(A_j\) die Adhärenz von \(A\); \(A_{hh}\) die zweite Kohärenz usw., sodaß \(A_k\) dann die „letzte Kohärenz“ wird.}

Eine isolierte Menge ist auch separiert, aber nicht umgekehrt.

\KlA
\emph{Beispiel.} Auf der Geraden sei \(A\) die Menge der Punkte, deren Abszissen von der Form \(\frac{1}{p}+\frac{1}{q}\) sind, \(p\) und \(q\) natürliche Zahlen, von denen wir \(p\leqq q\) voraussetzen können. Bezeichnen wir bei festem \(p\) die Menge der Zahlen \(\frac{1}{p}+\frac{1}{q}\) mit \(A_p\), also
\[A_p=\left\{\frac{1}{p}+\frac{1}{p},\frac{1}{p}+\frac{1}{p+1},\frac{1}{p}+\frac{1}{p+2},\ldots\right\},\]
so ist
\[A=\gS(A_1,A_2,A_3,\ldots).\]
Die Menge \(A_p\) hat den Punkt \(\frac{1}{p}\) als einzigen Häufungspunkt; diese Punkte \(\frac{1}{p}\) und der Punkt \(0\), der ja Häufungspunkt der Punkte \(\frac{1}{p}+\frac{1}{p}=\frac{2}{p}\) ist, sind also Häufungspunkte von \(A\). Weitere Häufungspunkte hat \(A\) nicht. Soll nämlich \(x\) Häufungspunkt sein, so darf offenbar \(x\) nicht negativ sein; \(x=0\) ist Häufungspunkt; für positives \(x\) können wir eine natürliche Zahl \(p>\frac{2}{x}\) wählen, so daß \(\frac{2}{p}<x\). Wir setzen dann
\[\begin{gathered}B=\gS(A_1,A_2,\ldots,A_{p-1}),\quad C=\gS(A_p,A_{p+1},\ldots),\\A=\gS(B,C),\quad A_\beta=\gS(B_\beta,C_\beta).\end{gathered}\]
Da nun alle Zahlen der Menge \(A_p\) höchstens gleich \(\frac{2}{p}\) sind und dasselbe von den Zahlen der Menge \(C\) gilt, so ist \(x\) kein Häufungspunkt von \(C\) und muß also Punkt der Menge
\[B_\beta=\left\{1,\frac{1}{2},\ldots,\frac{1}{p-1}\right\}\]
sein, die aus den (einzigen) Häufungspunkten von \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{p-1}\) besteht.

Hiermit ist bewiesen, daß \(A\) außer den genannten keine Häufungspunkte hat, also
\[A_\beta=\left\{0,1,\frac{1}{2},\frac{1}{3},\ldots\right\}.\]
Da die Punkte \(\frac{1}{p}=\frac{1}{2p}+\frac{1}{2p}\) zu \(A\) gehören, so ist
\[A_h=\left\{1,\frac{1}{2},\frac{1}{3},\ldots\right\}\]
und diese Menge ist isoliert, da ihr einziger Häufungspunkt \(0\) nicht zu \NFolio{228}ihr gehört. Also ist \(A_{hh}=0\) und \(A_k=0\), die Menge \(A\) separiert. Man sieht hier, wie die Punkte von \(A_h\) zwar Häufungspunkte von \(A\) sind, aber in \(A_h\) zu isolierten Punkten werden.

Der Leser diskutiere die Menge \(A\) der Zahlen \(\frac{1}{p}+\frac{1}{q}+\frac{1}{r}\) (\(p,q,r\) natürliche Zahlen) und zeige, daß hier erst \(A_{hhh}=0\) wird; auch diese Menge ist also separiert.

\KlE
Wir haben jetzt noch die Verbindung dieses Paragraphen mit dem vorigen herzustellen. Ist \(A\) eine beliebige Menge und \(B\) ihr \emph{Komplement}, also
\[E=A+B,\]
so bestehen für irgend einen Punkt \(x\) von \(E\) nur zwei Möglichkeiten: entweder gibt es eine Umgebung \(U_x\), die keinen Punkt von \(A\) enthält, oder es gibt keine solche. Im ersten Fall gehört diese Umgebung \(U_x\) zu \(B\), also ist \(x\) innerer Punkt von \(B\); im zweiten enthält jedes \(U_x\) mindestens einen Punkt von \(A\), also ist \(x\) ein \(\alpha\)-Punkt von \(A\). Die Mengen \(A_\alpha\) und \(B_i\) sind also Komplemente:
\[E=A_\alpha+B_i=A_i+B_\alpha,\tag{13}\]
\emph{das Innere einer Menge und die Menge der Berührungspunkte des Komplements sind Komplemente.}

Ist insbesondere \(A_\alpha=A\), so ist \(B_i=B\), d. h. ist \(A\) abgeschlossen, so ist \(B\) ein Gebiet, und vice versa.

\emph{Das Komplement einer abgeschlossenen Menge ist ein Gebiet, und das Komplement eines Gebietes ist eine abgeschlossene Menge.}

Von den Sätzen \Go{de-K7-2}{§ 2}, I und \Go{de-K7-3}{§ 3}, I kann hiernach der eine aus dem andern vermöge des Prinzips der Dualität (\Go{de-K1-4}{Kap. I, § 4}) gefolgert werden. Abgeschlossene Mengen und Gebiete sind die wichtigsten und einfachsten Objekte der Theorie der Punktmengen.

Die Menge \(E\) und die Nullmenge sind gleichzeitig abgeschlossen und Gebiete (im euklidischen Raume wird sich zeigen, daß dies die einzigen abgeschlossenen Gebiete sind).

Vergleichen wir (13) noch mit der Formel
\[E=A_i+A_r+B_i+B_r=A+B_i+B_r=A_i+A_r+B,\]
so folgt
\[A_\alpha=A+B_r,\quad B_\alpha=B+A_r;\]
die Menge \(A_\alpha-A\) der nicht zu \(A\) gehörigen Häufungspunkte von \(A\) ist also mit dem Rand \(B_r\) des Komplements identisch.

Die Grenze \(A_g=A_r+B_r\) einer beliebigen Menge ist stets abgeschlossen, da ihr Komplement \(A_i+B_i\) als Summe zweier Gebiete ein Gebiet ist, oder auch, weil \(A_g=\gD(A_\alpha,B_\alpha)\) der Durchschnitt abgeschlossener Mengen ist.

\NFolio{229}Wenn wir die in den beiden vorangehenden Paragraphen aus einer Menge \(A\) abgeleiteten Mengen \(A_i,\penalty300 A_r,\penalty300 A_g,\penalty300 A_\alpha,\penalty300 A_\beta,\penalty300 A_\gamma\ A_h,\penalty300 A_j,\penalty300 A_k,\penalty300 A_s\)\Sic{h24} noch einmal überblicken, so sehen wir, daß alle diese Mengen sich mit Hilfe von Summen-, Durchschnitts- und Differenzenbildung (aus endlich vielen Mengen) auf die drei \(A_\beta,A_\gamma,A_k\) (Menge der Häufungs-, Verdichtungs-, Kernpunkte) zurückführen lassen. Denn \(A_\alpha\) ist die Summe von \(A\) und \(A_\beta\), \(A_h\) der Durchschnitt beider, \(A_j\) das Komplement \(A-A_h\) und \(A_s\) das Komplement \(A-A_k\); nach den letzten Betrachtungen endlich lassen sich Inneres, Rand und Grenze durch \(\alpha\)-Mengen ausdrücken.

Noch weitergehend können wir zeigen, daß sich bei Zulassung von Summen- und Durchschnittsbildung aus unendlich vielen Mengen alle unsere Mengen durch \(\alpha\)-Mengen ausdrücken lassen. Es ist nämlich

\(x\) ein \(\beta\)-Punkt von \(A\) dann und nur dann, wenn er \(\alpha\)-Punkt jeder Teilmenge \(A'\) ist, die alle Punkte von \(A\) bis auf endlich viele enthält (\(A-A'\) endlich);

\(x\) ein \(\gamma\)-Punkt von \(A\) dann und nur dann, wenn er \(\alpha\)-Punkt jeder Teilmenge \(A''\) ist, die alle Punkte von \(A\) bis auf höchstens abzählbar viele enthält (\(A-A''\) höchstens abzählbar).

In der Tat ist wegen
\[\begin{aligned}&(A-A')_\beta=0,\quad(A-A'')_\gamma=0:\\&A_\beta=\gS\left(A_\beta',(A-A')_\beta\right)=A_\beta'\subseteqq A_\alpha',\\&A_\gamma=\gS\left(A_\gamma'',(A-A'')_\gamma\right)=A_\gamma''\subseteqq A_\beta''\subseteqq A_\alpha''.\end{aligned}\]
Ein Punkt \(x\) von \(A_\beta\) gehört also allen \(A_\alpha'\) an; umgekehrt, ist \(y\) kein Häufungspunkt von \(A\), so hat er eine Umgebung \(U_y\), für die \(\gD(A,U_y)\) endlich ist, und ist kein \(\alpha\)-Punkt von \(A'=A-\gD(A,U_y)\), gehört also nicht allen \(A_\alpha'\) an. Demnach ist \(A_\beta=\gD A_\alpha'\). --- Ebenso gehört ein Punkt \(x\) von \(A_\gamma\) allen \(A_\alpha''\) an; ist umgekehrt \(y\) kein \(\gamma\)-Punkt von \(A\), so gibt es ein \(U_y\) mit höchstens abzählbarem \(\gD(A,U_y)\), und \(y\) ist kein \(\alpha\)-Punkt von \(A''=A-\gD(A,U_y)\), gehört also nicht allen \(A_\alpha''\) an. Folglich ist \(A_\gamma=\gD A_\alpha''\); übrigens auch \(A_\gamma=\gD A_\beta''\).

Letzten Endes lassen sich also alle unsere Mengen auf Mengen von \(\alpha\)-Punkten (oder, wenn man will, auf Mengen von inneren Punkten) zurückführen.

\UnitStart{K7-4}{2}{§ 4. Divergente, kompakte, konvergente Mengen}{0}
\SecTitle{§ 4. Divergente, kompakte, konvergente Mengen.}
Nach der Definition der \(\beta\)- und \(\gamma\)-Punkte ist begreiflich, daß unendliche Mengen ohne Häufungspunkt (\(A_\beta=0\)) und unabzählbare Mengen ohne Verdichtungspunkt (\(A_\gamma=0\)) eine besondere Rolle spielen werden. Von den letzteren wollen wir indessen absehen, da sich \NFolio{230}in den meisten von uns betrachteten Räumen ihre Nichtexistenz herausstellen wird (\Go{de-K8-3}{Kap. VIII, § 3}, I). Eine \emph{unendliche Menge ohne Häufungspunkt} nennen wir \emph{divergent};\Fn{Nach diesem Sprachgebrauch ist Divergenz nicht das kontradiktorische Gegenteil von Konvergenz (s. u.), sondern nur ein spezieller Fall von Nichtkonvergenz, den viele Autoren als eigentliche Divergenz bezeichnen. Die Menge der rationalen Punkte z. B. ist weder konvergent noch divergent.} das ist ein Spezialfall einer unendlichen isolierten Menge (\(\gD(A,A_\beta)=0\)). Im euklidischen Raume ist z. B. die Menge der ganzzahligen Punkte divergent; die Menge der Punkte, deren Koordinaten die Reziproken ganzer Zahlen sind, ist unendlich und isoliert.

Eine \emph{Menge ohne divergente Teilmenge} nennen wir (nach M. \Name{Fréchet}) \emph{kompakt}; dazu rechnen wir natürlich auch die endlichen Mengen inkl. der Nullmenge. Jede unendliche Teilmenge einer kompakten Menge \(A\) hat also mindestens einen (nicht notwendig zu \(A\) gehörigen) Häufungspunkt. Jede Teilmenge einer kompakten Menge ist kompakt; die Summe endlich vieler kompakter Mengen ist wieder kompakt.\Fn{Im euklidischen Raume, der selbst nicht kompakt ist, wird sich zeigen, daß kompakte und beschränkte Mengen identisch sind (\Go{de-K8-10}{Kap. VIII, § 10}).}

Wir schließen hieran zwei sehr wichtige Sätze, die sich auf \emph{kompakte abgeschlossene} Mengen beziehen.\Fn{Diese Mengen nennt M. \Name{Fréchet} extremal, weil jede in ihnen definierte stetige reelle Funktion beschränkt ist und Extrema (Maximum und Minimum) hat (\Go{de-K9-1}{Kap. IX, § 1}).}

I. (Durchschnittssatz von \Name{Cantor}). \emph{Eine absteigende Folge \(A_1\supseteqq A_2\supseteqq\ldots\) kompakter, abgeschlossener, von Null verschiedener Mengen hat einen von Null verschiedenen Durchschnitt.}

Wir wählen aus jeder Menge \(A_n\) einen Punkt \(a_n\); die Menge der verschiedenen unter den Punkten \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\) (die ja alle in \(A_n\) liegen) sei \(B_n\subseteqq A_n\). Ist \(B_1\) endlich, so ist für unendlich viele Indices \(a_n=a\); der Punkt \(a\) gehört dann zu unendlich vielen, folglich zu allen Mengen \(A_n\), also auch zu ihrem Durchschnitt \(D=\gD(A_1,A_2,\ldots)\). Ist aber \(B_1\) unendlich, so hat es als Teilmenge der kompakten Menge \(A_1\) mindestens einen Häufungspunkt \(a\); für jedes \(n\) ist dann \(a\) auch Häufungspunkt von \(B_n\), also auch von \(A_n\). Wegen der Abgeschlossenheit von \(A_n\) gehört dann \(a\) zu \(A_n\) selbst, also wieder zu \(D\).

\KlA
Die Voraussetzung der Kompaktheit ist, wie übrigens die andern auch, wesentlich. Auf der geraden Linie ist die Halbgerade \(A_n\), bestehend aus den Punkten, deren Abszisse \(x\geqq n\), abgeschlossen, aber nicht kompakt (beschränkt). Alle andern Voraussetzungen sind erfüllt, trotzdem ist \(\gD(A_1,A_2,\ldots)=0\).

\KlE
\NFolio{231}II. (Satz von \Name{Borel}). \emph{Ist eine kompakte abgeschlossene Menge in der Summe einer Folge von Gebieten enthalten, so ist sie bereits in einer Summe von endlich vielen Gebieten dieser Folge enthalten.}

\(A\) sei kompakt, abgeschlossen und
\[A\subseteqq S=\gS(G_1,G_2,\ldots).\]
Die Behauptung lautet, daß bereits für ein gewisses \(n\) (und natürlich alle folgenden)
\[A\subseteqq S_n=\gS(G_1,G_2,\ldots,G_n).\]
Setzen wir
\[B_n=\gD(A,S_n),\quad A_n=A-B_n,\]
so ist
\[S_1\subseteqq S_2\subseteqq\ldots,\quad B_1\subseteqq B_2\subseteqq\ldots,\quad A_1\supseteqq A_2\supseteqq\ldots,\]
ferner
\[\gS(S_1,S_2,\ldots)=\gS(G_1,G_2,\ldots)=S,\]
daraus durch Schneiden mit \(A\)
\[\gS(B_1,B_2,\ldots)=\gD(A,S)=A,\]
also
\[\gD(A_1,A_2,\ldots)=A-\gS(B_1,B_2,\ldots)=0.\]

Nun ist jedes \(G_n\) und \(S_n\) ein Gebiet, \(E-S_n\) abgeschlossen, \(A_n=\gD(A,E-S_n)\) abgeschlossen und kompakt. Wären alle \(A_n\supset 0\), so müßte nach dem vorigen Satze auch ihr Durchschnitt \(\supset 0\) sein, was aber nicht der Fall ist. Folglich muß es ein \(n\) geben, wofür \(A_n=0\), und dann ist \(A=B_n\), \(A=\gD(A,S_n)\), also \(A\subseteqq S_n\).

Von diesem Satze gilt eine Art Umkehrung, bei der wir aber statt von einer Folge zunächst von einem beliebigen System oder Komplex von Gebieten sprechen müssen; beide Sätze werden im nächsten Kapitel eine Verschärfung erfahren.

III. (Umkehrung des \Name{Borel}schen Satzes). \emph{Wenn für jedes System von Gebieten, in deren Summe die Menge \(A\) enthalten ist, \(A\) bereits in einer Summe von endlich vielen Gebieten dieses Systems enthalten ist, so ist \(A\) kompakt und abgeschlossen.}

Nehmen wir erstens an, \(A\) sei nicht kompakt, habe also eine divergente Teilmenge \(B\). Zu jedem Punkt \(a\) von \(A\) existiert dann, weil er nicht Häufungspunkt von \(B\) ist, eine Umgebung \(U_a\), die nur endlich viele Punkte von \(B\) (vielleicht keinen) enthält. Die Summe aller dieser Umgebungen (Gebiete) \(U_a\) schließt \(A\) ein, aber eine Summe endlich vieler tut es nicht, da sie nur endlich viele Punkte von \(B\) enthält. Das ist ein Widerspruch zu der über \(A\) gemachten Voraussetzung, also muß \(A\) kompakt sein.

Zweitens sei \(A\) nicht abgeschlossen, habe also einen nicht zu \(A\) \NFolio{232}gehörigen Häufungspunkt \(x\). Für jeden Punkt \(a\) von \(A\) existiert nach dem Umgebungsaxiom (D) eine Umgebung \(U_a\) und eine zugehörige, von \(a\) abhängige Umgebung von \(x\), die keinen Punkt mit \(U_a\) gemein hat, so daß also \(x\) kein \(\alpha\)-Punkt von \(U_a\) ist. Nach \Go{de-K7-3}{§ 3}, (8) ist \(x\) auch für eine Summe endlich vieler \(U_a\) kein \(\alpha\)-Punkt; eine solche Summe kann also \(A\) nicht einschließen, da \(x\) Häufungspunkt von \(A\) sein sollte. Die Summe aller \(U_a\) aber schließt \(A\) ein. Das ist ein Widerspruch zu der über \(A\) gemachten Voraussetzung, also ist \(A\) abgeschlossen.

Wir übertragen jetzt zwei Hauptbegriffe der elementaren Analysis in die Theorie der Punktmengen, die Begriffe Limes und Konvergenz.

\emph{Der Punkt \(x\) heißt ein Limes der unendlichen Menge \(A\), wenn jede Umgebung \(U_x\) fast alle Punkte} (d. h. alle bis auf höchstens endlich viele) \emph{der Menge \(A\) enthält.}

Der Begriff Limes ist also eine Verschärfung des Begriffs Häufungspunkt; ist \(x\) ein Limes von \(A\), so ist er gewiß \(\beta\)-Punkt von \(A\). Er ist aber sogar der einzige \(\beta\)-Punkt von \(A\); denn ist \(y\neq x\) und wählt man nach dem Axiom (D) \(U_x\) und \(U_y\) fremd, so enthält \(U_x\) fast alle, \(U_y\) also nur endlich viele Punkte (eventuell keinen) von \(A\) und \(y\) ist kein Häufungspunkt von \(A\). Um so mehr ist \(x\) der einzige Limes von \(A\). Eine Menge \(A\) hat also entweder einen einzigen Limes \(x\) oder gar keinen; im ersten Fall nennt man sie \emph{konvergent} (sie konvergiert nach \(x\)) und schreibt
\[x=\lim A.\]
Dies zieht die Gleichung \(\{x\}=A_\beta\) nach sich; umgekehrt braucht eine Menge mit einem einzigen Häufungspunkt aber nicht konvergent zu sein (vgl. Satz IV), z. B. auf der geraden Linie die Menge der Punkte \(1,\penalty300 2,\penalty300 \frac{1}{2},\penalty300 3,\penalty300 \frac{1}{3},\penalty300 \ldots.\)

Nach der Definition ist \(x=\lim A\) auch Limes jeder unendlichen Teilmenge \(A'\) von \(A\), also Punkt von \(A_\beta'\) oder \(A_\alpha'\). Umgekehrt ist ein Punkt, der \(\alpha\)-Punkt (oder \(\beta\)-Punkt) jeder unendlichen Teilmenge \(A'\) der unendlichen Menge \(A\) ist, Limes von \(A\); denn gäbe es ein \(U_x\), das nicht fast alle Punkte von \(A\) einschließt, so wäre \(A'=A-\gD(A,U_x)\) unendlich und hätte \(x\) nicht zum \(\alpha\)-Punkt. Auch der Limesbegriff läßt sich also auf den Grundbegriff des \(\alpha\)-Punktes zurückführen (vgl. \Go{de-K7-3}{§ 3} am Ende).

Nach dem soeben Bemerkten ist eine konvergente Menge kompakt, denn jede unendliche Teilmenge hat einen Häufungspunkt. Umgekehrt ist eine kompakte Menge mit einem einzigen Häufungspunkt konvergent. Denn ist \(A\) kompakt und \(x\) ihr einziger Häufungspunkt, \(U_x\) eine Umgebung, so kann \(A'=\gD(A,E-U_x)\) nur endlich sein, denn andernfalls hätte \(A'\) einen Häufungspunkt \(y\), der von \(x\) \NFolio{233}verschieden sein muß, weil \(x\) nicht einmal \(\alpha\)-Punkt von \(A'\) ist. \(U_x\) enthält also fast alle Punkte von \(A\); \(x=\lim A\). Wir haben also die Identität \emph{konvergenter Mengen} und \emph{kompakter Mengen mit einem einzigen Häufungspunkt} oder den folgenden Satz \emph{bewiesen}:

IV. \emph{Eine konvergente Menge \(A\) ist kompakt und hat einen einzigen Häufungspunkt \(x=\lim A\). Eine kompakte Menge \(A\) mit einem einzigen Häufungspunkt \(x\) ist konvergent und es ist \(x=\lim A\).}

\UnitStart{K7-5}{2}{§ 5. Punkt- und Mengenfolgen}{0}
\SecTitle{§ 5. Punkt- und Mengenfolgen.}
Von einer abzählbaren Punktmenge zu unterscheiden ist eine \emph{Punktfolge}
\[\mathfrak{A}=(a_1,a_2,\ldots,a_n,\ldots),\]
d. h. ein Punktkomplex mit der Menge der natürlichen Zahlen als Argument. Zwei Punkte mit verschiedenen Indices brauchen nicht verschieden zu sein; die \emph{Menge} \(A\) der verschiedenen Punkte der Folge \(\mathfrak{A}\) ist endlich oder abzählbar.

Die bisher entwickelten Begriffe gestatten eine unmittelbare Übertragung von Mengen auf Folgen. Wir nennen \(x\) einen \(\alpha\)-Punkt von \(\mathfrak{A}\), wenn in jeder Umgebung \(U_x\) mindestens ein Punkt der Folge liegt; einen \(\beta\)-Punkt oder Häufungspunkt, wenn in jeder Umgebung \(U_x\) unendlich viele (d. h. zu unendlich vielen Indices gehörige) Punkte der Folge liegen.\Fn{Wenn wir Punktkomplexe mit beliebigem Argument in derselben Weise behandeln wollten, so wären auch \(\gamma\)-Punkte in Betracht zu ziehen, die es bei Folgen nicht gibt.} Die Mengen der \(\alpha\)- und \(\beta\)-Punkte seien \(\mathfrak{A}_\alpha\), \(\mathfrak{A}_\beta\); offenbar ist
\[\mathfrak{A}_\alpha=A_\alpha,\quad \mathfrak{A}_\beta\supseteqq A_\beta,\]
denn ein Häufungspunkt der Menge ist auch Häufungspunkt der Folge, aber nicht umgekehrt. Die aus lauter gleichen Punkten bestehende Folge \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\) hat den Punkt \(a\) zum Häufungspunkt; die zugehörige Menge \(\{a\}\) hat keinen.

\(x\) heißt ein Limes der Folge \(\mathfrak{A}\), wenn in jeder Umgebung \(U_x\) fast alle Punkte der Folge (alle Punkte einer Restfolge \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\)) liegen. Eine Folge hat höchstens einen einzigen Limes; wenn sie einen hat, so heißt sie konvergent und man schreibt wieder \(x=\lim\mathfrak{A}\), in diesem Falle auch \(x=\lim a_n\) oder, wenn ein Mißverständnis zu befürchten ist, genauer \(x=\lim_n a_n\). Die Folge \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\) konvergiert nach \(a\). Jede Teilfolge einer konvergenten Folge konvergiert nach demselben Limes. Ist die zu einer konvergenten Folge \(\mathfrak{A}\) gehörige \NFolio{234}Menge \(A\) unendlich, so ist \(A\) eine konvergente Menge und \(\lim A=\lim\mathfrak{A}\). Schreibt man umgekehrt eine konvergente abzählbare\Fn{Auf dem bisherigen Standpunkt folgt noch nicht, daß eine konvergente Menge stets abzählbar ist (vgl. \Go{de-K8-2}{Kap. VIII, § 2}, I).} Menge \(A\) in Gestalt einer Folge \(\mathfrak{A}\), indem man ihre Punkte umkehrbar eindeutig den natürlichen Zahlen zuordnet, so ist \(\mathfrak{A}\) eine konvergente Folge und \(\lim\mathfrak{A}=\lim A\). Eine Folge ohne Häufungspunkt heißt divergent und eine Folge ohne divergente Teilfolge kompakt. Kompakte Folgen mit einem einzigen Häufungspunkt sind konvergent und vice versa. Eine Menge ist dann und nur dann kompakt, wenn alle aus ihren Punkten gebildeten Folgen kompakt sind oder mindestens einen Häufungspunkt haben.

Um eine Anwendung der letzten Bemerkung zu geben, zeigen wir, daß in einem metrischen Raume \emph{mit \(A\) auch \(A_\alpha\) kompakt} ist. Wählen wir eine beliebige Folge von Punkten \(x_n\) aus \(A_\alpha\) und bestimmen zu jedem \(x_n\) einen Punkt \(a_n\) aus \(A\) mit einer Entfernung \(\overline{a_nx_n}<\frac{1}{n}\). Da \(A\) kompakt ist, hat die Folge der \(a_n\) mindestens einen Häufungspunkt \(x\); bei vorgegebenem positivem \(\varrho\) ist also für unendlich viele Indices \(\overline{xa_n}<\varrho\), \(\overline{xx_n}<\varrho+\frac{1}{n}\), also immer noch für unendlich viele \(\overline{xx_n}<2\varrho\), die Folge der \(x_n\) hat einen Häufungspunkt \(x\).

In einem metrischen Raume bedeutet die Relation \(x=\lim a_n\), daß für jede positive Zahl \(\varrho\) fast alle Entfernungen \(\overline{xa_n}\) kleiner als \(\varrho\) sind, oder also, daß im gewöhnlichen Sinne der Konvergenz von Zahlenfolgen
\[\lim\overline{xa_n}=0\]
ist. Ferner folgt für einen weiteren Punkt \(y\) aus dem Dreiecksaxiom
\[\begin{gathered}\overline{xy}-\overline{xa_n}\leqq\overline{ya_n}\leqq\overline{xy}+\overline{xa_n}:\\ \lim\overline{ya_n}=\overline{yx},\end{gathered}\]
und ebenso für zwei konvergente Folgen \(\lim a_n=x\), \(\lim b_n=y\)
\[\lim\overline{a_nb_n}=\overline{xy}.\]

Betrachten wir jetzt eine \emph{Mengenfolge} \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_n,\penalty300 \ldots\) und erinnern zunächst an die Begriffe in \Go{de-K1-9}{Kap. I, § 9}, wo nur die Angehörigkeit von Elementen zu Mengen in Betracht kam. Wir hatten dort als \emph{unteren Limes}
\[L=\Liminf A_n\tag{I}\]
die Menge der Punkte definiert, die \emph{fast allen} \(A_n\) angehören; als \emph{oberen Limes}
\[M=\Limsup A_n\tag{II}\] \NFolio{235}die Menge der Punkte, die \emph{unendlich vielen} \(A_n\) angehören. Auch die Darstellung dieser Mengen müssen wir hier noch einmal in etwas veränderter Gestalt wiederholen.

Es bedeute
\[\begin{aligned}P&=\{p_1,p_2,\ldots\}\text{ eine Menge von fast allen natürlichen Zahlen,}\\ Q&=\{q_1,q_2,\ldots\}\text{ eine Menge von unendlich vielen natürlichen Zahlen,}\end{aligned}\]
und wir setzen
\[\begin{gathered}S_P=\gS_n^P A_n,\quad D_P=\gD_n^P A_n,\\ S_Q=\gS_n^Q A_n,\quad D_Q=\gD_n^Q A_n.\end{gathered}\]
Dann folgt aus der Definition
\[L=\gS D_P,\quad M=\gS D_Q\tag{1}\]
(die Summe über alle \(P\) resp. \(Q\) erstreckt). Zwei weitere Formeln gewinnen wir durch Dualität, d. h. Übergang zu den Komplementen. \(L\) ist die Menge der Punkte, die nur endlich vielen Komplementen \(E-A_n\) angehören, also \(E-L\) die Menge derer, die unendlich vielen \(E-A_n\) angehören, oder
\[E-\Liminf A_n=\Limsup(E-A_n),\]
ebenso
\[E-\Limsup A_n=\Liminf(E-A_n).\]
Stellt man diese Mengen nach (1) dar und nimmt wieder die Komplemente, so folgt
\[L=\gD S_Q,\quad M=\gD S_P\tag{2}\]
(der Durchschnitt über alle \(Q\), resp. \(P\) erstreckt). Damals haben wir nur die erste Formel (1) und die zweite Formel (2) entwickelt, weil diese nur Summe und Durchschnitt abzählbar vieler Mengen zu bilden verlangen, wobei es überdies genügt, statt der sämtlichen \(P\) nur die Restfolgen \(n,\penalty300 n+1,\penalty300 n+2,\penalty300 \ldots\) in Betracht zu ziehen.

Auf unserem jetzigen topologischen Standpunkt ergibt sich nun ein weiter Spielraum für Definitionen neuer Mengen auf Grund der gegebenen Mengenfolge. So könnte man z. B. die Punkte betrachten, die \(\alpha\)-Punkte von fast allen Mengen sind; ihre Menge ist \(\Liminf A_{n\alpha}\) und nicht identisch mit der Menge der \(\alpha\)-Punkte von \(\Liminf A_n\), also mit \(L_\alpha\). Ähnliche Begriffsbildungen kann man mit \(\Limsup\) und mit \(\beta\)-Punkten, \(\gamma\)-Punkten, inneren Punkten usw. wiederholen. Unter allen diesen Mengen scheinen folgende vier von besonderer Bedeutung zu sein.

\NFolio{236}\(x\) sei ein Punkt, von dem jede Umgebung \(U_x\) mit fast allen Mengen \(A_n\) Punkte gemein hat. Die Menge dieser Punkte \(x\)
\[\bar{L}=\overline{\Lim}\inf A_n\tag{III}\]
heiße der \emph{untere abgeschlossene Limes} der Mengenfolge.

\(x\) sei ein Punkt, von dem jede Umgebung \(U_x\) mit unendlich vielen Mengen \(A_n\) Punkte gemein hat. Die Menge dieser Punkte \(x\)
\[\bar{M}=\overline{\Lim}\sup A_n\tag{IV}\]
heiße der \emph{obere abgeschlossene Limes} der Mengenfolge.

\(x\) sei ein Punkt, von dem eine Umgebung \(U_x\) existiert, die fast allen Mengen \(A_n\) angehört. Die Menge dieser Punkte \(x\)
\[\underline{L}=\underline{\Lim}\inf A_n\tag{V}\]
heiße das \emph{untere Limesgebiet} der Mengenfolge.

\(x\) sei ein Punkt, von dem eine Umgebung \(U_x\) existiert, die unendlich vielen Mengen \(A_n\) angehört. Die Menge dieser Punkte \(x\)
\[\underline{M}=\underline{\Lim}\sup A_n\tag{VI}\]
heiße das \emph{obere Limesgebiet} der Mengenfolge.

Daß die Mengen (III) und (IV) in der Tat abgeschlossen, die Mengen (V) und (VI) Gebiete sind, geht sowohl aus einer einfachen Überlegung wie aus der nachher folgenden Darstellung hervor.

Wir haben hier also im ganzen sechs Limesbildungen. Aus den Definitionen ergibt sich unmittelbar, daß
\[L\subseteqq M,\quad \bar{L}\subseteqq\bar{M},\quad \underline{L}\subseteqq\underline{M}.\]
Im Falle der Gleichheit zwischen dem betreffenden unteren und oberen Limes bezeichnen wir diese Menge als Limes schlechthin, also
\[\begin{gathered}L=M=\Lim A_n,\\ \bar{L}=\bar{M}=\overline{\Lim}A_n,\\ \underline{L}=\underline{M}=\underline{\Lim}A_n\end{gathered}\]
resp. als Limes, abgeschlossenen Limes und Limesgebiet der Mengenfolge.

Ferner ist, ebenfalls in unmittelbarer Folge der Definition,
\[\underline{L}\subseteqq L\subseteqq\bar{L},\quad \underline{M}\subseteqq M\subseteqq\bar{M};\]
das Limesgebiet ist in beiden Fällen die kleinste, der abgeschlossene Limes die größte Menge und zwischen beiden liegt der Limes. Mit Rücksicht darauf, daß die unterstrichenen Mengen Gebiete, die überstrichenen abgeschlossen sind, folgt genauer
\[\begin{gathered}\underline{L}\subseteqq L_i\subseteqq L\subseteqq L_\alpha\subseteqq\bar{L},\\ \underline{M}\subseteqq M_i\subseteqq M\subseteqq M_\alpha\subseteqq\bar{M},\end{gathered}\]
ohne daß etwa \(\underline{L}=L_i\) usw. zu sein brauchte.

\NFolio{237}Eine Änderung, Weglassung oder Hinzufügung endlich vieler Mengen ist auf die Limesmengen ohne Einfluß. Betrachten wir von der Mengenfolge eine Teilfolge \(A_{n_1},A_{n_2},\ldots\) und bezeichnen deren sechs Limites durch Anhängung des Index 1, so folgt unmittelbar
\[\begin{gathered}L\subseteqq L_1\subseteqq M_1\subseteqq M,\\ \bar{L}\subseteqq\overline{L_1}\subseteqq\overline{M_1}\subseteqq\bar{M},\\ \underline{L}\subseteqq\underline{L}_1\subseteqq\underline{M}_1\subseteqq\underline{M},\end{gathered}\]
woraus hervorgeht, daß die Existenz von \(\Lim\), \(\overline{\Lim}\) oder \(\underline{\Lim}\) für die ganze Folge die Existenz desselben Limes für die Teilfolge nach sich zieht.

Die Darstellung der vier neu hinzugekommenen Limites beginnen wir mit den Limesgebieten. Ein Punkt \(x\) der Menge \(\underline{L}\) ist offenbar innerer Punkt eines der Durchschnitte \(D_P\) aus fast allen \(A_n\)\Fn{Dazu genügt nicht etwa, daß er innerer Punkt fast aller \(A_n\) sei.}, also Punkt von \(D_{Pi}\), und umgekehrt; ebenso ist \(\underline{M}\) die Menge der inneren Punkte der Durchschnitte \(D_Q\) aus unendlich vielen \(A_n\). Demnach ist
\[\underline{L}=\gS D_{Pi},\quad \underline{M}=\gS D_{Qi}.\tag{3}\]
Die beiden andern Mengen gewinnen wir wieder durch Komplementbildung. Ist \(x\) ein Punkt von \(\bar{L}\), so gehört jede Umgebung \(U_x\) nur endlich vielen Komplementen \(E-A_n\) an; ein Punkt \(y\) von \(E-\bar{L}\) hat also eine Umgebung \(U_y\), die unendlich vielen \(E-A_n\) angehört, d. h. \(E-\bar{L}\) ist das obere Limesgebiet der Mengen \(E-A_n\). Für einen Punkt \(x\) von \(\bar{M}\) hat jede Umgebung \(U_x\) Punkte mit unendlich vielen \(A_n\) gemein; für einen Punkt \(y\) von \(E-\bar{M}\) gibt es also eine Umgebung \(U_y\), die nur mit endlich vielen \(A_n\) Punkte gemein hat, also fast allen \(E-A_n\) angehört: \(E-\bar{M}\) ist das untere Limesgebiet der Mengen \(E-A_n\). Also ist
\[\begin{gathered}E-\overline{\Lim}\inf A_n=\underline{\Lim}\sup(E-A_n),\\ E-\overline{\Lim}\sup A_n=\underline{\Lim}\inf(E-A_n).\end{gathered}\]
Stellen wir die Mengen rechterhand nach (3) dar und nehmen die Komplemente (wobei nach \Go{de-K7-3}{§ 3}, außer den sonstigen Vertauschungen, die Menge der inneren Punkte durch die Menge der \(\alpha\)-Punkte zu ersetzen ist), so ergibt sich
\[\bar{L}=\gD S_{Q\alpha},\quad \bar{M}=\gD S_{P\alpha}.\tag{4}\]
Aus diesen Darstellungen folgt ein Teil des bereits Gesagten noch einmal, z. B. daß die Mengen (3) als Summen von Gebieten wieder Gebiete, die Mengen (4) als Durchschnitte abgeschlossener Mengen \NFolio{238}wieder abgeschlossen sind usw. Die nach \(P\) zu erstreckenden Summen und Durchschnitte (bei denen man sich wieder auf Restfolgen beschränken kann) umfassen nur abzählbar viele Mengen, die nach \(Q\) hingegen unabzählbar viele; die Mengen \(\underline{L}\) und \(\bar{M}\) sind also in dieser Hinsicht einfacher als die beiden andern.

Ebenfalls aus den Formeln (3), (4) oder direkt aus der Definition folgt, daß die Mengen \(A_n\) bei der Bildung der Limesgebiete durch die größten darin enthaltenen Gebiete \(A_{ni}\), bei der Bildung der abgeschlossenen Limites durch die kleinsten sie enthaltenden abgeschlossenen Mengen \(A_{n\alpha}\) ersetzt werden dürfen. Denn für
\[D=\gD(A_1,A_2,\ldots),\quad \Delta=\gD(A_{1i},A_{2i},\ldots)\]
ist \(D_i\subseteqq\Delta\subseteqq D\), folglich \(D_i=\Delta_i\), und in (3) bleiben also \(D_{Pi}\), \(D_{Qi}\) bei Ersetzung der \(A_n\) durch die \(A_{ni}\) unverändert; ferner für
\[S=\gS(A_1,A_2,\ldots),\quad \Sigma=\gS(A_{1\alpha},A_{2\alpha},\ldots)\]
ist \(S_\alpha\supseteqq\Sigma\supseteqq S\) und \(S_\alpha=\Sigma_\alpha\), woraus das Entsprechende für (4) folgt. Bei der Bildung der Limesgebiete kann jede Menge \(A_n\) durch eine Menge mit denselben inneren Punkten, bei der Bildung der abgeschlossenen Limites durch eine Menge mit denselben \(\alpha\)-Punkten ersetzt werden.

\emph{Beispiele}.

(\(\alpha\)) Für die Folge \(A,\penalty300 B,\penalty300 A,\penalty300 B,\penalty300 \ldots\) ist stets \(S_P=\gS(A,B)\), \(D_P=\gD(A,B)\), während \(S_Q=\gS(A,B)\) oder \(A\) oder \(B\) und \(D_Q=\gD(A,B)\) oder \(A\) oder \(B\) sein kann. Nach (1) ist
\[L=\gD(A,B),\quad M=\gS\left(\gD(A,B),A,B\right)=\gS(A,B)\]
und nach (2)
\[L=\gD\left(\gS(A,B),A,B\right)=\gD(A,B),\quad M=\gS(A,B);\]
nach (3)
\[\begin{aligned}\underline{L}&=\gD(A,B)_i=\gD(A_i,B_i),\\ \underline{M}&=\gS\left(\gD(A,B)_i,A_i,B_i\right)=\gS(A_i,B_i)\end{aligned}\]
und nach (4)
\[\begin{aligned}\bar{L}&=\gD\left(\gS(A,B)_\alpha,A_\alpha,B_\alpha\right)=\gD(A_\alpha,B_\alpha),\\ \bar{M}&=\gS(A,B)_\alpha=\gS(A_\alpha,B_\alpha).\end{aligned}\]
Also
\[\begin{gathered}L=\gD(A,B),\quad M=\gS(A,B),\\ \underline{L}=\gD(A_i,B_i),\quad \underline{M}=\gS(A_i,B_i),\\ \bar{L}=\gD(A_\alpha,B_\alpha),\quad \bar{M}=\gS(A_\alpha,B_\alpha).\end{gathered}\]
Hier ist zwar \(\underline{L}=L_i\), \(\bar{M}=M_\alpha\), aber im allgemeinen nur \(\underline{M}\subseteqq M_i\), \(\bar{L}\supseteqq L_\alpha\).

Für \(A=B\), wenn also alle Mengen identisch sind, ist
\[L=M=A,\quad \underline{L}=\underline{M}=A_i,\quad \bar{L}=\bar{M}=A_\alpha.\] \NFolio{239}Wir haben hier die Darstellung nach den Formeln (1)--(4) ausführlich gegeben; bei den folgenden Beispielen überlassen wir sie, oder die Herleitung der Limesmengen aus der Definition, dem Leser.

(\(\beta\)) Die \(A_n\) mögen eine absteigende Folge bilden: \(A_1\supseteqq A_2\supseteqq\cdots\)
\[\begin{aligned}&L=M=\gD(A_1,A_2,\ldots)=D,\\ &\underline{L}=\underline{M}=D_i,\\ &\bar{L}=\bar{M}=\gD(A_{1\alpha},A_{2\alpha},\ldots)\supseteqq D_\alpha.\end{aligned}\]

(\(\gamma\)) Die \(A_n\) bilden eine aufsteigende Folge: \(A_1\subseteqq A_2\subseteqq\cdots\)
\[\begin{aligned}&L=M=\gS(A_1,A_2,\ldots)=S,\\ &\underline{L}=\underline{M}=\gS(A_{1i},A_{2i},\ldots)\subseteqq S_i,\\ &\bar{L}=\bar{M}=S_\alpha.\end{aligned}\]

(\(\delta\)) Wenn die \(A_n\) paarweise fremd sind, ist jedenfalls
\[L=M=\underline{L}=\underline{M}=0.\]

(\(\varepsilon\)) \(A=\{a_1,a_2,\ldots\}\) sei eine abzählbare Menge und \(A_n=\{a_n\}\) bestehe aus dem einen Punkt \(a_n\). Dann ist \(\bar{M}=A_\beta\), hingegen \(\bar{L}=\lim A\) oder \(=0\), je nachdem die Menge \(A\) konvergent ist oder nicht. Der abgeschlossene Limes \(\bar{L}=\bar{M}\) existiert dann und nur dann, wenn die Menge \(A\) konvergent oder divergent ist.

Setzt man dagegen \(A_n=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\}\), so ist \(\bar{L}=\bar{M}=A_\alpha\). Jede abgeschlossene Menge, in der eine abzählbare Menge dicht ist (\Go{de-K7-8}{§ 8}), kann also als abgeschlossener Limes endlicher Mengen dargestellt werden.

Setzt man drittens \(A_n=\{a_n,a_{n+1},\ldots\}\), so ist \(\bar{L}=\bar{M}=A_\beta\).

Diesen Beispielen allgemeiner Art fügen wir noch einige spezielle hinzu.

(\(\zeta\)) In der euklidischen Ebene sei \(A_n\) die Gerade \(x=\frac{1}{n}\); dann ist \(\bar{L}=\bar{M}\) die Ordinatenachse \(x=0\). Für die Folge der Geraden \(x=1,\penalty300 2,\penalty300 \frac{1}{2},\penalty300 3,\penalty300 \frac{1}{3},\penalty300 \ldots\) ist \(\bar{L}=0\), \(\bar{M}\) die Ordinatenachse.

(\(\eta\)) \(A_n\) sei die gebrochene Linie \(ac_nb\), die die Punkte mit den rechtwinkligen Koordinaten \((-1,0)\) \((0,n)\) \((1,0)\) verbindet. \(\bar{L}=\bar{M}\) besteht aus den beiden Halbgeraden \(x=\pm1\), \(y\geqq0\).

\Figs{\HF{4}}
\UnitStart{K7-6}{2}{§ 6. Relativbegriffe}{0}
\NFolio{240}\SecTitle{§ 6. Relativbegriffe.}
Die Menge \(A\) heiße \emph{in} \(M\) \emph{abgeschlossen} (relativ abgeschlossen), wenn
\[A=\gD(M,F)\tag{1}\]
\emph{der Durchschnitt von \(M\) mit einer abgeschlossenen Menge \(F\)} ist. Dazu ist die Bedingung
\[A=\gD(M,A_\alpha)\tag{2}\]
notwendig und hinreichend. Denn aus (1) folgt
\[\begin{gathered}A\subseteqq F,\quad A_\alpha\subseteqq F_\alpha=F,\\ A=\gD(A,A_\alpha)=\gD(M,F,A_\alpha)=\gD(M,A_\alpha),\end{gathered}\]
und aus (2) folgt, daß \(A\) der Durchschnitt von \(M\) mit einer abgeschlossenen Menge \(A_\alpha\) ist.

Die Bedingung (2) ist mit
\[A\supseteqq\gD(M,A_\beta)\]
gleichwertig, wenn wir \(A\) als Teilmenge von \(M\) voraussetzen, und besagt: die Teilmenge \(A\) von \(M\) ist in \(M\) abgeschlossen dann und nur dann, wenn \(A\) alle seine zu \(M\) gehörigen Häufungspunkte enthält, oder wenn \(M-A\) keinen Häufungspunkt von \(A\) enthält.

Folgende Sätze sind unmittelbar evident:

\emph{Die Summe endlich vieler und der Durchschnitt beliebig vieler in \(M\) abgeschlossener Mengen ist wieder in \(M\) abgeschlossen.}

Jede Menge ist in sich selbst abgeschlossen. Ist \(A\) in \(B\), \(B\) in \(C\) abgeschlossen, so auch \(A\) in \(C\). Ist \(A\subseteqq B\subseteqq C\) und \(A\) in \(C\) abgeschlossen, so auch \(A\) in \(B\). Ist \(A\) in \(B\) abgeschlossen und \(B\) (absolut, d. h. in \(E\)) abgeschlossen, so ist auch \(A\) abgeschlossen. Ist \(A\subseteqq B\) und \(A\) abgeschlossen, so ist auch \(A\) in \(B\) abgeschlossen.

\emph{Der Kern jeder beliebigen Menge \(M\) ist in \(M\) abgeschlossen.}

Denn ist \(M=M_k+M_s\), \(M_k\) der Kern oder die größte insichdichte Teilmenge von \(M\), so kann \(M-M_k=M_s\) keinen Häufungspunkt \(h\) von \(M_k\) enthalten, da sonst \(M_k+\{h\}\) insichdicht und \(\supset M_k\) wäre.

Der Kern einer abgeschlossenen Menge ist demnach selbst abgeschlossen und gleichzeitig insichdicht, also:

\emph{Der Kern jeder abgeschlossenen Menge ist perfekt.}

Die Menge \(B\) heiße ein \emph{Relativgebiet} von \(M\), wenn
\[B=\gD(M,G)\tag{3}\]
\emph{der Durchschnitt von \(M\) mit einem Gebiet} \(G\) ist. Dann ist \(F=E-G\) abgeschlossen, \(A=M-B=\gD(M,F)\) in \(M\) abgeschlossen und vice versa, d. h. Relativgebiete von \(M\) und in \(M\) abgeschlossene \NFolio{241}Mengen sind Komplemente voneinander (in \(M\)). Über Relativgebiete gelten entsprechende Sätze wie über relativ abgeschlossene Mengen, z. B.:

\emph{Der Durchschnitt endlich vieler und die Summe beliebig vieler Relativgebiete von \(M\) ist wieder ein Relativgebiet von \(M\).}

Für das Relativgebiet (3) gelten außer den allgemeinen Formeln \Go{de-K7-3}{§ 3}, (7) für Durchschnitte noch die folgenden:
\[B_\alpha\supseteqq\gD(M_\alpha,G),\quad B_\beta\supseteqq\gD(M_\beta,G),\quad B_\gamma\supseteqq\gD(M_\gamma,G).\tag{4}\]
Denn ist \(A=\gD(M,F)\) das Komplement von \(B\) in \(M\), wobei also
\[M=A+B,\quad E=F+G,\]
\(G\) ein Gebiet und \(F\) abgeschlossen ist, so ist wegen \(F=F_\alpha\supseteqq F_\beta\supseteqq F_\gamma\)
\[A_\alpha\subseteqq\gD(M_\alpha,F_\alpha)=\gD(M_\alpha,F)\]
und analog:
\[A_\alpha\subseteqq\gD(M_\alpha,F),\quad A_\beta\subseteqq\gD(M_\beta,F),\quad A_\gamma\subseteqq\gD(M_\gamma,F).\]
Daraus folgen die Formeln (4) nach einer schon mehrfach angewandten Schlußweise, nämlich: ein Punkt von \(\gD(M_\alpha,G)\) ist Punkt von \(M_\alpha=\gS(A_\alpha,B_\alpha)\), aber nicht Punkt von \(A_\alpha\), da er sonst Punkt von \(\gD(M_\alpha,F)\) wäre, folglich ist er Punkt von \(B_\alpha\), womit die erste Formel (4) bewiesen ist.

\emph{Ein Relativgebiet von einer insichdichten Menge ist wieder insichdicht.}\Fn{Im euklidischen Raume sind Gebiete insichdicht; indessen braucht der Durchschnitt zweier insichdichter Mengen im allgemeinen keine insichdichte Menge zu sein.} Denn aus \(M_\beta\supseteqq M\) folgt nach (4) \(B_\beta\supseteqq B\).

Die Begriffe des Relativgebiets und der relativ abgeschlossenen Menge sind noch einer etwas systematischeren Auffassung fähig, indem wir eine ganze \emph{Relativtheorie} entwickeln, die sich, statt auf die Menge \(E\), auf eine Teilmenge von ihr als zugrunde liegenden Raum bezieht.

Sobald eine Menge \(E\) mit einem System von Teilmengen (Umgebungen) \(U_x\) vorliegt, das den vier Umgebungsaxiomen genügt, so sind für eine beliebige Menge \(A\subseteqq E\) die entsprechenden Mengen \(A_\alpha\), \(A_i\) usw. definiert. Ist \(A\) außerdem Teilmenge einer anderen Menge \(M\), für deren Punkte \(y\) ein System von Umgebungen \(V_y\) mit den gleichen Axiomen gegeben ist, so erhalten wir ein neues System von Mengen \(A_{(\alpha)}\), \(A_{(i)}\) usw. und eine neue, mit der ersten durchaus gleichlautende Theorie, in der alle Sätze der ursprünglichen formal richtig bleiben, aber eine ganz andere Bedeutung erlangen können. Z. B. ist nach wie vor die Summe von Gebieten wieder ein Gebiet, aber eine Menge kann im ersten System ein Gebiet sein und im \NFolio{242}zweiten nicht, wenn nämlich \(A=A_i\neq A_{(i)}\). Solche Überlegungen machen sich z. B. notwendig, wenn wir eine ebene Punktmenge gleichzeitig als räumliche auffassen wollen.

Der wichtigste Fall ist, daß, bei gegebener Menge \(E\) und bestimmten Umgebungen \(U_x\), \(M\) eine \emph{Teilmenge} von \(E\) ist und die neuen Umgebungen als die \emph{entsprechenden Teilmengen} der alten definiert werden; wir ordnen also jedem Punkte \(y\) von \(M\) die Umgebungen
\[V_y=\gD(U_y,M)\tag{5}\]
zu, die evidentermaßen die vier Umgebungsaxiome erfüllen. Ist z. B. \(E\) ein metrischer Raum, so ist \(V_y\) die Umgebung mit gleichem Radius \(\varrho\) wie \(U_y\), nämlich die Menge der Punkte von \(M\), deren Entfernung von \(y\) kleiner als \(\varrho\) ist.

Nachdem hiermit die Umgebungen fixiert sind, hängt alles weitere nur von der Menge \(M\) ab, und jeder solchen (nichtverschwindenden) Menge \(M\) entspricht eine \emph{Relativtheorie}, in der \(M\) statt \(E\) die Rolle des umfassenden Raumes übernommen hat. Ist \(A\) Teilmenge von \(M\), so nennen wir also einen Punkt \(y\) von \(M\) einen relativen \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkt von \(A\), wenn jede Relativumgebung \(V_y\) mindestens einen resp. unendlich viele resp. unabzählbar viele Punkte von \(A\) enthält, oder wenn immer
\[\gD(V_y,A)=\gD(U_y,M,A)=\gD(U_y,A)\]
von Null verschieden resp. unendlich resp. unabzählbar ist. Das besagt, daß \(y\) ein (zu \(M\) gehöriger) absoluter \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkt von \(A\) ist, und für die Mengen dieser Punkte ergibt sich also einfach
\[A_{(\alpha)}=\gD(A_\alpha,M),\quad A_{(\beta)}=\gD(A_\beta,M),\quad A_{(\gamma)}=\gD(A_\gamma,M).\tag{6}\]
Nennen wir demgemäß \(A\) relativ abgeschlossen oder in \(M\) abgeschlossen, wenn \(A=A_{(\alpha)}\), so stimmt dies mit unserer anfänglichen Definition überein.

Die Menge der zu \(A\) gehörigen relativen Häufungspunkte von \(A\) ist
\[A_{(h)}=\gD(A,A_{(\beta)})=\gD(A,M,A_\beta)=\gD(A,A_\beta)=A_h,\]
also von \(M\) unabhängig und gleich der Menge der zu \(A\) gehörigen absoluten Häufungspunkte von \(A\); man kann auch sagen, daß \(A_h\) die relative Ableitung von \(A\) bezogen auf \(A\) selbst ist. Ebenfalls von dem umfassenden Raume \(M\) unabhängig ist demgemäß die Definition insichdichter Mengen (\(A=A_h\)), folglich auch der Kern \(A_k\) und die Mengen \(A_j\) und \(A_s\).

Der Punkt \(y\) von \(M\) heißt ein relativ innerer Punkt von \(A\), wenn eine Umgebung \(V_y\subseteqq A\) existiert. Die Menge \(A_{(i)}\) der relativ \NFolio{243}inneren Punkte ergibt sich durch die ins Relative übertragene Komplementbildung folgendermaßen. Setzen wir
\[M=A+B,\quad E=A'+B,\]
also
\[A'=A+(E-M),\]
so ist
\[A_{(i)}=M-B_{(\alpha)}=\gD(E-B_\alpha,M)=\gD(A_i',M).\tag{7}\]
Wegen \(A'\supseteqq A\) ist \(A_{(i)}\supseteqq\gD(A_i,M)\), \(A_{(i)}\) also im allgemeinen nicht die Menge der zu \(M\) gehörigen absolut inneren Punkte von \(A\), sondern größer als diese; auch absolute Randpunkte können zu relativ inneren Punkten werden.

Nennen wir \(A\) ein Relativgebiet von \(M\), wenn \(A=A_{(i)}\), also das Komplement \(B=B_{(\alpha)}\) in \(M\) abgeschlossen ist, so stimmt dies mit der zuvor gegebenen Erklärung überein.

Die Übertragung der weiteren Begriffe ins Relative überlassen wir dem Leser. Z. B. wird man \(A\) \emph{in} \(M\) \emph{kompakt} nennen, wenn jede unendliche Teilmenge von \(A\) einen Häufungspunkt in \(M\) hat (also kompakt schlechthin \(=\) kompakt in \(E\)); eine in \(M\) abgeschlossene und in \(M\) kompakte Menge ist \emph{in sich selbst} kompakt (über das Umgekehrte vgl. \Go{de-K8-2}{Kap. VIII, § 2}).

Ist speziell \(M=E_m\) ein euklidischer Raum von \(m\) Dimensionen, der in einem euklidischen Raum \(E=E_n\) von \(n\) Dimensionen (\(n>m\)) enthalten ist, und legt man die gewöhnliche Definition von \(U_x\) (Inneres einer \(n\)-dimensionalen Kugel vom Radius \(\varrho\)) zugrunde, so erhält auch \(V_y\) nach (5) die gewöhnliche Bedeutung (Inneres einer \(m\)-dimensionalen Kugel vom Radius \(\varrho\)). Die (absolute) Theorie der Punktmengen in \(E_m\) wird dann, wenn wir diese Punktmengen jetzt als Punktmengen in \(E_n\) betrachten, zur Relativtheorie bezüglich \(E_m\); was wir auf dem \(m\)-dimensionalen Standpunkt eine abgeschlossene Menge oder ein Gebiet nennen, ist auf dem \(n\)-dimensionalen eine in \(E_m\) abgeschlossene Menge oder ein Relativgebiet von \(E_m\). Als Besonderheit kommt hier noch hinzu, daß \(E_m\) (in \(E_n\)) abgeschlossen ist, also für \(A\subseteqq E_m\) auch \(A_\alpha\subseteqq E_m\), und daher nach (6)
\[A_{(\alpha)}=A_\alpha,\quad A_{(\beta)}=A_\beta,\quad A_{(\gamma)}=A_\gamma.\]

Diese Mengen hängen also im gegenwärtigen Falle von dem Raume, in dem wir \(A\) betrachten, nicht ab; eine in \(E_m\) abgeschlossene Menge ist auch absolut (in \(E_n\)) abgeschlossen. Nicht so steht es mit \(A_{(i)}\), dessen Verschiedenheit von \(A_i=0\) im allgemeinen bestehen bleibt und sich durch die Formel (7) erklärt, und mit der Definition des Gebietes, die also vom umgebenden Raume abhängt; eine von 0 verschiedene Teilmenge \(A\) von \(E_m\) ist in \(E_n\) niemals ein Gebiet, kann aber eins in \(E_m\) sein (wenn \(E_m-A\) abgeschlossen ist; \(E_n-A\) ist nicht abgeschlossen).

\UnitStart{K7-7}{2}{§ 7. Zusammenhang}{0}
\NFolio{244}\SecTitle{§ 7. Zusammenhang.}
Wir definieren\Fn{Für den Zusammenhang sind verschiedene Definitionen üblich; die im Text gegebene deckt sich mit keiner von ihnen, scheint uns aber die natürlichste und allgemeinste zu sein.}:

\emph{Eine von Null verschiedene Menge \(A\) heißt zusammenhängend, wenn sie sich nicht in zwei fremde, von Null verschiedene, in \(A\) abgeschlossene Teilmengen spalten läßt.}

Um also den Zusammenhang einer Menge \(A\) zu beweisen, hat man zu zeigen, daß bei jeder Zerlegung \(A=A_1+A_2\), wo \(A_1\) und \(A_2\) in \(A\) abgeschlossen sind, die eine dieser Teilmengen verschwinden muß.

Da \(A_1\) als Komplement von \(A_2\) ein Relativgebiet ist, ebenso \(A_2\) als Komplement von \(A_1\), so kann man auch sagen: eine Menge heißt zusammenhängend, wenn sie sich nicht in zwei (fremde, von Null verschiedene) \emph{Relativgebiete} spalten läßt.

Insbesondere ist eine abgeschlossene Menge zusammenhängend, wenn sie sich nicht in zwei abgeschlossene Mengen, ein Gebiet, wenn es sich nicht in zwei Gebiete spalten läßt.

Eine Menge, die nur einen Punkt enthält, sehen wir im Einklang mit der Definition als zusammenhängend an.

Wir leiten einige einfache Sätze ab, die teilweise nur hinreichende, nicht notwendige Bedingungen des Zusammenhangs aussprechen. Dabei wird mehrmals von der Bemerkung Gebrauch gemacht, daß eine Zerlegung
\[A=\gD(A,F_1)+\gD(A,F_2)=A_1+A_2\]
in zwei relativ abgeschlossene Mengen auch für jede Teilmenge \(B\) von \(A\) eine entsprechende Zerlegung
\[\begin{aligned}B&=\gD(B,A_1)+\gD(B,A_2)\\ &=\gD(B,F_1)+\gD(B,F_2)=B_1+B_2\end{aligned}\]
in zwei relativ abgeschlossene Mengen hervorruft.

I. \emph{Wenn je zwei Punkte von \(A\) einer zusammenhängenden Teilmenge von \(A\) angehören, so ist \(A\) selbst zusammenhängend.}

Angenommen, \(A\) sei nicht zusammenhängend, also \(A=A_1+A_2\) eine Zerlegung in zwei nichtverschwindende, relativ abgeschlossene Summanden. Sind dann \(x_1\), \(x_2\) zwei beliebige Punkte von \(A_1\), \(A_2\), so gehören sie einer zusammenhängenden Teilmenge \(B\) von \(A\) an; andererseits entspricht jener Zerlegung von \(A\) eine Zerlegung \(B=B_1+B_2\), wo \(B_1\) und \(B_2\) in \(B\) abgeschlossen und von Null verschieden sind (weil sie die Punkte \(x_1\), \(x_2\) enthalten). Dies widerspricht \NFolio{245}aber dem Zusammenhange von \(B\); also ist die Annahme, \(A\) sei unzusammenhängend, zu verwerfen.

\KlA
Wir werden später sehen, daß z. B. eine geradlinige Strecke zusammenhängend ist; danach ist jede \emph{konvexe} Menge \(A\), d. h. eine solche, in der je zwei Punkte durch eine zu \(A\) gehörige Strecke verbunden werden können, zusammenhängend, z. B. die ganze Ebene, das Innere eines Kreises u. dgl.

\KlE
II. \emph{Die Summe zweier zusammenhängender Mengen, die mindestens einen Punkt gemeinsam haben, ist selbst zusammenhängend.}

Wir können die Mengen in der Form \(A+D\), \(B+D\) annehmen, wo \(D\) ihr von Null verschiedener Durchschnitt und \(A\), \(B\), \(D\) paarweise fremd sind; ihre Summe ist dann
\[S=A+B+D.\]
Sei \(S=S_1+S_2\) eine Zerlegung in zwei relativ abgeschlossene Mengen, und \(A=A_1+A_2\), \(B=B_1+B_2\), \(D=D_1+D_2\) die entsprechenden Zerlegungen. Dann sind \(A_1+D_1\) und \(A_2+D_2\) in \(A+D\) abgeschlossen, und weil \(A+D=(A_1+D_1)+(A_2+D_2)\) zusammenhängend vorausgesetzt war, so muß einer dieser Summanden Null sein, etwa \(A_1+D_1=0\), also \(A_1=D_1=0\). Wegen \(D\supset0\) ist dann \(D_2\supset0\), und da ebenso eine der Mengen \(B_1+D_1\), \(B_2+D_2\) verschwinden muß, so muß \(B_1+D_1=0\), \(B_1=D_1=0\) sein. Damit folgt \(S_1=0\), die Zerlegung von \(S\) in zwei relativ abgeschlossene Mengen bedingt also das Verschwinden der einen: \(S\) ist zusammenhängend.

III. \emph{Die Summe beliebig vieler zusammenhängender Mengen, die paarweise mindestens einen Punkt gemein haben, ist wieder zusammenhängend.}

Es sei \(S=\gS(A,\penalty300 B,\penalty300 C,\penalty300 \ldots)\). Zwei Punkte von \(S\) gehören entweder einem Summanden \(A\) an, der eine zusammenhängende Menge ist, oder sie gehören zwei Summanden \(A\), \(B\) an, deren Summe \(\gS(A,B)\) nach II ebenfalls eine zusammenhängende Menge ist. In jedem Falle gehören sie also einer zusammenhängenden Teilmenge von \(S\) an, und nach I ist \(S\) selbst zusammenhängend.

Ist insbesondere \(D=\gD(A,\penalty300 B,\penalty300 C,\penalty300 \ldots)\), der Durchschnitt \emph{aller} der zusammenhängenden Mengen \(A,\penalty300 B,\penalty300 C,\penalty300 \ldots\), von Null verschieden, so ist \(S\) zusammenhängend.

Sei \(A\) eine beliebige von 0 verschiedene Menge. Unter einer \emph{Komponente} von \(A\) verstehen wir eine \emph{größte zusammenhängende Teilmenge} von \(A\), d. h. eine solche, die in keiner anderen enthalten ist. Die Existenz solcher ist auf Grund von III leicht zu folgern. Ist nämlich \(p\) ein Punkt von \(A\), so gibt es jedenfalls zusammenhängende Teilmengen, die \(p\) enthalten (wenn \NFolio{246}keine andere, so wenigstens die Menge \(\{p\}\), die aus \(p\) allein besteht). Die Summe aller zusammenhängenden Teilmengen, die \(p\) enthalten, sei \(P=A(p)\); dann ist \(P\) eine Komponente, denn nach III ist \(P\) selbst zusammenhängend, und jede zusammenhängende Menge \(\supseteqq P\) enthält \(p\), ist also ein Summand der Summe \(P\) und \(\subseteqq P\), folglich \(=P\).

Wenn zwei Komponenten \(P\), \(Q\) einen Punkt gemein haben, so sind sie identisch. Denn nach II ist dann auch die Summe \(\gS(P,Q)\) zusammenhängend und \(\supseteqq P\); sie kann nicht \(\supset P\) sein, weil \(P\) sonst keine größte zusammenhängende Menge wäre, und demnach ist \(\gS(P,Q)=P=Q\). Ein Punkt von \(A\) kann also höchstens einer Komponente angehören, nach dem vorhin Gesagten gehört er aber auch wirklich einer an. Danach zerfällt \(A\) in Komponenten derart, daß, wenn man aus jeder Komponente einen Punkt \(p\) auswählt und diese Punkte die Teilmenge \(B=\{p,q,\ldots\}\) von \(A\) bilden,
\[A=\sum_p^B A(p)=A(p)+A(q)+\cdots=P+Q+\cdots\]
ist. Die Mächtigkeit der Menge \(B\) heiße die \emph{Komponentenzahl} von \(A\); sie ist für eine zusammenhängende Menge 1, für eine unzusammenhängende Menge \(>1\), wobei sie endlich oder ein Alef sein kann. Man beachte wohl, daß die Komponenten auch aus einzelnen Punkten bestehen können; sogar wissen wir bis jetzt nicht, ob es zusammenhängende Mengen mit mehr als einem Punkt wirklich gibt.

IV. \emph{Ist \(A\) zusammenhängend, so ist auch die Menge \(A_\alpha\) und jede Menge zwischen \(A\) und \(A_\alpha\) zusammenhängend.}

Mit andern Worten: aus einer zusammenhängenden Menge entsteht durch Hinzufügung beliebig vieler Häufungspunkte wieder eine zusammenhängende Menge.

Sei \(A\subseteqq B\subseteqq A_\alpha\) und \(B=A+H\), so daß \(H\) aus Häufungspunkten von \(A\) besteht, die nicht zu \(A\) gehören. Einer Zerlegung \(B=B_1+B_2\) in zwei relativ abgeschlossene Mengen entsprechen die Zerlegungen \(A=A_1+A_2\), \(H=H_1+H_2\). Wegen des Zusammenhanges der Menge \(A\) muß einer ihrer Summanden Null sein, etwa \(A_1=0\), \(A_2=A\),
\[B=H_1+(A+H_2).\]
Dann muß aber auch \(H_1=0\) sein, denn für \(H_1\supset0\) wäre \(A+H_2\) nicht in \(B\) abgeschlossen, weil ein Teil ihrer Häufungspunkte nicht zu ihr selbst, wohl aber zu \(B\) gehören würde. Folglich ist \(B_1=0\), \(B\) zusammenhängend.

V. \emph{Die Komponenten einer Menge \(A\) sind in \(A\) abgeschlossen.}

Denn ist \(P\) eine Komponente von \(A\), so kann \(A-P\) keinen Häufungspunkt \NFolio{247}\(h\) von \(P\) enthalten, da sonst \(P+\{h\}\) nach IV zusammenhängend, \(P\) also keine größte zusammenhängende Teilmenge wäre.\Fn{Dagegen braucht \(A-P\) in \(A\) nicht abgeschlossen zu sein.}

VI. \emph{Eine zusammenhängende Menge, die mehr als einen Punkt enthält, ist insichdicht.}

Gleichbedeutend damit ist die Behauptung: wenn \(A\) einen isolierten Punkt \(a\) und außerdem noch andere Punkte enthält, so ist \(A\) unzusammenhängend. Ist \(U_a\) eine Umgebung, die keinen Punkt von \(A\) außer \(a\) enthält, so ist
\[A=\gD(A,U_a)+\gD(A,E-U_a)=\{a\}+A_1.\]
Hier ist \(A_1\) in \(A\) abgeschlossen, weil \(E-U_a\) abgeschlossen ist (als Komplement des Gebietes \(U_a\)); \(\{a\}\) ist als endliche Menge abgeschlossen, also auch in \(A\) abgeschlossen. Beide Mengen sind \(\supset0\), also ist \(A\) unzusammenhängend. Es geht hieraus zugleich hervor, daß \(\{a\}\) für sich allein eine Komponente von \(A\) ist.

Eine \emph{abgeschlossene zusammenhängende Menge}, die aus mehr als einem Punkt besteht, ist nach VI \emph{perfekt}. Die Komponenten einer abgeschlossenen Menge sind nach V abgeschlossen, also entweder Mengen mit einem einzigen Punkt oder perfekt.

VII. \emph{Enthält eine zusammenhängende Menge Punkte von Komplementärmengen \(A\), \(B\) (\(E=A+B\)), so enthält sie auch einen Punkt der Grenze \(A_g=B_g\).}

Ist \(C\) diese zusammenhängende Menge, so ist
\[C=\gD(C,A)+\gD(C,B)\]
und beide Summanden sind von Null verschieden. Wäre nun
\[\gD(C,A_g)=\gD(C,A_r)+\gD(C,B_r)=0,\]
so wären \(\gD(C,A)=\gD(C,A_i)\) und \(\gD(C,B)=\gD(C,B_i)\) Relativgebiete von \(C\), und \(C\) also nicht zusammenhängend.

\KlA
In der euklidischen Ebene ist jede zusammenhängende Menge, die mehr als einen Punkt enthält, von der Mächtigkeit des Kontinuums. Denn wenn \(a\) und \(b\) zwei verschiedene Punkte von \(C\) sind, so ziehe man eine Gerade \(G\) derart, daß \(a\) und \(b\) auf verschiedenen Seiten von \(G\) liegen; \(A\) sei die Halbebene (inklusive \(G\)), in der \(a\) liegt, \(B\) die Halbebene (exklusive \(G\)), in der \(b\) liegt. Dann ist \(A_r=G\), \(B_r=0\), \(A_g=B_g=G\), und \(C\) muß also \(G\) in mindestens einem Punkte treffen. Da man eine mit dem Kontinuum äquivalente Menge paralleler Geraden dieser Art ziehen kann, so enthält \(C\) (mindestens und auch höchstens) \(\aleph=2^{\aleph_0}\) Punkte. Danach ist jede endliche oder abzählbare Menge, die Mengen aus einem \NFolio{248}Punkt ausgenommen, gewiß unzusammenhängend, und die Komponenten einer solchen Menge bestehen aus ihren einzelnen Punkten. Man sieht, wie der Beweis von der Ebene auf den \(n\)-dimensionalen Raum \(E_n\) zu übertragen ist; auf der geraden Linie \(E_1\) enthält eine zusammenhängende Menge zugleich mit zwei Punkten auch jeden zwischenliegenden Punkt.

\Figs{\HF{5}}
In einem metrischen Raum enthält eine zusammenhängende Menge zugleich mit zwei verschiedenen Punkten \(a\), \(b\) für jede positive Zahl \(\varrho<\overline{ab}\) mindestens einen Punkt \(x\) mit \(\overline{ax}=\varrho\), ist also mindestens von der Mächtigkeit des Kontinuums. Denn andernfalls zerfiele sie in zwei Relativgebiete, nämlich die Menge ihrer Punkte mit \(\overline{ax}<\varrho\) und mit \(\overline{ax}>\varrho\).

\KlE
Es sei \(A\) eine nichtverschwindende Menge und
\[A=A_1+A_2=B_1+B_2=C_1+C_2=\cdots\]
möge alle Zerlegungen von \(A\) in zwei fremde, relativ abgeschlossene Mengen bedeuten (auch \(A+0\) mitgerechnet). Ein bestimmter Punkt \(p\) gehöre zu \(A_1,\penalty300 B_1,\penalty300 C_1,\penalty300 \ldots\). Die Menge
\[A_p=\gD(A_1,B_1,C_1,\ldots),\]
die wieder in \(A\) abgeschlossen ist, ist die Menge aller Punkte, die bei \emph{jeder} Zerlegung demselben Summanden wie \(p\) angehören; wir nennen sie die zu \(p\) gehörige \emph{Quasikomponente} von \(A\).\Fn{Eine zusammenhängende Menge hat eine einzige Quasikomponente, sich selbst.} Es ist unmittelbar ersichtlich, daß, wenn \(p\) und \(p'\) stets demselben Summanden angehören, ebenso \(p'\) und \(p''\), auch \(p\) und \(p''\) es tun, daß folglich jeder Punkt von \(A\) einer und nur einer Quasikomponente angehört und damit eine bestimmte Zerlegung
\[A=A_p+A_q+\cdots\]
in Quasikomponenten hervorgerufen wird. Eine zusammenhängende Teilmenge von \(A\) gehört bei jeder Zerlegung einem Summanden an, da sie sonst in zwei relativ abgeschlossene Teilmengen zerspalten würde; insbesondere ist die zu \(p\) gehörige \emph{Komponente} \(A(p)\) in der zu \(p\) gehörigen \emph{Quasikomponente} \(A_p\) enthalten: \(A(p)\subseteqq A_p\). Wohl aber können mehrere Komponenten sich zu einer Quasikomponente vereinigen, wie ein Beispiel zeigen wird; die Anzahl der Quasikomponenten ist höchstens gleich der Anzahl der Komponenten. Ist das Komplement \(A-A_p\) einer Quasikomponente in \(A\) abgeschlossen, so ist \(A_p\) zusammenhängend, also eine Komponente; denn wäre \(A_p=B+C\) eine Zerlegung in zwei nichtverschwindende Summanden, die in \(A_p\), also auch in \(A\) abgeschlossen sind, so wären \(B\) und \(C+(A-A_p)\) in \(A\) abgeschlossen, und zwei Punkte von \(B\), \(C\) gehörten zu verschiedenen Quasikomponenten. Insbesondere fallen bei endlicher \NFolio{249}Quasikomponentenzahl (also auch bei endlicher Komponentenzahl) die Quasikomponenten mit den Komponenten zusammen. Gehören \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_n\) zu paarweise verschiedenen Quasikomponenten, so ist eine Zerlegung \(A=A_1+A_2+\cdots+A_n\) in lauter relativ abgeschlossene Mengen möglich, wo \(p_1\) zu \(A_1\), \(\ldots\), \(p_n\) zu \(A_n\) gehört. Denn dies ist für \(n=2\) richtig und überträgt sich von \(n\) auf \(n+1\): ist \(p_0\) ein \((n+1)^{\text{ter}}\) Punkt, der etwa zu \(A_1\) gehört, und \(A=B_0+B_1\) eine Zerlegung, bei der \(p_0\) zu \(B_0\) und \(p_1\) zu \(B_1\) gehört, so ist \(A=\gD(A_1,B_0)+\gD(A_1,B_1)+A_2+\cdots+A_n\) eine entsprechende Zerlegung für \(n+1\).

\KlA
Ein Beispiel, wo Quasikomponenten und Komponenten nicht identisch sind, ist dieses. \(R_n\) sei in der Ebene der durch die Geraden \(x=\pm\frac{n}{n+1}\), \(y=\pm n\) bestimmte Rechtecksumfang (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)); \(A\) die Summe dieser Rechtecke nebst den beiden Geraden \(x=\pm1\). Die Komponenten von \(A\) sind die Rechtecke und die beiden einzelnen Geraden. Bei einer Zerlegung \(A=A_1+A_2\) in abgeschlossene Mengen muß einer der Summanden unendlich viele Rechtecke und deren Häufungspunkte, also \emph{beide} Geraden \(x=\pm1\) enthalten, diese gehören also \emph{einer} Quasikomponente an.

\Figs{\HF{6}}
\KlE
\UnitStart{K7-8}{2}{§ 8. Dichtigkeit}{0}
\SecTitle{§ 8. Dichtigkeit.}
Erinnern wir zunächst an ein spezielles Beispiel. Die Menge der rationalen Punkte der Ebene \(E\) dringt derart in alle Teile von \(E\) ein, daß in jedem noch so kleinen Kreise rationale Punkte liegen. Ein ähnliches Verhalten zeigt sie auch zur Menge der irrationalen Punkte, mit der sie zwar keinen Punkt gemein hat, zwischen deren Punkte sie sich aber überall derart eindrängt, daß in beliebiger Nähe eines irrationalen Punktes stets rationale Punkte liegen. Dies Verhalten, das mit dem Worte Dichtigkeit bezeichnet wird, gibt Anlaß zu folgender allgemeiner Definition:

\emph{Die Menge \(A\) heißt zu \(B\) dicht, wenn in jeder Umgebung eines Punktes von \(B\) mindestens ein Punkt von \(A\) liegt.}

Dies besagt, daß jeder Punkt von \(B\) ein \(\alpha\)-Punkt von \(A\) sein soll; die Bedingung dafür, daß \emph{\(A\) zu \(B\) dicht} sei, ist also
\[A_\alpha\supseteqq B\tag{1}\]
oder die damit offenbar gleichbedeutende
\[A_\alpha\supseteqq B_\alpha.\tag{2}\]

\NFolio{250}Wenn \(A\) dabei Teilmenge von \(B\) ist, so sagen wir: \emph{\(A\) ist in \(B\) dicht}. Da dann auch \(A_\alpha\subseteqq B_\alpha\), so wird die Dichtigkeit von \(A\) in \(B\) durch die Formeln
\[A\subseteqq B,\quad A_\alpha=B_\alpha\]
dargestellt, von denen die zweite
\[A_\alpha=B_\alpha\]
für sich allein besagt, daß \(A\) und \(B\) \emph{zueinander dicht} sind.

Ist \(A\) im Raume \(E\) dicht (\(A_\alpha=E\)), so sagt man wohl schlechthin: \(A\) ist (absolut) dicht, und unterscheidet davon den allgemeinen Fall als relative Dichtigkeit.

Man erkennt unmittelbar die Richtigkeit der folgenden Sätze:

Jede Menge ist in sich selbst\Fn{„In sich selbst dicht“ ist also von „insichdicht“ zu unterscheiden (\Go{de-f-221}{S. 221}).} und zu jeder Teilmenge, insbesondere zur Nullmenge dicht. Ist \(A\) zu \(B\) dicht, so ist auch \(A\) zu \(B_\alpha\) dicht; \(A\) ist in \(A_\alpha\) dicht. Ist \(A\) zu \(B\) dicht, so ist jede Menge \(\supseteqq A\) zu jeder Menge \(\subseteqq B\) dicht. Ist \(A\) zu \(B\), \(B\) zu \(C\) dicht, so ist auch \(A\) zu \(C\) dicht (transitives Gesetz).

Ferner gilt für beliebig viele Mengen das \emph{Summengesetz}:

\emph{Ist \(A_1\) zu \(B_1\), \(A_2\) zu \(B_2\) usw. dicht, so ist auch \(A=\gS(A_1,A_2,\ldots)\) zu \(B=\gS(B_1,B_2,\ldots)\) dicht.}

Denn es ist
\[A_\alpha\supseteqq\gS(A_{1\alpha},A_{2\alpha},\ldots)\supseteqq\gS(B_1,B_2,\ldots)=B.\]
Sind \(A\) und \(B\) zueinander dicht, so wollen wir sie \emph{kongruent}\Fn{Das Zeichen \(\equiv\) für eine symmetrische, transitive Relation ist so bequem, daß man seine mehrfache Anwendung in verschiedenen Bedeutungen nicht beanstanden wird.} nennen (\(A\equiv B\)); diese Relation ist transitiv. Zwei kongruente Mengen haben dieselben Berührungs-, Häufungs- und isolierten Punkte; denn aus \(A_\alpha=B_\alpha\) folgt \(A_{\alpha\beta}=B_{\alpha\beta}\), \(A_\beta=B_\beta\) und \(A_\alpha-A_\beta=B_\alpha-B_\beta\), \(A_j=B_j\). Ist die eine Menge insichdicht, so auch die andre. Eine insichdichte Menge \(A\) ist also in einer perfekten Menge (nämlich \(A_\alpha\)) dicht, und umgekehrt ist jede in einer perfekten Menge dichte Menge insichdicht. In jeder Klasse kongruenter Mengen gibt es eine und nur eine abgeschlossene Menge (nämlich in der Klasse, zu der \(A\) gehört, die Menge \(A_\alpha\)); dies ist die größte Menge der Klasse und alle andern Mengen sind in ihr dicht. Ist \(A_1\) mit \(B_1\), \(A_2\) mit \(B_2\) usw. kongruent, so ist auch \(A=\gS(A_1,A_2,\ldots)\) mit \(B=\gS(B_1,B_2,\ldots)\) kongruent.

Im Folgenden ist es zweckmäßig, die sonst nicht benutzte Menge
\[A_e=E-A_\alpha=(E-A)_i\]
der \emph{äußeren} Punkte von \(A\) (der inneren des Komplements) heranzuziehen; \NFolio{251}ein solcher Punkt hat eine Umgebung, in der kein Punkt von \(A\) liegt. \(A\) ist zu \(M\) dicht, wenn \(M\) keinen äußeren Punkt von \(A\) enthält.

Wir nennen \(A\) zu \(M\) \emph{undicht}, wenn entweder\Fn{Diese sprachlich etwas anfechtbare Verabredung, eine Menge zur Nullmenge gleichzeitig dicht und undicht zu nennen, dient der formalen Einfachheit.} \(M=0\) oder \Sic{h25}für \(M\supset0\)) wenn \(A\) zu \(M\) nicht dicht ist; im letzteren Fall also, wenn \(M\) mindestens einen äußeren Punkt von \(A\) enthält. Von der Undichtheit sind zwei Verschärfungen bemerkenswert:

\emph{\(A\) heißt zu \(M\) nirgendsdicht, wenn \(A\) zu jedem Relativgebiet von \(M\) undicht} (also zu keinem von Null verschiedenen Relativgebiet von \(M\) dicht) \emph{ist}.

\emph{\(A\) heißt zu \(M\) total undicht, wenn \(A\) zu jeder Teilmenge von \(M\) undicht} (also zu keiner von Null verschiedenen Teilmenge von \(M\) dicht) \emph{ist}.

\(A\) ist also zu \(M\) \emph{nirgendsdicht}, wenn in jedem von Null verschiedenen Relativgebiet von \(M\) ein äußerer Punkt von \(A\) liegt, d. h. \emph{wenn \(\gD(M,A_e)\) in \(M\) dicht ist}; \(A\) ist zu \(M\) total undicht, wenn \(M\) nur aus äußeren Punkten von \(A\) besteht oder außerhalb \(A\) liegt (\(M\subseteqq A_e\)).

Zur Nullmenge ist \(A\) gleichzeitig dicht, undicht, nirgendsdicht, total undicht.

Hiernach ist das Summengesetz für alle vier Relationen unmittelbar klar:

\emph{Ist \(A\) zu den sämtlichen Mengen \(M_1,M_2,\ldots\) dicht, undicht, nirgendsdicht, total undicht, so ist \(A\) auch zu ihrer Summe \(M=\gS(M_1,M_2,\ldots)\) dicht, undicht, nirgendsdicht, total undicht.}

Das bedarf höchstens für die Relation nirgendsdicht einer Erläuterung: wenn \(\gD(M_1,A_e)\) in \(M_1\), \(\gD(M_2,A_e)\) in \(M_2\) usw. dicht sind, so ist ihre Summe \(\gD(M,A_e)\) in \(M\) dicht.

Nach diesem Summengesetz existieren die größten Teilmengen von \(M\), von denen im Folgenden die Rede ist.

Das Verhalten von \(A\) zu \(M\) hängt von den vier Mengen \(P\), \(Q\), \(Q'\), \(P'\) ab, die wir der Reihe nach durch die Gleichungen definieren:
\[P=\gD(M,A_\alpha)\tag{3}\]
\[Q=M-P=\gD(M,A_e)\tag{4}\]
\[Q'=\gD(M,Q_\alpha)\tag{5}\]
\[P'=M-Q'=\gD(M,Q_e)\tag{6}\]
\(P\) und \(Q'\) sind in \(M\) abgeschlossen, \(Q\) und \(P'\) Relativgebiete. Diese Mengen haben folgende Bedeutung:

\NFolio{252}\emph{\(P\) ist die größte Teilmenge von \(M\), zu der \(A\) dicht ist.}

\emph{\(Q\) ist die größte Teilmenge von \(M\), zu der \(A\) total undicht ist.}

\emph{\(Q'\) ist die größte Teilmenge von \(M\), zu der \(A\) nirgendsdicht ist.}

\emph{\(P'\) ist das größte Relativgebiet von \(M\), zu dem \(A\) dicht ist.}

Die ersten beiden Sätze sind evident, da die betreffenden Teilmengen zu \(A_\alpha\) resp. \(A_e\) gehören müssen.

Der dritte folgt so: soll \(A\) zu \(M_1\subseteqq M\) nirgendsdicht sein, so muß \(Q_1=\gD(M_1,A_e)\) in \(M_1\) dicht sein, also
\[M_1=\gD(M_1,Q_{1\alpha})\subseteqq\gD(M,Q_\alpha)=Q'.\]
Andererseits wird für \(M_1=Q'\)
\[Q_1=\gD(Q',A_e)=\gD(M,Q_\alpha,A_e)=\gD(Q,Q_\alpha)=Q\]
und \(Q\) ist in \(Q'\) dicht, also \(A\) zu \(Q'\) nirgendsdicht.

Der vierte Satz wird folgendermaßen bewiesen. Soll \(\mathfrak{P}\) ein Relativgebiet von \(M\), also \(\mathfrak{Q}=M-\mathfrak{P}\) in \(M\) abgeschlossen, und überdies \(A\) zu \(\mathfrak{P}\) dicht sein, so folgt der Reihe nach
\[\begin{gathered}\mathfrak{P}\subseteqq P,\quad \mathfrak{Q}\supseteqq Q,\quad \mathfrak{Q}_\alpha\supseteqq Q_\alpha,\\ \mathfrak{Q}=\gD(M,\mathfrak{Q}_\alpha)\supseteqq Q',\quad \mathfrak{P}\subseteqq P';\end{gathered}\]
andererseits ist \(P'\) selbst ein Relativgebiet und \(\subseteqq P\) (wegen \(Q'\supseteqq Q\)), also \(A\) zu \(P'\) dicht.

Ist \(A\) zu \(M\) dicht, so ist
\[P=M,\quad Q=0,\quad P'=M,\quad Q'=0\tag{7}\]
und jede dieser vier Gleichungen zieht die übrigen nach sich.

Ist \(A\) zu \(M\) nirgendsdicht, so ist
\[P'=0,\quad Q'=M\tag{8}\]
und \(Q\) in \(M\) dicht.

Ist \(A\) zu \(M\) total undicht, so ist
\[P=0,\quad Q=M,\tag{9}\]
was natürlich die Gleichungen (8) zur Folge hat.

Die vorstehenden Betrachtungen gewinnen vielleicht etwas an Anschaulichkeit, wenn man von einer zu \(M\) dichten resp. total undichten Menge sagt, daß sie \(M\) \emph{erfüllt} resp. \emph{leer läßt}. Dann ist \(P\) die größte von \(A\) erfüllte, \(Q\) die größte von \(A\) leer gelassene Teilmenge von \(M\), \(P'\) das größte von \(A\) erfüllte Relativgebiet von \(M\), und wenn der von \(A\) leer gelassene Bestandteil \(Q\) seinerseits die Menge \(M\) erfüllt, so ist \(A\) zu \(M\) nirgendsdicht.

Ist \(A\) in \(M\) abgeschlossen, so ist \(P=A\), \(Q=M-A\); also \(A\) in \(M\) dicht nur dann, wenn es mit \(M\) zusammenfällt, und nirgendsdicht, \NFolio{253}wenn sein Komplement \(M-A\) in \(M\) dicht ist. Ist überdies \(M\) der Raum \(E\), so wird einfach (\(E=A+B\))
\[P=A,\quad Q=B,\quad Q'=B_\alpha,\quad P'=A_i.\]
Eine abgeschlossene Menge ist also (in \(E\)) nirgendsdicht dann und nur dann, wenn sie keine inneren Punkte hat; \emph{abgeschlossene nirgendsdichte} Mengen sind identisch mit \emph{abgeschlossenen Randmengen}, also mit \emph{Gebietsgrenzen}. Denn eine abgeschlossene Randmenge \(A\) ist die Grenze des Gebietes \(E-A\), und die Grenze eines Gebietes \(G\) ist abgeschlossen und der Rand von \(E-G\). Ferner sind abgeschlossene nirgendsdichte Mengen die Komplemente dichter Gebiete.

\KlA
\emph{Beispiele}. Im euklidischen Raum sind Gebiete insichdichte Mengen, also das Innere jeder Menge in ihrem Kern enthalten (\(A_i\subseteqq A_k\)), und eine separierte abgeschlossene Menge (\(A_k=0\)) ist also gewiß nirgendsdicht. Aber auch abgeschlossene Mengen mit nichtverschwindendem Kern, z. B. perfekte Mengen, können nirgendsdicht sein. Um auf der geraden Linie eine solche zu bilden, verstehen wir unter \(\Delta\) eine offene Strecke (\(a<x<b\)) und unter
\[G=\Delta_1+\Delta_2+\cdots=\sum\Delta_n\]
eine Summe von abzählbar vielen, paarweise fremden Strecken, also ein lineares Gebiet, das, weil unzusammenhängend, sicher nicht mit der ganzen Geraden identisch ist (\Go{de-K7-9}{§ 9}). Damit das Komplement \(F\) perfekt werde, vermeiden wir bei der sukzessiven Wahl der Strecken \(\Delta_1,\Delta_2,\ldots\), daß zwei von ihnen mit einem Endpunkt zusammenstoßen, der ja sonst ein isolierter Punkt von \(F\) sein würde; die Figur zeigt den Anfang einer solchen Streckenwahl. Um endlich \(G\) dicht, also \(F\) nirgendsdicht zu machen, lassen wir \(G\) etwa die Menge \(R=\{r_1,r_2,\ldots\}\) der rationalen Zahlen einschließen; wir wählen alle \(\Delta_n\) mit irrationalen Endpunkten, bedecken \(r_1\) mit \(\Delta_1\), das erste (mit niedrigstem Index behaftete) von \(\Delta_1\) nicht eingeschlossene \(r_\beta\) mit \(\Delta_2\), das erste von \(\Delta_1+\Delta_2\) nicht eingeschlossene \(r_\gamma\) mit \(\Delta_3\) usw. Hiermit wird \(R\subseteqq G\), also \(G\) auf der geraden Linie dicht. Wir werden sehen, daß die perfekte Menge \(F\) die Mächtigkeit des Kontinuums hat; Mengen so hoher Mächtigkeit können also nirgendsdicht sein. Man kann sogar, wenn \(\delta_n\) die Länge der Strecke \(\Delta_n\) bedeutet, die Summe \(\sum\delta_n\) (das „Längenmaß“ von \(G\)) konvergent und beliebig klein machen, was ja mit der angegebenen Konstruktion verträglich ist; Gebiete von beliebig kleinem Längenmaß können die ganze Gerade dicht erfüllen.

\Figs{\HF{7}}
Natürlich kann man diese Konstruktion mannigfach abändern. Ein \NFolio{254}Beispiel (wo allerdings \(\sum\delta_n\) divergiert) ist das folgende: die Menge \(F\) bestehe aus den Zahlen, die eine Dezimalbruchentwicklung
\[x=x_0{,}x_1x_2\ldots=x_0+\frac{x_1}{10}+\frac{x_2}{10^2}+\cdots\]
zulassen, in der eine der Ziffern 1--8 nicht vorkommt, etwa die Ziffer 3; d. h. \(x_0\) ist eine beliebige ganze Zahl, aber \(x_n\) (für natürliches \(n\)) eine der Ziffern 0--9 mit Ausschluß der 3. Das Komplement \(G\) besteht aus den Strecken, die von den Endpunkten
\[\begin{array}{lll}x_0{,}3&\text{ und }&x_0{,}4\\ x_0{,}x_1\,3&\text{ und }&x_0{,}x_1\,4\\ x_0{,}x_1x_2\,3&\text{ und }&x_0{,}x_1x_2\,4\text{ usw.}\end{array}\]
begrenzt sind (wieder mit \(x_n\neq3\)), diese Endpunkte selbst nicht mitgezählt (z. B. gehört der Punkt \(0{,}3=0{,}2999\ldots\) zu \(F\)); \(G\) ist also ein Gebiet und \(F\) abgeschlossen, insbesondere perfekt und nirgendsdicht, da jeder Zahl von \(F\) sowohl solche Zahlen, die die Ziffer 3 nicht enthalten, als auch solche, die sie enthalten, beliebig nahe kommen, jeder Punkt von \(F\) also Häufungspunkt sowohl von \(F\) als auch von \(G\) ist. \(F\) hat die Mächtigkeit \(\aleph_0\cdot9^{\aleph_0}=2^{\aleph_0}\) des Kontinuums. Dieselben Betrachtungen kann man natürlich für andere Zifferdarstellungen reeller Zahlen durchführen; das erste Beispiel dieser Art wurde von G. \Name{Cantor} gegeben, nämlich die Menge der Zahlen, in deren triadischer Entwicklung
\[x=x_0+\frac{x_1}{3}+\frac{x_2}{3^2}+\cdots\]
die Ziffer 1 nicht vorkommt.

Daß abgeschlossene nirgendsdichte Mengen der Ebene die Mächtigkeit des Kontinuums haben können, ist trivial, da schon die Gebietsgrenzen der Elementargeometrie (z. B. eine gerade Linie oder Kreisperipherie) solche liefern. Man kann aber auch die vorstehenden Betrachtungen auf die Ebene übertragen, indem man unter den \(\Delta_n\) das Innere von Quadraten, Rechtecken oder dgl. versteht, und so auch ein die Ebene dicht erfüllendes Gebiet von beliebig kleinem Flächenmaß konstruieren.

\KlE
Wir haben der allgemeinen Theorie noch folgende Sätze hinzuzufügen:

\emph{Ist \(A\) zu \(B\) dicht und \(G\) ein beliebiges Gebiet, so ist auch \(\gD(A,G)\) zu \(\gD(B,G)\) dicht.}

Nach den Formeln \Go{de-K7-6}{§ 6}, (4) ist nämlich
\[\gD(A,G)_\alpha\supseteqq\gD(A_\alpha,G)\supseteqq\gD(B,G).\]

\emph{Sind \(A_1\), \(A_2\) Relativgebiete von \(M\) und in \(M\) dicht, so ist auch ihr Durchschnitt \(\gD(A_1,A_2)\) in \(M\) dicht.}

Sei \(A_1=\gD(M,G_1)\), \(A_2=\gD(M,G_2)\), und beide in \(M\) dicht. Aus dem vorigen Satze folgt, daß \(\gD(A_1,G_2)\) in \(\gD(M,G_2)\) oder \(\gD(A_1,A_2)\) \NFolio{255}in \(A_2\) dicht ist; da auch \(A_2\) in \(M\) dicht ist, so ist nach dem transitiven Gesetz \(\gD(A_1,A_2)\) in \(M\) dicht.

Im allgemeinen ist der Durchschnitt zweier in \(M\) dichter Mengen keineswegs in \(M\) dicht, wie die Mengen der rationalen und der irrationalen Punkte der Ebene lehren.

\emph{Sind \(A_1\) und \(A_2\) zu \(M\) nirgendsdicht, so ist auch ihre Summe zu \(M\) nirgendsdicht.}

Bildet man nämlich von \(A_1\), \(A_2\) und \(A=\gS(A_1,A_2)\) nach den Formeln (3), (4) die zugehörigen Mengen \(P_1\), \(P_2\), \(P\) und \(Q_1\), \(Q_2\), \(Q\), so ist wegen \(A_\alpha=\gS(A_{1\alpha},A_{2\alpha})\)
\[P=\gS(P_1,P_2),\quad Q=\gD(Q_1,Q_2).\]
Nun sind nach Annahme \(Q_1\) und \(Q_2\) in \(M\) dicht, beide sind ferner Relativgebiete; nach dem vorigen Satz ist also auch \(Q\) in \(M\) dicht, also \(A\) zu \(M\) nirgendsdicht.

Die beiden letzten Sätze übertragen sich unmittelbar von zwei auf eine endliche Anzahl von Mengen. Für abzählbar viele Mengen werden sich erst später beschränkte Analoga dieser Sätze ergeben (\Go{de-K8-9}{Kap. VIII, § 9}).

\emph{Für jede Menge \(A\) ist die Menge \(A_j\) der isolierten Punkte in der Menge \(A_s\) der separierten Punkte dicht.} Erinnern wir uns aus \Go{de-K7-3}{§ 3} der Zerlegungen
\[A=A_h+A_j=A_k+A_s.\]

Um die Behauptung \(A_s\subseteqq A_{j\alpha}\) zu beweisen, nehmen wir an, \(x\) sei kein \(\alpha\)-Punkt von \(A_j\); es gebe also eine Umgebung \(U_x\), die keinen isolierten Punkt von \(A\) enthält. Die Menge \(B=\gD(A,U_x)\) ist dann insichdicht, denn jeder ihrer Punkte ist Häufungspunkt von \(A\), also auch von \(B\); oder wegen \(B\subseteqq A_\beta\) und \Go{de-K7-6}{§ 6}, (4) ist
\[B_\beta\supseteqq\gD(A_\beta,U_x)\supseteqq\gD(B,U_x)=B.\]
Demnach gehört \(B\) zu \(A_k\), \(x\) ist sicher kein Punkt von \(A_s\); umgekehrt muß also ein Punkt von \(A_s\) ein \(\alpha\)-Punkt von \(A_j\) sein.

Insbesondere ist in einer separierten Menge (\(A=A_s\)) eine isolierte Menge dicht. Umgekehrt braucht aber eine Menge \(A\), in der eine isolierte Menge dicht ist (welche Menge übrigens notwendig \(A_j\) ist, da sie dieselben isolierten Punkte wie \(A\) hat), nicht separiert zu sein. Wir können z. B. in der euklidischen Ebene eine isolierte Menge \(J\) angeben (etwa die Menge der Punkte mit den rechtwinkligen Koordinaten \(x=\frac{m}{n}\), \(y=\frac{1}{n}\), wo \(m\) eine ganze Zahl und \(n=1,\penalty300 2,\penalty300 4,\penalty300 8,\penalty300 \ldots\) ist), deren Ableitung \(J_\beta\) die Abszissenachse ist; dann ist \(J\) in der Menge \(A=J+J_\beta=J_\alpha\) dicht, während \(A_k=J_\beta\) ist.

\Figs{\HF{8}}
\UnitStart{K7-9}{2}{§ 9. Mengen reeller Zahlen}{0}
\NFolio{256}\SecTitle{§ 9. Mengen reeller Zahlen.\Fn{Vgl. dazu \Go{de-K1-11}{Kap. I, § 11}.}}
Teils als Anwendung des Bisherigen, teils zur Vorbereitung späterer Entwicklungen schalten wir am Ende dieses Kapitels einige Betrachtungen über Mengen reeller Zahlen (oder Punktmengen auf der geraden Linie) ein; auch einige dem Leser bekannte Grundbegriffe der Analysis bedürfen einer mengentheoretischen Beleuchtung.

Die Entfernung zweier reeller Zahlen ist \(\overline{xy}=|x-y|\); die damit definierte (sphärische) Umgebung \(U_x\) mit dem Radius \(\varrho\) ist die Menge der Zahlen \(y\), für die \(x-\varrho<y<x+\varrho\). Hiernach sind \(\alpha\)-Punkte oder \(\alpha\)-Zahlen usw. wie in der allgemeinen Theorie zu definieren. Eine konvergente Menge ist abzählbar, denn ist \(x=\lim A\), so ist die Menge \(A_n\) der Zahlen von \(A\), für die \(\overline{ax}\geqq\frac{1}{n}\), endlich, und \(A\) ist die Summe \(\gS(A_1,A_2,\ldots)\) mit eventueller Hinzunahme der Zahl \(x\) selbst.

Eine Menge \(A\) reeller Zahlen heißt \emph{nach unten beschränkt}, wenn es eine Zahl \(u\) gibt, die kleiner ist als alle Zahlen von \(A\) (\(u<a\)); \emph{nach oben beschränkt}, wenn es eine Zahl \(v\) gibt, die größer ist als alle Zahlen von \(a\)\Sic{h26} (\(v>a\)); \emph{beschränkt} schlechthin, wenn beides der Fall ist, also alle Zahlen von \(A\) zwischen zwei festen Zahlen liegen (\(u<a<v\)). Die endlichen Mengen sind beschränkt; auch die Nullmenge rechnen wir dazu.

Wir werden zeigen, daß sich hier die Begriffe \emph{beschränkt} und \emph{kompakt} decken. Zunächst ist sofort klar, daß eine nicht beschränkte Menge divergente Teilmengen enthält, also nicht kompakt ist; demnach ist eine \emph{kompakte Menge beschränkt}. Denn ist \(A\) etwa nicht nach oben beschränkt, so läßt sich aus ihr eine Zahlenfolge herausgreifen gemäß den Ungleichungen
\[a_2\geqq a_1+1,\quad a_3\geqq a_2+1,\ldots\]
und die Menge \(\{a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\}\) hat offenbar keine Häufungszahl. Nachher wird sich herausstellen, daß umgekehrt eine beschränkte Menge kompakt ist.

Nach der \Name{Dedekind}schen Definition der Irrationalzahlen, worüber in \Go{de-K4-5}{Kap. IV, § 5} das Nötige gesagt ist, ist die natürlich geordnete Menge \(T\) der reellen Zahlen \emph{stetig}, d. h. wenn sie in zwei nichtverschwindende Teilmengen \(T=U+V\) derart zerlegt wird, daß jede Zahl \(u\) (von \(U\)) kleiner als jede Zahl \(v\) (von \(V\)) ist, so hat entweder \(U\) eine größte oder \(V\) eine kleinste Zahl. Wird diese mit \(x\) bezeichnet, so kann \(x\) selber ein \(u\) oder ein \(v\) sein, aber für jedes positive \(\varrho\) ist \(x-\varrho\) ein \(u\) und \(x+\varrho\) ein \(v\). Wir sagen, die \NFolio{257}Zerlegung \(T=U+V\) \emph{bestimmt} die Zahl \(x\), und nennen eine solche Zerlegung (wo \(U\), \(V\) nicht verschwinden) eine eigentliche Zerlegung. Den uneigentlichen Zerlegungen \(0+T\), \(T+0\) ordnet man die uneigentlichen Zahlen \(-\infty\), \(+\infty\) zu; davon sehen wir aber im folgenden ab.

Wenn in einer Menge \(A\) reeller Zahlen eine kleinste Zahl vorhanden ist, so nennen wir sie das Minimum von \(A\) und bezeichnen sie mit \(\min A\); entsprechend ist \(\max A\) zu erklären.

Ist nun \(A\) eine Menge reeller Zahlen, so verstehen wir unter \(u_\alpha\), \(u_\beta\), \(u_\gamma\) jede reelle Zahl, die keine, resp. nur endlich viele, resp. höchstens abzählbar viele Zahlen \(a\) von \(A\) übertrifft,\Fn{\(b\) übertrifft \(a\), heißt: \(b>a\).} und unter \(v_\alpha\), \(v_\beta\), \(v_\gamma\) jede reelle Zahl, die das Gegenteil tut, die also mindestens eine, resp. unendlich viele, resp. unabzählbar viele Zahlen \(a\) übertrifft. Wenn es solche Zahlen gibt, ist
\[u_\alpha<v_\alpha,\quad u_\beta<v_\beta,\quad u_\gamma<v_\gamma\]
und wir erhalten also drei Zerlegungen
\[T=U_\alpha+V_\alpha=U_\beta+V_\beta=U_\gamma+V_\gamma;\]
indessen braucht es nicht alle zu geben und die Zerlegungen können uneigentliche sein. Soweit es eigentliche Zerlegungen sind, bezeichnen wir die durch sie bestimmten Zahlen mit \(\xi_\alpha\), \(\xi_\beta\), \(\xi_\gamma\) und wollen zeigen, daß dies die \emph{kleinste \(\alpha\)-Zahl, \(\beta\)-Zahl, \(\gamma\)-Zahl} oder die kleinste Berührungszahl, Häufungszahl, Verdichtungszahl von \(A\) ist, also
\[\xi_\alpha=\min A_\alpha,\quad \xi_\beta=\min A_\beta,\quad \xi_\gamma=\min A_\gamma.\]

Um kurz zu sein, verstehen wir unter \(A(x)\) die Menge der Zahlen von \(A\), die kleiner als \(x\) sind, unter \(\varrho\) eine positive Zahl, unter \(\delta\) einen der drei Indices \(\alpha\), \(\beta\), \(\gamma\) und unter \(k_\delta\) eine der drei Kardinalzahlen
\[k_\alpha=1,\quad k_\beta=\aleph_0,\quad k_\gamma=\aleph_1.\]
Dann ist \(\xi_\delta+\varrho\) ein \(v_\delta\), \(\xi_\delta-\varrho\) ein \(u_\delta\), also \(A(\xi_\delta+\varrho)\) von der Mächtigkeit \(\geqq k_\delta\), \(A(\xi_\delta-\varrho)\) von der Mächtigkeit \(<k_\delta\), \(A(\xi_\delta+\varrho)-A(\xi_\delta-\varrho)\) von der Mächtigkeit \(\geqq k_\delta\). Diese Differenz gehört der Umgebung von \(\xi_\delta\) mit dem Radius \(2\varrho\) an. Da \(\varrho\) beliebig ist, so enthält jede Umgebung von \(\xi_\delta\) mindestens \(k_\delta\) Punkte von \(A\), \(\xi_\delta\) ist ein Punkt von \(A_\delta\). Andererseits ist \(\xi_\delta-2\varrho\) kein Punkt von \(A_\delta\), denn seine Umgebung mit dem Radius \(\varrho\) gehört zu \(A(\xi_\delta-\varrho)\) und enthält weniger als \(k_\delta\) Punkte von \(A\). Da also kein Punkt \(<\xi_\delta\) zu \(A_\delta\) gehört, so ist \(\xi_\delta=\min A_\delta\).

\NFolio{258}Entsprechende Betrachtungen führen zu den drei Zahlen
\[\eta_\alpha=\max A_\alpha,\quad \eta_\beta=\max A_\beta,\quad \eta_\gamma=\max A_\gamma;\]
dabei ist (soweit diese Zahlen existieren) offenbar
\[\xi_\alpha\leqq\xi_\beta\leqq\xi_\gamma\leqq\eta_\gamma\leqq\eta_\beta\leqq\eta_\alpha,\]
weil ja \(A_\alpha\supseteqq A_\beta\supseteqq A_\gamma\) und stets \(\min A\leqq\max A\).

Die Benennungen dieser Zahlen gehen sehr auseinander. Es finden sich für \(\xi_\alpha\) die Namen \emph{untere Schranke} von \(A\) (M. \Name{Pasch}), \emph{untere Grenze} (K. \Name{Weierstrass}); für \(\xi_\beta\) \emph{untere Grenze} (M. \Name{Pasch}), \emph{untere Unbestimmtheitsgrenze} (P. \Name{du Bois-Reymond}), \emph{unterer Limes} (A. \Name{Pringsheim}) usw., mit den entsprechenden für \(\eta_\alpha\), \(\eta_\beta\). Wir schließen uns den Bezeichnungen von M. \Name{Pasch} an: \(\xi_\alpha\) die untere Schranke, \(\xi_\beta\) die untere Grenze von \(A\).

Es ist noch die Frage, wann diese Zahlen existieren, wann also, um nur von den \(\xi\) zu sprechen, die obigen Zerlegungen eigentliche sind. Die Menge \(A\) wird natürlich von Null verschieden angenommen. Zahlen \(u_\alpha\) existieren dann und nur dann, wenn \(A\) nach unten beschränkt ist, Zahlen \(v_\alpha\) existieren stets. Also existiert die untere Schranke \(\xi_\alpha\) dann und nur dann, wenn \(A\) nach unten beschränkt ist; \emph{insbesondere hat eine nach unten beschränkte, abgeschlossene Menge stets ein Minimum \(\min A_\alpha=\min A\).} Zur Existenz der unteren Grenze \(\xi_\beta\) ist notwendig und hinreichend, daß \(A\) nach unten beschränkt und \(A_\beta\) von Null verschieden sei; zur Existenz von \(\xi_\gamma\) ist notwendig und hinreichend, daß \(A_\gamma\) von Null verschieden und nach unten beschränkt sei. Entsprechende Bedingungen (Beschränktheit nach oben) gelten für die \(\eta\).

Ist \(A\) beschränkt und unendlich, so existieren außer \(\xi_\alpha\) und \(\eta_\alpha\) auch sicher \(\xi_\beta\) und \(\eta_\beta\). Denn dann ist jede Zahl \(\xi_\alpha-\varrho\) (\(\varrho>0\)) ein \(u_\beta\) und jede Zahl \(\eta_\alpha+\varrho\) ein \(v_\beta\), also existiert \(\xi_\beta\), und das gleiche gilt von \(\eta_\beta\). Das besagt insbesondere:

(Satz von \Name{Bolzano-Weierstrass}) \emph{Jede beschränkte unendliche Menge reeller Zahlen hat mindestens eine Häufungszahl.}

Mit andern Worten: jede beschränkte Menge ist kompakt; beschränkte und kompakte Mengen sind hier identisch.

Konvergente Mengen sind demnach beschränkte Mengen mit einer einzigen Häufungszahl; dazu ist die Existenz und Gleichheit von \(\xi_\beta=\eta_\beta\) notwendig und hinreichend.

Man schreibt auch
\[\xi_\beta=\liminf A,\quad \eta_\beta=\limsup A\]
und im Falle der Gleichheit \(\xi_\beta=\eta_\beta=\lim A\).

\NFolio{259}Es ist evident, wie alle diese Begriffe auf \emph{Zahlenfolgen} \(\mathfrak{A}=(a_1,a_2,\ldots)\) zu übertragen sind und zu den Zahlen (vgl. \Go{de-K7-5}{§ 5})
\[\begin{gathered}\xi_\alpha=\min\mathfrak{A}_\alpha,\quad \eta_\alpha=\max\mathfrak{A}_\alpha,\\ \xi_\beta=\min\mathfrak{A}_\beta,\quad \eta_\beta=\max\mathfrak{A}_\beta\end{gathered}\]
führen; man schreibt dann auch
\[\xi_\beta=\liminf\mathfrak{A}=\liminf a_n,\quad \eta_\beta=\limsup\mathfrak{A}=\limsup a_n;\]
zur Konvergenz der Folge ist die Existenz und Gleichheit dieser beiden Zahlen
\[\xi_\beta=\eta_\beta=\lim\mathfrak{A}=\lim a_n\]
notwendig und hinreichend.

Den Zusammenhang zwischen diesen Limesbildungen für Zahlenfolgen und denen für Mengenfolgen haben wir bereits in \Go{de-K1-11}{Kap. I, § 11} kennen gelernt, wobei wir dem Leser überlassen wollen, die dort und hier aufgestellten Definitionen für Schranken und Grenzen in Einklang zu bringen.

Wir sind jetzt auch, das erste Mal, in der Lage, \emph{zusammenhängende} Mengen anzugeben, die nicht bloß aus einem Punkte bestehen, nämlich:

\emph{Ein Intervall reeller Zahlen ist stets zusammenhängend.}

\(C\) sei die Menge der Zahlen \(x\) des Intervalls \(a\leqq x\leqq b\) (\(a<b\)). Sei \(C=P+Q\) eine Zerlegung in zwei nichtverschwindende abgeschlossene Mengen; \(a\) gehöre zu \(P\), und \(q=\min Q\) sei die kleinste Zahl von \(Q\) (die Existenz dieses Minimums wurde oben festgestellt). Dann ist \(a<q\leqq b\); die Zahlen \(a\leqq x<q\) gehören zu \(P\), und \(q\) wäre Häufungszahl von \(P\), also \(P\) im Widerspruch zur Voraussetzung nicht abgeschlossen. Also ist die angenommene Zerlegung unmöglich, \(C\) zusammenhängend.

Nach \Go{de-K7-7}{§ 7}, I ist eine Menge \(C\) reeller Zahlen zusammenhängend, wenn zwei verschiedene Punkte \(a\), \(b\) von ihr in einem zu \(C\) gehörigen Intervall liegen, wenn also jede Zahl zwischen \(a\) und \(b\) ebenfalls zu \(C\) gehört. Diese Bedingung ist aber auch notwendig, denn wenn \(x\) zwischen \(a\) und \(b\) liegt und nicht zu \(C\) gehört, so zerfällt \(C\) in zwei Relativgebiete, nämlich die Menge seiner Zahlen \(<x\) und \(>x\). Danach ist eine zusammenhängende Menge \(C\) reeller Zahlen identisch mit einem \emph{Stück} (\Go{de-K4-4}{Kap. IV, § 4}) der natürlich geordneten Zahlenmenge \(T\), und es gilt im Sinne der Addition geordneter Mengen eine Zerlegung
\[T=B+C+D,\]
wobei \(B\) und \(D\) noch Null sein können oder nicht. Beachtet man \NFolio{260}überdies die Stetigkeit von \(T\), so sieht man, daß es nur folgende zusammenhängende lineare Mengen gibt (geometrisch ausgedrückt):

\emph{die ganze Gerade} \(T\);

\emph{Halbgerade} mit oder ohne Endpunkt, d. h. die durch
\[x\geqq a,\quad x>a,\quad x\leqq b,\quad x<b\]
definierten Mengen;

\emph{Strecken} mit beiden, einem oder keinem Endpunkt, d. h. die für \(a<b\) durch
\[a\leqq x\leqq b,\quad a<x\leqq b,\quad a\leqq x<b,\quad a<x<b\]
definierten Mengen;

Mengen, die aus \emph{einem einzigen Punkt} bestehen.

Zusammenhängende lineare \emph{Gebiete} sind \(T\) selbst, die offenen Halbgeraden (\(x>a\), \(x<b\)) und die offenen Strecken (\(a<x<b\)); zusammenhängende \emph{abgeschlossene Mengen} sind \(T\), die Halbgeraden mit Endpunkt, die Strecken mit beiden Endpunkten und die einpunktigen Mengen.

Weitere Eigenschaften der linearen Punktmengen werden im folgenden Kapitel bei der Theorie der metrischen, euklidischen Räume usw. zur Sprache kommen.

\UnitStart{K8}{1}{Kap. VIII. Punktmengen in speziellen Räumen}{1}
\ChapNo{Achtes Kapitel.}
\ChapTitle{Punktmengen in speziellen Räumen.}
\UnitStart{K8-1}{2}{§ 1. Gleichwertige Systeme von Umgebungen}{2}
\SecTitle{§ 1. Gleichwertige Systeme von Umgebungen.}
Wenn in der Menge \(E\) nebst den Umgebungen \(U_x\) noch ein zweites System von Umgebungen \(V_x\) vorhanden ist, das den vier Axiomen (A) bis (D) in \Go{de-K7-1}{Kap. VII, § 1} genügt, so bleiben die Entwicklungen des vorigen Kapitels auch für diese neuen Umgebungen in Kraft, aber die neuen Mengen \(A_{(\alpha)}\) usw. brauchen mit den alten \(A_\alpha\) usw. natürlich nicht identisch zu sein. Sollte aber, und zwar für jede Menge \(A\), \(A_{(\alpha)}=A_\alpha\) sein, so lehrt die in \Go{de-K7-3}{Kap. VII, § 3} am Ende besprochene Zurückführung aller Begriffe auf den Grundbegriff des \(\alpha\)-Punktes, daß dann auch \(A_{(\beta)}=A_\beta\), \(A_{(\gamma)}=A_\gamma\), \(A_{(k)}=A_k\) usw. ist, daß also die Resultate des vorigen Kapitels nicht nur formal richtig, sondern auch dem Inhalt nach unverändert bleiben. Wir wollen die beiden Umgebungssysteme in diesem Fall \emph{gleichwertig} nennen. Die Bedingung dafür läßt sich leicht in folgende Form \NFolio{261}bringen: \emph{die beiden Systeme von Umgebungen \(U_x\), \(V_x\) sind gleichwertig dann und nur dann, wenn jedes \(U_x\) ein \(V_x\) und jedes \(V_x\) ein \(U_x\) als Teilmenge enthält.} In der Tat, wenn es zu jedem \(V_x\) ein \(U_x\subseteqq V_x\) gibt, so ist \(A_\alpha\subseteqq A_{(\alpha)}\); denn ist \(x\) ein \(\alpha\)-Punkt von \(A\), so enthält jedes \(U_x\), also auch jedes \(V_x\) mindestens einen Punkt von \(A\), und \(x\) ist auch \((\alpha)\)-Punkt von \(A\). Gibt es umgekehrt zu jedem \(U_x\) ein \(V_x\subseteqq U_x\), so ist \(A_\alpha\supseteqq A_{(\alpha)}\), und ist beides der Fall, so ist \(A_\alpha=A_{(\alpha)}\). Die Bedingung ist also hinreichend; daß sie auch notwendig ist, sieht man folgendermaßen. Gibt es nicht zu jedem \(V_x\) ein \(U_x\subseteqq V_x\), so sei \(V\) ein solches \(V_x\), zu dem es kein \(U_x\subseteqq V\) gibt. Für jedes \(U_x\) ist also \(\gD(U_x,V)\neq U_x\), \(\gD(U_x,E-V)\) von Null verschieden; das heißt aber, daß \(x\) ein \(\alpha\)-Punkt von \(E-V\) ist, während es kein \((\alpha)\)-Punkt dieser Menge ist. Sobald also unsere Bedingung nicht erfüllt ist, gibt es Mengen, für die \(A_{(\alpha)}\neq A_\alpha\).

Die genannte Forderung, mit den Umgebungsaxiomen für die \(V_x\) vereinigt, führt unmittelbar zu der folgenden notwendigen und hinreichenden Gleichwertigkeitsbedingung: \emph{die \(V_x\) müssen} (nach der alten Definition auf Grund der \(U_x\)) \emph{Gebiete sein, die den Punkt \(x\) enthalten, und jedes \(U_x\) muß ein \(V_x\) als Teilmenge enthalten.}

Wir geben einige Beispiele.

(1) Im euklidischen Raume \(E_n\) sei \(V_x\) die Menge der Punkte \(y\), die für ein positives \(\varrho\) den Ungleichungen
\[|x_1-y_1|<\varrho,\quad |x_2-y_2|<\varrho,\quad \ldots,\quad |x_n-y_n|<\varrho\]
genügen, also das Innere eines \(n\)-dimensionalen \emph{Würfels} mit dem Mittelpunkt \(x\) und Kanten parallel den Koordinatenachsen. Diese kubischen Umgebungen sind mit den sphärischen \(U_x\) gleichwertig; sie können übrigens wie diese durch Entfernungen definiert werden, indem man als Entfernung \(\overline{xy}\) das Maximum der \(n\) Größen \(|x_i-y_i|\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n\)) festsetzt. Ähnlich verhalten sich ellipsoidische Umgebungen u. dgl.

(2) In \(E_n\) sei \(V_x\) die Menge der Punkte \(y\), die für ein positives \(\varrho\) den Bedingungen
\[|x_1-y_1|<\varrho,\quad x_2=y_2,\quad \ldots,\quad x_n=y_n\]
genügen, also das Innere einer zur ersten Koordinatenachse parallelen \emph{Strecke}. Da (für \(n>1\)) diese \(V_x\) keine Gebiete im Sinne der gewöhnlichen Definition sind, so sind sie mit den sphärischen Umgebungen \(U_x\) nicht gleichwertig. In der Tat hat hier z. B. eine der zweiten Koordinatenachse parallele Gerade \(A\) keinen Häufungspunkt, also \(A_{(\beta)}=0\), während \(A_\beta=A\) ist.

Von allgemeinerem Charakter und für das Folgende sehr wichtig sind die beiden nächsten Beispiele.

\NFolio{262}(3) Ist \(E\) ein metrischer Raum, \(U_x\) eine sphärische Umgebung, so verstehe man unter \(V_x\) eine sphärische Umgebung mit \emph{rationalem} Radius. In diesem System der \(V_x\), das mit dem der \(U_x\) gleichwertig ist, ist die Menge der Umgebungen eines bestimmten Punktes \(x\) \emph{höchstens abzählbar}.

(4) Ist \(E\) ein metrischer Raum, \emph{in dem eine abzählbare Menge \(R\) dicht ist} (wie im euklidischen die Menge der rationalen Punkte), so betrachten wir jetzt nur die Kugeln \(U_r\) mit einem zu \(R\) gehörigen Mittelpunkte \(r\) und mit rationalem Radius \(\varrho\); als Umgebungen \(V_x\) eines Punktes \(x\) mögen dann alle diejenigen \(U_r\) bezeichnet werden, die den Punkt \(x\) enthalten. Wir zeigen, daß diese \(V_x\) mit den \(U_x\) gleichwertig sind. Zunächst ist jedes \(V_x\) ein Gebiet, das \(x\) enthält. Um sodann zu beweisen, daß jedes \(U_x\) ein \(V_x\) enthält, verstehen wir unter \(U_x\) eine Kugel mit dem Mittelpunkt \(x\) und dem Radius \(\xi\). Es gibt dann einen Punkt \(r\), für den \(\overline{xr}<\frac{1}{2}\xi\). Ist ferner \(\varrho\) eine rationale Zahl derart, daß \(\overline{xr}<\varrho<\frac{1}{2}\xi\), und \(U_r\) die Kugel mit dem Mittelpunkt \(r\) und dem Radius \(\varrho\), so enthält \(U_r\) den Punkt \(x\) (\(\overline{rx}<\varrho\)) und ist in \(U_x\) enthalten, denn aus \(\overline{ry}<\varrho\) folgt
\[\overline{xy}\leqq\overline{xr}+\overline{ry}<2\varrho<\xi.\]
Dieses \(U_r\) ist also ein \(V_x\subseteqq U_x\).

In diesem Beispiel ist nicht nur, wie im vorigen, bei festem \(x\) die Menge aller \(V_x\), sondern die Menge \emph{aller verschiedenen} \(V\) höchstens abzählbar; übrigens ist sie genau abzählbar, da nach \Go{de-K7-2}{Kap. VII, § 2}, (6) ein Raum mit endlich vielen Umgebungen auch nur endlich viele Punkte hat (und umgekehrt), während hier \(E\supseteqq R\) unendlich angenommen ist.

Wir werden uns nun dem gewöhnlichen Raume und den ihm nächstverwandten Mengen um einen großen Schritt nähern, wenn wir im Einklang mit den letzten Beispielen zu den Voraussetzungen des vorigen Kapitels die hinzunehmen, daß das System der Umgebungen \(U_x\) mit einem System von Umgebungen \(V_x\) gleichwertig sei, das entweder als Ganzes abzählbar ist (Beispiel (4)) oder wenigstens jedem einzelnen Punkte höchstens abzählbar viele Umgebungen zuordnet (Beispiel (3)). Da wir uns an eine bestimmte Bedeutung der \(U_x\) nicht gebunden haben, so können wir dem System der \(U_x\) selbst die soeben genannten Eigenschaften beilegen. Wir ziehen vor, zunächst die allgemeinere, sodann die speziellere Eigenschaft für sich zu postulieren und ihre Konsequenzen zu entwickeln, also die \emph{Beziehungen zum Abzählbaren}, die wir dem Raume aufzuzwingen im Begriff sind, in zwei Stufen zu trennen. Indem wir im übrigen also die Umgebungstheorie (ohne metrische Spezialisierung) noch festhalten, unterscheiden wir die zwei

\NFolio{263}\Center{\textbf{Abzählbarkeitsaxiome:}}
(E) \textbf{Für jeden Punkt \(x\) ist die Menge seiner verschiedenen Umgebungen \(U_x\) höchstens abzählbar.}

(F) \textbf{Die Menge aller verschiedenen Umgebungen \(U\) ist abzählbar.}

\UnitStart{K8-2}{2}{§ 2. Das erste Abzählbarkeitsaxiom}{0}
\SecTitle{§ 2. Das erste Abzählbarkeitsaxiom.}
Die Konsequenzen dieses schwächeren Axioms betreffen hauptsächlich konvergente Mengen und Folgen, die erst jetzt eine wichtigere Rolle zu spielen beginnen.

I. \emph{Jede konvergente Menge ist abzählbar.}

Die Menge der verschiedenen Umgebungen eines Punktes \(x\) ist endlich oder abzählbar; um beide Fälle im Folgenden nicht immer unterscheiden zu müssen, denken wir uns diese Umgebungen in Gestalt einer Folge \(V_1,V_2,\ldots\) gebracht, indem wir eventuell eine von ihnen unendlich oft schreiben. Der Durchschnitt aller dieser Umgebungen besteht aus \(x\) allein (\Go{de-f-217}{S. 217}), es ist also
\[\begin{gathered}\{x\}=\gD(V_1,V_2,\ldots),\\ E-\{x\}=\gS(E-V_1,E-V_2,\ldots).\end{gathered}\]
Schneiden wir dies mit \(A\) und ist \(\lim A=x\), so kommt linkerhand \(A\) oder \(A-\{x\}\), rechterhand die Summe der Durchschnitte \(\gD(A,E-V_n)\), deren jeder nach der Definition der Konvergenz endlich ist, also eine höchstens abzählbare Menge. \(A\) ist also höchstens abzählbar und als unendliche Menge genau abzählbar.

Ferner gilt der wichtige Satz von der \emph{Trennbarkeit der Häufungspunkte}:

II. \emph{Ist \(x\) ein Häufungspunkt von \(B\), so hat \(B\) eine nach \(x\) konvergente Teilmenge \(A\) (\(\lim A=x\)).}

Sind wieder \(V_1,V_2,\ldots\) die Umgebungen von \(x\), so setzen wir
\[G_n=\gD(V_1,V_2,\ldots,V_n)\quad (G_1\supseteqq G_2\supseteqq\cdots).\]
Jedes \(G_n\) ist ein Gebiet und enthält \(x\), also auch eine Umgebung von \(x\) und demnach unendlich viele Punkte von \(B\); man wähle unter diesen einen Punkt \(a_n\) so, daß der Reihe nach \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) paarweise verschieden sind; \(A\) sei die Menge dieser Punkte. Jede Umgebung von \(x\) enthält fast alle Punkte von \(A\), denn \(V_n\) enthält \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\); also ist \(x=\lim A\).

Ebenso hat eine Folge mit dem Häufungspunkt \(x\) eine nach \(x\) konvergente Teilfolge.

Beiläufig folgt daraus, daß es sicher unendliche isolierte Mengen gibt, falls der ganze Raum \(E\) unendlich ist. Denn entweder (was nach den bisherigen Voraussetzungen nicht ausgeschlossen wäre) ist \(E\) selbst isoliert; oder es sei \(x\) ein Punkt von \(E_\beta\) und \(A\) eine wie soeben konstruierte, nach \(x\) konvergente Menge, die den Punkt \(x\) \NFolio{264}selbst nicht enthält. Diese ist isoliert, weil sie ihren einzigen Häufungspunkt nicht enthält.

Aus II folgt auch, daß eine \emph{in sich kompakte} Menge \(B\) (d. h. von der jede unendliche Teilmenge mindestens einen Häufungspunkt in \(B\) hat) \emph{abgeschlossen} ist. Denn ist \(x\) ein Häufungspunkt von \(B\), \(A\) eine nach \(x\) konvergente Teilmenge, so muß \(A\) einen Häufungspunkt in \(B\) haben, und da \(x\) der einzige Punkt von \(A_\beta\) ist, so gehört \(x\) zu \(B\). Abgeschlossene kompakte Mengen und in sich kompakte Mengen sind identisch.

\KlA
Wir wollen hier einmal ein Gegenbeispiel geben, wonach der Satz II ohne das erste Abzählbarkeitsaxiom nicht zu gelten braucht. \(E\) sei ein euklidischer Raum und \(U_x\) seien die gewöhnlichen sphärischen Umgebungen: wir definieren neue Umgebungen \(V_x\), als die Mengen, die aus den \(U_x\) durch Weglassung endlich oder abzählbar vieler Punkte bestehen (aber den Punkt \(x\) enthalten). Auch die \(V_x\) erfüllen die Umgebungsaxiome. Offenbar ist nun ein Häufungspunkt auf Grund der neuen Umgebungen ein Verdichtungspunkt im gewöhnlichen Sinne und umgekehrt; in \Go{de-K8-3}{§ 3} werden wir sehen, daß eine Menge des euklidischen Raumes entweder keinen oder unabzählbar viele Verdichtungspunkte hat; Mengen mit einem einzigen Häufungspunkt und insbesondere konvergente Mengen existieren also auf Grund der augenblicklichen Verabredung nicht.

\KlE
Weiter beweisen wir:

III. \emph{Die \(\alpha\)-Punkte einer Menge sind identisch mit den Limites konvergenter Folgen von Punkten der Menge.}

Ist nämlich \(B\) eine beliebige Menge, \(\mathfrak{A}\) eine konvergente Folge von Punkten aus \(B\), so ist \(x=\lim\mathfrak{A}\) ein \(\alpha\)-Punkt von \(B\), wie unmittelbar klar ist. Umgekehrt, ein \(\alpha\)-Punkt \(x\) von \(B\) ist als Limes einer solchen Folge \(\mathfrak{A}\) darstellbar. Denn gehört \(x\) zu \(B\) selbst, so ist er Limes der Folge \((x,\penalty300 x,\penalty300 x,\penalty300 \ldots)\); gehört \(x\) nicht zu \(B\), also zu \(B_\beta\), so gibt es nach II eine nach \(x\) konvergente, also nach I abzählbare Teilmenge \(A\subseteqq B\), und schreibt man diese als Folge \(\mathfrak{A}\), so ist \(x=\lim\mathfrak{A}\).

Wir wollen dem Leser überlassen, sich klar zu machen, daß die \(\beta\)-Punkte von \(B\) die Limites konvergenter Folgen von \emph{paarweise verschiedenen} Punkten der Menge \(B\) sind.

Auch die \emph{abgeschlossenen Limites einer Mengenfolge} (\Go{de-K7-5}{Kap. VII, § 5}) können jetzt mit Hilfe konvergenter Folgen erklärt werden: nämlich \(\bar{L}=\overline{\Lim}\inf A_n\) als Menge aller Punkte \(\lim\mathfrak{P}\) und \(\bar{M}=\overline{\Lim}\sup A_n\) als Menge aller Punkte \(\lim\mathfrak{Q}\). Dabei bedeute wie damals \(P=\{p_1,p_2,\ldots\}\) eine Folge aus fast allen, \(Q=\{q_1,q_2,\ldots\}\) eine Folge aus unendlich vielen natürlichen Zahlen,
\[\mathfrak{P}=(a_{p_1},a_{p_2},\ldots)\text{ und }\mathfrak{Q}=(a_{q_1},a_{q_2},\ldots)\] \NFolio{265}entsprechende \emph{konvergente} Punktfolgen, \(a_n\) einen Punkt aus \(A_n\). In der Tat sieht man unmittelbar, daß für \(x=\lim\mathfrak{P}\) resp. \(x=\lim\mathfrak{Q}\) jede Umgebung von \(x\) Punkte mit fast allen resp. unendlich vielen Mengen \(A_n\) gemein hat, daß \(x\) also zu \(\bar{L}\) resp. zu \(\bar{M}\) gehört. Um auch die Umkehrung zu beweisen, bezeichnen wir wieder die sämtlichen Umgebungen von \(x\) mit \(V_1,V_2,\ldots\) und führen die Gebiete \(G_n\) ein wie beim Beweise von II. Gehört nun erstens \(x\) zu \(\bar{L}\), so hat jedes \(G_m\) Punkte mit fast allen \(A_n\) gemein, d. h. für \(n\geqq n_m\), wobei wir \(n_1<n_2<\cdots\) annehmen dürfen. Demgemäß sei, für \(n_m\leqq n<n_{m+1}\), \(a_n\) ein Punkt von \(\gD(G_m,A_n)\). Von der Folge
\[\mathfrak{P}=(a_{n_1},a_{n_1+1},a_{n_1+2},\ldots)\]
enthält dann \(V_m\supseteqq G_m\) alle Punkte \(a_n\) für \(n\geqq n_m\), also ist \(x=\lim\mathfrak{P}\). Gehört zweitens \(x\) zu \(\bar{M}\), so enthält jedes \(G_m\) Punkte von unendlich vielen \(A_n\), und wir können die Zahlen \(q_1<q_2<q_3<\cdots\) so bestimmen, daß \(G_m\) mindestens einen Punkt \(a_{q_m}\) von \(A_{q_m}\) enthält. Von der Folge
\[\mathfrak{Q}=(a_{q_1},a_{q_2},a_{q_3},\ldots)\]
enthält dann \(V_m\) alle Punkte \(a_n\) für \(n\geqq q_m\), also \(x=\lim\mathfrak{Q}\).

Wenn alle \(A_n\) von 0 verschieden sind, können wir auch sagen: \(\bar{L}\) ist die Menge aller Limespunkte und \(\bar{M}\) die Menge aller Häufungspunkte von Folgen \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\).

Wir haben in diesem Paragraphen die Wichtigkeit der konvergenten Folgen erkannt. Hier vereinigt sich auch unsere Darstellung mit der auf den \emph{Limesbegriff} (vgl. \Go{de-K7-1}{Kap. VII, § 1}) gegründeten allgemeinen Mengentheorie von M. \Name{Fréchet}, der wir einige Worte zu widmen haben. In dieser Theorie ist anfänglich weder von Entfernungen noch von Umgebungen die Rede, sondern die Folgen \(\mathfrak{A}=(a_1,a_2,\ldots)\) aus Elementen (Punkten) der Menge \(E\) sind die Quelle aller Beziehungen. Es bestehe dann eine Funktion \(x=f(\mathfrak{A})\), die gewissen (nicht allen) Folgen \(\mathfrak{A}\) Punkte \(x\) von \(E\) zuordnet. Eine solche Folge, der ein Punkt zugeordnet ist, heiße \emph{konvergent}, der zugeordnete Punkt \(x=f(\mathfrak{A})\) heiße der \emph{Limes} von \(\mathfrak{A}\) und werde mit
\[x=\lim\mathfrak{A}=\lim a_n\]
bezeichnet; und diese Zuordnung erfülle die beiden \emph{Konvergenzaxiome}:

(\(\mathfrak{A}\)) \emph{Eine aus gleichen Punkten bestehende Folge \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\) ist konvergent und hat den Limes \(a\).}

(\(\mathfrak{B}\)) \emph{Jede Teilfolge \((a_{n_1},a_{n_2},\ldots)\) einer konvergenten Folge \((a_1,a_2,\ldots)\), wo also \(n_1,n_2,\ldots\) wachsende natürliche Zahlen sind, ist wieder konvergent und hat denselben Limes.}

\NFolio{266}Wir definieren, indem wir uns übrigens unserer eigenen Formelsprache bedienen, zu einer Menge \(A\subseteqq E\) wieder die \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkte:

\(x\) heißt ein \(\alpha\)-Punkt von \(A\), wenn er Limes einer konvergenten, aus Punkten von \(A\) bestehenden Folge ist.

\(x\) heißt ein \(\beta\)-Punkt von \(A\), wenn er \(\alpha\)-Punkt jeder Teilmenge \(A'\) von \(A\) ist, die alle Punkte von \(A\) bis auf endlich viele enthält (\(A-A'\) endlich).

\(x\) heißt ein \(\gamma\)-Punkt von \(A\), wenn er \(\alpha\)-Punkt jeder Teilmenge \(A''\) von \(A\) ist, die alle Punkte von \(A\) bis auf höchstens abzählbar viele enthält (\(A-A''\) höchstens abzählbar).\Fn{In \Go{de-K7-3}{Kap. VII, § 3} haben wir zum Schluß die \(\beta\)- und \(\gamma\)-Punkte in gleicher Weise auf die \(\alpha\)-Punkte zurückgeführt.}

Unter den Folgen, die nach einem \(\beta\)-Punkt (Häufungspunkt) \(x\) von \(A\) konvergieren, müssen sich welche befinden, die unendlich viele \emph{verschiedene} Punkte enthalten. Denn gehört \(x\) nicht zu \(A\), so ist \(a_n\neq x\); es können dann nicht unendliche\Sic{h27} viele \(a_n\) gleich sein (\(a_{n_1}=a_{n_2}=\cdots=a\)), weil sonst nach (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) \(\lim a_n=a\neq x\) wäre, und die Folge enthält also unendlich viele verschiedene \(a_n\). Gehört \(x\) aber zu \(A\), so soll \(x\) ja auch \(\alpha\)-Punkt von \(A-\{x\}\) sein, und der Schluß vollendet sich wie soeben. Unter Beachtung von (\(\mathfrak{B}\)) ist also ein Häufungspunkt als \(x=\lim a_n\) mit \emph{paarweise verschiedenen} \(a_n\) darstellbar, und umgekehrt ist ein solcher Punkt stets Häufungspunkt. Ein Häufungspunkt kann demgemäß als Limes einer konvergenten, aus paarweise verschiedenen Punkten von \(A\) bestehenden Folge erklärt werden (so \Name{Fréchet}, der den Begriff \(\alpha\)-Punkt nicht benutzt). Die vorstehende Überlegung enthält zugleich den Beweis der Gleichung
\[A_\alpha=\gS(A,A_\beta).\]
Ein \(\gamma\)-Punkt kann auch als \(\beta\)-Punkt jeder Menge \(A''\) (\(A-A''\) höchstens abzählbar) erklärt werden.

Eine Menge heißt abgeschlossen, wenn \(A\supseteqq A_\beta\) oder \(A=A_\alpha\), usw.

Wir wollen die weitere Entwicklung dieser Theorie hier nicht verfolgen. In gewisser Beziehung ist unsere Umgebungstheorie allgemeiner als die Limestheorie, da wir zunächst keine Beziehung zum Abzählbaren voraussetzen (die erst durch das Axiom (E) hineinkommt); in anderer Hinsicht steht es wieder umgekehrt, da die Limesaxiome (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) noch sehr wenig aussagen und einen großen Spielraum für weitere Möglichkeiten offen lassen. In dieser Beziehung möge ein erheblicher Unterschied bemerkt werden: \emph{auf Grund der beiden Axiome (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) allein braucht eine Menge \(A_\alpha\) nicht abgeschlossen zu sein.} Dafür gibt es ein interessantes Beispiel, auf das wir später noch zurückkommen werden. \NFolio{267}Als Elemente (Punkte) figurieren die reellen Funktionen \(x=x(t)\) einer reellen Variablen \(t\). Die Definition des Limes sei
\[x=\lim x_n,\]
wenn für jedes einzelne \(t\) im gewöhnlichen Sinne der Konvergenz von Zahlenfolgen
\[x(t)=\lim x_n(t).\]
Ist nun etwa \(F\) die Menge der \emph{stetigen} Funktionen \(f(t)\), so ist \(G=F_\alpha\) die Menge der durch konvergente Folgen stetiger Funktionen definierten Limites
\[g(t)=\lim f_n(t)\]
und \(H=G_\alpha=F_{\alpha\alpha}\) die Menge der durch konvergente Folgen von Funktionen \(g(t)\) definierten
\[h(t)=\lim g_n(t).\]
Die Funktionen \(g(t)\) können nun zwar unstetig sein, indessen, wie wir später (\Go{de-K9-4}{Kap. IX, § 4}) sehen werden, haben sie immer auch Stetigkeitspunkte. Dagegen können die Funktionen \(h(t)\) bereits überall unstetig sein, und daher ist \(H\supset G\), also \(G=F_\alpha\) nicht abgeschlossen. Z. B. ist die Funktion
\[g(t)=\lim\frac{1}{1+nt^2}\]
überall Null bis auf \(g(0)=1\); bringt man dann die rationalen Zahlen in eine Folge \(r_1, r_2, \ldots\), so ist die Funktion
\[g_n(t)=g(t-r_1)+g(t-r_2)+\ldots+g(t-r_n)\]
immer noch dem System \(G\) angehörig, dagegen die Funktion
\[h(t)=\lim g_n(t)=g(t-r_1)+g(t-r_2)+\ldots\]
an allen rationalen Stellen Eins, an den irrationalen Null, also überall unstetig. Eine andere Darstellung (\Name{Dirichlet}) derselben Funktion als Limes von Limites stetiger Funktionen ist
\[h(t)=\lim_m\lim_n(\cos m!\,\pi t)^{2n}.\]

Es ist lehrreich, als Gegenstück denselben Fall mit anderer Definition des Limes zu betrachten. Definieren wir, indem wir der Einfachheit halber nur \emph{beschränkte} Funktionen \(x=x(t)\) zulassen, als Entfernung \(\overline{xy}\) die obere Schranke\Fn{Vgl. dazu \Go{de-K7-9}{Kap. VII, § 9}. Die obere Schranke einer Funktion ist die obere Schranke der \emph{Menge} der Funktionswerte.} von \(|x(t)-y(t)|\), so sind die Entfernungsaxiome (\Go{de-f-211}{S. 211}) erfüllt und die damit definierten Umgebungen \(U_x\) erfüllen die Umgebungsaxiome. Wenn wir uns dabei auf rationale „Radien“ \(\varrho\) (in der Bedingung \(\overline{xy}<\varrho\)) beschränken, so gilt auch das erste Abzählbarkeitsaxiom (E) und der Satz III, daß \NFolio{268}die Elemente von \(A_\alpha\) die Limites konvergenter Folgen von Elementen aus \(A\) sind. Die Konvergenzbedingung ist jetzt aber eine andere als soeben: es ist
\[x=\lim x_n,\]
wenn in jeder Umgebung \(\overline{xy}<\varrho\) fast alle \(x_n\) liegen, und dazu ist notwendig und hinreichend, daß für jede positive Zahl \(\varrho\) von einem gewissen Index an
\[|x_n(t)-x(t)|<\varrho\]
ist \emph{für alle} \(t\). Das ist nun mehr als bloße Konvergenz von \(x_n(t)\) nach \(x(t)\) für jedes einzelne \(t\), nämlich \emph{gleichmäßige} Konvergenz. Ist jetzt \(F\) die Menge der stetigen Funktionen \(f(t)\), so ist \(F_\alpha\) die Menge der durch gleichmäßig konvergente Folgen stetiger Funktionen definierten Limesfunktionen, und diese sind bekanntlich wieder stetig (vgl. auch \Go{de-K9-4}{Kap. IX, § 4}); es ist also \(F_\alpha=F\), demgemäß \(F_\alpha\) abgeschlossen, wie es ja in der Umgebungstheorie sein muß.

\UnitStart{K8-3}{2}{§ 3. Das zweite Abzählbarkeitsaxiom}{0}
\SecTitle{§ 3. Das zweite Abzählbarkeitsaxiom.}
Wir prüfen jetzt die Tragweite des stärkeren Axioms (F), wonach die Menge aller verschiedenen Umgebungen \(U\) nur abzählbar ist. Wir bezeichnen sie demgemäß mit \(U_1,\penalty300  U_2,\penalty300  \ldots,\penalty300  U_n,\penalty300  \ldots\). Nach wie vor bedeute \(U_x\) eine Umgebung des Punktes \(x\) (es brauchen nicht alle \(U_n\), die \(x\) enthalten, als Umgebungen von \(x\) definiert zu sein). Die Menge der verschiedenen \(U_x\) ist auf Grund von (F) höchstens abzählbar, (E) also eine Folge von (F). Wir bemerken, daß mit Zulassung von (F) der ganze Raum \(E\) als \emph{unendliche} Menge angenommen ist.

Zunächst beginnen die \emph{Verdichtungspunkte} oder \(\gamma\)-Punkte, die wir bisher nur formal mit berücksichtigt haben, ohne etwas Positives über sie zu wissen, eine wesentliche Rolle zu spielen. Wir sehen jetzt: wenn kein Punkt der Menge \(A\) ein \(\gamma\)-Punkt ist (\(\gD(A,A_\gamma)=0\)), so läßt sich zu jedem Punkt \(a\) der Menge \(A\) eine Umgebung \(U_a\) angeben, die höchstens abzählbar viele Punkte von \(A\) enthält. Die Menge aller \emph{verschiedenen} \(U_a\) ist höchstens abzählbar und ihre Summe enthält also auch nur höchstens abzählbar viele Punkte von \(A\). Da aber \(A\) ganz in dieser Summe enthalten ist, so ist \(A\) selber höchstens abzählbar. Während wir also bisher nur wußten, daß für ein höchstens abzählbares \(A\) die Menge \(A_\gamma\) verschwindet, erhalten wir jetzt die (verschärfte) Umkehrung:

I. \emph{Wenn \(\gD(A,A_\gamma)=0\), so ist \(A\) höchstens abzählbar.}

Eine unabzählbare Menge hat also sicher, sogar unter ihren eigenen Punkten, Verdichtungspunkte; als Gegenstück dazu haben \NFolio{269}wir bewiesen (\Go{de-K8-2}{§ 2}, II), daß es sicher unendliche Mengen mit \(\gD(A,A_\beta)=0\) gibt. Ohne das Axiom (F) ist der Satz I nicht richtig, wie das Beispiel (2) in \Go{de-K8-1}{§ 1} zeigt, wo eine ganze Gerade nicht einmal einen Häufungspunkt hat; die dort definierten Umgebungen sind mit keinem abzählbaren System gleichwertig.

Wir setzen nunmehr
\[A_v=\gD(A,A_\gamma),\quad A=A_v+A_u,\]
sodaß \(A_v\) die Menge der zu \(A\) gehörigen Verdichtungspunkte von \(A\), \(A_u\) die Menge der übrigen, \emph{unverdichteten} Punkte von \(A\) ist. Wir haben jetzt das Verhältnis der drei Zerlegungen
\[A=A_h+A_j,\quad A_h=\gD(A,A_\beta),\tag{1}\]
\[A=A_k+A_s,\tag{2}\]
\[A=A_v+A_u,\quad A_v=\gD(A,A_\gamma)\tag{3}\]
zu betrachten, wo \(A_h\) die Menge der zu \(A\) gehörigen Häufungspunkte, \(A_j\) die der isolierten Punkte, \(A_k\) der Kern oder die größte insichdichte Teilmenge von \(A\), \(A_s\) die Menge der separierten Punkte ist (\Go{de-K7-3}{Kap. VII, § 3}).

Da die Punkte von \(A_u\) keine Verdichtungspunkte von \(A\), also auch nicht von \(A_u\) sind, so ist nach I \(A_u\) \emph{höchstens abzählbar}. Daraus folgt \(A_{u\gamma}=0\), also nach (3)
\[\begin{gathered}A_\gamma=\gS(A_{v\gamma},A_{u\gamma})=A_{v\gamma},\\ A_v\subseteqq A_\gamma=A_{v\gamma}\subseteqq A_{v\beta},\end{gathered}\]
oder \(A_v\) ist \emph{insichdicht}. Da \(A_k\) die größte insichdichte Teilmenge von \(A\) und nach früheren Betrachtungen \(\subseteqq A_h\) war, so folgt
\[A_h\supseteqq A_k\supseteqq A_v,\]
also
\[A_j\subseteqq A_s\subseteqq A_u,\]
und demgemäß sind die letzten drei Mengen alle höchstens abzählbar. Das gibt den Satz:

II. \emph{Die Menge der isolierten, der separierten und der unverdichteten Punkte einer Menge \(A\) ist höchstens abzählbar. Die Menge der zu \(A\) gehörigen Verdichtungspunkte von \(A\) ist insichdicht, also Teilmenge des Kerns von \(A\).}

Insbesondere sind isolierte, separierte und unverdichtete Mengen höchstens abzählbar. Ist \(A\) unabzählbar, so sind auch \(A_v\), \(A_k\), \(A_h\), \(A_\gamma\), \(A_\beta\), \(A_\alpha\) unabzählbar. Mengen mit höchstens abzählbarer Ableitung sind höchstens abzählbar; konvergente und divergente Mengen sind abzählbar (für die konvergenten ist uns dies schon bekannt).

Man bemerkt, wie der im vorigen Kapitel herrschende formale Parallelismus zwischen \(\alpha\)-, \(\beta\)- und \(\gamma\)-Punkten durch die Abzählbarkeitsaxiome \NFolio{270}aufgehoben wird. Es gibt im Unabzählbaren kein Gegenstück zu divergenten und konvergenten Mengen, d. h. es gibt keine unabzählbare Menge ohne Verdichtungspunkt oder mit einem einzigen Verdichtungspunkt.

Wir können nun auch die Iterationsformeln \Go{de-K8-3}{§ 3}, (5) des vorigen Kapitels vervollständigen. Wenn eine Menge in der Menge ihrer Verdichtungspunkte enthalten ist (\(B\subseteqq B_\gamma\)), so ist, weil \(B_\gamma\) abgeschlossen ist,
\[B_\gamma\subseteqq B_{\gamma\gamma}\subseteqq B_{\gamma\beta}\subseteqq B_{\gamma\alpha}=B_\gamma,\]
also
\[B_\gamma=B_{\gamma\alpha}=B_{\gamma\beta}=B_{\gamma\gamma}.\]
Nun trifft dies wegen \(A_v\subseteqq A_\gamma=A_{v\gamma}\) auf \(B=A_v\) zu, und da hierfür \(B_\gamma=A_\gamma\), so haben wir für jede beliebige Menge \(A\)
\[A_\gamma=A_{\gamma\alpha}=A_{\gamma\beta}=A_{\gamma\gamma},\]
welche Gleichungen besagen, daß \(A_\gamma\) \emph{perfekt} ist.

Aus der Gleichung
\[A_\alpha=\gS(A,A_\beta)\]
folgt noch, indem man die Menge der \(\beta\)- und \(\gamma\)-Punkte nimmt, die schon früher bekannte Gleichung
\[A_{\alpha\beta}=\gS(A_\beta,A_{\beta\beta})=A_\beta\quad(\text{wegen }A_{\beta\beta}\subseteqq A_{\beta\alpha}=A_\beta)\]
und die neue
\[A_{\alpha\gamma}=\gS(A_\gamma,A_{\beta\gamma})=A_{\beta\gamma}\quad(\text{wegen }A_\gamma=A_{\gamma\gamma}\subseteqq A_{\beta\gamma}).\]
Wir erhalten damit die folgende Zusammenstellung der neun Mengen \(A_{\alpha\alpha}\ldots A_{\gamma\gamma}\), in der sich nur \(A_{\beta\beta}\) und \(A_{\alpha\gamma}=A_{\beta\gamma}\) im allgemeinen nicht durch Mengen mit einem Index ausdrücken lassen:
\[\left\{\begin{aligned}&A_{\alpha\alpha}=A_\alpha,&&A_{\alpha\beta}=A_\beta,&&A_{\alpha\gamma}=A_{\beta\gamma},\\&A_{\beta\alpha}=A_\beta,&&A_{\beta\beta}=A_{\beta\beta},&&A_{\beta\gamma}=A_{\alpha\gamma},\\&A_{\gamma\alpha}=A_\gamma,&&A_{\gamma\beta}=A_\gamma,&&A_{\gamma\gamma}=A_\gamma.\end{aligned}\right.\tag{4}\]
Weitere Wiederholung würde, wie man hieraus unmittelbar sieht, außer den höheren Ableitungen \(A_{\beta\beta\beta}\) usw. keine neuen Mengen liefern. Jede Menge enthält die darunter und die rechts stehende als Teilmenge, also
\[A_\alpha\supseteqq A_\beta\supseteqq A_{\beta\beta}\supseteqq A_{\alpha\gamma}=A_{\beta\gamma}\supseteqq A_\gamma.\]

Weitere Schlüsse aus (F) beziehen sich auf Gebiete und abgeschlossene Mengen.

III. \emph{Eine Menge paarweise fremder Gebiete ist höchstens abzählbar.}

Denn sehen wir von dem einen, der Menge eventuell angehörigen Gebiet Null ab, so können wir jedem \(G\) der Menge ein \(U_n\subseteqq G\) zuordnen, diese \(U_n\) sind paarweise verschieden und ihre Menge höchstens abzählbar.

\NFolio{271}Ferner sahen wir in \Go{de-K7-2}{Kap. VII, § 2}, (7), daß sich jedes von \(0\) verschiedene Gebiet als Summe der in ihm enthaltenen Umgebungen darstellen läßt; das gibt hier die Formel
\[G=\gS(U_m,U_n,\ldots),\tag{5}\]
wo die \(m, n, \ldots\) natürliche Zahlen sind. Diese Darstellung, worin alle in \(G\) enthaltenen Umgebungen aufgenommen sind, ist übrigens nicht die einzige. Hiernach entspricht jeder (von \(0\) verschiedenen) Menge natürlicher Zahlen \(m, n, \ldots\) ein (von \(0\) verschiedenes) Gebiet, umgekehrt jedem Gebiet eine oder mehrere Mengen natürlicher Zahlen. Die Menge aller Mengen natürlicher Zahlen hat die Mächtigkeit \(2^{\aleph_0}=\aleph\) des Kontinuums, und daher gibt es höchstens \(\aleph\) verschiedene Gebiete und, als deren Komplemente, höchstens \(\aleph\) verschiedene abgeschlossene Mengen. Andererseits gibt es auch mindestens so viele.\Fn{Im euklidischen Raume könnten wir uns einfach auf die Menge konzentrischer Kugeln mit beliebigen Radien berufen.} Sei nämlich \(A\) eine isolierte unendliche Menge; die Existenz solcher ist durch \Go{de-K8-2}{§ 2} gesichert, und nach II ist \(A\) abzählbar,
\[A=\{a_1,a_2,\ldots,a_n,\ldots\}.\]
Zu jedem Punkt \(a_n\) läßt sich eine Umgebung \(U_{a_n}=V_n\) angeben, die außer \(a_n\) keinen Punkt von \(A\) enthält. Jeder Menge natürlicher Zahlen \(m, n, \ldots\) entspricht dann ein Gebiet
\[G=\gS(V_m,V_n,\ldots),\]
das mit \(A\) genau die Punkte \(a_m, a_n, \ldots\) gemein hat, und verschiedenen Zahlenmengen entsprechen verschiedene Gebiete. Also:

IV. \emph{Die Menge der verschiedenen Gebiete und der verschiedenen abgeschlossenen Mengen ist von der Mächtigkeit des Kontinuums.}

Insbesondere gibt es höchstens \(\aleph\) endliche Mengen und höchstens \(\aleph\) Punkte (vgl. auch \Go{de-f-272}{S. 272}).

\KlA
Die Gebiete und abgeschlossenen Mengen bilden im euklidischen Raume also nur einen kleinen Teil aller Punktmengen überhaupt, deren Menge ja die Mächtigkeit \(2^{\aleph}>\aleph\) hat, und man sieht, daß die Forderung der Abgeschlossenheit oder des Gebietes eine enorme Beschränkung der Allgemeinheit einer Menge ist. Die insichdichten Mengen, in gewissem Sinne das Gegenstück der abgeschlossenen (man vergleiche die definierenden Forderungen \(A\supseteqq A_\beta\) und \(A\subseteqq A_\beta\)), bilden hingegen ein System von derselben Mächtigkeit \(2^{\aleph}\) wie das System aller Punktmengen; denn beispielsweise ist die Menge \(R\) der rationalen Punkte plus einer beliebigen Teilmenge \(J'\) der Menge \(J\) der irrationalen Punkte eine insichdichte Menge, \NFolio{272}und die \(J'\) bilden, da \(J\) die Mächtigkeit \(\aleph\) hat, ein System von der Mächtigkeit \(2^{\aleph}\).

Es gibt, wie der Leser mit Hilfe der Formel \(\aleph^{\aleph_0}=\aleph\) zeigen möge, auch nur \(\aleph\) abzählbare und \(\aleph\) höchstens abzählbare Punktmengen, also \(\aleph\) isolierte, separierte, unverdichtete Mengen usw.

\KlE
Nach \Go{de-K7-2}{Kap. VII, § 2}, (6) besteht der Durchschnitt aller Umgebungen von \(x\) aus dem Punkt \(x\) allein, was eine Formel der Gestalt
\[\{x\}=\gD(U_m,U_n,\ldots)\tag{6}\]
liefert; dieselben Betrachtungen wie zu (5) zeigen wieder, daß \(E\) als Punktmenge höchstens von der Mächtigkeit des Kontinuums ist. Natürlich können wir hier nicht allgemein behaupten, daß sie genau von dieser Mächtigkeit sei, da ja jede unendliche Teilmenge von \(E\) auf Grund der Relativtheorie wieder ein Raum mit zweitem Abzählbarkeitsaxiom ist.

Ferner gilt der Satz:

V. \emph{Die Summe eines beliebigen Systems von Gebieten kann stets durch eine Summe von höchstens abzählbar vielen Gebieten des Systems ersetzt werden.}

Den Elementen \(i\) einer Menge \(J\) seien Gebiete \(G_i\supset 0\) zugeordnet und \(S=\gS_i G_i\). Stellt man jedes \(G_i\) als Summe von Umgebungen nach (5) dar, so wird nach dem assoziativen Gesetz und mit Beibehaltung nur verschiedener Summanden
\[S=\gS(U_m,U_n,\ldots)=\gS(V_1,V_2,\ldots),\]
wo jedes \(V_n\) in mindestens einem \(G_{i_n}\) enthalten ist. Danach wird
\[S\subseteqq\gS(G_{i^1},G_{i_2},\ldots)\subseteqq\gS_i G_i=S,\text{\Sic{h28}}\]
also \(S=\gS(G_{i_1},G_{i_2},\ldots)\), wo höchstens abzählbar viele Summanden auftreten.

Der \Name{Borel}sche Satz und seine Umkehrung (\Go{de-K7-4}{Kap. VII, § 4}, II III) können hiernach dahin verschärft werden, daß im ersten die Folge von Gebieten durch ein beliebiges System von Gebieten, im zweiten umgekehrt das System durch eine Folge ersetzt werden darf. Sie lauten also dann:

VI (Satz von \Name{Borel}). \emph{Ist eine kompakte abgeschlossene Menge in der Summe eines beliebigen Systems von Gebieten enthalten, so ist sie bereits in einer Summe von endlich vielen Gebieten dieses Systems enthalten.}

VII (Umkehrung des \Name{Borel}schen Satzes). \emph{Wenn für jede Folge von Gebieten, in deren Summe die Menge \(A\) enthalten ist, \(A\) bereits in einer Summe von endlich vielen} \NFolio{273}\emph{Gebieten dieser Folge enthalten ist, so ist \(A\) kompakt und abgeschlossen.}

Eine letzte Folgerung aus (F) bezieht sich auf relative Dichtigkeit (\Go{de-K7-8}{Kap. VII, § 8}). Erinnern wir zuvor daran, daß die durch \emph{Entfernungen} definierten Umgebungen in einem Raume, in dem eine abzählbare Menge dicht ist, mit einem abzählbaren System von Umgebungen gleichwertig sind (\Go{de-K8-1}{§ 1}, Beispiel (4)). Umgekehrt läßt sich, ohne den Begriff Entfernung, aus (F) schließen, daß im Raume eine abzählbare Menge dicht ist, oder allgemeiner:

VIII. \emph{Für jede beliebige Menge \(B\) gibt es eine zu \(B\) dichte, höchstens abzählbare Menge \(A\), insbesondere auch eine solche, die Teilmenge von \(B\) (also in \(B\) dicht) ist.}

Denn sind (von dem trivialen Fall \(B=0\) abgesehen) \(U_m, U_n, \ldots\) die verschiedenen Umgebungen aller Punkte von \(B\) und wählt man aus ihnen irgendwelche Punkte \(a_m, a_n, \ldots\), so ist die Menge \(A\) der verschiedenen dieser Punkte höchstens abzählbar. Jede Umgebung eines Punktes von \(B\) enthält einen Punkt von \(A\), \(A\) ist zu \(B\) dicht. Insbesondere können die \(a_m, a_n, \ldots\) als Punkte von \(B\) selbst gewählt werden. In diesem Falle ist \(A\subseteqq B\), \(A_\alpha=B_\alpha\), \(A_\beta=B_\beta\); also kann jede Menge \(B_\alpha\), d. h. jede abgeschlossene Menge, als Menge der \(\alpha\)-Punkte einer höchstens abzählbaren Menge \(A\), und jede Ableitung \(B_\beta\) als Ableitung einer höchstens abzählbaren Menge \(A\) dargestellt werden. Daß jede abgeschlossene Menge auch eine Ableitung ist, können wir nur unter einer weiteren Einschränkung beweisen (IX).

Wenn \(U_m\) auch Punkte von \(E-B\) enthält, so kann \(a_m\) unter diesen gewählt werden. Es ist sogar im extremen Fall möglich, \(A\) zu \(B\) dicht und mit \(B\) fremd (\(\gD(A,B)=0\)) zu wählen, nämlich dann und nur dann, wenn jede Umgebung eines Punktes von \(B\) auch einen Punkt von \(E-B\) enthält, d. h. wenn \(E-B\) zu \(B\) dicht oder \(E-B\) absolut (in \(E\)) dicht ist.

In einem \emph{metrischen} Raume gestattet der Satz VIII noch einige Ergänzungen.

IX. \emph{In einem metrischen Raume \(E\) mit abzählbarer dichter Teilmenge ist jede abgeschlossene Menge \(\subseteqq E_\beta\) eine Ableitung.}

Sei zunächst \(A=\{a_1,a_2,\ldots\}\) eine abzählbare Menge \(\subseteqq E_\beta\); wir ordnen jedem Punkte \(a_n\) eine sphärische Umgebung \(V_n\) mit dem Radius \(\frac{1}{n}\) zu, und setzen in jedes \(V_n\) eine nach \(a_n\) konvergente Menge \(B_n\), was ja möglich ist, weil \(a_n\) Häufungspunkt von \(E\) sein soll. Für die (abzählbare) Menge \(B=\gS(B_1,B_2,\ldots)\) gilt dann zunächst \(B_\beta\supseteqq A\). Andererseits ist aber \(B_\beta\subseteqq A_\alpha\), oder ein nicht zu \(A_\alpha\) gehöriger Punkt \(y\) gehört auch nicht zu \(B_\beta\). Denn \(y\) hat eine \NFolio{274}Umgebung \(U_y\), mit dem Radius \(2\varrho\), die keinen Punkt von \(A\) enthält; für \(\frac{1}{n}\leqq\varrho\) hat \(y\) von allen Punkten von \(V_n\) oder von \(B_n\) eine Entfernung \(>\varrho\), \(y\) ist also kein Häufungspunkt von \(\gS(B_n,B_{n+1},\ldots)\), aber auch keiner von \(\gS(B_1,\penalty300 B_2,\penalty300 \ldots,\penalty300 B_{n-1})\), da diese Menge nur die Häufungspunkte \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_{n-1}\) hat, also ist \(y\) kein Häufungspunkt von \(B\). Aus \(A\subseteqq B_\beta\subseteqq A_\alpha\) folgt durch Bildung der \(\alpha\)-Mengen \(A_\alpha=B_{\beta\alpha}=B_\beta\); \(A_\alpha\) ist die Ableitung von \(B\). Nun kann jede abgeschlossene unendliche Menge als \(A_\alpha\) mit abzählbarem \(A\) dargestellt werden; und jede abgeschlossene unendliche Menge \(\subseteqq E_\beta\) ist also als \(B_\beta\) darstellbar.

Ist \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m\}\) endlich und \(B_n\) eine nach \(a_n\) konvergente Menge, so ist ohne weiteres \(A=B_\beta\) mit \(B=\gS(B_1,\penalty300 B_2,\penalty300 \ldots,\penalty300 B_m)\). Der Satz IX ist damit in allen Fällen bewiesen.

Die Menge \(B_n\) kann offenbar jeder Menge entnommen werden, von der \(a_n\) Häufungspunkt ist. Ist z. B. \(H\) Grenze des Gebietes \(G\), \(A\) höchstens abzählbar und in \(H\) dicht (\(A_\alpha=H\)), so ist jeder Punkt \(a_n\) Häufungspunkt des Gebietes \(G\); also kann \(B_n\) und \(B\) aus \(G\) genommen werden. Die Grenze des Gebietes \(G\) kann also als Ableitung einer Teilmenge \(B\) von \(G\) dargestellt werden (\(H=B_\beta\)); \(B\) ist eine isolierte Menge, da \(\gD(B,B_\beta)=\gD(B,H)=0\). Hiervon wird in der Funktionentheorie häufig Gebrauch gemacht, u. a. zum Beweise des \Name{Weierstrass'}schen \emph{Existenzsatzes}, daß es zu einem ebenen (zusammenhängenden) Gebiet \(G\) stets eine in \(G\) reguläre und über \(G\) hinaus nicht fortsetzbare Funktion (eine eindeutige analytische Funktion mit dem Existenzgebiet \(G\)) gibt: man zwingt dieser Funktion nämlich die Punkte von \(B\) als Nullstellen auf und erreicht dadurch, daß die Punkte der Grenze \(H\) singuläre Stellen werden.

X. \emph{In jeder kompakten Menge eines metrischen Raumes ist eine höchstens abzählbare Menge dicht.}

Ordnen wir jedem Punkt \(a\) der kompakten Menge \(A\) eine Umgebung \(U_a\) mit konstantem Radius \(\varrho\) zu, so liegt \(A\) in einer endlichen Zahl dieser Umgebungen.\Fn{Das folgt nicht etwa aus dem \Name{Borel}schen Satz VI, selbst wenn wir \(A\) als abgeschlossen annehmen, denn der Satz X soll natürlich unabhängig vom zweiten Abzählbarkeitsaxiom bewiesen werden.} Denn andernfalls könnte man eine Folge von Punkten \(a_n\) so bestimmen, daß \(a_2\) nicht in \(U_{a_1}\) liegt, \(a_3\) nicht in \(U_{a_1}\) und \(U_{a_2}\) usw.; diese Punkte hätten also paarweise Abstände \(\geqq\varrho\) und ihre Menge hätte offenbar keinen Häufungspunkt. --- Demgemäß bilden die Mittelpunkte dieser endlich vielen Umgebungen eine endliche Menge \(A_\varrho\subseteqq A\) derart, daß zu jedem Punkt von \(A\) ein Punkt von \(A_\varrho\) im Abstande \(<\varrho\) existiert. Setzt \NFolio{275}man hierin \(\varrho=1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\), so ist die höchstens abzählbare Menge \(\gS(A_1,\penalty300 A_{\frac{1}{2}},\penalty300 A_{\frac{1}{3}},\penalty300 \ldots)\) in \(A\) dicht.

Danach ist jede kompakte Menge eines metrischen Raumes höchstens von der Mächtigkeit des Kontinuums (\Go{de-f-272}{S. 272}).

\UnitStart{K8-4}{2}{§ 4. Punktmengen und Ordnungszahlen}{0}
\SecTitle{§ 4. Punktmengen und Ordnungszahlen.}
Bei G. \Name{Cantor} spielt in der Lehre von den Punktmengen die Theorie der \emph{Ordnungszahlen} eine wesentliche Rolle, ja sie ist wohl ursprünglich eben zu diesem Zweck ausgebildet worden. E. \Name{Lindelöf} erkannte, daß der Begriff der Verdichtungspunkte (der übrigens schon bei \Name{Cantor} vorkommt) die Ordnungszahlen auszuschalten gestattet, und dieser Tendenz folgt auch unsere Darstellung, indem sie den \emph{Kern} \(A_k\), der bei \Name{Cantor} als Endglied einer wohlgeordneten Reihe von Mengen erscheint, mit einem Schlage als größte insichdichte Teilmenge von \(A\) definiert. Dennoch werden die Ordnungszahlen ihren Platz in der Punktmengentheorie behaupten, aus historischen und sachlichen Gründen. Sie ermöglichen eine feinere Analyse der Struktur gegebener Mengen durch Unterscheidung von Häufungspunkten verschieden hoher Ordnung; eine Analyse, die z. B. bei funktionentheoretischen Untersuchungen wertvolle Dienste geleistet hat (wie bei den \Name{Mittag-Leffler}schen Existenzbeweisen für Funktionen mit vorgeschriebenen singulären Stellen), freilich aber dem Mächtigkeitsproblem der Punktmengen keinen Schritt näher kommt als die andere, mehr summarische Behandlung des Unabzählbaren. Natürlich beabsichtigen wir nicht, die Theorie der Punktmengen noch einmal mit Hilfe der Ordnungszahlen aufzubauen, sondern fügen die Relation zwischen beiden in unser System ein. Um uns der \Name{Cantor}schen Theorie möglichst zu nähern, setzen wir einen Raum voraus, in dem das \emph{zweite Abzählbarkeitsaxiom} (F) gilt, bemerken aber, daß unsere Betrachtung sich auch ohne diese Annahme durchführen ließe (die niedrigste Mächtigkeit \(\aleph_\sigma\) eines Systems von Umgebungen, mit dem das ursprünglich gegebene System der \(U_x\) gleichwertig ist, würde dann die Rolle spielen, die in der folgenden Darstellung die Kardinalzahl \(\aleph_0\) spielt).

Unter der genannten Voraussetzung haben wir folgenden grundlegenden Satz:

I. \emph{Eine auf- oder absteigend wohlgeordnete Menge verschiedener Gebiete oder abgeschlossener Mengen ist höchstens abzählbar.}

Der Satz enthält vier Behauptungen.

Erstens sei eine aufsteigend wohlgeordnete Menge von Gebieten \NFolio{276}gegeben, d. h. den Ordnungszahlen \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \xi,\penalty300  \ldots\) (\(\xi<\lambda\)), deren Menge wir wie früher mit \(W(\lambda)\) oder kürzer \(W\) bezeichnen, seien Gebiete \(G_0,\penalty300  G_1,\penalty300  \ldots,\penalty300  G_\xi,\penalty300  \ldots\) zugeordnet und zwar
\[G_\xi\subset G_\eta\text{ für }\xi<\eta.\]
Die Behauptung lautet, daß \(W\) höchstens abzählbar ist (also \(\lambda<\omega_1\), \(\lambda\) eine endliche oder zu \(Z(\aleph_0)\) gehörige Zahl). Es genügt offenbar, den Beweis für den Fall zu führen, daß \(W\) kein letztes Element hat (\(\lambda\) Limeszahl).

Stellen wir nach der Formel
\[G=\gS(U_m,U_n,\ldots)\]
jedes Gebiet als Summe der in ihm enthaltenen Umgebungen dar. Ist \(G\subset G'\), so sind alle Summanden von \(G\) auch Summanden von \(G'\), nicht aber umgekehrt; es gibt also mindestens ein \(U_n\), das in \(G'\) enthalten ist, in \(G\) aber nicht. Danach ordnen wir jedem Index \(\xi\) ein \(U_n=V_\xi\) zu, das in \(G_{\xi+1}\) enthalten ist, in \(G_\xi\) aber nicht. Für \(\xi<\eta\) sind dann \(V_\xi\) und \(V_\eta\) verschieden; denn es ist \(V_\xi\subseteqq G_{\xi+1}\subseteqq G_\eta\), während \(V_\eta\) in \(G_\eta\) nicht enthalten ist. Da die Menge aller verschiedenen Umgebungen nach (F) abzählbar, die Menge der \(V_\xi\) also höchstens abzählbar ist, so ist die Menge der \(G_\xi\) auch nur höchstens abzählbar.

Handelt es sich zweitens um eine absteigend wohlgeordnete Menge von Gebieten, also
\[G_\xi\supset G_\eta\text{ für }\xi<\eta,\]
so sei jetzt umgekehrt \(V_\xi\) ein \(U_n\), das in \(G_\xi\) enthalten ist, in \(G_{\xi+1}\) aber nicht. Für \(\xi<\eta\) ist \(V_\eta\subseteqq G_\eta\subseteqq G_{\xi+1}\), während \(V_\xi\) in \(G_{\xi+1}\) nicht enthalten ist, also \(V_\xi\neq V_\eta\) und weiter wie oben.

Geht man zu den \emph{Komplementen} über, so entspricht einer auf- oder absteigenden Menge von Gebieten eine ab- oder aufsteigende Menge von abgeschlossenen Mengen, womit der Satz I vollständig bewiesen ist.

Der Satz gilt auch für Relativgebiete und relativ abgeschlossene Teilmengen einer Menge \(M\); denn entwickelt man die Relativtheorie (\Go{de-K7-6}{Kap. VII, § 6}) für \(M\) als umfassenden Raum, so sind die in Frage kommenden Relativumgebungen die Mengen \(\gD(M,\penalty300 U_1),\penalty300  \gD(M,\penalty300 U_2),\penalty300  \ldots\) und die verschiedenen unter ihnen bilden ein höchstens abzählbares System. Also:

II. \emph{Eine auf- oder absteigend wohlgeordnete Menge verschiedener Relativgebiete von \(M\) oder verschiedener in \(M\) abgeschlossener Mengen ist höchstens abzählbar.}

Bezeichnen wir die fraglichen Mengen mit \(A_\xi\) und lassen jetzt nur die Voraussetzung ihrer Verschiedenheit fallen, ersetzen also die \NFolio{277}Relationen \(A_\xi\subset A_\eta\), \(A_\xi\supset A_\eta\) resp. durch \(A_\xi\subseteqq A_\eta\), \(A_\xi\supseteqq A_\eta\), so folgt, daß im Falle einer unabzählbaren Menge \(W(\lambda)\) von Indices (also für \(\lambda\geqq\omega_1\)) höchstens abzählbar viele \(A_\xi\) von einander verschieden sein können. Es gibt also eine Ordnungszahl \(\eta<\omega_1\) derart, daß
\[A_\eta=A_{\eta+1}=\ldots=A_\zeta=\ldots\quad(\zeta>\eta),\]
d. h. es wird nach einer \emph{höchstens abzählbaren} Menge von Schritten eine \emph{letzte Menge} \(A_\eta\) in dem Sinne erreicht, daß alle folgenden mit ihr übereinstimmen.

Hiervon machen wir folgende Anwendung. Vermöge irgend eines Gesetzes sei jeder Menge \(M\) eine \emph{in} \(M\) \emph{abgeschlossene} Menge \(\varphi(M)\) zugeordnet. Für alle endlichen oder abzählbaren Ordnungszahlen \(\xi<\omega_1\) definieren wir dann durch Induktion eine Menge \(A_\xi\) folgendermaßen:

\emph{\(A_0\) sei eine beliebig gegebene Menge \(A\), und für \(\eta>0\) sei}
\[A_\eta=\gD_\xi\varphi(A_\xi)\quad(\xi<\eta).\tag{1}\]
Ähnlich wie bei den durch Iteration definierten Normalfunktionen (\Go{de-f-116}{S. 116}) erkennt man sofort: für \(\xi<\eta\) ist
\[\varphi(A_\eta)\subseteqq A_\eta\subseteqq\varphi(A_\xi)\subseteqq A_\xi,\]
die \(A_\xi\) und \(\varphi(A_\xi)\) bilden also eine absteigend wohlgeordnete Reihe von (nicht notwendig verschiedenen) Mengen. Daraus folgt, daß
\[A_{\xi+1}=\varphi(A_\xi),\tag{2}\]
also
\[A_\eta=\gD_\xi A_{\xi+1}\quad(\xi<\eta)\]
und für eine Limeszahl \(\eta\) auch
\[A_\eta=\gD_\xi A_\xi\quad(\xi<\eta)\tag{3}\]
ist; die ersten dieser Mengen sind
\[\begin{aligned}&A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots\\&A_\omega=\gD(A_0,A_1,A_2,\ldots),\quad A_{\omega+1}=\varphi(A_\omega),\ldots.\end{aligned}\]

Durch Induktion folgt aus (1), daß alle diese Mengen in \(A\) \emph{abgeschlossen} sind; denn ist \(A_\xi\) in \(A\) abgeschlossen, so ist \(\varphi(A_\xi)\) in \(A_\xi\), also auch in \(A\) abgeschlossen, und \(A_\eta\) als Durchschnitt solcher Mengen ebenfalls.

Nach II wird nun eine letzte (kleinste) Menge \(A_\eta\) erreicht, mit der alle folgenden übereinstimmen, und zwar geschieht dies bereits, wenn \(A_\eta=A_{\eta+1}\); wir verstehen unter \(\eta\) die kleinste Zahl\Fn{Wenn \(A_\eta=0\) und \(A\) eine abgeschlossene kompakte Menge ist, so ist \(\eta\) keine Limeszahl. Das folgt aus dem \Name{Cantor}schen Durchschnittssatz (\Go{de-K7-4}{Kap. VII, § 4}, I) unter Berücksichtigung, daß \(\eta\) als Limeszahl mit \(\omega\) konfinal wäre.}, für die \NFolio{278}diese Gleichung besteht, so daß, für \(\xi<\eta\), \(A_\xi\supset A_{\xi+1}\) ist. Setzen wir noch
\[R_\xi=A_\xi-A_{\xi+1}=A_\xi-\varphi(A_\xi),\tag{4}\]
so gilt die Zerlegung
\[A=\sum_\xi R_\xi+A_\eta\quad(\xi<\eta).\tag{5}\]
Denn ein Punkt von \(A\) gehört entweder zu \(A_\eta\) oder nicht; im letzten Fall sei \(A_\zeta\) (\(\zeta\leqq\eta\)) die Menge mit kleinstem Index, der er nicht angehört. Dann ist \(\zeta>0\) und nach (3) keine Limeszahl; setzen wir also \(\zeta=\xi+1\) (\(\xi<\eta\)), so gehört der fragliche Punkt noch zu \(A_\xi\), aber nicht mehr zu \(A_{\xi+1}\), sondern also zu \(R_\xi\).

\Figs{\HF{9}}
\emph{Erstes Beispiel: Kohärenzen.} Es sei
\[\varphi(M)=\gD(M,M_\beta)=M_h\tag{A}\]
die Menge der zu \(M\) gehörigen Häufungspunkte von \(M\); das ist, da \(M_\beta\) abgeschlossen ist, eine in \(M\) abgeschlossene Menge, die G. \Name{Cantor} die (erste) \emph{Kohärenz} von \(M\) genannt hat. Die Differenz
\[M-\varphi(M)=M_j=M_\alpha-M_\beta\]
ist die Menge der isolierten Punkte von \(M\), also höchstens abzählbar und übrigens eine Differenz abgeschlossener Mengen (die \emph{Adhärenz} von \(M\)). Dieser Prozeß führt also, jedesmal durch Abspaltung der isolierten Punkte, zu den Kohärenzen
\[A_0=A,\quad A_1=A_h,\quad A_2=A_{hh},\quad A_3=A_{hhh},\ldots,\]
dann zu
\[A_\omega=\gD(A,A_h,A_{hh},\ldots),\quad A_{\omega+1}=A_{\omega h},\ldots\]
und so fort bis zur \emph{letzten Kohärenz} \(A_\eta\), die mit \(A_{\eta+1}=A_{\eta h}\) übereinstimmt, also \emph{insichdicht} (aber eventuell Null) ist. \emph{Diese letzte Kohärenz ist der Kern von \(A\)}, d. h. die größte insichdichte Teilmenge von \(A\) oder, wie wir sie erklärt hatten, die Summe aller insichdichten Teilmengen von \(A\). Denn eine insichdichte Teilmenge von \(M\) ist auch Teilmenge von \(M_h\); eine insichdichte Teilmenge von \(A\) gehört also, wie sofort folgt, allen Kohärenzen an, und \(A_k\) ist demgemäß in \(A_\eta\), aber \(A_\eta\) als insichdichte Menge auch in \(A_k\) enthalten. In der Zerlegung (5) ist also \(A_\eta\) der Kern, der andere Bestandteil oder die Summe der Adhärenzen
\[\sum R_\xi=\sum A_{\xi j}=A_s\]
der separierte Bestandteil von \(A\), und wir sehen, wie diese von \NFolio{279}uns mit einem Schlage\Fn{Dafür haben wir, wie eingangs bemerkt wurde, hier eine feinere Zergliederung der Menge \(A\) und ihres separierten Bestandteils \(A_s\); man kann die Mengen nach dem Index \(\eta\) der letzten Kohärenz klassifizieren u. dgl.} definierten Mengen auch durch sukzessive (aber ins Unendliche fortgesetzte) Abspaltung der isolierten Punkte erhalten werden können. Aus der letzten Formel schloß auch G. \Name{Cantor}, was wir schon anderweitig wissen, daß \(A_s\) höchstens abzählbar ist, da \(A_s\) als Summe von höchstens abzählbar vielen isolierten, also höchstens abzählbaren Mengen \(R_\xi\) erscheint.

Ist die Menge \(A\) speziell \emph{abgeschlossen}, so gehen die Kohärenzen in die \emph{Ableitungen}
\[A_0=A,\quad A_1=A_\beta,\quad A_2=A_{\beta\beta},\ldots\]
über und man gelangt zu einer \emph{letzten Ableitung} \(A_\eta\), die den (in diesem Falle perfekten) Kern \(A_k\) darstellt.

Betrachten wir von einer beliebigen Menge \(A\) und zugleich von \(B=A_\alpha\) die Kohärenzen
\[\begin{aligned}&A_0=A,\quad A_1=A_h,\quad A_2=A_{hh},\ldots,\\&B_0=B,\quad B_1=B_h,\quad B_2=B_{hh},\ldots;\end{aligned}\]
die letzteren sind die Ableitungen von \(B\), also wegen \(B_\beta=A_{\alpha\beta}=A_\beta\) auch von \(A\), d. h.
\[B_1=A_\beta,\quad B_2=A_{\beta\beta},\ldots.\]
Die letzte \emph{Kohärenz} von \(A\) ist der Kern \(A_k\), die letzte \emph{Ableitung} von \(A\) der Kern \(B_k\), wobei \(A_k\subseteqq B_k\). Das Verschwinden der letzten Ableitung zieht das der letzten Kohärenz nach sich, aber nicht umgekehrt.

Ist z. B. (wie \Go{de-f-255}{S. 255}) \(A\) eine isolierte ebene Menge, deren Ableitung die Abszissenachse oder sonst eine perfekte Menge ist, so ist schon die erste Kohärenz \(A_h=0\), während alle Ableitungen \(A_\beta=A_{\beta\beta}=\ldots\) von Null verschieden sind.

Daß es wirklich Mengen gibt, deren letzte Kohärenz \(A_\eta\) erst nach einer unendlichen Reihe von Schritten und sogar mit beliebig großem Index \(\eta\) (\(<\omega_1\)) erreicht wird, lehren die \emph{wohlgeordneten linearen} Mengen (Mengen reeller Zahlen). Eine Menge reeller Zahlen ist, der Größe nach, eine geordnete Menge; nach \Go{de-K4-7}{Kap. IV, § 7}, I gibt es in der dichten Menge aller reellen Zahlen abzählbare Mengen von beliebigem, insbesondere wohlgeordnetem Typus. Umgekehrt ist übrigens eine wohlgeordnete Menge \(A=\{a_1,a_2,\ldots\}\) reeller Zahlen höchstens abzählbar, da die zugehörigen Halbgeraden (\(x\geqq a_1, x\geqq a_2, \ldots\)) eine absteigende Reihe abgeschlossener Mengen bilden. Beschränken wir uns zur Vermeidung von Ausnahmefällen auf Mengen \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_\lambda\}\) mit letztem Element; \(A\) ist mit der \NFolio{280}Menge \(W=\{1,\penalty300 2,\penalty300 \ldots,\penalty300 \lambda\}\) ähnlich.\Fn{Für \(\lambda=0\) verstehen wir unter \(W\) und \(A\) die Nullmenge, wie im Folgenden zu beachten ist.} Dann ist \(A_\beta\) mit der Menge der in \(W\) enthaltenen Limeszahlen ähnlich. Denn ist \(x\) (\(\leqq a_\lambda\)) eine Häufungszahl von \(A\), und \(\eta\) der kleinste Index, für den \(x\leqq a_\eta\), also \(a_\xi<x\leqq a_\eta\) für \(\xi<\eta\), so muß \(\eta\) Limeszahl und \(x\) mit der kleinsten Zahl \(x_\eta\), die alle \(a_\xi\) übertrifft, identisch sein. Die Menge der in \(W\) enthaltenen Limeszahlen ist nun \(W_1=\{\omega 1,\penalty300 \omega 2,\penalty300 \ldots,\penalty300 \omega\mu\}\), wobei \(\mu\) die durch \(\omega\mu\leqq\lambda<\omega(\mu+1)\) bestimmte Zahl ist (\Go{de-K5}{Kap. V}, \Go{de-f-109}{S. 109}), und \(A_\beta=\{x_{\omega 1},\penalty300 x_{\omega 2},\penalty300 \ldots,\penalty300 x_{\omega\mu}\}\) ist mit \(W_1\) oder \(W'=\{1,\penalty300 2,\penalty300 \ldots,\penalty300 \mu\}\) ähnlich; für \(\mu=0\) verschwinden alle diese Mengen. Umgekehrt kann man hiernach, bei vorgeschriebenem \(\mu\), eine mit \(W'\) ähnliche \emph{abgeschlossene} lineare Menge \(A_\beta\) konstruieren (indem man z. B. \(\lambda=\omega\mu\) wählt); demgemäß wollen wir sogleich \(A\) als abgeschlossen annehmen, und \(A_\beta=\{a_{\omega 1},\penalty300 a_{\omega 2},\penalty300 \ldots,\penalty300 a_{\omega\mu}\}\) ist dann die Menge derjenigen \(a\), deren Indices Limeszahlen sind oder die Menge \(W_1\) durchlaufen. Schreibt man dafür \(A_\beta=\{b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_\mu\}\), so ist \(A_{\beta\beta}=\{b_{\omega 1},\penalty300 b_{\omega 2},\penalty300 \ldots,\penalty300 b_{\omega\nu}\}\) die Menge derjenigen \(b\), deren Indices Limeszahlen sind, oder derjenigen \(a\), deren Indices Vielfache von \(\omega^2\) sind, d. h. die Menge \(W_2=\{\omega^2 1,\penalty300 \omega^2 2,\penalty300 \ldots,\penalty300 \omega^2\nu\}\) durchlaufen; hier ist \(\nu\) durch \(\omega^2\nu\leqq\lambda<\omega^2(\nu+1)\) bestimmt. Allgemein behaupten wir: \emph{die \(\xi^{\text{te}}\) Ableitung \(A_\xi\) ist die Menge derjenigen \(a\), deren Indices Vielfache von \(\omega^\xi\) sind}, also die Menge
\[W_\xi=\{\omega^\xi 1,\omega^\xi 2,\ldots,\omega^\xi\lambda_\xi\}\]
durchlaufen, wo \(\omega^\xi\lambda_\xi\leqq\lambda<\omega^\xi(\lambda_\xi+1)\) ist: für \(\lambda_\xi=0\) verschwinden \(W_\xi\) und \(A_\xi\). Diese Behauptung ist durch Rekursion leicht zu beweisen: ihre Übertragbarkeit von \(\xi\) auf \(\xi+1\) liegt auf der Hand, und für eine Limeszahl \(\eta\) ist \(W_\eta=\gD_\xi W_\xi\), d. h. eine Zahl, die gleichzeitig Vielfaches aller \(\omega^\xi\) (für \(\xi<\eta\)) ist, ist auch Vielfaches von \(\omega^\eta\) (ist \(\alpha=\omega^\eta\beta+\gamma\), \(\gamma<\omega^\eta\), so kann nicht stets \(\gamma\geqq\omega^\xi\) sein; ist also \(\gamma<\omega^\xi\) für irgend ein \(\xi\), so ist \(\alpha=\omega^\xi\cdot\omega^{-\xi+\eta}\beta+\gamma\) durch \(\omega^\xi\) nur teilbar für \(\gamma=0\), d. h. \(\alpha\) ist, wenn durch alle \(\omega^\xi\), auch durch \(\omega^\eta\) teilbar).

Danach hat z. B. für \(\lambda\geqq\omega^\xi\) die Menge \(A\), vom Typus \(\lambda+1\), eine \(\xi^{\text{te}}\) Ableitung, die sicher nicht verschwindet; andererseits ist für \(\omega^\eta>\lambda\) die \(\eta^{\text{te}}\) Ableitung Null, und die letzte Ableitung Null wird also erst für einen Index \(>\xi\) erreicht. Für \(\lambda=\omega^\xi\) besteht \(A_\xi\) aus \(a_\lambda\) allein, und die nächste Ableitung \(A_{\xi+1}\) ist Null.

\emph{Zweites Beispiel: Residuen.} Es sei
\[\psi(M)=M_\alpha-M\] \NFolio{281}die Menge der nicht zu \(M\) gehörigen Häufungspunkte von \(M\) (der Rand des Komplements \(E-M\)) und
\[\varphi(M)=\psi\left(\psi(M)\right)\tag{B}\]
die durch zweimalige Anwendung von \(\psi\) entstehende Menge. Während \(\psi(M)\) zu \(M\) fremd ist, ist \(\varphi(M)\) eine \emph{in \(M\) abgeschlossene} Menge; denn setzt man
\[\psi(M)=N,\quad\varphi(M)=M',\]
also
\[M_\alpha=M+N,\quad N_\alpha=M'+N,\]
so ist \(N\subseteqq M_\alpha\), also \(N_\alpha\subseteqq M_\alpha\), folglich \(M'\subseteqq M\) und
\[M'=\gD(M,N_\alpha).\]
Wir bemerken noch, daß wieder wie bei dem vorigen Prozeß
\[M-\varphi(M)=M_\alpha-N_\alpha\]
eine \emph{Differenz abgeschlossener Mengen} ist, die aber nicht mehr endlich oder abzählbar zu sein braucht.

Nach Definition ist \(\psi(M)\subseteqq M_\beta\), also \(\varphi(M)\subseteqq M_{\beta\beta}\) und jedenfalls \(\varphi(M)\subseteqq M_h\); auch dieser Prozeß befreit \(M\) also von den isolierten Punkten. Aber er ist im allgemeinen viel energischer als die Kohärenzbildung, indem er z. B. auch alle inneren Punkte abspaltet. Denn \(\psi(M)\) ist in der \emph{Grenze} \(M_g\), \(\varphi(M)\) in deren Ableitung enthalten; da \(M_g\) abgeschlossen ist, so ist auch \(\varphi(M)\subseteqq M_g\), also \(\varphi(M)\subseteqq M_r\). Eine abgeschlossene Menge oder ein Gebiet wird durch diesen Prozeß sofort auf Null reduziert. Wir wollen \(\varphi(M)\) das (erste) \emph{Residuum} von \(M\) nennen.

Definieren wir, wie oben, von einer beliebigen Menge \(A\) ausgehend die Reihe der Residuen
\[A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots,\]
so gelangen wir wieder für einen Index \(\eta<\omega_1\) zu einem \emph{letzten Residuum} \(A_\eta\), für welches also \(A_\eta=\varphi(A_\eta)\). Diese Menge, die wir in ihrer Abhängigkeit von \(A\) mit \(A_l\) bezeichnen wollen, ist nach dem Gesagten \emph{insichdicht} (also \(A_l\subseteqq A_k\)) und eine \emph{Randmenge}. Wenn sie Null ist, wollen wir \(A\) \emph{reduzibel}\Fn{G. \Name{Cantor} bezeichnet, in viel engerem Sinne, als „reduktible“ Menge den separierten Bestandteil einer abgeschlossenen Menge.} nennen. Nach (5) setzt sich \(A\) aus \(A_l\) und einer Summe von höchstens abzählbar vielen Differenzen (\(R_\xi\)) abgeschlossener Mengen zusammen; eine reduzible Menge ist selbst eine solche Summe.

Zu den reduziblen Mengen gehören die separierten, aber noch viele andere, so die abgeschlossenen Mengen und die Gebiete. Allgemein sind alle Mengen, \emph{die aus abgeschlossenen Mengen} \NFolio{282}\emph{durch wiederholte Differenzbildung entstehen}, d. h. die Mengen des kleinsten Körpers über dem Ring der abgeschlossenen Mengen (\Go{de-K1-7}{Kap. I, § 7}) \emph{reduzibel}, und zwar wird hier das letzte Residuum \(A_\eta=0\) schon nach einer endlichen Zahl von Schritten erreicht (\(\eta<\omega\)). In der Tat läßt sich nach der zitierten Stelle eine solche Menge \(A\) als Differenzenkette
\[A=P_1-P_2+P_3-P_4+\ldots\]
mit endlicher Gliederzahl \(n\) darstellen, wo \(P_1\supseteqq P_2\supseteqq\ldots\supseteqq P_n\) abgeschlossene Mengen sind. Schneiden wir mit \(A_\alpha\), so entsteht nach dem distributiven Gesetz
\[A=\gD(A,A_\alpha)=Q_1-Q_2+Q_3-Q_4+\ldots,\]
wobei \(Q_m=\gD(P_m,A_\alpha)\) wieder abgeschlossen ist. Überdies ist \(A\subseteqq P_1\), \(A_\alpha\subseteqq P_1\), also \(Q_1=A_\alpha\), und nach der Bedeutung der Differenzenketten
\[\psi(A)=A_\alpha-A=Q_2-Q_3+Q_4-\ldots\]
eine Differenzenkette von \(n-1\) Gliedern (oder weniger, falls etwaige verschwindende weggelassen werden). Der nächste Schritt gibt \(\varphi(A)\) als Differenzenkette von höchstens \(n-2\) Gliedern, sodaß in der Reihe der Residuen nach endlicher Zahl von Wiederholungen die Null auftritt. Umgekehrt, eine reduzible Menge mit endlichem Index des letzten Residuums ist eine Summe von endlich vielen Mengen \(R_\xi\), also dem genannten Körper angehörig.

Um noch weitere reduzible Mengen festzustellen, bemerken wir: ist \(M\) in \(A\) \emph{abgeschlossen, so ist auch \(\psi(M)\) in \(\psi(A)\) und \(M_l\) in \(A_l\) abgeschlossen.} Denn es ist
\[\psi(M)=M_\alpha-M=\gD(M_\alpha,A_\alpha-A)\]
in \(\psi(A)\) abgeschlossen, weiter \(\psi\psi(M)=\varphi(M)\) in \(\psi\psi(A)=\varphi(A)\) abgeschlossen, also, wie durch Induktion unmittelbar folgt, jedes Residuum \(M_\xi\) in dem entsprechenden Residuum \(A_\xi\) abgeschlossen. Demnach ist \emph{jede in einer reduziblen Menge abgeschlossene Menge selbst reduzibel.} Für beliebige Teilmengen gilt dies nicht; sonst wäre, da der Raum \(E\) reduzibel ist, überhaupt jede Menge reduzibel, während z. B. die Menge \(R\) der rationalen Punkte des euklidischen Raumes mit \(\varphi(R)\) und daher mit \(R_l\) übereinstimmt.

Ist \(M\) in \(A\) abgeschlossen und \(M=\varphi(M)\), so ist \(M=M_l\) in \(A_l\) abgeschlossen; demnach ist das letzte Residuum \(A_l\) die \emph{größte in \(A\) abgeschlossene Teilmenge}, für die \(M=\varphi(M)\).

Ist \(A+B=C\) abgeschlossen und \(M\) in \(A\) abgeschlossen, so ist \(\psi(M)=\gD(M_\alpha,B)\) in \(B\) abgeschlossen. Also ist \(\psi(A_l)\) in \(B\) abgeschlossen, und da \(\varphi\psi(A_l)=\psi\psi\psi(A_l)=\psi\varphi(A_l)=\psi(A_l)\), so ist \(\psi(A_l)\) auch in \(B_l\) und ebenso \(\psi(B_l)\) in \(A_l\) abgeschlossen; andererseits aber \NFolio{283}ist auch \(\psi\psi(A_l)\) in \(\psi(B_l)\) oder \(A_l\) in \(\psi(B_l)\) abgeschlossen, also endlich
\[A_l=\psi(B_l),\quad B_l=\psi(A_l).\]
Demnach ist \emph{das Komplement einer reduziblen Menge in einer abgeschlossenen Menge selbst reduzibel.} Z. B. sind die Mengen \(A\), \(E-A\) und \(\psi(A)\) gleichzeitig reduzibel oder nicht.

Wir deuten noch an, wie man das letzte Residuum analog zur letzten Kohärenz ohne Ordnungszahlen einführen kann. Legt man eine beliebige, aber festgewählte Menge \(A\) und ihr Komplement \(B=E-A\) zugrunde und definiert die Funktion \(\chi(M)\) durch
\[N=\gD(M_\alpha,B),\quad\chi(M)=\gD(N_\alpha,A),\]
so ist \(\chi(M)\) mit \(M\) \emph{kogredient} (d. h. für \(M_1\subseteqq M\) auch \(\chi(M_1)\subseteqq\chi(M)\), was für \(\varphi(M)\) nicht zutrifft). Daraus geht unmittelbar hervor, daß eine Summe beliebig vieler Mengen \(M\), für die \(M\subseteqq\chi(M)\), wieder dieselbe Eigenschaft hat, genau wie sich die Insichdichtheit von beliebig vielen Mengen auf ihre Summe überträgt, und daß man daraufhin \emph{die größte Teilmenge \(M\) von \(A\)} von dieser Eigenschaft definieren kann. Das ist aber das letzte Residuum, wie sich leicht zeigen läßt, wenn man beachtet, daß, für jede in \(A\) abgeschlossene Menge \(M\), \(\chi(M)=\varphi(M)\) ist.

Um auch Mengen mit beliebig hohem Index des letzten Residuums zu bilden, verstehen wir unter \(M\) eine separierte abgeschlossene Menge (z. B. eine wohlgeordnete abgeschlossene Menge reeller Zahlen, \Go{de-f-280}{S. 280}), unter \(M_\xi\) ihre Ableitungen und unter
\[\begin{aligned}A&=(M-M_1)+(M_2-M_3)+\ldots+(M_\omega-M_{\omega+1})+\ldots\\&=\sum_\xi(M_{2\xi}-M_{2\xi+1})\end{aligned}\]
die Summe ihrer Adhärenzen gerader Ordnung. Setzen wir
\[A=M-B=(M-M_1)+A';\]
da \(M-M_1\subseteqq A\subseteqq M\) und die Menge \(M-M_1=M_j\) der isolierten Punkte von \(M\) in \(M\) dicht ist (\Go{de-f-255}{S. 255}), so ist auch \(A\) in \(M\) dicht und \(A_\alpha=M\), folglich
\[\psi(A)=M-A=B=M_1-A'.\]
Weiter ist \(M-M_1\subseteqq A\subseteqq(M-M_1)+M_2\), also \(M_1-M_2\subseteqq B\subseteqq M_1\) und auf Grund derselben Schlußweise
\[\psi(B)=M_1-B=A'\]
oder
\[\varphi(A)=(M_2-M_3)+(M_4-M_5)+\ldots.\]
Hieraus folgt durch Induktion, daß das \(\xi^{\text{te}}\) Residuum von \(A\)
\[A_\xi=\sum_\eta(M_{2\eta}-M_{2\eta+1})\quad(\eta\geqq\xi)\] \NFolio{284}und von Null verschieden ist, sobald die \(2\xi^{\text{te}}\) Adhärenz von \(M\) nicht verschwindet, was sich ja für beliebig großes \(\xi\) erreichen ließ (\Go{de-f-280}{S. 280}); das letzte Residuum \(A_\eta\) ist Null. Weiteres über reduzible Mengen s. Anhang.

\emph{Drittes Beispiel: Komponenten.} Unter \(\varphi(M)\) verstehen wir jetzt, wenn \(M\) eine nichtverschwindende, unzusammenhängende Menge ist, eine nichtverschwindende in \(M\) abgeschlossene Menge, deren Komplement \(M-\varphi(M)\) ebenfalls in \(M\) abgeschlossen und von Null verschieden ist; ist \(M\) zusammenhängend oder Null, so sei \(\varphi(M)=M\). Die Reihe
\[A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots\]
führt dann zu einer letzten Menge \(A_\eta=\varphi(A_\eta)\), die entweder zusammenhängend oder Null ist. Ist sie zusammenhängend, so ist sie eine \emph{Komponente} von \(A\); denn da eine Komponente von \(M\) entweder \(\subseteqq\varphi(M)\) oder \(\subseteqq M-\varphi(M)\) ist, so muß diejenige Komponente \(C\) von \(A\), die mit \(A_\eta\), also mit sämtlichen \(A_\xi\) Punkte gemeinsam hat, in allen \(A_\xi\) enthalten sein, woraus gleichzeitig \(C\subseteqq A_\eta\) und \(C\supseteqq A_\eta\), also \(C=A_\eta\) folgt. Der Fall \(A_\eta=0\) kann (falls \(A\) nicht verschwindet) nur für eine Limeszahl \(\eta\) eintreten und läßt sich durch die Vorschrift verhindern, daß jedes \(A_\xi\) einen gegebenen Punkt \(a\) von \(A\) enthalten soll; er tritt sicher, bei beliebiger Wahl unter den möglichen Mengen \(A_\xi\), nicht ein, wenn die Menge \(A\) abgeschlossen, kompakt und von Null verschieden ist.

\UnitStart{K8-5}{2}{§ 5. Mengen mit Raumcharakter}{0}
\SecTitle{§ 5. Mengen mit Raumcharakter.}
Bevor wir unsere Betrachtung weiter spezialisieren, ist es vielleicht an dieser Stelle angebracht, einige Beispiele von Mengen zu geben, deren „Punkte“ und Umgebungen von denen des euklidischen Raumes bisweilen recht verschieden sind und die trotzdem alle unsere bisherigen Voraussetzungen oder einen Teil von ihnen erfüllen. Für solche Mengen gelten also die entsprechenden Sätze unserer bisherigen Theorie. Die \emph{Deutung} dieser Sätze bedarf in jedem Einzelfall spezieller Untersuchung, auf die wir größtenteils verzichten wollen; man hat z. B. festzustellen, was die Konvergenz einer Folge (\(\lim a_n=x\) oder in einem metrischen Raume \(\lim\overline{xa_n}=0\)) besagt, unter welchen Bedingungen eine Menge kompakt ist usw.

I. \emph{Teilweise metrische Räume.}

Wir wollen \(E\) einen teilweise metrischen Raum nennen (in Analogie zu den teilweise geordneten Mengen), wenn nur einem Teil seiner Punktpaare, nicht notwendig allen, Entfernungen zugeordnet sind, die aber, soweit sie existieren, die Entfernungsaxiome (\Go{de-f-211}{S. 211}) erfüllen. Dem Dreiecksaxiom ist hierbei zweckmäßig folgende Fassung zu \NFolio{285}geben: \emph{wenn die Entfernungen \(\overline{xy}\) und \(\overline{yz}\) definiert sind, so ist auch \(\overline{xz}\) definiert und \(\leqq\overline{xy}+\overline{yz}\).} Auf Grund dieser Festsetzung haben zwei Punkte, die von einem dritten eine Entfernung haben, auch untereinander eine Entfernung; die Menge \(E(x)\) der Punkte, die von \(x\) eine Entfernung haben, ist ein metrischer Raum, und \(E\) zerfällt in eine Summe paarweise fremder metrischer Räume \(E(x)+E(y)+\ldots\). Definieren wir nun wieder eine sphärische Umgebung \(U_x\) mit dem Radius \(\varrho\) als Menge der Punkte \(y\) mit \(\overline{xy}<\varrho\), so sieht man unmittelbar, daß auch jetzt die Umgebungsaxiome erfüllt bleiben (bei (D) ist, falls \(x\), \(y\) eine Entfernung haben, der Beweis wie damals \Go{de-f-214}{S. 214}; haben \(x\), \(y\) keine Entfernung, so ist stets \(\gD(U_x,U_y)=0\)). Ebenso bleiben die Folgerungen aus dem ersten und, falls in \(E\) eine abzählbare Menge \(R\) dicht ist, auch aus dem zweiten Abzählbarkeitsaxiom richtig. Die Konvergenz einer Punktfolge \(\lim a_n=x\) hat jetzt die Bedeutung, daß für fast alle \(n\) die Entfernung \(\overline{xa_n}\) definiert ist und mit \(\frac{1}{n}\) nach Null konvergiert.

II. \emph{Adjunktion uneigentlicher Punkte.}

Wir fügen einem metrischen Raume \(E\) mit sphärischen Umgebungen \(U_x\) ein weiteres Element hinzu, das wir mit \(\infty\) bezeichnen, wodurch die Menge \(E_\infty=E+\{\infty\}\) entsteht. In dieser Menge \(E_\infty\) sollen die \(U_x\) nach wie vor die Umgebungen von Punkten \(x\) der Menge \(E\) bleiben; unter einer Umgebung \(U_\infty\) aber verstehen wir das \emph{Äußere} einer Kugel, nämlich die Menge der Punkte \(y\) mit \(\overline{ay}>\varrho\) (wo \(a\) ein fester Punkt von \(E\) und \(\varrho\) eine positive Zahl ist), nebst dem Punkte \(\infty\) selbst. In dieser Weise ergänzt ja die Funktionentheorie die gewöhnliche Ebene durch Hinzufügung des „unendlich fernen Punktes“. Man sieht, daß die Umgebungsaxiome und das erste Abzählbarkeitsaxiom erfüllt bleiben. Wenn in \(E\) eine abzählbare Menge \(R\) dicht ist, so sind diese Umgebungen wieder mit einem System solcher gleichwertig, das auch das zweite Abzählbarkeitsaxiom erfüllt, nämlich mit dem System der Umgebungen von Punkten der Menge \(R+\{\infty\}\) mit rationalen Radien.

III. \emph{Nichtarchimedische Entfernungen.}

In einer Menge \(E\) seien Entfernungen \(\overline{xy}\) definiert, die aber nicht mehr reelle Zahlen, sondern Elemente eines nichtarchimedischen Größensystems (\Go{de-K6-11}{Kap. VI, § 11}) sind, von dem wir voraussetzen wollen, daß zu jeder Größe \(\alpha\) auch der \(n^{\text{te}}\) Teil \(\frac{1}{n}\alpha\) im System vorhanden sei. Die Größen \(\overline{xy}\) sollen natürlich \(\geqq 0\) sein und die Entfernungsaxiome erfüllen. Aus der größtenteils wörtlichen Wiederholung der Überlegung in \Go{de-K7-1}{Kap. VII, § 1} erkennt man, daß die durch \NFolio{286}\(\overline{xy}<\varrho\) mit positivem \(\varrho\) definierten Umgebungen \(U_x\) wieder die Umgebungsaxiome erfüllen (die Schlüsse beruhen darauf, daß es zwischen zwei Größen \(\alpha<\beta\) des Systems eine dritte, z. B. \(\frac{1}{2}(\alpha+\beta)\) gibt). Den einfachsten Fall, den linearen Mengen entsprechend, erhalten wir, wenn wir unter \(E\) das nichtarchimedische Größensystem selbst verstehen und als Entfernung \(\overline{xy}\) den Betrag \(|x-y|\) definieren, wobei natürlich \(|\alpha|\) diejenige von den beiden Größen \(\pm\alpha\) bedeutet, die \(\geqq 0\) ist. Die Umgebung \(U_x\) mit dem Radius \(\varrho\) besteht dann aus denjenigen Punkten (Größen) \(y\), für die \(x-\varrho<y<x+\varrho\) ist.\Fn{Schließlich kann man sich hier von Metrik ganz befreien und in einer geordneten Menge \(E\) (ohne erstes und letztes Element) unter den \(U_x\) die den Punkt \(x\) enthaltenden Mittelstrecken verstehen (\Go{de-f-214}{S. 214}).}

Die Menge der positiven Größen des Systems ist, da sie nach Annahme kein kleinstes Element hat, mit dem Inversen einer regulären Anfangszahl \(\omega_\sigma\) koinitial, d. h. es gibt eine Menge positiver Größen
\[\varrho_0>\varrho_1>\varrho_2>\ldots>\varrho_\xi>\ldots\quad(\xi<\omega_\sigma),\]
zu denen keine noch kleinere positive Größe existiert.\Fn{Anders ausgedrückt: die Größe \(0\), und damit jede Größe des Systems, ist \(\omega_\sigma^*\)-Limes und zugleich \(\omega_\sigma\)-Limes.} Offenbar gilt das erste Abzählbarkeitsaxiom dann und nur dann, wenn diese Anfangszahl \(\omega_\sigma=\omega\) ist.

Nehmen wir für das Größensystem \(E\) den einfachsten Fall: es bestehe aus sämtlichen, lexikographisch geordneten Komplexen reeller Zahlen
\[x=(x_0,x_1,\ldots,x_\lambda,\ldots)\quad(\lambda<\mu)\]
mit dem wohlgeordneten Argument \(W(\mu)\), d. h. der Menge der Ordnungszahlen \(<\mu\). Die Ordnungszahl \(\mu\) ist \(>1\) vorauszusetzen, da wir für \(\mu=1\) auf die Menge der reellen Zahlen zurückkämen. Je nachdem \(\mu\) einen Vorgänger \(\mu-1\) hat oder Limeszahl ist, ist die Menge der positiven Komplexe mit \(\omega^*\) oder \(\mu^*\) koinitial; im ersten Fall nämlich mit der Menge der Komplexe, die an der letzten Stelle \(\mu-1\) eine der Zahlen \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\) und sonst lauter Nullen haben, im zweiten Fall mit der Menge derer, die nur an einer einzigen Stelle eine Eins und sonst lauter Nullen haben. Das erste Abzählbarkeitsaxiom gilt also dann und nur dann, wenn \(\mu\) einen Vorgänger hat oder mit \(\omega\) konfinal ist. --- Das zweite Abzählbarkeitsaxiom ist keinesfalls gültig, weil eine in \(E\) dichte Menge \(A\) niemals abzählbar ist. Denn \(A\) muß, für jede reelle Zahl \(x_0\), einen zwischen \((x_0,-1,\ldots)\) und \((x_0,+1,\ldots)\) liegenden, also mit \(x_0\) beginnenden Komplex enthalten und demnach mindestens von der Mächtigkeit des Kontinuums sein.

\NFolio{287}Der Leser diskutiere den Fall \(\mu=2\), wo die Komplexe \(x=(x_0,x_1)\) wieder als Punkte der Ebene gedeutet werden können, aber die Umgebungen eine ganz andere Form als gewöhnlich haben: es sind Parallelstreifen mit je einer Hälfte der einschließenden Geraden oder Strecken parallel der Achse \(x_0=0\), je nachdem der „Radius“ \(\varrho=(\varrho_0,\varrho_1)\) positives oder verschwindendes \(\varrho_0\) (im letzteren Falle positives \(\varrho_1\)) hat. Eine Gerade \(x_1=\text{const}\) hat keinen Häufungspunkt, wie im Beispiel \Go{de-K8-1}{§ 1}, (2).

IV. \emph{Der Raum mit unendlich vielen Dimensionen.}

Die Elemente der Menge \(E\) seien reelle Zahlenfolgen
\[x=(x_1,x_2,\ldots,x_n,\ldots),\]
für welche die Summe
\[x_1^2+x_2^2+\ldots+x_n^2+\ldots\]
konvergiert. Für zwei solche Folgen \(x\), \(y\) setzen wir
\[f_n(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2\]
und im Falle der Konvergenz
\[f(x,y)=\lim f_n(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots.\]

Es ist
\[\sqrt{f_n(x,y)}\leqq\sqrt{f_n(x,z)}+\sqrt{f_n(y,z)},\]
wenn die Wurzeln \(\geqq 0\) genommen werden; das ist nichts anderes als die Dreiecksrelation im euklidischen Raume \(E_n\). Insbesondere ist, wenn wir für \(z\) die Nullfolge setzen,
\[\sqrt{f_n(x,y)}\leqq\sqrt{x_1^2+x_2^2+\ldots+x_n^2}+\sqrt{y_1^2+y_2^2+\ldots+y_n^2},\]
und aus der angenommenen Konvergenz der Quadratsummen folgt
\[\sqrt{f_n(x,y)}\leqq\sqrt{x_1^2+x_2^2+\ldots}+\sqrt{y_1^2+y_2^2+\ldots},\]
daraus aber die Konvergenz der (aufsteigenden, beschränkten) Folge \(f_n(x,y)\). \(f(x,y)\) existiert also stets und aus der Dreiecksrelation für den \(E_n\) folgt durch Grenzübergang
\[\sqrt{f(x,y)}\leqq\sqrt{f(x,z)}+\sqrt{f(y,z)}.\]
Definieren wir also die Entfernung durch \(\overline{xy}=\sqrt{f(x,y)}\), so sind die Entfernungsaxiome erfüllt, und \(E\) ist ein metrischer Raum, den man nach Analogie als einen euklidischen Raum mit abzählbar vielen Dimensionen bezeichnen kann; er wird auch der \Name{Hilbert}sche Raum genannt. Die sphärischen Umgebungen seiner Punkte erfüllen also die Umgebungsaxiome.

In ihm ist eine abzählbare Menge dicht, nämlich die Menge \(R\) der Punkte
\[r=(r_1,r_2,\ldots,r_n,0,0,0,\ldots),\] \NFolio{288}die rationale und schließlich verschwindende Koordinaten haben.\Fn{Die Menge der Folgen rationaler Zahlen, ohne die letzte Bedingung, ist nicht abzählbar, sondern von der Mächtigkeit des Kontinuums (\(\aleph_0^{\aleph_0}=\aleph\)).} Denn ist \(x\) ein beliebiger Punkt und \(\varrho\) eine positive Zahl, so kann man \(n\) so wählen, daß
\[x_{n+1}^2+x_{n+2}^2+\ldots<\frac{1}{2}\varrho^2,\]
ferner wegen der Dichtigkeit der Menge der rationalen Punkte in \(E_n\) die rationalen Zahlen \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_n\) so, daß
\[(x_1-r_1)^2+(x_2-r_2)^2+\ldots+(x_n-r_n)^2<\frac{1}{2}\varrho^2.\]
Durch Addition folgt dann für \(r=(r_1,\penalty300 \ldots,\penalty300 r_n,\penalty300 0,\penalty300 0,\penalty300 \ldots)\)
\[f(x,r)<\varrho^2,\quad\overline{xr}<\varrho,\]
d. h. in jeder Umgebung \(U_x\) liegt ein Punkt von \(R\). Als metrischer Raum mit einer abzählbaren dichten Teilmenge erfüllt \(E\) also auch die beiden Abzählbarkeitsaxiome (nach Ersetzung der sphärischen Umgebungen durch gleichwertige) und alles Bisherige bleibt in Geltung.

Will man die Beschränkung auf Folgen mit konvergenter Quadratsumme vermeiden, so wird man wieder \emph{für den Fall der Konvergenz} von \(f(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots\) die Entfernung als \(\overline{xy}=\sqrt{f(x,y)}\) definieren und gelangt dadurch zu einem \emph{teilweise metrischen Raum} im Sinne von I. Alles bleibt richtig bis auf die Folgerungen aus dem zweiten Abzählbarkeitsaxiom, das hier nicht erfüllt ist.

In anderer Weise, nämlich vermöge der Definition der Entfernung durch die stets konvergente Reihe
\[\overline{xy}=\sum\frac{1}{n!}\frac{|x_n-y_n|}{1+|x_n-y_n|},\]
hat M. \Name{Fréchet} alle Folgen zu einem metrischen Raum vereinigt, in dem wieder die oben definierte abzählbare Menge \(R\) dicht ist. Eine ebenfalls zulässige Definition der Entfernung für \(x\neq y\) ist der reziproke Wert \(\frac{1}{n}\) der ersten Differenzstelle beider Zahlenfolgen; dies kann auf Elementfolgen aus einer beliebigen Menge ausgedehnt werden.

An Modifikationen und Verallgemeinerungen, die sich hier noch anschließen könnten, herrscht kein Mangel; wir schlagen dem Leser einige zur Übung vor:

Zahlenfolgen mit nur endlich vielen von Null verschiedenen Zahlen oder Punkte des \Name{Hilbert}schen Raumes mit schließlich verschwindenden Koordinaten.

Zahlenkomplexe \(x=(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_\omega,\penalty300 \ldots)\) vom Typus \(\omega_1\), unter der Bedingung, daß höchstens abzählbar viele Koordinaten von Null verschieden sind und ihre Quadratsumme konvergiert; das Quadrat der \NFolio{289}Entfernung sei wieder durch \((x_0-y_0)^2+(x_1-y_1)^2+\ldots+(x_\omega-y_\omega)^2+\ldots\) definiert. In diesem „euklidischen Raum von \(\aleph_1\) Dimensionen“ ist keine abzählbare Menge, wohl aber die Menge \(R\) der Punkte mit nur endlich vielen nichtverschwindenden, rationalen Koordinaten dicht, die hier die Mächtigkeit \(\aleph_1\) hat.

Zahlenfolgen mit kubischen Umgebungen: \(U_x\) sei die Menge der Folgen \(y\), für die die \emph{obere Schranke} der Beträge \(|x_n-y_n|\) kleiner als eine positive Zahl \(\varrho\) ist.\Fn{Wollte man diese Bedingung durch \(|x_n-y_n|<\varrho\) ersetzen, so würden die Umgebungen das Axiom (C) nicht erfüllen (\Go{de-f-213}{S. 213}).} Indem man diese Schranke, wenn sie existiert, als Entfernung \(\overline{xy}\) definiert, erhält man einen teilweise metrischen Raum mit den sphärischen Umgebungen \(U_x\). Offenbar läßt sich dies auf reelle Funktionen \(x=x(t)\) einer beliebigen Variablen übertragen. Die Elemente \(a_1, a_2, \ldots\) konvergieren nach \(x\), wenn die Funktionen \(a_1(t), a_2(t), \ldots\) gleichmäßig nach \(x(t)\) konvergieren. (Vgl. das nächste Beispiel.)

Zahlenfolgen mit „Quadern“ als Umgebungen: \(U_x\) sei durch die Ungleichungen \(|x_n-y_n|<\varrho_n\) mit positiven \(\varrho_1, \varrho_2, \ldots\) definiert. Dies läßt sich auf Elementfolgen \(x=(x_1,x_2,\ldots)\) übertragen, deren Elemente \(x_n\) beliebige topologische Räume \(E_n\) durchlaufen; ist \(U_n\) eine Umgebung von \(x_n\), so sei das Produkt \(U_1U_2\ldots\) (die Menge aller Folgen \(y=(y_1,y_2,\ldots)\), wo \(y_n\) Punkt von \(U_n\) ist) eine Umgebung von \(x\). Auch hier kann man zu Funktionen einer beliebigen Variablen übergehen.

V. \emph{Stetige Funktionen.}

Die Elemente \(x\) von \(E\) seien jetzt reelle Funktionen \(x=x(t)\) einer reellen Variablen \(t\) und im Intervall \(0\leqq t\leqq 1\) stetig. Als Entfernung definieren wir
\[\overline{xy}=\max|x(t)-y(t)|,\]
das Maximum des Betrages der Differenz beider Funktionen im Intervall. Die Entfernungsaxiome sind erfüllt, also für die sphärischen Umgebungen \(U_x\) die Umgebungsaxiome. Es existiert wieder eine in \(E\) dichte abzählbare Menge \(R\). Nach einem bekannten Satz von \Name{Weierstrass} gibt es nämlich für jede solche Funktion \(x(t)\) und jede positive Zahl \(\varrho\) ein \emph{Polynom}
\[r(t)=a_0+a_1t+\ldots+a_nt^n\]
derart, daß im ganzen Intervall \(|x(t)-r(t)|<\varrho\); und wenn ein solches überhaupt existiert, so lehrt eine leichte Überlegung, daß man seine Koeffizienten rational annehmen darf. Die abzählbare Menge \(R\) der \emph{Polynome mit rationalen Koeffizienten} ist also in \(E\) dicht; danach gelten für ein mit den sphärischen Umgebungen gleichwertiges \NFolio{290}System die beiden Abzählbarkeitsaxiome und alle bisherigen Resultate bleiben richtig.

Eine andere zulässige Definition der Entfernung ist die nichtnegative Quadratwurzel aus
\[\int_0^1[x(t)-y(t)]^2dt;\]
bezeichnen wir sie mit \(\overset{\frown}{xy}\) und die hiermit definierten sphärischen Umgebungen mit \(V_x\) (die \(U_x\) entsprechen den kubischen, die \(V_x\) den sphärischen Umgebungen des gewöhnlichen Raumes). Auf Grund einer bekannten Integralabschätzung ist für \(\overline{xy}<\varrho\) auch \(\overset{\frown}{xy}<\varrho\), also enthält jedes \(V_x\) ein \(U_x\). Umgekehrt ist aber kein \(V_x\) in einem \(U_x\) enthalten, denn das Integral kann beliebig klein und doch der Integrand an einzelnen Stellen beliebig groß werden. Die \(U_x\) und \(V_x\) sind also nicht gleichwertig und definieren verschiedene Mengen \(A_\alpha\) usw.; für beide aber bleiben alle bisherigen Sätze in Kraft, da auch bei Zugrundelegung der \(V_x\) die obengenannte Menge \(R\) in \(E\) dicht ist.

Ein weiteres Beispiel von der Art der in diesem Paragraphen behandelten lernen wir in \Go{de-K8-6}{§ 6} kennen, indem wir die Teilmengen eines metrischen Raumes als Elemente eines neuen Raumes ansehen.

\UnitStart{K8-6}{2}{§ 6. Metrische Räume: Entfernungen und Zusammenhang}{0}
\SecTitle{§ 6. Metrische Räume: Entfernungen und Zusammenhang.}
Wir halten jetzt den Zeitpunkt für gekommen, wo eine weitere Fortsetzung der Umgebungstheorie mit einer Einbuße an Einfachheit verknüpft sein würde. Insbesondere hat ein metrischer Raum etwas, was sich rein topologisch nur umständlich beschreiben läßt, nämlich die durch gleichen Radius vermittelte Beziehung zwischen den Umgebungen verschiedener Punkte. In einem metrischen Raume, den wir von nun an voraussetzen, gelten die Umgebungsaxiome und (bei Ersetzung der Umgebungen durch gleichwertige) das erste Abzählbarkeitsaxiom, während das zweite die metrischen Räume mit abzählbarer dichter Teilmenge charakterisiert.

Eine Menge \(A\) heißt \emph{beschränkt}, wenn die Entfernungen ihrer Punkte voneinander eine obere Schranke \(d(A)\) haben; diese heißt die \emph{Breite} von \(A\). Endliche Mengen sind beschränkt; auch die Nullmenge rechnen wir zu den beschränkten Mengen, ohne ihr aber eine Breite zuzuschreiben. Die Teilmengen einer beschränkten Menge sind beschränkt; eine Summe endlich vieler beschränkter Mengen ist beschränkt. Kompakte Mengen sind beschränkt, denn eine unbeschränkte Menge hat offenbar divergente Teilmengen.

\NFolio{291}Die Entfernungen \(\varrho=\overline{ab}\) der Punktpaare zweier nichtverschwindender Mengen \(A\), \(B\) haben stets eine untere Schranke, die \emph{untere Entfernung} zwischen \(A\), \(B\)
\[\delta(A,B)=\delta(B,A)\geqq 0,\]
und, falls beide Mengen beschränkt sind, eine obere Schranke, die \emph{obere Entfernung}
\[d(A,B)=d(B,A).\]
Die obere Entfernung einer Menge von sich selbst ist ihre Breite \(d(A,A)=d(A)\). Die untere und obere Schranke der Entfernungen \(\overline{ab}\), wenn \(a\) die Menge \(A\) durchläuft und \(b\) ein fester Punkt ist, bezeichnen wir mit
\[\delta(A,b)=\delta(b,A),\quad d(A,b)=d(b,A)\]
statt mit \(\delta(A,\{b\})\) usw.\Fn{Damit keine Kollision dadurch entstehe, ist wieder wie in früheren Fällen (\Go{de-f-43}{S. 43}, 85) vorauszusetzen, daß Elemente und Teilmengen von \(E\), Punkte und Punktmengen verschiedene Dinge seien, abgesehen vielleicht von Gleichungen der Form \(x=\{x\}\).}

Die oberen Abstände erfüllen die dem Dreiecksaxiom analoge Beziehung
\[d(A,B)+d(B,C)\geqq d(A,C).\tag{1}\]
Denn wählt man \(a\) und \(c\) so, daß \(\overline{ac}>d(A,C)-\varepsilon\), bei beliebig vorgeschriebenem positivem \(\varepsilon\), so ist für jeden Punkt \(b\)
\[\begin{gathered}d(A,B)+d(B,C)\geqq\overline{ab}+\overline{bc}\geqq\overline{ac}>d(A,C)-\varepsilon,\\d(A,B)+d(B,C)>d(A,C)-\varepsilon,\end{gathered}\]
und aus der letzten, für jedes positive \(\varepsilon\) gültigen Ungleichung folgt (1).

Die unteren Abstände erfüllen die Dreiecksrelation nicht (z. B. wähle man \(A\) und \(C\) mit positiver unterer Entfernung, \(B\) als eine beide Mengen treffende Menge, so daß \(\delta(A,B)=\delta(B,C)=0\), \(\delta(A,C)>0\)). Es gilt nur, wenn die mittlere Menge sich auf einen Punkt reduziert:
\[\delta(A,b)+\delta(b,C)\geqq\delta(A,C).\tag{2}\]
Denn wählt man \(a\) und \(c\) so, daß \(\overline{ab}<\delta(A,b)+\varepsilon\) und \(\overline{bc}<\delta(b,C)+\varepsilon\), so ist
\[\delta(A,b)+\delta(b,C)+2\varepsilon>\overline{ab}+\overline{bc}\geqq\overline{ac}\geqq\delta(A,C).\]
Spezialfälle von (1) und (2) sind
\[d(A,b)+\overline{bc}\geqq d(A,c),\tag{3}\]
\[\delta(A,b)+\overline{bc}\geqq\delta(A,c).\tag{4}\]
Die Formel (3) nebst der durch Vertauschung von \(b\), \(c\) entstehenden besagt, daß der Betrag der Differenz \(d(A,b)-d(A,c)\) höchstens \NFolio{292}gleich \(\overline{bc}\) ist. Wenn also \(b_n\) nach \(c\) konvergiert, so konvergiert \(d(A,b_n)\) nach \(d(A,c)\) und ebenso \(\delta(A,b_n)\) nach \(\delta(A,c)\); in der üblichen Ausdrucksweise (\Go{de-K9}{Kap. IX}) sind \(d(A,x)\) und \(\delta(A,x)\) \emph{stetige} Funktionen von \(x\).

Es ist
\[\delta(A,B)=\delta(A_\alpha,B),\quad d(A,B)=d(A_\alpha,B),\tag{5}\]
d. h. diese Entfernungen bleiben ungeändert, wenn man der Menge \(A\) ihre Häufungspunkte hinzufügt. Um dies z. B. für \(d\) zu beweisen: ist \(\varepsilon>0\) beliebig, \(x\) ein Punkt von \(A_\alpha\), \(a\) ein Punkt von \(A\) mit \(\overline{ax}<\varepsilon\), endlich \(b\) ein beliebiger Punkt von \(B\), so ist
\[\overline{xb}<\overline{ab}+\varepsilon\leqq d(A,B)+\varepsilon,\]
die \(\overline{xb}\) sind also beschränkt (d. h. mit \(A\) ist \(A_\alpha\) beschränkt) und \(d(A_\alpha,B)\leqq d(A,B)+\varepsilon\), also \(d(A_\alpha,B)\leqq d(A,B)\). Wegen \(A_\alpha\supseteqq A\) ist andererseits \(d(A_\alpha,B)\geqq d(A,B)\), also beide Zahlen gleich.

Man kann auch sagen: \(A\) und \(A'\) haben dieselben Entfernungen von \(B\), wenn \(A_\alpha=A'_\alpha\), wenn also (\Go{de-K7-8}{Kap. VII, § 8}) die Mengen \(A\), \(A'\) \emph{zu einander dicht} oder, wie wir uns damals ausdrückten, \emph{kongruent} sind (\(A\equiv A'\)). In den unteren und oberen Entfernungen kann jede Menge durch eine kongruente Menge ersetzt werden.

I. \emph{Sind die Mengen \(A\), \(B\) abgeschlossen und kompakt, so bilden die Entfernungen \(\overline{ab}\) ihrer Punktpaare eine abgeschlossene, beschränkte Zahlenmenge.}

Denn ist \(P\) diese Menge und \(\sigma\) eine \(\alpha\)-Zahl von \(P\), so gibt es eine Folge von Punktpaaren mit \(\lim\overline{a_nb_n}=\sigma\). Die Folge der \(a_n\) hat dann mindestens einen zu \(A\) gehörigen Häufungspunkt \(a\), es ist also, für eine geeignete Folge natürlicher Zahlen \(p\), \(\lim a_p=a\), und ebenso für eine geeignete Teilfolge dieser Folge \(\lim b_q=b\). Dann ist \(\sigma=\lim\overline{a_qb_q}=\overline{ab}\), \(\sigma\) ist also eine wirklich erreichte Entfernung oder eine Zahl von \(P\), womit diese Menge als abgeschlossen erkannt ist. Genau ebenso wird gezeigt, daß niemals \(\lim\overline{a_nb_n}=+\infty\) sein kann, daß also \(P\) beschränkt ist, was wir übrigens schon wissen. Insbesondere existiert also in diesem Fall ein Minimum und ein Maximum der Entfernungen
\[\min\overline{ab}=\delta(A,B),\quad\max\overline{ab}=d(A,B),\]
die Entfernungsschranken werden wirklich erreicht.

Die Voraussetzung der Kompaktheit ist ebenso wesentlich wie die der Abgeschlossenheit. Ein Hyperbelzweig und eine seiner Asymptoten sind abgeschlossen; aber die untere Entfernung Null wird nicht erreicht. Es genügt auch nicht, daß beide Mengen \NFolio{293}\emph{beschränkt} und abgeschlossen seien (vgl. \Go{de-K8-8}{§ 8}). Im \Name{Hilbert}schen Raume (\Go{de-f-287}{S. 287}) sei \(A\) die Menge der Punkte
\[\begin{aligned}a_1&=(1,0,0,0,\ldots)\\a_2&=(0,1,0,0,\ldots)\\a_3&=(0,0,1,0,\ldots)\quad\text{usw.};\end{aligned}\]
ist \(b=(\beta_1,\penalty300 \beta_2,\penalty300 \beta_3,\penalty300 \ldots)\) ein weiterer Punkt mit lauter positiven Koordinaten und \(\beta^2=\beta_1^2+\beta_2^2+\beta_3^2+\ldots\), so ist
\[\overline{a_nb}^2=1-2\beta_n+\beta^2\]
und diese Zahlen haben die obere Schranke \(1+\beta^2\), erreichen sie aber nicht. Sind die \(\beta_n\) sämtlich negativ, so erreichen die genannten Zahlen ihre untere Schranke \(1+\beta^2\) nicht. Die Menge \(A\) ist beschränkt und abgeschlossen, aber nicht kompakt (sie ist divergent).

Im Anschluß an das Bisherige erhebt sich die Frage, ob es nicht möglich ist, den (nichtverschwindenden) Teilmengen des metrischen Raumes \(E\) \emph{Entfernungen} \(\overline{AB}\) zuzuordnen, die auch ihrerseits die Entfernungsaxiome erfüllen. Hierzu eignen sich weder die unteren Entfernungen, die das Dreiecksaxiom verletzen, noch die oberen, wo \(d(A,A)\) im allgemeinen nicht Null ist. Man gelangt aber zu solchen Entfernungen in folgender Weise.

Wir betrachten den unteren Abstand \(\delta(A,b)\) und lassen \(b\) die Menge \(B\) durchlaufen. Wenn diese Abstände eine obere Schranke haben\Fn{Dazu ist die Beschränktheit von \(A\) und \(B\) nicht notwendig, wie der Fall von zwei parallelen Geraden lehrt.}, so bezeichnen wir diese mit \(\overrightarrow{AB}\); hierbei kommt es aber auf die Reihenfolge an, und die Zahlen \(\overrightarrow{AB}\) und \(\overrightarrow{BA}\) können, wenn sie beide existieren, verschieden sein. Um das Symmetrieaxiom zu sichern, definieren wir als Entfernung \(\overline{AB}\) die \emph{größere}\Fn{Auch ihr arithmetisches Mittel würde im wesentlichen dieselben Dienste leisten.} der beiden Zahlen
\[\overline{AB}=\max\overrightarrow{AB},\overrightarrow{BA},\]
vorausgesetzt, daß beide existieren.

Die Entfernung liegt offenbar zwischen der unteren und oberen Entfernung; d. h. wenn \(\overline{AB}\) existiert, so ist \(\overline{AB}\geqq\delta(A,B)\), und wenn \(d(A,B)\) existiert, so existiert auch \(\overline{AB}\leqq d(A,B)\). Zwei beschränkte Mengen haben stets eine Entfernung, zwei unbeschränkte möglicherweise, eine beschränkte und eine unbeschränkte niemals.

Wenn \(B=\{b\}\) aus einem einzigen Punkte besteht, so ist \(\overrightarrow{Ab}=\delta(A,b)\), \(\overrightarrow{bA}=d(A,b)\), also \(\overline{Ab}=d(A,b)\); die Entfernung ist in diesem Falle die obere Entfernung.

\NFolio{294}\emph{Wenn \(\overrightarrow{AB}<\varrho\), so gibt es zu jedem Punkte \(b\) einen Punkt \(a\) mit \(\overline{ab}<\varrho\); wenn es umgekehrt zu jedem Punkte \(b\) einen Punkt \(a\) mit \(\overline{ab}<\varrho\) gibt, so ist \(\overrightarrow{AB}\leqq\varrho\).} Diese leicht beweisbare Bemerkung, die auch zur Definition von \(\overrightarrow{AB}\) dienen könnte, ist für Anwendungen besonders zweckmäßig.

Wenn \(\overrightarrow{AB}\) und \(\overrightarrow{BC}\) existieren, so existiert auch \(\overrightarrow{AC}\) und es ist
\[\overrightarrow{AB}+\overrightarrow{BC}\geqq\overrightarrow{AC}.\tag{6}\]

Denn setzen wir \(\overrightarrow{AB}=\varrho\), \(\overrightarrow{BC}=\sigma\), so existiert für beliebiges positives \(\varepsilon\) zu jedem Punkt \(c\) ein Punkt \(b\) mit \(\overline{bc}<\sigma+\varepsilon\), dazu ein Punkt \(a\) mit \(\overline{ab}<\varrho+\varepsilon\), also \(\overline{ac}<\varrho+\sigma+2\varepsilon\), folglich ist
\[\overrightarrow{AC}\leqq\varrho+\sigma+2\varepsilon\text{ und }\overrightarrow{AC}\leqq\varrho+\sigma.\]

Hieraus folgt unmittelbar: wenn \(\overline{AB}\) und \(\overline{BC}\) existieren, so existiert auch \(\overline{AC}\) und es ist
\[\overline{AB}+\overline{BC}\geqq\overline{AC}.\tag{7}\]
Denn die linke Seite ist
\[\geqq\overrightarrow{AB}+\overrightarrow{BC}\geqq\overrightarrow{AC}\text{ und }\geqq\overrightarrow{CB}+\overrightarrow{BA}\geqq\overrightarrow{CA}.\]

Die Entfernungen erfüllen also das Dreiecksaxiom eines \emph{teilweise metrischen Raumes} (\Go{de-f-285}{S. 285}).

Das Koinzidenzaxiom ist zunächst nicht erfüllt; zwar ist \(\overline{AA}=0\), aber \(\overline{AB}\) kann auch noch sonst verschwinden. Die Gleichung \(\overrightarrow{AB}=0\) besagt, daß, für jeden Punkt \(b\), \(\delta(A,b)=0\) ist (oder zu jedem \(b\) gibt es bei beliebigem positivem \(\varrho\) ein \(a\) mit \(\overline{ab}<\varrho\)), d. h. daß \(b\) stets \(\alpha\)-Punkt von \(A\), \(A\) zu \(B\) \emph{dicht} ist, wovon offenbar auch die Umkehrung gilt. Also verschwindet \(\overline{AB}\) dann und nur dann, wenn \(A\) und \(B\) \emph{zu einander dicht (kongruent)} sind, woraus (nach dem Dreiecksaxiom) folgt, daß ohne Änderung der Entfernung jede Menge durch eine kongruente ersetzt werden kann. Um das Koinzidenzaxiom aufrechtzuerhalten, müssen wir also entweder kongruente Mengen als nicht verschieden ansehen (mit erweiterter Bedeutung des Begriffs Gleichheit) oder dürfen aus jeder Klasse kongruenter Mengen nur eine Menge, am einfachsten die abgeschlossene (größte) Menge der Klasse, zulassen. Wir können also sagen:

II. \emph{Die nichtverschwindenden abgeschlossenen Teilmengen eines metrischen Raumes \(E\) bilden ihrerseits einen teilweise metrischen Raum \(\mathfrak{E}\).}

Das System der \emph{beschränkten} abgeschlossenen Mengen ist einer der metrischen Teilräume, in die der Mengenraum \(\mathfrak{E}\) zerfällt. Hiervon bilden die \emph{kompakten} abgeschlossenen Mengen wieder einen metrischen Teilraum \(\mathfrak{C}\). Wenn in \(E\) eine abzählbare Menge \(R\) \NFolio{295}dicht ist, so ist auch in \(\mathfrak{C}\) eine abzählbare Menge dicht, nämlich das System der \emph{endlichen} Teilmengen von \(R\). In der Tat: ist \(A\) abgeschlossen und kompakt, \(\varrho\) eine positive Zahl, und schließen wir jeden Punkt \(a\) von \(A\) in seine Umgebung \(U_a\) mit dem Radius \(\varrho\) ein, so ist nach dem \Name{Borel}schen Satze \(A\) bereits in einer endlichen Zahl dieser Umgebungen enthalten, deren Mittelpunkte \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_n\) sein mögen. Zu jedem dieser Punkte \(a_i\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n\)) gibt es einen Punkt \(r_i\) von \(R\) mit \(\overline{a_ir_i}<\varrho\); die Punkte \(r_i\) bilden eine endliche Teilmenge \(R_0\) von \(R\). Zu jedem Punkt \(r_i\) von \(R_0\) gibt es einen Punkt \(a_i\) von \(A\) mit \(\overline{r_ia_i}<\varrho\), also ist \(\overrightarrow{AR_0}<\varrho\). Zu jedem Punkt \(a\) von \(A\) gibt es einen Punkt \(a_i\) mit \(\overline{aa_i}<\varrho\) und einen Punkt \(r_i\) mit \(\overline{ar_i}<2\varrho\), demnach ist \(\overrightarrow{R_0A}\leqq 2\varrho\). Also ist \(\overline{AR_0}\leqq 2\varrho\), in beliebiger Nähe eines \(A\) liegt ein \(R_0\).

Im ganzen Mengenraum \(\mathfrak{E}\) ist im allgemeinen keine abzählbare Menge dicht, selbst wenn \(E\) diese Eigenschaft hat. Ist z. B. \(E\) die euklidische Ebene, so haben schon die verschiedenen Geraden durch einen Punkt paarweise keine Entfernung voneinander\Fn{Bei dieser Entfernungsdefinition konvergiert also im allgemeinen die Folge der Geraden \(y=a_nx+b_n\) nicht gegen die Gerade \(y=ax+b\), wenn \(a_n\) nach \(a\) und \(b_n\) nach \(b\) konvergiert; nur parallele Gerade haben eine Entfernung.}, und \(\mathfrak{E}\) zerfällt mindestens in \(\aleph\) verschiedene metrische Räume (übrigens auch in nicht mehr, da es überhaupt nur \(\aleph\) abgeschlossene Mengen gibt, \Go{de-K8-3}{§ 3}, IV). Eine in \(\mathfrak{E}\) dichte Menge hat daher die Mächtigkeit des Kontinuums.

Betrachten wir eine \emph{Folge von nichtverschwindenden Mengen} \(A_1, A_2, \ldots\) und erinnern uns aus \Go{de-K7-5}{Kap. VII, § 5} der beiden abgeschlossenen Limites
\[L=\overline{\Lim}\inf A_n,\quad M=\overline{\Lim}\sup A_n,\]
die wir im Falle der Gleichheit als \emph{abgeschlossenen Limes} \(L=M=\overline{\Lim}A_n\) bezeichnet haben.\Fn{Wir lassen die Striche über \(L\), \(M\) jetzt weg, da von den übrigen Limites hier nicht die Rede ist.} Andererseits sind auf Grund der Entfernungen zwischen Mengen Häufungselemente \(X\) und ein etwaiger Limes \(X\) der Mengenfolge wie gewöhnlich zu definieren, nämlich dadurch, daß, bei beliebigem \(\varrho>0\), die Ungleichung \(\overline{XA_n}<\varrho\) für unendlich viele resp. fast alle \(n\) erfüllt ist; wir wollen dabei das durch jede kongruente Menge ersetzbare \(X\) durch die Forderung der Abgeschlossenheit präzisieren. Den Zusammenhang dieser Limesbegriffe vermittelt der Satz:

III. \emph{Wenn \(\lim\overrightarrow{A_nX}=0\), so ist \(X\subseteqq L\); wenn \(\lim\overrightarrow{YA_n}=0\), so ist \(Y\supseteqq M\)} (\(X\), \(Y\) als abgeschlossen vorausgesetzt).

\NFolio{296}Denn für beliebiges positives \(\varrho\) ist, für fast alle \(n\), \(\overrightarrow{A_nX}<\varrho\), so daß es zu jedem Punkt \(x\) von \(X\) einen Punkt \(a_n\) von \(A_n\) mit \(\overline{xa_n}<\varrho\) gibt, d. h. jede Umgebung von \(x\) hat Punkte mit fast allen \(A_n\) gemein, \(x\) ist Punkt von \(L\), \(X\subseteqq L\). Andererseits sei \(m\) ein Punkt von \(M\); jede Umgebung von \(m\) hat Punkte mit unendlich vielen \(A_n\) gemein oder es gibt, für unendlich viele \(n\), einen Punkt \(a_n\) von \(A_n\) mit \(\overline{ma_n}<\varrho\). Wählt man unter diesen ein \(n\) so groß, daß \(\overrightarrow{YA_n}<\varrho\), so gibt es zu \(a_n\) einen Punkt \(y\) mit \(\overline{ya_n}<\varrho\), also \(\overline{my}<2\varrho\). Demnach ist \(m\) ein \(\alpha\)-Punkt von \(Y\); \(M\subseteqq Y_\alpha=Y\).

Ist jetzt \(X=\lim A_n\), so ist \(\lim\overline{XA_n}=0\), also nach III
\[X\subseteqq L\subseteqq M\subseteqq X,\quad L=M=X:\]

IV. \emph{Wenn die Mengenfolge nach \(X\) konvergiert, so ist \(X\) auch ihr abgeschlossener Limes.}

Umgekehrt läßt sich nicht soviel aussagen. Ist \(X\) ein Häufungselement der Mengenfolge, so gibt es nach dem hier gültigen Satz von der Trennbarkeit der Häufungspunkte (\Go{de-K8-2}{§ 2}) eine nach \(X\) konvergente Teilfolge \(A_p\), deren abgeschlossene Limites also mit \(X\) identisch sind. Daher ist (\Go{de-f-237}{S. 237}) \(L\subseteqq X\subseteqq M\), alle Häufungselemente der Folge liegen zwischen \(L\) und \(M\). \emph{Wenn insbesondere die Mengenfolge einen abgeschlossenen Limes \(L=M\) hat, so kann sie kein von diesem verschiedenes Häufungselement haben.} Aber daraus läßt sich ihre Konvergenz natürlich im allgemeinen nicht erschließen.

Es gibt aber einen Fall, wo man mehr aussagen kann, wenn nämlich die Mengen \(A_n\) Teilmengen einer und derselben \emph{kompakten} Menge sind oder, was dasselbe ist, wenn ihre Summe \(S=\gS(A_1,A_2,\ldots)\) kompakt ist. Es gilt nämlich folgendes Gegenstück zu III:

V. \emph{Wenn die Mengen \(A_n\) eine kompakte Summe haben, so ist \(\lim\overrightarrow{MA_n}=0\) und, wenn \(L\) nicht verschwindet, \(\lim\overrightarrow{A_nL}=0\).}

Mit \(S\) ist (nach \Go{de-f-234}{S. 234}) auch \(S_\alpha\) und deren Teilmengen \(L\), \(M\), \(A_n\) kompakt. \(M\) ist sicher von Null verschieden, da eine beliebige Folge von Punkten \(a_n\) aus \(A_n\) sicher einen Häufungspunkt hat, der nach Definition zu \(M\) gehört (die \(A_n\) waren ja \(\supset 0\) angenommen). Alle Entfernungen \(\overline{MA_n}\) und, wenn \(L\supset 0\), alle Entfernungen \(\overline{LA_n}\) sind vorhanden.

Wäre nun nicht \(\lim\overrightarrow{MA_n}=0\), so wäre für ein gewisses positives \(\varrho\), und für unendlich viele \(n\), \(\overrightarrow{MA_n}>\varrho\), also für geeignete Punkte \(a_n\) \(\delta(M,a_n)>\varrho\). Diese Punkte \(a_n\) haben aber einen Häufungspunkt \(m\) in \(M\), für unendlich viele von ihnen ist also \(\overline{ma_n}<\varrho\) und \(\delta(M,a_n)<\varrho\), was ein Widerspruch ist.

\NFolio{297}Wäre zweitens, für \(L\supset 0\), nicht \(\lim\overrightarrow{A_nL}=0\), so wäre für ein gewisses \(\varrho\) und, für unendlich viele \(n\), \(\overrightarrow{A_nL}>2\varrho\), also für geeignete Punkte \(l_n\) von \(L\), \(\delta(A_n,l_n)>2\varrho\). Diese Punkte \(l_n\) haben aber einen Häufungspunkt \(l\) in \(L\), und für unendlich viele von ihnen ist \(\overline{ll_n}<\varrho\), also \(\delta(A_n,l)\geqq\delta(A_n,l_n)-\overline{ll_n}>\varrho\). Dann hätte aber die Umgebung von \(l\) mit dem Radius \(\varrho\) mit unendlich vielen \(A_n\) keinen Punkt gemein, im Widerspruch zur Definition von \(L\).

Aus V folgt nun:

VI. \emph{Wenn die Mengenfolge eine kompakte Summe und einen abgeschlossenen Limes \(L=M\) hat, so konvergiert sie nach diesem.}

\emph{Beispiele} (vgl. \Go{de-K7-5}{Kap. VII, § 5}).

Die Folge \(A,\penalty300  B,\penalty300  A,\penalty300  B,\penalty300  \ldots\), wo wir \(A\) und \(B\) abgeschlossen und \(\supset 0\) voraussetzen, gibt \(L=\gD(A,B)\), \(M=\gS(A,B)\). Zur Konvergenz ist \(L=M\), \(A=B\) notwendig, aber auch hinreichend.

Im Beispiel (\(\eta\)) a. a. O. ist die Mengenfolge divergent; denn ihr einziges Häufungselement könnte nur das Paar der Halbgeraden sein, aber dieses hat von keinem \(A_n\) eine Entfernung. Man sieht hieran, daß der Satz VI nicht richtig bleibt, wenn nur die einzelnen \(A_n\) kompakt sind.

\(A_n\) sei die Ordinatenachse, gekreuzt von der horizontalen Strecke \(y=n\), \(-1\leqq x\leqq 1\). Hier ist \(L=M\) die Ordinatenachse; sie hat von jedem \(A_n\) die Entfernung \(1\); die Mengenfolge ist divergent.

\Figs{\HF{10}}
Parallele Gerade in den Abständen \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\) von einer festen Geraden konvergieren gegen diese Gerade; die einem Kreis eingeschriebenen oder umschriebenen regulären Polygone konvergieren gegen den Kreis usw.

Um noch eine Folgerung aus V zu ziehen, bemerken wir zunächst die Ungleichung
\[d(B,B')-d(A,A')\leqq\overrightarrow{AB}+\overrightarrow{A'B'},\]
die man so beweist. Man wähle, für vorgegebenes positives \(\varepsilon\), zwei Punkte \(b\), \(b'\) mit \(\overline{bb'}>d(B,B')-\varepsilon\), sodann zwei Punkte \(a\), \(a'\) mit
\[\overline{ab}<\overrightarrow{AB}+\varepsilon,\quad\overline{a'b'}<\overrightarrow{A'B'}+\varepsilon,\]
dann ist
\[\begin{gathered}\overrightarrow{AB}+\overrightarrow{A'B'}+d(A,A')+3\varepsilon\\>\overline{ab}+\overline{a'b'}+\overline{aa'}+\varepsilon\geqq\overline{bb'}+\varepsilon>d(B,B').\end{gathered}\]
Genau entsprechend folgt
\[\delta(A,A')-\delta(B,B')\leqq\overrightarrow{AB}+\overrightarrow{A'B'},\]
wenn man zuerst \(\overline{bb'}<\delta(B,B')+\varepsilon\) wählt und weiter wie soeben verfährt.

\NFolio{298}Daraus ergibt sich:

VII. \emph{Wenn die Mengen \(A_n\) und \(A_n'\) kompakte Summen haben, so ist}
\[d(M,M')\geqq\limsup d(A_n,A_n'),\quad\delta(M,M')\leqq\liminf\delta(A_n,A_n')\]
\emph{und, falls \(L\), \(L'\) nicht verschwinden,}
\[d(L,L')\leqq\liminf d(A_n,A_n'),\quad\delta(L,L')\geqq\limsup\delta(A_n,A_n').\]
Man hat nämlich
\[d(A_n,A_n')-d(M,M')\leqq\overrightarrow{MA_n}+\overrightarrow{M'A_n'}\]
und daraus (durch den Schluß von \(x_n\leqq y_n\) auf \(\limsup x_n\leqq\limsup y_n\)), weil die rechte Seite nach V den \(\lim=\limsup\) Null hat, die erste der angegebenen Formeln; genau so folgen die übrigen.

Wenn die abgeschlossenen Limites \(L=M=X\), \(L'=M'=X'\) existieren, so folgt daraus
\[d(X,X')=\lim d(A_n,A_n'),\quad\delta(X,X')=\lim\delta(A_n,A_n'),\]
z. B. für konstantes, abgeschlossenes \(A_n'=X'\)
\[d(X,X')=\lim d(A_n,X'),\quad\delta(X,X')=\lim\delta(A_n,X'),\]
oder, wenn man beide Mengenfolgen identifiziert (\(A_n'=A_n\)),
\[d(X)=\lim d(A_n),\]
die Breite von \(A_n\) konvergiert nach der Breite des abgeschlossenen Limes.

Die Theorie des \emph{Zusammenhanges} (\Go{de-K7-7}{Kap. VII, § 7}) gestattet in einem metrischen Raume noch eine weitere Ausführung, nämlich eine Art gradueller Abstufung, bei der auch eine unzusammenhängende Menge noch einen gröberen Zusammenhang haben kann und erst bei schärferer Betrachtung in Teile zerfällt, wie sich ein Nebelfleck in Sterne auflöst. Wir wollen, für eine positive Zahl \(\varrho\), eine nichtverschwindende Menge \(A\) \emph{\(\varrho\)-zusammenhängend} nennen, wenn bei jeder Zerlegung \(A=P+Q\) in zwei nichtverschwindende Summanden deren untere Entfernung \(\delta(P,Q)\leqq\varrho\) ist, ebenso \emph{\(0\)-zusammenhängend}, wenn bei jeder solchen Zerlegung \(\delta(P,Q)=0\) ist (also \(A\) \(\varrho\)-zusammenhängend für jedes positive \(\varrho\)).\Fn{Eine Menge aus einem Punkt ist als \(\varrho\)-zusammenhängend und \(0\)-zusammenhängend zu betrachten.} Eine schlechthin zusammenhängende Menge ist \(0\)-zusammenhängend, da bei jeder Zerlegung \(A=P+Q\) wenigstens die eine Menge einen Häufungspunkt der andern enthält; daß das Umgekehrte im allgemeinen nicht gilt, werden wir an Beispielen sehen.

VIII. \emph{Eine Summe von beliebig vielen \(\varrho\)-zusammenhängenden Mengen, die paarweise untere Entfernungen \(\leqq\varrho\) haben, ist wieder \(\varrho\)-zusammenhängend. Eine Summe von} \NFolio{299}\emph{beliebig vielen \(0\)-zusammenhängenden Mengen, die paarweise die untere Entfernung \(0\) haben, ist \(0\)-zusammenhängend.}

Denn wird \(A=\gS A_i\) in zwei nichtverschwindende Teilmengen \(A=P+Q\) zerlegt, so wird entweder mindestens ein Summand \(A_i=\gD(A_i,P)+\gD(A_i,Q)=P_i+Q_i\) ebenfalls in zwei nichtverschwindende Teilmengen zerlegt, und dann ist \(\delta(P,Q)\leqq\delta(P_i,Q_i)\leqq\varrho\); oder jeder Summand bleibt ganz in einer der Mengen \(P\), \(Q\), und wenn dann \(A_i\subseteqq P\), \(A_k\subseteqq Q\), so ist \(\delta(P,Q)\leqq\delta(A_i,A_k)\leqq\varrho\). Der zweite Satz ist unmittelbare Folge des ersten (oder wird genau so mit \(\varrho=0\) bewiesen).

Unter einer \emph{\(\varrho\)-Komponente} resp. \emph{\(0\)-Komponente} von \(A\) verstehen wir eine größte (in keiner andern enthaltene) \(\varrho\)-zusammenhängende resp. \(0\)-zusammenhängende Teilmenge von \(A\). Die Existenz solcher geht aus VIII hervor: die Summe aller \(\varrho\)-zusammenhängenden Teilmengen von \(A\), die den festen Punkt \(p\) enthalten, ist eine \(\varrho\)-Komponente. Zwei verschiedene \(\varrho\)-Komponenten \(P\neq Q\) sind nicht nur fremd, sondern haben sogar eine untere Entfernung \(\delta(P,Q)>\varrho\), da andernfalls \(\gS(P,Q)\supset P\) oder \(\supset Q\) und auch noch \(\varrho\)-zusammenhängend wäre; eine (nicht mit \(A\) selbst identische) \(\varrho\)-Komponente \(P\) hat von ihrem Komplement \(A-P\) eine untere Entfernung \(\geqq\varrho\), beide sind in \(A\) abgeschlossen. Zwei verschiedene \(0\)-Komponenten haben positive untere Entfernung; eine \(0\)-Komponente (nicht aber im allgemeinen ihr Komplement) ist in \(A\) abgeschlossen. Wir bezeichnen die den Punkt \(p\) enthaltende \(\varrho\)-Komponente und \(0\)-Komponente mit \(P_\varrho\) und \(P_0\), die gewöhnliche Komponente mit \(P\), die Quasikomponente (\Go{de-f-248}{S. 248}) mit \(P_q\); außerdem sei
\[P_{\varrho+0}=\gD_\sigma P_\sigma\quad(\sigma>\varrho),\quad P_{0+0}=\gD_\sigma P_\sigma\quad(\sigma>0)\]
die Menge der Punkte, die mit \(p\) gleichzeitig derselben \(\sigma\)-Komponente für jedes \(\sigma>\varrho\) resp. für \(\sigma>0\) angehören. Da von den Eigenschaften: zusammenhängend, \(0\)-, \(\varrho\)-, \(\sigma\)-zusammenhängend, für \(0<\varrho<\sigma\) jede die folgende nach sich zieht, so ist
\[P\subseteqq P_0\subseteqq P_{0+0}\subseteqq P_\varrho\subseteqq P_{\varrho+0}\subseteqq P_\sigma;\]
für die obigen Durchschnitte kann man offenbar solche aus Mengenfolgen setzen, z. B. \(P_{0+0}=\gD(P_1,\penalty300 P_{\frac{1}{2}},\penalty300 P_{\frac{1}{3}},\penalty300 \ldots)\).

Die Quasikomponente \(P_q\) war der Durchschnitt aller den Punkt \(p\) enthaltenden Mengen, die, zugleich mit ihrem Komplement, in \(A\) abgeschlossen sind; da zu ihnen die \(\varrho\)-Komponenten gehören, so ist \(P\subseteqq P_q\subseteqq P_{0+0}\), während die Beziehung von \(P_q\) zu \(P_0\) im allgemeinen fraglich bleibt.

Als eine (nicht unbedingt notwendige) Ergänzung dieser Betrachtungen \NFolio{300}stellen wir noch die Definition auf: \(A\) heiße \emph{\((\varrho-0)\)-zusammenhängend}\Fn{Nennt man einen endlichen Punktkomplex \((a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) eine \emph{\(\varrho\)-Kette}, wenn die Entfernungen konsekutiver Punkte \(\overline{a_0a_1},\penalty300  \overline{a_1a_2},\penalty300  \ldots,\penalty300  \overline{a_{n-1}a_n}\) sämtlich \(\leqq\varrho\), eine \emph{\((\varrho-0)\)-Kette}, wenn sie sämtlich \(<\varrho\) sind, so wird sich der Leser leicht von der Richtigkeit folgender Sätze überzeugen: eine Menge \(A\), in der je zwei Punkte \(a\), \(b\) durch eine \(\varrho\)-Kette \((a,\ldots,b)\) von Punkten in \(A\) verbunden werden können, ist \(\varrho\)-zusammenhängend (aber im allgemeinen nicht umgekehrt); eine Menge, in der je zwei Punkte durch eine \((\varrho-0)\)-Kette verbunden werden können, ist \((\varrho-0)\)-zusammenhängend, und umgekehrt. G. \Name{Cantor} hat gelegentlich eine Menge zusammenhängend genannt, wenn je zwei ihrer Punkte, für jedes \(\varrho>0\), durch eine \(\varrho\)-Kette verbunden werden können; nach unserer Terminologie ist sie dann nur \(0\)-zusammenhängend.}, wenn bei jeder Zerlegung \(A=P+Q\) die untere Entfernung \(\delta(P,Q)<\varrho\) ausfällt (statt \(\leqq\varrho\) wie beim \(\varrho\)-Zusammenhang). Wie oben folgt, daß die Summe beliebig vieler solcher Mengen, die paarweise untere Entfernungen \(<\varrho\) haben, wieder \((\varrho-0)\)-zusammenhängend ist, und daraus die Existenz von \((\varrho-0)\)-Komponenten einer Menge \(A\). Für die den Punkt \(p\) enthaltende \((\varrho-0)\)-Komponente gilt
\[P_{\varrho-0}\subseteqq P_\varrho,\quad P_{\varrho-0}=\gS_\pi P_\pi\quad(0<\pi<\varrho),\]
wovon nur die zweite Formel eines Beweises bedarf. Nennen wir die rechte Seite \(S\), so ist jedenfalls \(P_{\varrho-0}\supseteqq S\). Wäre aber \(P_{\varrho-0}\supset S\), also \(P_{\varrho-0}=S+T\), \(\delta(S,T)<\varrho\), also für geeignete Punkte \(\overline{st}<\varrho\), so gehört \(s\) einer gewissen Menge \(P_\pi\) und allen folgenden an; wir können daher annehmen, daß \(\overline{st}\leqq\pi<\varrho\). Dann wäre aber \(P_\pi+\{t\}\) noch \(\pi\)-zusammenhängend, \(P_\pi\) nicht die größte den Punkt \(p\) enthaltende \(\pi\)-zusammenhängende Teilmenge von \(A\).

\KlA
\emph{Beispiele.} Ein Hyperbelzweig und eine Asymptote sind zusammenhängend und haben die untere Entfernung \(0\); ihre Summe ist \(0\)-zusammenhängend, aber nicht zusammenhängend.

Ein Punktpaar mit der Entfernung \(1\) ist \(1\)-zusammenhängend, aber nicht \((1-0)\)-zusammenhängend. Die lineare Menge der Punkte mit den Abszissen
\[0,\frac{1}{2},\frac{1}{2}+\frac{2}{3},\frac{1}{2}+\frac{2}{3}+\frac{3}{4},\ldots\]
ist \((1-0)\)-zusammenhängend. Die Menge der Punkte \(0,\penalty300  \frac{1}{2},\penalty300  \frac{2}{3},\penalty300  \frac{3}{4},\penalty300  \ldots,\penalty300  2\) ist \(1\)-zusammenhängend, ohne daß sich der Punkt \(2\) mit einem andern durch eine \(1\)-Kette verbinden ließe, was erst eintrifft, wenn man der Menge noch ihren Häufungspunkt \(1\) hinzufügt.

Die Menge der rationalen Zahlen ist \(0\)-zusammenhängend, aber nicht zusammenhängend; ihre Komponenten und Quasikomponenten bestehen aus je einem einzelnen Element, es ist also \(P_0\supset P_q\).

Ist \(A\) die Summe der Rechtecke und der beiden Geraden \Go{de-f-249}{S. 249}, \(p\) ein \NFolio{301}Punkt der einen Geraden, so ist \(P_{0+0}=P_q\) das Geradenpaar, \(P_0=P\) die durch \(p\) gehende Gerade. Hier ist \(P_0\subset P_q\); außerdem \(P_0\subset P_{0+0}\), d. h. zwei Punkte, die für jedes \(\varrho\) derselben \(\varrho\)-Komponente angehören, brauchen nicht derselben \(0\)-Komponente anzugehören.

\KlE
Eine Vereinfachung erfahren diese Verhältnisse, wenn es sich um eine \emph{kompakte abgeschlossene} Menge \(A\) handelt. Eine solche ist, wenn \(0\)-zusammenhängend, auch zusammenhängend; denn ist sie unzusammenhängend und in zwei abgeschlossene Summanden \(\supset 0\) zerlegbar, so ist deren untere (in diesem Fall wirklich erreichte) Entfernung positiv, und für jedes kleinere \(\varrho\) die Menge schon nicht mehr \(\varrho\)-zusammenhängend. Die Anzahl der \(\varrho\)-Komponenten ist für jedes \(\varrho\) endlich (übertrifft \(\varrho\) die Breite von \(A\), so ist \(A\) \(\varrho\)-zusammenhängend); denn wählt man aus jeder einen beliebigen Punkt aus, so haben diese Punkte paarweise Entfernungen \(>\varrho\), also keinen Häufungspunkt, und dürfen danach nur in endlicher Menge vorhanden sein. Es gibt nur endlich viele Zerlegungen \(A=P+Q\) mit \(\delta(P,Q)>\varrho\), denn bei jeder solchen bleiben die \(\varrho\)-Komponenten unzerlegt, und die Zerlegung ist nur eine Einteilung der \(\varrho\)-Komponenten in zwei Klassen. Bei allen Zerlegungen einer unzusammenhängenden Menge haben also die Zahlen \(\delta(P,Q)\) ein Maximum \(\varrho>0\), und die Menge ist dann noch \(\varrho\)-zusammenhängend, aber nicht mehr \((\varrho-0)\)-zusammenhängend; sie ist \(\sigma\)-zusammenhängend für \(\sigma\geqq\varrho\) und nicht \(\pi\)-zusammenhängend für \(\pi<\varrho\). Eine \((\varrho-0)\)-zusammenhängende Menge ist auch noch für gewisse Zahlen \(\pi<\varrho\) \(\pi\)-zusammenhängend, so daß für die Komponenten \(P_\pi=P_{\varrho-0}\) gilt.

Vor allem aber läßt sich jetzt unter gewissen Bedingungen aus dem Zusammenhang von Mengen einer Folge auf den Zusammenhang ihrer\Sic{h29} oberen abgeschlossenen Limes schließen. Es gilt der Satz:

IX. \emph{Wenn die \(\varrho\)-zusammenhängenden Mengen \(A_n\) eine kompakte Summe und einen nichtverschwindenden unteren abgeschlossenen Limes \(L\) haben, so ist ihr oberer abgeschlossener Limes \(M\) gleichfalls \(\varrho\)-zusammenhängend.}

Nehmen wir an, es sei \(M\) nicht \(\varrho\)-zusammenhängend, also \(M=P+Q\) mit \(\delta(P,Q)=\sigma>\varrho\); wir setzen \(\sigma-\varrho=3\varepsilon\). Ein Punkt von \(L\), der etwa zu \(P\) gehören möge, sei mit \(p\) bezeichnet, \(q\) ein beliebiger Punkt von \(Q\). Die Umgebung \(U_p\) mit dem Radius \(\varepsilon\) hat mit fast allen, die Umgebung \(U_q\) mit dem Radius \(\varepsilon\) mit unendlich vielen \(A_n\) Punkte gemein; außerdem ist nach V, für fast alle \(n\), \(\overrightarrow{MA_n}<\varepsilon\); für unendlich viele \(A_n\), deren eines mit \(A\) bezeichnet sei, treffen also alle drei Aussagen zu. \(A\) hat also zwei Punkte \(a\), \(b\) mit \(\overline{ap}<\varepsilon\), \(\overline{bq}<\varepsilon\), und es ist \(\overrightarrow{MA}<\varepsilon\).

\NFolio{302}Nun ist der \(\varrho\)-Zusammenhang von \(A\) zu berücksichtigen. Wir teilen die Punkte von \(A\) in drei Klassen:

(\(\alpha\)) die Menge \(X\) der Punkte \(x\), für die \(\delta(P,x)<\varepsilon\), also nach (2)
\[\delta(Q,x)\geqq\delta(P,Q)-\delta(P,x)>\sigma-\varepsilon=\varrho+2\varepsilon;\]
hierzu gehört der Punkt \(a\).

(\(\beta\)) die Menge \(Y\) der Punkte \(y\), für die \(\delta(Q,y)<\varepsilon\), also in gleicher Weise \(\delta(P,y)>\varrho+2\varepsilon\); hierzu gehört \(b\).

(\(\gamma\)) die Menge \(Z\) der übrigen Punkte \(z\), für die also gleichzeitig \(\delta(P,z)\geqq\varepsilon\) und \(\delta(Q,z)\geqq\varepsilon\), also \(\delta(M,z)\geqq\varepsilon\).

Auch solche Punkte \(z\) muß es geben. Denn je zwei Punkte \(x\), \(y\) haben einen Abstand \(\overline{xy}\geqq\delta(P,y)-\delta(P,x)>\varrho+\varepsilon\), also ist \(\delta(X,Y)\geqq\varrho+\varepsilon>\varrho\), und wenn \(Z=0\) wäre, so wäre \(A=X+Y\) nicht \(\varrho\)-zusammenhängend. Wenn es aber solche Punkte gibt, so ist \(\overrightarrow{MA}\geqq\delta(M,z)\geqq\varepsilon\), im Widerspruch zur obigen Feststellung \(\overrightarrow{MA}<\varepsilon\). Damit ist der Satz bewiesen.

X. \emph{Wenn die zusammenhängenden Mengen \(A_n\) eine kompakte Summe und einen nichtverschwindenden unteren abgeschlossenen Limes \(L\) haben, so ist ihr oberer abgeschlossener Limes \(M\) gleichfalls zusammenhängend.}

Denn nach IX ist \(M\), für jedes \(\varrho\), \(\varrho\)-zusammenhängend, also \(0\)-zusammenhängend und, als abgeschlossene kompakte Menge, zusammenhängend. (Man kann auch in dem obigen Beweise direkt \(\varrho=0\) annehmen.)

Daß dieser Satz ohne die Kompaktheit der Mengen\emph{summe}, selbst wenn die einzelnen \(A_n\) kompakt sind, nicht zuzutreffen braucht, zeigen die Streckenzüge \Go{de-f-239}{S. 239} oder die Rechtecke \Go{de-f-249}{S. 249}. Daß er für \(L=0\) nicht zu gelten braucht, zeigt schon die Folge \(A,\penalty300 B,\penalty300 A,\penalty300 B,\penalty300 \ldots\), wo (bei abgeschlossenen \(A,B\)) \(L=\gD(A,B)\) und \(M=\gS(A,B)\); dies Beispiel zeigt auch, daß der Zusammenhang von \(L\) nicht behauptet werden kann.

Wenn eine Folge zusammenhängender Mengen mit kompakter Summe einen abgeschlossenen Limes hat, oder wenn der Limes \(X=\lim A_n\) existiert (wobei, wie erinnerlich, \(X\) als abgeschlossen vorausgesetzt wurde), so ist dieser zusammenhängend. Jedes Häufungselement einer Folge zusammenhängender Mengen mit kompakter Summe ist zusammenhängend.

Diese Sätze erweitern den Kreis zusammenhängender Mengen durch Limesbildung; sie sind auch die Grundlage für diejenige Behandlungsweise der euklidischen Punktmengen, die sich auf approximierende Streckenzüge u. dgl. stützt.

Für eine absteigende Folge \(A_1\supseteqq A_2\supseteqq\ldots\) von abgeschlossenen, kompakten, nichtverschwindenden Mengen ist \(L=M=A=\gD(A_1,A_2,\ldots)\); sind die \(A_n\) \(\varrho\)-zusammenhängend, so ist ihr Durchschnitt \(\varrho\)-zusammenhängend. \NFolio{303}Sind die \(A_n\) \(\varrho_n\)-zusammenhängend und \(\lim\varrho_n=\varrho\), so ist der Durchschnitt \(\varrho\)-zusammenhängend; denn für jedes \(\sigma>\varrho\) ist \emph{schließlich} (für fast alle \(n\)) \(\varrho_n<\sigma\) und \(A=\gD(A_n,A_{n+1},\ldots)\) \(\sigma\)-zusammenhängend. Ebenso folgt für \(\lim\varrho_n=0\), daß \(A\) zusammenhängend ist. Für die Komponenten einer abgeschlossenen kompakten Menge ergibt sich daraus, daß der früher (\Go{de-f-299}{S. 299}) betrachtete Durchschnitt \(P_{\varrho+0}\) \(\varrho\)-zusammenhängend, also \(P_{\varrho+0}=P_\varrho\), und daß ebenso \(P_{0+0}=P_0=P\) ist, d. h.
\[P=P_q=P_0=P_{0+0}.\]

\emph{Bei einer kompakten abgeschlossenen Menge sind also Komponenten, Quasikomponenten und \(0\)-Komponenten identisch}, und die Punkte, die für jedes \(\varrho\) derselben \(\varrho\)-Komponente angehören, gehören derselben Komponente an.

Zwischen den Komponenten einer abgeschlossenen kompakten Menge \(A\) läßt sich nun noch in anderer Weise, als dies oben (\Go{de-f-293}{S. 293}) allgemein geschehen ist, eine Entfernung definieren. Zwei verschiedene Komponenten \(P\), \(Q\) gehören nicht für jedes \(\varrho\) derselben \(\varrho\)-Komponente an, wohl aber für hinlänglich großes \(\varrho\); es gibt also eine trennende Zahl \(\varrho\), derart, daß
\[P_\sigma=Q_\sigma\text{ für }\sigma>\varrho,\quad P_\pi\neq Q_\pi\text{ für }\pi<\varrho.\]
Dann ist auch noch \(P_{\varrho+0}=Q_{\varrho+0}\) oder \(P_\varrho=Q_\varrho\), und \(\varrho\) ist die kleinste Zahl, für welche \(P\), \(Q\) noch derselben \(\varrho\)-Komponente angehören. Diese Zahl bezeichnen wir mit
\[\varrho=\underline{PQ}>0,\]
während wir \(\underline{PP}=0\) setzen, und nennen sie etwa die \emph{Distanz}\Fn{Die Distanz hängt auch von der Menge \(A\) ab; wenn \(P\), \(Q\) zugleich Komponenten einer andern abgeschlossenen kompakten Menge \(A'\) sind, so können sie in dieser eine andere Distanz haben. In \(P+Q\) haben sie die Distanz \(\delta(P,Q)\).} zwischen \(P\) und \(Q\). Es ist leicht zu sehen, daß diese Distanzen die Entfernungsaxiome erfüllen; von dem Koinzidenz- und Symmetrieaxiom ist es ohne weiteres klar, und wenn \(P\), \(Q\), \(R\) drei Komponenten von \(A\) sind, die wir als sämtlich verschieden ansehen können, ferner \(\varrho\) das Maximum der beiden Distanzen \(\underline{PQ}\), \(\underline{QR}\) ist, so ist \(P_\varrho=Q_\varrho=R_\varrho\), also \(\underline{PR}\leqq\varrho\) und um so mehr
\[\underline{PQ}+\underline{QR}\geqq\underline{PR},\]
also das Dreiecksaxiom erfüllt.

Die Distanz ist höchstens gleich der unteren Entfernung; denn wenn \(\delta(P,Q)=\varrho\), so ist \(P+Q\) \(\varrho\)-zusammenhängend, \(P\) und \(Q\) gehören derselben \(\varrho\)-Komponente an, also \(\underline{PQ}\leqq\varrho\) oder \(\underline{PQ}\leqq\delta(P,Q)\).

\NFolio{304}Für eine Folge von Komponenten \(P_n\) wähle man nun aus jeder einen Punkt \(p_n\); die Folge dieser Punkte hat in der kompakten abgeschlossenen Menge \(A\) gewiß einen Häufungspunkt \(p\), der der Komponente \(P\) angehören möge; für eine passende Teilfolge natürlicher Zahlen \(m\) ist dann \(\lim\overline{pp_m}=0\), \(\lim\delta(P,P_m)=0\), \(\lim\underline{PP_m}=0\). Das heißt aber, daß es zu jeder Komponentenfolge eine Komponente gibt, die (im Sinne der Distanzen) Häufungselement der Folge ist, also:

XI. \emph{Die Menge der Komponenten einer abgeschlossenen kompakten Menge ist selbst, im Sinne der Distanzen, eine abgeschlossene kompakte Menge.}\Fn{Im Sinne der Entfernungen \(\overline{PQ}\) trifft dies nicht zu; die Häufungselemente von Komponentenfolgen können zusammenhängende \emph{Teilmengen} von Komponenten sein, wie die einfachsten Beispiele lehren.}

Übrigens ist ein Häufungselement im Sinne der Distanzen auch eins im Sinne der \emph{unteren} Entfernungen, d. h. mit \(\underline{PP_n}\) konvergiert auch \(\delta(P,P_n)\) nach Null, wovon das Umgekehrte wegen \(\underline{PQ}\leqq\delta(P,Q)\) trivial ist. Denn zu der Folge der Komponenten \(P_n\) gibt es, wie wir soeben sahen, eine Komponente \(Q\) mit \(\lim\delta(Q,P_m)=\lim\underline{QP_m}=0\), woraus wegen \(\lim\underline{PP_m}=0\) zunächst \(\underline{PQ}=0\), \(Q=P\) folgt. Also ist \(\lim\delta(P,P_m)=0\), \(P\) ist im Sinne der unteren Entfernungen Häufungselement der Folge, und da dies auch für jede Teilfolge gilt, so muß \(\lim\delta(P,P_n)=0\) sein. Ist \(\mathfrak{M}=\{P,Q,\ldots\}\) irgend eine Menge von Komponenten von \(A\) (nicht notwendig aller) mit der Summe \(M=P+Q+\ldots\), so ist \(P\) also \emph{isoliertes} resp. \emph{Häufungselement} von \(\mathfrak{M}\), je nachdem die Distanzen \(\underline{PQ}\) oder die unteren Entfernungen \(\delta(P,Q)\) von den übrigen Komponenten eine \emph{positive} resp. \emph{verschwindende} untere Schranke haben, d. h. je nachdem das Komplement \(M-P\) in \(M\) abgeschlossen ist oder nicht. Diese Unterscheidung ist also, wenn \(P,Q,\ldots\) gleichzeitig die Komponenten einer andern abgeschlossenen kompakten Menge \(A'\) sind, unabhängig davon, ob die Distanzen auf \(A\) oder \(A'\) bezogen werden.

\UnitStart{K8-7}{2}{§ 7. Metrische Räume: Borelsche Mengen}{0}
\SecTitle{§ 7. Metrische Räume: \Name{Borel}sche Mengen.}
Eine wichtige Besonderheit des metrischen Raumes ist die Darstellung abgeschlossener Mengen durch \emph{Folgen} von Gebieten und umgekehrt. Wir erinnern hier zuvor an die formalen Betrachtungen von \Go{de-K1-10}{Kap. I, § 10}; wie damals bezeichnen wir mit
\[A_\sigma=\gS(A_1,A_2,\ldots),\quad A_\delta=\gD(A_1,A_2,\ldots)\]
die Summe und den Durchschnitt einer Folge von Mengen \(A\), die \NFolio{305}einem gewissen Mengensystem \(\mathfrak{A}\) angehören; die \(A_\sigma\) bilden das kleinste \(\sigma\)-System \(\mathfrak{A}_\sigma\), die \(A_\delta\) das kleinste \(\delta\)-System \(\mathfrak{A}_\delta\) über \(\mathfrak{A}\). Auch die Fortsetzung dieser Prozesse haben wir besprochen; z. B. bilden die Durchschnitte \(A_{\sigma\delta}\) aus Folgen von Mengen \(A_\sigma\) das kleinste \(\delta\)-System über \(\mathfrak{A}_\sigma\). Die inzwischen erworbene Kenntnis der Ordnungszahlen gestattet uns auch, das kleinste System \(\mathfrak{A}_{(\sigma\delta)}\) über \(\mathfrak{A}\) zu bilden, das sowohl die Summe als auch den Durchschnitt jeder Folge seiner Mengen enthält: setzt man etwa \(\varphi(\mathfrak{A})=\mathfrak{A}_{\sigma\delta}\), und definiert für jede Ordnungszahl \(\eta<\omega_1\) durch Induktion
\[\mathfrak{A}_0=\mathfrak{A},\quad \mathfrak{A}_\eta=\gS_\xi\varphi(\mathfrak{A}_\xi)\quad(\xi<\eta),\]
so ist \(\mathfrak{A}_{(\sigma\delta)}=\gS_\eta\mathfrak{A}_\eta\) \((\eta<\omega_1)\), was indessen nicht ausschließt, daß der Prozeß schon früher zum Abschluß kommt. Ist das System \(\mathfrak{A}\) von der Mächtigkeit \(\aleph\) des Kontinuums, was z. B. für die abgeschlossenen Mengen oder Gebiete eines Raumes mit zweitem Abzählbarkeitsaxiom zutrifft (\Go{de-K8-3}{§ 3}, IV), so ist \(\mathfrak{A}_\sigma\) von derselben Mächtigkeit \(\aleph^{\aleph_0}=\aleph\), ebenso \(\mathfrak{A}_{\sigma\delta}\) und schließlich das ganze System \(\mathfrak{A}_{(\sigma\delta)}\). Im euklidischen Raume bilden also die Mengen, die aus abgeschlossenen Mengen oder Gebieten durch Summen- oder Durchschnittsbildung von Folgen entstehen, immer noch einen verschwindend kleinen Teil des Systems aller Punktmengen.

Wir bezeichnen abgeschlossene Mengen, wie schon öfter, mit \(F\) (ensemble fermé), Gebiete mit \(G\). Die \(F_\delta\) sind wieder abgeschlossen, da ja sogar der Durchschnitt beliebig vieler abgeschlossener Mengen wieder abgeschlossen ist; dagegen sind die \(F_\sigma\), zu denen u. a. die abzählbaren Mengen gehören, im allgemeinen nicht abgeschlossen. Ebenso sind die \(G_\sigma\) wieder Gebiete, die \(G_\delta\) nicht. Die \(F_\sigma\) und \(G_\delta\) sind nächst den \(F\) und \(G\) selber die wichtigsten und einfachsten Punktmengen; danach folgen die \(F_{\sigma\delta}\) und \(G_{\delta\sigma}\) usw. Wir wollen alle diese Mengen als \emph{\Name{Borel}sche Mengen} bezeichnen. Die \(F\) und \(G\), die \(F_\sigma\) und \(G_\delta\), die \(F_{\sigma\delta}\) und \(G_{\delta\sigma}\) sind Komplemente von einander; alle diese Mengen bilden überdies \emph{Ringe} \(\mathfrak{F},\penalty300 \mathfrak{G},\penalty300 \mathfrak{F}_\sigma,\penalty300 \mathfrak{G}_\delta,\penalty300 \ldots\).

Wir wollen nun eine beliebige Menge \(A\) in ein \(G_\delta\) einschließen, und zwar zunächst in folgender spezieller Weise: wir wählen eine Folge abnehmender, nach Null konvergierender positiver Zahlen \(\varrho_1>\varrho_2>\varrho_3>\ldots\), z. B. \(\varrho_n=\frac{1}{n}\), und ordnen jedem Punkt \(a\) von \(A\) die Umgebung mit dem Mittelpunkt \(a\) und Radius \(\varrho_n\) zu; die Summe dieser Umgebungen ist ein Gebiet \(G_n\supseteqq A\). Wir behaupten, daß
\[A_\alpha=\gD(G_1,G_2,\ldots)=G_\delta\tag{1}\]
der Durchschnitt dieser Gebietsfolge ist. In der Tat, ist \(x\) ein \NFolio{306}\(\alpha\)-Punkt von \(A\), so gibt es, für jedes \(n\), einen Punkt \(a_n\) von \(A\) mit \(\overline{xa_n}<\varrho_n\); \(x\) gehört also der Umgebung von \(a_n\) mit dem Radius \(\varrho_n\), also dem Gebiet \(G_n\) an, folglich \(A_\alpha\subseteqq G_\delta\). Umgekehrt, ist \(y\) kein Punkt von \(A_\alpha\), und \(U_y\) eine Umgebung mit dem Radius \(\varrho\), die keinen Punkt von \(A\) enthält, so ist \(\overline{ya}\geqq\varrho\) für jedes \(a\), und für \(\varrho_n\leqq\varrho\) gehört \(y\) nicht mehr zu \(G_n\), also nicht zu \(G_\delta\), folglich \(G_\delta\subseteqq A_\alpha\).

Bezeichnen wir die Komplemente von \(A\), \(G_n\), \(G_\delta\) mit \(B\), \(F_n\), \(F_\sigma\), so ist
\[B_i=\gS(F_1,F_2,\ldots)=F_\sigma.\tag{2}\]
Die Gleichungen (1), (2), worin \(A_\alpha\) jede abgeschlossene Menge und \(B_i\) jedes Gebiet bedeuten kann, sagen:

\emph{In einem metrischen Raume ist jede abgeschlossene Menge als Durchschnitt einer Folge von Gebieten, jedes Gebiet als Summe einer Folge abgeschlossener Mengen darstellbar.}

Oder: jedes \(F\) ist ein \(G_\delta\), jedes \(G\) ein \(F_\sigma\).

\KlA
Z. B. ist die abgeschlossene Kreisfläche (Inneres mit Peripherie) vom Radius \(\varrho\) der Durchschnitt der Kreisgebiete (Inneres ohne Peripherie) mit den Radien \(\frac{2}{1}\varrho,\penalty300 \frac{3}{2}\varrho,\penalty300 \frac{4}{3}\varrho,\penalty300 \ldots\); das Kreisgebiet vom Radius \(\varrho\) Summe der abgeschlossenen Kreisflächen mit den Radien \(\frac{1}{2}\varrho,\penalty300 \frac{2}{3}\varrho,\penalty300 \frac{3}{4}\varrho,\penalty300 \ldots\).

\KlE
Eine Differenz zweier abgeschlossener Mengen oder zweier Gebiete oder ein Durchschnitt \(\gD(F,G)\) ist sowohl ein \(F_\sigma\) als auch ein \(G_\delta\); denn die \(F\) und \(G\) sind beides, und die \(F_\sigma\) und \(G_\delta\) bilden ja Ringe. Auch die Mengen des kleinsten Körpers \(\mathfrak{F}_\varkappa=\mathfrak{G}_\varkappa\), d. h. die Mengen, die aus abgeschlossenen Mengen oder Gebieten durch endlich wiederholte Differenzbildung entstehen, sind gleichzeitig Mengen \(F_\sigma\) und \(G_\delta\). Eine Summe von höchstens abzählbar vielen Differenzen abgeschlossener Mengen ist ein \(F_\sigma\). In einem metrischen Raume mit abzählbarer dichter Teilmenge trifft dies (\Go{de-K8-4}{§ 4}) auf die Mengen \(A-A_l\) zu, die von einer beliebigen Menge nach Abzug des letzten Residuums übrigbleiben, insbesondere auf die reduziblen Mengen; da aber auch das Komplement einer reduziblen Menge reduzibel ist, so ist \emph{eine reduzible Menge gleichzeitig ein \(F_\sigma\) und ein \(G_\delta\)}. Insbesondere ist eine separierte Menge nicht nur ein \(F_\sigma\) (sogar höchstens abzählbar), sondern auch ein \(G_\delta\).

In der Formel (1) haben wir unter \(G_n\) die Summe aller Umgebungen von Punkten \(a\) mit \emph{konstantem Radius} \(\varrho_n\) (der von \(a\) unabhängig ist) verstanden. Läßt man diese Voraussetzung fallen, so braucht der Gebietsdurchschnitt \(G_\delta\supseteqq A\) nicht mehr mit \(A_\alpha\) übereinzustimmen. Ordnen wir also jedem Punkte \(a\) und jeder natürlichen \NFolio{307}Zahl \(n\) eine positive Zahl \(\varrho_{an}\) zu, verstehen unter \(U_{an}\) die Umgebung von \(a\) mit dem Radius \(\varrho_{an}\) und setzen
\[G_n=\gS_a^A U_{an},\quad G_\delta=\gD(G_1,G_2,\ldots),\]
so wird man allgemein außer \(G_\delta\supseteqq A\) nichts sagen können. Aber:

Wenn die \(\varrho_{an}\) bei festem \(n\) eine \emph{positive untere Schranke} haben, also \(\varrho_{an}\geqq\varrho_n>0\) ist, so bleibt offenbar die Ungleichung
\[G_\delta\supseteqq A_\alpha,\quad F_\sigma\subseteqq B_i\tag{3}\]
bestehen (nach wie vor seien \(B\), \(F_n\), \(F_\sigma\) die Komplemente von \(A\), \(G_n\), \(G_\delta\)).

Wenn andererseits die \(\varrho_{an}\) bei festem \(n\) eine \emph{obere Schranke haben, die mit \(\frac{1}{n}\) nach Null konvergiert}, also \(\varrho_{an}\leqq\varrho_n\) und \(\lim\varrho_n=0\), so bleibt umgekehrt
\[A\subseteqq G_\delta\subseteqq A_\alpha,\quad B\supseteqq F_\sigma\supseteqq B_i\tag{4}\]
bestehen. Ja, eine geringe Modifikation lehrt, daß ein Punkt \(y\) von \(E-A_\alpha=B_i\) nicht nur schließlich Punkt von \(E-G_n=F_n\), sondern innerer Punkt dieser Menge wird (nämlich z. B. für \(\varrho_n\leqq\frac{1}{2}\varrho\), wenn \(U_y\) mit dem Radius \(\varrho\) keinen Punkt von \(A\) enthält). Es ist also in diesem Falle auch noch
\[B_i\subseteqq\gS(F_{1i},F_{2i},\ldots),\quad A_\alpha\supseteqq\gD(G_{1\alpha},G_{2\alpha},\ldots),\]
was in Verbindung mit (4) die Gleichungen
\[A_\alpha=G_{\delta\alpha}=\gD(G_{1\alpha},G_{2\alpha},\ldots),\quad B_i=F_{\sigma i}=\gS(F_{1i},F_{2i},\ldots)\tag{5}\]
ergibt.

Man kann die Frage stellen, wie man die Radien zu wählen hat, um \(G_\delta\) möglichst klein, \(F_\sigma\) möglichst groß zu machen. Eine kleinste Menge \(G_\delta\) über \(A\) ist freilich im allgemeinen nicht vorhanden, da der Durchschnitt \emph{beliebig} vieler \(G_\delta\) nicht wieder ein \(G_\delta\) zu sein braucht (man sieht leicht, daß es immer ein \(G\) oder \(G_\delta\supseteqq A\) gibt, das einen vorgeschriebenen Punkt von \(E-A\) nicht enthält; das kleinste \(G_\delta\) über \(A\) könnte also nur \(A\) selbst sein und existiert nur, wenn \(A\) selbst ein \(G_\delta\) ist). Die Frage hat also keinen präzisen Sinn; indessen kann man sich z. B. die Aufgabe stellen, falls \(A\) und demgemäß \(G_\delta\) im Raume dicht ist, trotzdem noch ein ebenfalls dichtes Komplement \(F_\sigma\) zu erzielen.

Bei einer funktionentheoretischen Anwendung, die wir nach E. \Name{Borel} geben wollen, wird \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_p,\penalty300 \ldots\}\) als abzählbar angenommen, dem Punkte \(a_p\) eine Umgebung mit dem Radius \(\varrho_p\) zugeordnet und deren Summe als \(G_1\) definiert, während \(G_n\) die Summe der Umgebungen mit den Radien \(\frac{1}{n}\varrho_p\) sein soll. Haben die Radien \(\varrho_1,\varrho_2,\ldots\) eine positive untere Schranke, so gilt (3); haben sie eine obere Schranke, so gilt (4) und (5).

\NFolio{308}In der komplexen Zahlenebene (ohne unendlich fernen Punkt) sei \(A=\{a_1,a_2,\ldots\}\) eine abzählbare Menge; wir betrachten die Reihe
\[\frac{c_1}{x-a_1}+\frac{c_2}{x-a_2}+\ldots=\sum\frac{c_p}{x-a_p}\tag{\(\alpha\)}\]
mit einer zunächst beliebigen Folge \emph{nichtverschwindender} komplexer Koeffizienten \(c_p\), deren Beträge \(\gamma_p=|c_p|\) sein mögen. Die Menge \(B=E-A\) zerfällt in die Menge \(C\) derjenigen Punkte \(x\), wo die Reihe konvergiert und also eine Funktion \(f(x)\) darstellt, und in die Menge \(D\) derer, wo sie nicht konvergiert (in \(A\) verliert die Reihe jeden Sinn). Indem wir die genauere Bestimmung einer solchen Konvergenzmenge \(C\) einer späteren Untersuchung vorbehalten, können wir jedenfalls feststellen, daß \(C\) ein gewisses \(F_\sigma\) als Teilmenge enthält. Wir wählen eine Folge positiver Zahlen \(\varrho_p\) so, daß die Reihe
\[\sum\frac{\gamma_p}{\varrho_p}\tag{\(\beta\)}\]
konvergiert (z. B. \(\varrho_p=2^p\gamma_p\)), und bilden mit ihnen als Radien das Gebiet \(G_1\) und die weiteren oben definierten Mengen. Für einen Punkt \(x\) von \(F_n\) und jedes \(p\) ist dann
\[|x-a_p|\geqq\frac{1}{n}\varrho_p,\quad\left|\frac{c_p}{x-a_p}\right|\leqq n\frac{\gamma_p}{\varrho_p};\]
daraus folgt nach bekannten Sätzen, daß die Reihe (\(\alpha\)) in \(F_n\) absolut und gleichmäßig konvergiert, also eine in \(F_n\) stetige, in seinem Innern \(F_{ni}\) reguläre Funktion \(f(x)\) darstellt. Die Konvergenzmenge \(C\) umfaßt also jedenfalls \(F_\sigma\), und \(f(x)\) ist in \(\gS(F_{1i},F_{2i},\ldots)\) regulär.

Allerdings könnte \(F_\sigma=0\) sein, so daß mit dieser Betrachtung nichts erreicht wäre. Wenn es aber möglich ist, die \(\varrho_p\) \emph{beschränkt} anzunehmen, wofür die Konvergenz der Reihe
\[\sum\gamma_p\tag{\(\gamma\)}\]
notwendig und hinreichend ist, so gelten die Gleichungen (4) (5), und \(f(x)\) ist in \(B_i\) regulär, also in dem größten Gebiet, in dem es überhaupt definiert ist; dies Gebiet ist von Null verschieden, wenn \(A_\alpha\) von \(E\) verschieden, \(A\) nicht in \(E\) dicht ist. Man kann erreichen, daß \(B_i\) ein vorgeschriebenes Gebiet \(G\) wird, indem man nämlich für \(A\) eine in \(F=E-G\) dichte abzählbare Menge nimmt (sollte \(F\) endlich sein, so reduziert sich die ganze Betrachtung auf eine Trivialität). Daraus, daß die Pole \(a_p\) der einzelnen Glieder der Reihe (\(\alpha\)) in \(F\) dicht liegen, kann man zwar im allgemeinen nicht schließen, daß \(f(x)\) über \(G\) hinaus nicht fortsetzbar ist; wenn dies aber zutrifft, was allerdings nur unter gewissen, hier nicht zu diskutierenden Bedingungen der Fall ist, so ist damit ein zweiter Beweis des \Name{Weierstrass}schen Existenzsatzes für eindeutige Funktionen mit vorgeschriebenem Regularitätsgebiet \(G\) geliefert (vgl. \Go{de-f-274}{S. 274}).

\NFolio{309}Wenn die Menge \(A\) in \(E\) dicht ist, etwa die Menge der rationalen Punkte, so ist \(B_i=0\) und es kommt keine reguläre Funktion zustande. Trotzdem kann \(F_\sigma\) noch von Null verschieden, ja sogar selbst in \(E\) dicht sein, so daß die Reihe (\(\alpha\)) dann das merkwürdige Verhalten zeigt, daß sowohl die Menge \(C\) ihrer Konvergenzstellen als auch die Menge \(A+D\) der Stellen, wo sie sinnlos wird oder nicht konvergiert, die Ebene dicht erfüllt. Um das Nichtverschwinden von \(F_\sigma\) zu erzielen, dürfen die \(\varrho_p\) jedenfalls nicht mit positiver unterer Schranke gewählt werden, da sonst (3) gelten würde. Eine hinreichende Bedingung erhält man auf Grund späterer Betrachtungen über den Inhalt von Punktmengen (\Go{de-K10}{Kap. X}), wenn man den Inhalten der Kreisflächen, die das Gebiet \(G_1\) bilden, eine konvergente Summe \(\tau=\pi\cdot\sum\varrho_p{}^2\) gibt; dann ist das „Flächenmaß“ von \(G_1\) höchstens \(\tau\), das von \(G_n\) höchstens \(\frac{1}{n^2}\tau\), das von \(G_\delta\) Null, also hat \(G_\delta\) keine inneren Punkte und \(F_\sigma\) ist dicht (sogar von der Mächtigkeit des Kontinuums). Damit aber die \(\varrho_p\) so wählbar seien, daß gleichzeitig (\(\beta\)) und \(\sum\varrho_p{}^2\) konvergiert, ist notwendig und hinreichend, daß
\[\sum\gamma_p{}^{\frac{2}{3}}\tag{\(\delta\)}\]
konvergiere. Denn sind \(\alpha,\beta\) zwei positive Zahlen und \(\alpha+\beta=1\), so ist elementar einzusehen, daß \(\alpha u+\beta v\geqq u^\alpha v^\beta\) ist für positive \(u,v\); aus der Konvergenz der Reihen \(\sum u_p\), \(\sum v_p\) mit positiven Gliedern folgt also die der Reihe \(\sum u_p^\alpha v_p^\beta\). Sonach folgt aus der Konvergenz von \(\sum\frac{\gamma_p}{\varrho_p}\) und \(\sum\varrho_p{}^2\) die von \(\sum\left(\frac{\gamma_p}{\varrho_p}\right)^{\frac{2}{3}}(\varrho_p{}^2)^{\frac{1}{3}}=\sum\gamma_p{}^{\frac{2}{3}}\). Umgekehrt kann man, wenn (\(\delta\)) konvergiert, die \(\varrho_p\) in der geforderten Weise wählen, z. B. \(\varrho_p=\gamma_p{}^{\frac{1}{3}}\).

Die ganze Betrachtung läßt sich genau so im reellen Gebiet anstellen; man wird dann nur \(\sum\varrho_p\) statt der Quadratsumme konvergent wählen, wofür die Konvergenz von
\[\sum\gamma_p{}^{\frac{1}{2}}\tag{\(\varepsilon\)}\]
notwendig und hinreichend ist. Wenn hier \(A\) die Menge der rationalen Zahlen ist, so kann man aber die Dichtigkeit von \(F_\sigma\) noch in anderer Weise erzielen, nämlich auf Grund einer von \Name{Liouville} gefundenen unteren Schranke für die Approximation \emph{algebraischer Zahlen} durch rationale: allerdings ist hier nicht sicher, daß \(F_\sigma\) eine so hohe Mächtigkeit wie zuvor erlangt.

Ist nämlich \(x\) eine (reelle) algebraische Zahl vom Grade \(h>1\), d. h. Wurzel einer irreduziblen Gleichung
\[\varphi(x)=g_0x^h+g_1x^{h-1}+\ldots+g_{h-1}x+g_h=0\]
mit ganzen rationalen Koeffizienten, so gibt es eine nur von \(x\) \NFolio{310}abhängige positive Zahl \(M_x\) derart, daß für \emph{jede} rationale Zahl \(\frac{p}{q}\) (mit positivem Nenner)
\[\left|x-\frac{p}{q}\right|\geqq 1:M_xq^h\tag{\(\zeta\)}\]
ist. In der Tat ist, wenn \(\frac{p}{q}\) zunächst im Intervall \(J=(x-1,x+1)\) gewählt wird,
\[\varphi(x)-\varphi\left(\frac{p}{q}\right)=\left(x-\frac{p}{q}\right)\cdot\varphi'(\xi),\]
wo \(\xi\) zwischen \(x\) und \(\frac{p}{q}\), also ebenfalls in \(J\) liegt, also wegen \(\varphi(x)=0\)
\[\left|\varphi\left(\frac{p}{q}\right)\right|=\left|x-\frac{p}{q}\right|\cdot|\varphi'(\xi)|\leqq\left|x-\frac{p}{q}\right|\cdot M_x,\]
wenn \(M_x\) mindestens gleich dem Maximum von \(|\varphi'(\xi)|\) im ganzen Intervall \(J\) gewählt wird. Ferner ist \(\varphi\left(\frac{p}{q}\right)=(g_0p^h+\ldots+g_hq^h):q^h\) eine nicht verschwindende rationale Zahl mit dem Nenner \(q^h\), also \(\left|\varphi\left(\frac{p}{q}\right)\right|\geqq 1:q^h\), woraus die Ungleichung (\(\zeta\)) für das Intervall \(J\) folgt; wird überdies \(M_x\geqq 1\) genommen, so gilt sie auch außerhalb von \(J\), wo \(\left|x-\frac{p}{q}\right|>1\).

Ordnen wir nun z. B. jeder rationalen Zahl, die wir uns in reduzierter Gestalt \(\frac{p}{q}\) mit positivem Nenner geschrieben denken, eine Umgebung mit dem Radius \(\frac{1}{q^k}\) zu (\(k\) eine feste natürliche Zahl \(>1\)); diese Umgebungen sollen das Gebiet \(G_1\), die mit den Radien \(\frac{1}{n}\frac{1}{q^k}\) das Gebiet \(G_n\) bilden. Ist \(x\) eine algebraische Zahl vom Grade \(h\) \((1<h\leqq k)\), so ist für \(n\geqq M_x\) und jede rationale Zahl \(\frac{p}{q}\)
\[\left|x-\frac{p}{q}\right|\geqq\frac{1}{M_xq^h}\geqq\frac{1}{nq^h}\geqq\frac{1}{nq^k},\]
\(x\) gehört also nicht dem Gebiet \(G_n\), sondern dem Komplement \(F_n\) und der Summe \(F_\sigma\) an. Bei dieser Wahl der Radien enthält \(F_\sigma\) also jedenfalls alle algebraischen Zahlen der Grade \(2,\penalty300 3,\penalty300 \ldots,\penalty300 k\) und ist eine dichte Menge.

Bei noch rascherer Abnahme der Radien kann \(F_\sigma\) alle algebraische\Sic{h30} Zahlen (außer den rationalen) enthalten, so daß \(G_\delta\) nur aus rationalen und transzendenten Zahlen besteht. Wählen wir z. B. für das erste Gebiet \(G_1\) die Umgebung von \(\frac{p}{q}\) mit dem Radius \(\vartheta^q\), wo \(0<\vartheta<1\), so ist für eine algebraische Zahl \(x\) vom Grade \(h\) und jedes \(\frac{p}{q}\)
\[\left|x-\frac{p}{q}\right|\geqq\frac{1}{M_xq^h}\geqq\frac{1}{n}\vartheta^q,\] \NFolio{311}sobald \(n\) hinlänglich groß, nämlich \(n\geqq M_x\cdot q^h\vartheta^q\) für \(q=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) gewählt wird, und dies ist möglich, weil \(q^h\vartheta^q\) mit \(\frac{1}{q}\) nach Null konvergiert. Demnach gehört \(x\) nicht zu \(G_n\), sondern zu \(F_n\) und zu \(F_\sigma\).

\UnitStart{K8-8}{2}{§ 8. Metrische Räume: Bedingungen für kompakte Mengen}{0}
\SecTitle{§ 8. Metrische Räume: Bedingungen für kompakte Mengen.}
Wir müssen uns jetzt der Frage zuwenden, unter welchen Bedingungen eine Menge kompakt ist.

Wir nannten eine Menge \emph{beschränkt}, wenn die Entfernungen ihrer Punktpaare eine obere Schranke haben, oder, was auf dasselbe hinauskommt, wenn die Menge in einer Kugel liegt (worunter wir die sphärische Umgebung \(U_x\) eines Punktes von \(E\) mit irgendwelchem Radius \(\varrho\) verstehen). Im euklidischen Raume wird sich zeigen, daß kompakte und beschränkte Mengen identisch sind. Daß im allgemeinen die Beschränktheit keine \emph{hinreichende} Bedingung der Kompaktheit ist, sehen wir sofort, wenn wir unter \(E\) die Menge der rationalen Zahlen verstehen; eine Menge \(A\) rationaler Zahlen, die nach einer irrationalen Zahl konvergiert, z. B. die der Zahlen \(\left(1+\frac{1}{n}\right)^n\), hat, obwohl beschränkt, in \(E\) keinen Häufungspunkt. Die Art, wie man dies durch Einführung der irrationalen Zahlen beseitigt, wird nachher für uns vorbildlich sein.

Jedenfalls aber ist, wie wir gleich sehen werden, für eine kompakte Menge die Bedingung der Beschränktheit und sogar eine noch schärfere \emph{notwendig}. Wir wollen eine Menge \emph{total beschränkt} nennen, \emph{wenn sie für jedes positive \(\varrho\) in einer Summe endlich vieler Kugeln vom Radius \(\varrho\) enthalten ist}. Eine total beschränkte Menge ist gewiß beschränkt; denn ist, für ein bestimmtes \(\varrho\), \(\sigma\) der Maximalabstand der (endlich vielen) Kugelmittelpunkte, so hat jedes Punktpaar der Menge nach dem Dreiecksaxiom eine Entfernung \(<2\varrho+\sigma\).

Jede Teilmenge einer total beschränkten Menge ist total beschränkt. Jede endliche Menge ist total beschränkt.

Für die Anwendung dieses Begriffes ist folgender Satz bequem:

I. \emph{Eine Menge ist dann und nur dann total beschränkt, wenn in jeder unendlichen Teilmenge von ihr Punktepaare mit beliebig kleiner Entfernung vorkommen.}

Unter einem Punktepaar ist hier natürlich ein solches aus zwei verschiedenen Punkten verstanden.

Ist nämlich \(A\) eine unendliche, total beschränkte Menge, und \(\varrho\) eine beliebig kleine positive Zahl, so muß mindestens eine von den \NFolio{312}endlich vielen Kugeln vom Radius \(\frac{\varrho}{2}\), die \(A\) einschließen, zwei (sogar unendlich viele) verschiedene Punkte von \(A\) enthalten, und deren Entfernung ist \(<\varrho\). In einer unendlichen, total beschränkten Menge gibt es also Punktepaare mit beliebig kleiner Entfernung, also auch in jeder unendlichen Teilmenge einer total beschränkten Menge. Wenn umgekehrt jede unendliche Teilmenge von \(A\) Punktpaare mit beliebig kleiner Entfernung enthält, so sei \(a_1\) ein beliebiger Punkt von \(A\), \(a_2\) ein weiterer mit \(\overline{a_1a_2}\geqq\varrho\), \(a_3\) ein dritter mit \(\overline{a_1a_3}\geqq\varrho\), \(\overline{a_2a_3}\geqq\varrho\) usw. Dies Verfahren muß einmal abbrechen, auf Grund der Voraussetzung, d. h. für ein bestimmtes \(n\) gibt es keinen Punkt \(a_{n+1}\) mehr, der von allen vorigen eine Entfernung \(\geqq\varrho\) hätte. Dann ist aber \(A\) in der Summe der \(n\) Kugeln mit den Mittelpunkten \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) und den Radien \(\varrho\) enthalten; da dies für jedes \(\varrho\) durchführbar ist, so ist \(A\) total beschränkt.

Wir sahen, daß eine total beschränkte Menge auch beschränkt ist. \emph{Im euklidischen Raume ist umgekehrt jede schlechthin beschränkte Menge auch total beschränkt}; das folgt (wenn wir statt der Kugeln mit Würfeln operieren, denen wir nebenbei ihre Begrenzung zurechnen wollen) höchst einfach aus der Möglichkeit, einen Würfel in eine endliche Anzahl von Teilwürfeln zu zerlegen, in denen der Maximalabstand zweier Punkte beliebig klein wird. In einem allgemeinen metrischen Raume ist die totale Beschränktheit aber keineswegs eine Folge der einfachen. Das kann man schon daraus schließen, daß man jeden metrischen Raum durch eine veränderte Definition der Entfernung in einen beschränkten verwandeln kann, indem man z. B. die Entfernung \(\varrho\) durch \(\varrho'=\frac{\varrho}{1+\varrho}<1\) ersetzt.\Fn{Auch diese Entfernungen erfüllen das Dreiecksaxiom; aus \(\varrho+\sigma\geqq\tau\) folgt nämlich \(\varrho'+\sigma'\geqq\tau'\).} Die ganzzahligen Punkte einer Geraden haben jetzt paarweise Entfernungen \(\geqq\frac{1}{2}\) und bilden also nach I keine total beschränkte Menge, wohl aber eine beschränkte. Ein anderes Beispiel geben die Punkte
\[(1,0,0,0,\ldots)\quad(0,1,0,0,\ldots)\quad(0,0,1,0,\ldots)\quad\ldots\]
eines \Name{Hilbert}schen Raumes (\Go{de-K8-5}{§ 5}, IV), die paarweise die Entfernung \(\sqrt{2}\) haben.

Eine Menge mit einem Häufungspunkt enthält gewiß Punktpaare mit beliebig kleiner Entfernung (gleichviel ob der Häufungspunkt ihr angehört oder nicht); daraus folgt:

II. \emph{Jede kompakte Menge ist total beschränkt.}

Wir haben dies auch schon beim Beweise von \Go{de-K8-3}{§ 3}, X eingesehen. \NFolio{313}Daß II nicht umkehrbar, also die totale Beschränktheit nur eine notwendige, keine hinreichende Bedingung für Kompaktheit ist, lehrt immer noch die Menge der rationalen Zahlen (als Raum \(E\) gedacht). Wir werden aber jetzt zeigen, daß eine Annahme, die der Einführung der irrationalen Zahlen analog ist, den Satz II umkehrbar macht, und daß man diese Annahme, falls sie von vornherein nicht erfüllt ist, durch nachträgliche „Vervollständigung“ des Raumes verwirklichen kann. Mehr läßt sich offenbar nicht erzwingen, ohne die Metrik des Raumes zu zerstören: eine nicht total beschränkte Menge behält nach I diesen Charakter, solange man die Entfernungen ihrer Punktpaare nicht ändert, und ist in keinem metrischen Raume kompakt. (Die euklidische Ebene \(E\) wird durch Hinzufügung eines unendlich fernen Punktes nach \Go{de-K8-5}{§ 5}, II kompakt, aber \(E+\{\infty\}\) ist kein metrischer Raum.)

Unter den total beschränkten Mengen zeichnen wir gewisse als \emph{Fundamentalmengen} aus: eine Fundamentalmenge heiße eine \emph{unendliche Menge, von der, für jedes positive \(\varrho\), fast alle Punkte in einer Kugel vom Radius \(\varrho\) liegen}. Daß eine Fundamentalmenge total beschränkt ist, bedarf keines Beweises. Eine konvergente Menge ist eine Fundamentalmenge, denn eine Kugel mit ihrem Limes als Mittelpunkt enthält bei beliebigem Radius fast alle Punkte der Menge. Umgekehrt können wir zunächst nur behaupten, daß eine Fundamentalmenge \(A\) entweder konvergent oder divergent ist. Denn ist sie nicht divergent, so sei \(x\) einer ihrer Häufungspunkte. Für ein bestimmtes \(\varrho\) sei \(y\) der Mittelpunkt einer Kugel vom Radius \(\varrho\), die fast alle Punkte \(a\) der Menge \(A\) enthält. Da nun, für unendlich viele \(a\), \(\overline{xa}<\varrho\) und für fast alle \(\overline{ya}<\varrho\) ist, also noch für unendlich viele beides stattfindet, so muß \(\overline{xy}<2\varrho\) sein; dann ist aber, für fast alle \(a\), \(\overline{xa}<3\varrho\), also ist \(x=\lim A\).

III. \emph{Jede unendliche, total beschränkte Menge enthält eine Fundamentalmenge als Teilmenge.}

\(A\) sei unendlich und total beschränkt; \(\varrho_1>\varrho_2>\ldots\) eine abnehmende, nach \(0\) konvergente Folge positiver Zahlen. Es gibt, wie wir sahen, eine Kugel \(U_1\) vom Radius \(\varrho_1\), die eine unendliche Teilmenge \(A_1\) von \(A\) enthält; \(a_1\) sei ein Punkt von \(A_1\). Ebenso gibt es weiter, da \(A_1-\{a_1\}\) auch noch unendlich und total beschränkt ist, eine Kugel \(U_2\) vom Radius \(\varrho_2\), die eine unendliche Teilmenge \(A_2\) der letztgenannten Menge enthält; ist wieder \(a_2\) ein Punkt von \(A_2\), so gibt es eine Kugel \(U_3\) vom Radius \(\varrho_3\), die eine unendliche Teilmenge \(A_3\) von \(A_2-\{a_2\}\) enthält usw. Nach dieser Konstruktion ist also \(U_n\) eine Kugel vom Radius \(\varrho_n\), die eine unendliche Teilmenge \(A_n\) \NFolio{314}von \(A\) enthält; ferner \(A_1\supset A_2\supset A_3\supset\ldots\) und \(a_n\) ein Punkt von \(A_n-A_{n+1}\). Die Punkte \(a_n\) sind paarweise verschieden und bilden eine Fundamentalmenge. Denn ist \(\varrho\) beliebig und \(n\) so groß, daß \(\varrho_n\leqq\varrho\), so sind fast alle Punkte dieser Menge, nämlich \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\), in \(U_n\), also auch in einer Kugel vom Radius \(\varrho\) enthalten.

Soll nun der Satz II umkehrbar, also jede total beschränkte Menge kompakt sein, so muß insbesondere jede Fundamentalmenge kompakt, also konvergent sein. Umgekehrt, ist jede Fundamentalmenge konvergent, so ist jede total beschränkte Menge kompakt; denn jede unendliche Teilmenge \(A\) von ihr enthält eine Fundamentalmenge, und deren Limes ist ein Häufungspunkt von \(A\). Wir sehen also:

IV. \emph{Damit jede total beschränkte Menge kompakt sei, ist die Konvergenz jeder Fundamentalmenge notwendig und hinreichend.}

In einer gebräuchlicheren Form läßt sich dies auch mit Hilfe von \emph{Punktfolgen} ausdrücken. Wir nennen \((a_1,a_2,\ldots)\) eine \emph{Fundamentalfolge}, wenn für jedes positive \(\varrho\) fast alle Punkte in einer Kugel vom Radius \(\varrho\) liegen, wenn also für jedes \(\varrho\) ein Punkt \(x\) und eine Zahl \(n\) existiert derart, daß \(a_n,a_{n+1},\ldots\) von \(x\) eine Entfernung \(<\varrho\) haben. Alle diese Punkte haben dann voneinander eine Entfernung \(<2\varrho\), und wir können eine Fundamentalfolge also auch durch die zweite Bedingung definieren\Fn{Oder: für jedes \(\varrho\) soll ein \(n\) existieren derart, daß \(\overline{a_na_p}<\varrho\) für \(p>n\). Oder: für jede Folge natürlicher Zahlen \(p_1<p_2<\ldots\) soll \(\lim\overline{a_na_{p_n}}=0\) sein. Wenn die \(a_n\) eine Fundamentalfolge bilden und \(\lim\overline{a_nb_n}=0\), so bilden auch die \(b_n\) eine Fundamentalfolge.}: für jedes positive \(\varrho\) soll eine Zahl \(n\) existieren so, daß \(\overline{a_pa_q}<\varrho\) für \(p\geqq n,q\geqq n\). Wie oben sieht man, daß eine konvergente Folge eine Fundamentalfolge ist, und umgekehrt eine Fundamentalfolge nur konvergent oder divergent sein kann. Eine leichte Überlegung formt IV in den Satz um:

V. \emph{Damit jede total beschränkte Menge kompakt sei, ist die Konvergenz jeder Fundamentalfolge notwendig und hinreichend.}

Denn eine divergente Fundamentalmenge liefert in ihren abzählbaren Teilmengen divergente Fundamentalfolgen, und eine divergente Fundamentalfolge liefert als Menge ihrer verschiedenen Punkte eine divergente Fundamentalmenge. Konvergenz aller Fundamentalmengen und Konvergenz aller Fundamentalfolgen sind also gleichbedeutend.

\NFolio{315}Wir haben (\Go{de-K7-9}{Kap. VII, § 9}) gesehen, daß im eindimensionalen euklidischen Raume oder in der Menge \(T\) der reellen Zahlen jede beschränkte, also erst recht jede total beschränkte Menge kompakt ist. Daraus folgt, daß in \(T\) jede Fundamentalfolge konvergiert:

VI (Konvergenztheorem von \Name{Cauchy}). \emph{Eine Folge reeller Zahlen konvergiert dann und nur dann, wenn sie eine Fundamentalfolge ist.}

Dies ist ja in der Tat das von \Name{Cauchy} herrührende, sogenannte allgemeine Konvergenzkriterium.

Wir wollen einen metrischen Raum \emph{vollständig} nennen, \emph{wenn jede Fundamentalfolge konvergiert}.\Fn{M. \Name{Fréchet} sagt: der Raum „gestattet eine Verallgemeinerung des Theorems von \Name{Cauchy}“.} \emph{In einem vollständigen Raume sind also kompakte Mengen und total beschränkte Mengen identisch.}

Wir zeigen schließlich noch, wie man einen beliebigen metrischen Raum \(E\) stets \emph{zu einem vollständigen erweitern} oder, präziser, auf eine Teilmenge eines vollständigen Raumes \(\mathsf{E}\) umkehrbar eindeutig und entfernungstreu abbilden kann. Das Verfahren ist genau der Methode von G. \Name{Cantor} und Ch. \Name{Méray} nachgebildet, die irrationalen Zahlen durch Fundamentalfolgen rationaler Zahlen zu definieren\Fn{Natürlich sind, solange nur die rationalen Zahlen existieren und die irrationalen erst geschaffen werden sollen, gewisse Vorsichtsmaßregeln notwendig, die uns auf unserem Standpunkt erspart bleiben.}, und besteht einfach darin, die Fundamentalfolgen \(\alpha=(a_1,a_2,\ldots)\) aus Punkten des Raumes \(E\) ihrerseits als Elemente eines zweiten Raumes \(\mathsf{E}\) anzusehen.

Sind \(\alpha=(a_1,a_2,\ldots)\), \(\beta=(b_1,b_2,\ldots)\) zwei Fundamentalfolgen, so bilden die Entfernungen \(\varrho_n=\overline{a_nb_n}\) entsprechender Punkte eine Fundamentalfolge reeller Zahlen. In der Tat: bei beliebigem positivem \(\varepsilon\) gibt es eine Zahl \(n\) derart, daß, für \(p,q\geqq n\), \(\overline{a_pa_q}\) und \(\overline{b_pb_q}<\varepsilon\) sind. Dann ist
\[\overline{a_pb_p}\leqq\overline{a_pa_q}+\overline{a_qb_q}+\overline{b_qb_p}<\overline{a_qb_q}+2\varepsilon,\]
also \(\varrho_p-\varrho_q<2\varepsilon\) und, wenn man \(q\) und \(p\) vertauscht, \(|\varrho_p-\varrho_q|<2\varepsilon\), woraus das Gesagte hervorgeht. Wegen des \Name{Cauchy}schen Theorems existiert also \(\lim\varrho_n\), und diese Zahl wird als Entfernung
\[\overline{\alpha\beta}=\lim\overline{a_nb_n}\]
der beiden Fundamentalfolgen definiert. Sie erfüllt das Dreiecksaxiom, da aus \(\overline{a_nb_n}+\overline{b_nc_n}\geqq\overline{a_nc_n}\) durch Grenzübergang \(\overline{\alpha\beta}+\overline{\beta\gamma}\geqq\overline{\alpha\gamma}\) folgt; um das Koinzidenzaxiom gültig zu machen, müssen wir ähnlich wie in einem früheren Falle (\Go{de-K8-6}{§ 6}) für zwei Fundamentalfolgen \NFolio{316}mit verschwindender Entfernung eine Verabredung treffen, sei es, daß wir nur eine von ihnen in \(\mathsf{E}\) aufnehmen oder für \(\overline{\alpha\beta}=0\) einfach \(\alpha=\beta\) definieren mit erweiterter Bedeutung des Gleichheitszeichens.

Unter den Fundamentalfolgen sind die \emph{konstanten} \((a,a,\ldots)\) aus lauter gleichen Punkten ausgezeichnet; ihre Menge ist auf \(E\) umkehrbar eindeutig und entfernungstreu bezogen, da die Entfernung der Folgen \((a,a,\ldots)\) und \((b,b,\ldots)\) gleich \(\overline{ab}\) ist. Es wird daher erlaubt und im Interesse einfacherer Bezeichnung erwünscht sein, die konstante Folge \((a,a,\ldots)\) direkt mit \(a\) zu identifizieren, so daß \(E\) Teilmenge von \(\mathsf{E}\) wird. \(E\) ist in \(\mathsf{E}\) dicht. Denn zu jeder Fundamentalfolge \(\alpha=(a_1,a_2,\ldots)\) gibt es bei beliebigem \(\varrho\) einen Punkt \(x\) derart, daß, für hinlänglich großes \(n\), \(\overline{xa_n}<\varrho\) wird; daraus folgt \(\lim\overline{xa_n}\leqq\varrho\) oder \(\overline{x\alpha}\leqq\varrho\), d. h. die Fundamentalfolge \(\alpha\) und die konstante Folge \(x\) haben eine Entfernung \(\leqq\varrho\). Weiter ist aber, wenn die konstanten Folgen \(a_n=(a_n,a_n,\ldots)\) in Betracht gezogen werden, \(\overline{\alpha a_n}\leqq\overline{\alpha x}+\overline{xa_n}<2\varrho\) für hinlänglich großes \(n\), also \(\lim\overline{\alpha a_n}=0\). Nennen wir die Folgen von Elementen aus \(\mathsf{E}\) der Deutlichkeit wegen Sequenzen, so können wir also sagen: bilden die \(a_n\) in \(E\) eine Fundamentalfolge \(\alpha\), so bilden die konstanten Folgen \(a_n\) in \(\mathsf{E}\) eine konvergente Sequenz mit dem Limes \(\alpha\).

Nunmehr ist die Vollständigkeit von \(\mathsf{E}\) leicht zu beweisen. Wir sahen (\Go{de-f-314}{S. 314} Anm.), daß von zwei Sequenzen \(\alpha_1,\alpha_2,\ldots\) und \(\beta_1,\beta_2,\ldots\) mit \(\lim\overline{\alpha_n\beta_n}=0\) die eine zugleich mit der andern eine Fundamentalsequenz ist. Ist nun \(\alpha_1,\alpha_2,\ldots\) eine Fundamentalsequenz, so kann man wegen der Dichtigkeit von \(E\) in \(\mathsf{E}\) zu jedem \(\alpha_n\) eine konstante Folge \(x_n\) mit \(\overline{\alpha_nx_n}<\frac{1}{n}\) oder \(\lim\overline{\alpha_nx_n}=0\) bestimmen. Dann bilden die \(x_n\) ebenfalls eine Fundamentalsequenz, also in \(E\) eine Fundamentalfolge\Fn{Wegen der Entfernungstreue: man nehme die zweite Definition der Fundamentalfolge.} \(\xi=(x_1,x_2,\ldots)\), und es ist \(\lim\overline{\xi x_n}=0\), also auch \(\lim\overline{\xi\alpha_n}=0\), d. h. die Fundamentalsequenz \(\alpha_1,\alpha_2,\ldots\) ist konvergent mit dem Limes \(\xi\).

Der Übergang von \(E\) zu \(\mathsf{E}\) ist das metrische Analogon zur Ausfüllung der Lücken geordneter Mengen (\Go{de-K4-5}{Kap. IV, § 5}); für diese gibt die \Name{Dedekind}sche, für jenen die \Name{Cantor}sche Theorie der Irrationalzahlen das Vorbild.

Die wichtigste Klasse vollständiger Räume ist die der \emph{euklidischen}. Bilden in \(E_n\) die Punkte \(a_1,a_2,\ldots\) eine Fundamentalfolge und sind \(a_{p1},\penalty300 a_{p2},\penalty300 \ldots,\penalty300 a_{pn}\) die Koordinaten von \(a_p\), so folgt aus \NFolio{317}der Definition der Entfernung, daß auch die ersten Koordinaten \(a_{11},a_{21},\ldots\) eine Fundamentalfolge bilden (weil \(|a_{p1}-a_{q1}|\leqq\overline{a_pa_q}\)) und also einen Limes \(x_1\) haben; das gleiche gilt für die übrigen Koordinaten, die nach Limites \(x_2,\ldots,x_n\) konvergieren. Für den Punkt \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) folgt dann aber \(\lim\overline{xa_p}=0\), also \(x=\lim a_p\). Also ist \(E_n\) ein vollständiger Raum; danach sind kompakte und total beschränkte Mengen, überdies (\Go{de-f-312}{S. 312}) total beschränkte und schlechthin beschränkte Mengen identisch; also sind kompakte und beschränkte Mengen identisch.

Auch der \Name{Hilbert}sche Raum (\Go{de-K8-5}{§ 5}, IV) ist vollständig. Bilden die Punkte \(a_1,a_2,\ldots\) eine Fundamentalfolge und ist
\[a_p=(a_{p1},a_{p2}\ldots,a_{pn},\ldots),\text{\Sic{h31}}\]
so folgt wie oben, daß \(\lim_p a_{pn}=x_n\) existiert. Zu jedem positiven \(\varrho\) ist eine Zahl \(m\) angebbar so, daß für \(p\geqq m\), \(q\geqq m\)
\[\overline{a_pa_q}<\varrho,\quad\sum_n(a_{pn}-a_{qn})^2<\varrho^2.\]
Für jede natürliche Zahl \(N\) ist dann auch
\[\sum_1^N{}^n(a_{pn}-a_{qn})^2<\varrho^2.\]
Daraus folgt für \(\lim\frac{1}{q}=0\)
\[\sum_1^N{}^n(a_{pn}-x_n)^2\leqq\varrho^2,\]
daraus für \(\lim\frac{1}{N}=0\)
\[\sum_n(a_{pn}-x_n)^2\leqq\varrho^2.\]
Also hat die Zahlenfolge \(x=(x_1,x_2,\ldots)\) von \(a_p\) eine Entfernung (d. h. \(x\) gehört dem \Name{Hilbert}schen Raume an, \(\sum x_n{}^2\) konvergiert) und es ist \(\overline{xa_p}\leqq\varrho\) für \(p\geqq m\), also \(\lim\overline{xa_p}=0\), die Fundamentalfolge konvergiert nach \(x\).

Der „Raum“ der stetigen Funktionen (\Go{de-K8-5}{§ 5}, V) ist bei der ersten Entfernungsdefinition vollständig; denn eine Fundamentalfolge konvergiert \emph{gleichmäßig} gegen einen Limes, der mithin wieder eine stetige Funktion ist (die Ausführung können wir dem Leser überlassen).

Jede abgeschlossene Menge eines vollständigen Raumes ist wieder ein vollständiger Raum. Ein kompakter metrischer Raum ist a fortiori vollständig; jede kompakte abgeschlossene Menge eines metrischen Raumes ist ein kompakter metrischer Raum, also vollständig. Natürlich ist dieser Übergang von einem Raum zu seiner Teilmenge mit unveränderten Entfernungen gedacht.

\UnitStart{K8-9}{2}{§ 9. Vollständige Räume}{0}
\NFolio{318}\SecTitle{§ 9. Vollständige Räume.}
Die wesentlichste Eigenschaft eines vollständigen Raumes ist, daß er über die \emph{Mächtigkeit} gewisser Mengen eine Aussage gestattet. Es gilt zunächst der Satz:

I. \emph{In einem vollständigen Raume hat eine absteigende Folge beschränkter, abgeschlossener, von Null verschiedener Mengen \(A_1\supseteqq A_2\supseteqq\ldots\), deren Breite nach Null konvergiert, stets einen und nur einen gemeinsamen Punkt.}

Unter der Breite einer beschränkten Menge verstanden wir die obere Schranke der Entfernungen ihrer Punktpaare. Daß \(\gD(A_1,A_2,\ldots)\) nicht zwei verschiedene Punkte haben kann, wenn die Breite \(\varrho_n\) von \(A_n\) nach \(0\) konvergiert, ist selbstverständlich. Andererseits sei \(a_n\) ein Punkt von \(A_n\); die Punkte \(a_1,a_2,\ldots\) bilden dann eine Fundamentalfolge, da die zu \(A_n\) gehörigen Punkte \(a_n,a_{n+1},\ldots\) alle von \(a_n\) einen Abstand \(\leqq\varrho_n\) haben, den man beliebig klein machen kann. Also existiert \(x=\lim a_n\); dies ist ein \(\alpha\)-Punkt für jedes \(A_n\), also ein Punkt von \(A_n\) selbst und demnach von \(\gD(A_1,A_2,\ldots)\).

Der Satz I hat eine große Ähnlichkeit mit dem \Name{Cantor}schen Durchschnittssatz (\Go{de-K7-4}{Kap. VII, § 4}, I); er ist aber zugleich allgemeiner als dieser, da er von beschränkten Mengen handelt, die ja in einem vollständigen Raume nicht kompakt zu sein brauchen\Fn{Das Beispiel \Go{de-f-312}{S. 312} gab eine beschränkte, aber nicht total beschränkte, also nicht kompakte Menge im vollständigen \Name{Hilbert}schen Raume.}, und spezieller, insofern er die Bedingung der nach Null konvergierenden Breite hinzufügt.

Wir werden den Satz insbesondere auf \emph{abgeschlossene Kugeln} \(V_x\) anwenden: darunter verstehen wir die Menge der Punkte \(y\), die von einem Punkt \(x\) eine Entfernung \(\leqq\varrho\) haben, während \(U_x\) nach wie vor die Menge der Punkte mit \(\overline{xy}<\varrho\) bedeutet. Daß \(E-V_x\) ein Gebiet, also \(V_x\) abgeschlossen ist, bedarf keines Beweises. Die durch gleichen Mittelpunkt und Radius verbundenen \(U_x\), \(V_x\) mögen \emph{entsprechend} heißen; man beachte übrigens, daß im allgemeinen nicht, wie im euklidischen Raume, \(U_x\) mit der Menge \(V_{xi}\) der inneren Punkte von \(V_x\) und \(V_x\) mit \(U_{x\alpha}\) identisch zu sein braucht. Ist \(\varrho'<\varrho<\varrho''\), so ist \(V_x'\subseteqq U_x\subseteqq V_x\subseteqq U_x''\). Jeder Punkt \(x\) eines Gebietes hat auch eine dem Gebiet angehörige abgeschlossene Umgebung \(V_x\).

II (Satz von \Name{Cantor}). \emph{In einem vollständigen Raume ist eine abgeschlossene Menge mit nichtverschwindendem Kern mindestens von der Mächtigkeit des Kontinuums.}

\NFolio{319}III (Satz von \Name{Young}). \emph{In einem vollständigen Raume ist eine Menge \(G_\delta\) (Durchschnitt einer Gebietsfolge) mit nichtverschwindendem Kern mindestens von der Mächtigkeit des Kontinuums.}

Wir beweisen beide Sätze gemeinschaftlich; überdies ist II ein Spezialfall von III, da jede abgeschlossene Menge eines metrischen Raumes ein \(G_\delta\) ist (\Go{de-K8-7}{§ 7}).

Zunächst sei \(A\) eine nichtverschwindende insichdichte Menge, \(a_1\) und \(a_2\) zwei ihrer Punkte, die wir mit abgeschlossenen Kugeln \(V_1\) und \(V_2\) umgeben, die keinen Punkt gemeinsam haben. In dem zu \(V_1\) entsprechenden Kugelinnern \(U_1\) liegen, da \(a_1\) Häufungspunkt von \(A\) ist, unendlich viele Punkte dieser Menge; zwei davon, \(a_{11}\) und \(a_{12}\), umgeben wir mit abgeschlossenen Kugeln \(V_{11}\) und \(V_{12}\), die in \(V_1\) liegen und keinen gemeinsamen Punkt haben. Ebenso verfahren wir mit \(V_2\): zwei Punkte \(a_{21}\) und \(a_{22}\), die zu \(A\) gehören und in \(U_2\) liegen, umgeben wir mit abgeschlossenen Kugeln \(V_{21}\) und \(V_{22}\), die zueinander fremd sind und in \(V_2\) liegen. So fahren wir fort: da \(a_{11}\) Häufungspunkt von \(A\) ist und in dem zu \(V_{11}\) entsprechenden \(U_{11}\) unendlich viele Punkte von \(A\) liegen, so können wir zwei von diesen Punkten, \(a_{111}\) und \(a_{112}\), mit abgeschlossenen, in \(V_{11}\) liegenden und zueinander fremden Kugeln \(V_{111}\) und \(V_{112}\) umgeben usw. Für jede aus den Ziffern \(1\), \(2\) gebildete Ziffernfolge \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) erhalten wir so eine Folge abgeschlossener Kugeln
\[V_p\supseteqq V_{pq}\supseteqq V_{pqr}\supseteqq\ldots,\]
deren Mittelpunkte \(a_p,\penalty300 a_{pq},\penalty300 a_{pqr},\penalty300 \ldots\) Punkte von \(A\) sind, und wobei \(V_1\) und \(V_2\), \(V_{p1}\) und \(V_{p2}\), \(V_{pq1}\) und \(V_{pq2},\ldots\) keinen gemeinsamen Punkt haben.

Bei dieser Konstruktion hindert nichts, die Radien von \(V_1\) und \(V_2\) etwa kleiner als \(1\), die von \(V_{11}\), \(V_{12}\), \(V_{21}\), \(V_{22}\) kleiner als \(\frac{1}{2}\), die der acht nächstfolgenden Kugeln kleiner als \(\frac{1}{3}\) zu wählen usf. Für jede der obengenannten Kugelfolgen konvergieren dann die Radien oder die Breiten der Kugeln nach Null; demnach bestimmt jede solche Folge einen Durchschnitt
\[\{x\}=\gD(V_p,V_{pq},V_{pqr},\ldots),\]
der sich auf einen einzigen Punkt reduziert, und wegen der Fremdheit von \(V_1\) und \(V_2\) usw. gehören zu verschiedenen Zahlenfolgen \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) verschiedene Punkte \(x\). Die Menge dieser Durchschnittspunkte ist also von der Mächtigkeit \(2^{\aleph_0}=\aleph\) des Kontinuums.

Hiernach vollendet sich der Beweis der fraglichen Sätze folgendermaßen:

Ist \(A\) in einer abgeschlossenen Menge \(F\) enthalten, so ist jedes \(x\), als Limes der Fundamentalfolge \((a_p,\penalty300 a_{pq},\penalty300 a_{pqr},\penalty300 \ldots)\), ein \(\alpha\)-Punkt \NFolio{320}von \(A\), also Punkt von \(F\); \(F\) hat mindestens die Mächtigkeit des Kontinuums.

Ist \(A\) in einer Menge \(G_\delta=\gD(G_1,G_2,\ldots)\) enthalten, so unterwerfen wir die \(V\) noch einer weiteren Bedingung: da \(a_1\) und \(a_2\) Punkte des Gebiets \(G_1\) sind, können wir \(V_1\) und \(V_2\) in \(G_1\) liegend annehmen, ebenso \(V_{11}\), \(V_{12}\), \(V_{21}\), \(V_{22}\) in \(G_2\), die acht nächstfolgenden Kugeln in \(G_3\) usw. Dann ist
\[\gD(V_p,V_{pq},V_{pqr},\ldots)\subseteqq\gD(G_1,G_2,G_3,\ldots),\]
also jedes \(x\) Punkt von \(G_\delta\), \(G_\delta\) hat mindestens die Mächtigkeit \(\aleph\).

Damit sind die Sätze bewiesen; wir knüpfen die weiteren Betrachtungen an den allgemeineren Satz III an. Es folgt sogleich noch mehr: auch \(V_1\) enthält mindestens \(2^{\aleph}\)\Sic{h32} Punkte \(x\), und da \(V_1\) einen beliebig kleinen Radius haben darf, so ist \(a_1\) Verdichtungspunkt von \(G_\delta\). Hierbei ist \(a_1\) ein beliebiger Punkt von \(A\), \(A\) eine insichdichte Teilmenge von \(G_\delta\). \emph{Der Kern der Menge \(G_\delta\) ist also in der Menge ihrer Verdichtungspunkte enthalten.}

Von besonderer Bedeutung werden diese Resultate in einem vollständigen Raum \emph{mit abzählbarer dichter Teilmenge}, wo also die Folgen des zweiten Abzählbarkeitsaxioms (\Go{de-K8-3}{§ 3}) hinzutreten. Wir sahen hier, daß für jede Menge \(A\) die Menge
\[A_v=\gD(A,A_\gamma)\]
der zu ihr gehörigen Verdichtungspunkte insichdicht, also im Kern \(A_k\) enthalten ist (\(A_v\subseteqq A_k\)). Andererseits, ist \(A\) eine Menge \(G_\delta\), so hatten wir soeben gefunden, daß \(A_k\subseteqq A_\gamma\) oder \(A_k\subseteqq A_v\); beides zusammen gibt \(A_k=A_v\). Für eine abgeschlossene Menge \(A\) ist insbesondere \(A_k=A_\gamma\), und für eine perfekte Menge, die ja ihr eigener Kern ist, \(A=A_\gamma\). (Daß umgekehrt eine Menge \(A\), für die \(A=A_\gamma\), perfekt ist, konnte schon im vorigen Kapitel bewiesen werden, denn dann ist \(A\) abgeschlossen und insichdicht, weil \(A_\gamma\) abgeschlossen und \(A\subseteqq A_\beta\) ist.) Ferner ist \(A-A_v\) höchstens abzählbar und endlich \(E\) selbst, also jede Punktmenge höchstens von der Mächtigkeit des Kontinuums. Das gibt folgendes Resultat:

IV. \emph{In einem vollständigen Raum mit abzählbarer dichter Teilmenge ist jede Menge \(A\), die ein \(G_\delta\) (Durchschnitt einer Folge von Gebieten) ist, von der Mächtigkeit des Kontinuums, falls sie einen nichtverschwindenden Kern hat, andernfalls höchstens abzählbar. Der Kern \(A_k\) ist mit der Menge \(A_v=\gD(A,A_\gamma)\) der zu \(A\) gehörigen Verdichtungspunkte identisch; für eine abgeschlossene Menge ist \(A_k=A_\gamma\), für eine perfekte Menge \(A=A_\gamma\).}

\KlA
\emph{Anwendungen.} Eine perfekte Menge, die nicht Null ist, ist von der Mächtigkeit des Kontinuums.

\NFolio{321}Eine Menge kann höchstens auf eine Weise in einen perfekten und einen höchstens abzählbaren Bestandteil gespalten werden. Denn soll \(A=P+Q\), \(P\) perfekt, \(Q\) höchstens abzählbar sein, so ist \(P_\gamma=P\), \(Q_\gamma=0\), also \(A_\gamma=\gS(P_\gamma,Q_\gamma)=P\); der perfekte Bestandteil ist \(A_\gamma\). Die Zerlegung ist also dann und nur dann möglich, wenn \(A\supseteqq A_\gamma\) (eine solche Menge braucht weder abgeschlossen noch insichdicht zu sein).

Eine abzählbare Menge, die einen nichtverschwindenden Kern hat (z. B. die der rationalen Punkte eines euklidischen Raumes), ist kein \(G_\delta\), wohl aber wie jede abzählbare Menge ein \(F_\sigma\). Das Komplement einer solchen Menge (z. B. die der irrationalen Punkte) ist kein \(F_\sigma\), wohl aber ein \(G_\delta\). Da jede separierte Menge ein \(G_\delta\) ist (\Go{de-f-306}{S. 306}), so ist, damit eine abzählbare Menge ein \(G_\delta\) sei, notwendig und hinreichend, daß sie separiert sei.

Wüßte man für \emph{alle} Mengen eines euklidischen Raumes, was man nach IV von den abgeschlossenen Mengen \(F\) oder den Mengen \(G_\delta\) weiß, daß sie nämlich endlich, abzählbar oder von der Mächtigkeit \(\aleph\) sind, so wäre \(\aleph\) die nächste Mächtigkeit über \(\aleph_0\) und damit die Kontinuumfrage im Sinne der \Name{Cantor}schen Vermutung \(\aleph=\aleph_1\) entschieden. Um aber einzusehen, wie weit man noch von diesem Ziel entfernt ist, genügt es sich zu erinnern, daß das System der Mengen \(F\) oder \(G_\delta\) nur einen verschwindend kleinen Teil des Systems aller Punktmengen bildet (\Go{de-f-305}{S. 305}).

Offenbar ist auch jede Menge \(F_\sigma=\gS(F_1,F_2,\ldots)\) endlich, abzählbar oder von der Mächtigkeit \(\aleph\), denn entweder sind alle \(F_n\) höchstens abzählbar oder mindestens eins ist von der Mächtigkeit \(\aleph\); dasselbe gilt von den Mengen \(G_{\delta\sigma}\). Für diese Mengen entscheidet aber nicht mehr das Verschwinden oder Nichtverschwinden des Kerns über die Mächtigkeit; eine Menge \(F_\sigma\) mit nichtverschwindendem Kern kann abzählbar sein (z. B. die Menge der rationalen Punkte).

\KlE
Jede kompakte unendliche Menge \(A\) eines metrischen Raumes kann als Teilmenge des kompakten, also vollständigen Raumes \(A_\alpha\) mit abzählbarer dichter Teilmenge (\Go{de-K8-3}{§ 3}, X) aufgefaßt werden; ist sie also abgeschlossen oder ein \(G_\delta\), so ist sie abzählbar oder von der Mächtigkeit \(\aleph\), je nachdem ihr Kern verschwindet oder nicht. Die Komponenten einer kompakten abgeschlossenen metrischen Menge bilden nach \Go{de-K8-6}{§ 6}, XI wieder eine solche, im Sinne der Distanzen; \emph{eine kompakte abgeschlossene Menge hat also entweder höchstens abzählbar viele oder \(\aleph\) Komponenten}, je nachdem der Kern der Komponentenmenge verschwindet oder nicht. (Der Bestimmung des Kerns sind die Distanzen zugrunde zu legen, die, wie erinnerlich, in gewisser Weise durch die unteren Entfernungen vertreten werden können.)

Bei dem Beweise der Sätze II, III haben wir eine (spezielle) Menge \(X\) folgender Art verwendet: es seien \(A_1,\penalty300 A_2,\penalty300 A_{11},\penalty300 A_{12},\penalty300 A_{21},\penalty300 A_{22},\penalty300 \ldots\) \NFolio{322}nichtverschwindende abgeschlossene beschränkte Mengen; für jede aus den Ziffern \(1\), \(2\) gebildete Folge \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) sei
\[A_p\supset A_{pq}\supset A_{pqr}\supset\ldots\]
und die Breite dieser Mengen konvergiere nach \(0\); endlich sei \(A_1\) fremd zu \(A_2\), \(A_{p1}\) fremd zu \(A_{p2}\), \(A_{pq1}\) fremd zu \(A_{pq2}\) usw. Dann soll \(X\) die Menge der Durchschnittspunkte oder die Summe der Durchschnitte
\[\{x\}=\gD(A_p,A_{pq},A_{pqr},\ldots)\]
dieser absteigenden Folgen sein, wofür man auch den Durchschnitt der Summen
\[X=\gD(\sum A_p,\sum A_{pq},\sum A_{pqr},\ldots)\]
setzen kann. Eine solche Menge \(X\), die wir zur Abkürzung eine \emph{dyadische} Menge nennen wollen, ist abgeschlossen, offenbar auch perfekt, und von der Mächtigkeit des Kontinuums. Ferner ist sie \emph{punkthaft}, wenn wir nämlich unter einer punkthaften Menge eine solche verstehen, deren sämtliche Komponenten aus einzelnen Punkten bestehen. Denn eine zusammenhängende Teilmenge von \(X\) ist auch eine solche von \(\sum A_p,\sum A_{pq},\ldots\) und muß dabei jedesmal ganz in einem Summanden liegen, also einer einzigen Folge \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\) angehören.

\Figs{\HF{11}}
Sind \(x\), \(x'\) zwei verschiedene Punkte von \(X\) und \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\), \((p',\penalty300 q',\penalty300 r',\penalty300 \ldots)\) die entsprechenden verschiedenen Ziffernfolgen, so ist hiermit eine natürliche Zahl \(k=k(x,x')\) bestimmt derart, daß die Ziffernfolgen in den ersten \(k-1\) Ziffern übereinstimmen, in der \(k^{\text{ten}}\) nicht. Wenn wir \(x\) und seine Ziffernfolge \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) festhalten und setzen:
\[\begin{aligned}\delta_1&=\delta(A_1,A_2),&d_1&=d(A_1,A_2)\\ \delta_2&=\delta(A_{p1},A_{p2}),&d_2&=d(A_{p1},A_{p2})\leqq d(A_p)\\ \delta_3&=\delta(A_{pq1},A_{pq2}),&d_3&=d(A_{pq1},A_{pq2})\leqq d(A_{pq})\text{ usw.},\end{aligned}\]
wo wie früher \(\delta(A,B)\), \(d(A,B)\) die untere und obere Entfernung der Mengen \(A\), \(B\) und \(d(A)\) die Breite von \(A\) bedeutet, so ist offenbar
\[\text{für }k(x,x')=k:\quad\delta_k\leqq\overline{xx'}\leqq d_k.\]
Hieraus ergibt sich unmittelbar: wenn \(x_n\) eine Folge von \(x\) verschiedener Punkte aus \(X\) durchläuft und \(k(x,x_n)=k_n\) gesetzt wird, so folgt aus \(\lim\overline{xx_n}=0:\lim\delta_{k_n}=0\), also \(\lim k_n=\infty\) (weil die \(\delta_k\) positiv sind), und umgekehrt aus \(\lim k_n=\infty:\lim d_{k_n}=0\), also \(\lim\overline{xx_n}=0\) (weil die Breiten von \(A_p,A_{pq},\ldots\) nach \(0\) konvergieren). Ordnen wir daher jetzt zwei dyadische Mengen \(X\), \(Y\) (desselben \NFolio{323}Raumes oder verschiedener Räume) einander in der Weise zu, daß die Punkte \(x,y\) mit derselben Ziffernfolge \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) einander entsprechen, so hat diese Funktionsbeziehung die Eigenschaft, daß aus \(\lim\overline{xx_n}=0\) stets \(\lim\overline{yy_n}=0\) folgt und umgekehrt; in der üblichen Ausdrucksweise (\Go{de-K9}{Kap. IX}) lassen sich also \emph{zwei dyadische Mengen umkehrbar eindeutig und beiderseits stetig} aufeinander abbilden.

Betrachten wir jetzt eine allgemeine Menge der gleichen Art, wo nur statt der fortgesetzten Zweiteilung eine beliebige, auch beliebig wechselnde Anzahl von Teilmengen in Betracht gezogen wird. Also: es gebe \(\pi\) paarweise fremde Mengen \(A_p\) \((p=1,\penalty300 2,\penalty300 \ldots,\penalty300 \pi)\); für festes \(p\) gebe es \(\varkappa_p\) paarweise fremde Mengen \(A_{pq}\) \((q=1,\penalty300 2,\penalty300 \ldots,\penalty300 \varkappa_p)\); für feste \(p,q\) gebe es \(\varrho_{pq}\) paarweise fremde Mengen \(A_{pqr}\) \((r=1,\penalty300 2,\penalty300 \ldots,\penalty300 \varrho_{pq})\) usw. Diese Zahlen seien \(\geqq 2\); alle Mengen seien beschränkt, abgeschlossen, von Null verschieden; für jede der hiermit definierten Ziffernfolgen \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) sei wieder \(A_p\supset A_{pq}\supset A_{pqr}\supset\ldots\) mit nach Null konvergenten Breiten, und \(X\) sei wie oben definiert. Wir wollen zeigen, daß dieses \(X\) dennoch nichts anderes als eine dyadische Menge ist, indem wir die \(A\) in gewisser Weise zusammenfassen und wieder spalten. Zur Abkürzung bedeute \(\xi\) einen endlichen Komplex von Ziffern \(pqr\ldots\) (also \(p,pq,pqr\), usw.), wobei wir uns die Komplexe gleicher Ziffernzahl lexikographisch geordnet denken, und \(\eta\) einen endlichen Komplex, der aus den Ziffern \(1\), \(2\) gebildet ist. Wir definieren dann die Mengen \(B_1,\penalty300 B_2,\penalty300 B_{11},\penalty300 \ldots\) durch Induktion folgendermaßen:
\[B_1=A_1+A_3+\ldots,\quad B_2=A_2+A_4+\ldots.\tag{\(\alpha\)}\]
(\(\beta\)) wenn \(B_\eta\) bereits als Summe von mindestens zwei Mengen \(A_\xi\) mit gleicher Ziffernzahl definiert und in lexikographischer Ordnung
\[B_\eta=A_\xi{}^{\mathrm{I}}+A_\xi{}^{\mathrm{II}}+A_\xi{}^{\mathrm{III}}+A_\xi{}^{\mathrm{IV}}+\ldots\]
ist, so sei
\[B_{\eta1}=A_\xi{}^{\mathrm{I}}+A_\xi{}^{\mathrm{III}}+\ldots,\quad B_{\eta2}=A_\xi{}^{\mathrm{II}}+A_\xi{}^{\mathrm{IV}}+\ldots.\]
(\(\gamma\)) wenn \(B_\eta\) einem einzigen \(A_\xi\) gleich ist, so sei
\[B_{\eta1}=A_{\xi1}+A_{\xi3}+\ldots,\quad B_{\eta2}=A_{\xi2}+A_{\xi4}+\ldots.\]

Wenn beispielsweise die folgenden Mengen \(A\) gegeben sind:
\[\begin{gathered}A_1\quad A_2\quad A_3;\\ A_{11}\quad A_{12}\quad A_{13},\quad A_{21}\quad A_{22}\quad A_{23}\quad A_{24},\quad A_{31}\quad A_{32};\text{ usw.}\end{gathered}\]
so ist zu setzen:
\[\begin{array}{llll}B_1=A_1+A_3,&&B_2=A_2;&\\ B_{11}=A_1,&B_{12}=A_3,&B_{21}=A_{21}+A_{23},&B_{22}=A_{22}+A_{24};\\ B_{111}=A_{11}+A_{13},&B_{112}=A_{12},&B_{121}=A_{31},&B_{122}=A_{32},\\ B_{211}=A_{21},&B_{212}=A_{23},&B_{221}=A_{22},&B_{222}=A_{24};\text{ usw.}\end{array}\] \NFolio{324}Aus dieser Bestimmung folgt unmittelbar: jedes \(B_\eta\) ist entweder ein \(A_\xi\) oder eine Summe von solchen mit gleicher Ziffernzahl; es ist beschränkt, abgeschlossen und von Null verschieden; \(B_{\eta1}\) ist fremd zu \(B_{\eta2}\) (auch \(B_1\) zu \(B_2\)); \(B_\eta\supseteqq B_{\eta1}+B_{\eta2}\), also \(B_\eta\supset B_{\eta1}\) und \(B_\eta\supset B_{\eta2}\). Jede Folge \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) enthält eine Teilfolge \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\); die Breiten der \(B\) nehmen nicht zu, konvergieren also mit den Breiten der \(A\) nach \(0\), und die \(B\) erzeugen eine dyadische Menge \(Y\); da der Durchschnitt einer absteigenden Folge gleich dem einer Teilfolge ist, so ist jeder Punkt \(y\) zugleich ein Punkt \(x\). Umgekehrt ist jedes \(A_\xi\) ein \(B_\eta\), jeder Punkt \(x\) also Durchschnittspunkt einer absteigenden Folge von Mengen \(B_\eta\), diese wieder Teilfolge einer Folge \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\), und demnach jeder Punkt \(x\) auch ein Punkt \(y\). Daher ist \(X=Y\), die Menge \(X\) ist dyadisch.

\emph{Jede kompakte perfekte punkthafte Menge eines metrischen Raumes ist dyadisch.} Sie zerfällt nämlich für hinlänglich kleines \(\varrho\) in mindestens zwei \(\varrho\)-Komponenten (\Go{de-f-301}{S. 301}) \(A=A_1+A_2+\ldots+A_\pi=\sum A_p\); für hinlänglich kleines \(\varrho_1<\varrho\) zerfällt sie in der Weise in \(\varrho_1\)-Komponenten, daß auch jedes einzelne \(A_p=\sum_q A_{pq}\) deren mindestens zwei enthält, usf. Ferner folgt aus \Go{de-K8-6}{§ 6}, VII, daß für eine absteigende Folge kompakter abgeschlossener nichtverschwindender Mengen deren Breite nach der Breite ihres Durchschnitts konvergiert; in unserem Fall konvergieren also die Breiten von \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\) nach \(0\), da ihr Durchschnitt eine Komponente von \(A\) ist, d. h. aus einem einzigen Punkte besteht. Die Menge
\[A=\gD(\sum A_p,\sum A_{pq},\ldots)\]
ist also dyadisch. Zwei solche Mengen sind daher immer eindeutige stetige Bilder voneinander.

Die Komponentenmenge \(\mathfrak{A}\) einer abgeschlossenen kompakten Menge \(A\) ist punkthaft; denn sind \(P\), \(Q\) zwei verschiedene Komponenten, so gibt es, weil die Komponenten auch Quasikomponenten sind, eine Zerlegung in zwei abgeschlossene Mengen
\[A=X+Y,\quad X=P+P'+\ldots,\quad Y=Q+Q'+\ldots,\]
und dieser entspricht, im Sinne der Distanzen, eine Zerlegung
\[\mathfrak{A}=\mathfrak{X}+\mathfrak{Y},\quad\mathfrak{X}=\{P,P',\ldots\},\quad\mathfrak{Y}=\{Q,Q',\ldots\}\]
in zwei ebenfalls abgeschlossene Komponentenmengen, da jedes Element von \(\mathfrak{X}\) von jedem Element von \(\mathfrak{Y}\) eine untere Entfernung \(\geqq\delta(X,Y)\) hat. \(P\), \(Q\) gehören also keiner zusammenhängenden Teilmenge \(\{P,Q,\ldots\}\) von \(\mathfrak{A}\) an.

Zwei abgeschlossene kompakte Mengen mit \emph{perfekten} Komponentenmengen, d. h. ohne isolierte Komponenten, lassen sich also \NFolio{325}\emph{komponentenweise} eineindeutig und beiderseits stetig aufeinander beziehen, d. h. jeder Komponente \(P\) der einen entspricht eine Komponente \(Q\) der andern so, daß aus \(\lim\delta(P,P_n)=0\) auch \(\lim\delta(Q,Q_n)=0\) folgt und umgekehrt.

Auf der geraden Linie enthält jede zusammenhängende Menge, wenn sie nicht aus einem Punkte besteht, eine Strecke, also innere Punkte; eine Randmenge ist hier stets punkthaft. (Daß umgekehrt eine punkthafte Menge Randmenge ist, gilt in jedem euklidischen Raum, da ein Kugelinneres zusammenhängend ist, \Go{de-K8-10}{§ 10}.) Unsere Beispiele von perfekten nirgendsdichten Mengen (\Go{de-f-253}{S. 253}) geben also auch solche von punkthaften Mengen; damals hatten wir allerdings auf die Beschränktheit keinen Wert gelegt, die man durch Schnitt mit einem geeigneten Intervall leicht herstellen kann. Um sie als dyadische Mengen zu konstruieren, kann man unter den \(A_p,A_{pq},\ldots\) einfach abgeschlossene Intervalle \((a,b)\) (d. h. die Menge der Zahlen \(x\) mit \(a\leqq x\leqq b\), \(a<b\)) verstehen. Wählt man z. B. \(A_{\xi1}\), \(A_{\xi2}\) als das linke und rechte Drittel von \(A_\xi\), und beginnt mit
\[A_1=(0,\frac{1}{3}),\quad A_2=(\frac{2}{3},1),\]
also weiter
\[A_{11}=(0,\frac{1}{9}),\quad A_{12}=(\frac{2}{9},\frac{1}{3}),\quad A_{21}=(\frac{2}{3},\frac{7}{9}),\quad A_{22}=(\frac{8}{9},1)\text{ usf.},\]
so wird \(X\) die \Name{Cantor}sche Menge der Zahlen
\[x=\frac{x_1}{3}+\frac{x_2}{3^2}+\frac{x_3}{3^3}+\ldots\quad(x_n=0,2)\]
in deren triadischer Entwicklung keine Eins vorkommt. Bezeichnet man die Länge des Intervalls \(A_\xi\) mit \(\delta_\xi\) und den Limes der abnehmenden Zahlen \(\sum\delta_p,\sum\delta_{pq},\ldots\) als das „Längenmaß“ der Menge \(X\) (vgl. \Go{de-K10}{Kap. X}), so ist dieses bei der \Name{Cantor}schen Menge \(0\), nämlich der Limes von \(\frac{2}{3},\penalty300 (\frac{2}{3})^2,\penalty300 (\frac{2}{3})^3,\penalty300 \ldots\); es ist aber evident und wurde schon damals von uns bemerkt, daß man auch positives Längenmaß erhalten kann, indem man die Intervalllängen langsam genug abnehmen läßt, z. B. mit einer beliebigen Folge abnehmender, nach \(\varrho>0\) konvergierender positiver Zahlen \(\varrho_n\) die Intervalle \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\) von den Längen \(\frac{1}{2}\varrho_1,\penalty300 \frac{1}{4}\varrho_2,\penalty300 \frac{1}{8}\varrho_3,\penalty300 \ldots\) wählt.

Das Gleiche gilt in der Ebene; zeichnet man z. B. (\Go{de-fig-12}{Fig. 12}) in die Ecken eines Quadrats\Fn{Darunter ist die Quadratfläche, Inneres und Umfang, zu verstehen.} \(A\) vier kleinere Quadrate \(A_1\), \(A_2\), \(A_3\), \(A_4\), die das große Quadrat nicht ausfüllen, sondern ein Kreuz freilassen, in jedes \(A_p\) wieder vier solche Quadrate \(A_{pq}\), in jedes \(A_{pq}\) abermals vier Quadrate \(A_{pqr}\) usw., so bekommt die punkthafte Menge \(X\) ein positives Flächenmaß bei genügend langsamer Abnahme der Quadratseiten oder bei genügender Schmalheit der freibleibenden Kreuze, z. B. indem man die Quadratseiten wie oben \(=\frac{1}{2}\varrho_1,\penalty300 \frac{1}{4}\varrho_2,\penalty300 \frac{1}{8}\varrho_3,\penalty300 \ldots\) wählt. Dies ist noch erstaunlicher als daß eine nirgendsdichte Menge (die ja in der Ebene nicht punkthaft zu sein braucht) positives Flächenmaß haben kann.

\Figs{\HF{12}}
\NFolio{326}In einem vollständigen Raum können wir ferner noch die Ergebnisse von \Go{de-K7-8}{Kap. VII, § 8} über relative Dichtigkeit vervollständigen. Wir sahen damals: wenn \(A_1\), \(A_2\) Relativgebiete von \(M\) und in \(M\) dicht sind, so ist auch ihr Durchschnitt noch in \(M\) dicht; und wenn die beiden beliebigen Mengen \(A_1\), \(A_2\) zu \(M\) nirgendsdicht sind, so ist auch ihre Summe noch zu \(M\) nirgendsdicht. Dies läßt sich jetzt in nachstehender Weise auf Mengenfolgen übertragen.

V. \emph{In einem vollständigen Raume sei \(A_1,A_2,\ldots\) eine Folge von Mengen, deren jede zur vorangehenden dicht ist. Ist dann \(G_n\) ein Gebiet \(\supseteqq A_n\), so ist auch noch \(G_\delta=\gD(G_1,G_2,\ldots)\) zu \(A_1\) dicht.}

Wir umgeben einen Punkt \(a_1\) von \(A_1\) mit einer abgeschlossenen Kugel \(V_1\). Im entsprechenden \(U_1\) liegt sicher ein Punkt \(a_2\) von \(A_2\); wir umgeben ihn mit einer abgeschlossenen Kugel \(V_2\subseteqq V_1\). Im entsprechenden \(U_2\) liegt sicher ein Punkt \(a_3\) von \(A_3\), den wir mit einer abgeschlossenen Kugel \(V_3\subseteqq V_2\) umgeben usw. Lassen wir die Radien dieser Kugeln nach Null konvergieren und wählen gleichzeitig \(V_1\subseteqq G_1,V_2\subseteqq G_2,\ldots\), so reduziert sich \(\gD(V_1,V_2,\ldots)\) auf einen zu \(G_\delta\) gehörigen Punkt \(x\). Da \(V_1\) beliebig klein gewählt werden kann, so liegt in jeder Umgebung von \(a_1\) ein Punkt \(x\) von \(G_\delta\); \(G_\delta\) ist zu \(A_1\) dicht.

VI. \emph{In einem vollständigen Raume sei \(A_1,A_2,\ldots\) eine Folge paarweise kongruenter (zueinander dichter) Mengen \(G_\delta\); dann ist auch ihr Durchschnitt \(A=\gD(A_1,A_2,\ldots)\) noch mit ihnen kongruent.}

Es sei \(A_p=\gD(G_{p1},G_{p2},\ldots)\); wir verwandeln die Doppelfolge der Gebiete \(G_{pq}\) nach dem bekannten Diagonalverfahren in eine einfache Folge
\[G_1=G_{11},\quad G_2=G_{12},\quad G_3=G_{21},\ldots,\quad G_n=G_{pq},\ldots\]
und setzen \(B_n=A_p\), so daß \(G_n\supseteqq B_n\) und \(A=\gD(G_1,G_2,\ldots)\) wird. Die paarweise kongruenten \(B_n\) erfüllen reichlich die Voraussetzung des vorigen Satzes über die \(A_n\); also ist \(A\) zu \(B_1=A_1\) dicht oder in \(A_1\) dicht oder mit \(A_1\) kongruent.

\NFolio{327}Wir können auch sagen: sind die \(A_n\) mit einer und derselben Menge \(M\) kongruent, so ist auch \(A\) noch mit \(M\) kongruent, und insbesondere: sind die \(A_n\) in einer Menge \(M\) dicht, so ist auch \(A\) noch in \(M\) dicht. Wir bemerken davon den Spezialfall:

VII. \emph{Ist \(M\) eine Menge \(G_\delta\) in einem vollständigen Raume und bilden \(A_1,A_2,\ldots\) eine Folge in \(M\) dichter Relativgebiete, so ist auch ihr Durchschnitt \(A=\gD(A_1,A_2,\ldots)\) noch in \(M\) dicht.}

Denn die Mengen \(A_n\) sind dann selbst von der Form \(G_\delta\). Daß der Satz ohne die Voraussetzung \(M=G_\delta\) nicht zu gelten braucht, zeigt das Beispiel der Menge \(M=\{r_1,r_2,\ldots\}\) der rationalen Punkte eines euklidischen Raumes: hier ist \(A_n=M-\{r_n\}\) in \(M\) dicht und Relativgebiet, nämlich Komplement einer endlichen, also abgeschlossenen Menge, und dennoch \(\gD(A_1,A_2,\ldots)=0\). \(M\) ist in diesem Fall eben keine Menge \(G_\delta\).

Der in VII genannte Durchschnitt \(A\) ist ein in \(M\) dichtes \(G_\delta\). Nun kann man für ein in \(M\) dichtes \(A\) auf das Nichtverschwinden des Kerns \(A_k\) jedenfalls dann schließen, wenn die Menge \(M_j\) der isolierten Punkte von \(M\) nicht in \(M\) dicht ist (denn wenn \(A\) separiert und in \(M\) dicht ist, so ist \(M_j=A_j\) in \(A\), also auch in \(M\) dicht); z. B. wenn \(M\) insichdicht und von Null verschieden ist. Unter dieser Einschränkung ist \(A\) also immer noch mindestens von der Mächtigkeit des Kontinuums.

Aus VII folgt nun:

VIII. \emph{Ist \(M\) eine Menge \(G_\delta\) in einem vollständigen Raume und bilden \(A_1,A_2,\ldots\) eine Folge in \(M\) nirgendsdichter Mengen, so ist das Komplement \(M-A\) der Summe \(A=\gS(A_1,A_2,\ldots)\) noch in \(M\) dicht.}

Erinnern wir uns aus \Go{de-K7-8}{Kap. VII, § 8} der zu zwei Mengen \(A\), \(M\) gehörigen Mengen
\[P=\gD(M,A_\alpha),\quad Q=M-P;\]
daß \(A\) zu \(M\) nirgendsdicht ist, ist gleichbedeutend damit, daß \(Q\) in \(M\) dicht ist. \(P\) ist in \(M\) abgeschlossen, \(Q\) ein Relativgebiet in \(M\). Ist \(A\subseteqq M\), so ist \(A\subseteqq P\). Bezeichnen wir jetzt, unter den Voraussetzungen von VIII, die der Menge \(A_n\) entsprechenden Mengen mit \(P_n\), \(Q_n\) und setzen
\[P=\gS(P_1,P_2,\ldots),\quad Q=\gD(Q_1,Q_2,\ldots)=M-P,\]
so sind die \(Q_n\) in \(M\) dichte Relativgebiete, also auch \(Q\) noch in \(M\) dicht; überdies ist \(A_n\subseteqq P_n\), \(A\subseteqq P\), \(M-A\supseteqq Q\), also auch \(M-A\) in \(M\) dicht.

Der Leser beachte wohl, daß wir nicht behauptet haben und nicht behaupten können, die Summe \(A\) sei (wie im Fall endlicher Zahl der Summanden) noch in \(M\) nirgendsdicht; sie kann sogar \NFolio{328}in \(M\) dicht sein, aber jedenfalls ist ihr Komplement \(M-A\) in \(M\) dicht. Ist z. B. \(A=\{r_1,r_2,\ldots\}\) die Menge der rationalen Punkte eines euklidischen Raumes \(E\), so ist \(A_n=\{r_n\}\) in \(E\) nirgendsdicht, \(A\) in \(E\) dicht, \(E-A\) aber jedenfalls auch.

Ist in VIII \(M\) nicht Null, so ist \(A\) nie mit \(M\) identisch; ist \(M_j\) nicht in \(M\) dicht, so ist, wie aus der entsprechenden Bemerkung zu VII folgt, \(M-A\) noch mindestens von der Mächtigkeit des Kontinuums.

Man nennt (nach R. \Name{Baire}) die Summe einer Folge von Mengen, die in \(M\) nirgendsdicht sind, eine \emph{Menge erster Kategorie} in bezug auf \(M\), und eine Teilmenge von \(M\), die nicht von erster Kategorie ist, eine \emph{Menge zweiter Kategorie}. Schreiben wir dafür kurz \(M_1\), \(M_2\). Jede Teilmenge eines \(M_1\) ist wieder ein \(M_1\); die Summe endlich oder abzählbar vieler \(M_1\) ist wieder ein \(M_1\). Wenn die ganze Menge \(M\) in bezug auf sich selbst von erster Kategorie ist, so sind alle ihre Teilmengen Mengen \(M_1\) und es gibt kein \(M_2\). Ist umgekehrt \(M\) ein \(M_2\), so ist auch \(M-M_1\) stets ein \(M_2\). In dieser Bezeichnung sagt der Satz VIII, daß in einem vollständigen Raume eine Menge \(M\), die ein \(G_\delta\) und nicht Null ist, stets ein \(M_2\), und daß \(M-M_1\) stets ein \(M_2\) und in \(M\) dicht ist.

Wenn \(A=\gS(A_1,A_2,\ldots)\subseteqq M\) und \(M-A\) in \(M\) dicht ist, wenn überdies die Mengen \(A_n\) in \(M\) abgeschlossen sind, so ist \(A\) ein \(M_1\). Denn die oben definierten Mengen \(P_n\), \(Q_n\) sind dann resp. \(=A_n,M-A_n\), und da \(M-A_n\supseteqq M-A\) in \(M\) dicht ist, so ist \(A_n\) in \(M\) nirgendsdicht. Wir können dies so ausdrücken: ist \(A\) der Durchschnitt von \(M\) mit einer Menge \(F_\sigma\) und \(M-A\) in \(M\) dicht, so ist \(A\) in bezug auf \(M\) von erster Kategorie.\Fn{Wir werden sehen, daß die Menge der Unstetigkeitspunkte einer in \(M\) definierten Funktion stets eine Menge \(A=\gD(M,F_\sigma)\) ist; ist die Funktion nur „punktweise“ unstetig, d. h. liegt die Menge \(M-A\) ihrer Stetigkeitspunkte in \(M\) dicht, so ist \(A\) in bezug auf \(M\) von erster Kategorie.}

Eine Summe \(A\) von abzählbar vielen \emph{abgeschlossenen Randmengen} \(A_n\) (die ja nach \Go{de-f-253}{S. 253} nirgendsdicht sind) ist in bezug auf den Raum \(E\) von erster Kategorie; ist \(E\) vollständig, so ist \(E-A\) dicht, also auch \(A\) noch eine Randmenge. Ohne die Abgeschlossenheit der \(A_n\) gilt dies keineswegs; schon die Summe zweier Randmengen kann innere Punkte haben (\Go{de-f-217}{S. 217}).

\UnitStart{K8-10}{2}{§ 10. Euklidische Räume}{0}
\SecTitle{§ 10. Euklidische Räume.}
In einem euklidischen Raume \(E=E_n\), d. h. in der Menge der reellen Zahlenkomplexe \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) mit den Entfernungen
\[\overline{xy}=\sqrt{(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2}\geqq 0\] \NFolio{329}gelten \emph{sämtliche} bisher abgeleiteten Resultate. Denn \(E\) ist ein metrischer Raum, seine sphärischen Umgebungen erfüllen also die Axiome (A) bis (D) und, bei Beschränkung auf rationale Radien, das erste Abzählbarkeitsaxiom (E). In \(E\) ist eine abzählbare Menge dicht, also gilt, bei Ersetzung der sphärischen Umgebungen durch gleichwertige, das zweite Abzählbarkeitsaxiom (F). Endlich ist \(E\) vollständig, und zwar sind hier kompakte, total beschränkte und beschränkte Mengen identisch (die Identität zwischen total beschränkten und schlechthin beschränkten Mengen beruht auf der Möglichkeit der Würfelteilung, \Go{de-f-312}{S. 312}), sodaß auch im \(n\)-dimensionalen Raume wie im eindimensionalen der Satz gilt:

I (Satz von \Name{Bolzano-Weierstrass}). \emph{Jede beschränkte unendliche Menge eines euklidischen Raumes hat mindestens einen Häufungspunkt.}

Für die Struktur eines Raumes sind vor allem seine zusammenhängenden Teilmengen charakteristisch. Da wir zwar schon viele Sätze über Zusammenhang aufgestellt haben, aber tatsächlich zusammenhängende Mengen, die nicht nur aus einem Punkte bestehen, bisher nur auf der geraden Linie (\Go{de-K7-9}{Kap. VII, § 9}) kennen, so ist begreiflich, daß auch im euklidischen Raume die \emph{Geraden} und \emph{Strecken} eine bedeutende Rolle spielen werden. Was wir darunter verstehen, ist ja evident: sind \(a=(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) und \(b=(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n)\) zwei verschiedene Punkte, so ist die durch sie bestimmte \emph{Gerade} die Menge der Punkte \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\), die sich mit reellem \(t\) in der Form
\[x_i=ta_i+(1-t)b_i\quad(i=1,2,\ldots,n)\]
darstellen lassen, und die durch sie bestimmte (abgeschlossene) \emph{Strecke}, die wir kurz \((a,b)\) nennen wollen, die Menge der Punkte jener Geraden, für die \(0\leqq t\leqq 1\). Für \(b=a\) soll die Strecke \((a,a)\) aus dem einzigen Punkt \(a\) bestehen. Jede Strecke \((a,b)\) ist zusammenhängend, denn sie ist es jedenfalls als Teilmenge ihrer eigenen Geraden, und nach den Relativitätsbetrachtungen (\Go{de-K7-6}{Kap. VII, § 6}) ist sie es auch als Teilmenge von \(E\).\Fn{Man sieht leicht, wie man auch im \Name{Hilbert}schen Raume und in den Funktionenräumen (\Go{de-K8-5}{§ 5}) gerade Linien und Strecken definieren und damit die Betrachtungen des Textes auf sie übertragen kann.}

Jede \emph{konvexe} Menge, d. h. eine solche, die mit zwei verschiedenen Punkten \(a,b\) auch alle Punkte der Strecke \((a,b)\) enthält, ist hiernach zusammenhängend, so vor allem der ganze Raum \(E\) selbst. Danach ist eine abgeschlossene Menge niemals ein Gebiet (außer \(E\) und der Nullmenge), da sonst ihr Komplement abgeschlossen und \(E\) in zwei abgeschlossene Mengen zerlegbar wäre. Sodann ist \NFolio{330}\emph{jede sphärische Umgebung (das Innere einer Kugel) zusammenhängend}, und diese Bemerkung, so einfach sie ist, hat weitreichende Konsequenzen. Zunächst folgt:

II. \emph{Im euklidischen Raum sind die Komponenten eines Gebietes selbst Gebiete; jedes nichtverschwindende Gebiet ist die Summe von endlich oder abzählbar vielen, paarweise fremden, zusammenhängenden Gebieten.}

Denn ist \(x\) ein Punkt des Gebietes \(G\), \(U_x\) eine Umgebung \(\subseteqq G\), so ist \(U_x\) selbst zusammenhängend, also Teilmenge der zu \(x\) gehörigen Komponente, demnach innerer Punkt dieser Komponente. Das Weitere folgt aus \Go{de-K8-3}{§ 3}, III.

Durch diesen Satz ist im eindimensionalen Raum \(E_1=T\) die Struktur der Gebiete \(G\) und damit auch der abgeschlossenen Mengen \(F\) vollkommen geklärt. \(G\) ist, wenn es nicht \(0\) oder \(T\) ist, eine Summe von endlich oder abzählbar vielen, paarweise fremden offenen Strecken, wozu eventuell ein oder zwei offene Halbgerade treten können. \(F=T-G\) ist die allgemeinste abgeschlossene Menge (\(\neq 0,T\)); sie wird perfekt dann und nur dann, wenn keine zwei Strecken von \(G\) mit einem Endpunkt aneinander stoßen (der ein isolierter Punkt von \(F\) sein würde). Beispiele sind uns aus \Go{de-K7-8}{Kap. VII, § 8} bekannt.

Wenn wir im euklidischen Raume irgend eine Zerlegung
\[G=G_1+G_2+\ldots\]
des Gebietes \(G\) in paarweise fremde, zusammenhängende Gebiete \(G_n\) kennen, so sind diese die Komponenten von \(G\). Denn eine zusammenhängende Menge \(C\subseteqq G\) kann nicht mit zweien dieser Gebiete, etwa \(G_1\) und \(G_2\), Punkte gemein haben, da \(\Gamma_1=G-G_1\) selbst ein Gebiet ist und \(C=\gD(C,G_1)+\gD(C,\Gamma_1)\) eine Zerlegung in zwei Relativgebiete wäre. Ebenso zeigt die Zerlegung \(G=G_1+\Gamma_1\) in zwei Gebiete oder zwei relativ abgeschlossene Mengen, daß \(G_1\) und \(G_2\) verschiedenen \emph{Quasikomponenten} (\Go{de-f-248}{S. 248}) von \(G\) angehören, daß auch bei einem Gebiet also, wie bei abgeschlossenen kompakten (beschränkten) Mengen, Komponenten und Quasikomponenten identisch sind.

III. \emph{Ist \(H\) die Grenze des zusammenhängenden Gebiets \(G\), so ist \(G\) eine Komponente von \(E-H\).}

Denn \(G+H\) ist abgeschlossen, \(E-(G+H)\) ein Gebiet; ist dessen Komponentenzerlegung \(G_1+G_2+\ldots\), so ist \(E-H=G+G_1+G_2+\ldots\), \(G\) Komponente von \(E-H\). Ein zusammenhängendes Gebiet ist also durch Angabe eines seiner Punkte sowie seiner Grenze \(H\) bestimmt, als die den genannten Punkt enthaltende Komponente von \(E-H\).

\NFolio{331}Der Zusammenhang des Kugelinneren erlaubt auch, einige frühere Formeln (\Go{de-K7-2}{Kap. VII, § 2}, (5) und (11)) über Rand und Grenze einer Summe von Mengen zu vervollständigen. Es gilt:

IV. \emph{Der Rand einer Menge ist die Summe der Ränder ihrer Komponenten.}

In der Tat sei
\[A=P+Q+\ldots\]
die Zerlegung von \(A\) in (endlich oder unendlich viele) Komponenten. Wie wir damals sahen, ist
\[A_r\subseteqq P_r+Q_r+\ldots.\]
Andererseits sei \(p\) ein Randpunkt von \(P\); wir behaupten, daß er auch Randpunkt von \(A\) ist. Denn wäre er innerer Punkt von \(A\) und \(U_p\subseteqq A\), so liegt die \emph{zusammenhängende} Menge \(U_p\) in einer Komponente von \(A\), also in \(P\), und \(p\) wäre innerer Punkt von \(P\). Demnach ist \(P_r\subseteqq A_r\) und
\[A_r\supseteqq P_r+Q_r+\ldots,\]
also
\[A_r=P_r+Q_r+\ldots.\]
Das ist die behauptete Formel, aus der auch für die inneren Punkte
\[A_i=P_i+Q_i+\ldots\]
folgt.

Ist \(B\) das Komplement von \(A\) (wir setzen \(A\) von \(0\) und \(E\) verschieden voraus) und \(P\) eine Komponente von \(A\), so ist nach den letzten Formeln wegen \(B_\alpha=B+A_r\)
\[\gD(P,B_\alpha)=\gD(P,A_r)=P_r=P-P_i\]
und, weil \(P\) in \(A\) abgeschlossen ist,
\[\gD(B,P_\alpha)=\gD(E-A,P_\alpha)=P_\alpha-P.\]
Diese beiden Mengen können nicht gleichzeitig verschwinden, da sonst \(P\) gleichzeitig abgeschlossen und ein Gebiet wäre, was mit \(0\subset P\subset E\) unvereinbar ist. Also muß wenigstens eine der beiden Mengen \(B\), \(P\) Häufungspunkte der andern enthalten. Ist \(B\) insbesondere (wie \(P\)) zusammenhängend, so ist daher auch \(B+P\) zusammenhängend; und bezeichnet man mit \(P,\penalty300 P',\penalty300 P'',\penalty300 \ldots\) irgendwelche, endlich oder unendlich viele Komponenten von \(A\), so ist auch
\[\gS(B+P,B+P',B+P'',\ldots)=B+P+P'+P''+\ldots\]
zusammenhängend, als Summe zusammenhängender Mengen mit nichtverschwindendem Durchschnitt. Also:

V. \emph{Eine zusammenhängende Menge bleibt zusammenhängend, wenn man ihr beliebig viele Komponenten ihres Komplements hinzufügt.}

\NFolio{332}Ist ferner
\[G=G_1+G_2+\ldots\]
eine Summe paarweise fremder Gebiete (die nicht notwendig die Komponenten von \(G\) zu sein brauchen) und bezeichnet man die Komplemente dieser Gebiete mit \(F\), \(F_n\), die Grenzen mit \(H\), \(H_n\), so gilt statt der früheren Ungleichung
\[H\supseteqq S=\gS(H_1,H_2,\ldots)\]
jetzt die genaue Formel
\[H=S_\alpha.\]
Denn sei \(x\) ein Punkt von \(H\); eine Umgebung \(U_x\) enthält also einen Punkt von \(G\), etwa von \(G_1\), und da sie auch einen nicht zu \(G_1\) gehörigen Punkt (\(x\)) enthält und \emph{zusammenhängend} ist, so muß sie auch einen Punkt der Grenze \(H_1\), also von \(S\) enthalten. Demnach ist \(x\) ein \(\alpha\)-Punkt von \(S\), \(H\subseteqq S_\alpha\), und aus \(S\subseteqq H\subseteqq S_\alpha\) folgt durch Bildung der \(\alpha\)-Menge, weil \(H\) abgeschlossen ist, \(H=S_\alpha\). Also:

VI. \emph{Die Grenze einer Summe paarweise fremder Gebiete besteht aus den Grenzpunkten der einzelnen Gebiete und den Häufungspunkten dieser Grenzpunkte.}

Für eine endliche Gebietssumme \(G=G_1+G_2+\ldots+G_n\) ist \(H=\gS(H_1,\penalty300 H_2,\penalty300 \ldots,\penalty300 H_n)\).

Z. B. ist im linearen Raum jedes Gebiet \(G\) die Summe von offenen \emph{Strecken} \(G_n\) (worunter sich auch ein oder zwei Halbgerade befinden können), \(H_n\) ist das Paar der Endpunkte dieser Strecke (resp. der eine Endpunkt der Halbgeraden), und die Grenze von \(G\) ist die Menge dieser Endpunkte und ihrer Häufungspunkte.

Unter einem \emph{Streckenzug} \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) verstehen wir die Summe der Strecken \((a_1,\penalty300 a_2),\penalty300 (a_2,\penalty300 a_3),\penalty300 \ldots,\penalty300 (a_{m-1},\penalty300 a_m)\); auch eine solche Menge ist zusammenhängend, denn nach \Go{de-K7-7}{Kap. VII, § 7}, II sind der Reihe nach \((a_1,a_2,a_3)\), \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\) usw. zusammenhängend. \emph{Eine Menge, in der zwei Punkte durch einen zur Menge gehörigen Streckenzug verbunden werden können, ist zusammenhängend.} Davon gilt bei Gebieten auch die Umkehrung:

VII. \emph{In einem zusammenhängenden Gebiet \(G\) können je zwei Punkte durch einen zu \(G\) gehörigen Streckenzug verbunden werden.}\Fn{Bei \Name{Weierstrass} ist diese Eigenschaft mit in die Definition des Gebietes aufgenommen.}

Ist \(a_0\) ein Punkt von \(G\), so unterscheiden wir in \(G\) diejenigen Punkte \(a\), die sich mit \(a_0\) durch einen zu \(G\) gehörigen Streckenzug \((a_0,\ldots,a)\) verbinden lassen, von denjenigen Punkten \(b\), die das nicht \NFolio{333}tun. Die bezüglichen Mengen seien \(A\) und \(B\), also \(G=A+B\). Beide Mengen sind Gebiete. Denn ist \(x\) ein Punkt von \(U_a\subseteqq G\), so ist \((a_0,\penalty300 \ldots,\penalty300 a,\penalty300 x)\) ein Streckenzug, der \(a_0\) mit \(x\) verbindet, also gehört \(U_a\) zu \(A\), \(A\) ist ein Gebiet. Umgekehrt, ist \(y\) ein Punkt von \(U_b\subseteqq G\), und wäre \(y\) mit \(a_0\) durch \((a_0,\ldots,y)\) verbunden, so ließe sich auch \(b\) mit \(a_0\) durch \((a_0,\penalty300 \ldots,\penalty300 y,\penalty300 b)\) verbinden; da dies nicht sein darf, so ist \(y\) ein Punkt von \(B\), \(U_b\subseteqq B\), \(B\) ein Gebiet. Da nun \(A\supset 0\) (weil es den Punkt \(a_0\) enthält), so muß für ein zusammenhängendes Gebiet \(B=0\) sein, d. h. alle Punkte sind mit \(a_0\) und demnach auch untereinander verbindbar.

Wir geben einige Mengen an, deren Zusammenhang durch Streckenzüge bewiesen werden kann. In der Ebene (oder in einem mehr als zweidimensionalen Raume, aber nicht auf der geraden Linie) ist die Menge der irrationalen Punkte oder allgemeiner jede durch Tilgung einer höchstens abzählbaren Menge \(R\) entstehende Menge \(E-R\) zusammenhängend. Denn sind \(a,b\) zwei Punkte von \(E-R\), so gibt es unter den \(\aleph\) Geraden durch \(a\) höchstens abzählbar viele, die einen Punkt von \(R\) treffen, also immer noch \(\aleph\) solche, die ganz in \(E-R\) verlaufen; zwei solche, einander schneidende Gerade durch \(a,b\) geben einen diese Punkte verbindenden Streckenzug \((a,x,b)\). Auch ein Kreisinneres bleibt nach Wegnahme einer höchstens abzählbaren Menge zusammenhängend. Der dreidimensionale Raum bleibt nach Tilgung von endlich oder abzählbar vielen Geraden zusammenhängend; denn sind \(a,b\) zwei Punkte der übrigbleibenden Menge, so gibt es unter den \(\aleph\) Ebenen durch \(a,b\) höchstens abzählbar viele, die eine der Geraden ganz enthalten, also immer noch \(\aleph\) solche, die jede Gerade in höchstens einem Punkte treffen, und in einer dieser Ebenen lassen sich \(a,b\) durch einen Streckenzug verbinden.

Eine zusammenhängende Menge eines mindestens zweidimensionalen Raumes bleibt nach Tilgung eines \emph{inneren} Punktes zusammenhängend. Denn wäre \(A-\{a\}=P+Q\) in zwei relativ abgeschlossene Mengen zerlegbar, so gibt es eine zu \(A\) gehörige Umgebung \(U_a\); \(U_a-\{a\}\) ist noch zusammenhängend, gehört also einem der Summanden an, etwa zu \(P\); dann wären aber auch \(P+\{a\}\) und \(Q\) in \(A\) abgeschlossen, da \(a\) kein Häufungspunkt von \(Q\) ist. Auch die Wegnahme zweier oder endlich vieler\Fn{Sogar abzählbar vieler, wie wir ohne Beweis bemerken; überhaupt weist eine eingehendere Betrachtung noch viel allgemeinere Mengen nach, durch deren Tilgung eine zusammenhängende Menge nicht zerfällt.} innerer Punkte \(a,b,\ldots\) hebt den Zusammenhang von \(A\) nicht auf, da ja \(b\) noch innerer Punkt von \(A-\{a\}\) ist usw.

\NFolio{334}Wir sagen, die beiden verschiedenen Punkte \(x,y\) werden durch \(C\) \emph{verbunden}, wenn \(C\) zusammenhängend ist und \(x,y\) enthält. Von einer \emph{die Punkte \(x,y\) selbst nicht enthaltenden} Menge \(D\) sagen wir, daß sie \(x\) und \(y\) \emph{trennt}, wenn jede \(x\) und \(y\) verbindende Menge die Menge \(D\) trifft (d. h. mit ihr mindestens einen Punkt gemein hat); also \emph{nicht trennt}, wenn es eine die Punkte \(x,y\) verbindende und die Menge \(D\) nicht treffende Menge gibt. Die Punkte \(x,y\) werden durch \(D\) getrennt oder nicht, je nachdem sie zwei verschiedenen Komponenten oder derselben Komponente von \(E-D\) angehören.

Z. B. werden in der geraden Linie zwei Punkte schon durch eine Menge aus einem einzigen (zwischenliegenden) Punkt getrennt, in der Ebene erst durch eine Gerade, ein geschlossenes Polygon, einen Kreis u. dgl. (Verstehen wir unter \(E\) eine Kreisperipherie, so ist zur Trennung eine Menge aus mindestens zwei Punkten notwendig und hinreichend.)

Wenn eine \emph{abgeschlossene} Menge \(F\) die Punkte \(x,y\) nicht trennt, so gehören \(x,y\) einer Komponente von \(E-F\), also einem zusammenhängenden Gebiet \(\subseteqq E-F\) an und lassen sich nach VII durch einen \(F\) nicht treffenden Streckenzug \(S\) verbinden. Aus dem Umstand, daß \(S\) eine abgeschlossene beschränkte Menge ist, folgt:

VIII. \emph{Wenn die abgeschlossenen Mengen \(F_1\supseteqq F_2\supseteqq\ldots\) die Punkte \(x,y\) trennen, so tut es auch ihr Durchschnitt \(F=\gD(F_1,F_2,\ldots)\).}

Denn andernfalls ließen sich \(x,y\) durch einen Streckenzug \(S\) verbinden, der \(F\) nicht trifft, während \(S\) als zusammenhängende Menge jedes \(F_n\) treffen muß. Die abgeschlossenen beschränkten Mengen \(\gD(F_n,S)\) sind also von Null verschieden und bilden eine absteigende Folge; dann müßte aber nach dem \Name{Cantor}schen Satze (\Go{de-f-230}{S. 230}) auch ihr Durchschnitt \(\gD(F,S)\) von Null verschieden sein, d. h. \(S\) doch die Menge \(F\) treffen.

Offenbar gilt dies auch von jeder \emph{absteigend wohlgeordneten} Menge von abgeschlossenen Mengen (\Go{de-K8-4}{§ 4}).

Sind \(A\), \(B\) zwei fremde, nichtverschwindende Mengen, so werden je zwei innere Punkte von \(A\) und \(B\) durch die Grenze \(A_g\) oder durch die Grenze \(B_g\) getrennt (\Go{de-K7-7}{Kap. VII, § 7}, VII). Sind \(A\), \(B\) speziell Gebiete, so werden je zwei Punkte von \(A\) und \(B\) durch eine dieser Grenzen getrennt (oder auch durch das Komplement \(E-(A+B)\), oder durch dessen Rand, d. h. durch die Grenze des Gebietes \(A+B\)).

Zu zwei fremden, nichtverschwindenden Mengen \(A\), \(B\), die in \(A+B\) abgeschlossen sind, von denen also keine einen Häufungspunkt der andern enthält, gibt es ebenfalls eine abgeschlossene \NFolio{335}Menge, die je zwei Punkte von \(A\) und \(B\) trennt. Man kann nämlich \(A\) und \(B\) in zwei fremde Gebiete \(G\supseteqq A\), \(H\supseteqq B\) einschließen, wonach die Grenze des einen oder das Komplement \(E-(G+H)\) das Verlangte leistet. In der Tat: die untere Entfernung eines Punktes \(a\) von \(B\) ist stets positiv; setzen wir \(\delta(a,B)=2\varrho_a\), ebenso \(\delta(b,A)=2\varrho_b\), so haben die Umgebungen \(U_a\), \(U_b\) mit den Radien \(\varrho_a\), \(\varrho_b\) keinen Punkt gemein, weil
\[\overline{ab}\geqq 2\varrho_a,\quad \overline{ab}\geqq 2\varrho_b,\quad \overline{ab}\geqq\varrho_a+\varrho_b,\]
und die Gebiete \(G=\gS_a U_a\), \(H=\gS_b U_b\) sind fremd.

Ist eine der Mengen, etwa \(A\), beschränkt, so kann man erreichen, daß auch die trennende Menge beschränkt wird, indem man vor der Bildung jener Gebiete zu \(B\) noch das Äußere einer Kugel hinzufügt, in deren Innerem \(A\) liegt.

Bei den weiteren Betrachtungen ziehen wir vor, uns auf die \emph{Ebene} zu beschränken. Die Übertragung auf den drei- oder mehrdimensionalen Raum bietet zum Teil nicht unbeträchtliche Schwierigkeiten dar, weil die Rolle, die in der Ebene die \emph{Polygone} spielen, dort den viel weniger einfachen Polyedern und Polytopen zufällt. Selbst in der Ebene werden wir finden, daß die anscheinend plausibelsten Aussagen der „Anschauung“ ziemlich umständliche Beweise verlangen. Eine gewisse Weitläufigkeit wird schon dadurch herbeigeführt, daß nichtkompakte, hier also unbeschränkte Mengen sich in vielen Beziehungen anders und zwar weniger regelmäßig verhalten als beschränkte. Ein Radikalmittel dagegen wäre die Adjunktion eines „unendlich fernen“ Punktes, wie in der Funktionentheorie; aber dadurch zerstört man den Charakter eines metrischen Raumes, und wenn man diesen Übelstand wieder durch stereographische Abbildung auf die Kugel beseitigt, so gehen dafür gewisse elementargeometrische Vorzüge der Ebene verloren. Wir müssen uns also mit den „dreary infinities of homaloidal space“, wie \Name{Clifford} sagt, so gut es geht, abzufinden suchen.

\UnitStart{K8-11}{2}{§ 11. Die euklidische Ebene}{0}
\SecTitle{§ 11. Die euklidische Ebene.}
Wir haben einen Streckenzug \(S=(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) als Summe der abgeschlossenen Strecken \((a_0,a_1)\), \((a_1,a_2)\), \(\ldots\), \((a_{m-1},a_m)\) erklärt. Von dem Fall, daß \(S\) sich auf einen einzigen Punkt reduziert, sehen wir ab und können die Endpunkte jeder Strecke als verschieden annehmen \((a_{i-1}\neq a_i)\). Eine Menge, die überhaupt ein Streckenzug ist, kann immer auf unendlich viele Weisen
\[S=(a_0,a_1,\ldots,a_m)=(b_0,b_1,\ldots,b_n)=\ldots\] \NFolio{336}als solcher dargestellt werden; die kleinste der hierbei auftretenden Zahlen \(m,n,\ldots\) heiße die Streckenzahl von \(S\). Wenn \(S\) „sich selbst nicht kreuzt“ oder, präziser, wenn die Streckenzüge \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_i)\) und \((a_i,\penalty300 a_{i+1},\penalty300 \ldots,\penalty300 a_m)\) für jedes \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m-1\) nur den Punkt \(a_i\) gemein haben, wozu wir auch den Fall einer einzigen Strecke \(S=(a_0,a_1)\) rechnen, so heißt \(S\) ein \emph{einfacher} Streckenzug oder ein \emph{Weg}. Wird ein Weg von der Streckenzahl \(m\) in der Form \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_m)=(b_0,\penalty300 b_1,\penalty300 \ldots,\penalty300 b_m)\) dargestellt, so sind die Punkte \(b\) mit den Punkten \(a\) in derselben oder der umgekehrten Reihenfolge identisch; sie heißen die Eckpunkte, insbesondere \(a_0\), \(a_m\) die Endpunkte des Weges und sind paarweise verschieden; drei konsekutive Eckpunkte \(a_{i-1}\), \(a_i\), \(a_{i+1}\) liegen nicht in gerader Linie. Sind \(x\), \(y\) zwei verschiedene Punkte eines Streckenzuges \(S\), und ist unter den Streckenzügen \(S'\subseteqq S\), die \(x\), \(y\) enthalten, \(W\) ein solcher mit kleinster Streckenzahl, so ist \(W\) ein Weg und es gibt auch jedenfalls einen solchen Weg mit den Endpunkten \(x\), \(y\); danach kann der Satz \Go{de-K8-10}{§ 10}, VII auch so gefaßt werden, daß sich in einem zusammenhängenden Gebiet je zwei Punkte \(x\), \(y\) durch einen Weg \((x,\ldots,y)\) verbinden lassen.

Zwei Wege \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_m)\) und \((a_m,\penalty300 a_{m+1},\penalty300 \ldots,\penalty300 a_{n-1},\penalty300 a_0)\), die nur die Endpunkte \(a_0\), \(a_m\) gemein haben, geben als Summe ein (einfaches, geschlossenes) \emph{Polygon}
\[P=(a_0,a_1,\ldots,a_m,a_{m+1},\ldots,a_{n-1},a_0);\]
definiert man für alle ganzen Zahlen \(a_i=a_k\), falls \(i\equiv k\) (mod \(n\)), so ist auch
\[P=(a_i,a_{i+1},\ldots,a_{i+n}).\]
Wir entnehmen der Elementargeometrie die Tatsache, daß jedes Polygon die Ebene in zwei zusammenhängende Gebiete \(J\) und \(A\) teilt, d. h. daß
\[E-P=J+A\text{ oder }E=J+P+A;\]
das eine dieser Gebiete \((J)\) ist beschränkt und heißt das \emph{Innere}\Fn{Abweichend von unserer sonstigen Bezeichnung, wonach \(P_i\) das Innere von \(P\) genannt wurde; hier ist \(P_i=0\).} von \(P\), das andere \((A)\) erstreckt sich ins Unendliche und heißt das \emph{Äußere} von \(P\). Überdies ist jeder Polygonpunkt Häufungspunkt sowohl von \(J\) als von \(A\), woraus hervorgeht, daß das Polygon die gemeinsame Grenze beider Gebiete ist:
\[P=J_g=A_g.\]
Wir schreiben
\[E=M+N+P,\]
wenn wir uns die Entscheidung, ob \(M=J\), \(N=A\) oder umgekehrt \(M=A\), \(N=J\) sein soll, noch vorbehalten wollen.

\NFolio{337}Sind \(P\), \(P'\) zwei Polygone,
\[E=J+P+A=J'+P'+A',\]
und sind \(P\) und \(P'\) fremd, so muß \(P\) als zusammenhängende Menge ganz in \(J'\) oder \(A'\) verlaufen und \(P'\) ganz in \(J\) oder \(A\). Um alle vier zunächst denkbaren Fälle zugleich zu behandeln, schreiben wir
\[P\subseteqq M',\quad P'\subseteqq M.\]
Dann ist
\[\begin{aligned}N&=\gD(N,M')+\gD(N,N'),\\ N'&=\gD(M,N')+\gD(N,N').\end{aligned}\]
Diese Zerlegungen müssen, weil \(N\) und \(N'\) zusammenhängend sind, einen verschwindenden Summanden haben, und zwar muß
\[\gD(N,N')=0\]
sein; denn andernfalls wäre \(N=N'=\gD(N,N')\) und \(N_g=N_g'\), also \(P=P'\), während die beiden Polygone doch verschieden sind. Also ist
\[N=\gD(N,M'),\quad N'=\gD(M,N')\]
oder
\[P+N\subseteqq M',\quad P'+N'\subseteqq M\]
und
\[E=P+P'+N+N'+\gD(M,M').\]
Dabei scheidet der Fall \(N=A\), \(N'=A'\) aus, weil \(\gD(A,A')\) alle hinlänglich entfernten Punkte der Ebene enthält und demnach nicht verschwinden kann, und es bleiben die Fälle:
\[P+J\subseteqq A',\quad P'+J'\subseteqq A,\quad E=P+P'+J+J'+\gD(A,A')\tag{1}\]
\[P+J\subseteqq J',\quad P'+A'\subseteqq A,\quad E=P+P'+J+A'+\gD(A,J')\tag{2}\]
\[P+A\subseteqq A',\quad P'+J'\subseteqq J,\quad E=P+P'+A+J'+\gD(J,A'),\tag{3}\]
wo \(P\) und \(P'\) außerhalb von einander liegen, resp. \(P\) innerhalb \(P'\), resp. \(P'\) innerhalb \(P\) liegt.

\Figs{\HF{13}\HF{14}\HF{15}}
Wir wollen ferner als evident annehmen, daß man ein das Polygon \(P\) umschließendes Polygon \(P'\) (Fall (2)) so zeichnen kann, daß die Entfernung \(\overline{PP'}\) beider Polygone (\Go{de-f-293}{S. 293}) eine vorgegebene positive Zahl \(\varrho\) nicht überschreitet (\Go{de-fig-16}{Fig. 16}). Gehört \(P\) einem \NFolio{338}Gebiet \(G\) an und wählt man \(\varrho\) kleiner als den positiven Minimalabstand\Fn{Ein solcher existiert zwischen zwei abgeschlossenen beschränkten Mengen, offenbar aber auch, wenn nur die eine dieser Mengen beschränkt ist.} der abgeschlossenen Mengen \(P\) und \(E-G\), so verläuft auch \(P'\) noch in \(G\), also \(P'\subseteqq\gD(G,A)\). Ebenso kann man ein von \(P\) umschlossenes und zu \(P\) beliebig benachbartes Polygon angeben.

\Figs{\HF{16}}
I. \emph{Jedes zusammenhängende Gebiet \(G\) wird durch ein darin verlaufendes Polygon \(P\) in zwei zusammenhängende Gebiete zerlegt.}

Wir behaupten also, daß in der Formel
\[G=\gD(G,J)+\gD(G,P)+\gD(G,A)=J_0+P+A_0\]
die beiden Gebiete \(J_0\) und \(A_0\) zusammenhängend sind. Zunächst sind beide von \(0\) verschieden, da jede Umgebung eines Punktes von \(P\) Punkte sowohl von \(J\) als von \(A\) enthält. Sind ferner (\Go{de-fig-17}{Fig. 17}) \(a\), \(b\) zwei Punkte von \(A_0\), so verbinden wir sie in \(G\) durch einen Weg \(W=(a,\ldots,b)\); sollte dieser \(P\) nicht treffen, also ganz in \(A\) oder \(A_0\) verlaufen, so wäre unser Ziel schon erreicht. Andernfalls ziehen wir ein \(P\) umschließendes Polygon \(P'\subseteqq A_0\) so nahe an \(P\), daß \(a\), \(b\) noch außerhalb \(P'\) (in \(A'\)) liegen. \(W\) trifft dann \(P\subseteqq J'\), also auch \(P'\), und die abgeschlossene Menge \(\gD(W,P')\) hat auf dem von \(a\) nach \(b\) orientierten\Fn{Man ordne jedem Punkt \(x\) von \(W\) in ersichtlicher Weise die Länge \(l_x\) des Wegstückes \((a,\ldots,x)\) zu und definiere \(x\lessgtr y\) für \(l_x\lessgtr l_y\).} Wege \(W\) genau wie auf der geradlinigen Strecke (\Go{de-f-258}{S. 258}) einen ersten Punkt \(u\) und einen letzten \(v\) \((a<u<v<b)\). Auf dem Wegstück \((a,\ldots,u)\) liegt kein Punkt von \(P'\) außer \(u\), also kein Punkt von \(J'\) und keiner von \(P+J\subseteqq J'\); es gehört ganz zu \(A\) und folglich zu \(\gD(A,G)=A_0\). Das Gleiche gilt von \((v,\ldots,b)\), und wenn wir von \(u\) nach \(v\), statt auf dem Wege \(W\), auf der einen Hälfte des Polygons \(P'\) wandern, so haben wir \(a\), \(b\) durch einen ganz zu \(A_0\) gehörigen Weg verbunden. Damit ist der Zusammenhang von \(A_0\) erwiesen, und dasselbe gilt von \(J_0\).

\Figs{\HF{17}}
\NFolio{339}Wir können dem Satz I noch folgende Form geben:

II. \emph{Ist \(G\) ein zusammenhängendes Gebiet, dessen Grenze \(H\) das Polygon \(P\) nicht trifft, so ist jedes der Gebiete \(\gD(G,J)\) und \(\gD(G,A)\), falls von Null verschieden, zusammenhängend.}

Denn \(P\) gehört als zusammenhängende Menge entweder ganz zu \(G\), und dann tritt I in Kraft; oder es gehört ganz zu \(E-G\), und dann ist \(G=\gD(G,J)+\gD(G,A)\), also einer der Summanden Null und der andere \(=G\).

Der Satz II wieder zieht unmittelbar den folgenden nach sich:

III. \emph{Ist \(F\) eine abgeschlossene Menge, die das Polygon \(P\) nicht trifft, und werden zwei Punkte \(x\), \(y\) weder durch \(F\) noch durch \(P\) getrennt, so werden sie auch durch \(F+P\) nicht getrennt.}

Denn \(x\), \(y\) gehören einer Komponente \(G\) von \(E-F\) an, und die Grenze \(H\) dieser Komponente liegt in \(F\) (\Go{de-f-332}{S. 332}), trifft also \(P\) nicht. Ebenso gehören \(x\), \(y\) derselben Komponente \(M\) (\(J\) oder \(A\)) von \(E-P\) an, gehören also dem zusammenhängenden Gebiet \(\gD(G,M)\subseteqq E-(F+P)\) an und werden durch \(F+P\) nicht getrennt.

Durch wiederholte Anwendung folgt, daß zwei Punkte auch durch \(F+P_1+P_2\ldots+P_n\)\Sic{h33} nicht getrennt werden, falls sie weder durch die abgeschlossene Menge \(F\) noch durch eins der Polygone \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_n\) getrennt werden.

Um weiter zu gelangen, müssen wir das Polygon \(P\) des Satzes III durch eine zweite abgeschlossene Menge zu ersetzen suchen. Dazu dient die Approximation einer beschränkten Menge durch eine von Polygonen begrenzte Fläche.

Denken wir uns in der Ebene eine Schar von parallelen äquidistanten Geraden gezogen, und eine zweite dazu senkrechte Schar mit gleichem Abstand, wodurch ein quadratisches Gitter entsteht. Unter einem Quadrat \(Q_1\) des Gitters verstehen wir die Quadratfläche (Inneres und Rand); es sei \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\) eine Summe von endlich vielen verschiedenen Quadraten. Dabei treffen wir folgende Bestimmung: wenn zwei nur mit einer Ecke zusammenstoßende Quadrate (wie 1, 1 in der Figur) zu \(Q\) gehören, so soll auch noch mindestens ein drittes Quadrat mit dieser Ecke (wie 2) zu \(Q\) gehören. Wenn \(Q\) diese Bedingung noch nicht erfüllt, so ist es möglich, eine endliche Anzahl weiterer Quadrate \(Q_{m+1},\ldots,Q_n\), von denen jedes mit einer Seite an eins der schon vorhandenen stößt, so hinzuzufügen, daß \(Q^*=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_n)\) die Bedingung \NFolio{340}erfüllt. Bezeichnen wir (\Go{de-fig-19}{Fig. 19}) die Quadrate von \(Q\) mit 1 und ordnen sie in Zeilen von oben nach unten, indem wir nur diejenigen horizontalen Quadratreihen der Ebene betrachten, in denen wirklich Quadrate 1 stehen. Die oberste Zeile von \(Q\) lassen wir unverändert. Wenn in der zweiten Zeile ein Quadrat mit einem der ersten Zeile diagonal zusammenstößt, so fügen wir das beiden benachbarte Quadrat der zweiten Zeile hinzu, falls es nicht schon selber ein Quadrat 1 und falls nicht schon in der ersten Zeile ein zu jenen beiden benachbartes Quadrat vorhanden ist, und bezeichnen diese hinzugefügten Quadrate mit 2. (Eine solche Hinzufügung unterbleibt also sicher, wenn die zweite Zeile nicht direkt unter der ersten steht, sondern dazwischen eine horizontale Quadratreihe freibleibt.) Die beiden ersten Zeilen erfüllen dann die gestellte Bedingung; denn wenn ein Quadrat 2 mit einem der Quadrate 1 diagonal zusammenstößt, so ist ein zu beiden benachbartes Quadrat, nämlich das über 2 stehende Quadrat 1, immer schon vorhanden; außerdem hat jedes Quadrat 2 als linken oder rechten Nachbarn ein Quadrat 1. Nunmehr wird die dritte Zeile mit Rücksicht auf die schon vervollständigte zweite Zeile ebenso behandelt, dann die vierte Zeile mit Rücksicht auf die vervollständigte dritte Zeile usw. Die Figur zeigt den Übergang von \(Q\) zu \(Q^*\) im Falle von vier Zeilen; die neu hinzugekommenen Quadrate 2 stoßen immer mit einer Seite an ein linkes oder rechtes Nachbarquadrat 1.

\Figs{\HF{18}\HF{19}}
Sei nun \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\) eine Quadratsumme (\Go{de-fig-20}{Fig. 20}) von der geforderten Eigenschaft; wir behaupten dann, daß der Rand (oder die Grenze) von \(Q\) aus einer endlichen Anzahl paarweise fremder Polygone besteht. Dies wird durch den Schluß von \(m\) auf \(m+1\) bewiesen. Wir nehmen (\Go{de-fig-21}{Fig. 21}--27) ein weiteres Quadrat \(Q_0\) hinzu und bilden \(Q'=\gS(Q,Q_0)\); die Ränder dieser Figuren seien \(R'\), \(R\) und \(R_0=(a,\penalty300 b,\penalty300 c,\penalty300 d,\penalty300 a)\). Die Menge \(\gD(R,R_0)\), in der \(Q_0\) an die schon vorhandene Menge \(Q\) stößt, ist entweder Null und dann ist \(R'=R+R_0\); oder sie ist nicht Null und kann dann aus 1, 2, 3, 4 Seiten von \(R_0\) bestehen (aber z. B. nicht aus einer Ecke allein). Stößt \(Q_0\) in einer Seite \((a,b)\) oder zwei anliegenden Seiten \((a,b,c)\) oder drei Seiten \NFolio{341}\((a,\penalty300 b,\penalty300 c,\penalty300 d)\) an \(Q\), so werden diese Teile von \(R\) beim Übergang zu \(R'\) durch \((a,\penalty300 d,\penalty300 c,\penalty300 b)\) resp. \((a,d,c)\) resp. \((a,d)\) ersetzt, also eins der vorhandenen Polygone in ein anderes verwandelt.

\Figs{\HF{20}\HFs{.87}{21}\HFs{.87}{22}\HFs{.87}{23}\HFs{.87}{24}\HFs{.87}{25}\HFs{.87}{26}\HFs{.87}{27}}
Stößt \(Q_0\) mit zwei gegenüberliegenden Seiten \((a,b)\), \((c,d)\) an \(Q\), so fallen in der neuen Figur \(Q'\) diese Randstrecken fort und dafür treten \((a,d)\) und \((b,c)\) auf, wodurch entweder zwei bestehende Polygone \NFolio{342}in eins verwandelt oder umgekehrt aus einem zwei gemacht werden. Stößt endlich \(Q_0\) mit allen vier Seiten an \(Q\), so ist \(R'=R-R_0\); das Quadrat \(R_0\) kommt in Wegfall.

Sei nun \(A\) irgend eine \emph{beschränkte} Menge: es gibt dann eine Quadratsumme \(Q\) der eben betrachteten Art, die die Menge \(A\) in ihrem Innern einschließt \((A\subseteqq Q_i)\) und von ihr eine beliebig kleine Entfernung \(\overline{AQ}\) hat (\Go{de-K8-6}{§ 6}). Wir überziehen nämlich die Ebene mit einem quadratischen Gitter von der Seitenlänge \(\sigma\), und es seien \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_l\) diejenigen Gitterquadrate, die einen Punkt von \(A\) enthalten (wie verabredet, im Innern oder auf dem Rande); die Summe dieser Quadrate enthält jeden Punkt \(a\) und zwar bereits als inneren Punkt, denn wenn \(a\) auf einer Seite oder in einer Ecke eines Quadrats liegen sollte, so gehört er zwei oder vier Quadraten an und ist innerer Punkt des betreffenden Rechtecks oder Doppelquadrats. Durch eventuelle Hinzunahme weiterer Quadrate, wie oben gezeigt, erhalten wir dann eine Quadratsumme \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\), die der Bedingung für diagonal zusammenstoßende Quadrate genügt und deren Rand also eine Summe paarweise fremder Polygone ist: \(Q_r=P_1+P_2+\ldots+P_n\). Dabei enthält jedes der Quadrate von \(Q\) entweder selbst einen Punkt von \(A\) oder stößt mit einer Seite an ein solches an, es gibt also zu jedem Punkt \(q\) einen Punkt \(a\) mit
\[\overline{aq}\leqq\sqrt{5}\sigma<3\sigma.\]
Also ist (\Go{de-f-293}{S. 293}) \(\overrightarrow{AQ}<3\sigma\) und \(\overrightarrow{QA}=0\) (wegen \(A\subseteqq Q\)), also \(\overline{AQ}<3\sigma\).

Ist \(B\) eine weitere Menge mit positiver unterer Entfernung \(\delta(A,B)\) und wählt man \(\sigma\) hinreichend klein, etwa \(3\sigma<\delta(A,B)\), so haben \(Q\) und \(B\) keinen Punkt gemein. \emph{Zu zwei Mengen \(A\), \(B\) mit positiver unterer Entfernung, von denen \(A\) beschränkt ist, kann man also eine Quadratsumme \(Q\) angeben, die \(A\) einschließt und \(B\) ausschließt, und deren Rand eine Summe paarweise fremder Polygone ist:}
\[A\subseteqq Q_i,\quad B\subseteqq E-Q,\quad Q_r=P_1+P_2+\ldots+P_n.\]

Nunmehr können wir den Satz beweisen:

IV. \emph{Sind \(F_1\), \(F_2\) zwei fremde abgeschlossene beschränkte\Fn{Es genügt, daß die eine Menge (beim Beweise \(F_1\)) beschränkt sei; auch einige der folgenden Sätze lassen sich in diesem Sinne etwas verallgemeinern. Weiter kann man nicht gehen, ohne statt der Wege und Polygone kompliziertere Figuren (solche mit unendlich vielen Strecken) zu benutzen.} Mengen, und werden zwei Punkte weder durch \(F_1\) noch durch \(F_2\) getrennt, so werden sie auch durch \(F_1+F_2\) nicht getrennt.}

Da \(x\), \(y\) durch \(F_1\) nicht getrennt werden, so gibt es (\Go{de-fig-28}{Fig. 28}) einen \NFolio{343}sie verbindenden Weg \(W_2\), der \(F_1\) nicht trifft. Wir bestimmen eine Quadratsumme \(Q\), die \(F_1\) einschließt und \(\gS(F_2,W_2)\) ausschließt:
\[F_1\subseteqq Q_i,\quad \gS(F_2,W_2)\subseteqq E-Q.\]
\(x\), \(y\) selbst gehören zu \(E-Q\). Da \(W_2\) die Menge \(Q\) nicht trifft, so werden \(x\), \(y\) durch \(Q\) oder durch \(Q_r=P_1+P_2+\ldots+P_n\) nicht getrennt, also nach III auch nicht durch \(F_2+Q_r\). Demnach gibt es einen \(x\), \(y\) verbindenden Weg \(W\), der \(F_2\) und \(Q_r\) nicht trifft. Dieser kann aber auch \(F_1\) nicht treffen, da er sonst einen Punkt \(x\) von \(E-Q\) mit einem Punkte von \(F_1\subseteqq Q\) verbinden würde, also auch die Grenze \(Q_g=Q_r\) treffen müßte. Da \(W\) also \(F_1+F_2\) nicht trifft, so werden die Punkte durch diese Menge nicht getrennt.

\Figs{\HF{28}}
Von diesem Satz IV, der eine Verallgemeinerung von III ist, kann man zu einer entsprechenden Verallgemeinerung von II zurückgelangen:

V. \emph{Zwei zusammenhängende Gebiete, deren beschränkte Grenzen einander nicht treffen, haben einen zusammenhängenden oder verschwindenden Durchschnitt.}

Die Gebiete seien \(G_1\), \(G_2\) mit den Grenzen \(H_1\), \(H_2\). Wenn \(G=\gD(G_1,G_2)\) nicht Null ist, so werden zwei seiner Punkte als Punkte von \(G_1\) durch \(H_1\) nicht getrennt, als Punkte von \(G_2\) nicht durch \(H_2\), also auch nicht durch \(H_1+H_2\); sie lassen sich also durch einen Weg \(W\) verbinden, der \(H_1\) und \(H_2\) nicht trifft. Dieser Weg muß dann ganz in \(G_1\) verlaufen, ebenso ganz in \(G_2\), also ganz in \(G\); \(G\) ist zusammenhängend.

Umgekehrt folgt aus V ebenso unmittelbar wieder IV: wenn zwei Punkte durch \(F_1\) und \(F_2\) nicht getrennt werden, so gehören sie einer Komponente \(G_1\) von \(E-F_1\) mit der Grenze \(H_1\subseteqq F_1\) und einer Komponente \(G_2\) von \(E-F_2\) mit der Grenze \(H_2\subseteqq F_2\), also nach V dem zusammenhängenden Gebiet \(G=\gD(G_1,G_2)\subseteqq E-(F_1+F_2)\) an und werden durch \(F_1+F_2\) nicht getrennt.

Beide Sätze übertragen sich unmittelbar von zwei auf endlich viele abgeschlossene Mengen resp. Gebiete. In Verbindung mit \Go{de-K8-10}{§ 10}, VIII gestatten sie auch eine Ausdehnung auf das Abzählbare, der wir folgende Form geben:

VI. \emph{Wenn zwei Punkte durch die beschränkte abgeschlossene Menge \(F\) getrennt werden, so werden sie auch durch eine Komponente von \(F\) getrennt.}

Denn wenn \(F=F_0\) nicht zusammenhängend, also in zwei abgeschlossene Summanden zerlegbar ist, so muß einer davon, etwa \NFolio{344}\(F_1\subset F_0\), die gegebenen Punkte trennen; ist \(F_1\) noch nicht zusammenhängend, so werden die Punkte wieder durch eine abgeschlossene Menge \(F_2\subset F_1\) getrennt usw. Gelangt man noch nicht für endliches \(\nu\) zu einer zusammenhängenden Menge \(F_\nu\), so trennt auch \(F_\omega=\gD(F_0,\penalty300 F_1,\penalty300 F_2,\penalty300 \ldots)\) die Punkte noch, und man kann das Verfahren fortsetzen. Auf Grund von \Go{de-K8-4}{§ 4} gelangt man nach einer höchstens abzählbaren Menge von Schritten zu einer letzten Menge \(F_\eta\), die noch die Punkte trennt, zu der es aber keine kleinere Menge \(F_{\eta+1}\subset F_\eta\) mit der gleichen Eigenschaft gibt; dann ist also \(F_\eta\) zusammenhängend, und die Punkte werden durch \(F_\eta\) oder durch die Komponente \(\supseteqq F_\eta\) getrennt. Wenn man die Zerlegung in \(\varrho\)-Komponenten benutzt (\Go{de-K8-6}{§ 6}), kann man übrigens erreichen, daß das Verfahren spätestens bei \(F_\omega\) abbricht.

Beispiel: das Komplement einer beschränkten punkthaften (\Go{de-f-322}{S. 322}) Menge \(C\) ist zusammenhängend. Denn wäre \(E-C=A+B\) in zwei relativ abgeschlossene Mengen zerlegbar, so gäbe es nach \Go{de-f-335}{S. 335} eine abgeschlossene Menge \(F\subseteqq C\), die zwei Punkte von \(A\) und \(B\) trennt; es müßte dann eine Komponente von \(F\), also eine Menge aus einem einzelnen Punkt \(c\), die beiden Punkte trennen, was wegen des Zusammenhanges von \(E-\{c\}\) aber nicht der Fall ist.

In den weiteren Anwendungen spielt folgende Spezialisierung der bisherigen Sätze die Hauptrolle.

VII. \emph{Zwei Punkte, die verschiedenen Komponenten der beschränkten abgeschlossenen Menge \(H\) angehören, lassen sich durch ein Polygon \(P\) trennen, das \(H\) nicht trifft. Ist \(H\) insbesondere Grenze des zusammenhängenden Gebietes \(G\), so liegt das Polygon \(P\) im Gebiet \(G\).}

Die beiden Punkte seien \(h_1\), \(h_2\); da bei einer beschränkten abgeschlossenen Menge Komponenten und Quasikomponenten identisch sind (\Go{de-f-303}{S. 303}), so gibt es eine Zerlegung \(H=H_1+H_2\) in abgeschlossene Mengen, bei der \(h_1\) zu \(H_1\) und \(h_2\) zu \(H_2\) gehört. Bestimmen wir eine Quadratsumme \(Q\) mit
\[H_1\subseteqq Q_i,\quad H_2\subseteqq E-Q,\]
so werden \(h_1\), \(h_2\) durch \(Q_r=P_1+P_2+\ldots+P_n\), also nach III durch eins dieser Polygone getrennt (das natürlich nicht für alle diese Punktpaare dasselbe zu sein braucht). --- Um den zweiten Teil des Satzes zu beweisen, bemerken wir, daß sowohl innerhalb wie außerhalb des Polygons, nämlich in hinreichend kleinen Umgebungen von \(h_1\) und \(h_2\), Punkte von \(G\) liegen; da das Gebiet \(G\) zusammenhängend ist, hat es auch mit \(P\) Punkte gemein. Das Polygon \(P\) trifft also \(G\); wenn es auch \(E-G\) träfe, müßte es als zusammenhängende Menge die Grenze \(H\) treffen; da dies nicht der Fall ist, liegt \(P\) ganz in \(G\).

\NFolio{345}VIII. \emph{Wenn die beschränkte Grenze \(H\) eines zusammenhängenden Gebietes \(G\) einer zusammenhängenden Teilmenge von \(F=E-G\) angehört, so ist sie selbst zusammenhängend.}\Fn{Wir erinnern beiläufig daran, daß eine Gebietsgrenze Randmenge und nirgendsdicht, eine zusammenhängende Gebietsgrenze perfekt ist (falls sie nicht aus einem Punkte besteht).}

Es sei \(H\subseteqq C\subseteqq F\), \(C\) zusammenhängend. Wäre \(H\) nicht zusammenhängend, so gäbe es nach VII ein in \(G\) verlaufendes Polygon \(P\), das innerhalb wie außerhalb Punkte von \(H\), also auch von \(C\) enthielte, und \(C\) müßte das Polygon treffen, während doch \(C\) und \(G\) keinen Punkt gemein haben.

Spezialfälle dieses Satzes sind:

IX. \emph{Ist \(F\) abgeschlossen und zusammenhängend, \(G_1\) eine Komponente von \(G=E-F\) mit beschränkter Grenze \(H_1\), so ist \(H_1\) zusammenhängend.}

Denn es ist \(H_1\subseteqq H\subseteqq F\subseteqq F_1\) und \(H_1\) als Teilmenge von \(F\) zusammenhängend.\Fn{Wenn nichts anderes ersichtlich ist, bedeute immer \(F\) das Komplement, \(H\) die Grenze des Gebietes \(G\); ebenso mit Indices oder Akzenten.} Vgl. \Go{de-fig-29}{Fig. 29}.

\Figs{\HF{29}}
X. \emph{Ist \(G\) ein zusammenhängendes Gebiet, \(F_1\) eine Komponente von \(F=E-G\) mit beschränktem Rand \(H_1\), so ist \(H_1\) zusammenhängend.}

Sei nämlich \(F=F_1+F_2+F_3+\ldots\) die Zerlegung von \(F\) in seine (endlich, abzählbar oder unabzählbar vielen) Komponenten. Da eine zusammenhängende Menge nach Hinzufügung beliebig vieler Komponenten ihres Komplements zusammenhängend bleibt (\Go{de-f-331}{S. 331}), so ist \(G_1=G+F_2+F_3+\ldots\) zusammenhängend, nach VIII ist also \(H_1\) als Teilmenge der zusammenhängenden Menge \(F_1\) selbst zusammenhängend.

Wenn alle \(H_n\) beschränkt und daher zusammenhängend sind, so sind sie die Komponenten von \(H\), da eine zusammenhängende Teilmenge von \(H\) auch eine von \(F\) ist, also nicht mit zwei verschiedenen \(F_n\) oder \(H_n\) Punkte gemein haben kann. Das gibt insbesondere den Satz:

XI. \emph{Ist \(G\) ein zusammenhängendes Gebiet mit beschränkter Grenze \(H\), so hat diese ebenso viele Komponenten wie \(F=E-G\).}

Wir schließen diese Reihe von Überlegungen mit dem Satz:

\NFolio{346}XII. \emph{Sind \(G_1\), \(G_2\) zwei fremde zusammenhängende Gebiete mit den Grenzen \(H_1\), \(H_2\), ferner \(H_1\) beschränkt und in \(H_2\) enthalten, so ist \(H_1\) zusammenhängend.}

Denn \(G_2+H_1\) ist als Menge zwischen \(G_2\) und \(G_2+H_2\) zusammenhängend, \(H_1\subseteqq G_2+H_1\subseteqq E-G_1\), also \(H_1\) zusammenhängend. Insbesondere ist, für \(H_1=H_2\), die gemeinsame Grenze zweier fremder zusammenhängender Gebiete stets zusammenhängend.

Eine besondere Rolle spielen diejenigen beschränkten abgeschlossenen Mengen \(H\), die die gemeinsame Grenze aller Komponenten von \(E-H\) sind, also
\[E-H=G_1+G_2+\ldots,\quad H=H_1=H_2=\ldots;\]
eine solche Menge \(H\) ist nach XII zusammenhängend, vorausgesetzt, daß \(E-H\) mindestens zwei Komponenten hat.\Fn{Daß unter den angegebenen Voraussetzungen auch mehr als zwei Komponenten vorkommen können, ist der gewöhnlichen Anschauung schwer vorstellbar; L. E. J. \Name{Brouwer} hat ein Beispiel dafür gegeben.} Falls genau zwei Komponenten auftreten, \(E-H\) also in zwei zusammenhängende Gebiete mit der gemeinsamen Grenze \(H\) zerfällt, wird \(H\) (nach A. \Name{Schoenflies}) eine \emph{geschlossene Kurve genannt}; eine geschlossene Kurve ist jedenfalls eine beschränkte, perfekte, zusammenhängende Menge ohne innere Punkte. Die einfachsten geschlossenen Kurven sind die Polygone (\(E-P=J+A\), \(P=J_g=A_g\)) und, nach dem unten zu beweisenden \Name{Jordan}schen Satz, deren umkehrbar eindeutige, stetige Bilder.

Es ist leicht einzusehen, daß sich bezüglich der Zerlegung der Ebene in Gebiete die geschlossenen Kurven genau wie Polygone verhalten. Ist \(P\) eine geschlossene Kurve, so ist das Äußere eines Kreises, in dessen Innerem \(P\) liegt, zusammenhängend und gehört einer der Komponenten von \(E-P\) an; wir können also wieder \(E-P=A+J\) setzen, wo \(A\) alle hinlänglich entfernten Punkte der Ebene enthält und \(J\) beschränkt ist (\(A\) das Äußere, \(J\) das Innere von \(P\)). Über die gegenseitige Lage zweier fremder geschlossener Kurven gelten dann wörtlich dieselben Betrachtungen (\Go{de-f-337}{S. 337}) wie über Polygone; der Satz I gilt auf Grund von V auch, wenn \(P\) durch eine geschlossene Kurve ersetzt wird. Eine Menge paarweise fremder geschlossener Kurven \(P,P',\ldots\), von denen keine die übrigen trennt, ist höchstens abzählbar: denn liegen alle Kurven außer \(P\) in \(M\) (\(M=J\) oder \(A\)), alle außer \(P'\) in \(M'\) usw., und setzt man wieder \(E=M+P+N=M'+P'+N'=\ldots\), so ist \(\gD(N,N')=0\) usw., die Gebiete \(N,N',\ldots\) sind also paarweise fremd und ihre Menge höchstens abzählbar.

Ist \(H\) eine beschränkte abgeschlossene \emph{Randmenge}, deren \NFolio{347}Komplement \(E-H=G_1+G_2\) in zwei Komponenten zerfällt, so braucht \(H=(G_1+G_2)_g=\gS(H_1,H_2)\) keine geschlossene Kurve zu sein; wohl aber ist \(\mathfrak{H}=\gD(H_1,H_2)\) eine solche. Denn setzt man
\[\begin{gathered}\mathfrak{G}_1=G_1+(H_1-\mathfrak{H}),\quad \mathfrak{G}_2=G_2+(H_2-\mathfrak{H}),\\ H=(H_1-\mathfrak{H})+(H_2-\mathfrak{H})+\mathfrak{H},\end{gathered}\]
so ist
\[\begin{aligned}E&=G_1+G_2+H=\mathfrak{G}_1+\mathfrak{G}_2+\mathfrak{H}\\ &=\mathfrak{G}_1+G_2+H_2=\mathfrak{G}_2+G_1+H_1.\end{aligned}\]
Da \(G_1+H_1=G_{1\alpha}\) abgeschlossen ist, so ist \(\mathfrak{G}_2\) ein Gebiet; ebenso \(\mathfrak{G}_1\); beide sind fremd. Ferner ist \(G_1\subseteqq\mathfrak{G}_1\subseteqq G_{1\alpha}\), also \(\mathfrak{G}_1\) (und \(\mathfrak{G}_2\)) zusammenhängend, und \(\mathfrak{G}_{1\alpha}=G_{1\alpha}=G_1+H_1=\mathfrak{G}_1+\mathfrak{H}\), also \(\mathfrak{H}\) die Grenze von \(\mathfrak{G}_1\) (und \(\mathfrak{G}_2\)). Danach zerfällt \(E-\mathfrak{H}=\mathfrak{G}_1+\mathfrak{G}_2\) in zwei Komponenten mit der gemeinsamen Grenze \(\mathfrak{H}\), \(\mathfrak{H}\) ist eine geschlossene Kurve.

Beispiel: \(H\) sei die Streckensumme der nebenstehenden Figur; \(\mathfrak{H}\) ist das in \(H\) enthaltene Polygon, \(\mathfrak{G}_1\) und \(\mathfrak{G}_2\) dessen Äußeres und Inneres; die Strecken, die vorher zur Grenze nur eines Gebietes gehörten, haben sich mit diesem vereinigt.

\Figs{\HF{30}}
Ein Punkt \(h\) der Grenze \(H\) des zusammenhängenden Gebietes \(G\) heiße von \(G\) aus \emph{geradlinig erreichbar}, wenn man ihn mit einem Punkte \(g\) von \(G\) durch einen Weg \((g,\ldots,h)\) verbinden kann, der bis auf den Punkt \(h\) in \(G\) liegt. Offenbar kann man ihn dann mit jedem Punkt \(g'\) von \(G\) so verbinden, indem man \(g'\) mit \(g\) durch einen Weg verbindet und den Streckenzug \((g',\penalty300 \ldots,\penalty300 g,\penalty300 \ldots,\penalty300 h)\) zu einem Wege reduziert (\Go{de-f-336}{S. 336}). Z. B. sind bei einem Polygon oder Kreise alle Punkte sowohl von \(J\) wie von \(A\) aus geradlinig erreichbar; dagegen begrenzt eine Gerade und ein sie berührender Kreis ein Gebiet, von dem aus der Berührungspunkt nicht geradlinig erreichbar ist.

\emph{Die Menge der geradlinig erreichbaren Punkte ist in \(H\) dicht.} Denn ist \(h\) ein beliebiger Punkt der Grenze, so gibt es für ein beliebig kleines positives \(\varrho\) einen Punkt \(g\) des Gebietes mit \(\overline{hg}<\varrho\); ist dann \(h'\) der dem Punkte \(g\) nächste Punkt der (abgeschlossenen) Menge \(H\), so ist \(\overline{gh'}\leqq\overline{gh}<\varrho\), also \(\overline{hh'}\leqq\overline{hg}+\overline{gh'}<2\varrho\). Da nun die Strecke \((g,h')\) keinen Punkt von \(H\) außer \(h'\) enthält und sonst in \(G\) liegt, so ist \(h'\) geradlinig erreichbar, und es befindet sich in jeder Umgebung eines Punktes \(h\) ein geradlinig erreichbarer Punkt \(h'\).

Man nennt ferner \(h\) von \(G\) aus schlechthin \emph{erreichbar}, wenn man ihn mit einem Punkte \(g\) von \(G\) durch eine \emph{abgeschlossene zusammenhängende} Menge verbinden kann, die bis auf \(h\) in \(G\) \NFolio{348}liegt. Zu den erreichbaren Punkten gehören natürlich die geradlinig erreichbaren, und die Menge der erreichbaren Punkte ist um so mehr in \(H\) dicht. Das einfachste Beispiel einer Gebietsgrenze \(H\) mit nicht sämtlich erreichbaren Punkten liefert die Abszissenachse samt den in den Punkten \(x=0,\penalty300 \pm 1,\penalty300 \pm\frac{1}{2},\penalty300 \pm\frac{1}{4},\penalty300 \pm\frac{1}{8},\penalty300 \ldots\) nach oben errichteten Loten von der Höhe 1. Die Punkte \(h\) des zu \(x=0\) gehörigen Lotes \((h_0,h_1)\), mit Ausnahme des oberen Endpunktes \(h_1\), sind von dem durch \(H\) begrenzten Gebiet \(G\) (in der oberen Halbebene) aus nicht erreichbar. Denn denkt man sich die gerade Linie \(y=1\) gezogen, so entstehen unendlich viele Rechtecke, und die zusammenhängende Menge \(C\), die \(h\) zum Häufungspunkt hat und bis auf \(h\) zu \(G\) gehört, muß innere Punkte von unendlich vielen dieser Rechtecke enthalten, muß also, um von einem ins andere zu gelangen, die Gerade \(y=1\) in unendlich vielen Punkten treffen, die den Punkt \(h_1\) zum Häufungspunkt haben. Da \(C\) außerdem als abgeschlossen vorausgesetzt war, so müßte sie auch den genannten Punkt \(h_1\) (ebenso jeden Punkt der Vertikalstrecke zwischen \(h\) und \(h_1\)) enthalten, was gegen die Forderung verstößt.

\Figs{\HF{31}}
Unter einem \emph{Querschnitt} des zusammenhängenden Gebietes \(G\) versteht man einen Weg \(W=(a,\ldots,b)\), der bis auf die Endpunkte in \(G\) liegt, während diese zu \(F=E-G\), also offenbar zur Gebietsgrenze \(H\) gehören. Den Querschnitt ohne die Endpunkte bezeichnen wir mit
\[V=\gD(W,G)=W-\{a,b\}\]
und die nach Tilgung von \(V\) verbleibende Menge mit
\[G'=G-V=\gD(G,E-W);\]
sie ist wieder ein Gebiet.

Offenbar ist \(G'\) in \(G\) dicht, also
\[G_\alpha'=G_\alpha=G+H=G'+H+V,\]
demnach die Grenze des neuen Gebiets \(H'=H+V\); sie besteht aus der alten Grenze und dem Querschnitt.

Die Hauptfrage ist nun, ob \(G\) durch den Querschnitt zerfällt oder nicht, d. h. ob \(G'\) unzusammenhängend oder zusammenhängend ist. Wir zeigen zunächst, daß \(G'\) höchstens in zwei Komponenten zerfallen kann. Wir können jeden Punkt \(x\) von \(G'\) mit irgend einem Punkt von \(V\) durch einen in \(G\) liegenden Weg \(W_x\) verbinden; orientieren wir \(W_x\) von \(x\) \NFolio{349}aus, so hat auf \(W_x\) die abgeschlossene Menge \(\gD(W_x,W)=\gD(W_x,V)\) einen ersten Punkt \(v\), und je nachdem der Weg \((x,\ldots,v)\) sich dem (ebenfalls, etwa von \(a\) nach \(b\) orientierten) Wege \(W\) von dessen linker oder rechter Seite nähert, bezeichnen wir \(x\) als einen Punkt \(x_\lambda\) oder \(x_\varrho\), wobei aber \(x\) je nach dem gewählten Wege \(W_x\) vielleicht zu beiden Klassen gehören kann. Zwei Punkte \(x_\lambda\), \(y_\lambda\) können dann, indem man ein Stück des Weges \(W\) durch ein benachbartes ersetzt (vgl. die analoge Bemerkung über benachbarte Polygone \Go{de-f-337}{S. 337}), auch durch einen Weg in \(G\) verbunden werden, der \(W\) nicht trifft, also in \(G'\) verläuft; und umgekehrt ist ein Punkt \(y\), der mit \(x_\lambda\) in \(G'\) verbunden werden kann, ein Punkt \(y_\lambda\). Die Menge \(G_\lambda\) der Punkte \(x_\lambda\) ist also eine Komponente von \(G'\), ebenso die Menge \(G_\varrho\) der Punkte \(x_\varrho\), und es ist \(G'=\gS(G_\lambda,G_\varrho)\); folglich ist entweder
\[G'=G_\lambda=G_\varrho\]
(wenn es Punkte \(x\) gibt, die gleichzeitig mit der linken und rechten Seite von \(W\) verbunden werden können), oder
\[G'=G_\lambda+G_\varrho.\]
Für die Grenzen \(H_\lambda\), \(H_\varrho\) gelten im zweiten Fall (übrigens auch im ersten) die Formeln
\[\begin{gathered}\gS(H_\lambda,H_\varrho)=H'=H+V=\gS(H,W),\\ \gD(H_\lambda,H_\varrho)\supseteqq W,\end{gathered}\]
deren zweite besagt, daß die Punkte des Querschnitts Häufungspunkte sowohl der Punkte \(x_\lambda\) als auch der Punkte \(x_\varrho\) sind.

\Figs{\HF{32}}
Wir zeigen weiter, indem wir die Grenze \(H\) als beschränkt annehmen, daß der erste oder zweite Fall eintritt, je nachdem die Endpunkte \(a\), \(b\) des Querschnitts zu verschiedenen oder zu derselben \emph{Komponente} von \(H\) gehören.

Gehören \(a\), \(b\) zu verschiedenen Komponenten, so lassen sie sich nach VII durch ein in \(G\) verlaufendes Polygon \(P\) trennen. Der Weg \(W\), der einen Punkt innerhalb \(P\) mit einem Punkt außerhalb verbindet, muß dann \(P\) treffen, und eine einfache (den Elementen der „Charakteristikentheorie“ angehörige) Überlegung zeigt, daß \(P\) die linke mit der rechten Seite von \(W\) verbindet, so daß in diesem Fall \(G'=G_\lambda=G_\varrho\) zusammenhängend ist. Man kann nämlich, indem man eventuell \(P\) durch ein benachbartes Polygon ersetzt, erreichen, daß \(W\) und \(P\) keine Strecke gemeinsam haben und sich an jedem ihrer Schnittpunkte kreuzen, d. h. \(W\) von der einen auf die andere \NFolio{350}Seite von \(P\) und \(P\) von der einen auf die andere Seite von \(W\) tritt. Die Anzahl \(n\) der Schnittpunkte ist dann ungerade; auf dem mit einer Umlaufrichtung versehenen Polygon geordnet, seien \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_n\) diese Schnittpunkte. Von den Wegen \(P_{12}=(p_1,\ldots,p_2)\), \(P_{23},\ldots,P_{n1}\), die hierdurch auf dem Polygon bestimmt werden, muß mindestens einer von der linken auf die rechte Seite von \(W\) führen oder umgekehrt; denn andernfalls würde, wenn etwa \(P_{12}\) von \(\lambda\) nach \(\lambda\) führt, \(P_{23}\) von \(\varrho\) nach \(\varrho\), \(P_{34}\) wieder von \(\lambda\) nach \(\lambda\), schließlich \(P_{n1}\) von \(\lambda\) nach \(\lambda\) und dann wieder \(P_{12}\) von \(\varrho\) nach \(\varrho\) führen, was einen Widerspruch ergibt. Wenn also etwa \(P_{12}\) von \(\lambda\) nach \(\varrho\) führt, so ist \(P_{12}\), ohne die Endpunkte, eine in \(G'\) verlaufende zusammenhängende Menge, die ein \(x_\lambda\) mit einem \(x_\varrho\) verbindet. Sollte nur ein Schnittpunkt \(p_1\) vorhanden sein, so ist \(P-\{p_1\}\) eine solche Menge.

Umgekehrt aber: ist \(G'\) zusammenhängend, so lassen sich zwei in hinlänglicher Nähe eines Punktes von \(V\) gewählte Punkte \(x_\lambda\), \(x_\varrho\) durch einen Weg in \(G'\) und überdies direkt mit Überschreitung von \(V\) verbinden, wodurch nach eventueller Ausscheidung entbehrlicher Strecken ein Polygon \(P\) in \(G\) entsteht, das von \(W\) einmal gekreuzt wird, also die Punkte \(a\), \(b\) trennt. Danach existiert eine Zerlegung \(H=\gD(H,J)+\gD(H,A)=H_a+H_b\) in zwei abgeschlossene Mengen mit Separation von \(a\) und \(b\), diese Punkte gehören also verschiedenen Komponenten von \(H\) an.

Wir haben also den Satz bewiesen:

XIII. \emph{Ein zusammenhängendes Gebiet mit beschränkter Grenze \(H\) wird durch einen Querschnitt \((a,\ldots,b)\) in zwei zusammenhängende Gebiete zerlegt, wenn die Endpunkte \(a\), \(b\) derselben Komponente von \(H\) angehören; es bleibt zusammenhängend, wenn \(a\), \(b\) verschiedenen Komponenten von \(H\) angehören.}

Betrachten wir den zweiten Fall noch etwas genauer, wobei wir zunächst konstatieren, daß es bei einem Gebiet mit unzusammenhängender Grenze solche Querschnitte wirklich gibt: ist \(H=H_1+H_2\) eine Spaltung in zwei abgeschlossene Mengen, so muß die Menge \(K\) der geradlinig erreichbaren Punkte, weil sie in \(H\) dicht ist, Punkte sowohl mit \(H_1\) als mit \(H_2\) gemein haben (für \(K\subseteqq H_1\) wäre \(K_\alpha\subseteqq H_1\), während \(K_\alpha=H\) ist); zwei solche gehören verschiedenen Komponenten an und lassen sich durch einen Querschnitt verbinden. Sei nun
\[H=A+B+C+D+\ldots\]
die Zerlegung von \(H\) in Komponenten, und der Querschnitt \(W=(a,\ldots,b)\), dessen Endpunkte auf \(A\) und \(B\) liegen, verwandle \(G\) in das noch zusammenhängende Gebiet \(G'\) mit der Grenze
\[H'=H+V=(A+V+B)+C+D+\ldots\] \NFolio{351}Es ist leicht einzusehen, daß die zusammenhängenden Mengen \(A+V+B=\gS(A,\penalty300 W,\penalty300 B),\penalty300 C,\penalty300 D,\penalty300 \ldots\) die Komponenten von \(H'\) sind.\Fn{Der Beweis ist nur für unendliche Komponentenzahl erforderlich. Wir erinnern nochmals an die hier gültige Identität zwischen Komponenten und Quasikomponenten.} Denn es gibt eine Zerlegung \(H=H_a+H_b+H_c+H_d\) in abgeschlossene Mengen, die resp. \(A,\penalty300 B,\penalty300 C,\penalty300 D\) als Teilmengen enthalten, und dann zeigt die Zerlegung \(H'=\gS(H_a+H_b,W)+H_c+H_d\), daß \(A+V+B,C,D\) verschiedenen Komponenten von \(H'\) angehören, also selbst Komponenten sind. Durch den Querschnitt werden also zwei Komponenten von \(H\) zu einer von \(H'\) vereinigt, während die übrigen bleiben; die Komponentenzahl von \(H'\) ist um eine Einheit kleiner als die von \(H\).

\Figs{\HF{33}}
Wir wollen ein zusammenhängendes Gebiet mit beschränkter Grenze\Fn{Diese Definition ist hier bequemer; im Sinne der Invarianz bei eineindeutiger stetiger Abbildung (\Go{de-K9}{Kap. IX}) ist bei unbeschränkten Gebieten eine andere Verabredung vorzuziehen.} \emph{\(k\)-fach zusammenhängend} nennen, wenn seine Grenze (oder, nach XI, sein Komplement) \(k\) Komponenten hat; schließen wir die ganze Ebene aus, so ist nach \Go{de-f-321}{S. 321} \(k\) entweder eine natürliche Zahl oder \(\aleph_0\) oder \(\aleph\), die Mächtigkeit des Kontinuums. Man kann also ein \(k\)-fach zusammenhängendes Gebiet \(G\) für \(k>1\) durch einen geeigneten (zwei verschiedene Komponenten der Grenze \(H\) verbindenden) Querschnitt \(W\) in ein \((k-1)\)-fach zusammenhängendes Gebiet \(G'\) verwandeln, wobei, für \(k=\aleph_0\) oder \(k=\aleph\), natürlich \(k-1=k\) zu setzen ist. Ist noch \(k-1>1\), so kann man \(G'\) wieder durch einen geeigneten Querschnitt \(W'\) (dessen Endpunkte verschiedenen Komponenten von \(H'\) angehören; der eine kann auch auf dem vorigen Querschnitt \(W\) liegen) in ein \((k-2)\)-fach zusammenhängendes Gebiet \(G''\), dieses eventuell wieder durch einen geeigneten Querschnitt \(W''\) in ein \((k-3)\)-fach zusammenhängendes Gebiet \(G'''\) verwandeln usw. Ist \(k\) eine natürliche Zahl, so lassen sich also sukzessiv \(k-1\) Querschnitte ziehen, ohne, wie man sagt, das Gebiet zu zerstückeln, aber nicht mehr als \(k-1\), denn das jetzt erhaltene Gebiet \(G^{k-1}\) ist einfach zusammenhängend und wird durch jeden weiteren Querschnitt unzusammenhängend. Ist \(k\) hingegen unendlich, so lassen sich beliebig viele sukzessive Querschnitte \(W,\penalty300 W',\penalty300 W'',\penalty300 \ldots\) ziehen, ohne \(G\) zu zerstückeln; die verbleibenden Gebiete \(G',\penalty300 G'',\penalty300 G''',\penalty300 \ldots\) sind immer noch \(k\)-fach zusammenhängend. Es wäre aber falsch, zu sagen, daß man unendlich viele Querschnitte ziehen kann, \NFolio{352}ohne \(G\) zu zerstückeln, denn die schließlich übrigbleibende Menge \(\gD(G,\penalty300 G',\penalty300 G'',\penalty300 \ldots)\) braucht weder ein Gebiet noch zusammenhängend zu sein.

Beispiel: Das nicht schraffierte Gebiet (\Go{de-fig-34}{Fig. 34}) im Innern des großen Quadrats hat eine Grenze mit 4 Komponenten, ist 4-fach zusammenhängend; die punktierten Linien geben drei Querschnitte, die es in ein einfach zusammenhängendes verwandeln.

\Figs{\HF{34}}
Ein einfach zusammenhängendes Gebiet \(G\) (also mit beschränkter zusammenhängender Grenze \(H\)) wird durch jeden Querschnitt zerstückelt\Fn{Sollte \(H\) nur aus einem Punkte bestehen, \(G\) also die ganze Ebene mit Ausschluß eines Punktes sein, so existiert kein Querschnitt im bisherigen Sinne, d. h. mit zwei verschiedenen Endpunkten; diesen trivialen Fall schließen wir aus.}; dabei sind die entstehenden Gebiete \(G_\lambda\), \(G_\varrho\) ebenfalls einfach zusammenhängend. In der Tat ist, nach VIII, \(H_\lambda\) als Teilmenge der zusammenhängenden Menge \(H'=\gS(H,W)\subseteqq E-G_\lambda\) zusammenhängend.

Es seien \(A\) und \(B\) zwei fremde, beschränkte, abgeschlossene, \emph{zusammenhängende} Mengen und
\[G=E-(A+B)=G_0+G_1+G_2+\ldots\]
die Zerlegung des Komplementärgebiets in Komponenten. Für die Grenzen gilt \(H_n\subseteqq H=(A+B)_r\); \(H_n\) liegt in \(A+B\). Zieht man nun (\Go{de-fig-35}{Fig. 35}) die kürzeste Strecke \((a,b)\) zwischen \(A\) und \(B\), so liegt diese bis auf ihre Endpunkte in einer Komponente von \(G\), etwa \(G_0\), und \emph{die Grenze \(H_0\) trifft also sowohl \(A\) als auch \(B\)}. Wir behaupten, daß nur diese eine Komponente \(G_0\) (die wir das \emph{Zwischengebiet} von \(A\) und \(B\) nennen wollen) die genannte Eigenschaft hat, während die Grenzen \(H_n\) der übrigen \(G_n\) entweder ganz in \(A\) oder ganz in \(B\) liegen. Ziehen wir nämlich ein Polygon \(P\), das, ohne \(A+B\) zu treffen, zwei Punkte dieser Menge trennt, so liegt die eine der Mengen \(A\), \(B\) ganz innerhalb, die andere ganz außerhalb \(P\); \(P\) trifft also die Strecke \((a,b)\), trifft mithin \(G_0\) und liegt ganz in \(G_0\). Jede andere Komponente \(G_n\) liegt dann ganz außerhalb oder ganz innerhalb \NFolio{353}des Polygons und ihre Grenze \(H_n\) kann entweder nur mit \(A\) oder nur mit \(B\) Punkte gemein haben.

\Figs{\HF{35}}
Das Zwischengebiet \(G_0\) ist zweifach zusammenhängend. Denn sind \(G_1,G_2,\ldots\)\Sic{h34} diejenigen \(G_n\), deren Grenzen in \(A\) liegen, und \(G_2,G_4,\ldots\) diejenigen, deren Grenzen in \(B\) liegen, so ist
\[A+G_1=\gS(A,G_{1\alpha})\]
zusammenhängend, ebenso
\[A+G_1+G_3+\ldots=\gS(A+G_1,A+G_3,\ldots),\]
ebenso \(B+G_2+G_4+\ldots\); die Summe der beiden letzten Mengen, \(E-G_0\), hat also höchstens zwei Komponenten. Nach XI hat auch \(H_0\) höchstens zwei Komponenten; da \(H_0\) nicht zusammenhängend ist, genau zwei.\Fn{Die übrigen \(G_n\) sind, wie ähnlich folgt, einfach zusammenhängend. Die kleinen Abänderungen für den Fall, daß nicht alle \(G_n\) existieren, liegen auf der Hand.}

Denken wir uns nun eine endliche Anzahl von Wegen \(W_i=(a_i,\penalty300 \ldots,\penalty300 b_i)=\{a_i,\penalty300 b_i\}+V_i\), deren Endpunkte auf \(A\), \(B\) liegen, während die \(V_i\) weder einander noch \(A+B\) treffen \((i=1,2,\ldots)\); die paarweise fremden \(V_i\) verlaufen also im Zwischengebiet von \(A\) und \(B\), das wir jetzt \(G\) nennen wollen. Wir denken uns diese Wege in bestimmter Reihenfolge betrachtet. \(W_1\) ist Querschnitt von \(G\), der zwei verschiedene Komponenten der Grenze verbindet, also ist \(G-V_1\) einfach zusammenhängend; \(W_2\) ist Querschnitt dieses Gebiets, also zerfällt \(G-(V_1+V_2)\) in zwei einfach zusammenhängende Gebiete; in einem davon liegt \(V_3\), und \(W_3\) zerstückelt es wieder in zwei zusammenhängende Gebiete, sodaß \(G-(V_1+V_2+V_3)\) in drei einfach zusammenhängende Gebiete zerfällt usw. Allgemein ist (mit neuer Bedeutung von \(G_1,G_2,\ldots\))
\[G-(V_1+V_2+\ldots+V_n)=G_1+G_2+\ldots+G_n\]
in \(n\) einfach zusammenhängende Gebiete zerfallen. Dabei liegt für \(n\geqq 2\) das letzte \(V_n\) in einer Komponente der vorigen Zerlegung und zerstückelt sie in zwei der jetzigen, so daß bei passender Bezeichnung
\[\begin{gathered}G-(V_1+\ldots+V_{n-1})=G_1+\ldots+G_{n-2}+G_{n-1}',\\ G_{n-1}'-V_n=G_{n-1}+G_n\end{gathered}\]
ist. Wird die Grenze von \(G_i\) mit \(H_i\) bezeichnet, so ist also \(V_n\) mit \(H_1,\ldots,H_{n-2}\) fremd, hingegen Teilmenge von \(H_{n-1}\), \(H_n\) (nach den Formeln für \(H_\lambda\) und \(H_\varrho\), \Go{de-f-349}{S. 349}) und \(V_n+G_{n-1}+G_n\) ist ein Gebiet. Lassen wir diese spezielle Bezeichnung der Indices wieder fallen, so ist allgemein (da wir jedes \(W_i\) als letzten Weg betrachten können) \(V_i\) in zwei Grenzen \(H_k\), \(H_l\) enthalten, mit den übrigen fremd, \NFolio{354}und \(\Gamma_i=V_i+G_k+G_l\) ist ein Gebiet. Umgekehrt folgt daraus, daß jede Grenze \(H_i\) zwei Mengen \(V_p\), \(V_q\) enthalten und mit den übrigen fremd sein muß. Nämlich: \(H_1\) kann nicht mit allen \(V_i\) fremd sein, sonst wäre
\[\gS(\Gamma_1,\Gamma_2,\ldots,\Gamma_n,G_2,\ldots,G_n)=V_1+V_2+\ldots+V_n+G_2+\ldots+G_n\]
ein Gebiet und \(G\) damit als Summe zweier Gebiete dargestellt, also nicht zusammenhängend. \(H_1\) kann auch nicht bloß ein einziges \(V_1\) enthalten und mit den übrigen fremd sein, sonst wäre wieder \(V_2+\ldots+V_n+G_2+\ldots+G_n\) ein Gebiet und \(G-V_1\) nicht zusammenhängend. Also muß jedes \(H\) mindestens zwei \(V\) enthalten; enthielte aber ein \(H\) mehr als zwei \(V\), so würde ein \(V\) in mehr als zwei \(H\) enthalten sein müssen, was dem Vorigen widerspricht. Somit ist jedes \(V\) in zwei \(H\) enthalten und jedes \(H\) enthält zwei \(V\); danach kann man offenbar die Wege und die Gebiete \emph{zyklisch} ordnen, etwa so:
\[G-(V_1+V_2+\ldots+V_n)=G_{12}+G_{23}+\ldots+G_{n-1n}+G_{n1},\]
daß die Grenze \(H_{ik}\) von \(G_{ik}\) die Mengen \(V_i\), \(V_k\) (oder die Wege \(W_i\), \(W_k\)) enthält; für \(n=3\) auch so:
\[G-(V_1+V_2+V_3)=G_1+G_2+G_3,\]
daß \(H_i\supseteqq V_k\) (oder \(H_i\supseteqq W_k\)) für \(i\neq k\). Die Figuren zeigen dies für den Fall, daß \(A\), \(B\) zwei Kreisperipherien mit beschränktem Zwischengebiet sind (\(A\) im Innern von \(B\)).

\Figs{\HF{36}\HF{37}}
XIV. (\emph{Satz von} C. \Name{Jordan}.) \emph{Das umkehrbar eindeutige, stetige Bild eines Kreises ist eine geschlossene Kurve.}

Um die Betrachtungen dieses Paragraphen später nicht noch einmal aufnehmen zu müssen, beweisen wir diesen Satz schon hier, obwohl wir den Begriff der stetigen Abbildung erst im folgenden Kapitel entwickeln und ihn hier durch Angabe seiner einfachsten Eigenschaften umschreiben müssen. Wir nehmen an, eine beschränkte Punktmenge \(C\) der Ebene sei auf einen Kreisumfang \(C_0\) \NFolio{355}(an dessen Stelle auch ein Polygon treten könnte) umkehrbar eindeutig bezogen, d. h. jedem Kreispunkt \(a_0\) entspreche ein und nur ein Punkt \(a\) von \(C\); dabei soll (was eben die Stetigkeit ausdrückt) jeder \emph{abgeschlossenen} Teilmenge von \(C_0\) eine \emph{abgeschlossene} von \(C\) und umgekehrt, jeder \emph{zusammenhängenden} Teilmenge von \(C_0\) eine \emph{zusammenhängende} von \(C\) entsprechen und umgekehrt.\Fn{Auch \(C\) selbst ist also abgeschlossen und zusammenhängend.} Geben wir dem Kreise einen bestimmten Umlaufsinn, so bestimmt jedes geordnete Paar \(a_0,b_0\) verschiedener Punkte einen abgeschlossenen Kreisbogen (inkl. Endpunkte) \(\overset{\frown}{a_0b_0}\), der von \(\overset{\frown}{b_0a_0}\) verschieden ist; die entsprechende abgeschlossene Menge \(\overset{\frown}{ab}\) heiße ein \emph{Bogen} von \(C\). Analog wie auf der geraden Linie erkennt man leicht, daß eine zusammenhängende Menge auf dem Kreise, wenn sie \(a_0,b_0\) enthält, entweder den ganzen Bogen \(\overset{\frown}{a_0b_0}\) oder \(\overset{\frown}{b_0a_0}\) enthalten muß, und daß diese Forderung auch hinreicht; die einzigen abgeschlossenen zusammenhängenden Mengen \(\subseteqq C_0\) sind, außer den einzelnen Punkten und \(C_0\) selbst, die Kreisbögen, und die einzigen abgeschlossenen zusammenhängenden Mengen \(\subseteqq C\), außer den einzelnen Punkten und \(C\) selbst, die Bögen. Auch ein \emph{offener Bogen} ohne Endpunkte ist noch zusammenhängend; wir bezeichnen einen solchen mit \(\underset{\smile}{ab}\). Da nach Tilgung von zwei verschiedenen Punkten \(a,b\) die Menge \(C-\{a,b\}\) unzusammenhängend wird, so können nach \Go{de-f-333}{S. 333} \(a,b\) keine inneren Punkte von \(C\) sein, also ist \(C\) eine \emph{Randmenge} und mit der Grenze \(H\) ihres Komplementärgebiets \(G=E-C\) identisch, von dem der \Name{Jordan}sche Satz nun behauptet, daß es in zwei Komponenten mit der gemeinsamen Grenze \(C=H\) zerfällt.

Wir geben hier, in der Hauptsache, den erstaunlich einfachen Beweis von L. E. J. \Name{Brouwer} wieder. Zunächst ist klar: wenn die Grenze \(H_1\) eines zusammenhängenden Gebietes \(G_1\) Teilmenge von \(H\) ist und ihrerseits den Bogen \(\overset{\frown}{ab}\) enthält, so liegen auf diesem Bogen Punkte, die von \(G_1\) aus geradlinig erreichbar sind. Denn ein von \(a,b\) verschiedener Punkt \(c\) des Bogens hat von dem komplementären Bogen \(\overset{\frown}{ba}\) positiven Minimalabstand \(\varrho\); nun liegen aber in jeder Umgebung von \(c\) geradlinig erreichbare Punkte, es gibt deren also auch solche, die nicht zu \(\overset{\frown}{ba}\), sondern zu \(\overset{\frown}{ab}\) gehören. Wenn \(H_1\) zwei Bögen \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) enthält, so läßt sich also ein Punkt des einen mit einem Punkt des andern durch einen Weg verbinden, der bis auf die Endpunkte in \(G_1\) liegt.

\((\alpha)\) \emph{Jede Komponente von \(G\) hat die Grenze \(H\).}

Ist \(G=E-H\) selbst zusammenhängend, so ist dies richtig. Andernfalls sei \(G_1\) eine Komponente von \(G\); ihre Grenze \(H_1\subseteqq H\) \NFolio{356}ist nach IX zusammenhängend und \(G_1\) ist nach \Go{de-K8-10}{§ 10}, III zugleich Komponente von \(E-H_1\supseteqq E-H\supset G_1\); das Gebiet \(E-H_1\) hat also noch weitere Komponenten. Eine solche sei \(G_2\) mit der, abermals zusammenhängenden, Grenze \(H_2\subseteqq H_1\subseteqq H\). Wenn wir also zeigen können, daß \(H_2=H\), so ist auch \(H_1=H\) und die Behauptung \((\alpha)\) bewiesen. Sei \(H_2\subset H\), so ist \(H_2\), da es natürlich nicht aus einem einzigen Punkte bestehen kann, ein Bogen \(\overset{\frown}{ad}\); wir schieben zwei Punkte \(b,c\) desselben ein und erhalten die Bögen \(\overset{\frown}{ab}\), \(\overset{\frown}{bc}\), \(\overset{\frown}{cd}\). Die Bögen \(\overset{\frown}{ab}\) und \(\overset{\frown}{cd}\) lassen sich, da sie zu \(H_1\) und \(H_2\) gehören, durch Wege \(W_1\) und \(W_2\) verbinden, die bis auf die Endpunkte in \(G_1\) und \(G_2\) liegen. Anderseits liegen diese Wege aber auch bis auf die Endpunkte im \emph{Zwischengebiet} \(\Gamma\) von \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) und zerlegen es in zwei zusammenhängende Gebiete \(\Gamma_1\), \(\Gamma_2\). Jeder Punkt von \(V_1\) (\(=W_1\) minus Endpunkte) ist Häufungspunkt sowohl von \(\Gamma_1\) als auch von \(\Gamma_2\) und zugleich Punkt von \(G_1\); also hat \(G_1\) sowohl mit \(\Gamma_1\) als mit \(\Gamma_2\) Punkte gemein, und gleiches gilt von \(G_2\). Da \(\Gamma_1\) sowohl mit \(G_1\) als mit \(G_2\) Punkte gemein hat, so muß \(\Gamma_1\) auch die Grenze \(H_2\) treffen, d. h. den offenen Bogen \(\underset{\smile}{bc}\), und das gleiche gilt von \(\Gamma_2\). Der offene Bogen \(\underset{\smile}{bc}\) trifft also die Gebiete \(\Gamma_1\), \(\Gamma_2\), müßte also, weil er zusammenhängend ist, auch die Grenze von \(\Gamma_1\) treffen. Aber diese liegt in der Summe der Mengen \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), \(W_1\), \(W_2\) und wird also von \(\underset{\smile}{bc}\) nicht getroffen. Die Annahme \(H_2\subset H\) hat also zum Widerspruch geführt, es ist \(H_2=H\) und \(H_1=H\).

\Figs{\HF{38}}
\((\beta)\) \emph{\(G\) hat höchstens zwei Komponenten.}

Nehmen wir an, \(G\) habe mindestens drei Komponenten \(G_1\), \(G_2\), \(G_3\), jede mit der Grenze \(H\). Wir zerlegen \(H\) in vier Bögen \(\overset{\frown}{ab}\), \(\overset{\frown}{bc}\), \(\overset{\frown}{cd}\), \(\overset{\frown}{da}\) und verbinden \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) durch drei Wege \(W_1\), \(W_2\), \(W_3\), die bis auf die Endpunkte in \(G_1\), \(G_2\), \(G_3\) liegen. Diese Wege liegen bis auf die Endpunkte auch im Zwischengebiet \(\Gamma\) von \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) und zerlegen es in drei zusammenhängende Gebiete \(\Gamma_1\), \(\Gamma_2\), \(\Gamma_3\), derart, daß (bei passender Numerierung, \Go{de-f-354}{S. 354}) \(W_1\) den Grenzen von \(\Gamma_2\) und \(\Gamma_3\) angehört usw. Es hat dann \(G_1\) Punkte mit \(\Gamma_2\), \(\Gamma_3\) gemein, \(\Gamma_1\) Punkte mit \(G_2\), \(G_3\) usw., jedes der Gebiete \(\Gamma_1\), \(\Gamma_2\), \(\Gamma_3\) muß also \(H\), d. h. einen der offenen Bögen \(\underset{\smile}{bc}\), \(\underset{\smile}{da}\) treffen. Mindestens einer dieser offenen Bögen, etwa \(\underset{\smile}{bc}\), muß also zwei Gebiete, etwa \(\Gamma_1\), \(\Gamma_2\) treffen, was denselben Widerspruch wie vorhin ergibt, da der offene zusammenhängende \NFolio{357}Bogen \(\underset{\smile}{bc}\) die Mengen \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), \(W_1\), \(W_2\), \(W_3\) und also die Grenze von \(\Gamma_1\) (oder \(\Gamma_2\)) nicht trifft.

\Figs{\HF{39}}
\((\gamma)\) \emph{\(G\) hat mindestens zwei Komponenten.}

Angenommen, \(G\) sei zusammenhängend; dann ist es auch jede Menge zwischen \(G\) und \(G+H=E\). Wir verbinden zwei getrennte Bögen von \(H\) durch einen bis auf die Endpunkte in \(G\) verlaufenden Weg
\[W=(a,\ldots,b)=\{a,b\}+V;\]
dies ist ein Querschnitt von \(G\) und zerlegt es in zwei zusammenhängende Gebiete
\[G-V=G_1+G_2.\]
\(W\) ist aber auch ein Querschnitt in dem zusammenhängenden Gebiet \(\Gamma=G+\underset{\smile}{ba}=E-\overset{\frown}{ab}\) und zerlegt es in zwei zusammenhängende Gebiete
\[\Gamma-V=\Gamma_1+\Gamma_2,\]
woraus
\[\Gamma_1+\Gamma_2=G_1+G_2+\underset{\smile}{ba}\]
folgt. Jede der rechts stehenden zusammenhängenden Mengen gehört einer der links stehenden an, etwa
\[\Gamma_1=G_1+\underset{\smile}{ba},\quad \Gamma_2=G_2;\]
daraus folgt, daß die Punkte des offenen Bogens \(\underset{\smile}{ba}\) nicht Häufungspunkte von \(G_2\) sind; \(\underset{\smile}{ba}\) ist mit \(H_2\) fremd. Indem man drittens \(W\) als Querschnitt in \(G+\underset{\smile}{ab}\) auffaßt, findet man ebenso, daß der offene Bogen \(\underset{\smile}{ab}\) mit einer der Grenzen \(H_1\), \(H_2\) fremd ist. Der Durchschnitt \(\gD(H_1,H_2)\) enthält also keinen Punkt von \(\underset{\smile}{ab}+\underset{\smile}{ba}\). Da andererseits
\[\gS(H_1,H_2)=\gS(H,W),\quad \gD(H_1,H_2)\supseteqq W,\]
so ist \(\gD(H_1,H_2)=W\). Dieser Durchschnitt müßte aber nach \Go{de-f-347}{S. 347} eine geschlossene Kurve sein, da \(\gS(H,W)\) abgeschlossene Randmenge und \(G_1\), \(G_2\) die Komponenten ihres Komplements sind; und das stimmt nicht, da \(E-W\) zusammenhängend ist. Also ist die Voraussetzung, \(G\) sei zusammenhängend, unhaltbar, und mit \((\alpha)\) \((\beta)\) \((\gamma)\) ist der \Name{Jordan}sche Satz bewiesen.

\Figs{\HF{40}}
Wir bemerken noch: das umkehrbar eindeutige, stetige Bild \(H\) einer \emph{Strecke}\Fn{oder eines Kreisbogens; man darf aber natürlich nicht ohne weiteres annehmen, daß ein Kreisbogenbild auch Bogen eines Kreisbildes sei, d. h. daß sich die umkehrbar eindeutige, stetige Abbildung eines Kreisbogens zu einer solchen des ganzen Kreises erweitern lasse. In diesem Fall wäre die Behauptung des Textes unmittelbare Konsequenz des \Name{Jordan}schen Satzes.} hat als Komplement ein \emph{zusammenhängendes} \NFolio{358}Gebiet \(G=E-H\) mit der Grenze \(H\). Der Beweis nämlich, daß jede Komponente von \(G\) die Grenze \(H\) hat, verläuft wörtlich genau wie der obige Beweis von \((\alpha)\), und dieselbe Überlegung, in der man nunmehr unter \(\overset{\frown}{ad}\) die ganze Menge \(H\) zu verstehen hat, zeigt auch noch, daß \(G\) nicht einmal zwei Komponenten haben kann.

\UnitStart{K9}{1}{Kap. IX. Abbildungen oder Funktionen}{1}
\ChapNo{Neuntes Kapitel.}
\ChapTitle{Abbildungen oder Funktionen.}
\UnitStart{K9-1}{2}{§ 1. Stetige Funktionen}{2}
\SecTitle{§ 1. Stetige Funktionen.}
Der allgemeine Formalismus funktionaler Beziehungen zwischen Mengen ist uns aus \Go{de-K2-4}{Kap. II, § 4} bekannt; wir beschränken uns hier auf \emph{eindeutige} Funktionen und deren Umkehrungen. Jedem Punkt \(x\) einer Menge \(A\) entspreche ein und nur ein Punkt \(y=f(x)\), den wir das \emph{Bild} von \(x\) nennen; damit ist \emph{in \(A\) eine (eindeutige) Funktion \(f(x)\) definiert.} Die Menge dieser Bilder sei \(B\); jedem Punkt \(y\) von \(B\) entsprechen ein oder mehrere Punkte \(x=\varphi(y)\) von \(A\), deren Bild \(y\) ist und die wir \emph{Urbilder} von \(y\) nennen; die inverse Funktion \(\varphi(y)\) ist also im allgemeinen mehrdeutig. Ist auch \(\varphi(y)\) eindeutig, d. h. hat jeder Punkt \(y\) ein einziges Urbild, so heißt jede der beiden Funktionen umkehrbar eindeutig (eineindeutig). Ist \(P\) eine beliebige Menge \(\subseteqq A\), so bezeichnen wir die Menge \(F(P)\) der Bilder \emph{aller} Punkte von \(P\) als das Bild\Fn{Nötigenfalls können die Bilder von Punkten und Mengen als \emph{Bildpunkte} und \emph{Bildmengen} unterschieden werden.} von \(P\); ebenso sei, für \(Q\subseteqq B\), \(\Phi(Q)\) die Menge \emph{aller} Urbilder \emph{aller} Punkte von \(Q\), das Urbild von \(Q\). Wir erinnern an die damaligen Formeln:
\[\Phi(F(P))\supseteqq P,\quad F(\Phi(Q))=Q;\tag{1}\]
\[\left\{\begin{aligned}F(\gS(P_1,P_2,\ldots))&=\gS(F(P_1),F(P_2),\ldots),\\ F(\gD(P_1,P_2,\ldots))&\subseteqq\gD(F(P_1),F(P_2),\ldots),\\ \Phi(\gS(Q_1,Q_2,\ldots))&=\gS(\Phi(Q_1),\Phi(Q_2),\ldots),\\ \Phi(\gD(Q_1,Q_2,\ldots))&=\gD(\Phi(Q_1),\Phi(Q_2),\ldots).\end{aligned}\right.\tag{2}\]
Bisweilen ist die ausdrückliche Angabe, daß \(x\) die Menge \(A\) durchlaufen soll, erwünscht; wir schreiben dann \(f(x|A)\) statt \(f(x)\). Läßt man \(x\) nur eine Teilmenge \(A'\) von \(A\) durchlaufen, so ist hiermit eine \emph{Teilfunktion} \(f(x|A')\) aus der Gesamtfunktion ausgesondert.

\NFolio{359}Bekanntlich nennt man eine reelle Funktion \(f(x)\) einer reellen Variablen an der Stelle \(a\) \emph{stetig}, wenn sich zu jedem vorgeschriebenen \(\sigma>0\) ein \(\varrho>0\) derart wählen läßt, daß aus \(|x-a|<\varrho\) stets \(|f(x)-f(a)|<\sigma\) folgt. Diese beiden Ungleichungen definieren die \emph{Umgebung} \(U_a\) des Punktes \(a\) mit dem Radius \(\varrho\) und einen Teil der Umgebung \(V_b\) des Punktes \(b=f(a)\) mit dem Radius \(\sigma\); die Stetigkeitsforderung besagt also, daß zu gegebenem \(V_b\) ein \(U_a\) so gewählt werden kann, daß die Bilder aller Punkte von \(U_a\) in \(V_b\) liegen. Dies nehmen wir ebenfalls zur allgemeinen Definition der Stetigkeit, wobei zunächst also \(A\), \(B\) nur als topologische Räume vorausgesetzt zu werden brauchen, in denen die Umgebungsaxiome gelten.

\emph{Definition. Die Funktion \(y=f(x)\) heißt im Punkte \(a\) stetig, wenn zu jeder Umgebung \(V_b\) des Punktes \(b=f(a)\) eine Umgebung \(U_a\) des Punktes \(a\) existiert, deren Bild in \(V_b\) liegt: \(F(U_a)\subseteqq V_b\).}

Eine prinzipielle Bemerkung ist hier vorauszuschicken: wenn wir \(A\), \(B\) selbst als die von \(x\), \(y\) durchlaufenen Räume ansehen, so kümmern wir uns nicht um etwaige sonst vorhandene Punkte; \(U_a\) bedeutet eine Teilmenge von \(A\), \(V_b\) eine von \(B\). Andererseits kann es, z. B. bei Betrachtung mehrerer Funktionen, notwendig werden, \(A\) als Teilmenge eines Raumes \(E_x\), \(B\) als Teilmenge desselben oder eines andern Raumes \(E_y\) aufzufassen, womit unsere gegenwärtige Betrachtung zu einer \emph{Relativtheorie} bezüglich \(A\) und \(B\) wird (\Go{de-K7-6}{Kap. VII, § 6}); unter \(U_a\) ist also dann eine Relativumgebung, d. h. der Durchschnitt einer absoluten (in \(E_x\) liegenden) Umgebung mit \(A\) zu verstehen, unter einer abgeschlossenen Teilmenge von \(A\) eine in \(A\) abgeschlossene Menge usw. Um unsere Sätze so zu formulieren, daß sie in dieser Hinsicht keinem Mißverständnis ausgesetzt sind, wollen wir an Stellen, wo es wünschenswert erscheint, den entsprechenden Relativitätsvermerk (in \(A\) abgeschlossen usw.) beifügen.

In einem \emph{isolierten} Punkt \(a\) von \(A\) ist jede Funktion stetig, denn es gibt hier eine Umgebung \(U_a=\{a\}\), die aus \(a\) allein besteht, und deren Bild \(\{b\}\) in jedem \(V_b\) liegt. Nur ein Häufungspunkt von \(A\) legt also einer daselbst stetigen Funktion eine Beschränkung auf.

Ist \(A'\) eine den Punkt \(a\) enthaltende Teilmenge von \(A\) und ist die Gesamtfunktion \(f(x|A)\) in \(a\) stetig, so ist auch die Teilfunktion \(f(x|A')\) in \(a\) stetig.

Ist \(z=g(y)\) eine in \(B'\supseteqq B\) definierte Funktion, so ist
\[z=h(x)=g(f(x))\]
eine in \(A\) definierte Funktion; man kann hierbei offenbar \(B'=B\) annehmen, da nur die Teilfunktion \(g(y|B)\) in Betracht kommt. Ist \NFolio{360}\(f(x)\) in \(a\) und \(g(y)\) in \(b=f(a)\) stetig, so ist die zusammengesetzte Funktion \(h(x)\) in \(a\) stetig; denn einer beliebigen Umgebung \(W_c\) entspricht eine Umgebung \(V_b\) und dieser eine Umgebung \(U_a\) derart, daß
\[G(V_b)\subseteqq W_c,\quad F(U_a)\subseteqq V_b,\quad H(U_a)=G(F(U_a))\subseteqq W_c.\]
Kurz ausgedrückt: eine stetige Funktion einer stetigen Funktion ist wieder eine stetige Funktion.

Die Stetigkeitsforderung \(F(U_a)\subseteqq V_b\) ist nach (1) mit \(U_a\subseteqq\Phi(V_b)\) gleichbedeutend; denn aus der ersten Formel folgt
\[U_a\subseteqq\Phi(F(U_a))\subseteqq\Phi(V_b)\]
und aus der zweiten \(F(U_a)\subseteqq F(\Phi(V_b))=V_b\). Sie besagt in dieser neuen Form, daß das Urbild jeder Umgebung \(V_b\) den Punkt \(a\) zum inneren Punkt haben soll, oder:

I. \emph{Die Funktion \(f(x)\) ist in \(a\) stetig dann und nur dann, wenn jeder Teilmenge \(Q\) von \(B\), die den Punkt \(b=f(a)\) zum inneren Punkt hat, eine Urbildmenge \(\Phi(Q)\) entspricht, die den Punkt \(a\) zum inneren Punkt hat.}

Umgekehrt läßt sich dies wieder auf folgende Form bringen:

II. \emph{Die Funktion \(f(x)\) ist in \(a\) stetig dann und nur dann, wenn jeder Teilmenge \(P\) von \(A\), die den Punkt \(a\) zum \(\alpha\)-Punkt hat, eine Bildmenge \(F(P)\) entspricht, die den Punkt \(b=f(a)\) zum \(\alpha\)-Punkt hat.}

Um dies zu beweisen, ist die Gleichwertigkeit der \(Q\)-Bedingung in I und der \(P\)-Bedingung in II zu zeigen.

Ist die \(Q\)-Bedingung erfüllt, so sei \(P\) eine Menge, die \(a\) zum \(\alpha\)-Punkt hat. Wir setzen \(Q=F(P)\); nach (2) ist
\[A=\Phi(B)=\Phi(Q)+\Phi(B-Q)\]
und nach (1) ist \(\Phi(Q)\supseteqq P\), also \(\Phi(B-Q)\subseteqq A-P\). Wäre nun \(b\) kein \(\alpha\)-Punkt von \(Q\), so wäre er innerer Punkt von \(B-Q\), also \(a\) innerer Punkt von \(\Phi(B-Q)\) oder von \(A-P\) und demgemäß kein \(\alpha\)-Punkt von \(P\). Also ist \(b\) ein \(\alpha\)-Punkt von \(Q\); die \(P\)-Bedingung folgt aus der \(Q\)-Bedingung.

Ist die \(P\)-Bedingung erfüllt, so sei \(Q\) eine Menge, die \(b\) zum inneren Punkt hat. Wir setzen \(P=\Phi(Q)\), also \(A-P=\Phi(B-Q)\) und nach (1) wieder \(F(A-P)=B-Q\). Wäre nun \(a\) kein innerer Punkt von \(P\), so wäre er \(\alpha\)-Punkt von \(A-P\), also \(b\) wäre \(\alpha\)-Punkt von \(B-Q\) und kein innerer Punkt von \(Q\). Also ist \(a\) innerer Punkt von \(P\); die \(Q\)-Bedingung folgt aus der \(P\)-Bedingung.

Man nennt die Funktion \(f(x)\) schlechthin \emph{stetig} (genauer: in \(A\) stetig), wenn sie in allen Punkten von \(A\) stetig ist; \(B\) heiße dann ein \emph{stetiges Bild} von \(A\). Dazu ist also notwendig und hinreichend:

\NFolio{361}nach I, daß die Urbilder der inneren Punkte von \(Q\) innere Punkte des Urbilds \(\Phi(Q)\) seien, für jede Teilmenge \(Q\) von \(B\), also
\[\Phi(Q_i)\subseteqq\Phi(Q)_i;\tag{3}\]

nach II, daß die Bilder der \(\alpha\)-Punkte von \(P\) \(\alpha\)-Punkte des Bildes \(F(P)\) seien, für jede Teilmenge \(P\) von \(A\), also
\[F(P_\alpha)\subseteqq F(P)_\alpha.\tag{4}\]

Dies gestattet folgende bequemere Formulierung:

III. \emph{Die Funktion \(f(x)\) ist dann und nur dann stetig, wenn jedem Relativgebiet von \(B\) als Urbild ein Relativgebiet von \(A\), oder jeder in \(B\) abgeschlossenen Menge als Urbild eine in \(A\) abgeschlossene Menge entspricht.}

Ist nämlich \(f(x)\) stetig und \(Q=Q_i\) ein Gebiet, so ist \(\Phi(Q)\subseteqq\Phi(Q)_i\) oder \(\Phi(Q)=\Phi(Q)_i\), also auch \(\Phi(Q)\) ein Gebiet. Wenn umgekehrt jedem Gebiet \(Q\) ein Gebiet \(\Phi(Q)\) entspricht, so ist, für eine beliebige Menge \(Q\), \(\Phi(Q_i)\) ein in \(\Phi(Q)\) enthaltenes Gebiet, also \(\Phi(Q_i)\subseteqq\Phi(Q)_i\), \(f(x)\) stetig. Die zweite Form des Satzes folgt durch Komplementbildung wegen \(\Phi(B-Q)=A-\Phi(Q)\), oder aus der Formel (4). Man beachte wohl: die Bedingung lautet nicht so, daß einer in \(A\) abgeschlossenen Menge als Bild eine in \(B\) abgeschlossene entsprechen soll, sondern umgekehrt.

Wir geben von dem Satze III eine \emph{Anwendung auf reelle Funktionen} (vgl. auch \Go{de-K9-5}{§ 5}). \(f(x)\) sei eine \emph{reelle}, in \(A\) stetige Funktion, \(b\) eine reelle Zahl und \(L\), \(M\), \(N\) seien die Mengen derjenigen Punkte \(x\) von \(A\), wo \(f(x)\) kleiner, gleich, größer als \(b\) ist \((A=L+M+N)\). Dann folgt aus III, daß die Mengen \(M\), \(L+M\), \(M+N\) in \(A\) abgeschlossen sind; denn es ist z. B. \(L+M\) das Urbild der Menge derjenigen zu \(B=F(A)\) gehörigen reellen Zahlen, die \(\leqq b\) sind, und diese Menge ist in \(B\) abgeschlossen. Nehmen wir \(A\) als den Raum der Punkte \(x\) und unterdrücken den Relativitätsvermerk, so sind die obengenannten Mengen (absolut) abgeschlossen, ihre Komplemente \(L\), \(N\), \(L+N\) sind Gebiete.\Fn{Abgesehen von diesem durch die Stetigkeit von \(f(x)\) bedingten Charakter der auftretenden Mengen gilt das Folgende auch für unstetige Funktionen.} Ein Punkt \(a\) von \(M\), wo also \(f(a)=b\), heißt eine \emph{Konstanzstelle} der Funktion, wenn eine Umgebung \(U_a\) existiert, wo durchweg \(f(x)=b\), also wenn \(a\) innerer Punkt von \(M\) ist; die Menge der zu diesem Funktionswerte gehörigen Konstanzstellen ist das Gebiet \(M_i\). Ferner heißt \(a\) eine \emph{Maximalstelle}, wenn eine Umgebung \(U_a\) vorhanden ist, in der \(f(x)\leqq b\), aber nicht durchweg \(f(x)=b\); insbesondere eine \emph{eigentliche Maximalstelle}, wenn eine Umgebung \(U_a\) existiert, in der, für \(x\neq a\), \(f(x)<b\). Entsprechendes gilt für Minima. Um die \NFolio{362}Mengen dieser (zum Funktionswert \(b\) gehörigen) Punkte darzustellen, setzen wir
\[\begin{gathered}L_1=\gD(M,L_\beta),\quad M_1=\gD(M,M_\beta),\quad N_1=\gD(M,N_\beta),\\ \begin{aligned}M&=L_1+L_2&&=M_1+M_2&&=N_1+N_2\\ &=L_0&&=M_0&&=N_0\end{aligned}\end{gathered}\]
und
\[M_{\lambda\mu\nu}=\gD(L_\lambda,M_\mu,N_\nu)\quad (\lambda,\mu,\nu=0,1,2).\]
Dann ist:
\[\begin{array}{lccclc}M_{122}&\text{die}&\text{Menge}&\text{der}&\text{eigentlichen}&\text{Maximalstellen,}\\ M_{112}&\Dito&\Dito&\Dito&\text{uneigentlichen}&\Dito\\ M_{102}&\Dito&\Dito&\Dito&\text{sämtlichen}&\Dito\\ M_{221}&\Dito&\Dito&\Dito&\text{eigentlichen}&\text{Minimalstellen,}\\ M_{211}&\Dito&\Dito&\Dito&\text{uneigentlichen}&\Dito\\ M_{201}&\Dito&\Dito&\Dito&\text{sämtlichen}&\Dito\\ M_{202}&\Dito&\Dito&\Dito&\text{Konstanzstellen\Fn{Daß dies mit \(M_i\) übereinstimmt, ist leicht zu sehen.},}&\\ M_{101}&\Dito&\Dito&\Dito&\text{gewöhnlichen}&\text{Stellen,}\end{array}\]
d. h. derer, die weder Maximal- noch Minimal- noch Konstanzstellen sind. In der Tat sind die eigentlichen Maximalstellen diejenigen Punkte von \(M\), die Häufungspunkte von \(L\), aber nicht von \(M\) und \(N\) sind (die also gleichzeitig zu \(L_1\), \(M_2\), \(N_2\) gehören); die uneigentlichen Maximalstellen sind Häufungspunkte von \(L\) und \(M\), aber nicht von \(N\); die Maximalstellen überhaupt Häufungspunkte von \(L\), aber nicht von \(N\); die Konstanzstellen Häufungspunkte weder von \(L\) noch von \(N\), die gewöhnlichen Stellen Häufungspunkte sowohl von \(L\) als auch von \(N\). (Zu den Konstanzstellen werden natürlich auch etwaige in \(M\) liegende isolierte Punkte von \(A\) gerechnet.) Alle diese Mengen sind \emph{Differenzen abgeschlossener Mengen}; denn die Mengen mit dem Index 1 sind abgeschlossen (in \(M\) oder absolut), die mit dem Index 2 Relativgebiete von \(M\); also ist, wenn wie immer \(F\) abgeschlossene Mengen und \(G\) Gebiete bedeutet, \(M_{\lambda\mu\nu}\) entweder ein \(F\) oder von der Form \(\gD(F,G)=F-F'\). Auch die Menge aller \emph{Extremalstellen}
\[M_{102}+M_{201}=\gD(L_1,N_2)+\gD(L_2,N_1)=\gS(L_1,N_1)-\gD(L_1,N_1)\]
und noch andere Mengen, die man durch Zusammenfassung der obengenannten bilden kann, sind Differenzen abgeschlossener Mengen.

Dies alles bezog sich auf einen einzigen Funktionswert \(b\), und die definierten Mengen können natürlich auch teilweise oder sämtlich (wenn \(M=0\)) verschwinden. Nur wenn es wirklich eine Maximalstelle \(a\) mit \(f(a)=b\) gibt, also \(M_{102}\) nicht verschwindet, nennen wir \(b\) einen Maximalwert oder ein Maximum der Funktion, und entsprechend einen Konstanzwert, einen eigentlichen Maximalwert usw. \NFolio{363}Nun ist leicht zu sehen, daß die Menge der Maximalwerte der Funktion \emph{höchstens abzählbar} ist, falls im Raume \(A\) das zweite Abzählbarkeitsaxiom gilt. Denn sind \(b_1\) und \(b_2\) zwei verschiedene Maximalwerte, \(a_1\) und \(a_2\) zwei zugehörige Maximalstellen und \(U_{a_1}\), \(U_{a_2}\) solche Umgebungen von diesen, daß in ihnen resp. \(f(x)\leqq b_1\) und \(f(x)\leqq b_2\), so müssen diese Umgebungen verschieden sein, da andernfalls \(a_1\) zu \(U_{a_2}\) gehören, also \(b_1=f(a_1)\leqq b_2\) und ebenso gleichzeitig \(b_2\leqq b_1\), also \(b_1=b_2\) sein müßte. Es läßt sich also jedem Maximalwert \(b\) eine Umgebung \(U_a\) in \(A\) so zuordnen, daß verschiedenen Maximalwerten verschiedene Umgebungen entsprechen, und die Menge der \(b\) ist höchstens abzählbar. Die \emph{Menge aller Maximalstellen} von \(f(x)\) ist demnach eine Summe von höchstens abzählbar vielen Differenzen abgeschlossener Mengen (in einem metrischen Raume ein \(F_\sigma\)), und das gleiche gilt von den eigentlichen Maximalstellen, Konstanzstellen usw. Die Menge der gewöhnlichen Stellen ist, wenn \(A\) metrisch ist, ein \(G_\delta\).

Kehren wir nach diesem Exkurse zur allgemeinen Theorie zurück.

IV. \emph{Das stetige Bild einer zusammenhängenden Menge ist wieder zusammenhängend. Das stetige Bild einer beliebigen Menge hat nicht mehr Komponenten und Quasikomponenten als diese.}

Ist \(f(x)\) stetig, so muß einer Zerlegung \(B=Q+Q'\) in zwei relativ abgeschlossene, nichtverschwindende Teilmengen eine ebensolche \(A=\Phi(Q)+\Phi(Q')=P+P'\) entsprechen; ist also \(A\) zusammenhängend, d. h. keine solche Zerlegung möglich, so ist auch \(B\) zusammenhängend. Da \(f(x)\) eine stetige Funktion bleibt, wenn man \(x\) nur eine Teilmenge von \(A\) durchlaufen läßt, so entspricht jeder zusammenhängenden Menge \(\subseteqq A\) eine ebensolche \(\subseteqq B\); einer Komponente \(P\) von \(A\) entspricht ein Bild \(Q=F(P)\), das ganz in eine Komponente von \(B\) fällt, während natürlich recht wohl mehrere solche Bilder derselben Komponente von \(B\) angehören können; die Komponentenzahl von \(B\) ist also höchstens\Fn{Sie kann natürlich kleiner und insbesondere das stetige Bild einer unzusammenhängenden Menge auch zusammenhängend sein; z. B. wenn \(f(x)\) konstant ist, \(B\) sich auf einen Punkt reduziert.} gleich der von \(A\). Gehören zwei Punkte \(q\), \(q'\) von \(B\) verschiedenen Quasikomponenten an, sodaß, bei einer der obigen Zerlegungen \(B=Q+Q'\), \(q\) zu \(Q\) und \(q'\) zu \(Q'\) gehört, so gehört jedes Urbild \(p=\varphi(q)\) zu \(P\) und jedes \(p'=\varphi(q')\) zu \(P'\); \(p\) und \(p'\) gehören zu verschiedenen Quasikomponenten von \(A\). Das Bild einer Quasikomponente von \(A\) fällt also in eine Quasikomponente von \(B\); \(B\) hat nicht mehr Quasikomponenten als \(A\).

\NFolio{364}Ein spezieller Fall von IV ist der bekannte Satz, daß eine, in einer zusammenhängenden Menge \(A\) (z. B. in einem reellen Zahlenintervall) stetige \emph{reelle} Funktion \(f(x)\) jeden Wert zwischen zweien ihrer Werte annimmt; denn die zusammenhängende Menge \(B\) reeller Zahlen hat diese Eigenschaft (\Go{de-f-259}{S. 259}).

Ist \(f(x)\) umkehrbar eindeutig und \emph{beiderseits stetig} (d. h. \(f(x)\) und \(\varphi(y)\) stetig), so entspricht jeder Komponente von \(A\) eine Komponente von \(B\) und umgekehrt, ebenso jeder Quasikomponente; beide Mengen haben die gleiche Komponenten- und Quasikomponentenzahl.

V. \emph{Das stetige Bild einer in sich kompakten Menge ist wieder in sich kompakt.}

\(A\) sei kompakt (im Raume \(A\), d. h. in sich; jede unendliche Teilmenge von \(A\) hat einen Häufungspunkt in \(A\)). Ist \(Q\) eine unendliche Teilmenge von \(B\), so betrachten wir von jedem ihrer Punkte \(q\) ein einziges Urbild \(p=\varphi(q)\); diese bilden die eineindeutig auf \(Q\) bezogene Menge \(P\), wobei \(Q=F(P)\). Nun hat \(P\) einen Häufungspunkt \(a\); dieser ist \(\alpha\)-Punkt von \(P\) und jeder durch Weglassung endlich vieler Punkte daraus entstehenden Teilmenge \(P'\). Nach II hat \(b=f(a)\) die gleiche Eigenschaft gegenüber \(Q\), ist also Häufungspunkt von \(Q\). (Oder, auf Grund der ursprünglichen Stetigkeitsdefinition: ist \(V_b\) beliebig und \(F(U_a)\subseteqq V_b\), so liegen in \(U_a\) unendlich viele Punkte von \(P\), also in \(V_b\) unendlich viele Punkte von \(Q\).) \(B\) ist also in sich kompakt.

Ist z. B. \(f(x)\) eine reelle stetige Funktion, \(A\) eine in sich kompakte (d. h. abgeschlossene und beschränkte) Menge im euklidischen Raum, so ist \(B\) eine in sich kompakte (d. h. abgeschlossene und beschränkte) Menge reeller Zahlen, hat also ein Maximum und ein Minimum (\Name{Weierstrass}).

Nehmen wir jetzt für die Räume \(A\), \(B\) das \emph{erste Abzählbarkeitsaxiom} (\Go{de-K8-2}{Kap. VIII, § 2}) hinzu, so werden die \(\alpha\)-Punkte einer Menge mit den Limites konvergenter Punktfolgen aus dieser Menge identisch, und wir können den bisweilen als \emph{Definition} der Stetigkeit verwendeten Satz aussprechen:

VI. \emph{Die Funktion \(f(x)\) ist in \(a\) stetig dann und nur dann, wenn jeder nach \(a\) konvergenten Folge von Punkten \(a_n\) eine nach \(b=f(a)\) konvergente Folge von Bildpunkten \(b_n=f(a_n)\) entspricht.}

Denn mit dieser Limesbedingung ist auch die in II erfüllt; ist andererseits \(f(x)\) in \(a\) stetig und \(\lim a_n=a\), so ist \(a\) ein \(\alpha\)-Punkt der Folge \(a_n\) und jeder Teilfolge, also \(b\) ebenfalls \(\alpha\)-Punkt der Folge \(b_n\) und jeder Teilfolge, d. h. \(b=\lim b_n\) (oder: ist \(V_b\) eine \NFolio{365}beliebige Umgebung und \(F(U_a)\subseteqq V_b\), so liegen fast alle \(a_n\) in \(U_a\), also fast alle \(b_n\) in \(b\)\Sic{h35}).

VII. \emph{Eine in \(A\) stetige Funktion \(f(x)\) ist bekannt, wenn man die Bilder der Punkte einer in \(A\) dichten Teilmenge \(P\) kennt.}

Denn wegen \(A=P_\alpha\) kann man jeden Punkt von \(A\) als Limes einer konvergenten Folge von Punkten aus \(P\) darstellen \((a=\lim p_n)\); dann ist \(f(a)=\lim f(p_n)\) eindeutig bestimmt.

Z. B. ist eine stetige Funktion einer reellen Variablen durch ihre Werte an den rationalen Stellen bestimmt.

Haben \(A\) und \(P\) die Mächtigkeiten \(\mathfrak{a}\), \(\mathfrak{p}\), und werden alle in \(A\) definierten Funktionen \(f(x)\) in Betracht gezogen, bei denen \(f(x)\) Element einer Menge \(C\) von der Mächtigkeit \(\mathfrak{c}\) ist, so hat die Gesamtheit dieser Funktionen die Mächtigkeit \(\mathfrak{c}^{\mathfrak{a}}\), die der stetigen Funktionen aber nur eine Mächtigkeit \(\leqq\mathfrak{c}^{\mathfrak{p}}\) (nicht jede in \(P\) definierte Funktion \(f(x)\) braucht ja zu einer in \(A\) stetigen Funktion erweiterungsfähig zu sein; eine notwendige Bedingung dafür ist jedenfalls, daß \(f(x)\) in \(P\) stetig sei). In einem Raum \(A\) mit abzählbarer dichter Teilmenge hat die Menge aller in \(A\) stetigen Funktionen also höchstens die Mächtigkeit \(\mathfrak{c}^{\aleph_0}\). So hat die Menge aller reellen stetigen Funktionen einer reellen Variablen nur die Mächtigkeit \(\aleph^{\aleph_0}=\aleph\) (\(\aleph\) Mächtigkeit des Kontinuums), die aller Funktionen (selbst solcher, die nur zwei Werte annehmen können) die Mächtigkeit \(\aleph^{\aleph}=2^{\aleph}>\aleph\). Stetigkeit ist für Funktionen also eine analoge Beschränkung wie Abgeschlossenheit für Mengen.

VIII. \emph{Ist \(B\) umkehrbar eindeutiges, stetiges Bild der in sich kompakten Menge \(A\), so ist auch \(A\) stetiges Bild von \(B\).}

Denn sind \(y=f(x)\) und \(x=\varphi(y)\) eindeutige Funktionen und \(A\) kompakt, so entspricht jeder abgeschlossenen, folglich in sich kompakten Teilmenge \(P\) von \(A\) nach V eine in sich kompakte, folglich abgeschlossene Teilmenge \(Q\) von \(B\) (vgl. \Go{de-f-264}{S. 264}), und nach III ist daher die Funktion \(\varphi(y)\) stetig.

Sind \(A\), \(B\) \emph{metrische} Räume, wie wir von jetzt an voraussetzen, so ist die Bedingung für Stetigkeit in \(a\) diese, daß zugleich mit der Entfernung \(\overline{ax_n}\) die Entfernung \(\overline{by_n}\) der Bilder nach Null konvergiert. Ist dies für jedes \(a\) der Fall, so ist die Funktion in \(A\) stetig; ist es nicht nur bei festgehaltenem, sondern auch bei variablem \(a\) der Fall, d. h. konvergiert mit \(\overline{a_nx_n}\) auch \(\overline{b_ny_n}\) nach Null, so ist \(f(x)\) \emph{gleichmäßig} stetig (s. unten). Dies trifft ein, wenn man eine Relation der Form \(\overline{by}\leqq\sigma(\overline{ax})\) beweisen kann, wo \(\sigma(\xi)\) eine \NFolio{366}positive, mit der positiven Variablen \(\xi\) nach \(0\) konvergierende Funktion ist, z. B. \(\sigma(\xi)=\xi,2\xi,\sqrt{\xi}\) u. dgl.

\KlA
\emph{Beispiele.} Denken wir uns \(A\), \(B\) als Teilmengen metrischer Räume \(E_x\), \(E_y\). Die untere Entfernung \(y=\delta(x,M)\) eines Punktes \(x\) in \(A\) von einer beliebigen nichtverschwindenden Menge \(M\subseteqq E_x\) ist eine stetige Funktion von \(x\), denn nach \Sic{h37}\Go{de-K9-6}{§ 6}, (4) ist
\[\overline{yy'}=|y'-y|=|\delta(x',M)-\delta(x,M)|\leqq\overline{xx'}.\]
Verschiedene frühere Sätze, die sich auf den Fall einer abgeschlossenen kompakten Menge \(A\) beziehen, erscheinen hiernach als Spezialfälle von V.

Im euklidischen Raume gibt die \emph{senkrechte Projektion} einer Menge \(A\) auf eine Gerade, Ebene usw. ein stetiges Bild von \(A\), da auch hier \(yy'\leqq xx'\)\Sic{h36} ist. Jede rechtwinklige Koordinate des Punktes \(x\) ist eine stetige Funktion von \(x\).

Ist \(y=f(x)\) stetig und \(E_y\) ein \(n\)-dimensionaler euklidischer Raum, so werden die Koordinaten von \(y\) stetige Funktionen von \(y\), also von \(x\); \(y=f(x)\) repräsentiert demnach \(n\) reelle stetige Funktionen von \(x\)
\[y_1=f_1(x),\quad y_2=f_2(x),\quad \ldots,\quad y_n=f_n(x).\]

Ist \(y=f(x)\) eine reelle stetige Funktion und \(E_x\) ein \(m\)-dimensionaler euklidischer Raum, so fassen wir \(f(x)\) als Funktion des reellen Zahlenkomplexes \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) auf und nennen
\[y=f(x_1,x_2,\ldots,x_m)\]
eine in \(A\) definierte stetige Funktion der reellen Variablen \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\). Geben wir den Variablen \(x_2,\ldots,x_m\) konstante Werte \(a_2,\ldots,a_m\), d. h. betrachten eine der ersten Koordinatenachse parallele Gerade \(T\), so ist, falls auf dieser Punkte von \(A\) liegen, \(f(x_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) eine in \(A'=\gD(A,T)\) definierte stetige Funktion von \(x_1\); die Funktion ist in jeder einzelnen Variablen \emph{partiell} stetig. Umgekehrt läßt sich aus der Stetigkeit in jeder einzelnen Variablen die totale Stetigkeit nicht erschließen; denn daraus, daß bei geradliniger, den Achsen paralleler Konvergenz von \(x\) nach \(a\) immer \(f(x)\) nach \(f(a)\) konvergiert, folgt natürlich keineswegs, daß dies auch bei beliebiger Konvergenz von \(x\) nach \(a\) der Fall sein wird.

Eine stetige Funktion \(y=f(x)\), wo \(E_x\) \(m\)-dimensional und \(E_y\) \(n\)-dimensional ist, repräsentiert \(n\) reelle stetige Funktionen von \(m\) reellen Variablen.

Ist \(E_x\) ein \Name{Hilbert}scher Raum, so erhalten wir stetige Funktionen von abzählbar unendlich vielen reellen Variablen \(x_1,x_2,\ldots\). Aber auch der Fall, daß die Elemente von \(E_x\) Punktmengen oder Funktionen sind, subsumiert sich unter unsere allgemeine Betrachtung; sind z. B. die \(x=x(t)\) reelle, im Intervall \(\alpha\leqq t\leqq\beta\) definierte, stetige Funktionen der \NFolio{367}reellen Variablen \(t\) und definiert man (\Go{de-f-289}{S. 289}) die Entfernung \(\overline{xx'}\) als Maximum von \(|x(t)-x'(t)|\), so ist
\[y=f(x)=\int_\alpha^\beta x(t)dt\]
eine stetige Funktion von \(x\). Denn man hat
\[|y-y'|\leqq\int_\alpha^\beta|x(t)-x'(t)|dt\leqq\overline{xx'}.(\beta-\alpha),\]
mit \(\overline{xx'}\) konvergiert also auch \(\overline{yy'}\) nach Null.

\KlE
\emph{Gleichmäßige Stetigkeit.} Sind \(A\), \(B\) metrische Räume und \(y=f(x)\) eine stetige Funktion, so ermöglicht die Vergleichbarkeit der Umgebungen verschiedener Punkte (nach dem Radius) eine Vergleichung der Stetigkeit in verschiedenen Punkten. Ist \(\sigma\) eine vorgegebene positive Zahl, so gibt es für jedes \(x\) eine Umgebung \(U_x\), vom Radius \(\varrho_x\), deren Bild in die Umgebung \(V_y\) vom Radius \(\sigma\) fällt. Dieser Radius \(\varrho_x\) gibt ein Maß für den Grad der Stetigkeit, wenn man so sagen will, im Punkte \(x\): die Stetigkeit in \(x\) ist um so größer oder geringer, je größer man, bei vorgeschriebenem \(\sigma\), \(\varrho_x\) wählen kann oder je kleiner man es wählen muß. Reicht man für alle Punkte \(x\) mit einem und demselben \(\varrho_x=\varrho\) aus, und gilt dies für jedes \(\sigma\), so heißt \(f(x)\) in \(A\) \emph{gleichmäßig stetig}; auf jedes vorgegebene \(\sigma>0\) läßt sich also dann ein \(\varrho>0\) derart finden, daß aus \(\overline{xx'}<\varrho\) stets \(\overline{yy'}<\sigma\) folgt, gleichviel welche Punkte \(x\), \(x'\) von \(A\) man wählen möge. Es gilt der zu VI analoge Satz:

IX. \emph{Die Funktion \(f(x)\) ist gleichmäßig stetig dann und nur dann, wenn jeder Folge von Punktpaaren \(x_n\), \(x_n'\), deren Entfernung nach Null konvergiert, eine Folge von Bildpaaren \(y_n\), \(y_n'\) entspricht, deren Entfernung nach Null konvergiert.}

Es braucht nur bewiesen zu werden, daß diese Bedingung hinreichend ist. Ist \(f(x)\) nicht gleichmäßig stetig, so gibt es zu einem gewissen \(\sigma\) kein solches \(\varrho\), wie oben gefordert, d. h. für dieses \(\sigma\) und jedes \(\varrho\) gibt es mindestens ein Punktpaar \(\overline{xx'}<\varrho\), für dessen Bild \(\overline{yy'}\geqq\sigma\). Es gibt also für jede natürliche Zahl \(n\) ein Punktpaar \(\overline{x_nx_n'}<\frac{1}{n}\), \(\overline{y_ny_n'}\geqq\sigma\), und dann ist zwar \(\lim\overline{x_nx_n'}=0\), hingegen nicht \(\lim\overline{y_ny_n'}=0\).

X. \emph{Ist \(A\) in sich kompakt, so ist eine in \(A\) stetige Funktion gleichmäßig stetig.}

Nehmen wir eine Folge von Punktpaaren mit \(\lim\overline{x_nx_n'}=0\). \NFolio{368}Die Folge der \(x_n\) hat einen zu \(A\) gehörigen Häufungspunkt \(x\); für eine geeignete Teilfolge natürlicher Zahlen \(p\) ist \(\lim x_p=x\), also auch \(\lim x_p'=x\). Für die Bilder gilt dann \(\lim y_p=\lim y_p'=y\), \(\lim\overline{y_py_p'}=0\). Die Folge der \(\overline{y_ny_n'}\) hat also eine nach Null konvergente Teilfolge, und da von jeder Teilfolge dasselbe gilt, so ist \(\lim\overline{y_ny_n'}=0\); nach IX ist \(f(x)\) in \(A\) gleichmäßig stetig.

Z. B. ist eine in einem abgeschlossenen Zahlenintervall \((\alpha\leqq x\leqq\beta)\) stetige Funktion gleichmäßig stetig, was bekanntlich beim Existenzbeweise des bestimmten Integrals eine Rolle spielt. Die Funktion \(f(x)=x^2\) ist in der unbeschränkten Menge der reellen Zahlen, die Funktion \(f(x)=\frac{1}{x}\) in dem nicht abgeschlossenen Intervall \(0<x\leqq 1\) stetig, aber nicht gleichmäßig.

Wir sahen (VII), daß eine in \(A\) stetige Funktion \(f(a)\) durch ihre Werte \(f(p)\) in den Punkten einer in \(A\) dichten Teilmenge \(P(P_\alpha=A)\) bestimmt ist; fragen wir umgekehrt, wann eine in \(P\) gegebene Funktion \(f(p)\) zu einer in \(A=P_\alpha\) stetigen Funktion \(f(a)\) erweitert werden kann. Dazu ist \emph{notwendig}, daß \(f(p)\) in \(P\) stetig sei; \emph{hinreichend}, wie wir jetzt zeigen wollen, daß \(f(p)\) in \(P\) \emph{gleichmäßig stetig} sei; überdies ist auch diese zweite Bedingung notwendig, falls \(A\) in sich kompakt ist, weil dann nach X die gesuchte Funktion in \(A\) und natürlich in jeder Teilmenge gleichmäßig stetig ist. Um zu zeigen, daß eine in \(P\) gleichmäßig stetige Funktion zu einer in \(A\) stetigen erweitert werden kann, müssen wir den Raum \(E_y\), in dem die Bildpunkte \(q=f(p)\) liegen, als \emph{vollständig} voraussetzen resp. zuvor zu einem solchen erweitern (\Go{de-f-315}{S. 315}). Ist \(a=\lim p_n\) ein beliebiger Punkt von \(A\), so gilt für eine beliebige Folge wachsender natürlicher Zahlen \(\lambda_1<\lambda_2<\ldots\): \(\lim\overline{p_np_{\lambda_n}}=0\), also für die Bilder wegen der gleichmäßigen Stetigkeit von \(f(x)\) in \(P\): \(\lim\overline{q_nq_{\lambda_n}}=0\). Die Folge \(q_n\) ist also eine Fundamentalfolge und hat nach dem \Name{Cauchy}schen Theorem im vollständigen Raume \(E_y\) einen Limes \(b=\lim q_n\); diesen definieren wir als Bild von \(a\): \(b=f(a)\). Daß damit nur ein einziges \(f(a)\) definiert wird, folgt wieder aus der gleichmäßigen Stetigkeit: ist gleichzeitig \(a=\lim p_n'\), so ist \(\lim\overline{p_np_n'}=0\), also \(\lim\overline{q_nq_n'}=0\), also \(\lim q_n'=\lim q_n\). Sollte \(a=p\) selbst der Menge \(P\) angehören, so ist \(\lim q_n=q=f(p)\), die neue Definition von \(f(a)\) stimmt also mit der alten überein. Damit ist also eine in \(A\) eindeutige Funktion \(f(a)\) definiert, von der \(f(p)\) eine Teilfunktion ist. Es bleibt die Stetigkeit von \(f(a)\) zu zeigen, d. h. daß für \(\lim a_m=a\) auch \(\lim b_m=b\) ist. Sei \(a_m=\lim_n p_{mn}\), \(b_m=\lim_n q_{mn}\). Man kann dann, für jedes \(m\), einen (von \(m\) abhängigen) Index \(n\) so angeben, daß der Punkt \(p_{mn}=p_m\) \NFolio{369}und sein Bild \(q_{mn}=q_m\) gleichzeitig den Bedingungen \(\overline{a_mp_m}<\frac{1}{m}\), \(\overline{b_mq_m}<\frac{1}{m}\) genügen. Dann ist \(\lim\overline{a_mp_m}=\lim\overline{b_mq_m}=0\), also
\[a=\lim a_m=\lim p_m,\]
demzufolge \(b=\lim q_m=\lim b_m\).

\UnitStart{K9-2}{2}{§ 2. Kurven. Dimensionenzahl}{0}
\SecTitle{§ 2. Kurven. Dimensionenzahl.}
Wir setzen \(A\), \(B\) als Punktmengen in euklidischen Räumen \(E_x\), \(E_y\) voraus. Betrachten wir zunächst das stetige Bild einer \emph{Strecke} \(A\), die als das reelle Zahlenintervall \(0\leqq x\leqq 1\) angenommen werden kann; \(y=f(x)\) sei die stetige Funktion, die bei Spaltung in Koordinaten \(n\) reelle in \(A\) stetige Funktionen
\[y_1=f_1(x),\ldots,y_n=f_n(x)\tag{1}\]
repräsentiert. Das Streckenbild \(B\) ist nach den Sätzen von \Go{de-K9-1}{§ 1} eine beschränkte, abgeschlossene, zusammenhängende Menge, die also, falls sie nicht aus einem einzigen Punkt besteht, perfekt ist.

Man pflegt eine solche Menge als \emph{stetige Kurve} zu bezeichnen.\Fn{Wir geben keine Definition des Begriffs Kurve; die Mengen, die herkömmlicherweise diesen Namen führen, sind von so heterogener Beschaffenheit, daß sie unter keinen vernünftigen Sammelbegriff fallen. Es wäre rationell, ebene Punktmengen jedenfalls nur dann Kurven zu nennen, wenn sie keine inneren Punkte haben; das stetige Bild einer Strecke ist dann im allgemeinen keine Kurve.} Aber dieser Begriff umfaßt eine Fülle der Gestalten, die sich von dem elementargeometrischen Bilde einer „Kurve“ himmelweit entfernen. \emph{Eine stetige Kurve kann Flächenstücke enthalten}: das ist eine der merkwürdigsten Tatsachen der Mengenlehre, deren Entdeckung wir G. \Name{Peano} verdanken. Wir zeigen (der von D. \Name{Hilbert} gegebenen geometrischen Darstellung folgend), daß das eindeutige stetige Bild einer Strecke z. B. ein ganzes Quadrat sein kann.

Es sei \(B\) ein Quadrat von der Seitenlänge 1 (hier und im folgenden ist unter einem Quadrat die abgeschlossene Fläche, Inneres und Rand, unter einer Strecke eine abgeschlossene Strecke zu verstehen). Durch Halbierung der Seiten erhalten wir vier Teilquadrate, die wir so numerieren, daß in der Anordnung \(B_1\ B_2\ B_3\ B_4\) nebeneinanderstehende Quadrate \emph{benachbart} sind, d. h. eine Seite gemein haben. Jedes \(B_i\) wird wieder durch Seitenhalbierung in vier Quadrate \(B_{ik}\) geteilt so, daß bei der lexikographischen Anordnung
\[B_{11}\ B_{12}\ B_{13}\ B_{14}\quad B_{21}\ B_{22}\ B_{23}\ B_{24}\quad B_{31}\ B_{32}\ B_{33}\ B_{34}\quad B_{41}\ B_{42}\ B_{43}\ B_{44}\]
nebeneinanderstehende Quadrate benachbart sind; jedes \(B_{ik}\) wieder \NFolio{370}in vier Quadrate \(B_{ikl}\) derart, daß bei der lexikographischen Anordnung der 64 \(B_{ikl}\) nebeneinanderstehende Quadrate benachbart sind usw.

Die Figuren zeigen in der oberen Reihe die Numerierung bei den ersten beiden Teilungen durch hineingesetzte Ziffern, in der unteren Reihe bei den ersten drei Teilungen durch einen die Quadratmittelpunkte verbindenden Streckenzug an.

\Figs{\HF{41}\HF{42}\unskip\par\leavevmode \HF{43}\HF{44}\HF{45}}
Daß bei unbegrenzter Fortsetzung des Verfahrens die vorgeschriebene Numerierung immer möglich ist, bedarf kaum eines Nachweises. Wenn von den vier Teilquadraten eines Quadrats \(Q\) das erste \(Q_1\) vorgeschrieben ist, so sind noch zwei Numerierungen möglich, bei denen \(Q_4\) entweder in derselben Horizontal- oder Vertikalreihe wie \(Q_1\) liegt; soll damit Anschluß an ein gegebenes Nachbarquadrat \(R\) erreicht werden, so ist von diesen beiden Numerierungen nur eine zulässig und damit auch \(R_1\) bestimmt. (In den Figuren liegt \(R\) rechts neben \(Q\); andernfalls denke man sie sich entsprechend gedreht.) Wir haben also für \(B_1\), \(B_{11}\), \(B_{111}\), \(\ldots\) jedesmal die Wahl unter vier und dann noch für \(B_{44}\), \(B_{444}\), \(\ldots\) die Wahl unter zwei möglichen Fällen; die ersten Quadrate können links unten, die letzten rechts unten gewählt werden.

\Figs{\HF{46}}
\NFolio{371}Die Strecke \(A\) teilen wir in vier gleiche Teilstrecken \(A_1\ A_2\ A_3\ A_4\), die wir einfach von links nach rechts aufeinander folgen lassen, ebenso jedes \(A_i\) von links nach rechts in \(A_{i1}\ A_{i2}\ A_{i3}\ A_{i4}\) usw.

Ist jetzt \(x\) ein Punkt von \(A\), und zwar zuerst ein solcher, der nicht zu den Teilpunkten gehört (\(x\) also keine dyadisch rationale Zahl zwischen 0 und 1), so gehört \(x\) einer bestimmten Strecke \(A_i\), dann einer bestimmten \(A_{ik}\), dann einer bestimmten \(A_{ikl}\) an usw.; \(x\) bestimmt also eine gewisse Zahlenfolge \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\) aus den Ziffern 1, 2, 3, 4 derart, daß
\[\{x\}=\gD(A_i,A_{ik},A_{ikl},\ldots);\]
denn diese Strecken haben, weil ihre Längen nach 0 konvergieren, nur den einen Punkt \(x\) gemein. Die entsprechenden Quadrate \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) bilden eine absteigende Folge beschränkter abgeschlossener Mengen, haben also nach dem \Name{Cantor}schen Satze (\Go{de-f-230}{S. 230}, vgl. auch \Go{de-f-318}{S. 318}) einen und, weil ihre Seiten nach 0 konvergieren, nur einen Punkt \(y\) gemein,
\[\{y\}=\gD(B_i,B_{ik},B_{ikl},\ldots).\]
Diesen Punkt definieren wir als Bild von \(x\), \(y=f(x)\).

Ist \(x\) ein Teilpunkt (also dyadisch rational, excl. 0 und 1, für welche die vorige Betrachtung gilt), so gehört er von einer gewissen Teilung an zu zwei benachbarten Strecken, z. B. der Punkt \(\frac{3}{16}\) zu
\[A_1,\quad A_{13}\ A_{14},\quad A_{134}\ A_{141},\quad A_{1344}\ A_{1411},\quad A_{13444}\ A_{14111},\ldots.\]
Er liefert dann zwei solche Zahlenfolgen \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\), von denen die eine mit lauter Vieren, die andere mit lauter Einsen endigt. Trotzdem gibt die obige Bestimmung auch hier nur einen Punkt \(y\), denn die zugehörigen Paare von Quadraten sind benachbart, bilden also Rechtecke, die wieder in absteigender Folge auftreten und wegen ihrer nach 0 konvergierenden Seiten einen einzigen Durchschnittspunkt haben. Die Funktion \(y=f(x)\) ist also eindeutig.

Dabei durchläuft \(y\) das ganze Quadrat, denn umgekehrt bestimmt jeder Punkt \(y\) mindestens ein ihn enthaltendes \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) und danach ein \(x=\varphi(y)\). Indessen ist diese inverse Funktion mehrdeutig, da benachbarten Quadraten nicht immer benachbarte Strecken entsprechen. Eine nähere, ganz einfache Betrachtung zeigt, daß \(\varphi(y)\) einen, zwei oder vier Werte haben kann.

Die Funktion \(y=f(x)\) ist \emph{stetig}: wir zeigen, daß mit \(\overline{xx'}\) auch \(\overline{yy'}\) nach Null konvergiert. Nehmen wir bereits \(\overline{xx'}<\frac{1}{4}\) an und wählen die natürliche Zahl \(n\) so, daß \(\frac{1}{4^n}>\overline{xx'}\geqq\frac{1}{4^{n+1}}\). Bei der \(n^{\text{ten}}\) Teilung haben die Teilstrecken die Länge \(\frac{1}{4^n}\), die Strecke \((x,x')\) kann also höchstens mit zwei solchen (benachbarten) Teilstrecken \NFolio{372}Punkte gemein haben, und ihr Bild höchstens mit zwei benachbarten Teilquadraten von der Seitenlänge \(\frac{1}{2^n}\). Folglich ist \(\overline{yy'}\) höchstens gleich der Diagonale in einem aus zwei solchen Quadraten gebildeten Rechteck, \(\overline{yy'}\leqq\frac{\sqrt{5}}{2^n}\), also
\[\overline{yy'}^2\leqq\frac{5}{4^n}=\frac{20}{4^{n+1}}\leqq 20\cdot\overline{xx'}.\]

Damit ist gezeigt, daß das Quadrat stetiges Bild der Strecke sein kann; deuten wir \(x\) als Zeit, so kann ein Punkt bei stetiger Bewegung eine Bahn beschreiben, die eine ganze Fläche ausfüllt.\Fn{Projiziert man das Quadrat auf eine seiner Seiten, so erhält man eine Bewegung, bei der eine Strecke beschrieben, aber jeder ihrer Punkte \(\aleph\)-mal durchlaufen wird (\(\aleph\) die Mächtigkeit des Kontinuums).}

Man kann diese Betrachtung dadurch modifizieren, daß man die Quadratseiten statt in 2, in 3 oder mehr Teile teilt (Teilung in eine ungerade Anzahl führt sogar zu einer relativ einfachen arithmetischen Darstellung der Funktion \(f(x)\), auf die wir nicht eingehen wollen); auch ist evident, daß man an Stelle des Quadrats den drei- oder mehrdimensionalen \emph{Würfel} setzen kann.

Ganz anders liegen die Verhältnisse, wenn wir \(B\) als \emph{umkehrbar eindeutiges}, stetiges Bild der Strecke \(A\) voraussetzen.\Fn{Bei den Funktionen (1) ist dann zu verlangen, daß die sämtlichen Gleichungen \(f_1(x')=f_1(x),\ldots,f_n(x')=f_n(x)\) nur für \(x'=x\) zusammen bestehen.} Nach \Go{de-K9-1}{§ 1}, VIII ist dann auch \(A\) stetiges Bild von \(B\); jeder zusammenhängenden Teilmenge der einen Menge entspricht eine zusammenhängende Teilmenge der andern. Da \(A\) durch Weglassung eines Punktes (mit Ausnahme eines der beiden Endpunkte) unzusammenhängend wird, so gilt dasselbe von \(B\); diese Menge hat also, als Menge in einem mindestens zweidimensionalen Raume betrachtet, keine inneren Punkte (\Go{de-f-333}{S. 333}). Sie wird als \emph{ungeschlossene Jordansche Kurve} oder auch als \emph{Jordanscher Kurvenbogen} bezeichnet; zwei solche Kurvenbögen sind eindeutige stetige Bilder von einander.

Das eineindeutige stetige Bild \(B\) eines Polygons oder \emph{Kreises}\Fn{Die Gleichungen der vorigen Anmerkung dürfen dann nur für \(x'=x\) und außerdem für die Intervallendpunkte \(x=0\), \(x'=1\) zusammen bestehen. Man kann dann in ersichtlicher Weise die Funktionen \(f_1(x),\ldots,f_n(x)\) als \emph{periodische} Funktionen (mit der Periode 1) für alle reellen \(x\) fortsetzen; sie müssen überall stetig und für \(0\leqq x<1\) eindeutig umkehrbar sein.} \(A\) heißt eine \emph{geschlossene Jordansche Kurve}; auch hier ist \(A\) stetiges Bild von \(B\), und \(B\) ist beschränkt. \(B\) kann keine lineare Menge sein, da sie sonst schon durch Tilgung \emph{eines} geeigneten (zwischen zwei andern liegenden) Punktes unzusammenhängend würde; \NFolio{373}sie gehört also einem \(E_n\) \((n\geqq 2)\) an. Da \(B\) durch Tilgung zweier Punkte unzusammenhängend wird, hat sie keine inneren Punkte. Jeder abgeschlossenen und jeder zusammenhängenden Teilmenge von \(A\) entspricht eine ebensolche von \(B\) und umgekehrt, und damit sind die Voraussetzungen verwirklicht, auf die wir im Falle der Ebene den Beweis des \Name{Jordan}schen Satzes (\Go{de-f-354}{S. 354}) gegründet haben. \emph{Für eine in der Ebene \(E\) liegende geschlossene Jordansche Kurve \(B\) zerfällt also \(E-B\) in zwei zusammenhängende Gebiete, deren gemeinsame Grenze \(B\) ist.}

Für einen \Name{Jordan}schen Kurvenbogen \(B\) ist \(E-B\) ein zusammenhängendes Gebiet mit der Grenze \(B\).

Wir heben ausdrücklich hervor, daß nicht jede geschlossene Kurve eine \Name{Jordan}sche ist. Der in der untenstehenden Figur veranschaulichte Streckenzug
\[S=(a_0,a_1,a_2,a_3,a_4,b_1,c_1,c_2,b_2,b_3,c_3,c_4,b_4,\ldots),\]
bestehend aus abzählbar unendlich vielen Strecken, deren Endpunkte die rechtwinkligen Koordinaten haben:
\[\begin{array}{lccccccc}\text{Punkt:}&a_0&a_1&a_2&a_3&a_4&b_n&c_n\\ \text{Abszisse:}&0&0&0&2&2&\frac{1}{n}&\frac{1}{n}\\ \text{Ordinate:}&0&1&2&2&0&0&1\end{array}\]
ist eine geschlossene Kurve; das Innengebiet ist die obere Hälfte vom Innern des Quadrats \(a_0\ a_2\ a_3\ a_4\) nebst den nach unten angefügten rechteckigen Zungen (wie \(c_2\ b_2\ b_3\ c_3\)), das Außengebiet das Äußere des Quadrats mit den nach oben reichenden Zungen (wie \(b_1\ c_1\ c_2\ b_2\)), und jeder Punkt von \(S\) ist Grenzpunkt von beiden Gebieten. Aber \(S\) ist keine \Name{Jordan}sche Kurve, da sie nach Tilgung der beiden Punkte \(a_0\), \(a_1\) oder, allgemeiner, beliebig vieler Punkte der Strecke \(T=(a_0,a_1)\) zusammenhängend bleibt. Denn \(S-T\), der Streckenzug \((a_1,a_2,\ldots)\) ohne den Punkt \(a_1\), ist noch zusammenhängend und hat die Punkte von \(T\) zu Häufungspunkten, also ist \((S-T)_\alpha=S\) und jede Menge zwischen \(S-T\) und \(S\) zusammenhängend.\Fn{Dies steht damit in Beziehung, daß die Punkte der Strecke \(T\), abgesehen von \(a_1\), von dem Innengebiet aus nicht erreichbar sind (\Go{de-f-347}{S. 347}). A. \Name{Schoenflies} hat, allerdings mit einem etwas spezieller erklärten Erreichbarkeitsbegriff, bewiesen, daß eine geschlossene Kurve dann und nur dann eine \Name{Jordan}sche ist, wenn alle ihre Punkte sowohl vom inneren wie vom äußeren Gebiet aus erreichbar sind.}

\Figs{\HF{47}}
\NFolio{374}Ändert man das Beispiel so ab, daß man \(c_n\) die Koordinaten \(\frac{1}{n}\), \(\frac{1}{n}\) gibt, so wird \(S\) eine \Name{Jordan}sche Kurve, die man (indem man \((b_1,\penalty300 c_1,\penalty300 c_2,\penalty300 b_2)\) durch \((b_1,b_2)\) usw. ersetzt) umkehrbar eindeutig und stetig auf das Quadrat \((a_0,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4,\penalty300 a_0)\) abbilden kann.

\Figs{\HF{48}\HF{49}}
\emph{Es gibt Jordansche Kurven und Kurvenbögen, die positives Flächenmaß haben.}\Fn{Daß eine \Name{Jordan}sche Kurve ein Innengebiet mit positivem Flächenmaß begrenzt, versteht sich von selbst; aber hier ist gemeint, daß die Kurve selbst, obwohl ohne innere Punkte, positives Flächenmaß haben kann.} Wir zeigen dies, indem wir durch die \Go{de-f-326}{S. 326} (\Go{de-fig-12}{Fig. 12}) konstruierte punkthafte Menge, der man ja positives Flächenmaß geben kann, einen Kurvenbogen legen. In das Quadrat \(B\) setzen wir vier, ein Kreuz freilassende Quadrate, die wir jetzt (in der Reihenfolge links unten, links oben, rechts unten, rechts oben) mit \(B_1\), \(B_3\), \(B_5\), \(B_7\) bezeichnen; verbinden wir noch den rechten oberen Eckpunkt eines Quadrats mit dem linken unteren des nächsten, so erhalten wir drei Strecken \(B_2\), \(B_4\), \(B_6\), die bis auf die Endpunkte in dem kreuzförmigen Gebiet verlaufen.\Fn{Unter den Strecken sind abgeschlossene Strecken, unter den Quadraten abgeschlossene Quadratflächen verstanden.} Um dies Verfahren fortzusetzen, verabreden wir, daß \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) die Ziffern \NFolio{375}1, 3, 5, 7 durchlaufen sollen, \(t\) die Ziffern 2, 4, 6, endlich \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\) alle Ziffern \(1,\penalty300 2,\penalty300 \ldots,\penalty300 7\). In jedes Quadrat \(B_p\) werden vier kleinere Quadrate \(B_{pq}\), mit freibleibendem Mittelkreuz, nebst den drei Verbindungsstrecken \(B_{pt}\) gesetzt, in jedes Quadrat \(B_{pq}\) vier Quadrate \(B_{pqr}\) mit den drei Verbindungsstrecken \(B_{pqt}\) usw. Außerdem teilen wir jede Strecke \(B_t\) in sieben gleiche Teilstrecken \(B_{tk}\), die wir, vom Schnittpunkt mit \(B_{t-1}\) nach dem Schnittpunkte mit \(B_{t+1}\) zählend, mit \(B_{t1},\penalty300 B_{t2},\penalty300 \ldots,\penalty300 B_{t7}\) bezeichnen, ebenso jede Strecke \(B_{pt}\) und \(B_{tk}\) in sieben Strecken \(B_{ptl}\) und \(B_{tkl}\) usw. Der Durchschnitt
\[Y=\gD(\gS B_i,\gS B_{ik},\gS B_{ikl},\ldots),\]
der die punkthafte perfekte Menge
\[\gD(\sum B_p,\sum B_{pq},\sum B_{pqr},\ldots)\]
umfaßt, ist dann ein \Name{Jordan}scher Kurvenbogen. Um ihn auf die Einheitsstrecke \(A\) abzubilden, teilen wir diese in sieben gleiche Teilstrecken \(A_i\) (von links nach rechts: \(A_1,\ldots,A_7\)), jede davon wieder in sieben Teilstrecken \(A_{ik}\) usw. Nun beachten wir: die Mengen \(B_i\) sind paarweise fremd, bis auf zwei lexikographisch benachbarte (\(B_i\) und \(B_{i+1}\)), die genau einen Punkt gemein haben, ebenso die Mengen \(B_{ik}\) bis auf zwei lexikographisch benachbarte (\(B_{ik}\) und \(B_{i(k+1)}\) oder \(B_{i7}\) und \(B_{(i+1)1}\)) usw. Bezeichnet man die Diagonalenlänge des Quadrats \(B\) mit \(\frac{\delta}{2}\), so sind die Breiten der Mengen \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) kleiner als \(\frac{\delta}{2},\penalty300 \frac{\delta}{2^2},\penalty300 \frac{\delta}{2^3},\penalty300 \ldots\). Lassen wir demnach dem Durchschnittspunkt \(x\) einer Folge \(A_i,\penalty300 A_{ik},\penalty300 A_{ikl},\penalty300 \ldots\) den Durchschnittspunkt \(y\) der Folge \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) als Bild entsprechen, so ist diese Beziehung umkehrbar eindeutig, auch für die Punkte, die zwei solchen, lexikographisch benachbarten Mengenfolgen angehören (z. B. gehört der linke untere Eckpunkt des Quadrats \(B_3\) den Mengenfolgen \(B_2,\penalty300 B_{27},\penalty300 B_{277},\penalty300 \ldots\) und \(B_3,\penalty300 B_{31},\penalty300 B_{311},\penalty300 \ldots\) an, entspricht also dem linken Endpunkt der Strecke \(A_3\)). Schließlich ist die Funktion \(y=f(x)\) stetig; denn ist \(\frac{1}{7^n}>\overline{xx'}\geqq\frac{1}{7^{n+1}}\), so gehören \(y,y'\) einer oder zwei benachbarten Mengen \(B_{ikl}\ldots\) mit \(n\) Ziffern an, ihre Entfernung ist höchstens gleich der Breitensumme zweier solcher Mengen, also \(\overline{yy'}<\frac{2\delta}{2^n}\) und
\[\overline{yy'}^3<\frac{8\delta^3}{8^n}<56\delta^3\overline{xx'}.\]

\Figs{\HF{50}\HF{51}}
Um die Bedeutung des \Name{Jordan}schen Satzes richtig zu beurteilen, bemerken wir: wenn \emph{zwei ganze Ebenen \(E_x\), \(E_y\) eindeutige stetige Bilder von einander} sind, so ist für diese Abbildung der \Name{Jordan}sche Satz und noch vieles darüber hinaus eine \NFolio{376}Selbstverständlichkeit. Jeder abgeschlossenen Menge der einen Ebene entspricht eine abgeschlossene der andern,\Fn{Daß einer abgeschlossenen Menge \(\subseteqq E_x\) eine abgeschlossene \(\subseteqq E_y\) entspricht, folgt aus der Stetigkeit der Funktion \(\varphi(y)\) nach \Go{de-K9-1}{§ 1}, III; aus der Stetigkeit von \(f(x)\) würde es nach \Go{de-K9-1}{§ 1}, V nur für beschränkte abgeschlossene Mengen folgen.} jedem Gebiet der einen ein Gebiet der andern; Zusammenhang und Komponentenzahl bleiben ungeändert. Das Bild eines \(k\)-fach zusammenhängenden Gebiets ist ein ebensolches, das Bild einer geschlossenen Kurve wieder eine geschlossene Kurve u. dgl. Dies alles gilt entsprechend auch für umkehrbar eindeutige, beiderseits stetige Abbildung beliebiger euklidischer Räume.

Viel schwieriger ist es, Sätze von folgendem Charakter zu beweisen: das umkehrbar eindeutige, stetige Bild einer Menge \(A\) von gewisser Beschaffenheit ist eine Menge \(B\) von gewisser Beschaffenheit; wobei also nur eine in \(A\) selbst (nicht in der ganzen Ebene \(E_x\)) stetige, eineindeutige Funktion \(f(x)\) vorausgesetzt wird und unter Umständen das Problem hinzutritt, auch die Stetigkeit der inversen Funktion \(\varphi(y)\) zu beweisen (vgl. den Satz \Go{de-K9-1}{§ 1}, VIII und in diesem Paragraphen den Satz II). Von diesem Charakter ist der \Name{Jordan}sche Satz, der nur eine auf dem Kreise stetige, umkehrbar eindeutige Funktion als gegeben annimmt, und von gleicher Art werden auch die obigen Sätze über Invarianz des Gebietes, des \(k\)-fach zusammenhängenden Gebiets,\Fn{Hierbei sind für unbeschränkte Gebiete besondere Vereinbarungen zu treffen.} der geschlossenen Kurve usw., wenn man eben nur diese Mengen selbst, nicht die ganze Ebene, einer eineindeutigen stetigen Abbildung unterwirft. Man pflegt die Betrachtung solcher Eigenschaften und Beziehungen von Punktmengen, die bei umkehrbar eindeutiger und (beiderseits) stetiger Abbildung invariant bleiben, als \emph{Analysis situs} zu bezeichnen; schreibt man Mengen, die eindeutige stetige Bilder von einander sind, denselben \emph{geometrischen Typus} zu, genau wie man ähnlich geordneten Mengen denselben Ordnungstypus zuschreibt, so ist Analysis situs die Theorie der geometrischen Typen, deren Aufzählung, Klassifikation usw. ihr obliegt. Aber diese Theorie befindet sich nach unserer Meinung noch durchaus nicht in dem erwünschten Zustande von Einfachheit und Vollständigkeit; wir können hier nicht sehr tief in sie eindringen und werden auch von den oben behaupteten Invarianzen nur einen Teil beweisen, wobei sich Gelegenheit zu Anwendungen des \Name{Jordan}schen Satzes ergeben wird.

Die wichtigste dieser Anwendungen ist der Beweis der \emph{Invarianz der Dimensionenzahl} gegenüber umkehrbar eindeutiger, beiderseits \NFolio{377}stetiger Abbildung. Wir erinnern zunächst daran, daß gerade Linie, Ebene, Raum, Strecke, Quadrat, Würfel usw. von gleicher Mächtigkeit \(\aleph\) (der des Kontinuums) sind, also umkehrbar eindeutig auf einander abgebildet werden können. In \Go{de-K3-5}{Kap. III, § 5} haben wir eine solche (im Prinzip von G. \Name{Cantor} herrührende) Abbildung des Quadrats \((0<x,y\leqq 1)\) auf die Strecke \((0<z\leqq 1)\) mit Hilfe der Formeln
\[\begin{aligned}z&=[c_1,c_2,c_3,c_4,\ldots]=\left(\frac{1}{2}\right)^{c_1}+\left(\frac{1}{2}\right)^{c_1+c_2}+\left(\frac{1}{2}\right)^{c_1+c_2+c_3}+\ldots,\\ x&=[c_1,c_3,c_5,\ldots],\quad y=[c_2,c_4,c_6,\ldots]\end{aligned}\]
angegeben. Aber diese Funktionen \(x=f(z)\), \(y=g(z)\), \(z=\varphi(x,y)\) sind keineswegs stetig. Z. B. für \(z_0=\frac{1}{2}=[2,\penalty300 1,\penalty300 1,\penalty300 1,\penalty300 \ldots]\) wird \(x_0=\frac{1}{2}\), \(y_0=1\). Für \(z>\frac{1}{2}\), \(z=[1,\penalty300 c_2,\penalty300 c_3,\penalty300 \ldots]\) wird \(x=[1,\penalty300 c_3,\penalty300 c_5,\penalty300 \ldots]\), \(y=[c_2,\penalty300 c_4,\penalty300 c_6,\penalty300 \ldots]\). Läßt man hier \(z\) abnehmend nach \(\frac{1}{2}\) konvergieren, so wächst \(c_2\) über alle Grenzen, während \(c_3,c_4,\ldots\) ganz beliebig variieren können; dabei konvergiert \(y\) nach 0, während \(x\) beliebig zwischen \(\frac{1}{2}\) (exkl.) und 1 (inkl.) oszillieren kann, beide Funktionen sind an der Stelle \(z=\frac{1}{2}\) unstetig. Ähnliches wiederholt sich in jedem noch so kleinen Intervall für \(z\) und gilt auch für die inverse Funktion \(z=\varphi(x,y)\).

Andererseits zeigt die \Name{Peano}sche Kurve, daß das Quadrat sogar eindeutiges, stetiges Bild der Strecke sein kann; hier war aber die inverse Funktion nicht eindeutig. Die \Name{Cantor}sche und die \Name{Peano}sche Abbildung zusammen legen die Vermutung nahe, daß der ins Schwanken geratene Dimensionsbegriff sich wieder herstellen werde, wenn man umkehrbar eindeutige, beiderseits stetige Abbildung verlangt. Wir formulieren diese Vermutung präziser in dem folgenden Satz von der \emph{Invarianz der Dimensionenzahl}:

I. \emph{Die Menge \(A\) gehöre einem \(m\)-dimensionalen euklidischen Raume an, die Menge \(B\) einem \(n\)-dimensionalen \((n>m)\) und habe innere Punkte. Wenn dann \(A\) und \(B\) umkehrbar eindeutig auf einander abgebildet sind, so ist jedenfalls \(A\) kein stetiges Bild von \(B\).}

Unsere Hilfsmittel setzen uns nur in den Stand, den Satz für die niedrigsten Fälle \(m=1\) und \(m=2\) zu beweisen.

Für \(m=1\) ist \(A\) eine lineare Menge oder eine Menge reeller Zahlen. Seien \(b\), \(b_1\), \(b_2\) drei innere Punkte von \(B\) und \(a\), \(a_1\), \(a_2\) ihre Bilder; der Größe nach sei \(a_1<a<a_2\). Die Menge \(B-\{b\}\) ist noch zusammenhängend, die Menge \(A-\{a\}\) aber nicht, also kann \(A\) nicht stetiges Bild von \(B\) sein.

Für \(m=2\) ist \(A\) eine ebene Menge. Betrachten wir einen inneren Punkt von \(B\) und eine in \(B\) enthaltene Umgebung desselben; indem wir uns auf die Betrachtung dieser beschränken, können wir \(B\) selber als Inneres einer drei- oder mehrdimensionalen Kugel \NFolio{378}annehmen. Indem wir \(B\) etwa mit einer Schar paralleler Ebenen schneiden, können wir \emph{unabzählbar} viele in \(B\) liegende, einander nicht treffende Kreislinien \(Q,\penalty300 Q_1,\penalty300 Q_2,\penalty300 \ldots\) angeben. Ihre Bilder \(P,\penalty300 P_1,\penalty300 P_2,\penalty300 \ldots\) würden, wenn \(A\) stetiges Bild von \(B\) wäre, unabzählbar viele paarweise fremde \Name{Jordan}sche Kurven einer Ebene sein. Es ist unmöglich, daß keine von ihnen die übrigen trenne (\Go{de-f-346}{S. 346}); möge also etwa \(P_1\) im Innern und \(P_2\) im Äußern von \(P\) liegen. Die Menge \(B-Q\) ist offenbar noch zusammenhängend, die Menge \(A-P\) aber nicht, denn sie zerfällt in zwei nichtverschwindende Relativgebiete \(A_1\) (Menge ihrer Punkte im Innern von \(P\)) und \(A_2\) (Menge ihrer Punkte im Äußern von \(P\)). Also kann \(A\) nicht stetiges Bild von \(B\) sein.

Die Übertragung dieses Beweises auf \(m>2\) würde von der Übertragung des \Name{Jordan}schen Satzes auf den \(m\)-dimensionalen Raum abhängen. Wir verweisen den Leser in dieser Hinsicht auf die Arbeiten von L. E. J. \Name{Brouwer}.

Daß, unter den Voraussetzungen von I, \(B\) sehr wohl stetiges Bild von \(A\) sein kann, zeigt eine leichte Modifikation der \Name{Peano}schen Abbildung. Behält man dort von den Urbildern \(a=\varphi(b)\) eines Quadratpunktes \(b\) nur ein einziges bei, so wird das Quadrat \(B\) stetiges und umkehrbar eindeutiges Bild einer gewissen linearen Punktmenge \(A'\).

Ist, unter den Voraussetzungen von I, \(A\) abgeschlossen und beschränkt, so kann auch \(B\) kein stetiges Bild von \(A\) sein, da nach \Go{de-K9-1}{§ 1}, VIII sonst auch \(A\) stetiges Bild von \(B\) wäre. Bei eineindeutiger Abbildung der Strecke auf das Quadrat (beide abgeschlossen gedacht) ist also keine Menge stetiges Bild der andern.

Um in der Theorie der Abbildung ebener Punktmengen noch einen Schritt weiterzugehen, betrachten wir eine abgeschlossene \emph{Kreisfläche} mit dem Mittelpunkt \(a\) und dem Radius \(\tau\), die umkehrbar eindeutig und stetig auf eine ebene Punktmenge abgebildet wird. \(P_\varrho\) sei die \emph{Kreislinie} mit dem Mittelpunkt \(a\) und dem Radius \(\varrho\leqq\tau\); ihr Bild ist eine \Name{Jordan}sche Kurve \(Q_\varrho=F(P_\varrho)\), die wegen der Stetigkeit für hinlänglich kleines \(\varrho\) in beliebiger Nähe des Bildpunktes \(b=f(a)\) verläuft: wir schließen daraus, daß \(Q_\tau\) für hinlänglich kleines \(\varrho<\delta\) außerhalb (im Außengebiet) von \(Q_\varrho\) liegt.\Fn{Man ziehe um \(b\) als Mittelpunkt einen kleinen Kreis, außerhalb dessen \(Q_\tau\) liegt; \(Q_\varrho\) liegt aber schließlich innerhalb dieses Kreises.} Andererseits dürfen, für \(\varrho<\sigma<\tau\), \(Q_\sigma\) und \(Q_\tau\) durch \(Q_\varrho\) nicht getrennt werden; denn \(P_\sigma\) und \(P_\tau\) lassen sich durch eine zusammenhängende Menge (etwa das Stück eines Radius) verbinden, die \(P_\varrho\) nicht trifft, und dasselbe gilt für ihre Bilder. \(Q_\sigma\) und \(Q_\tau\) liegen also auf derselben Seite von \(Q_\varrho\), beide außerhalb oder beide innerhalb; \NFolio{379}für \(\varrho<\sigma<\delta\) liegt also auch \(Q_\sigma\) außerhalb \(Q_\varrho\). Aus demselben Grunde liegen \(b\) und \(Q_\varrho\) auf derselben Seite von \(Q_\sigma\). Läge nun \(b\) außerhalb aller jener \Name{Jordan}schen Kurven, so würde auch \(Q_\varrho\) außerhalb \(Q_\sigma\) liegen, und wir hätten unabzählbar viele \Name{Jordan}sche Kurven, deren jede außerhalb der übrigen liegt; da dies nicht sein darf (\Go{de-f-346}{S. 346}), \emph{so muß es mindestens ein \(Q_\varrho\) geben, innerhalb dessen \(b\) liegt.} Wenn wir bei dieser Überlegung \(\tau\) durch einen kleineren Wert ersetzen, so sieht man, daß es solche \(Q_\varrho\) mit beliebig kleinem \(\varrho\) gibt.

Nach dieser Vorbetrachtung zeigen wir, daß die \emph{inneren} Punkte einer solchen Kreisfläche auf \emph{innere} Punkte der Bildmenge abgebildet werden. Mit etwas geänderter Bezeichnung sei \(A=P+M\) eine Kreisfläche, \(P\) die sie begrenzende Kreislinie, \(M\) das Innere; durch eine in \(A\) stetige, umkehrbar eindeutige Funktion \(f(x)\) erhalte man daraus die ebenen Punktmengen
\[B=F(A),\quad Q=F(P),\quad N=F(M);\quad B=Q+N.\]

\(B\) ist beschränkt und abgeschlossen, ihr Rand \(B_r\) die Grenze des Gebietes \(E-B=G+G'+\ldots\), dessen Komponenten wir hiermit ersichtlich machen; werden deren Grenzen mit \(H,H',\ldots\) bezeichnet und \(S=\gS(H,H',\ldots)\) gesetzt, so ist (\Go{de-f-332}{S. 332}) \(B_r=S_\alpha\). Wir zeigen zunächst, daß \(N\) und \(H\) keinen Punkt gemein haben. Wäre \(b=f(a)\) ein solcher Punkt, also \(a\) ein Punkt von \(M\), so betrachte man eine in \(M\) enthaltene abgeschlossene Kreisfläche mit dem Mittelpunkt \(a\) und die in ihr verlaufenden konzentrischen Kreise \(P_\varrho\); unter deren Bildern gibt es, nach der zuvor angestellten Überlegung, eine beliebig nahe an \(b\) verlaufende, der Menge \(N\) angehörige \Name{Jordan}sche Kurve \(Q_\varrho\), die \(b\) im Innern enthält. Da \(b\) Häufungspunkt des zusammenhängenden Gebietes \(G\) ist und man \(\varrho\) so klein wählen kann, daß \(G\) nicht mehr innerhalb \(Q_\varrho\) liegt, während doch gewiß Punkte von \(G\) innerhalb \(Q_\varrho\) liegen, so müßte \(G\) die Kurve \(Q_\varrho\) treffen, was wegen \(Q_\varrho\subseteqq N\subseteqq B\) ein Widerspruch ist. Also haben \(H\) und \(N\) keinen Punkt gemein, und da \(H\) dem Rande von \(B=Q+N\) angehört, ist \(H\subseteqq Q\). Dasselbe gilt für \(H',H'',\ldots\), also folgt \(S\subseteqq Q\), \(S_\alpha\subseteqq Q\) (\(Q\) ist abgeschlossen), \(B_r\subseteqq Q\) und \(B_i\supseteqq N\), die Punkte von \(N\) oder die Bildpunkte des Kreisinnern sind innere Punkte des Bildes \(B\).

\Figs{\HF{52}}
Hieraus folgt unmittelbar:

II. (Satz von E. \Name{Jürgens}.) \emph{Ist die ebene Punktmenge \(B\) umkehrbar eindeutiges, stetiges Bild des ebenen Gebietes \(A\), so ist auch \(B\) ein Gebiet und \(A\) stetiges Bild von \(B\).}

\NFolio{380}Denn umgibt man einen beliebigen Punkt \(a\) von \(A\) mit einer abgeschlossenen Kreisfläche \(A'\subseteqq A\), so wird sein Bildpunkt \(b\) innerer Punkt von \(B'\), also auch von \(B\). Da nun auch jedem Relativgebiet von \(A\) (nämlich jedem Gebiet \(\subseteqq A\)) wieder ein Relativgebiet von \(B\) entspricht, so ist nach \Go{de-K9-1}{§ 1}, III auch \(A\) stetiges Bild von \(B\).

Im Anschluß daran läßt sich leicht die Invarianz gewisser anderer Figuren feststellen, z. B.: \emph{eine Jordansche Kurve und ihr Inneres geht bei umkehrbar eindeutiger, stetiger Abbildung} (auf eine ebene Punktmenge) \emph{wieder in eine Jordansche Kurve und ihr Inneres über.} Denn ist \(P+M\) eine \Name{Jordan}sche Kurve und ihr Inneres, \(Q+N\) eineindeutiges, stetiges Bild dieser Menge, so ist \(Q\) eine \Name{Jordan}sche Kurve, \(N\) ein zusammenhängendes Gebiet; ferner seien \(N_1\), \(N_2\) das Innen- und Außengebiet von \(Q\), in irgendwelcher Reihenfolge. \(N\) muß ganz dem einen oder andern dieser Gebiete angehören, etwa \(N\subseteqq N_1\); da nun \(Q+N\) abgeschlossen ist (\Go{de-K9-1}{§ 1}, V), so ist \(\gD(N_1,Q+N)=N\) in \(N_1\) abgeschlossen, \(N_1-N\) Relativgebiet von \(N_1\) oder absolutes Gebiet, und die Zerlegung \(N_1=N+(N_1-N)\) in zwei Gebiete zeigt wegen des Zusammenhangs von \(N_1\), daß der zweite Summand verschwinden muß. Also ist \(N=N_1\), \(N\) ist eins der von \(Q\) übriggelassenen Gebiete, und zwar das Innengebiet, da \(Q+N\) beschränkt ist. --- Für eine \Name{Jordan}sche Kurve und ihr Äußeres gilt der Satz nicht, weil die Bildmenge \(Q+N\) dann nicht abgeschlossen zu sein braucht; z. B. läßt sich ja durch Inversion ein Kreis und sein Äußeres eineindeutig stetig auf denselben Kreis und sein Inneres ohne den Mittelpunkt abbilden.

Ganz ähnlich zeigt man, daß zwei \Name{Jordan}sche Kurven, von denen eine im Innern der andern liegt, und das von ihnen begrenzte ringförmige Zwischengebiet bei eineindeutiger stetiger Abbildung wieder in eine solche Figur übergehen. Denn wenn \(P_1+P_2+M\) in \(Q_1+Q_2+N\) übergeht, so ist wieder \(N\) ein zusammenhängendes Gebiet, während die beiden \Name{Jordan}schen Kurven \(Q_1\), \(Q_2\) drei zusammenhängende Gebiete \(N_1\), \(N_2\), \(N_3\) übrig lassen (\Go{de-f-338}{S. 338}, 346); wie zuvor ist \(N\) mit einem von diesen identisch. Und zwar muß \(N\) das Zwischengebiet sein, da beide \Name{Jordan}sche Kurven \(Q_1\), \(Q_2\) seine Grenze bilden, und weil \(N\) beschränkt ist, muß eine dieser Kurven im Innern der andern liegen.

III. \emph{Das ebene, beschränkte, umkehrbar eindeutige, stetige Bild eines ebenen, beschränkten, \(k\)-fach zusammenhängenden Gebietes ist wieder ein \(k\)-fach zusammenhängendes Gebiet.}

Die fraglichen Gebiete\Fn{Wir können sie derselben Ebene \(E\) angehörig annehmen.} seien \(A\), \(B\); wir haben zu zeigen, daß \NFolio{381}ihre (beschränkten) Grenzen \(C\), \(D\) gleichviele Komponenten haben. Zunächst ergibt sich nun zwischen den Punkten \(c\), \(d\) dieser Grenzen eine, im allgemeinen beiderseits mehrdeutige Beziehung folgendermaßen. Bestimmen wir zu einem Grenzpunkt \(c\) eine nach ihm konvergente, dem Gebiet \(A\) angehörige Menge \(X=\{a_1,a_2,\ldots\}\). Die Bildmenge \(Y=\{b_1,b_2,\ldots\}\), dem beschränkten Gebiete \(B\) angehörig, hat mindestens einen Häufungspunkt, der zu \(B_\alpha\) gehört; er kann aber kein Punkt \(b\) des Gebietes \(B\) selbst sein, da diesem ein Punkt \(a\) von \(A\) entsprechen würde, der (weil auch \(A\) nach II stetiges Bild von \(B\) ist) Häufungspunkt von \(X\) sein müßte. Also ist der genannte Häufungspunkt ein Punkt \(d\) der Grenze \(D\), und für eine geeignete Teilfolge ist \(c=\lim a_p\), \(d=\lim b_p\). Mit andern Worten: jedem Punkt \(c\) entspricht mindestens ein Punkt \(d=f(c)\) derart, daß gleichzeitig eine Menge \(X\subseteqq A\) nach \(c\) und ihre Bildmenge \(Y\subseteqq B\) nach \(d\) konvergiert, und umgekehrt entspricht einem Punkt \(d\) in gleicher Weise mindestens ein Punkt \(c=\varphi(d)\); aber beide Funktionen sind im allgemeinen mehrdeutig.\Fn{Bildet man das Innere eines Kreises vom Radius 1 auf das eines andern durch die Gleichungen in Polarkoordinaten \[r'=r,\quad\varphi'=\varphi+\frac{r}{1-r}\] ab, so entsprechen jedem Punkte der einen Kreisperipherie alle Punkte der andern.} Nun ist aber das Charakteristische, daß die \emph{Komponenten} beider Grenzen einander eineindeutig zugeordnet werden, auf Grund folgender zunächst zu beweisender Tatsache: \emph{wenn \(c_1\), \(c_2\) zwei verschiedenen Komponenten von \(C\) angehören, so gehören irgend zwei entsprechende Punkte \(d_1\), \(d_2\) verschiedenen Komponenten von \(D\) an.} In der Tat gibt es nach dem Satze VII in \Go{de-K8-11}{Kap. VIII, § 11} ein in \(A\) verlaufendes Polygon \(P\), das \(c_1\) und \(c_2\) trennt; es seien \(M_1\), \(M_2\) die Komponenten von \(E-P=M_1+M_2\), und \(c_1\) liege in \(M_1\), \(c_2\) in \(M_2\). Bei der Zerlegung
\[A-P=A_1+A_2=\gD(A,M_1)+\gD(A,M_2)\]
sind die beiden Gebiete \(A_1\), \(A_2\) zusammenhängend (\Go{de-f-338}{S. 338}), und dies würde nach \Go{de-f-346}{S. 346} auch richtig bleiben, wenn man das Polygon durch eine geschlossene Kurve, z. B. eine \Name{Jordan}sche ersetzt. Das Bild von \(P\) ist eine \Name{Jordan}sche Kurve \(Q\) in \(B\), und diese bewirkt also die analoge Zerlegung
\[B-Q=B_1+B_2=\gD(B,N_1)+\gD(B,N_2),\]
wo \(N_1\), \(N_2\) die Komponenten von \(E-Q=N_1+N_2\) sind; überdies folgt, daß die Zerlegungen \(B_1+B_2=F(A_1)+F(A_2)\) in zwei zusammenhängende Gebiete identisch sein müssen, und bei passender Numerierung \NFolio{382}sind also \(B_1\), \(B_2\) die Bilder von \(A_1\), \(A_2\). Endlich seien nun \(X_1\), \(X_2\), \(Y_1\), \(Y_2\) Mengen, die nach \(c_1\), \(c_2\), \(d_1\), \(d_2\) konvergieren. \(X_1\) liegt, bis auf endlich viele Punkte, auf derselben Seite von \(P\) wie \(c_1\), also in \(M_1\) und in \(A_1\); bei eventueller Weglassung von endlich vielen Punkten können wir also \(X_1\subseteqq A_1\), \(X_2\subseteqq A_2\) annehmen. Dann liegen die Bildmengen \(Y_1\), \(Y_2\) in \(B_1\), \(B_2\), also in \(N_1\), \(N_2\). Der Limes \(d_1\) von \(Y_1\) liegt in \(N_{1\alpha}=N_1+Q\), also in \(N_1\), da \(Q\) und \(D\) einander nicht treffen; ebenso liegt \(d_2\) in \(N_2\), und hiermit ist
\[D=\gD(D,N_1)+\gD(D,N_2)=D_1+D_2\]
in zwei Relativgebiete oder zwei abgeschlossene Mengen zerlegt, deren eine \(d_1\), die andere \(d_2\) enthält. Demnach gehören \(d_1\) und \(d_2\) verschiedenen Komponenten von \(D\) an.

Wenn also \(c_1\), \(c_2\) verschiedenen Komponenten von \(C\) angehören, so \(d_1\), \(d_2\) verschiedenen Komponenten von \(D\), und umgekehrt (da auch \(A\) stetiges Bild von \(B\) ist). Damit sind also die Komponenten beider Grenzen in eineindeutige Beziehung gebracht und der Satz III bewiesen, in dem \(k\) endlich oder \(\aleph_0\) oder \(\aleph\) sein kann. Auf die Modifikationen (Adjunktion eines Punktes \(\infty\)), die notwendig sind, um den Satz auch für unbeschränkte Gebiete aufrechtzuerhalten, gehen wir nicht ein.

\UnitStart{K9-3}{2}{§ 3. Unstetige Funktionen}{0}
\SecTitle{§ 3. Unstetige Funktionen.}
Je nachdem die in \(A\) definierte Funktion \(f(x)\) im Punkte \(a\) stetig ist oder nicht, wird \(a\) ein Stetigkeitspunkt oder Unstetigkeitspunkt genannt; die Menge der Stetigkeitspunkte heiße \(C\), die der Unstetigkeitspunkte \(D\), also \(A=C+D\). Bisher behandelten wir den Fall, daß \(f(x)\) in \(A\) überall stetig ist \((C=A,D=0)\); das andere Extrem wäre, daß \(f(x)\) überall unstetig ist \((C=0,D=A)\), z. B. die \Name{Dirichlet}sche Funktion einer reellen Variablen, die an den rationalen Stellen \(=1\) und an den irrationalen \(=0\) ist (\Go{de-f-267}{S. 267}). Dazwischen liegen die Fälle, wo sowohl Stetigkeits- als Unstetigkeitspunkte auftreten. Wenn die Menge der Stetigkeitspunkte in \(A\) dicht ist, so heißt die Funktion in \(A\) (höchstens) \emph{punktweise unstetig}; dazu ist auch der Fall einer in \(A\) stetigen Funktion zu rechnen.

Wenn \(f(x)\) in \(a\) stetig ist, so gibt es für jede Umgebung \(V_b\) des Bildpunktes \(b=f(a)\) eine Umgebung \(U_a\), deren Bild in \(V_b\) liegt, oder, wenn wir metrische Räume voraussetzen (wenigstens soll die Bildmenge \(B\) metrisch sein), so gibt es zu jedem positiven \(\varepsilon\) ein \(U_a\), für dessen sämtliche\Fn{Wir sehen wieder \(A\), \(B\) als die zugrunde liegenden Räume an.} Punkte \(x\) die Entfernung \(\overline{by}<\varepsilon\) ist. Für \NFolio{383}irgend zwei zu \(U_a\) gehörige Punkte \(x\), \(x'\) ist dann die Entfernung der Bilder \(\overline{yy'}<2\varepsilon\), und wir können daher die Stetigkeit in \(a\) auch so formulieren, daß zu jedem \(\varepsilon\) ein \(U_a\) existiert, dessen sämtliche Punktpaare Bilder mit einer Entfernung \(<\varepsilon\) haben. Bezeichnen wir die Menge derjenigen Punkte \(a\) von \(A\), die für ein bestimmtes \(\varepsilon\) eine solche Umgebung \(U_a\) haben, mit \(A(\varepsilon)\), so ist die Menge \(C\) der Stetigkeitspunkte der Durchschnitt aller \(A(\varepsilon)\), wenn \(\varepsilon\) alle positiven Zahlen durchläuft; da aber offenbar \(A(\varepsilon)\subseteqq A(\varepsilon')\) für \(\varepsilon<\varepsilon'\), so genügt es, \(\varepsilon\) eine abnehmende, nach Null konvergente Folge durchlaufen zu lassen, z. B.
\[C=\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right).\]

Nun ist unmittelbar ersichtlich, daß jedes \(A(\varepsilon)\) ein Gebiet (Relativgebiet in \(A\)) ist; denn ist \(a\) ein Punkt von \(A(\varepsilon)\) und \(U_a\) seine wie oben bestimmte Umgebung, so ist für einen Punkt \(x\) von \(U_a\) eine Umgebung \(U_x\subseteqq U_a\) angebbar, deren Punktpaare ebenfalls Bilder mit einer Entfernung \(<\varepsilon\) haben, d. h. \(x\) ist selber Punkt von \(A(\varepsilon)\) oder \(a\) ein innerer Punkt von \(A(\varepsilon)\). Die vorangehende Formel für \(C\), und die für das Komplement \(D=A-C\), ergeben also den Satz:

\emph{Die Menge der Stetigkeitspunkte einer in \(A\) definierten Funktion ist (in bezug auf den Raum \(A\)) Durchschnitt einer Folge von Gebieten, die Menge der Unstetigkeitspunkte Summe einer Folge abgeschlossener Mengen.}

Also \(C\) ist ein \(G_\delta\), \(D\) ein \(F_\sigma\) in unserer gewohnten Bezeichnung; will man sich, statt auf \(A\), auf einen Raum \(E_x\supseteqq A\) beziehen, so ist \(C\) eine Menge der Form \(\gD(A,G_\delta)\), \(D\) eine Menge der Form \(\gD(A,F_\sigma)\).

Für eine \emph{punktweise unstetige} Funktion schließen sich hieran die Betrachtungen von \Go{de-K8-9}{Kap. VIII, § 9} am Ende. Danach ist in diesem Fall \(C\) in \(A\) dicht, also \(D\) in bezug auf \(A\) eine Menge \emph{erster Kategorie}, d. h. die Summe einer Folge von Mengen, die in \(A\) nirgendsdicht sind. Ist daher \(A\) in bezug auf sich selbst von zweiter Kategorie, etwa eine Menge von der Form \(G_\delta\) in einem vollständigen Raume (z. B. ein Gebiet oder eine abgeschlossene Menge im euklidischen Raume), so ist \(C\) ebenfalls von \emph{zweiter Kategorie} in bezug auf \(A\); die Mengen der Stetigkeits- und der Unstetigkeitspunkte sind also von ganz verschiedenem Charakter. Z. B. kann eine Funktion einer reellen Variablen wohl an den rationalen Stellen unstetig, an den irrationalen stetig sein, nicht aber umgekehrt; denn die Menge der rationalen Zahlen ist ein \(F_\sigma\) und von erster Kategorie, die der irrationalen Zahlen ein \(G_\delta\) und von zweiter Kategorie in bezug auf die Menge der reellen Zahlen. Als Beispiel definiere man etwa, für irrationales \(x\), \(f(x)=0\); für \NFolio{384}rationales \(x=\frac{p}{q}\), wo \(p\), \(q\) teilerfremd und \(q\) positiv ist, \(f(x)=\frac{1}{q}\). Ein anderes Beispiel ist das von \Name{Riemann} angegebene
\[f(x)=\frac{(x)}{1^2}+\frac{(2x)}{2^2}+\frac{(3x)}{3^2}+\cdots,\]
wo \((x)\) der Überschuß von \(x\) über die größte ganze Zahl \(\leqq x\) ist.

\UnitStart{K9-4}{2}{§ 4. Konvergente Folgen von Funktionen}{0}
\SecTitle{§ 4. Konvergente Folgen von Funktionen.}
Es sei eine Folge von Funktionen \(y_n=f_n(x)\) gegeben, sämtlich in derselben Menge \(A\) definiert, während alle Bildpunkte demselben metrischen Raume \(E_y\) angehören. Für jedes \(x\) sei die Folge der Bildpunkte konvergent und
\[y=f(x)=\lim y_n=\lim f_n(x),\tag{1}\]
wodurch eine neue Funktion \(y=f(x)\) in \(A\) definiert ist. Wir betrachten gleichzeitig die Folge der reellen (nichtnegativen) Funktionen, nämlich der Entfernungen
\[\eta_n=\varphi_n(x)=\overline{yy_n},\tag{2}\]
die in der ganzen Menge \(A\) nach \(\lim\varphi_n(x)=0\) konvergiert.

Hier erhebt sich vor allem die Frage, ob man aus der Stetigkeit aller Funktionen \(f_n(x)\) auf die Stetigkeit der Limesfunktion \(f(x)\) schließen darf. Bekannte einfache Beispiele, wie etwa \(f_n(x)=\frac{1}{1+nx^2}\) für reelles \(x\), wobei \(f(x)=0\) für \(x\neq 0\) und \(f(0)=1\), zeigen, daß diese Frage zu verneinen ist. Wir werden aber sehen, daß unter gewissen Annahmen über \(A\) die Funktion \(f(x)\) höchstens punktweise unstetig ist.

Wir erinnern zunächst an den Begriff der \emph{gleichmäßigen} Konvergenz. Auf Grund der Konvergenz von \(\eta_n\) nach 0 existiert zu jedem positiven \(\varepsilon\) und jedem \(x\) eine natürliche Zahl \(\nu_x\) derart, daß \(\eta_n<\varepsilon\) für \(n\geqq\nu_x\). Reicht man für alle \(x\) mit demselben \(\nu_x=\nu\) aus, ist also
\[\eta_n<\varepsilon\text{ für }n\geqq\nu\text{ und alle }x,\tag{3}\]
und läßt sich für jedes \(\varepsilon\) ein solches \(\nu\) finden, so heißt die Funktionenfolge in \(A\) gleichmäßig konvergent.

Weniger verlangt folgende Bedingung, die wir in Ermanglung eines allgemein akzeptierten Namens als \emph{uniforme} Konvergenz bezeichnen wollen. Die Funktionenfolge\Fn{Sie wird hier und im folgenden stets in \(A\) konvergent angenommen; an sich ist z. B. die Bedingung (4) schon erfüllt, wenn \(f(x)=f_1(x)\), gleichviel wie sich die übrigen Funktionen verhalten. Der obige Sprachgebrauch kollidiert übrigens mit dem französischen usw., wo uniform = gleichmäßig ist.} heiße in \(A\) uniform konvergent, \NFolio{385}wenn für jedes \(\varepsilon\) wenigstens eine natürliche Zahl \(\nu\) derart existiert, daß
\[\eta_\nu<\varepsilon\text{ für alle }x.\tag{4}\]
Es ist evident, daß die gleichmäßige Konvergenz ein spezieller Fall der uniformen ist.

Wir übertragen diese Begriffe von der ganzen Menge \(A\) auf ihre einzelnen Punkte. Die Funktionenfolge heißt im Punkte \(a\) gleichmäßig konvergent (oder \(a\) ein Punkt gleichmäßiger Konvergenz), wenn für jedes positive \(\varepsilon\) eine Umgebung \(U_a\) und eine natürliche Zahl \(\nu\) derart existiert, daß
\[\eta_n<\varepsilon\text{ für }n\geqq\nu\text{ und alle }x\text{ in }U_a;\tag{5}\]
sie heißt in \(a\) uniform konvergent (\(a\) ein Punkt uniformer Konvergenz), wenn für jedes positive \(\varepsilon\) eine Umgebung \(U_a\) und eine natürliche Zahl \(\nu\) derart existiert, daß
\[\eta_\nu<\varepsilon\text{ für alle }x\text{ in }U_a.\tag{6}\]
Die Punkte gleichmäßiger Konvergenz sind zugleich Punkte uniformer Konvergenz. Aus diesen Definitionen folgt nun genau wie für die Menge der Stetigkeitspunkte einer Funktion, daß auf den Raum \(A\) bezogen sowohl die Menge der Punkte gleichmäßiger wie die der Punkte uniformer Konvergenz von der Form \(G_\delta\) ist. Bezeichnen wir nämlich die Menge der Punkte \(a\), für die bei festem \(\varepsilon\) die Bedingung (5) erfüllbar ist, mit \(A(\varepsilon)\), so ist wie in \Go{de-K9-3}{§ 3}
\[\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right)\]
die Menge der Punkte gleichmäßiger Konvergenz, und wie dort ist leicht ersichtlich, daß jedes \(x\) von \(U_a\) selbst ein Punkt von \(A(\varepsilon)\), \(a\) also ein innerer Punkt dieser Menge und \(A(\varepsilon)\) daher ein Gebiet ist. Das Gleiche gilt von der uniformen Konvergenz. Wir bemerken also:

I. \emph{Die Menge der Punkte gleichmäßiger und die der Punkte uniformer Konvergenz sind Durchschnitte von Gebietsfolgen, die der Punkte ungleichmäßiger und die der Punkte nichtuniformer Konvergenz sind Summen von Folgen abgeschlossener Mengen.}

Hier wie bei der Trennung von Stetigkeits- und Unstetigkeitspunkten spaltet sich also \(A\) in zwei \Name{Borel}sche Mengen (\Go{de-f-305}{S. 305}): \(A=G_\delta+F_\sigma\). Wenn die Funktionenfolge in \(A\) gleichmäßig konvergiert, so sind alle Punkte von \(A\) Punkte gleichmäßiger Konvergenz. Das Umgekehrte ist nicht richtig; man darf nicht einmal schließen, daß zu einem Punkt \(a\) gleichmäßiger Konvergenz eine \NFolio{386}Umgebung \(U_a\) gehöre, in der \(f_n(x)\) gleichmäßig konvergiert, denn natürlich kann in der Formel (5) bei abnehmendem \(\varepsilon\) auch die zugehörige Umgebung \(U_a\) unbegrenzt abnehmen so, daß der Durchschnitt aller \(U_a\) nur aus dem Punkte \(a\) besteht. Das Gleiche gilt für uniforme Konvergenz.

Wenn indessen die Menge \(A\) in sich kompakt ist und eine abzählbare dichte Teilmenge hat, so läßt sich auf Grund des \Name{Borel}schen Satzes behaupten, \emph{daß die Funktionenfolge in \(A\) gleichmäßig konvergiert, falls sie in jedem Punkte von \(A\) gleichmäßig konvergiert.} Denn von den Umgebungen \(U_a\), die bei gegebenem \(\varepsilon\) die Ungleichung (5) erfüllen, schließt eine endliche Summe die Menge \(A\) ein; wählt man von den zugehörigen endlich vielen Zahlen \(\nu\) die größte und bezeichnet sie mit \(\nu\), so gilt die Ungleichung (3), also konvergiert die Funktionenfolge in \(A\) gleichmäßig. Für uniforme Konvergenz läßt sich der entsprechende Schluß nicht ziehen, sondern nur behaupten, daß (falls jeder Punkt von \(A\) ein Punkt uniformer Konvergenz ist) die Ungleichung \(\eta_\nu<\varepsilon\) bei vorgeschriebenem \(\varepsilon\) für alle \(x\) durch eine endliche Menge von Zahlen \(\nu\) bewirkt wird.

Nach diesen Vorbereitungen können wir die Frage, ob eine Folge stetiger Funktionen nach einer wieder stetigen Funktion konvergiert, durch den folgenden, im Prinzip von C. \Name{Arzelà} herrührenden Satz beantworten:

II. \emph{Sind alle \(f_n(x)\) in \(a\) stetig, so ist \(f(x)\) in \(a\) stetig dann und nur dann, wenn \(a\) ein Punkt uniformer Konvergenz ist.}

Beweis. Wir setzen wie immer
\[b=f(a),\quad y=f(x),\quad b_n=f_n(a),\quad y_n=f_n(x).\]

Ist nun \(a\) ein Punkt uniformer Konvergenz, so gibt es zu vorgeschriebenem \(\varepsilon\) ein \(\nu\) und ein \(U_a\) derart, daß, für jedes \(x\) in \(U_a\), \(\eta_\nu\) oder \(\overline{yy_\nu}<\varepsilon\), insbesondere auch \(\overline{bb_\nu}<\varepsilon\). Wegen der Stetigkeit von \(f_\nu(x)\) in \(a\) kann man, indem man eventuell \(U_a\) verkleinert, annehmen, daß auch \(\overline{b_\nu y_\nu}<\varepsilon\). Aus diesen drei Ungleichungen folgt \(\overline{by}<3\varepsilon\), wenn \(x\) in \(U_a\) liegt, also ist \(f(x)\) in \(a\) stetig.

Umgekehrt, ist \(f(x)\) in \(a\) stetig, so bestimme man auf Grund der Konvergenz zunächst ein \(\nu\) so, daß \(\overline{bb_\nu}<\varepsilon\), sodann, auf Grund der Stetigkeit von \(f(x)\) und \(f_\nu(x)\), eine Umgebung \(U_a\), für deren Punkte \(\overline{by}<\varepsilon\) und \(\overline{b_\nu y_\nu}<\varepsilon\). Aus diesen drei Ungleichungen folgt \(\overline{yy_\nu}<3\varepsilon\), wenn \(x\) in \(U_a\) liegt, d. h. die uniforme Konvergenz in \(a\).

Sind die \(f_n(x)\) in der ganzen Menge \(A\) stetig, so ist also die Limesfunktion \(f(x)\) in den Punkten uniformer Konvergenz und nur \NFolio{387}in diesen stetig; wir machen auf die Bestätigung des Satzes von \Go{de-K9-3}{§ 3} durch den gegenwärtigen Satz I aufmerksam, hinsichtlich der Form \(G_\delta\) für die Menge der Stetigkeitspunkte wie für die Menge der Punkte uniformer Konvergenz. Spezielle Fälle des Satzes II, die aber nur hinreichende, nicht notwendige Kriterien liefern, sind:

III. \emph{Sind die \(f_n(x)\) in \(A\) stetig, so ist \(f(x)\) ebenfalls in \(A\) stetig, wenn zu jedem Punkt \(a\) eine Umgebung \(U_a\) gehört, in der die Funktionenfolge uniform (im speziellen gleichmäßig) konvergiert; oder wenn die Funktionenfolge in \(A\) uniform (im speziellen gleichmäßig) konvergiert.}

Diese Kriterien, meistens das allerspeziellste der gleichmäßigen Konvergenz in der ganzen Menge \(A\), dienen in der Regel zur Feststellung der Stetigkeit einer durch eine konvergente Folge stetiger Funktionen definierten Limesfunktion. Anwendungen davon sind dem Leser aus den Elementen der Differentialrechnung und Funktionentheorie geläufig.

Wir nehmen jetzt an, daß die Menge \(A\), in der die Funktionen \(f_n(x)\) definiert sind, eine Menge \(G_\delta\) in einem vollständigen Raume \(E_x\) sei,\Fn{Aber die Umgebungen \(U_a\), von denen weiterhin die Rede ist, beziehen sich wie immer auf \(A\) (nicht \(E_x\)) als umfassenden Raum.} also nach \Go{de-K8-9}{Kap. VIII, § 9} am Ende eine Menge zweiter Kategorie in bezug auf sich selbst, d. h. \(A\) ist nicht die Summe einer Folge von Mengen, die in \(A\) nirgendsdicht sind. Wir wollen dann zeigen, daß, falls alle \(f_n(x)\) in \(A\) stetig sind, die Limesfunktion \(f(x)\) höchstens punktweise unstetig ist, oder daß die Menge der Punkte uniformer Konvergenz in \(A\) dicht ist. Wir zeigen sogar, daß schon die Menge der Punkte gleichmäßiger Konvergenz in \(A\) dicht ist.

Es sei, bei einem bestimmten positiven \(\varepsilon\), \(A_\nu\) die Menge der Punkte \(x\) von \(A\), in denen \(\eta_n<\varepsilon\) für \(n\geqq\nu\). Es ist \(A_1\subseteqq A_2\subseteqq A_3\subseteqq\ldots\), und jedes \(x\) gehört einmal einer Menge \(A_\nu\) (und allen folgenden) an, also
\[A=\gS(A_1,A_2,A_3,\ldots).\]
Nach der Voraussetzung ist es ausgeschlossen, daß alle Mengen \(A_\nu\) in \(A\) nirgendsdicht seien; es sei also \(A_\nu\) nicht in \(A\) nirgendsdicht, d. h. \(A_\nu\) zu einem von Null verschiedenen Relativgebiet \(A'\) von \(A\) dicht, sodaß in jeder Umgebung \(U_a\) eines Punktes \(a\) von \(A'\) sich Punkte von \(A_\nu\) befinden.

Ist \(a\) ein Punkt von \(A'\), so gibt es wegen der Konvergenz der Funktionenfolge eine natürliche Zahl \(p\geqq\nu\) so, daß \(\overline{bb_p}<\varepsilon\). Ist ferner \(n\) eine beliebige natürliche Zahl \(\geqq\nu\), so läßt sich wegen der Stetigkeit von \(f_p(x)\) und \(f_n(x)\) eine Umgebung \(U_a\) angeben, für \NFolio{388}deren Punkte \(\overline{b_py_p}<\varepsilon\) und \(\overline{b_ny_n}<\varepsilon\). Insbesondere wählen wir für \(x\) einen in \(U_a\) liegenden Punkt von \(A_\nu\), dann ist zugleich \(\overline{yy_p}<\varepsilon\) und \(\overline{yy_n}<\varepsilon\). Aus diesen fünf Ungleichungen folgt \(\overline{bb_n}<5\varepsilon\).

Vertauschen wir \(\varepsilon\) mit \(\frac{1}{5}\varepsilon\), so läßt sich also zu gegebenem \(\varepsilon\) eine natürliche Zahl \(\nu\) und ein nichtverschwindendes Relativgebiet \(A'\) von \(A\) angeben, für dessen sämtliche Punkte \(\overline{bb_n}<\varepsilon\) ist, sobald \(n\geqq\nu\). Da auch alle Punkte einer hinlänglich kleinen Umgebung \(U_a\) (nämlich für \(U_a\subseteqq A'\)) dieselbe Eigenschaft haben, so ist \(a\) ein Punkt der Menge \(A(\varepsilon)\), für deren Punkte die Bedingung (5) erfüllbar ist. Diese Menge ist also jedenfalls, bei beliebigem \(\varepsilon\), von Null verschieden.

Wenden wir dasselbe Raisonnement, statt auf \(A\), auf irgend ein nichtverschwindendes Relativgebiet von \(A\) an, das ja wieder eine Menge \(G_\delta\) in \(E_x\) ist, so folgt, daß auch dieses mindestens einen Punkt von \(A(\varepsilon)\) enthält, d. h. die Menge \(A(\varepsilon)\) ist in \(A\) dicht. Nach \Go{de-K8-9}{Kap. VIII, § 9}, VII ist dann auch der Durchschnitt
\[\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right),\]
d. h. die Menge der Punkte gleichmäßiger Konvergenz, immer noch in \(A\) dicht. Damit ist unser Ziel erreicht und der Satz bewiesen:

IV. \emph{Ist \(A\) eine Menge \(G_\delta\) in einem vollständigen Raume, und konvergiert die Folge der in \(A\) stetigen Funktionen \(f_n(x)\) nach \(f(x)\), so ist die Menge der Punkte gleichmäßiger Konvergenz in \(A\) dicht. Um so mehr ist also die Menge der Punkte uniformer Konvergenz in \(A\) dicht, d. h. die Funktion \(f(x)\) höchstens punktweise unstetig.}

Danach ist eine in \(A\) überall unstetige Funktion, z. B. \emph{die Dirichletsche Funktion} einer reellen Variablen, die für rationales \(x\) gleich Eins und für irrationales gleich Null ist, nicht durch eine konvergente Folge stetiger Funktionen darstellbar.

Ohne die Voraussetzung, daß \(A\) ein \(G_\delta\) eines vollständigen Raumes sei, braucht der Satz nicht zuzutreffen. Es sei z. B. \(A=\{a_1,a_2,\ldots\}\) die Menge der rationalen Zahlen, also kein solches \(G_\delta\) (\Go{de-f-321}{S. 321}). Jede beliebige (reelle) Funktion \(f(x)\) läßt sich hier als Limes einer Folge stetiger Funktionen darstellen, denn ist \(f(a_p)=b_p\) beliebig vorgeschrieben, so kann man immer eine stetige Funktion \(f_n(x)\), z. B. ein Polynom, wählen, die für \(x=a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) die Werte \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) annimmt. Es ist dann \(f_n(a_p)=b_p\) für \(n\geqq p\), also \(\lim f_n(a_p)=b_p\). Dabei kann \(f(x)\) in \(A\) überall unstetig gemacht werden, z. B. indem man an den dyadisch rationalen Stellen \(f(x)=0\), an den übrigen \(f(x)=1\) vorschreibt.

Für die Darstellbarkeit von \(f(x)\) als Limes einer Folge stetiger \NFolio{389}Funktionen ist nach IV (unter der über \(A\) gemachten Voraussetzung) \emph{notwendig}, daß \(f(x)\) höchstens punktweise unstetig sei. Daß diese Bedingung keinesfalls hinreicht, geht schon aus einer einfachen Mächtigkeitsbetrachtung hervor. Wenn \(A\) unendlich und der Raum \(E_x\supseteqq A\) sowie der Bildraum \(E_y\), dem die Funktionswerte angehören, euklidisch ist, so ist die Menge der in \(A\) stetigen Funktionen von der Mächtigkeit \(\aleph\) des Kontinuums (\Go{de-f-365}{S. 365}); es gibt dann auch nur \(\aleph^{\aleph_0}=\aleph\) Folgen stetiger Funktionen und \(\aleph\) Limesfunktionen konvergenter Folgen stetiger Funktionen. Andererseits gibt es aber, bei geeignetem \(A\), \(2^\aleph>\aleph\) punktweise unstetige Funktionen. Sei z. B. \(A=E_x\), \(F\) eine nirgendsdichte, abgeschlossene Menge von der Mächtigkeit \(\aleph\) und \(G\) das komplementäre, dichte Gebiet;\Fn{Z. B. \(A\) die Menge der reellen Zahlen und \(F\) die Menge der Zahlen, deren triadische Entwicklung nur Nullen und Zweien aufweist (vgl. \Go{de-f-254}{S. 254}).} definieren wir dann eine Funktion \(f(x)\), die in \(G\) Null und in \(F\) von Null verschieden ist, so ist \(f(x)\) in den Punkten von \(G\) stetig, in denen von \(F\) unstetig (letzteres, weil jeder Punkt von \(F\) Häufungspunkt von \(G\) ist). Die Funktion ist also punktweise unstetig, und da ihre Werte in \(F\) beliebig sind, so gibt es \(2^\aleph\) solcher Funktionen.

Wir können auch die notwendigen Bedingungen dafür, daß \(f(x)\) Limes stetiger Funktionen sei, leicht verschärfen. Ist \(P\) in \(A\) abgeschlossen, also ebenfalls von der Form \(G_\delta\), und beschränkt man die Variabilität von \(x\) auf \(P\), so darf diese Teilfunktion \(f(x|P)\) offenbar in \(P\) ebenfalls nur punktweise unstetig sein, und das muß für jede solche Menge \(P\) gelten. Daß diese Bedingung dann auch hinreichend ist, hat --- allerdings unter weniger allgemeinen Voraussetzungen als den unserigen --- R. \Name{Baire} bewiesen.

Von \Name{Baire} stammt auch die nachstehende, den \Name{Cantor}schen Ordnungszahlen folgende Klassifikation der durch Limesbildung entstehenden Funktionen. Denken wir uns ein System \(\Phi\) von Funktionen \(y=f(x)\), sämtlich in derselben Menge \(A\) definiert, während \(y\) Punkt eines Raumes \(E_y\) ist. Dies System sei in dem Sinne \emph{abgeschlossen}, daß der Limes \(f(x)=\lim f_n(x)\) einer konvergenten Folge von Funktionen des Systems wieder dem System angehört, und zwar sei \(\Phi\) das \emph{kleinste} abgeschlossene System über dem System \(\Phi_0\) der stetigen Funktionen. (Es gibt abgeschlossene Systeme, z. B. das aller Funktionen, und der Durchschnitt aller abgeschlossenen Systeme \(\supseteqq\Phi_0\) ist das System \(\Phi\).) Dieses System ist nun, in derselben Art wie ein \((\sigma\delta)\)-System von Mengen (\Go{de-f-305}{S. 305}), folgendermaßen durch transfinite Induktion aufzubauen: \(\Phi_1\) bestehe aus den Limesfunktionen von Folgen stetiger Funktionen, \(\Phi_2\) aus den Limesfunktionen von Funktionen des Systems \(\Phi_1\) usw.; allgemein bestehe, \NFolio{390}für \(0<\eta<\omega_1\), \(\Phi_\eta\) aus den Limesfunktionen konvergenter Folgen von Funktionen des Systems \(\gS_\xi\Phi_\xi\) \((\xi<\eta)\). Dann ist \(\Phi=\gS_\eta\Phi_\eta\), wobei indessen nicht ausgeschlossen ist, daß der Prozeß schon an einer früheren Stelle abbricht und, für ein bestimmtes \(\eta\), bereits \(\Phi_\eta=\Phi_{\eta+1}=\ldots=\Phi\) ist. Man bemerke übrigens, daß unter denselben Annahmen wie vorhin das System \(\Phi\) nur von der Mächtigkeit des Kontinuums ist, also nur einen winzigen Bruchteil von der Menge aller unstetigen Funktionen umfaßt.

Z. B. gehört die Ableitung einer differenzierbaren Funktion \(f(x)\) zum System \(\Phi_1\), denn \(f'(x)=\lim n\left[f\left(x+\frac{1}{n}\right)-f(x)\right]\) ist Limes stetiger Funktionen. Die \Name{Dirichlet}sche Funktion gehört zum System \(\Phi_2-\Phi_1\) (\Go{de-f-267}{S. 267}).

Die \emph{Baireschen Funktionen}, wie wir die Funktionen des Systems \(\Phi\) nennen wollen, haben, falls \(A\) wieder eine Menge \(G_\delta\) in einem vollständigen Raume ist, die gemeinsame Eigenschaft\Fn{Weitere Eigenschaften ähnlichen Charakters beruhen auf der \Name{Lebesgue}schen Maßtheorie (\Go{de-K10-4}{Kap. X, § 4}).}: für jede existiert eine in \(A\) dichte Menge \(P\) der Form \(G_\delta\) derart, daß die auf \(P\) beschränkte Teilfunktion \(f(x|P)\) stetig ist. Da dies für die stetigen Funktionen offenbar zutrifft (mit \(P=A\)), so brauchen wir nur zu zeigen, daß die genannte Eigenschaft bei Limesbildung erhalten bleibt. Ist \(f(x)=\lim f_n(x)\) und \(f_n(x|P_n)\) stetig, wo \(P_n\) von der Form \(G_\delta\) und in \(A\) dicht ist, so ist der Durchschnitt \(D=\gD(P_1,P_2,\ldots)\) ebenfalls ein \(G_\delta\) und in \(A\) dicht (\Go{de-f-326}{S. 326}). Ferner sind alle Funktionen \(f_n(x|D)\) stetig, also \(f(x|D)\) höchstens punktweise unstetig, und die Menge \(P\) der Stetigkeitspunkte dieser Funktion ist ein in \(D\) dichtes \(G_\delta\). Da \(P\) in \(D\), \(D\) in \(A\) dicht ist, so ist auch \(P\) in \(A\) dicht und \(f(x|P)\) stetig. --- Z. B. ist die \Name{Dirichlet}sche, überall unstetige Funktion bei Beschränkung auf die irrationalen Stellen, die ja eine dichte Menge \(G_\delta\) bilden, konstant \(=0\), also stetig.

\UnitStart{K9-5}{2}{§ 5. Funktionenklassen}{0}
\SecTitle{§ 5. Funktionenklassen.}
Die Betrachtungen über konvergente Folgen lassen sich, zunächst für \emph{reelle Funktionen}, unmittelbar mit denen in \Go{de-K1-11}{Kap. I, § 11} in Verbindung bringen. Wir nannten dort eine in \(A\) definierte reelle Funktion \(f(x)\) von der Klasse \((M,N)\), wenn, für jedes reelle \(u\), die Menge der Punkte \(x\), wo \(f(x)>u\), eine Menge \(M\), und die Menge der Punkte \(x\), wo \(f(x)\geqq u\), eine Menge \(N\) ist; dabei dachten wir uns \(M\) und \(N\) gewisse Mengensysteme durchlaufend. Unter der auch im folgenden festzuhaltenden Annahme, \emph{daß die \(M\) einen \(\sigma\)-Ring,} \NFolio{391}\emph{die \(N\) einen \(\delta\)-Ring bilden und daß sie Komplemente von einander sind} (\(A-M\) ist ein \(N\), \(A-N\) ein \(M\)), hatten wir gefunden, daß der Limes einer konvergenten Folge von Funktionen der Klasse \((M,N)\) seinerseits von der Klasse \((N_\sigma,M_\delta)\) ist. Da die Mengen \(N_\sigma\), \(M_\delta\) die über \(M\), \(N\) gemachten Voraussetzungen ebenfalls erfüllen, so ist der Limes einer konvergenten Folge von Funktionen der Klasse \((N_\sigma,M_\delta)\) eine Funktion der Klasse \((M_{\delta\sigma},N_{\sigma\delta})\) usw. Nun sind nach dem Satze \Go{de-K9-1}{§ 1}, III die stetigen Funktionen von der Klasse \((G,F)\), wo \(G\) ein Gebiet, \(F\) eine abgeschlossene Menge (beides bezogen auf den Raum \(A\)) bedeutet; denn in der Menge \(B\) der reellen Zahlen \(f(x)\) ist die Menge \(B'\) derer, die \(>u\) sind, ein Relativgebiet, also ihr Urbild \(A'\), d. h. die Menge der Punkte \(x\) von \(A\), wo \(f(x)>u\), ein Relativgebiet in \(A\), und das Entsprechende gilt bezüglich der Ungleichung \(f(x)\geqq u\). Die Mengen \(G\), \(F\) erfüllen die obigen Voraussetzungen über \(M\), \(N\); demnach ist eine Limesfunktion stetiger Funktionen, d. h. eine \Name{Baire}sche Funktion des Systems \(\Phi_1\), von der Klasse \((F_\sigma,G_\delta)\), eine Funktion des Systems \(\Phi_2\) von der Klasse \((G_{\delta\sigma},F_{\sigma\delta})\) und so fort: den \Name{Baire}schen Funktionen entsprechen die \Name{Borel}schen Mengen. Es wäre von Interesse, zu untersuchen, ob diese Kriterien umkehrbar sind (daß eine Funktion der Klasse \((G,F)\) stetig ist, werden wir sogleich sehen).

Wir formen den Klassenbegriff etwas um, so daß er sich in dieser neuen Gestalt auf beliebige Funktionen übertragen läßt. Eine reelle Funktion ist dann und nur dann von der Klasse \((M,N)\), wenn jedem Relativgebiet der Bildmenge \(B\) eine Menge \(M\), jeder in \(B\) abgeschlossenen Menge eine Menge \(N\) als Urbild entspricht. Denn wenn \(f(x)\) von der Klasse \((M,N)\) ist, so ist die Menge der \(x\), wo
\[f(x)>u,\quad f(x)<v,\quad u<f(x)<v,\]
resp. ein \(M\), ein \(A-N=M\), ein \(\gD(M,M)=M\); und da jedes lineare Gebiet die Summe von offenen Strecken, eventuell Halbgeraden, in höchstens abzählbarer Menge ist, so ist das Urbild jedes Relativgebietes von \(B\) eine Menge \(M\) oder \(M_\sigma=M\); das Urbild jeder in \(B\) abgeschlossenen Menge eine Menge \(A-M=N\). Damit ist die Behauptung bewiesen; insbesondere folgt nach \Go{de-K9-1}{§ 1}, III, daß eine Funktion der Klasse \((G,F)\) stetig ist.

Demgemäß nennen wir eine beliebige Funktion \(y=f(x)\) von der Klasse \((M,N)\), wenn jedem Relativgebiet der Bildmenge \(B\) eine Menge \(M\), jeder in \(B\) abgeschlossenen Menge eine Menge \(N\) als Urbild entspricht. Die Funktionen der Klasse \((G,F)\) sind die stetigen Funktionen. Um das dem früheren analoge Resultat über den Limes einer konvergenten Folge abzuleiten, nehmen wir an, daß alle Funktionswerte oder Bildpunkte einem \emph{metrischen Raum \(E_y\) mit (höchstens) abzählbarer dichter Teilmenge} angehören. \NFolio{392}Ist \(a\) ein fester, \(x\) ein variabler Punkt von \(A\), \(f(x)\) eine Funktion der Klasse \((M,N)\), so ist die als Funktion von \(x\) betrachtete Entfernung der Bildpunkte \(\varphi(x)=\overline{by}\) offenbar von derselben Klasse; denn die Ungleichung \(\varphi(x)>u\) definiert in \(B\) ein Relativgebiet, also in \(A\) eine Menge \(M\) (analog für \(\varphi(x)\geqq u\)). Umgekehrt aber: wenn die Funktion \(\varphi(x)\) stets, für jeden Punkt \(a\), von der Klasse \((M,N)\) ist, so ist auch \(f(x)\) von dieser Klasse; denn da die Ungleichung \(\varphi(x)<u\) mit positivem \(u\) in \(A\) eine Menge \(M\), in \(B\) eine Umgebung \(V_b\) definiert, so hat jedes \(V_b\) ein Urbild \(M\), jedes Relativgebiet von \(B\), als Summe höchstens abzählbar vieler Umgebungen, ein Urbild \(M\) oder \(M_\sigma=M\). Für den Limes \(f(x)=\lim f_n(x)\) einer konvergenten Folge von Funktionen der Klasse \((M,N)\) folgt demgemäß, wenn man die zugehörigen Funktionen
\[\varphi(x)=\overline{by},\quad\varphi_n(x)=\overline{b_ny_n},\quad\varphi(x)=\lim\varphi_n(x)\]
betrachtet, daß \(f(x)\) von der Klasse \((N_\sigma,M_\delta)\) ist; die \Name{Baire}schen Funktionen sind also auch hier von den Klassen \((G,F)\), \((F_\sigma,G_\delta)\), \((G_{\delta\sigma},F_{\sigma\delta})\), \(\ldots\).

Wir fügen noch folgende Betrachtung hinzu (das Analogon derjenigen über die Summe zweier Funktionen, \Go{de-f-29}{S. 29}). Sind \(y_1=f_1(x)\), \(y_2=f_2(x)\) zwei Funktionen der Klasse \((M,N)\), so ist auch die als Funktion von \(x\) betrachtete Entfernung der Bildpunkte \(\varphi(x)=\overline{y_1y_2}\) von dieser Klasse, wieder vorausgesetzt, daß die Bildmengen \(B_1\), \(B_2\) einem metrischen Raume mit höchstens abzählbarer dichter Teilmenge angehören, oder daß sie höchstens abzählbare dichte Teilmengen \(C_1\), \(C_2\) haben. Wenn nämlich die Ungleichung \(\overline{y_1y_2}>u\) besteht, so läßt sich eine natürliche Zahl \(n\) und zwei Punkte \(c_1\), \(c_2\) aus \(C_1\), \(C_2\) so bestimmen, daß
\[\overline{c_1y_1}<\frac{1}{n},\quad\overline{c_2y_2}<\frac{1}{n},\quad\overline{c_1c_2}>u+\frac{2}{n};\]
zu diesem Zwecke wähle man zuerst \(\frac{4}{n}<\overline{y_1y_2}-u\), dann \(c_1\) und \(c_2\) in Abständen \(<\frac{1}{n}\) von \(y_1\) und \(y_2\), und dann ist
\[\overline{c_1c_2}\geqq\overline{y_1y_2}-\overline{c_1y_1}-\overline{c_2y_2}>u+\frac{4}{n}-\frac{1}{n}-\frac{1}{n}.\]
Umgekehrt ziehen die drei obigen Ungleichungen die Ungleichung \(\overline{y_1y_2}>u\) nach sich. Die Menge der Punkte \(x\), wo \(\varphi(x)>u\), wird also so gefunden: für irgend einen Komplex \(c_1\), \(c_2\), \(n\) nehme man die Menge der Punkte \(x\), wo gleichzeitig \(\overline{c_1y_1}<\frac{1}{n}\), \(\overline{c_2y_2}<\frac{1}{n}\), das ist, da diese Ungleichungen Relativgebiete in \(B_1\), \(B_2\) definieren, der Durchschnitt zweier Mengen \(M\) oder selbst ein \(M\); sodann bilde \NFolio{393}man die Summe über alle Komplexe der Eigenschaft \(\overline{c_1c_2}>u+\frac{2}{n}\), das gibt höchstens abzählbar viele Summanden und demnach eine Menge \(M_\sigma=M\). In derselben Weise zeigt man, daß der Ungleichung \(\varphi(x)<u\) eine Menge \(M\), also der Ungleichung \(\varphi(x)\geqq u\) eine Menge \(A-M=N\) entspricht: \(\varphi(x)\) ist von der Klasse \((M,N)\).

Sind speziell die Funktionen \(f_1(x)\), \(f_2(x)\) stetig, so ist weder das vorstehende Raisonnement noch die Voraussetzung (der höchstens abzählbaren dichten Teilmenge) über \(E_y\) nötig, um die Stetigkeit von \(\varphi(x)\) zu beweisen. Zu jedem Punkte \(a\) und jedem \(\varepsilon>0\) gibt es eine Umgebung \(U_a\), für deren Punkte \(\overline{b_1y_1}<\varepsilon\), \(\overline{b_2y_2}<\varepsilon\), also \(|\overline{y_1y_2}-\overline{b_1b_2}|<2\varepsilon\); \(\varphi(x)\) ist in \(a\) stetig.

Wir fügen noch einige Betrachtungen über \emph{reelle Funktionen} hinzu. Wenn die Menge der Stellen \(f(x)>u\) stets ein \(M\) ist, so ist die Menge der Stellen \(f(x)\geqq u\) jedenfalls ein \(M_\delta\) (als Durchschnitt der Mengen \(f(x)>u-1,\penalty300 u-\frac{1}{2},\penalty300 u-\frac{1}{3},\penalty300 \ldots\)); also in leicht verständlicher Schreibweise: eine Funktion der Klasse \((M,*)\) ist von der Klasse \((M,M_\delta)\), ebenso eine Funktion der Klasse \((*,N)\) von der Klasse \((N_\sigma,N)\). Bilden die Funktionen \(f_1(x),f_2(x),\ldots\) von der Klasse \((M,*)\) für jedes \(x\) eine nach oben beschränkte Zahlenfolge mit der oberen Schranke \(f(x)\), so ist auch \(f(x)\) von der Klasse \((M,*)\); denn die Menge \(f(x)>u\) ist die Summe der Mengen \(f_1(x)>u,f_2(x)>u,\ldots\). Dies gilt für beliebig (auch unabzählbar) viele Funktionen, falls die Summe beliebig vieler \(M\) wieder ein \(M\) ist, insbesondere für Gebiete; \emph{die obere Schranke beliebig vieler Funktionen der Klasse \((G,*)\) ist wieder von der Klasse \((G,*)\), die untere Schranke von Funktionen der Klasse \((*,F)\) wieder von der Klasse \((*,F)\).}

Die Stetigkeitsforderung für den Punkt \(a\) besagte, daß zu jedem positiven \(\varepsilon\) eine Umgebung \(U_a\) existiert, in der
\[-\varepsilon<f(x)-f(a)<\varepsilon.\]
Die Funktionen, die nur die eine dieser beiden Ungleichungen erfüllen, werden nach R. \Name{Baire} \emph{halbstetig} genannt, und zwar heißt \(f(x)\) an der Stelle \(a\) \emph{unterhalb stetig}, wenn für jedes positive \(\varepsilon\) und geeignetes \(U_a\)
\[f(x)>f(a)-\varepsilon;\]
\emph{oberhalb stetig}, wenn in demselben Sinne
\[f(x)<f(a)+\varepsilon.\]
\emph{Die in \(A\) unterhalb stetigen Funktionen sind mit den Funktionen der Klasse \((G,*)\), die oberhalb stetigen mit denen der Klasse \((*,F)\) identisch.} Ist nämlich \(f(x)\) unterhalb stetig und \(f(a)>u\), so ist auch noch in einer gewissen Umgebung \(U_a\) \(f(x)>u\), also \(a\) innerer Punkt der Menge \(f(x)>u\) und diese Menge \NFolio{394}ein Gebiet (wie immer auf den Raum \(A\) bezogen). Wenn umgekehrt \(f(x)\) von der Klasse \((G,*)\) ist, so ist die Menge der \(x\), wo \(f(x)>f(a)-\varepsilon\), ein Gebiet, dem der Punkt \(a\) und also eine gewisse Umgebung \(U_a\) angehört. Das Entsprechende gilt für oberhalb stetige Funktionen. Danach ist die obere Schranke von unterhalb stetigen Funktionen wieder unterhalb stetig, die untere Schranke von oberhalb stetigen Funktionen wieder oberhalb stetig.

Das Verhalten einer Funktion \(f(x)\) in der Nachbarschaft der Stelle \(a\) gibt noch zu folgenden Bestimmungen Anlaß. Nennen wir \(v\) eine reelle Zahl, die alle Werte \(f(x)\) einer geeigneten Umgebung \(U_a\) übertrifft, \(u\) eine Zahl, die das nicht tut. Zahlen \(u\) gibt es jedenfalls, z. B. \(f(a)\); wenn es auch Zahlen \(v\) gibt, d. h. wenn \(f(x)\) in einer Umgebung \(U_a\) nach oben beschränkt ist, so ist \(u<v\) und dieser Schnitt in der Zahlenmenge bestimmt eine Zahl \(\varphi(a)\geqq f(a)\), die wir die \emph{obere Grenze} von \(f(x)\) im Punkte \(a\) nennen wollen.\Fn{Wenn keine Zahlen \(v\) existieren, wird \(\varphi(a)\) nicht definiert oder allenfalls \(\varphi(a)=+\infty\) gesetzt. \(\varphi(a)\) ist nicht mit dem unter Ausschluß der Stelle \(a\) erklärten \(\limsup_{x=a}f(x)\) identisch (vgl. unten).} Für jedes positive \(\varepsilon\) ist also ein \(U_a\) angebbar, in dem
\[f(x)<\varphi(a)+\varepsilon,\]
während andererseits in jedem \(U_a\) Punkte mit
\[f(x)>\varphi(a)-\varepsilon\]
vorhanden sind. Entsprechend ist die \emph{untere Grenze} \(\psi(a)\leqq f(a)\) von \(f(x)\) im Punkte \(a\) zu erklären, falls \(f(x)\) in einer Umgebung von \(a\) nach unten beschränkt ist.

Ist \(f(x)\) in \(a\) oberhalb stetig, so ist \(\varphi(a)=f(a)\) und vice versa; die Differenz \(\varphi(a)-\psi(a)\), die man die \emph{Schwankung} der Funktion im Punkte \(a\) nennt, ist Null oder positiv, je nachdem \(a\) ein Stetigkeits- oder Unstetigkeitspunkt von \(f(x)\) ist.

Nehmen wir an, daß \(\varphi(x)\) überall in \(A\) existiert, so ist dies eine oberhalb stetige Funktion. Denn in einem geeigneten \(U_a\) ist
\[f(x)<\varphi(a)+\varepsilon;\]
ist ferner \(U_x\subseteqq U_a\), so gibt es in \(U_x\) einen Punkt \(y\) mit
\[f(y)>\varphi(x)-\varepsilon,\]
und da \(f(y)<\varphi(a)+\varepsilon\), so folgt
\[\varphi(x)<\varphi(a)+2\varepsilon.\]
Überdies ist \(\varphi(x)\) die \emph{kleinste} oberhalb stetige Funktion \(\geqq f(x)\); denn soll \(f'(x)\geqq f(x)\) oberhalb stetig sein, so ist \(\varphi'(x)\geqq\varphi(x)\), d. h. \(f'(x)\geqq\varphi(x)\). Man kann auf diesem Wege auch zur Definition von \NFolio{395}\(\varphi(x)\) gelangen; denn wenn überhaupt oberhalb stetige Funktionen \(\geqq f(x)\) existieren, so ist deren untere Schranke wieder oberhalb stetig und also die kleinste oberhalb stetige Funktion \(\geqq f(x)\).

Ebenso ist \(\psi(x)\) die größte unterhalb stetige Funktion \(\leqq f(x)\). Die Differenz \(\varphi(x)-\psi(x)\) ist oberhalb stetig, also von der Klasse \((F_\sigma,F)\); die Menge der Stellen \(\varphi(x)-\psi(x)>0\), d. h. der Unstetigkeitspunkte von \(f(x)\), ist also ein \(F_\sigma\), die der Stetigkeitspunkte ein \(G_\delta\), wie wir schon wissen.

Dieselben Betrachtungen lassen sich auch für einen Punkt \(a\) anstellen, der gar nicht dem Argument \(A\) der Funktion \(f(x)\) angehört, wohl aber Häufungspunkt von \(A\) in einem Raume \(E_x\supseteqq A\) ist. Die Zahlen \(\varphi(a)\), \(\psi(a)\) werden hier als
\[\limsup_{x=a}f(x),\quad\liminf_{x=a}f(x)\]
bezeichnet, im Falle der Gleichheit als \(\lim_{x=a}f(x)\), oder, um keinen Zweifel zu lassen:

Es sei \(U_a\) der Durchschnitt einer Umgebung von \(a\) (im Raume \(E_x\)) mit der Menge \(A\); \(U_a\subseteqq A\) enthält unendlich viele Punkte \(x\), die sämtlich von \(a\) verschieden sind. \(v\) sei eine reelle Zahl, die alle Werte \(f(x)\) einer geeigneten Menge \(U_a\) übertrifft, \(u\) eine Zahl, die das nicht tut. Wenn es sowohl Zahlen \(v\) als auch Zahlen \(u\) gibt,\Fn{Hier ist auch die Existenz von Zahlen \(u\) nicht sicher. Wenn es kein \(v\) resp. kein \(u\) gibt, pflegt man \(\limsup_{x=a}f(x)=+\infty\) resp. \(-\infty\) zu setzen.} so ist \(u<v\) und der Schnitt bestimmt definitionsgemäß die Zahl \(\limsup_{x=a}f(x)\).

Endlich kann man, wenn \(a\) der Menge \(A\) angehört und zugleich Häufungspunkt ist, einerseits \emph{mit Einschluß} von \(a\) die Zahlen \(\varphi(a)\), \(\psi(a)\), andererseits \emph{mit Ausschluß} von \(a\), also für die Teilfunktion \(f(x|A-\{a\})\), die Zahlen \(\limsup_{x=a}f(x)\), \(\liminf_{x=a}f(x)\) in Betracht ziehen, wobei offenbar
\[\begin{aligned}\varphi(a)&=\max f(a),\limsup f(x),\\ \psi(a)&=\min f(a),\liminf f(x).\end{aligned}\]
Die Funktion ist in \(a\) oberhalb stetig für \(f(a)\geqq\limsup f(x)\), unterhalb stetig für \(f(a)\leqq\liminf f(x)\), stetig für \(f(a)=\lim f(x)\).

Wir wollen noch die Klasse der \emph{Ableitungen} einer im abgeschlossenen Intervall \((a,b)\) stetigen Funktion \(f(x)\) bestimmen; wir denken uns die Funktion links von \(a\) mit \(f(x)=f(a)\), rechts von \(b\) mit \(f(x)=f(b)\) fortgesetzt und lassen \(x\) alle reellen Zahlen durchlaufen. Wenn \(f(x)\) differenzierbar ist, so hatten wir schon gesehen \NFolio{396}(\Go{de-f-390}{S. 390}), daß \(f'(x)\) als Limes stetiger Funktionen von der Klasse \((F_\sigma,G_\delta)\) ist. Bezeichnen wir die Differenzenquotienten mit
\[f(x,\xi)=\frac{f(\xi)-f(x)}{\xi-x}\]
und verstehen unter \(h\) eine \emph{positive} Variable, so werden die Zahlen
\[\limsup_{h=0}f(x,x+h),\quad\liminf_{h=0}f(x,x+h),\]
falls sie existieren, als \emph{obere} und \emph{untere rechte Ableitung} von \(f(x)\) an der Stelle \(x\) bezeichnet, ebenso die Zahlen
\[\limsup_{h=0}f(x,x-h),\quad\liminf_{h=0}f(x,x-h)\]
als \emph{obere} und \emph{untere linke Ableitung.} Stimmen die beiden rechten (linken) Ableitungen überein, so nennt man ihren gemeinsamen Wert die rechte (linke) Ableitung; stimmen alle vier überein, so erhält man die Ableitung schlechthin.

Betrachten wir etwa die obere rechte Ableitung
\[g(x)=\limsup_{h=0}f(x,x+h);\]
wir nehmen an, daß sie überall existiert. Bei festem \(x\) ist also, für ein hinlänglich kleines (von \(x\) abhängiges) \(k\), \(f(x,x+h)\) für \(h<k\) nach oben beschränkt; da aber \(f(x)\) beschränkt, \(|f(x)|\leqq\mu\) ist, so ist auch für \(h\geqq k\) \(|f(x,x+h)|\leqq\frac{2\mu}{k}\) beschränkt, also \(f(x,x+h)\) bei festem \(x\) für alle \(h\) nach oben beschränkt. Sei hiernach \(k\) konstant, \(F(x,k)\) die obere Schranke von \(f(x,x+h)\) für \(h<k\), also, da bei festem \(h\) \(f(x,x+h)\) stetige Funktion von \(x\) ist, \(F(x,k)\) eine unterhalb stetige Funktion von \(x\), von der Klasse \((G,G_\delta)\). Schließlich ist, wie leicht zu sehen, \(g(x)\) die untere Schranke aller \(F(x,k)\) für \(k>0\) oder, da diese Funktion mit \(k\) monoton abnimmt,
\[g(x)=\lim_nF\left(x,\frac{1}{n}\right)\]
von der Klasse \((G_{\delta\sigma},G_\delta)\).

Die beiden oberen Ableitungen sind also von der Klasse \((G_{\delta\sigma},G_\delta)\), die beiden unteren von der Klasse \((F_\sigma,F_{\sigma\delta})\). Wenn eine rechte (linke) oder eine einzige Ableitung existiert, so ist sie von der Klasse \((F_\sigma,G_\delta)\). Dies gilt zunächst absolut, bezogen auf die Menge aller reellen Zahlen, und dann natürlich relativ, bezogen auf das Intervall \((a,b)\).

\UnitStart{K9-6}{2}{§ 6. Die Konvergenzpunkte einer Funktionenfolge}{0}
\SecTitle{§ 6. Die Konvergenzpunkte einer Funktionenfolge.}
Wenn die Folge der Funktionen \(f_n(x)\) in \(A\) nicht überall konvergiert, so sei \(C\) die Menge der Punkte, wo sie konvergiert, \(D\) die Menge derer, wo sie nicht konvergiert, also \(A=C+D\). Über diese \NFolio{397}Mengen läßt sich im allgemeinen natürlich nichts behaupten, da man ja jedem Punkt \(x\) eine beliebige Punktfolge \(f_n(x)\) zuordnen kann. Wenn indessen die Funktionen \(f_n(x)\) stetige oder \Name{Baire}sche Funktionen sind, so ist schon aus Mächtigkeitsgründen eine spezielle Beschaffenheit der Mengen \(C\), \(D\) vorauszusagen.

Für eine Folge \emph{reeller} Funktionen von der Klasse \((M,N)\) wissen wir aus \Go{de-K1-11}{Kap. I, § 11}, unter Festhaltung der bekannten Voraussetzungen über die Mengen \(M\) und \(N\), daß \(C\) ein \(N_{\sigma\delta}\) und \(D\) ein \(M_{\delta\sigma}\) ist. \emph{Für eine Folge reeller, in \(A\) stetiger Funktionen bilden also die Konvergenzpunkte eine Menge \(F_{\sigma\delta}\), die übrigen eine Menge \(G_{\delta\sigma}\),} bezogen auf den Raum \(A\).

Die naheliegende Frage, ob sich nicht dieses Resultat noch vereinfachen läßt, ist zu verneinen, wie folgende Beispiele von Funktionen einer reellen Variablen lehren.

\((\alpha)\) Die Folge
\[y_1=\sin 2\pi x,\quad y_2=\sin 4\pi x,\quad y_3=\sin 8\pi x,\ldots,\quad y_n=\sin 2^n\pi x,\ldots\]
konvergiert für alle dyadisch rationalen Zahlen \(x\), indem dann von einem gewissen Index ab \(y_n=0\) wird. Wir zeigen, daß sie für kein anderes \(x\) konvergiert. Wegen
\[y_{n+1}^2=4y_n^2(1-y_n^2),\quad y_{n+2}=2y_{n+1}(1-2y_n^2)\]
muß im Falle der Existenz von \(y=\lim y_n\)
\[3y^2-4y^4=0,\quad y-4y^3=0,\]
also \(y=0\) sein. Ist nun \(x\) nicht dyadisch rational, so kommt in seiner dyadischen Entwicklung
\[x=x_0+\frac{x_1}{2}+\frac{x_2}{2^2}+\frac{x_3}{2^3}+\ldots\]
jede der beiden Ziffern 0, 1 unendlich oft vor; also ist, für unendlich viele \(n\), gleichzeitig \(x_{n+1}=0\) und \(x_{n+2}=1\), demnach
\[2^nx=k+\frac{0}{2}+\frac{1}{2^2}+\frac{x_{n+3}}{2^3}+\ldots=k+\vartheta,\]
wo \(k\) eine ganze Zahl und \(\frac{1}{4}<\vartheta<\frac{1}{2}\) ist. Daraus folgt
\[\sin 2^n\pi x=(-1)^k\sin\pi\vartheta,\quad|y_n|=\sin\pi\vartheta>\frac{1}{\sqrt{2}},\]
und da diese Ungleichung unendlich oft erfüllt ist, so konvergiert \(y_n\) nicht nach 0, also überhaupt nicht.

Hier ist also \(C\), die Menge der Konvergenzstellen, die Menge der dyadisch rationalen Zahlen, d. h. eine abzählbare insichdichte Menge, folglich keine Menge \(G_\delta\), und \(D\) ist kein \(F_\sigma\).

\((\beta)\) Mit Benutzung des vorigen Beispiels sei
\[z_n=(-1)^n:(1+y_1^2+y_2^2+\ldots+y_n^2).\] \NFolio{398}Ist \(x\) dyadisch rational, so wird für einen gewissen Index
\[z_n=-z_{n+1}=z_{n+2}=-z_{n+3}=\ldots\neq 0,\]
die Folge konvergiert nicht. Ist \(x\) nicht dyadisch rational, so folgt aus dem unendlich häufigen Bestehen von \(y_n^2>\frac{1}{2}\), daß \(\lim z_n=0\). Hier haben also \(C\) und \(D\) gegen vorhin die Rollen getauscht; \(C\) ist kein \(F_\sigma\) und \(D\) kein \(G_\delta\).

Die Menge der Konvergenzstellen braucht also keine Menge \(F_\sigma\) oder \(G_\delta\) zu sein (natürlich erst recht keine abgeschlossene Menge \(F\) und kein Gebiet \(G\)), und die Tatsache, daß sie stets ein \(F_{\sigma\delta}\) ist, dürfte sich kaum vereinfachen lassen.

Für die Folgen von reellen \Name{Baire}schen Funktionen des Systems \(\Phi_1\) ist die Konvergenzmenge ein \(G_{\delta\sigma\delta}\) usw.

Um auch diese Ergebnisse von reellen Funktionen auf allgemeine zu übertragen, nehmen wir zunächst an, daß die Bildpunkte \(y_n=f_n(x)\) einem \emph{vollständigen} Raume \(E_y\) angehören. Unter dieser Voraussetzung erhalten wir folgende Darstellung der Konvergenzmenge \(C\). Es sei \(\varphi_{mn}(x)=\overline{y_my_n}\); ferner, für positives \(\varepsilon\), \(A_{mn}(\varepsilon)\) die Menge derjenigen Punkte \(x\), wo \(\varphi_{mn}(x)\leqq\varepsilon\) ist;\Fn{Das Gleichheitszeichen nicht auszuschließen bringt hier eine Vereinfachung mit sich, wie wir sofort sehen werden.} sodann
\[A_m(\varepsilon)=\gD_nA_{mn}(\varepsilon)\text{ für }n=m+1,m+2,\ldots\]
und
\[A(\varepsilon)=\gS\left(A_1(\varepsilon),A_2(\varepsilon),\ldots\right).\]
Dann ist
\[C=\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right).\]

Dies ist nämlich in Formeln das \Name{Cauchy}sche Konvergenzkriterium, wonach die Folge \(y_n\) dann und nur dann konvergiert, wenn für jedes \(\varepsilon\) eine natürliche Zahl \(m\) angebbar ist derart, daß \(\overline{y_my_n}\leqq\varepsilon\) für \(n>m\) (vgl. \Go{de-f-314}{S. 314}); oder wenn für jedes \(\varepsilon\) der Punkt \(x\) zu einer Menge \(A_m(\varepsilon)\), also zu \(A(\varepsilon)\) gehört. Demgemäß ist \(C\) der Durchschnitt aller \(A(\varepsilon)\); da \(A(\varepsilon)\subseteqq A(\varepsilon')\) für \(\varepsilon<\varepsilon'\), so braucht wieder wie in früheren Fällen \(\varepsilon\) nicht alle positiven Zahlen, sondern nur eine nach Null konvergente Folge zu durchlaufen.

Sind nun die Funktionen \(f_n(x)\) zunächst stetig, so ist (nach \Go{de-f-393}{S. 393}) jedes \(\varphi_{mn}(x)\) stetig; dann ist \(A_{mn}(\varepsilon)\) ein \(F\), \(A_m(\varepsilon)\) ein \(F_\delta=F\), \(A(\varepsilon)\) ein \(F_\sigma\) und \(C\) ein \(F_{\sigma\delta}\). Der Satz, daß für eine Folge in \(A\) stetiger Funktionen die Konvergenzpunkte ein \(F_{\sigma\delta}\), die übrigen ein \(G_{\delta\sigma}\) bilden, gilt also auch, wenn die Funktionswerte einem vollständigen Raume angehören.

Hätten wir bei der Definition von \(A_{mn}(\varepsilon)\) die Ungleichung \(\varphi_{mn}(x)<\varepsilon\) statt \(\leqq\varepsilon\) zugrunde gelegt, so hätte sich diese Menge \NFolio{399}als \(G\), \(A_m(\varepsilon)\) als \(G_\delta\), \(A(\varepsilon)\) als \(G_{\delta\sigma}\) und \(C\) als \(G_{\delta\sigma\delta}\) ergeben: ein weniger präzises Resultat als das obige.

Sind die Funktionen \(f_n(x)\) von der Klasse \((M,N)\) und gehören ihre Werte einem vollständigen Raum mit höchstens abzählbarer dichter Teilmenge an, so folgt wiederum nach \Go{de-f-392}{S. 392}, daß die Funktionen \(\varphi_{mn}(x)\) von der Klasse \((M,N)\) sind; dann ist \(A_{mn}(\varepsilon)\) ein \(N\), \(A_m(\varepsilon)\) ein \(N_\delta=N\), \(A(\varepsilon)\) ein \(N_\sigma\) und \(C\) ein \(N_{\sigma\delta}\): die Konvergenzpunkte bilden eine Menge \(N_{\sigma\delta}\), die übrigen eine Menge \(M_{\delta\sigma}\), genau wie bei reellen Funktionen.

\UnitStart{K10}{1}{Kap. X. Inhalte von Punktmengen}{1}
\ChapNo{Zehntes Kapitel.}
\ChapTitle{Inhalte von Punktmengen.}
\UnitStart{K10-1}{2}{§ 1. Das Problem der Inhaltsbestimmung}{2}
\SecTitle{§ 1. Das Problem der Inhaltsbestimmung.}
Schon in der Elementargeometrie und sodann in der Integralrechnung wird gewissen Punktmengen \(A\) des euklidischen Raumes \(E_3\) ein \emph{Volumen} \(f_3(A)\) zugeschrieben, gewissen eine \emph{Fläche} \(f_2(A)\), gewissen eine \emph{Länge} \(f_1(A)\). Mengen mit nichtverschwindendem Volumen heißen \emph{Körper} und haben keine (oder, wenn man will, „unendlich große“) Fläche und keine Länge; Mengen mit nichtverschwindender Fläche heißen \emph{Flächen} und haben keine Länge, wohl aber verschwindendes Volumen; Mengen mit nichtverschwindender Länge heißen \emph{Linien} oder Kurven und haben verschwindende Fläche und verschwindendes Volumen. Dies alles scheint bei Mengen elementaren Charakters sehr klar zu sein; aber schon eine Menge wie die der rationalen Punkte eines Würfels setzt uns in Verlegenheit, da sie weder mit Körpern noch Flächen noch Linien große Ähnlichkeit hat. Die Mengenlehre wird also den Versuch machen müssen, ob und in welchem Umfange man einer beliebigen Menge \(A\) solche Maßzahlen \(f_1(A)\), \(f_2(A)\), \(f_3(A)\) zuordnen kann, die für gewöhnliche Punktmengen die gewöhnliche Bedeutung haben. Fügen wir noch \(f_4(A)=f_5(A)=\ldots=0\) hinzu und verallgemeinern das Problem in ersichtlicher Weise, so wird man für eine Punktmenge \(A_n\) im \(n\)-dimensionalen Raume ihren \emph{\(m\)-dimensionalen Inhalt} \(f_m(A_n)\) wenigstens von einem gewissen Index \(m\) ab zu definieren suchen, unter Zulassung oder Erwartung des Verschwindens von \(f_{m+1}\), falls \(f_m\) definiert ist. Die wichtigsten und für die übrigen grundlegenden dieser Inhalte sind die \(n\)-dimensionalen Inhalte \(f_n(A_n)\) von Mengen des \(n\)-dimensionalen Raumes, also die Längen linearer, die Flächen \NFolio{400}ebener, die Volumina räumlicher Punktmengen usw.; wir werden sie ausschließlich in Betracht ziehen und schlechthin als Inhalte \(f(A)\) bezeichnen.

Die fundamentale Wichtigkeit des Inhaltsbegriffs beruht vor allem auf seinem Zusammenhang mit dem \emph{Integralbegriff} (\Go{de-K10-5}{§ 5}): das Integral einer positiven Funktion wird einfach als Inhalt einer gewissen Punktmenge \emph{definiert.}

Die Theorie des Inhalts hat sich in zwei Stufen entwickelt, die man am besten durch zwei Gesetze für \emph{additives} Verhalten charakterisiert. Der Inhaltsbegriff der älteren Stufe, auf Ansätzen von G. \Name{Cantor} und H. \Name{Hankel} beruhend und von G. \Name{Peano} und C. \Name{Jordan} vervollständigt, erfüllt die Gleichung
\[f(A+B)=f(A)+f(B)\]
für zwei (oder endlich viele) paarweise fremde Mengen; der Inhaltsbegriff der neueren Stufe, den wir E. \Name{Borel} und H. \Name{Lebesgue} verdanken, erfüllt die Gleichung
\[f(A+B+C+\ldots)=f(A)+f(B)+f(C)+\ldots\]
für eine endliche oder abzählbare Menge von Summanden. Der älteren Stufe entspricht der \Name{Riemann}sche, der neueren der \Name{Lebesgue}sche Integralbegriff. Der Übergang vom Endlichen zum Abzählbaren in der neueren Inhalts- und Integraltheorie darf als einer der größten Fortschritte der Mathematik bezeichnet werden, aus dem sehr einfachen Grunde, weil \emph{Folgen} (von Zahlen, Funktionen, Punkten, Mengen) eben das Fundament der Analysis sind: jenes verschärfte Summengesetz macht den Inhaltsbegriff ohne weiteres von Mengenfolgen auf deren Summe und Durchschnitt, entsprechend den Integralbegriff von Funktionenfolgen auf deren Limes übertragbar.

Wir werden den Inhaltsbegriff \emph{konstruktiv} behandeln, d. h. durch eine bestimmte Vorschrift die Zahlen \(f(A)\) definieren und ihre Eigenschaften entwickeln. In der Wahl dieser Vorschrift läßt man sich natürlich durch gewisse Forderungen leiten, die an den Inhalt gestellt werden. Eine nur auf solchen Forderungen beruhende \emph{axiomatische} Behandlungsweise ist von H. \Name{Lebesgue} versucht worden, aber nicht zum Abschluß gekommen. Man wird jedenfalls das endliche, womöglich auch das abzählbare Summengesetz postulieren und überdies verlangen, daß \emph{kongruente}\Fn{Dieser Begriff ist hier elementargeometrisch zu verstehen; es handelt sich um Mengen, die umkehrbar eindeutig und entfernungstreu aufeinander bezogen werden können.} Mengen gleichen Inhalt haben; um endlich einen allen Inhalten gemeinsamen Proportionalitätsfaktor zu bestimmen und insbesondere das Verschwinden \NFolio{401}aller Inhalte auszuschließen, wird man die Volumeneinheit fixieren, d. h. einem \(n\)-dimensionalen Würfel mit der Seitenlänge 1 den Inhalt 1 vorschreiben. Danach formuliert \Name{Lebesgue} das Problem dahin, jeder (beschränkten) Menge \(A\) des Raumes \(E_n\) als Inhalt eine Zahl \(f(A)\geqq 0\) unter folgenden Bedingungen zuzuordnen:

\((\alpha)\) Kongruente Mengen haben denselben Inhalt.

\((\beta)\) Der Einheitswürfel hat den Inhalt 1.

\((\gamma)\) Es ist \(f(A+B)=f(A)+f(B)\).

\((\delta)\) Es ist \(f(A+B+C+\ldots)=f(A)+f(B)+f(C)+\ldots\) für eine beschränkte Summe von abzählbar vielen Mengen.

\emph{Dieses Problem} (unter Festhaltung des abzählbaren Summenaxioms \((\delta)\) und in Ausdehnung auf alle beschränkten Mengen) \emph{ist aber unlösbar}, und zwar bereits für die linearen, um so mehr für die \(n\)-dimensionalen Mengen.\Fn{Eine den obigen Ansprüchen genügende \(n\)-dimensionale Inhaltsbestimmung würde auch eine \((n-1)\)-dimensionale liefern. Man lasse jeder \((n-1)\)-dimensionalen Menge \(B\) den \(n\)-dimensionalen zylindrischen Körper \(A\) von der Basis \(B\) und der Höhe 1, d. h. die Menge derjenigen Punkte \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1},\penalty300 x_n)\) entsprechen, für die \(y=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1})\) ein Punkt von \(B\) und \(0\leqq x_n\leqq 1\) ist, und definiere \(f_{n-1}(B)=f_n(A)\).} Wir führen den Beweis so, daß wir die Einheitsstrecke \(A\) \((0\leqq x<1)\), die den Inhalt \(f(A)=1\) haben soll, in abzählbar viele kongruente (genauer: zerlegungsgleiche) Summanden spalten, die also gleichen Inhalt haben müßten und damit das Axiom \((\delta)\) umstoßen. Lassen wir zunächst \(x\) alle reellen Zahlen durchlaufen und ordnen zwei Zahlen mit ganzzahliger Differenz denselben Punkt von \(A\) zu: geometrisch gesprochen, wir wickeln die gerade Linie, in der \(A\) liegt, auf eine Kreisperipherie vom Radius \(\frac{1}{2\pi}\), die hierdurch umkehrbar eindeutig auf \(A\) bezogen wird. Zwei Mengen der Form
\[A_0=\{x,y,z,\ldots\},\quad A_1=\{x+\alpha,y+\alpha,z+\alpha,\ldots\}\]
sind auf dem Kreise unmittelbar kongruent, da \(A_1\) aus \(A_0\) durch Verschiebung um den Bogen \(\alpha\) entsteht. Auf der Einheitsstrecke sind sie zerlegungsgleich. Denn nimmt man \(0<\alpha<1\) an, was offenbar erlaubt ist, zerlegt \(A_0\) gemäß den Ungleichungen \(0\leqq x<1-\alpha\) und \(1-\alpha\leqq x<1\) in \(A_0=B_0+C_0\), hingegen \(A_1\) gemäß den Ungleichungen \(0\leqq x<\alpha\) und \(\alpha\leqq x<1\) in \(A_1=C_1+B_1\), so entsteht \(B_1\) aus \(B_0\) durch Verschiebung um \(\alpha\), \(C_1\) aus \(C_0\) durch Verschiebung um \(\alpha-1\); \(B_1\) ist mit \(B_0\), \(C_1\) mit \(C_0\) kongruent. Nach den Forderungen \((\alpha)(\gamma)\) haben also \(A_0\) und \(A_1\) denselben Inhalt.

Ist nun \(\alpha\) eine \emph{irrationale} Zahl, so entspricht jedem Punkt \(x\) eine abzählbare Menge
\[P_x=\{\ldots,x-2\alpha,x-\alpha,x,x+\alpha,x+2\alpha,\ldots\},\] \NFolio{402}gewissermaßen die Menge der Ecken eines dem Kreise eingeschriebenen regulären Polygons, das aber unendlich viele Seiten hat und sich nicht schließt; zwei verschiedene Mengen \(P_x\), \(P_y\) haben keinen Punkt gemein. Wir wählen jetzt aus jeder Menge \(P_x\) genau einen Punkt \(x\) aus und nennen \(A_0=\{x,y,\ldots\}\) die Menge dieser Punkte, ferner für ganzzahliges \(m\)
\[A_m=\{x+m\alpha,y+m\alpha,\ldots\}\]
die Menge, die aus \(A_0\) auf dem Kreise durch Verschiebung um den Bogen \(m\alpha\) entsteht. Es ist dann
\[A=\sum_mA_m=A_0+A_1+A_{-1}+A_2+A_{-2}+\ldots\]
und alle \(A_m\) haben denselben Inhalt \(f(A_m)=f(A_0)\). Das endliche Summenaxiom \((\gamma)\) würde dann, weil für jede natürliche Zahl \(n\)
\[1=f(A)\geqq f(A_1)+f(A_2)+\ldots+f(A_n)=n\cdot f(A_0)\]
ist, \(f(A_0)=0\) bedingen, und damit ist das abzählbare Summenaxiom \((\delta)\) verletzt.

Merkwürdigerweise ist selbst ohne die Forderung \((\delta)\) eine Lösung des Inhaltsproblems für alle beschränkten Mengen unmöglich, wenigstens im drei- oder mehrdimensionalen Raum (vgl. Anhang).

Die \emph{elementargeometrische Vorstufe}, auf der die weiteren Inhaltsbegriffe beruhen, wollen wir nur flüchtig streifen. Als Elementarfigur verwenden wir auf der Geraden die \emph{Strecke}, in der Ebene das \emph{Dreieck}, im Raum das \emph{Tetraeder}, im \(n\)-dimensionalen Raume das durch \(n+1\) Punkte \(a,\penalty300 b,\penalty300 \ldots,\penalty300 l\) bestimmte „Simplex“, nämlich die Menge der Punkte \(x\), deren rechtwinklige Koordinaten gegeben sind durch
\[x_i=\alpha a_i+\beta b_i+\ldots+\lambda l_i\quad(i=1,2,\ldots,n),\]
wobei die Zahlen \(\alpha,\penalty300 \beta,\penalty300 \ldots,\penalty300 \lambda\) \emph{nichtnegativ} und
\[\alpha+\beta+\ldots+\lambda=1\]
ist. Dieser Menge\Fn{Es ist die kleinste konvexe Menge (vgl. \Go{de-f-329}{S. 329}), welche die Punkte \(a,\penalty300 b,\penalty300 \ldots,\penalty300 l\) enthält.} ordnen wir als Inhalt den durch \(n!\) dividierten absoluten Betrag der Determinante
\[\left|\begin{array}{cccc}a_1&b_1&\ldots&l_1\\ a_2&b_2&\ldots&l_2\\ \cdot&\cdot&\ldots&\cdot\\ a_n&b_n&\ldots&l_n\\ 1&1&\ldots&1\end{array}\right|\]
zu; mit dieser Bewegungsinvariante als Grundlage alles folgenden ist die \Name{Lebesgue}sche Forderung \((\alpha)\) für kongruente Mengen wie \NFolio{403}auch die Forderung \((\beta)\) für den Einheitswürfel von vornherein garantiert.

Der bequemeren Redeweise wegen wählen wir die auf den Fall der \emph{Ebene} bezüglichen Ausdrücke. Die genannten Mengen sind dann (abgeschlossene) \emph{Dreiecke} \(D\) (inkl. Grenze), die sich auf Strecken oder Punkte reduzieren können; auch die Nullmenge wollen wir zu ihnen rechnen. Eine Summe
\[P=\gS(D_1,D_2,\ldots,D_n)\]
endlich vieler solcher Dreiecke heiße ein (abgeschlossenes) \emph{Polygon}.\Fn{Es kann in mehrere fremde Polygone zerfallen, in das Komplementärgebiet hineinragende Strecken enthalten und überhaupt noch sehr mannigfaltige Gestalten haben. Man bemerke, daß wir jetzt Polygonflächen, in \Go{de-K8-11}{Kap. VIII, § 11} Polygonumfänge als Polygone bezeichnen.} Da der Durchschnitt zweier Dreiecke ein Polygon ist, so ist Summe und Durchschnitt zweier Polygone wieder ein Polygon; die Polygone bilden einen Ring. Die obige Darstellung ist insbesondere so möglich, daß die Dreiecke paarweise keine inneren Punkte gemein haben; in diesem Falle definieren wir als Polygoninhalt die Summe der Dreiecksinhalte
\[f(P)=f(D_1)+f(D_2)+\ldots+f(D_n),\]
von welcher Zahl in bekannter Weise die Unabhängigkeit von der Dreieckszerlegung nachzuweisen ist. Sind \(P\), \(Q\) abgeschlossene Polygone mit dem Durchschnitt \(R\) und der Summe \(S\), so ist eine Darstellung
\[P=\gS(R,P'),\quad Q=\gS(R,Q'),\quad S=\gS(R,P',Q')\]
möglich, wo auch \(P'\), \(Q'\) abgeschlossene Polygone sind, die mit einander und mit \(R\) keinen inneren Punkt gemein haben; aus den Gleichungen \(f(P)=f(R)+f(P')\) usw. folgt dann
\[f(P)+f(Q)=f(R)+f(S).\]
Wir wollen dies die \emph{Symmetrieformel} der Polygoninhalte nennen, in Erinnerung daran, daß \(S\), \(R\) die symmetrischen Grundmengen von \(P\), \(Q\) sind (\Go{de-K1-6}{Kap. I, § 6}).

\UnitStart{K10-2}{2}{§ 2. Der Peano-Jordansche Inhalt}{0}
\SecTitle{§ 2. Der \Name{Peano-Jordan}sche Inhalt.}
Im folgenden ist nur von beschränkten Mengen die Rede. Wir definieren:

\emph{Der äußere Inhalt \(\varphi(A)\) einer Menge \(A\) ist die untere Schranke der Inhalte der einschließenden Polygone.}

Wenn also \(P\) ein abgeschlossenes Polygon \(\supseteqq A\) bedeutet, so \NFolio{404}ist stets \(f(P)\geqq\varphi(A)\), während sich zu jedem positiven \(\varepsilon\) mindestens ein \(P\) angeben läßt derart, daß
\[f(P)<\varphi(A)+\varepsilon;\]
wir wollen dies die \(\varepsilon\)-Bedingung für \(P\) nennen.

Für ein Polygon selbst ist \(\varphi(P)=f(P)\).

Wenn jedes Polygon \(P\), das \(A\) einschließt, zugleich \(A'\) einschließt, so ist \(\varphi(A)\geqq\varphi(A')\). Insbesondere ist dies für \(A\supseteqq A'\) der Fall. Aber es gilt auch für \(A'=A_\alpha\), weil die \(P\) abgeschlossene Mengen sind; also ist \(\varphi(A)\geqq\varphi(A_\alpha)\) und zugleich \(\varphi(A_\alpha)\geqq\varphi(A)\), demnach
\[\varphi(A)=\varphi(A_\alpha).\]
\emph{Der äußere Inhalt einer Menge bleibt bei Hinzufügung ihrer Häufungspunkte ungeändert.} Z. B. hat die Menge der rationalen Punkte des Einheitsquadrates den äußeren Inhalt 1.

Es seien \(A_1\), \(A_2\) zwei beschränkte Mengen,
\[A=\gS(A_1,A_2),\quad A'=\gD(A_1,A_2).\]
Wir schließen \(A_1\), \(A_2\) in Polygone \(P_1\), \(P_2\) gemäß der \(\varepsilon\)-Bedingung ein und setzen
\[P=\gS(P_1,P_2),\quad P'=\gD(P_1,P_2).\]
Da \(P\supseteqq A\), \(P'\supseteqq A'\), so erhält man nach der Symmetrieformel der Polygoninhalte
\[\begin{aligned}\varphi(A_1)+\varphi(A_2)+2\varepsilon&>f(P_1)+f(P_2)\\&=f(P)+f(P')\\&\geqq\varphi(A)+\varphi(A'),\end{aligned}\]
also
\[\varphi(A)+\varphi(A')<\varphi(A_1)+\varphi(A_2)+2\varepsilon\]
für jedes positive \(\varepsilon\) und demnach
\[\varphi(A)+\varphi(A')\leqq\varphi(A_1)+\varphi(A_2),\tag{1}\]
was man wieder als \emph{Symmetrieformel der äußeren Inhalte} bezeichnen kann.

Wir heben einen Fall hervor, wo das Gleichheitszeichen gilt. Wenn sich \(A_1\), \(A_2\) in Polygone \(Q_1\), \(Q_2\) einschließen lassen, die keinen innern Punkt gemein haben, so schließe man \(A\) in ein Polygon \(P\) gemäß der \(\varepsilon\)-Bedingung ein; die Polygone \(P_1=\gD(P,Q_1)\), \(P_2=\gD(P,Q_2)\) schließen \(A_1\), \(A_2\) ein und haben keinen inneren Punkt gemein. Wegen \(P\supseteqq\gS(P_1,P_2)\) ist
\[\varphi(A)+\varepsilon>f(P)\geqq f(P_1)+f(P_2)\geqq\varphi(A_1)+\varphi(A_2),\]
also \(\varphi(A)\geqq\varphi(A_1)+\varphi(A_2)\) und in Verbindung mit (1)
\[\varphi(A)=\varphi(A_1)+\varphi(A_2).\]
Insbesondere gilt dies, wenn \(A_1\) in einem Polygon \(P\) liegt, mit dem \NFolio{405}\(A_2\) keinen Punkt gemein hat (\(A_1\subseteqq P\), \(A_2\subseteqq E-P\)). Sind daher \(A\subseteqq B\) zwei Mengen, zwischen denen ein Polygon liegt (\(A\subseteqq P\subseteqq B\)), so ist
\[\begin{gathered}B-A=(B-P)+(P-A),\\\varphi(B-A)=\varphi(B-P)+\varphi(P-A),\end{gathered}\]
insbesondere (für \(A=0\))
\[\varphi(B)=\varphi(B-P)+\varphi(P),\]
also
\[\varphi(B)-\varphi(B-A)=\varphi(P)-\varphi(P-A).\]
Diese Formel zeigt, daß der Ausdruck
\[\psi(A)=\varphi(P)-\varphi(P-A),\]
wo \(P\) ein Polygon über \(A\) ist, von \(P\) unabhängig ist; denn sind \(P\), \(P'\) zwei solche Polygone und \(B\supseteqq\gS(P,P')\), so ist
\[\varphi(P)-\varphi(P-A)=\varphi(P')-\varphi(P'-A)=\varphi(B)-\varphi(B-A).\]
Diese nur von \(A\) abhängige Zahl \(\psi(A)\) heißt der \emph{innere Inhalt} von \(A\); da nach (1) \(\varphi(P)\leqq\varphi(A)+\varphi(P-A)\), so ist \(\psi(A)\leqq\varphi(A)\), der innere Inhalt höchstens dem äußeren gleich.

Für ein Polygon \(P\) ist, wenn wir es in sich selbst einschließen, \(\psi(P)=\varphi(P)-\varphi(0)=\varphi(P)=f(P)\). Allgemein definieren wir, wenn äußerer und innerer Inhalt übereinstimmen,
\[f(A)=\varphi(A)=\psi(A)\]
als \emph{Inhalt} schlechthin und nennen die Menge \(A\) \emph{meßbar} (im \Name{Peano-Jordan}schen Sinn).

Sind wieder \(A_1\), \(A_2\) zwei beliebige Mengen, \(A\) ihre Summe, \(A'\) ihr Durchschnitt, ferner \(B_1\), \(B_2\), \(B\), \(B'\) die Komplemente dieser Mengen in bezug auf ein \(A\) einschließendes Polygon \(P\), wobei also \(B\) der Durchschnitt und \(B'\) die Summe von \(B_1\), \(B_2\) ist, so gibt die Symmetrieformel der äußeren Inhalte
\[\varphi(B)+\varphi(B')\leqq\varphi(B_1)+\varphi(B_2)\]
durch Subtraktion von \(2\varphi(P)\) die \emph{Symmetrieformel der inneren Inhalte}
\[\psi(A)+\psi(A')\geqq\psi(A_1)+\psi(A_2).\tag{2}\]
Für zwei fremde Mengen \(A_1\), \(A_2\) gelten die \emph{Summenformeln}
\[\left\{\begin{aligned}\varphi(A_1+A_2)&\leqq\varphi(A_1)+\varphi(A_2)\\\varphi(A_1+A_2)&\geqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\leqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\geqq\psi(A_1)+\psi(A_2)\end{aligned}\right.\tag{3}\]
von denen die erste und vierte eine Spezialisierung der Symmetrieformeln sind. Die mittleren erhält man folgendermaßen. Wir \NFolio{406}schließen \(A_1+A_2\) in ein Polygon \(P\) ein und es sei \(P=A_1+A_2+A_3\). Auf Grund der Beziehung zwischen äußerem und innerem Inhalt und mit Benutzung der beiden schon bewiesenen Formeln (3) ist dann
\[\begin{aligned}\varphi(A_1+A_2)-\varphi(A_2)&=\psi(A_1+A_3)-\psi(A_3)\geqq\psi(A_1),\\\psi(A_1+A_2)-\psi(A_1)&=\varphi(A_2+A_3)-\varphi(A_3)\leqq\varphi(A_2).\end{aligned}\]
Aus den mittleren Summenformeln erhält man noch zwei weitere durch Vertauschung der Indices 1, 2.

Sind jetzt \(A_1\), \(A_2\) zwei \emph{meßbare} Mengen mit der Summe \(A\) und dem Durchschnitt \(A'\), so folgt aus den Symmetrieformeln
\[\psi(A)+\psi(A')\geqq f(A_1)+f(A_2)\geqq\varphi(A)+\varphi(A'),\]
also, weil stets \(\psi\leqq\varphi\), die Meßbarkeit von \(A\) und \(A'\) nebst der \emph{Symmetrieformel der Inhalte}
\[f(A)+f(A')=f(A_1)+f(A_2).\]
\emph{Summe und Durchschnitt von zwei} (oder endlich vielen) \emph{meßbaren Mengen sind meßbar.}

Ist ferner \(A_1+A_2\) meßbar, so folgt aus den mittleren Summenformeln
\[f(A_1+A_2)=\psi(A_1)+\varphi(A_2)=\varphi(A_1)+\psi(A_2),\]
was zunächst eine Verallgemeinerung der Formel ergibt, durch die der innere Inhalt definiert wurde: es ist
\[\psi(A)=f(M)-\varphi(M-A),\]
wenn \(M\) eine meßbare Menge \(\supseteqq A\) bedeutet. Außerdem folgt, wenn \(A_1\) meßbar ist, auch die Meßbarkeit von \(A_2\): \emph{eine Differenz meßbarer Mengen ist meßbar. Die meßbaren Mengen bilden einen Körper.}

Ist \(A_1\) meßbar, so geben die Summenformeln
\[\varphi(A_1+A_2)=f(A_1)+\varphi(A_2),\quad\psi(A_1+A_2)=f(A_1)+\psi(A_2).\]
Insbesondere haben zwei Mengen, deren Differenz den (äußeren) Inhalt Null hat, denselben äußeren und denselben inneren Inhalt.

Ein abgeschlossenes Dreieck \(D\) hat denselben Inhalt wie sein Inneres \(\Delta=D_i\), da der Rand \(D_r\) vom Inhalt Null (ein zur Streckensumme ausgeartetes Polygon) ist. Wir nennen die \(\Delta\) (wozu auch die Nullmenge gehört) \emph{Dreiecksgebiete} und ihre Summen
\[\Pi=\gS(\Delta_1,\Delta_2,\ldots,\Delta_n)\]
\emph{Polygongebiete}; da der Durchschnitt zweier \(\Delta\) ein \(\Pi\) ist, so bilden auch die Polygongebiete einen Ring. Sie sind meßbar und ihre Inhalte genügen natürlich wie die aller meßbaren Mengen der Symmetrieformel.

\NFolio{407}Durch Tilgung eines \(\Delta\) aus einem \(D\) entsteht, wie man leicht sieht, ein abgeschlossenes Polygon; \(D-\Delta\) ist ein \(P\), ebenso \(\Delta-D\) ein \(\Pi\). \(D-\Pi\) ist Durchschnitt von Mengen \(D-\Delta\), also ein \(P\), und \(\Delta-P\) ein \(\Pi\). \(P-\Pi\) oder allgemeiner \(P-\gD(P,\Pi)\) ist ein \(P\), als Durchschnitt \(\gD(P,D-\Pi)\) für irgend ein \(D\supseteqq\gS(P,\Pi)\); \(\Pi-P\) oder \(\Pi-\gD(P,\Pi)\) ist ein \(\Pi\).

Hiernach ist leicht zu erkennen, daß der \emph{innere Inhalt \(\psi(A)\) einer Menge die obere Schranke der Inhalte aller eingeschlossenen Polygongebiete} ist, welche Eigenschaft auch zur Definition hätte dienen können. Denn schließen wir \(A\) in ein Dreiecksgebiet \(\Delta\) ein und setzen \(\Delta=A+B\), so ist \(\psi(A)=f(\Delta)-\varphi(B)\). Schließen wir \(B\) in ein \(P\) mit \(f(P)<\varphi(B)+\varepsilon\) ein, so ist
\[\Pi=\Delta-\gD(\Delta,P)\subseteqq A\]
ein Polygongebiet und
\[f(\Pi)\geqq f(\Delta)-f(P)>\psi(A)-\varepsilon,\]
während andererseits, für jedes \(\Pi\subseteqq A\), \(\psi(A)\geqq\psi(\Pi)=f(\Pi)\) ist; also ist \(\psi(A)\) die obere Schranke der \(f(\Pi)\). Da jedes Polygongebiet \(\subseteqq A\) auch im Innern \(A_i\) von \(A\) liegt, so folgt als Analogon zur Formel \(\varphi(A)=\varphi(A_\alpha)\) die Formel
\[\psi(A)=\psi(A_i).\]
\emph{Der innere Inhalt bleibt bei Weglassung der Randpunkte ungeändert}; eine Menge ohne innere Punkte (Randmenge) hat stets den inneren Inhalt Null. Z. B. hat die Menge der rationalen Punkte des Einheitsquadrats den inneren Inhalt 0; da sie den äußeren Inhalt 1 hatte, ist sie nicht meßbar. Das gleiche gilt von der Menge der irrationalen Punkte. Da jedes Gebiet insichdicht, also \(A_i\) im \emph{Kern} \(A_k\) von \(A\) enthalten ist, so ist auch \(\psi(A_k)=\psi(A)\); die Kohärenzen \(A_h\), \(A_{hh}\), \(\ldots\) und im Falle einer abgeschlossenen Menge die Ableitungen haben alle denselben inneren Inhalt wie \(A\) selbst.\Fn{Für den Fall einer abgeschlossenen Menge gilt dies auch vom äußeren Inhalt (vgl. \Go{de-f-414}{S. 414}).} Da ferner jeder innere Punkt von \(A\) auch Verdichtungspunkt, also \(A_i\) in der Menge \(A_v=\gD(A,A_\gamma)\) enthalten ist, so ist auch \(\psi(A_v)=\psi(A)\); eine höchstens abzählbare Menge hat stets den inneren Inhalt Null.

Ein Polygongebiet \(\Pi\) hat denselben Inhalt wie das abgeschlossene Polygon \(\Pi_\alpha\), das aus \(\Pi\) durch Hinzufügung der Häufungspunkte entsteht, ein abgeschlossenes Polygon \(P\) denselben Inhalt wie sein Inneres, das Polygongebiet \(P_i\).\Fn{Für \(\Pi=\gS\Delta_m\) ist \(\Pi_\alpha=\gS\Delta_{m\alpha}\) ein abgeschlossenes Polygon. Daß \(P_i\) ein Polygongebiet ist, kann man so unmittelbar nicht schließen, da aus \(P=\gS D_m\) nur \(P_i\supseteqq\gS D_{mi}\) folgt. Schließt man aber \(P\) in ein \(\Delta\) ein und setzt \(\Delta-P=\Pi\), so ist \(P_i=\Delta-\gD(\Delta,\Pi_\alpha)\) ein Polygongebiet.} Andererseits gibt es zu \NFolio{408}jedem \(D\) ein einschließendes \(\Delta\) mit beliebig kleinem \(f(\Delta-D)\), also zu jedem \(P=\gS D_m\) ein einschließendes
\[\Pi=\gS\Delta_m,\quad\Pi-P\subseteqq\gS(\Delta_m-D_m)\]
mit beliebig kleinem \(f(\Pi-P)\), und ebenso zu jedem \(\Pi\) ein eingeschlossenes \(P\) mit beliebig kleinem \(f(\Pi-P)\). Man kann also ein \(P\) durch ein eingeschlossenes \(\Pi\) genau, durch ein einschließendes \(\Pi\) beliebig nahe approximieren, und analog ein \(\Pi\) durch ein einschließendes resp. eingeschlossenes \(P\). Danach können die \(P\) und \(\Pi\) einander vertreten; \(\varphi(A)\) ist auch die untere Schranke der Inhalte der einschließenden \(\Pi\), \(\psi(A)\) die obere Schranke der Inhalte der eingeschlossenen \(P\).

\UnitStart{K10-3}{2}{§ 3. Das Lebesguesche Maß}{0}
\SecTitle{§ 3. Das \Name{Lebesgue}sche Maß.}
Wir geben, indem wir nach wie vor mit beschränkten Mengen operieren, eine zweite Definition der Zahlen \(\varphi(A)\), \(\psi(A)\), die wir jetzt \emph{äußeres} und \emph{inneres Maß} und im Falle der Gleichheit das \emph{Maß} \(f(A)\) der Menge \(A\) nennen. Die im vorigen Paragraphen erklärten Inhalte sollen von nun an mit \(\varphi_0(A)\), \(\psi_0(A)\), \(f_0(A)\) bezeichnet werden, wobei der Index 0 an \(f_0(A)\) indessen auch wegbleiben kann. Die Mengen, für die \(f(A)\) existiert, heißen \emph{meßbar} (im \Name{Lebesgue}schen Sinne).

An Stelle der Polygone treten, für die Bestimmung des äußeren Maßes, jetzt die Summen von Polygonfolgen, und zwar wollen wir hier Polygongebiete verwenden. Unter
\[G=\gS(\Pi_1,\Pi_2,\ldots)=\gS\Pi_n\]
verstehen wir die beschränkte Summe einer Folge \emph{aufsteigender} Polygongebiete \(\Pi_1\subseteqq\Pi_2\subseteqq\ldots\); eine solche Polygonsumme ist ein \emph{Gebiet}, wie umgekehrt jedes Gebiet sich als Summe der in ihm enthaltenen Dreiecksgebiete mit rationalen Eckpunkten, also als Summe einer Dreiecksfolge \(G=\gS(\Delta_1,\Delta_2,\ldots)\) und demnach, mit \(\Pi_n=\gS(\Delta_1,\penalty300 \Delta_2,\penalty300 \ldots,\penalty300 \Delta_n)\), als Summe einer aufsteigenden Folge von Polygongebieten darstellen läßt. Wir ordnen jener Polygonsumme die Zahl
\[g=\lim\pi_n=\lim f(\Pi_n)\]
zu, von der wir natürlich zunächst noch gar nicht wissen, ob sie bloß von der Menge \(G\) und nicht auch von der gewählten Summendarstellung abhängt. Wir definieren:

\emph{Das äußere Maß \(\varphi(A)\) ist die untere Schranke der \(g\) für alle die Menge \(A\) einschließenden Gebiete \(G\).}

\NFolio{409}Es ist also für \(G\supseteqq A\) stets \(g\geqq\varphi(A)\), während sich zu jedem positiven \(\varepsilon\) ein \(G\) mit
\[g<\varphi(A)+\varepsilon\]
angeben läßt.

Für \(A\supseteqq A'\) ist offenbar \(\varphi(A)\geqq\varphi(A')\).

Es ist stets
\[\varphi(A)\leqq\varphi_0(A),\]
das äußere Maß höchstens gleich dem äußeren Inhalt. Denn da \(\varphi_0(A)\) auch die untere Schranke aller \(f(\Pi)\) für \(\Pi\supseteqq A\) ist (\Go{de-K10-2}{§ 2} am Ende), so können wir ein \(\Pi\supseteqq A\) mit \(f(\Pi)<\varphi_0(A)+\varepsilon\) bestimmen; die Polygonsumme \(\gS(\Pi,\penalty300 \Pi,\penalty300 \Pi,\penalty300 \ldots)\) gibt dann \(f(\Pi)\geqq\varphi(A)\), also \(\varphi_0(A)+\varepsilon>\varphi(A)\) und damit die behauptete Ungleichung.

\emph{Für eine abgeschlossene Menge \(A\) ist \(\varphi(A)=\varphi_0(A)\).}

Denn bestimmen wir \(G\supseteqq A\) nach der \(\varepsilon\)-Bedingung. Die Menge \(A\) ist in \(\gS(\Pi_1,\Pi_2,\ldots)\), also nach dem \Name{Borel}schen Satze schon in einer endlichen Summe \(\gS(\Pi_1,\penalty300 \Pi_2,\penalty300 \ldots,\penalty300 \Pi_n)=\Pi_n\) enthalten, demnach
\[\varphi_0(A)\leqq\pi_n\leqq\lim\pi_n<\varphi(A)+\varepsilon,\]
also \(\varphi_0(A)\leqq\varphi(A)\) und in Verbindung mit der allgemeinen Formel das Gleichheitszeichen.

Insbesondere ist, für ein abgeschlossenes Polygon,
\[\varphi(P)=\varphi_0(P)=f(P)\]
gleich dem elementaren Inhalt.

Sind \(A_1\), \(A_2\) zwei Mengen mit der Summe \(A\) und dem Durchschnitt \(A'\), so schließen wir sie in zwei Gebiete
\[G_1=\gS\Pi_{1n},\quad G_2=\gS\Pi_{2n}\]
gemäß der \(\varepsilon\)-Bedingung ein und setzen
\[\begin{aligned}G&=\gS(G_1,G_2),\quad&G'&=\gD(G_1,G_2),\\\Pi_n&=\gS(\Pi_{1n},\Pi_{2n}),\quad&\Pi_n'&=\gD(\Pi_{1n},\Pi_{2n}).\end{aligned}\]
Dann ist
\[G=\gS\Pi_n,\quad G'=\gS\Pi_n';\]
die erste Formel ist evident, die zweite entsteht aus
\[G'=\gS\gD(\Pi_{1m},\Pi_{2n})\]
durch Weglassung derjenigen Summanden, die wegen des Aufsteigens der Folgen \(\Pi_{1n}\), \(\Pi_{2n}\) in den Summanden \(\Pi_n'\) enthalten sind.

Da nun die \(\Pi_n\), \(\Pi_n'\) wieder aufsteigende Folgen bilden, so ist nach der Symmetrieformel für die Inhalte der Polygongebiete
\[\begin{aligned}\varphi(A_1)+\varphi(A_2)+2\varepsilon&>\lim(\pi_{1n}+\pi_{2n})\\&=\lim(\pi_n+\pi_n')\\&\geqq\varphi(A)+\varphi(A'),\end{aligned}\] \NFolio{410}also gilt auch hier die \emph{Symmetrieformel der äußeren Maße}
\[\varphi(A)+\varphi(A')\leqq\varphi(A_1)+\varphi(A_2).\tag{1}\]

Wir zeigen wieder, daß in einem gewissen Fall das Gleichheitszeichen gilt. Wenn sich \(A_1\), \(A_2\) in Polygongebiete \(\Gamma_1\), \(\Gamma_2\) ohne gemeinsamen Punkt einschließen lassen, so schließe man \(A\) in ein Gebiet \(G=\gS\Pi_n\) gemäß der \(\varepsilon\)-Bedingung ein. Setzt man
\[\Pi_{1n}=\gD(\Pi_n,\Gamma_1),\quad\Pi_{2n}=\gD(\Pi_n,\Gamma_2),\]
so bilden diese Polygongebiete aufsteigende Folgen, deren Summen \(A_1\) und \(A_2\) einschließen; also ist
\[\varphi(A)+\varepsilon>\lim\pi_n\geqq\lim(\pi_{1n}+\pi_{2n})\geqq\varphi(A_1)+\varphi(A_2)\]
und demgemäß
\[\varphi(A)=\varphi(A_1)+\varphi(A_2).\]
Wenn \(A_1\) in einem abgeschlossenen Polygon \(P\) liegt, mit dem \(A_2\) keinen Punkt gemein hat (\(A_1\subseteqq P\), \(A_2\subseteqq E-P\)), so gilt diese Formel auch noch. Denn die Menge \(B=\gD(A_1,P_r)\) der Punkte von \(A_1\), die auf dem Rande von \(P\) liegen, hat den äußeren Inhalt 0 und erst recht das äußere Maß 0; nach (1) ist \(\varphi(A)\leqq\varphi(A-B)+\varphi(B)=\varphi(A-B)\), also \(\varphi(A-B)=\varphi(A)\) und ebenso \(\varphi(A_1-B)=\varphi(A_1)\). Die Menge \(A_1-B=\gD(A_1,P_i)\) liegt in dem Polygongebiet \(P_i\), \(A_2\) in dem dazu fremden Polygongebiet \(\Delta-P\), wenn \(\Delta\) ein Dreiecksgebiet \(\supseteqq P+A_2\) ist, also ist
\[\begin{aligned}\varphi(A-B)&=\varphi(A_1-B)+\varphi(A_2),\\\varphi(A)&=\varphi(A_1)+\varphi(A_2).\end{aligned}\]
Hieraus folgt nun genau wie in \Go{de-K10-2}{§ 2}, daß der Ausdruck
\[\psi(A)=\varphi(P)-\varphi(P-A),\]
wenn \(P\) ein abgeschlossenes Polygon über \(A\) ist, von \(P\) unabhängig ist; wir nennen ihn das \emph{innere Maß} von \(A\). Die Vergleichung mit dem inneren Inhalt
\[\psi_0(A)=\varphi_0(P)-\varphi_0(P-A),\]
wobei \(\varphi(P)=\varphi_0(P)\) und \(\varphi(P-A)\leqq\varphi_0(P-A)\), gibt \(\psi(A)\geqq\psi_0(A)\); das innere Maß ist mindestens gleich dem inneren Inhalt. Nach (1) ist ferner \(\psi(A)\leqq\varphi(A)\), sodaß zwischen den vier definierten Zahlen die Beziehung
\[\psi_0(A)\leqq\psi(A)\leqq\varphi(A)\leqq\varphi_0(A)\]
besteht. Danach existiert das Maß jedenfalls, wenn der Inhalt existiert, und alle im \Name{Peano-Jordan}schen Sinne meßbaren Mengen sind es auch im \Name{Lebesgue}schen Sinne; wogegen das Umgekehrte, wie wir sehen werden, nicht der Fall ist, der Kreis der meßbaren Mengen also durch die \Name{Lebesgue}sche Maßbestimmung wirklich erweitert wird.

\NFolio{411}Wörtlich wie in \Go{de-K10-2}{§ 2} beweist man auch die \emph{Symmetrieformel der inneren Maße}
\[\psi(A)+\psi(A')\geqq\psi(A_1)+\psi(A_2)\tag{2}\]
und die Summenformeln
\[\left\{\begin{aligned}\varphi(A_1+A_2)&\leqq\varphi(A_1)+\varphi(A_2)\\\varphi(A_1+A_2)&\geqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\leqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\geqq\psi(A_1)+\psi(A_2)\end{aligned}\right.\tag{3}\]
da dies alles ja, unabhängig von der Bedeutung von \(\varphi(A)\), nur auf der Symmetrieformel (1) und der Definitionsformel von \(\psi(A)\) beruht. \emph{Summe, Durchschnitt und Differenz zweier meßbarer Mengen ist wieder meßbar; die meßbaren Mengen bilden einen Körper.}

Aber jetzt kommt etwas Neues hinzu: die meßbaren Mengen bilden ein \(\sigma\)-System (wenigstens in dem Sinne, daß die \emph{beschränkte} Summe einer Folge meßbarer Mengen wieder meßbar ist) und ein \(\delta\)-System. Es gilt nämlich:

\emph{Ist \(A=\gS A_m\) die Summe einer aufsteigenden Folge \(A_1\subseteqq A_2\subseteqq\ldots\), so ist}
\[\varphi(A)=\lim\varphi(A_m).\tag{4}\]
Zunächst ist jedenfalls \(\varphi(A)\geqq\varphi(A_m)\), also \(\varphi(A)\geqq\lim\varphi(A_m)\). Schließen wir nun \(A_m\) in ein Gebiet \(G_m=\gS(\Pi_{m1},\Pi_{m2},\ldots)\) mit
\[g_m=\lim_n\pi_{mn}<\varphi(A_m)+\varepsilon\]
ein. Wir behaupten, daß die Mengen \(\Pi_{mn}\) nicht nur mit dem Index \(n\), sondern auch mit dem Index \(m\) aufsteigend (\(\Pi_{1n}\subseteqq\Pi_{2n}\subseteqq\ldots\)) gewählt werden können. Nachdem \(G_1\) gewählt ist, schließe man \(A_2\) in \(G_2\) mit der Ungleichung
\[g_2<\varphi(A_2)+[\varphi(A_1)+\varepsilon-g_1]\]
ein und setze wieder
\[G=\gS(G_1,G_2),\quad G'=\gD(G_1,G_2)\]
usw. wie beim Beweise der Symmetrieformel (1). Dabei ist
\[G\supseteqq\gS(A_1,A_2)=A_2,\quad G'\supseteqq\gD(A_1,A_2)=A_1,\]
also
\[\begin{aligned}g+\varphi(A_1)&\leqq g+g'=g_1+g_2\\&<\varphi(A_1)+\varphi(A_2)+\varepsilon,\\g&<\varphi(A_2)+\varepsilon.\end{aligned}\]
Das Gebiet \(G=\gS\Pi_n\) mit \(\Pi_n=\gS(\Pi_{1n},\Pi_{2n})\) erfüllt also die Forderungen, die wir an \(G_2\) stellen wollten: es schließt \(A_2\) ein mit \(g<\varphi(A_2)+\varepsilon\) und es ist \(\Pi_{1n}\subseteqq\Pi_n\). Ändern wir die Bezeichnung \NFolio{412}und nennen \(G\) jetzt \(G_2\), so ist \(g_2<\varphi(A_2)+\varepsilon\) und \(\Pi_{1n}\subseteqq\Pi_{2n}\). Verfahren wir mit \(G_3\) gegenüber \(G_2\), wie wir mit \(G_2\) gegenüber \(G_1\) verfahren sind, und setzen dies fort, so ist die obige Behauptung bewiesen.

Die Summe aller \(G_m\) läßt sich nunmehr unter Fortlassung entbehrlicher Summanden in der Gestalt
\[G=\gS G_m=\gS\Pi_{mn}=\gS\Pi_{mm}\]
schreiben, wo die \(\Pi_{mm}\) wieder eine aufsteigende Folge bilden. Man hat
\[\pi_{mm}\leqq\lim_n\pi_{mn}<\varphi(A_m)+\varepsilon\]
und wegen \(A\subseteqq G\)
\[\varphi(A)\leqq\lim\pi_{mm}\leqq\lim\varphi(A_m)+\varepsilon,\]
also \(\varphi(A)\leqq\lim\varphi(A_m)\) und in Verbindung mit der umgekehrten Ungleichung die behauptete Gleichung (4). Der Beweis ist, wie man sieht, wieder einmal ein „Diagonalverfahren“, das eine Doppelfolge in eine einfache Folge umwandelt.

Für die inneren Maße unserer Mengen gilt \(\psi(A)\geqq\psi(A_m)\) und
\[\psi(A)\geqq\lim\psi(A_m);\]
hier ist das Ungleichheitszeichen im allgemeinen nicht entbehrlich, wie wir aus einem Beispiel (\Go{de-f-419}{S. 419}) sehen werden. Sind nun die Mengen \(A_m\) meßbar, so folgt
\[\varphi(A)=\lim f(A_m)\leqq\psi(A)\]
und daraus die Meßbarkeit von \(A\) nebst \(f(A)=\lim f(A_m)\).

Durch Komplementbildung in bezug auf ein Polygon oder eine meßbare Menge gewinnt man den dualistischen Satz:

\emph{Ist \(A=\gD A_m\) der Durchschnitt einer absteigenden Folge \(A_1\supseteqq A_2\supseteqq\ldots\), so ist}
\[\psi(A)=\lim\psi(A_m).\tag{5}\]
Gleichzeitig ist
\[\varphi(A)\leqq\lim\varphi(A_m),\]
woraus man wieder im Falle der Meßbarkeit der Mengen \(A_m\) die Meßbarkeit von \(A\) nebst \(f(A)=\lim f(A_m)\) folgert. Also:

\emph{Die} (beschränkte) \emph{Summe und der Durchschnitt einer Folge meßbarer Mengen ist meßbar.}

Dieser Satz bezeichnet den großen Fortschritt der \Name{Lebesgue}schen Maßbestimmung gegenüber der \Name{Peano-Jordan}schen Inhaltsbestimmung.

Jedes Gebiet ist meßbar, denn \(G=\gS\Pi_n\) ist Summe einer Folge meßbarer Mengen (Polygongebiete). Zugleich ist, bei aufsteigenden \(\Pi_n\), \(f(G)=\lim f(\Pi_n)\); die zuvor benutzten Zahlen \(g\) stellen sich also \NFolio{413}als die Maße der betreffenden Gebiete heraus, und das äußere Maß \(\varphi(A)\) ist die untere Schranke der Maße der \(A\) einschließenden Gebiete.

Jede abgeschlossene Menge \(F\) ist meßbar, denn in bezug auf ein einschließendes Dreiecksgebiet ist das Komplement \(\Delta-F=G\) ein Gebiet, \(F\) eine Differenz von Gebieten. Man erkennt auch auf gleiche Weise, daß die abgeschlossenen Mengen mit den Durchschnitten \(\gD P_n\) absteigender Folgen abgeschlossener Polygone identisch sind, daß, für \(F=\gD P_n\), \(f=f(F)=\lim p_n=\lim f(P_n)\) ist, und daß das innere Maß \(\psi(A)\) die obere Schranke der Zahlen \(f\) für \(F\subseteqq A\) oder die obere Schranke der Maße der in \(A\) enthaltenen abgeschlossenen Mengen ist.

Für eine abgeschlossene Menge hatten wir \(f(F)=\varphi(F)=\varphi_0(F)\) gefunden, das Maß gleich dem äußeren Inhalt; schließen wir ein Gebiet \(G\) in ein \(D\) ein, so daß \(D-G=F\) abgeschlossen ist, so ist \(f(G)=f(D)-\varphi_0(F)=\psi_0(G)\), das Maß eines Gebietes gleich dem inneren Inhalt. Wir erhalten also folgende übersichtliche Zusammenstellung (\Name{Young}):

äußerer Inhalt \(=\) untere Schranke der Inhalte der einschließenden Polygone,

innerer Inhalt \(=\) obere Schranke der Inhalte der eingeschlossenen Polygone,

äußeres Maß \(=\) untere Schranke der inneren Inhalte der einschließenden Gebiete,

inneres Maß \(=\) obere Schranke der äußeren Inhalte der eingeschlossenen abgeschlossenen Mengen.

Zu den meßbaren Mengen gehören ferner alle die, die aus den \(F\) und \(G\) durch Summen- und Durchschnittsbildung von Folgen entstehen, also die \Name{Borel}schen (oder, wie man auch sagt, im \Name{Borel}schen Sinne meßbaren) Mengen \(F_\sigma\), \(G_\delta\), \(F_{\sigma\delta}\), \(G_{\delta\sigma}\), \(\ldots\).

Eine abzählbare Menge hat, als Summe einer aufsteigenden Folge endlicher Mengen, das Maß Null. Die Menge der rationalen Punkte im Einheitsquadrat hat das Maß 0, die der irrationalen das Maß 1; beide Mengen sind im \Name{Lebesgue}schen, nicht aber im \Name{Peano-Jordan}schen Sinne meßbar.

Jede Menge \(A\) kann von oben her genau durch eine Menge \(G_\delta\supseteqq A\), von unten her genau durch eine Menge \(F_\sigma\subseteqq A\) approximiert werden, d. h. so daß
\[\varphi(A)=f(G_\delta),\quad\psi(A)=f(F_\sigma).\]
Denn wählt man ein \(G_n\supseteqq A\) mit \(f(G_n)<\varphi(A)+\frac{1}{n}\), so hat der Durchschnitt \(G_\delta\) dieser Gebietsfolge das Maß \(\varphi(A)\); analog ist \(F_\sigma\) zu bilden.

\NFolio{414}Eine Menge mit positivem inneren Maß ist von der Mächtigkeit des Kontinuums, da das approximierende \(F_\sigma\) weder endlich noch abzählbar sein kann (\Go{de-f-321}{S. 321}).

Da \(A_\alpha-A_i=A_g\) die \emph{Grenze} von \(A\) und abgeschlossen ist, so hat man
\[\begin{aligned}\varphi_0(A)&=\varphi_0(A_\alpha)=f(A_\alpha),\\\psi_0(A)&=\psi_0(A_i)=f(A_i),\\\varphi_0(A)-\psi_0(A)&=f(A_g)=\varphi_0(A_g);\end{aligned}\]
der Unterschied zwischen dem äußeren und inneren Inhalt von \(A\) ist das Maß oder der äußere Inhalt der Grenze von \(A\). Eine Menge hat Inhalt, wenn ihre Grenze das Maß oder den Inhalt Null hat.

Ist \(F\) abgeschlossen und \(A\subseteqq F\) höchstens abzählbar, so ist
\[\varphi_0(F)=f(F)=f(F-A)\leqq\varphi_0(F-A)\leqq\varphi_0(F),\]
also \(\varphi_0(F)=\varphi_0(F-A)\). Der äußere Inhalt einer \emph{abgeschlossenen} Menge wird durch Weglassung von endlich oder abzählbar vielen Punkten nicht geändert, ist also (wie der innere Inhalt) dem äußeren Inhalt aller Ableitungen und des Kernes gleich.

Für die (beschränkte) Summe \(S=\gS(A_1,A_2,\ldots)\) einer beliebigen Mengenfolge gilt, weil \(S\) die Summe der aufsteigenden Folge von Mengen \(\gS(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_n)\) ist,
\[\begin{aligned}\varphi(S)&=\lim\varphi\left(\gS(A_1,A_2,\ldots,A_n)\right)\\&\leqq\lim[\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)],\end{aligned}\]
\[\varphi(S)\leqq\varphi(A_1)+\varphi(A_2)+\ldots,\tag{6}\]
welche Formel natürlich nur bei Konvergenz der rechten Seite einen Sinn hat. Für \emph{paarweise fremde} Mengen \(A_n\) gilt außerdem
\[\begin{aligned}\psi(S)&\geqq\lim\psi(A_1+A_2+\ldots+A_n)\\&\geqq\lim[\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n)],\end{aligned}\]
\[\psi(S)\geqq\psi(A_1)+\psi(A_2)+\ldots.\tag{7}\]
Also im Falle meßbarer Mengen \(A_n\)
\[f(A_1+A_2+\ldots)=f(A_1)+f(A_2)+\ldots.\]

Ferner hat man im allgemeinen Falle für den oberen und unteren Limes der Mengenfolge (\Go{de-f-21}{S. 21})
\[M=\Limsup A_n=\gD(S_1,S_2,\ldots),\quad L=\Liminf A_n=\gS(D_1,D_2,\ldots)\]
mit
\[S_n=\gS(A_n,A_{n+1},\ldots),\quad D_n=\gD(A_n,A_{n+1},\ldots),\]
also, da die \(S_n\) eine absteigende, die \(D_n\) eine aufsteigende Folge bilden,
\[\psi(M)=\lim\psi(S_n),\quad\varphi(L)=\lim\varphi(D_n).\]
Ist z. B. \(M=0\) oder vom innern Maße Null, so folgt \(\lim\psi(S_n)=0\) und erst recht \(\lim\psi(A_n)=0\).

\NFolio{415}Wir fragen noch, wann die Ungleichungen für das äußere und innere Maß einer Summe in Gleichungen übergehen. Nennen wir den Durchschnitt von \(A\) mit einer meßbaren Menge eine \emph{in \(A\) meßbare Menge}; dieser Begriff der relativen Meßbarkeit ist ein Analogon der relativen Abgeschlossenheit und anderer Relativbegriffe. Ist nun \(M\) eine meßbare Menge, \(D=\gD(A,M)\) in \(A\) meßbar und \(S=\gS(A,M)=M+(A-D)\), so ist nach Symmetrie- und Summenformeln
\[\begin{aligned}\varphi(A)+\varphi(M)&\geqq\varphi(D)+\varphi(S)\\&\geqq\varphi(D)+\varphi(A-D)+\psi(M),\end{aligned}\]
also, wegen der Meßbarkeit von \(M\), \(\varphi(A)\geqq\varphi(D)+\varphi(A-D)\) und schließlich
\[\varphi(A)=\varphi(D)+\varphi(A-D),\]
ebenso
\[\psi(A)=\psi(D)+\psi(A-D).\]
Daraus folgt:

\emph{Wird \(A=A_1+A_2+\ldots\) in endlich oder abzählbar viele, paarweise fremde, in \(A\) meßbare Mengen \(A_n\) zerlegt, so ist}
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\ldots,\\\psi(A)&=\psi(A_1)+\psi(A_2)+\ldots.\end{aligned}\]
Ist nämlich \(A_n=\gD(A,M_n)\) in \(A\) meßbar, so hat man zunächst
\[\varphi(A)=\varphi(A_1)+\varphi(A-A_1),\]
sodann, weil \(A_2=\gD(A-A_1,A_2)=\gD(A-A_1,M_2)\) auch in \(A-A_1\) meßbar ist,
\[\varphi(A-A_1)=\varphi(A_2)+\varphi(A-A_1-A_2),\]
und so fortfahrend für \(B_n=A_1+A_2+\ldots+A_n\):
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)+\varphi(A-B_n),\\\psi(A)&=\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n)+\psi(A-B_n).\end{aligned}\]
Daraus folgt die Behauptung für endlich viele Summanden; für abzählbar viele schließt man einerseits
\[\varphi(A)\geqq\varphi(A_1)+\varphi(A_2)+\ldots\]
und in Verbindung mit (6) das Gleichheitszeichen, andererseits
\[\psi(A)=\psi(A_1)+\psi(A_2)+\ldots,\]
da die absteigende Folge der \(A-B_n\) den Durchschnitt 0 hat und nach (5) \(\lim\psi(A-B_n)=0\) ist.

Ein Teil dieses Satzes ist umkehrbar: \emph{wenn}
\[\varphi(A)=\varphi(A_1)+\varphi(A_2)+\ldots,\]
\emph{so sind die Mengen \(A_n\) in \(A\) meßbar.}

\NFolio{416}Handelt es sich zunächst um zwei Summanden, \(A=A_1+A_2\), so gibt es nach \Go{de-f-413}{S. 413} eine meßbare Menge (z. B. ein \(G_\delta\)) \(M_1\supseteqq A_1\) mit \(f(M_1)=\varphi(A_1)\) und ebenso ein \(M_2\supseteqq A_2\) mit \(f(M_2)=\varphi(A_2)\). Setzt man wieder \(M=\gS(M_1,M_2)\), \(M'=\gD(M_1,M_2)\), so ist
\[\varphi(A)=f(M_1)+f(M_2)=f(M)+f(M')\geqq\varphi(A)+f(M'),\]
also \(f(M')=0\), \(M'\) und seine Teilmengen haben das Maß Null. Danach ist \(\gD(M_1,A_2)\subseteqq\gD(M_1,M_2)\) vom Maße 0 und
\[A_1=\gD(A-A_2,M_1)=\gD\left(A,M_1-\gD(M_1,A_2)\right)\]
der Durchschnitt von \(A\) mit einer meßbaren Menge.

Handelt es sich um beliebig viele Summanden, so folgt aus der vorausgesetzten Gleichung nach den Summenformeln
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\varphi(A_3)+\ldots\\&\geqq\varphi(A_1)+\varphi(A_2+A_3+\ldots)\geqq\varphi(A),\end{aligned}\]
also \(\varphi(A)=\varphi(A_1)+\varphi(A-A_1)\), demnach die relative Meßbarkeit von \(A_1\) und jedem \(A_n\).

Hiernach zieht die Gleichung \(\varphi(A)=\sum\varphi(A_n)\) die Gleichung \(\psi(A)=\sum\psi(A_n)\) nach sich, während das Umgekehrte nicht gilt (vgl. \Go{de-f-419}{S. 419}).

Um nachträglich auch die \emph{unbeschränkten} Mengen (die man auch von vornherein durch geeignete Modifikationen hätte berücksichtigen können) in den Kreis der Betrachtung zu ziehen, definieren wir für eine beliebige Menge \(A\) die Zahlen \(\varphi_0(A)\), \(\psi_0(A)\), \(\varphi(A)\), \(\psi(A)\) als obere Schranken der Zahlen \(\varphi_0(B)\), \(\psi_0(B)\), \(\varphi(B)\), \(\psi(B)\) für alle in \(A\) enthaltenen beschränkten Mengen \(B\), vorausgesetzt, daß diese oberen Schranken existieren (d. h. endlich sind). Wird die Ebene als Summe \(E=\gS E_n\) einer aufsteigenden Folge beschränkter Mengen \(E_n\) dargestellt, derart, daß zu jeder beschränkten Menge ein sie einschließendes \(E_n\) existiert (z. B. als Summe konzentrischer Kreisflächen mit den Radien \(n\)), so ist, mit \(A_n=\gD(A,E_n)\), \(A=\gS A_n\) und man sieht leicht, daß die Gleichungen
\[\varphi_0(A)=\lim\varphi_0(A_n)\]
usw. bestehen, vorausgesetzt, daß die Grenzwerte rechterhand existieren. Alles Bisherige, Symmetrieformeln, Summenformeln usw., überträgt sich damit fast ohne Änderung auf diejenigen unbeschränkten Mengen, deren äußere Inhalte resp. Maße existieren.

Wir bemerken noch, daß manche Theoreme über das Maß von Punktmengen vielleicht ein vertrauteres Gesicht zeigen, wenn man sie in der Sprache der \emph{Wahrscheinlichkeitsrechnung} ausdrückt. Wenn zwei Mengen \(P\) und \(M\) meßbar, \(M\) insbesondere von positivem Maß ist, so kann man, für \(P\subseteqq M\), den Quotienten \(f(P):f(M)\) oder, \NFolio{417}im allgemeinen Falle, den Quotienten \(f\left(\gD(P,M)\right):f(M)\) als \emph{Wahrscheinlichkeit} dafür definieren, daß ein Punkt von \(M\) der Menge \(P\) angehöre. Betrachten wir nur Teilmengen einer festen Menge \(M\), die das Maß 1 hat, so ist \(f(P)=p\) die Wahrscheinlichkeit, daß ein Punkt der Menge \(P\) angehöre. Ist \(P=\gS(P_1,P_2)\), \(P'=\gD(P_1,P_2)\), so ist \(p+p'=p_1+p_2\); \(p\) ist die Wahrscheinlichkeit, daß ein Punkt zu \(P_1\) oder \(P_2\) gehöre, \(p'\) die Wahrscheinlichkeit, daß ein Punkt sowohl zu \(P_1\) als zu \(P_2\) gehöre. Wenn \(P_1\), \(P_2\) keinen Punkt gemein haben, so ist \(p=p_1+p_2\). Ferner ist \(p'=p_1\cdot\frac{p'}{p_1}\) (für \(p_1>0\)); die Wahrscheinlichkeit, daß ein Punkt gleichzeitig zu \(P_1\) und \(P_2\) gehöre, ist die Wahrscheinlichkeit, daß er zu \(P_1\) gehöre, multipliziert mit der, daß ein Punkt von \(P_1\) zu \(P_2\) gehöre. Die für sogenannte „unabhängige“ Ereignisse gültige Formel \(p'=p_1p_2\) ist natürlich hier im allgemeinen nicht richtig. Auch versteht es sich von selbst, daß bei dieser (im ganzen überhaupt willkürlichen) Definition die Wahrscheinlichkeit 0 nicht der Ausdruck der Unmöglichkeit und die Wahrscheinlichkeit 1 nicht der der Gewißheit ist; denn 0 ist die Wahrscheinlichkeit, daß ein Punkt einer Menge vom Maße Null (die noch von der Mächtigkeit des Kontinuums sein kann) angehöre.

\UnitStart{K10-4}{2}{§ 4. Beispiele und Anwendungen}{0}
\SecTitle{§ 4. Beispiele und Anwendungen.}
I. \emph{Lineare Gebiete und abgeschlossene Mengen.} Das Maß eines linearen beschränkten Gebietes \(G\supset 0\) ist sehr einfach zu bestimmen; \(G\) ist eine Summe (\Go{de-f-330}{S. 330}) von endlich oder abzählbar vielen zusammenhängenden Gebieten, d. h. offenen Intervallen (\(a<x<b\)), und bezeichnet \(\delta=b-a\) die Länge eines solchen Intervalls \(\Delta=[a,b]\), so ist
\[G=\Delta_1+\Delta_2+\ldots,\quad f(G)=\delta_1+\delta_2+\ldots.\]
Das Maß einer beschränkten abgeschlossenen Menge \(F\) erhält man durch Komplementbildung; man schließe \(F\) in ein offenes Intervall \(\Delta\) ein, dann ist \(\Delta-F=G\) ein Gebiet und \(f(F)=\delta-f(G)\).

Stellt man \(G=\gS(\Delta_1,\Delta_2,\ldots)\) als Summe von Intervallen dar, die nicht paarweise fremd sind, so ist \(f(G)\leqq\delta_1+\delta_2+\ldots\).

Wir wissen bereits, \emph{daß ein} z. B. in der Einheitsstrecke \(\Delta(0<x<1)\) \emph{dichtes Gebiet beliebig kleines Maß haben kann}; ist \(R=\{r_1,r_2,\ldots\}\) eine abzählbare in \(\Delta\) dichte Menge, etwa die der rationalen Zahlen zwischen 0 und 1, und wählt man zu \(r_n\) ein einschließendes Intervall \(\Delta_n\subseteqq\Delta\), so hat das in \(\Delta\) dichte Gebiet \(G=\gS\Delta_n\) ein Maß \(f(G)\leqq\sum\delta_n\), und diese Summe kann man konvergent und beliebig klein wählen. Ist \(D(0\leqq x\leqq 1)\) die abgeschlossene Einheitsstrecke, so ist die abgeschlossene Menge \NFolio{418}\(F=D-G\) in \(D\) \emph{nirgendsdicht} und hat doch ein der Zahl 1 beliebig nahe kommendes Maß. Das Maß \(f(G)=\psi_0(G)\) ist der innere Inhalt von \(G\), das Maß \(f(F)=\varphi_0(F)\) der äußere Inhalt von \(F\), während der äußere Inhalt \(\varphi_0(G)=1\) und der innere Inhalt \(\psi_0(F)=0\) ist.

Die \Name{Cantor}sche nirgendsdichte perfekte Menge \(F\), bestehend aus denjenigen Zahlen in \(D\), die eine triadische Entwicklung ohne Einsen haben (\Go{de-f-254}{S. 254}), hat das Maß Null; das Gebiet \(G=D-F\) ist nämlich die Summe paarweise fremder Intervalle, deren eins die Länge \(\frac{1}{3}\), zwei die Länge \(\frac{1}{9}\), vier die Länge \(\frac{1}{27}\) usw. haben, und hat das Maß \(\frac{1}{3}\{1+\frac{2}{3}+(\frac{2}{3})^2+\ldots\}=1\). Man kann die Konstruktion leicht so abändern, daß \(F\) ein positives Maß erhält. Ist z. B.
\[G=\left[\frac{1}{3},\frac{2}{3}\right]+\left[\frac{4}{27},\frac{5}{27}\right]+\left[\frac{22}{27},\frac{23}{27}\right]+\ldots,\]
d. h. entsteht \(G\) so, daß man das mittlere Drittel der Einheitsstrecke, von den verbleibenden Strecken die mittleren Neuntel, dann die mittleren \(27^{\text{tel}}\) nimmt usw., so ist
\[f(G)=\frac{1}{3}+\frac{2}{3}\frac{1}{9}+\frac{2\cdot 8}{3\cdot 9}\frac{1}{27}+\frac{2\cdot 8\cdot 26}{3\cdot 9\cdot 27}\frac{1}{81}+\ldots<\frac{1}{3}+\frac{1}{9}+\frac{1}{27}+\ldots=\frac{1}{2};\]
\(G\) ist in \(D\) dicht und die verbleibende nirgendsdichte perfekte Menge \(F=D-G\) hat ein Maß \(>\frac{1}{2}\).

Zu der \Name{Cantor}schen perfekten Menge \(F\) vom Maße Null ist noch zu bemerken: alle Teilmengen von \(F\) haben natürlich auch das Maß Null, und da \(F\) von der Mächtigkeit \(\aleph\) des Kontinuums ist, so ist das System dieser Teilmengen von der Mächtigkeit \(2^{\aleph}\). \emph{Es gibt also ebensoviele \((2^{\aleph})\) meßbare Mengen wie Mengen überhaupt.}

\emph{Andererseits gibt es auch \(2^{\aleph}\) unmeßbare Mengen.} Wir hatten (\Go{de-f-402}{S. 402}) die Einheitsstrecke \(A\) derart in
\[A=\sum A_m=\ldots+A_{-1}+A_0+A_1+\ldots\]
gespalten, daß die \(A_m\) paarweise zerlegungsgleich (bei Aufwickelung von \(A\) auf eine Kreisperipherie unmittelbar kongruent) waren. Es ist leicht einzusehen, daß alle diese Mengen dasselbe äußere und dasselbe innere Maß haben müssen; z. B. war \(A_0=B_0+C_0\), \(A_1=B_1+C_1\), \(B_0\) mit \(B_1\) und \(C_0\) mit \(C_1\) kongruent, überdies waren \(B_0\) und \(C_0\) in \(A_0\) \emph{relativ meßbar}, nämlich Durchschnitte von \(A_0\) mit (einseitig begrenzten) Intervallen, ebenso \(B_1\) und \(C_1\) in \(A_1\) meßbar. Demnach ist
\[\varphi(A_1)=\varphi(B_1)+\varphi(C_1)=\varphi(B_0)+\varphi(C_0)=\varphi(A_0),\]
ebenso \(\psi(A_1)=\psi(A_0)\). Die Mengen \(A_m\) sind unmeßbar; wegen \(1=f(A)\geqq\sum\psi(A_m)\) ist ihr inneres Maß Null; das äußere ist positiv, da sonst \(f(A)\leqq\sum\varphi(A_m)\) ebenfalls verschwinden würde. Eine dieser Mengen, \(A_0\), erhielt man, indem man aus \(\aleph\) paarweise fremden, \NFolio{419}abzählbaren Mengen, den damaligen \(P_x\), je einen Punkt auswählte, und diese Wahl ist auf \(\aleph_0^{\aleph}=2^{\aleph}\) Weisen möglich.

Auch die Mengen \(A_{m+1}+A_{m+2}+\ldots+A_{m+n}\) sind, bei festgehaltener natürlicher Zahl \(n\), paarweise in derselben Art wie oben zerlegungsgleich (auf dem Kreise kongruent) und haben dasselbe äußere wie dasselbe innere Maß; das letztere ergibt sich wieder \(=0\). Es ist also
\[\psi(A_1+A_2+\ldots+A_n)=\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n),\]
während die Gleichung
\[\varphi(A_1+A_2+\ldots+A_n)=\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)\]
jedenfalls von einem gewissen \(n\) ab nicht mehr richtig sein kann, da die linke Seite \(\leqq 1\) bleibt (vgl. \Go{de-f-416}{S. 416}).

Setzt man noch
\[P_n=A_0+A_1+A_{-1}+\ldots+A_n+A_{-n},\]
so ist \(A=\gS(P_1,P_2,\ldots)\) Summe einer aufsteigenden Mengenfolge und demnach konvergiert \(\varphi(P_n)\) nach \(\varphi(A)=1\), während \(\psi(P_n)=0\) nicht nach \(\psi(A)=1\) konvergiert. Entsprechend kann man eine absteigende Folge von Mengen bilden, deren äußeres Maß nicht nach dem des Durchschnitts konvergiert (vgl. \Go{de-f-412}{S. 412}).

Auf Grund der drei ersten \Name{Lebesgue}schen Postulate (\Go{de-f-401}{S. 401}) wäre den Mengen \(A_m\) der Inhalt Null zuzuschreiben; man sieht, daß die Tragweite dieser Forderungen noch durchaus nicht erschöpft ist und die Frage nach einer etwaigen, noch weitere Mengen umfassenden Inhaltsbestimmung offen bleibt.

II. \emph{Mengen dyadischer Brüche.} Betrachten wir eine irrationale\Fn{Wir beschränken uns auf diese wegen der Eindeutigkeit der dyadischen Entwicklung; natürlich würde es auch genügen, die dyadisch rationalen Zahlen auszuschließen oder unter deren beiden dyadischen Entwicklungen eine zu bevorzugen.} Zahl \(x\) zwischen 0 und 1 und entwickeln sie in einen dyadischen Bruch:
\[x=\frac{x_1}{2}+\frac{x_2}{2^2}+\frac{x_3}{2^3}+\ldots=(x_1,x_2,x_3,\ldots)\quad(x_n=0,1).\]
Unter den \(n\) ersten Ziffern mögen sich \(p\) Nullen und \(q=n-p\) Einsen befinden. Dann gilt der Satz (E. \Name{Borel}):

\emph{Die Menge der \(x\), für die \(\lim\frac{p}{n}=\frac{1}{2}\), hat das Maß 1.}

Oder: das Komplement, d. h. die Menge derjenigen \(x\), für die \(\frac{p}{n}\) entweder überhaupt nicht oder nicht nach \(\frac{1}{2}\) konvergiert, hat das Maß 0. Es besteht also die Wahrscheinlichkeit 1 dafür, daß \NFolio{420}die dyadische Entwicklung von \(x\) asymptotisch ebensoviele Nullen wie Einsen aufweise.

Dieser Satz ist merkwürdig. Auf der einen Seite erscheint er als plausible Übertragung des „Gesetzes der großen Zahlen“ ins Unendliche; andererseits ist doch die Existenz eines Limes für eine Zahlenfolge, noch dazu eines vorgeschriebenen Limes, ein sehr spezieller Fall, den man a priori für äußerst unwahrscheinlich halten sollte.

Um den Satz zu beweisen, bemerken wir zunächst: die Menge der \(x\), deren Entwicklung mit \(n\) gegebenen Ziffern \(a_1\), \(a_2\), \(\ldots\), \(a_n\) beginnt, ist offenbar die Menge der irrationalen Punkte der Strecke
\[\frac{a_1}{2}+\ldots+\frac{a_n}{2^n}<x<\frac{a_1}{2}+\ldots+\frac{a_n+1}{2^n},\]
hat also das Maß \(\frac{1}{2^n}\) (die Menge der rationalen Punkte kommt, als vom Maße 0, nicht in Betracht). Die Menge der \(x\), für die unter den \(n\) ersten Ziffern \(p\) Nullen und \(q\) Einsen vorhanden sind, setzt sich aus \(\binom{n}{p}=\frac{n!}{p!q!}\) solchen paarweise fremden Strecken zusammen und hat also das Maß \(\binom{n}{p}\frac{1}{2^n}\).

Ferner sei \(\varepsilon\) eine positive Zahl und \(M(n,\varepsilon)\) die Menge derjenigen \(x\), für die \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\). Das Maß dieser Menge, die sich immer noch aus einer endlichen Anzahl der zuvor betrachteten Mengen zusammensetzt, ist
\[m(n,\varepsilon)=\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n},\]
die Summe \(\overset{*}{\sum}\) über diejenigen \(p\) erstreckt, wo \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\).

Um diese Zahl elementar abzuschätzen, wenden wir auf die für beliebige \(x\), \(y\) geltende Identität
\[\sum\binom{n}{p}x^py^q=(x+y)^n\]
(wo die Summe über alle \(p=0,\penalty300 1,\penalty300 \ldots,\penalty300 n\) zu erstrecken ist und \(q=n-p\)), wiederholt den Differentiationsprozeß \(x\frac{\partial}{\partial x}-y\frac{\partial}{\partial y}\) an. Setzen wir
\[u=x+y,\quad v=x-y,\]
so folgt
\[\begin{aligned}&\sum\binom{n}{p}x^py^q=u^n,\\&\sum\binom{n}{p}(p-q)x^py^q=nu^{n-1}v,\\&\sum\binom{n}{p}(p-q)^2x^py^q=nu^n+n(n-1)u^{n-2}v^2,\end{aligned}\]
\NFolio{421}\[\begin{aligned}\sum\binom{n}{p}(p-q)^3x^py^q&=n(3n-2)u^{n-1}v+n(n-1)(n-2)u^{n-3}v^3,\\\sum\binom{n}{p}(p-q)^4x^py^q&=n(3n-2)u^n+n(n-1)(6n-8)u^{n-2}v^2\\&\quad+n(n-1)(n-2)(n-3)u^{n-4}v^4.\end{aligned}\]
Also für \(x=y=\frac{1}{2}\)
\[\sum\binom{n}{p}(p-q)^4\frac{1}{2^n}=3n^2-2n<3n^2\]
oder
\[\sum\binom{n}{p}\frac{1}{2^n}\left(\frac{p}{n}-\frac{1}{2}\right)^4<\frac{3}{16}\frac{1}{n^2}.\]
Hieraus folgt
\[\begin{gathered}\frac{3}{16}\frac{1}{n^2}>\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n}\left(\frac{p}{n}-\frac{1}{2}\right)^4\geqq\varepsilon^4\cdot\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n},\\m(n,\varepsilon)<\frac{3}{16\varepsilon^4}\cdot\frac{1}{n^2}.\end{gathered}\]
Sodann sei \(M(\varepsilon)=\Limsup_n M(n,\varepsilon)\) die Menge der \(x\), für die \emph{unendlich oft} \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\). Es ist also
\[\begin{gathered}M(\varepsilon)=\gD\left(S(1,\varepsilon),S(2,\varepsilon),\ldots\right),\\S(n,\varepsilon)=\gS\left(M(n,\varepsilon),M(n+1,\varepsilon),\ldots\right).\end{gathered}\]
Das Maß von \(S(n,\varepsilon)\) ist
\[s(n,\varepsilon)\leqq m(n,\varepsilon)+m(n+1,\varepsilon)+\ldots<\frac{3}{16\varepsilon^4}\left(\frac{1}{n^2}+\frac{1}{(n+1)^2}+\ldots\right);\]
wegen der Konvergenz der Reihe \(\sum\frac{1}{n^2}\) ist daher das Maß von \(M(\varepsilon)\)
\[m(\varepsilon)=\lim s(n,\varepsilon)=0.\]
Die Menge \(M(\varepsilon)\) hat also das Maß Null, folglich auch die Menge
\[M=\gS_\varepsilon M(\varepsilon)=\gS\left(M(1),M(\frac{1}{2}),M(\frac{1}{3}),\ldots\right)\]
und dies ist gerade die Menge derjenigen \(x\), für die nicht \(\lim\frac{p}{n}=\frac{1}{2}\) (sei es, daß der Limes nicht existiert oder nicht \(\frac{1}{2}\) ist), d. h. zu denen sich eine positive Zahl \(\varepsilon\) angeben läßt derart, daß unendlich oft \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\). Das Komplement von \(M\) hat also das Maß 1, womit der \Name{Borel}sche Satz bewiesen ist.

Man kann durch weiteren Fortschritt in der Kette der obigen Identitäten oder auch durch die in der Wahrscheinlichkeitsrechnung übliche Herbeiziehung von Integralen sogar noch beweisen, daß die Konvergenz von \(\frac{p}{n}\) an \(\frac{1}{2}\) mit der Wahrscheinlichkeit 1 eine gewisse Stärke hat, z. B. daß für jede Zahl \(\vartheta<\frac{1}{2}\) die Menge der Punkte, für die \(\lim\left(\frac{p}{n}-\frac{1}{2}\right)\cdot n^\vartheta=0\), das Maß 1 hat.

\NFolio{422}Es ist evident, daß ein dem \Name{Borel}schen Satz analoger für triadische Brüche usw. gilt; z. B. hat die Menge der Dezimalbrüche zwischen 0 und 1, die asymptotisch jede Ziffer \(0,\penalty300 1,\penalty300 \ldots,\penalty300 9\) gleich oft enthalten, das Maß 1. Die Menge der Dezimalbrüche, in denen eine Ziffer fehlt, hat das Maß Null; so auch die \Name{Cantor}sche perfekte Menge der triadischen Brüche, in denen die Ziffer 1 fehlt.

III. \emph{Mengen von Kettenbrüchen.} Jede irrationale Zahl \(x\) zwischen 0 und 1 läßt sich auf eine und nur eine Weise in einen Kettenbruch
\[x=1:x_1+1:x_2+1:x_3+\ldots=(x_1,x_2,x_3,\ldots)\]
entwickeln, wo die „Teilnenner“ \(x_n\) natürliche Zahlen sind.

Wir wollen das Maß der Menge derjenigen Zahlen \(x\) ermitteln oder wenigstens abschätzen, deren Teilnenner durch Ungleichungen der Form
\[a_n\leqq x_n<b_n\text{ oder }a_n\leqq x_n\]
eingeengt sind, wobei die \(a_n\) natürliche Zahlen, die \(b_n\) natürliche Zahlen \(>a_n\) (also jedenfalls \(\geqq 2\)) sind.

Bezeichnen wir den Komplex der ersten \(n\) Ziffern des Kettenbruchs mit \(\xi_n=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\); zugleich soll dies den Wert des endlichen Kettenbruchs
\[\xi_n=1:x_1+1:x_2+1:\ldots:x_{n-1}+1:x_n\]
bedeuten. Dieser \(n^{\text{te}}\) Näherungsbruch ist bekanntlich \(\xi_n=\frac{u_n}{v_n}\), wobei
\[\begin{aligned}u_1&=1,\quad&u_2&=x_2,\quad&u_n&=x_nu_{n-1}+u_{n-2},\\v_1&=x_1,\quad&v_2&=x_2x_1+1,\quad&v_n&=x_nv_{n-1}+v_{n-2};\end{aligned}\]
um die für \(n>2\) gültigen Rekursionsformeln auch für \(n=1,2\) aufrechtzuerhalten, ist noch
\[\begin{aligned}u_{-1}&=1,\quad&u_0&=0,\\v_{-1}&=0,\quad&v_0&=1\end{aligned}\]
zu setzen. Allgemein ist \(u_{n-1}v_n-u_nv_{n-1}=(-1)^n\).

Die Menge \(M(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)=M(\xi_n)\) der \(x\), die mit gegebenen \(n\) Ziffern beginnen, ist die Menge der irrationalen Zahlen des Intervalls mit den Endpunkten
\[(x_1,x_2,\ldots,x_n)=\xi_n=\frac{u_n}{v_n}\]
und
\[(x_1,x_2,\ldots,x_n,1)=(\xi_n,1)=\frac{u_n+u_{n-1}}{v_n+v_{n-1}}.\]
Die Länge dieses Intervalls oder das Maß jener Menge ist
\[m(\xi_n)=\left|\frac{u_n}{v_n}-\frac{u_n+u_{n-1}}{v_n+v_{n-1}}\right|=\frac{1}{v_n(v_n+v_{n-1})}=\frac{1}{v_{n-1}}\left(\frac{1}{v_n}-\frac{1}{v_n+v_{n-1}}\right)\] \NFolio{423}oder, wenn wir die Abhängigkeit von der letzten Ziffer \(x_n\) hervorheben,
\[m(\xi_n)=m(\xi_{n-1},x_n)=\frac{1}{v_{n-1}}\left(\frac{1}{x_nv_{n-1}+v_{n-2}}-\frac{1}{(x_n+1)v_{n-1}+v_{n-2}}\right).\]
Aus solchen Intervallen (von den rationalen Zahlen abgesehen), die für bestimmtes \(n\) wegen der Eindeutigkeit der Kettenbruchdarstellung paarweise fremd sind, setzen sich die im folgenden auftretenden Mengen als endliche oder abzählbare Summen zusammen.

Wir halten jetzt nur die ersten \(n-1\) Ziffern \(\xi_{n-1}=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1})\) fest,\Fn{Wie dies und das folgende für \(n=1\) aufzufassen ist, liegt auf der Hand.} während wir \(x_n\) durch die Bedingung \(a\leqq x_n<b\) (\(a<b\) natürliche Zahlen) fixieren. Die Menge dieser Zahlen \(x\) sei
\[P(\xi_{n-1})=M(\xi_{n-1},a)+M(\xi_{n-1},a+1)+\ldots+M(\xi_{n-1},b-1);\]
ihr Maß ist nach der obigen Formel
\[p(\xi_{n-1})=\frac{1}{v_{n-1}}\left(\frac{1}{av_{n-1}+v_{n-2}}-\frac{1}{bv_{n-1}+v_{n-2}}\right).\]
Falls die Ziffer \(x_n\) nur einseitig durch \(a\leqq x_n\) begrenzt wird, erhalten wir
\[P(\xi_{n-1})=M(\xi_{n-1},a)+M(\xi_{n-1},a+1)+\ldots\]
und
\[p(\xi_{n-1})=\frac{1}{v_{n-1}}\cdot\frac{1}{av_{n-1}+v_{n-2}};\]
eine besondere Berücksichtigung dieses Falles ist entbehrlich, wenn man in bekannter Weise den uneigentlichen Wert \(b=\infty\) zuläßt. Ist endlich noch \(a=1\), so erhält man wieder die Menge \(M(\xi_{n-1})\) aller mit \(\xi_{n-1}\) beginnenden Kettenbrüche, mit dem Maß
\[m(\xi_{n-1})=\frac{1}{v_{n-1}}\cdot\frac{1}{v_{n-1}+v_{n-2}}.\]
Daraus folgt
\[\frac{p(\xi_{n-1})}{m(\xi_{n-1})}=\frac{v_{n-1}+v_{n-2}}{av_{n-1}+v_{n-2}}-\frac{v_{n-1}+v_{n-2}}{bv_{n-1}+v_{n-2}}\]
oder mit
\[\begin{gathered}\vartheta=\frac{v_{n-2}}{v_{n-1}}:\\\frac{p(\xi_{n-1})}{m(\xi_{n-1})}=\frac{1+\vartheta}{a+\vartheta}-\frac{1+\vartheta}{b+\vartheta}=\varphi(a,b,\vartheta).\end{gathered}\]
Nun liegt \(\vartheta\) zwischen 0 und 1, da die Zahlen \(v_n\) mit dem Index wachsen; bezeichnet man also von der Funktion \(\varphi(a,b,\vartheta)\) das Minimum und Maximum im Intervall \(0\leqq\vartheta\leqq 1\) mit
\[\varrho=\varrho(a,b),\quad\sigma=\sigma(a,b),\]
wobei der Bedeutung dieser Funktion nach \(0<\varrho\leqq\sigma\leqq 1\), so ist
\[\varrho\cdot m(\xi_{n-1})\leqq p(\xi_{n-1})\leqq\sigma\cdot m(\xi_{n-1}).\] \NFolio{424}Nun lassen wir auch die ersten \(n-1\) Ziffern noch variieren, während die Bedingung \(a\leqq x_n<b\) für \(x_n\) festgehalten wird; d. h. wir bilden die Menge
\[M=M(\xi_{n-1})+M(\eta_{n-1})+\ldots\]
der Kettenbrüche, deren Anfangsziffernkomplex \(\xi_{n-1}\) eine irgendwie vorgeschriebene (natürlich höchstens abzählbare) Menge \(\{\xi_{n-1},\eta_{n-1},\ldots\}\) durchläuft, während alle folgenden Ziffern frei variieren, und die Menge
\[P=P(\xi_{n-1})+P(\eta_{n-1})+\ldots\]
derjenigen Kettenbrüche von \(M\), deren \(n^{\text{te}}\) Ziffer außerdem noch an \(a\leqq x_n<b\) gebunden ist. Da die Maße \(m\), \(p\) dieser Mengen die Summen der Maße der entsprechenden Summanden sind, so gilt
\[\varrho m\leqq p\leqq\sigma m,\quad\varrho\leqq\frac{p}{m}\leqq\sigma.\]

Endlich sei nun \(M_n\) die Menge der Kettenbrüche, für die gleichzeitig
\[a_1\leqq x_1<b_1,\quad a_2\leqq x_2<b_2,\ldots,\quad a_n\leqq x_n<b_n,\]
während die übrigen Ziffern frei variieren. Dann steht \(M_n\) zu \(M_{n-1}\) in eben dem Verhältnis wie zuvor \(P\) zu \(M\), falls man \(a\), \(b\) durch \(a_n\), \(b_n\) ersetzt, und für die Maße \(m_n\) findet man
\[\begin{gathered}\varrho_n\leqq\frac{m_n}{m_{n-1}}\leqq\sigma_n,\\\varrho_n=\varrho(a_n,b_n),\quad\sigma_n=\sigma(a_n,b_n).\end{gathered}\]
Dabei ist unter \(M_0\) die Menge aller Kettenbrüche zu verstehen, also \(m_0=1\). Durch Multiplikation findet man
\[\varrho_1\varrho_2\ldots\varrho_n\leqq m_n\leqq\sigma_1\sigma_2\ldots\sigma_n.\]
Die Menge \(M=\gD(M_1,M_2,\ldots)\) der Kettenbrüche, die für jedes \(n\) der Bedingung \(a_n\leqq x_n<b_n\) genügen, hat als Durchschnitt einer absteigenden Folge das Maß \(m=\lim m_n\). Andererseits konvergieren auch die Produkte \(\varrho_1\varrho_2\ldots\varrho_n\), die wegen \(0<\varrho_n\leqq 1\) eine absteigende Folge bilden, gegen einen gewissen Grenzwert \(\varrho_1\varrho_2\ldots\), ebenso die \(\sigma_1\sigma_2\ldots\sigma_n\) gegen \(\sigma_1\sigma_2\ldots\), und man hat endlich
\[\varrho_1\varrho_2\ldots\leqq m\leqq\sigma_1\sigma_2\ldots.\]
Es kommt nur noch auf die Bestimmung der \(\varrho\) und \(\sigma\) an. Die Ableitung der fraglichen Funktion \(\varphi(\alpha,\beta,\vartheta)\)\Sic{h38} nach \(\vartheta\) hat das Zeichen von
\[(a-1)(b-1)-(1+\vartheta)^2,\]
ist also für \(a=1\) immer negativ, für \(a>1\) immer \(\geqq 0\) bis auf die beiden „singulären“ Fälle \(a=2\), \(b=3\) und \(a=2\), \(b=4\), wo sie innerhalb \NFolio{425}des Intervalls das Zeichen wechselt. Abgesehen von den singulären Fällen, wo man
\[\begin{aligned}\varrho(2,3)&=\frac{1}{6},\quad&\sigma(2,3)&=3-2\sqrt{2},\\\varrho(2,4)&=\frac{1}{4},\quad&\sigma(2,4)&=2-\sqrt{3}\end{aligned}\]
findet, tritt also Maximum und Minimum der Funktion an den Intervallgrenzen ein und es ist für \(a=1\)
\[\varrho(1,b)=\frac{b-1}{b+1},\quad\sigma(1,b)=\frac{b-1}{b},\]
für \(a>1\)
\[\varrho(a,b)=\frac{1}{a}-\frac{1}{b},\quad\sigma(a,b)=\frac{2}{a+1}-\frac{2}{b+1};\]
insbesondere noch für \(b=\infty\) (wenn also die Ungleichung \(a\leqq x\) an Stelle von \(a\leqq x<b\) tritt) und \(a\geqq 1\)
\[\varrho(a,\infty)=\frac{1}{a},\quad\sigma(a,\infty)=\frac{2}{a+1}.\]
Wir fragen nun, in welchem Fall die Menge \(M\) positives Maß hat; dazu ist \emph{notwendig}, daß das Produkt \(\sigma_1\sigma_2\ldots\) positiv sei, also die Reihe \(\sum(1-\sigma_n)\) konvergiere, und \emph{hinreichend}, daß \(\varrho_1\varrho_2\ldots\) positiv sei, also die Reihe \(\sum(1-\varrho_n)\) konvergiere. Nun ist für \(a>1\) im allgemeinen Fall
\[1-\sigma(a,b)=\frac{a-1}{a+1}+\frac{2}{b+1}\geqq\frac{1}{3}\]
und in den singulären \(1-\sigma\) eine feste positive Zahl; diese Fälle dürfen also jedenfalls, wenn \(\sum(1-\sigma_n)\) konvergieren soll, nicht unendlich oft auftreten, es müssen fast alle \(a_n=1\) sein. Für \(a=1\) ist \(1-\sigma(1,b)=\frac{1}{b}\), und danach ist noch die Konvergenz von \(\sum\frac{1}{b_n}\) notwendig. Da dann \(1-\varrho(1,b)=\frac{2}{b+1}\) und mit \(\sum\frac{1}{b_n}\) auch \(\sum\frac{1}{b_n+1}\) konvergiert, ist die gefundene Bedingung auch hinreichend. Also:

\emph{Die Menge \(M\) der durch die Ungleichungen \(a_n\leqq x_n<b_n\) eingeschränkten Kettenbrüche hat dann und nur dann positives Maß, wenn fast alle \(a_n=1\) sind und die Reihe \(\sum\frac{1}{b_n}\) konvergiert.} Falls an Stelle einer solchen Ungleichung die einseitige \(a_n\leqq x_n\) tritt, ist \(\frac{1}{b_n}=0\) zu setzen, während die Ungleichung \(x_n<b_n\) soviel wie \(a_n=1\) besagt. Nimmt man alle \(a_n=1\), so hat die durch die Ungleichungen \(x_n<b_n\) definierte Kettenbruchmenge \(M\) ein Maß, das zwischen
\[\prod\varrho_n=\prod\frac{b_n-1}{b_n+1}\text{ und }\prod\sigma_n=\prod\frac{b_n-1}{b_n}\] \NFolio{426}liegt, und das dann und nur dann positiv ist, wenn die Reihe \(\sum\frac{1}{b_n}\) konvergiert.

Die Bedeutung des obigen Satzes kann man etwa so bezeichnen, daß ein zu langsames oder zu schnelles Wachstum der Teilnenner \(x_n\) die Wahrscheinlichkeit Null erhält. Setzt man z. B. alle \(b_n=b\), alle \(a_n=1\), so hat die Menge der Kettenbrüche, deren sämtliche Teilnenner \(<b\), das Maß 0; und die Summe dieser Mengen für \(b=2,\penalty300 3,\penalty300 4,\penalty300 \ldots\) oder die Menge aller Kettenbrüche mit \emph{beschränkter} Ziffernfolge hat ebenfalls das Maß 0. Dies bleibt bestehen, wenn man nur für eine bestimmte Teilfolge natürlicher Zahlen \(p\) die \(b_p=b\), alle übrigen \(=\infty\) setzt; die Kettenbrüche, bei denen eine (im voraus fixierte) Teilfolge der \(x_n\) beschränkt ist, bilden ebenfalls eine Menge vom Maße Null. --- Andererseits, setzt man \(a_n=a_{n+1}=\ldots=2\), \(a_1=\ldots=a_{n-1}=1\), und alle \(b_n=\infty\), so hat die Menge der Kettenbrüche, wo \(x_n,x_{n+1},\ldots\geqq 2\), das Maß 0, und die Summe dieser Mengen für \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) oder die Menge der Kettenbrüche mit nur endlich vielen Einsen hat auch noch das Maß 0: es besteht also die Wahrscheinlichkeit 1 für das Auftreten unendlich vieler Einsen unter den Teilnennern (während das Auftreten von lauter Einsen in einer im voraus fixierten Teilfolge die Wahrscheinlichkeit 0 hatte). Dagegen hat z. B. die Menge der Kettenbrüche, wo \(x_n<kn^2\) (\(k\) eine natürliche Zahl \(>1\)), wegen der Konvergenz der Reihe \(\sum\frac{1}{n^2}\) ein positives Maß, das zwischen den Grenzen liegt
\[\prod\frac{kn^2-1}{kn^2+1}=\prod\left(1-\frac{1}{kn^2}\right):\prod\left(1+\frac{1}{kn^2}\right)=\sin\frac{\pi}{\sqrt{k}}:\operatorname{sh}\frac{\pi}{\sqrt{k}}\]
und
\[\prod\frac{kn^2-1}{kn^2}=\prod\left(1-\frac{1}{kn^2}\right)=\sin\frac{\pi}{\sqrt{k}}:\frac{\pi}{\sqrt{k}},\]
z. B. für \(k=4\) zwischen den Grenzen \(1:\operatorname{sh}\frac{\pi}{2}=2:\left(e^{\frac{\pi}{2}}-e^{-\frac{\pi}{2}}\right)\) und \(2:\pi\) (\(0{,}4345\ldots\) und \(0{,}6366\ldots\)).

IV. \emph{Meßbare Funktionen.} In der (beschränkten) euklidischen Punktmenge \(A\) sei eine reelle Funktion \(f(x)\) definiert. Damit sind für jedes reelle \(y\) die Mengen
\[\begin{aligned}A(y)&=\text{ Menge der Stellen }x,\text{ wo }f(x)\geqq y,\\A(y+0)&=\text{ Menge der Stellen }x,\text{ wo }f(x)>y\end{aligned}\]
definiert, die wir schon in \Go{de-K1-11}{Kap. I, § 11} und \Go{de-K9-5}{IX, § 5} behandelt haben. Mit \Name{Lebesgue} nennen wir die Funktion \(f(x)\) \emph{meßbar}, wenn die Menge \(A(y)\) für jedes \(y\) meßbar ist. Es ist dann auch die ganze Menge
\[A=\gS_n A(-n)\quad(n=1,2,3,\ldots)\] \NFolio{427}und jede Menge
\[A(y+0)=\gS_n A\left(y+\frac{1}{n}\right)\]
meßbar (in einer nicht meßbaren Menge gibt es keine meßbaren Funktionen). Bezeichnet man also die meßbaren Teilmengen von \(A\) mit \(M\), so sind nach unserer damaligen Ausdrucksweise die meßbaren Funktionen in \(A\) von der Klasse \((M,M)\), wo die \(M\) ein \((\sigma\delta)\)-System bilden und ihre eigenen Komplemente sind, d. h. \(A-M\) wieder ein \(M\) ist; \emph{daraus folgt, daß Summe und Differenz von zwei meßbaren Funktionen und der Limes einer konvergenten Folge meßbarer Funktionen wieder eine meßbare Funktion ist.} Mit \(f(x)\) ist auch ihr Betrag \(|f(x)|\), ihr Quadrat \(f(x)^2\), ihr Produkt \(c\cdot f(x)\) mit einer Konstanten und, falls \(f(x)\) in \(A\) nirgends verschwindet, ihr reziproker Wert \(1:f(x)\) meßbar; das Produkt von zwei meßbaren Funktionen ist meßbar, da mit \(f\) und \(g\) auch \(f\pm g\), \((f+g)^2-(f-g)^2=4fg\) und \(fg\) meßbar sind. Nehmen wir \(A\) als meßbar, so ist eine in \(A\) stetige oder oberhalb stetige Funktion meßbar, denn die Mengen \(A(y)\) sind dann in \(A\) abgeschlossen oder Durchschnitte von \(A\) mit abgeschlossenen, d. h. meßbaren Mengen (\Go{de-f-393}{S. 393}); ebenso die unterhalb stetigen und alle aus stetigen durch Limesbildung entstehenden Funktionen, d. h. die \Name{Baire}schen Funktionen. Die vier Ableitungen einer stetigen Funktion sind meßbar (\Go{de-f-396}{S. 396}). Die Meßbarkeit einer Funktion steht im engsten Zusammenhange mit ihrer Integrabilität (\Go{de-K10-5}{§ 5}).

Wir knüpfen daran einige Betrachtungen über eine in \(A\) konvergente Folge meßbarer Funktionen, deren Limes \(f(x)=f_n(x)\)\Sic{h39} also wieder meßbar ist. Es sei für ein bestimmtes positives \(\varepsilon\)
\[\begin{aligned}A_n&=\text{ Menge der Stellen, wo }|f_n(x)-f(x)|<\varepsilon,\\P_n&=\gD(A_n,A_{n+1},\ldots)\\&=\text{ Menge der Stellen, wo }|f_p(x)-f(x)|<\varepsilon\text{ für }p\geqq n,\end{aligned}\]
und
\[B_n=A-A_n,\quad Q_n=A-P_n=\gS(B_n,B_{n+1},\ldots).\]
Da nun jeder Punkt \(x\) fast allen Mengen \(A_n\) angehört, so ist
\[\begin{aligned}A&=\Liminf A_n=\gS(P_1,P_2,\ldots),\\0&=\Limsup B_n=\gD(Q_1,Q_2,\ldots).\end{aligned}\]
Diese Mengen sind meßbar; das Maß von \(Q_n\) (und erst recht von \(B_n\)) konvergiert mit \(\frac{1}{n}\) nach Null, das Maß von \(P_n\) (und erst recht von \(A_n\)) konvergiert nach dem Maß von \(A\).

Deuten wir jetzt auch die Abhängigkeit von \(\varepsilon\) an, indem wir \(A(n,\varepsilon)\) statt \(A_n\) schreiben usw. Man kann demgemäß für beliebig vorgeschriebene positive Zahlen \(\varepsilon\), \(\sigma\) die natürliche Zahl \(n\) so groß wählen, daß \(f\left(Q(n,\varepsilon)\right)<\sigma\).

\NFolio{428}Wählen wir eine Folge positiver Zahlen \(\varepsilon_k\), die nach 0 konvergieren, und eine Folge positiver Zahlen \(\sigma_k\) mit konvergenter Summe \(\sigma=\sigma_1+\sigma_2+\ldots\). Für jeden Index \(k\) können wir \(n_k\) so groß wählen, daß \(f\left(Q(n_k,\varepsilon_k)\right)<\sigma_k\). Die Menge \(Q=\gS_k Q(n_k,\varepsilon_k)\) hat dann ein Maß \(<\sigma_1+\sigma_2+\ldots=\sigma\), das man demgemäß beliebig klein machen kann. In der Komplementärmenge
\[P=A-Q=\gD_k P(n_k,\varepsilon_k)\]
ist, für jedes \(k\),
\[|f_n(x)-f(x)|<\varepsilon_k\text{ für }n\geqq n_k,\]
d. h. in \(P\) ist die Konvergenz gleichmäßig. \emph{Jede konvergente Folge meßbarer Funktionen konvergiert gleichmäßig bis auf eine Menge von beliebig kleinem Maß.}

Man folgert hieraus, daß sämtliche \Name{Baire}schen Funktionen bis auf eine Menge von beliebig kleinem Maß stetig sind; d. h. zu jedem positiven \(\sigma\) gibt es eine Menge \(Q\) von einem Maße \(<\sigma\) derart, daß die auf \(P=A-Q\) eingeschränkte Teilfunktion \(f(x|P)\) stetig ist.\Fn{Dies besagt natürlich nicht, daß die Gesamtfunktion \(f(x|A)\) in den Punkten von \(P\) stetig sei.} Diese Eigenschaft überträgt sich nämlich von einer konvergenten Funktionenfolge auf ihren Limes. In der Tat wähle man bei gegebenem \(\sigma=\sigma_1+\sigma_2+\ldots\) die Menge \(Q_n\) vom Maße \(<\sigma_n\) so, daß \(f_n(x|P_n)\) in \(P_n=A-Q_n\) stetig ist; die Menge \(Q'=\gS Q_n\) hat ein Maß \(<\sigma\) und in der Menge \(P'=A-Q'=\gD P_n\) sind alle Funktionen \(f_n(x|P')\) stetig. Für eine geeignete Menge \(Q''\) vom Maße \(f(Q'')<\sigma-f(Q')\) ist die Konvergenz in \(P=P'-Q''=A-(Q'+Q'')\) gleichmäßig, also der Limes \(f(x|P)\) stetig, wobei \(Q=A-P=Q'+Q''\) vom Maße \(<\sigma\) ist.

Betrachten wir noch einen \emph{iterierten Limes} meßbarer Funktionen
\[f(x)=\lim_p\lim_q f_{pq}(x)\]
oder
\[f(x)=\lim_p f_p(x),\quad f_p(x)=\lim_q f_{pq}(x).\]
Bedeuten \(A(p,q,\varepsilon)\), \(B(p,q,\varepsilon)\) die Mengen der Stellen, wo
\[|f_{pq}(x)-f(x)|<\varepsilon\text{ resp. }\geqq\varepsilon,\]
so kann man durch passende Wahl der Zahlen \(p\), \(q\) das Maß von \(B(p,q,\varepsilon)\) beliebig klein machen; man kann nämlich der Menge, wo \(|f_p(x)-f(x)|\geqq\frac{1}{2}\varepsilon\), durch passende Wahl von \(p\) ein Maß \(<\frac{1}{2}\sigma\), und dann der Menge, wo \(|f_{pq}(x)-f_p(x)|\geqq\frac{1}{2}\varepsilon\), durch passende Wahl von \(q\) ein Maß \(<\frac{1}{2}\sigma\) geben, wonach die Summe beider Mengen \NFolio{429}und die darin enthaltene Menge \(B(p,q,\varepsilon)\) ein Maß \(<\sigma\) bekommt. Man wähle wieder die Zahlen \(\varepsilon_k\) nach 0 konvergierend und die Zahlen \(\sigma_k\) mit konvergenter Summe, sodann die Zahlen \(p_k\), \(q_k\) derart, daß \(B_k=B(p_k,q_k,\varepsilon_k)\) ein Maß \(<\sigma_k\) hat; in \(A_k=A(p_k,q_k,\varepsilon_k)\) ist \(|f_{p_kq_k}(x)-f(x)|<\varepsilon_k\). In der Menge \(P=\Liminf A_k\) ist dann \(\lim_k f_{p_kq_k}(x)=f(x)\). Man setze noch
\[\begin{gathered}Q=A-P=\Limsup B_k=\gD(Q_1,Q_2,\ldots),\\Q_k=\gS(B_k,B_{k+1},\ldots).\end{gathered}\]
Die Menge \(Q_k\) hat ein Maß \(<\sigma_k+\sigma_{k+1}+\ldots\), das also mit \(\frac{1}{k}\) nach 0 konvergiert, und \(Q\) hat demnach das Maß Null. Also: \emph{bis auf eine Menge vom Maße Null ist der wiederholte Limes einer Doppelfolge von meßbaren Funktionen \(f_{pq}(x)\) auch als Limes einer einfachen Folge von Funktionen \(f_{p_kq_k}(x)\) darstellbar.}

Hieraus schließt man ähnlich wie vorhin, daß jede \Name{Baire}sche Funktion bis auf eine Menge vom Maße Null Limes stetiger Funktionen ist; die wiederholte Limesbildung führt, wenn man Mengen vom Maße Null nicht beachtet, nicht weiter als die einfache.

Daß es \emph{unmeßbare Funktionen} gibt, geht aus der Existenz unmeßbarer Mengen direkt hervor. Die mehrfach (\Go{de-f-402}{S. 402}, 418) erwähnte Spaltung der Einheitsstrecke \(A=\sum A_m\) in unmeßbare Bestandteile liefert z. B. eine unmeßbare Funktion, wenn man in \(A_m\) einfach \(f(x)=m\) setzt.

Hiervon kann man mit H. \Name{Lebesgue} eine interessante Anwendung machen. Das \Name{Zermelo}sche Wohlordnungsverfahren (\Go{de-f-136}{S. 136}) verlangt, jeder nicht verschwindenden Teilmenge von \(A\) ein zu ihr gehöriges Element zuzuordnen. Insbesondere muß also jeder der \Go{de-f-401}{S. 401} betrachteten Teilmengen
\[P_x=\{\ldots,x-\alpha,x,x+\alpha,\ldots\}\]
ein zu ihr gehöriger Punkt
\[f(x)=x-\alpha m(x)\]
entsprechen, wo \(m(x)\) eine von \(x\) abhängige ganze Zahl ist; wir haben hierbei wieder \(x\) von der Beschränkung \(0\leqq x<1\) befreit, sodaß Werten von \(x\) mit ganzzahliger Differenz derselbe Punkt der Einheitsstrecke \(A\) entspricht. Da nun allen Punkten von \(P_x\) derselbe Punkt zugeordnet sein soll, so darf \(f(x)\) bei einer Änderung von \(x\) um Vielfache von \(\alpha\) nur ganzzahlige Änderungen erfahren, d. h. \(f(x+\alpha)-f(x)\) muß eine ganze Zahl sein. Das gibt wegen der Irrationalität von \(\alpha\)
\[m(x+\alpha)=m(x)+1.\] \NFolio{430}Die Funktion \(m(x)\) nimmt also in jeder Menge \(P_x\) alle ganzzahligen Werte an und jeden nur einmal; wir erhalten damit genau eine solche Zerlegung \(A=\sum A_m\), wie wir sie betrachteten, wobei \(A_0\) die Menge der Stellen in \(A\) ist, wo \(m(x)=0\), und \(A_m\) die Menge derer, wo \(m(x)=m\). Die Funktionen \(m(x)\) und \(f(x)\) sind also nicht meßbar, und diese Tatsache, daß die \Name{Zermelo}sche Auswahl der ausgezeichneten Elemente auf unmeßbare, also „analytisch nicht darstellbare“ Funktionen\Fn{Analytische Operationen sind, wenn man dem Ausdruck einen präzisen Sinn geben will, wohl die vier Spezies und die Bestimmung des Grenzwerts einer konvergenten Folge zu nennen; analytisch darstellbar diejenigen Funktionen, die aus \(x\) (oder mehreren Variablen) und Konstanten durch analytische Operationen entstehen. Alle diese Funktionen sind jedenfalls \Name{Baire}sche Funktionen, also meßbar.} führt, erklärt in gewissem Sinne die Unzugänglichkeit des Wohlordnungsproblems.

\UnitStart{K10-5}{2}{§ 5. Das Lebesguesche Integral}{0}
\SecTitle{§ 5. Das \Name{Lebesgue}sche Integral.}
Wir ordnen einer reellen nichtnegativen Funktion in gewisser Weise eine Punktmenge, ihre „Ordinatenmenge“, zu und definieren das Integral der Funktion als Inhalt resp. Maß der Punktmenge; je nachdem erhalten wir das \Name{Riemann}sche oder das \Name{Lebesgue}sche Integral. Das letztere zeichnet sich durch die weit umfassendere Menge integrabler Funktionen und durch den erleichterten Übergang von einer Funktionenfolge zu ihrem Limes aus: wir wollen unsere Betrachtung auf eine Einführung in diesen modernen Integralbegriff beschränken. Wir behandeln nur \emph{einfache} Integrale von Funktionen einer reellen Variablen, wo also \(f(x)\) in einer linearen Punktmenge \(A\) definiert ist und eine ebene Ordinatenmenge liefert; diese Einschränkung, die der bequemeren Ausdrucksweise dient, ist übrigens durchaus unerheblich und kann mit einem Federstrich beseitigt werden, indem man unter \(A\) eine \(n\)-dimensionale, unter \(B\) die entsprechende \((n+1)\)-dimensionale euklidische Punktmenge versteht. Mehrfache Integrale (die bekanntlich von mehrmaligen einfachen Integralen zu unterscheiden sind) bieten also prinzipiell keine größere Schwierigkeit als einfache. Wesentlicher ist die im folgenden innegehaltene Einschränkung auf \emph{eigentliche} Integrale, wo \(f(x)\) eine beschränkte Funktion eines beschränkten Arguments ist und zu einer beschränkten Ordinatenmenge führt.

Wir bezeichnen die Längenmaße linearer Mengen mit \(\varphi_1(A)\), \(\psi_1(A)\), \(f_1(A)\) (äußeres Maß, inneres Maß, Maß), die Flächenmaße ebener Mengen mit \(\varphi_2(B)\), \(\psi_2(B)\), \(f_2(B)\).

Wir wählen in einer Ebene ein rechtwinkliges Achsensystem; \NFolio{431}\(A\) sei eine beschränkte Punktmenge auf der Abszissenachse und \(f(x)\) eine in \(A\) definierte, reelle, beschränkte, \emph{nichtnegative} Funktion \(\left(f(x)\geqq 0\right)\). Unter einer zu dieser Funktion gehörigen Ordinate \(B_x\) verstehen wir die Verbindungsstrecke der beiden Punkte \((x,0)\) und \(\left(x,f(x)\right)\), wenn \(x\) ein Punkt von \(A\) ist; wir wollen dieser Strecke ihren oberen Endpunkt nicht zurechnen, also \(B_x\) als Menge der Punkte \((x,y)\) mit festem \(x\) und
\[0\leqq y<f(x)\]
erklären. \(B_x\) ist nur für positives \(f(x)\) von Null verschieden. Die (beschränkte) Summe
\[B=\sum_x^A B_x\]
aller dieser Ordinaten nennen wir die zur Funktion gehörige \emph{Ordinatenmenge} (der Leser kennt sie aus den Elementen als „das von der Kurve \(y=f(x)\), der Abszissenachse und zwei Ordinaten begrenzte Flächenstück“, wenn \(A\) nämlich ein Intervall ist). Wir definieren dann als \emph{oberes} und \emph{unteres Integral}\Fn{Wir schreiben hier unbedenklich \(\int f(x)\) statt \(\int f(x)dx\) und unterdrücken auch die Angabe des Argumentes \(A\) (des „Integrationsgebietes“).} von \(f(x)\) das \emph{äußere} und \emph{innere Maß} von \(B\):
\[\upint f(x)=\varphi_2(B),\quad\lowint f(x)=\psi_2(B),\]
und als \emph{Integral} schlechthin den gemeinsamen Wert beider im Gleichheitsfalle, also das \emph{Maß} von \(B\):
\[\int f(x)=f_2(B).\]
Wenn das Integral existiert, heißt die Funktion integrabel oder auch summierbar.\Fn{Dieser Ausdruck soll die Integrabilität im \Name{Lebesgue}schen Sinne von der im \Name{Riemann}schen Sinne unterscheiden.}

Diese Erklärungen bezogen sich auf den Fall einer nichtnegativen Funktion. Ist \(f(x)\) jetzt eine beliebige, aber beschränkte, in \(A\) definierte Funktion, so setzen wir
\[f'(x)=\frac{1}{2}|f(x)|+\frac{1}{2}f(x),\quad f''(x)=\frac{1}{2}|f(x)|-\frac{1}{2}f(x),\]
also
\[f(x)=f'(x)-f''(x).\]
Die Funktionen \(f'(x)\), \(f''(x)\) sind nichtnegativ; \(f'(x)\) ist \(=f(x)\), wo \(f(x)\geqq 0\), sonst \(=0\), und Entsprechendes gilt von \(f''(x)\). Wir \NFolio{432}definieren dann, wenn \(B'\), \(B''\) die Ordinatenmengen dieser Funktionen sind, als oberes und unteres Integral von \(f(x)\)
\[\begin{aligned}\upint f(x)&=\upint f'(x)-\lowint f''(x)=\varphi_2(B')-\psi_2(B''),\\\lowint f(x)&=\lowint f'(x)-\upint f''(x)=\psi_2(B')-\varphi_2(B''),\end{aligned}\]
woraus folgt
\[\upint f(x)-\lowint f(x)=[\varphi_2(B')-\psi_2(B')]+[\varphi_2(B'')-\psi_2(B'')],\]
sodaß das obere Integral nicht kleiner als das untere ist. Beide fallen dann und nur dann zusammen, wenn einzeln \(B'\) und \(B''\) meßbar, \(f'(x)\) und \(f''(x)\) integrabel sind, und der gemeinsame Wert wird in diesem Falle als Integral von \(f(x)\)
\[\int f(x)=\int f'(x)-\int f''(x)=f_2(B')-f_2(B'')\]
erklärt.

Der Funktion \(|f(x)|\) entspricht die Ordinatenmenge \(B=B'+B''\); zugleich mit \(f(x)\) ist also \(|f(x)|\) integrabel (nicht umgekehrt). Für die Funktion \(-f(x)\) tauschen \(B'\) und \(B''\) die Rollen, also ist
\[\upint-f(x)=-\lowint f(x),\quad\lowint-f(x)=-\upint f(x).\]
Ist \(0\leqq f(x)\leqq g(x)\), so ist die Ordinatenmenge von \(f(x)\) in der von \(g(x)\) enthalten, also
\[\upint f(x)\leqq\upint g(x),\quad\lowint f(x)\leqq\lowint g(x).\]
Diese Ungleichungen bleiben auch bestehen, wenn \(f(x)\leqq g(x)\) von beliebigem Vorzeichen sind, da dann \(f'(x)\leqq g'(x)\), \(f''(x)\geqq g''(x)\). Insbesondere ist
\[\upint\pm f(x)\leqq\upint|f(x)|,\quad\lowint\pm f(x)\leqq\lowint|f(x)|,\]
woraus folgt, daß die Beträge von \(\upint f(x)\) und \(\lowint f(x)\) höchstens gleich \(\upint|f(x)|\) sind. Ist \(f(x)\) integrabel, so ist
\[\left|\int f(x)\right|\leqq\int|f(x)|.\]

Werfen wir im Vorbeigehen noch einen Blick auf das \Name{Riemann}sche Integral, das man erhält, wenn man nicht die \Name{Lebesgue}schen Maße, sondern die \Name{Peano-Jordan}schen Inhalte für \(\varphi_2\), \(\psi_2\), \(f_2\) setzt; oberes und unteres Integral werden hier auch als die \Name{Darboux}schen Integrale bezeichnet. Es bedarf keiner Ausführung, daß durch den Übergang vom Inhalt zum Maß das obere Integral \NFolio{433}(wenn es sich überhaupt ändert) verkleinert, das untere vergrößert, beide einander genähert werden. Das System der integrablen Funktionen erweitert sich wie das der meßbaren Mengen; eine Funktion mit \Name{Riemann}schem Integral hat auch ein \Name{Lebesgue}sches (mit dem gleichen Wert), aber sie kann dieses ohne jenes haben. Dem Leser wird es vielleicht noch erwünscht sein, wenn wir die hier gegebene Erklärung der \Name{Darboux}schen Integrale mit der traditionellen zu völliger Übereinstimmung bringen. Nehmen wir \(f(x)\geqq 0\) und \(A\) als abgeschlossenes Intervall \((a,b)\) an (dies ist erlaubt, da man zu dem ursprünglichen Argument beliebig viele Stellen mit \(f(x)=0\) hinzufügen kann, die ja zur Ordinatenmenge keinen Beitrag liefern). Teilen wir das Intervall durch Einschaltung von Zwischenpunkten
\[a=x_0<x_1<x_2<\ldots<x_{n-1}<x_n=b\]
und errichten über dem Teilintervall \(x_{i-1}\leqq x\leqq x_i\) ein (abgeschlossenes) Rechteck \(R_i\); die Summe dieser Rechtecke sei
\[R=\gS(R_1,R_2,\ldots,R_n).\]
Durch ganz elementare Überlegungen erkennt man, daß \(\varphi_2(B)\) untere Schranke der Inhalte \(f_2(R)\) der Rechteckssummen \(R\supseteqq B\), \(\psi_2(B)\) obere Schranke der Inhalte \(f_2(R)\) der Rechteckssummen \(R\subseteqq B\) ist (d. h. daß man statt der definitionsgemäß zu verwendenden allgemeinen Polygone diese speziellen Polygone \(R\) benutzen darf). Wählt man noch die Höhen der Rechtecke im ersten Fall möglichst klein, im zweiten möglichst groß, so heißt das: ist \(\mu_i\) die obere, \(\lambda_i\) die untere Schranke von \(f(x)\) im Intervall \((x_{i-1},x_i)\) von der Länge \(\delta_i=x_i-x_{i-1}\), so ist das obere \Name{Darboux}sche Integral \(\upint f(x)\) die untere Schranke der Summen \(\sum\mu_i\delta_i\), das untere \(\lowint f(x)\) die obere Schranke der Summen \(\sum\lambda_i\delta_i\), für alle möglichen Intervallteilungen. Das ist die bekannte Definition in ihrer einfachsten Gestalt, und dies bleibt auch für Funktionen beliebigen Vorzeichens richtig.

Unsere weitere Betrachtung bezieht sich wieder auf das \Name{Lebesgue}sche Integral. Wir definieren wie in \Go{de-K10-4}{§ 4}, IV für eine reelle Zahl \(y\)
\[A(y)=\text{ Menge der Stellen }x,\text{ wo }f(x)\geqq y,\tag{1}\]
und nennen die Funktion \(f(x)\) meßbar, wenn die Menge \(A(y)\) für jedes \(y\) linear meßbar ist, d. h. ein Längenmaß \(f_1\left(A(y)\right)\) besitzt.

\emph{Integrale konstanter Funktionen.} Ist \(h\) eine positive Zahl und \(f(x)=h\) in \(A\) konstant, so ist
\[\upint h=h\cdot\varphi_1(A),\quad\lowint h=h\cdot\psi_1(A).\tag{2}\]

\NFolio{434}Beweis. Ist zunächst \(G\) ein lineares Gebiet, \(H\) die zugehörige (der konstanten Funktion \(f(x)=h\) entsprechende) Ordinatenmenge, so ist
\[f_2(H)=h\cdot f_1(G).\]
Denn \(G\) zerfällt in (endlich oder abzählbar viele) paarweise fremde, offene Strecken, \(H\) entsprechend in paarweise fremde Rechtecke von der Höhe \(h\) (mit einem Teil des Randes). Das Längenmaß von \(G\) ist die Summe der Streckenlängen, das Flächenmaß von \(H\) die Summe der Rechtecksflächen oder der mit \(h\) multiplizierten Streckenlängen.

Schließen wir jetzt \(A\) in ein lineares Gebiet \(G\) ein mit \(f_1(G)<\varphi_1(A)+\varepsilon\), so schließt die Ordinatenmenge \(H\) von \(G\) die Ordinatenmenge \(B\) von \(A\) ein und es ist
\[\varphi_2(B)\leqq f_2(H)=h\cdot f_1(G)<h\cdot\varphi_1(A)+h\varepsilon,\]
also \(\varphi_2(B)\leqq h\cdot\varphi_1(A)\).

Andererseits sei \(B'\) die Menge, die aus \(B\) durch Hinzufügung der oberen Endpunkte der Ordinaten entsteht (\(0\leqq y\leqq h\)); \(B'\) unterscheidet sich von \(B\) um eine Menge vom Flächenmaß Null und es ist daher \(\varphi_2(B')=\varphi_2(B)\). Schließen wir \(B'\) in ein ebenes Gebiet \(H'\) ein mit \(f_2(H')<\varphi_2(B')+\varepsilon\). Zu jedem Punkt \(z\) der Ordinate \(B'_x\) gibt es eine quadratische Umgebung \(Q_z\subseteqq H'\) (ein Quadratinneres mit \(z\) als Mittelpunkt und Seiten parallel den Koordinatenachsen); nach dem \Name{Borel}schen Satze genügen, da \(B'_x\) abgeschlossen ist, endlich viele \(Q_z\) zur Bedeckung von \(B'_x\), und aus diesen \(Q_z\) gewinnt man ein in \(H'\) liegendes, \(B'_x\) einschließendes unberandetes Rechteck \(H'_x\) mit Seiten parallel den Koordinatenachsen. Von diesem Rechteck, das unter die Abszissenachse und über die Gerade \(y=h\) hinausragt, sei \(G_x\) der Durchschnitt mit der Abszissenachse und \(H_x\) der Durchschnitt mit dem Parallelstreifen \(0\leqq y<h\). Dann ist \(G_x\) eine offene Strecke, \(G=\gS G_x\) ein lineares Gebiet \(\supseteqq A\) und \(H=\gS H_x\subseteqq H'\) die Ordinatenmenge zu \(G\). Demnach hat man
\[\varphi_2(B)+\varepsilon>f_2(H')\geqq f_2(H)=h\cdot f_1(G)\geqq h\cdot\varphi_1(A),\]
also \(\varphi_2(B)\geqq h\cdot\varphi_1(A)\) und schließlich \(\varphi_2(B)=h\cdot\varphi_1(A)\).

Durch Komplementbildung (indem man \(A\) in eine Strecke, \(B\) in das entsprechende Rechteck einschließt) findet man \(\psi_2(B)=h\cdot\psi_1(A)\), womit die Gleichungen (2) bewiesen sind. Das Integral \(\int h\) existiert dann und nur dann, wenn \(A\) meßbar ist, und ist \(=h\cdot f_1(A)\); dies gilt auch für negatives \(h\).

\emph{Zerlegung in Horizontalstreifen.} Für eine in \(A\) definierte \emph{nichtnegative} Funktion \(f(x)\) schneiden wir die Ordinatenmenge \(B=\sum B_x\) mit dem Parallelstreifen \(h\leqq y<k\), wobei \(h\geqq 0\) vorausgesetzt \NFolio{435}sei; der Durchschnitt sei \(D=\sum D_x\). Der Ordinatendurchschnitt \(D_x\) ist durch das Zusammenbestehen der Ungleichungen
\[h\leqq y<k,f(x)\]
definiert, verschwindet also jedenfalls für \(f(x)<h\) (sogar auch noch für \(f(x)=h\)); und \(D\) kann, wenn wir die Abszissenachse nach \(y=h\) verlegen, als Ordinatenmenge einer Funktion angesehen werden, die nur für \(f(x)\geqq h\), also nach (1) in der Menge \(A(h)\) definiert, in der Menge \(A(k)\) gleich \(k-h\) und sonst gleich
\[f(x)-h<k-h\]
ist. \(D\) liegt also zwischen zwei Mengen, die sich als Ordinatenmengen der konstanten Funktion \(k-h\) mit den Argumenten \(A(h)\) und \(A(k)\) auffassen lassen, und daraus folgt
\[\left\{\begin{aligned}(k-h)\varphi_1\left(A(k)\right)&\leqq\varphi_2(D)\leqq(k-h)\varphi_1\left(A(h)\right),\\(k-h)\psi_1\left(A(k)\right)&\leqq\psi_2(D)\leqq(k-h)\psi_1\left(A(h)\right).\end{aligned}\right.\tag{3}\]
Aus diesen Formeln gewinnen wir eine notwendige Integrabilitätsbedingung. Ist \(f(x)\) integrabel, so ist \(B\), also auch \(D\) meßbar, \(\varphi_2(D)=\psi_2(D)\), und die letzten Ungleichungen geben
\[\varphi_1\left(A(k)\right)\leqq\psi_1\left(A(h)\right)\quad(0\leqq h<k).\]
Halten wir \(k\) fest und lassen \(h\) eine Folge positiver, wachsender, nach \(k\) konvergenter Zahlen \(h_n\) durchlaufen, so bilden die Mengen \(A(h_n)\) eine absteigende Folge mit dem Durchschnitt \(A(k)\) und es ist (\Go{de-K10-3}{§ 3}, (5))
\[\psi_1\left(A(k)\right)=\lim\psi_1\left(A(h_n)\right)\geqq\varphi_1\left(A(k)\right),\]
also \(\psi_1\left(A(k)\right)=\varphi_1\left(A(k)\right)\), mit andern Worten:

\Figs{\HF{53}}
\emph{Damit \(f(x)\) integrabel sei, muß jede Menge \(A(y)\) für \(y>0\) linear meßbar sein.}

Für die Menge \(A(0)=A\) versagt dieser Schluß, und das ist ganz naturgemäß, da ja die Stellen, wo \(f(x)=0\), keinen Beitrag zur Ordinatenmenge geben; aus eben demselben Grunde kann man allerdings (nach eventueller Hinzufügung solcher Stellen) \(A\) als meßbar, z. B. als Intervall, \emph{voraussetzen}. Da auch, für negatives \(y\), \(A(y)=A\) ist, so ergibt sich: \emph{eine} (in einer meßbaren Menge \(A\) definierte) \emph{integrable Funktion ist meßbar.}

\emph{Wenn das Integral der nichtnegativen Funktion \(f(x)\) Null ist, so ist \(f(x)=0\) bis auf eine Menge vom Maße Null.} Denn dann ist \(\varphi_2(B)=0\), also in (3) \(\varphi_2(D)=0\), \(\varphi_1\left(A(k)\right)=0\); die Menge \(A(k)\) für positives \(k\) und folglich die Menge
\[\gS\left(A(1),A(\frac{1}{2}),A(\frac{1}{3}),\ldots\right)\]
der Stellen, wo \(f(x)>0\), hat das Längenmaß Null.

\NFolio{436}Um zu beweisen, daß auch umgekehrt eine meßbare Funktion integrabel ist, verstehen wir unter \(d\) die obere Schranke von \(f(x)\) oder eine noch größere Zahl, sodaß die Ordinatenmenge im Horizontalstreifen \(0\leqq y<d\) liegt. Wir teilen durch Einschaltung von Zahlen
\[0=y_0<y_1<y_2<\ldots<y_{n-1}<y_n=d\]
diesen Streifen in Teilstreifen, und es sei \(B_i\) der Durchschnitt von \(B\) mit dem Streifen
\[y_{i-1}\leqq y<y_i\quad(i=1,2,\ldots,n).\]
Hierdurch wird \(B=\sum B_i\) in \emph{relativ meßbare} Mengen zerlegt, sodaß (\Go{de-f-415}{S. 415})
\[\varphi_2(B)=\sum\varphi_2(B_i),\quad\psi_2(B)=\sum\psi_2(B_i).\]
Benutzt man dann die Formeln (3), so folgt
\[\sum(y_i-y_{i-1})\varphi_1\left(A(y_i)\right)\leqq\varphi_2(B)\leqq\sum(y_i-y_{i-1})\varphi_1\left(A(y_{i-1})\right)\]
und analog für \(\psi\).

Da \(\varphi_1\left(A(y)\right)\) eine mit wachsendem \(y\) monoton abnehmende (genauer: nicht zunehmende) Funktion von \(y\), also im \Name{Riemann}schen Sinne integrabel ist, so ist, bei allen möglichen Zerlegungen in Teilstreifen, die obere Schranke der linken Seite und die untere der rechten Seite in der letzten Formel das \Name{Riemann}sche Integral von \(\varphi_1\left(A(y)\right)\), also in gewöhnlicher Schreibweise
\[\varphi_2(B)=\int_0^d\varphi_1\left(A(y)\right)dy,\quad\psi_2(B)=\int_0^d\psi_1\left(A(y)\right)dy.\tag{4}\]
Hiermit sind \Name{Lebesgue}sche Integrale auf gewöhnliche, Flächenmaße auf Längenmaße zurückgeführt; zugleich ergibt sich, daß \emph{eine meßbare Funktion integrabel} und
\[f_2(B)=\int_0^d f_1\left(A(y)\right)dy\tag{5}\]
ihr Integral ist. Wenn \(f(x)\) bis auf eine Menge vom Längenmaß Null verschwindet, also \(f_1\left(A(y)\right)=0\) für positives \(y\), so ist \(\int f(x)=0\).

Falls es sich, statt um eine nichtnegative, um eine (beschränkte) Funktion \(f(x)\) beliebigen Vorzeichens handelt und wir das Argument \(A\) als meßbar annehmen, so lehrt die Definition des Integrals (\Go{de-f-432}{S. 432}): ist \(f(x)\) integrabel, so sind \(f'(x)\) und \(f''(x)\) integrabel, also meßbar, und \(f(x)=f'(x)-f''(x)\) ebenfalls meßbar; ist \(f(x)\) meßbar, so sind auch \(|f(x)|\), \(f'(x)\) und \(f''(x)\) meßbar, also \(f'(x)\) und \(f''(x)\) und damit \(f(x)\) integrabel. Die Identität integrabler und meßbarer (beschränkter) Funktionen gilt also für Funktionen beliebigen Vorzeichens.

\NFolio{437}\emph{Zerlegung in Vertikalstreifen.} Eine in \(A\) definierte Funktion \(f(x)\) gibt für jede Teilmenge \(P\) von \(A\) eine Teilfunktion \(f(x|P)\), deren Integrale (über das Argument \(P\)) wir mit
\[\upint f(x|P),\quad\lowint f(x|P),\quad\int f(x|P)\]
bezeichnen. Diese Integrale sind für nichtnegatives \(f(x)\)
\[\varphi_2(Q),\quad\psi_2(Q),\quad f_2(Q),\]
wenn \(Q=\sum_x^P B_x\) die der Teilfunktion entsprechende Ordinatenmenge ist. Wenn \(P\) in \(A\) meßbar ist, so ist auch \(Q\) in \(B\) meßbar; denn ist \(P=\gD(A,M)\), so ist \(Q=\gD(B,N)\), wo \(N\) eine über der linear meßbaren Menge \(M\) errichtete Ordinatenmenge von konstanter, hinreichend großer Höhe ist. Wird \(A\) in eine endliche oder abzählbare Menge paarweise fremder Summanden \(A=A_1+A_2+\ldots\) zerlegt, so entspricht dieser eine Zerlegung \(B=B_1+B_2+\ldots\) der Ordinatenmenge, und aus den Formeln \Go{de-K10-3}{§ 3}, (6), (7) folgt
\[\upint f(x)\leqq\sum\upint f(x|A_n),\quad\lowint f(x)\geqq\sum\lowint f(x|A_n).\]
Nehmen wir aber insbesondere die \(A_n\) \emph{in \(A\) meßbar} an, so sind auch die \(B_n\) in \(B\) meßbar und es gelten die Gleichungen
\[\upint f(x)=\sum\upint f(x|A_n),\quad\lowint f(x)=\sum\lowint f(x|A_n),\tag{6}\]
von denen man unmittelbar sieht, daß sie, und zwar mit absoluter Konvergenz der Reihen rechterhand, für eine Funktion beliebigen Vorzeichens bestehen bleiben. Ist \(f(x)\) integrabel, so auch jedes \(f(x|A_n)\), und dann gilt
\[\int f(x)=\sum\int f(x|A_n).\tag{7}\]
Insbesondere ist dies alles richtig, wenn \(A\) und die \(A_n\) (absolut) meßbar sind.

Um hiervon eine Anwendung zu machen, nehmen wir \(A\) als Intervall \((a,b)\) und \(f(x)\) als integrabel an; unter \(\int_\alpha^\beta f(x)\) verstehen wir das Integral über ein Teilintervall \((\alpha,\beta)\) für \(\alpha\leqq\beta\) und setzen
\[\int_\beta^\alpha f(x)=-\int_\alpha^\beta f(x).\]
Ob wir die Endpunkte des Intervalls mitzählen, ist natürlich belanglos, da einzelne Ordinaten das Flächenmaß 0 haben. Sind alle diese Intervallintegrale (oder nur die bei fester unterer und variabler oberer Grenze) bekannt, so ist \(\int f(x|P)\) für jede meßbare \NFolio{438}Teilmenge \(P\) von \(A\) bekannt; denn nach (7) erhält man das Integral über ein Gebiet \(G\) als Summe von Integralen über paarweise fremde Intervalle, das Integral über eine abgeschlossene Menge \(F\) als Differenz von Integralen über \(A\) und \(G\) (\(A-F\) ist, von den Endpunkten von \(A\) eventuell abgesehen, ein \(G\)), das Integral über eine Menge \(F_\sigma\) wieder nach (7), da wir mit aufsteigenden \(F_n\)
\[F_\sigma=\gS(F_1,F_2,\ldots)=F_1+(F_2-F_1)+(F_3-F_2)+\ldots\]
annehmen können, endlich für eine beliebige meßbare Menge \(P\), die wir ja in ein \(F_\sigma\) mit gleichem Maß und eine Menge vom Maße Null zerlegen können, \(\int f(x|P)=\int f(x|F_\sigma)\). Wenn insbesondere alle Intervallintegrale verschwinden, so auch alle Integrale über meßbare Teilmengen; dann muß aber \(f(x)\) bis auf eine Menge vom Maße Null verschwinden. Denn ist \(P\) die meßbare Menge der Stellen, wo \(f(x)>0\), so folgt aus dem Verschwinden von \(\int f(x|P)\) nach \Go{de-f-435}{S. 435}, daß \(P\) vom Maße Null sein muß, und das Gleiche für die Menge der Stellen mit \(f(x)<0\). Also: \emph{eine in \((a,b)\) integrable Funktion \(f(x)\), deren Integral in jedem Teilintervall verschwindet, verschwindet selbst bis auf eine Menge vom Maße Null.}

Kehren wir zu den Formeln (6) zurück; wir wollen jetzt \(A\) als \emph{meßbar} und eine Zerlegung in endlich viele \emph{meßbare} Mengen
\[A=A_1+A_2+\ldots+A_n=\sum A_i\]
annehmen; zur Abkürzung setzen wir
\[\delta_i=f_1(A_i),\quad\sum\delta_i=f_1(A).\]
Ist weiter \(\mu_i\) die obere, \(\lambda_i\) die untere Schranke von \(f(x)\) in \(A_i\), so gibt die Ungleichung \(\lambda_i\leqq f(x|A_i)\leqq\mu_i\) durch Integration über \(A_i\)
\[\lambda_i\delta_i\leqq\lowint f(x|A_i)\leqq\upint f(x|A_i)\leqq\mu_i\delta_i,\]
\[\sum\lambda_i\delta_i\leqq\lowint f(x)\leqq\upint f(x)\leqq\sum\mu_i\delta_i.\tag{8}\]
Nennt man \(\Phi\) die untere Schranke der oberen Summen \(\sum\mu_i\delta_i\), \(\Psi\) die obere Schranke der unteren Summen \(\sum\lambda_i\delta_i\) bei allen möglichen Zerlegungen, so ist also
\[\upint f(x)\leqq\Phi,\quad\lowint f(x)\geqq\Psi.\tag{9}\]
Wir werden nachher sehen, daß hierin die Gleichheitszeichen gelten, sodaß wir damit die beiden \Name{Lebesgue}schen Integrale in formal ähnlicher Weise wie die \Name{Darboux}schen erklären können, nur daß statt der speziellen Zerlegungen in Intervalle die allgemeinen in meßbare Mengen zu betrachten sind.

\NFolio{439}Ist zunächst \(f(x)\) meßbar oder integrabel, so gehört zu den fraglichen Zerlegungen die folgende: wenn alle Werte von \(f(x)\) zwischen \(c\) und \(d\) liegen, so teilen wir dies Intervall wieder durch Einschaltung von Zwischenpunkten
\[c=y_0<y_1<y_2<\ldots<y_{n-1}<y_n=d\]
und setzen
\[A_i=A(y_{i-1})-A(y_i),\]
d. h.
\[A_i=\text{ Menge der Stellen, wo }y_{i-1}\leqq f(x)<y_i;\]
denn diese Mengen sind meßbar. Da dann \(\mu_i\leqq y_i\), \(\lambda_i\geqq y_{i-1}\), so kann die Differenz der oberen und unteren Summe
\[\sum(\mu_i-\lambda_i)\delta_i\leqq\sum(y_i-y_{i-1})\delta_i\]
beliebig klein gemacht werden, indem man die Teilintervalle \(y_i-y_{i-1}<\varepsilon\) wählt (die Summe wird dann \(<\varepsilon\cdot\sum\delta_i=\varepsilon\cdot f_1(A)\)). Für eine integrable Funktion ist also in der Tat
\[\int f(x)=\Phi=\Psi,\]
das Integral die untere Schranke der oberen und zugleich die obere Schranke der unteren Summen.

Sind \(f(x)\) und \(g(x)\), also auch \(h(x)=f(x)+g(x)\) integrable Funktionen in \(A\), so gilt für die bezüglichen Schranken in irgend einer Teilmenge von \(A\)
\[\mu_h\leqq\mu_f+\mu_g,\quad\lambda_h\geqq\lambda_f+\lambda_g\tag{10}\]
und demnach
\[\int h(x)\leqq\int f(x)+\int g(x),\quad\int h(x)\geqq\int f(x)+\int g(x),\]
also
\[\int(f(x)+g(x))=\int f(x)+\int g(x),\]
das Integral der Summe ist die Summe der Integrale.

Für eine Konstante \(c\) ist
\[\int cf(x)=c\cdot\int f(x).\]
Wenn die in \(A\) definierten, integrablen Funktionen \(f_n(x)\) \emph{gleichmäßig beschränkt} sind, d. h. eine Ungleichung
\[|f_n(x)|\leqq\mu\]
für alle \(n\) und \(x\) besteht, und wenn \(f(x)=\lim f_n(x)\), so ist
\[\int f(x)=\lim\int f_n(x),\tag{11}\]
\emph{das Integral des Limes gleich dem Limes des Integrals.}

\NFolio{440}Es ist nämlich auch \(f(x)\) integrabel (meßbar) und mit \(g_n(x)=|f_n(x)-f(x)|\)
\[\left|\int f_n(x)-\int f(x)\right|=\left|\int(f_n(x)-f(x))\right|\leqq\int g_n(x).\]
Für ein bestimmtes \(\varepsilon>0\) sei \(P_n\) die Menge der Stellen \(x\), wo \(g_n(x)<\varepsilon\), \(Q_n=A-P_n\) die Menge derer, wo \(g_n(x)\geqq\varepsilon\); in \(Q_n\) ist aber wenigstens \(g_n(x)\leqq|f_n(x)|+|f(x)|\leqq2\mu\). Da \(P_n\) und \(Q_n\) meßbar sind, so folgt
\[\int g_n(x)\leqq\varepsilon\cdot f_1(P_n)+2\mu\cdot f_1(Q_n).\]
Nun ist \(\Limsup Q_n=0\) (\Go{de-f-427}{S. 427}), \(\lim f_1(Q_n)=0\), also für hinlänglich großes \(n\) das zweite Glied der rechten Seite \(<\varepsilon\) und
\[\int g_n(x)<\varepsilon\cdot f_1(A)+\varepsilon,\quad\lim\int g_n(x)=0,\]
womit die Formel (11) bewiesen ist.

Die Tatsache, daß eine konvergente Folge integrabler Funktionen immer wieder eine integrable Funktion liefert, und die relativ geringe Einschränkung, unter der die Vertauschung von Integral und Limes (im Fall einer Funktionensumme also die Integration gliedweise) gestattet ist, bildet einen fundamentalen Vorzug der \Name{Lebesgue}schen Integrale vor den \Name{Riemann}schen, bei denen die gleichmäßige Konvergenz --- eine freilich auch zu enge Bedingung --- gefordert zu werden pflegt.

Um Anwendungen davon zu geben, sei \(B\) eine beschränkte ebene Punktmenge, nicht mehr notwendig eine Ordinatenmenge, \(B_x\) ihr Durchschnitt mit der zur Abszisse \(x\) gehörigen Geraden parallel der Ordinatenachse, \(A\) die Projektion von \(B\) auf die Abszissenachse oder eine diese Projektion enthaltende beschränkte Teilmenge der Abszissenachse, etwa ein hinreichend großes Intervall, so daß außerhalb \(A\) jedenfalls \(B_x=0\) und \(B=\sum_x^A B_x\) ist. Wir suchen einen Zusammenhang zwischen dem Flächenmaß von \(B\) und den Längenmaßen der \(B_x\).

Ist \(B\) zunächst ein Polygon \(P\), so ist \(P_x\) eine Summe endlich vieler Strecken und
\[f_2(P)=\int f_1(P_x).\]
Denn die Ordinatenmenge zur Funktion \(f_1(P_x)\) ist offenbar selbst ein Polygon, dessen Flächengleichheit mit \(P\) elementargeometrisch bewiesen werden kann, durch Zerlegung in rechtwinklige Dreiecke mit Katheten parallel den Koordinatenachsen.

Ist ferner \(G\) ein ebenes Gebiet, so läßt sich dies als Summe einer aufsteigenden Folge \(P_1\subseteqq P_2\subseteqq\ldots\) von Polygonen darstellen; entsprechend ist das lineare Gebiet \(G_x\) die Summe der Folge \NFolio{441}\(P_{1x}\subseteqq P_{2x}\subseteqq\ldots\). Nach der Limeseigenschaft der \Name{Lebesgue}schen Integrale ist
\[\begin{aligned}f_2(G)&=\lim f_2(P_n)=\lim\int f_1(P_{nx})\\&=\int\lim f_1(P_{nx})=\int f_1(G_x).\end{aligned}\]
Entsprechendes gilt für eine abgeschlossene Menge \(F\), die ja als Durchschnitt einer absteigenden Polygonfolge darstellbar ist. Wir haben also
\[f_2(G)=\int f_1(G_x),\quad f_2(F)=\int f_1(F_x).\]
Für eine beliebige Menge \(B\) bestimme man ein ebenes Gebiet \(G\supseteqq B\) mit \(f_2(G)<\varphi_2(B)+\varepsilon\); \(G_x\supseteqq B_x\) ist ein lineares Gebiet, also \(f_1(G_x)\geqq\varphi_1(B_x)\). Das gibt
\[\varphi_2(B)+\varepsilon>f_2(G)=\int f_1(G_x)=\upint f_1(G_x)\geqq\upint\varphi_1(B_x)\]
und die erste der Ungleichungen
\[\varphi_2(B)\geqq\upint\varphi_1(B_x),\quad\psi_2(B)\leqq\lowint\psi_1(B_x);\tag{12}\]
die zweite erhält man durch entsprechende Verwendung einer Menge \(F\subseteqq B\). Ist \(B\) meßbar, so folgt
\[\upint\varphi_1(B_x)\leqq\lowint\psi_1(B_x),\]
also die Gleichheit dieser beiden Integrale und der beiden andern; d. h. \(\varphi_1(B_x)\) und \(\psi_1(B_x)\) sind integrabel und
\[f_2(B)=\int\varphi_1(B_x)=\int\psi_1(B_x).\tag{13}\]

\emph{Approximation durch integrable Funktionen.} Zu jeder Funktion \(f(x)\) gibt es eine integrable Funktion \(\bar{f}(x)\geqq f(x)\) und eine integrable Funktion \(\underline{f}(x)\leqq f(x)\) mit
\[\upint f(x)=\int\bar{f}(x),\quad\lowint f(x)=\int\underline{f}(x).\tag{14}\]
Denn ist \(f(x)\) in \(A\) definiert und zunächst \(\geqq0\), so bestimme man zu seiner Ordinatenmenge \(B\) eine meßbare Menge \(M\supseteqq B\) (z. B. ein \(G_\delta\)) mit \(f_2(M)=\varphi_2(B)\). Man kann dieses \(M\) durch jede meßbare Menge zwischen \(M\) und \(B\) ersetzen, so durch die (bei linear meßbarem \(A\) eben meßbare) Menge \(\sum_x^A M_x\); die Funktion
\[\varphi_1(M_x)\geqq\varphi_1(B_x)=f(x)\]
ist integrabel und ihr Integral \(=\varphi_2(B)\). Die erste und analog die zweite Behauptung gilt also für eine nichtnegative Funktion \(f(x)\); man überträgt sie unmittelbar auf eine Funktion beliebigen Vorzeichens.

\NFolio{442}Damit ist unmittelbar zu erkennen, daß in den Formeln (9) die Gleichheitszeichen gelten, also \(\upint f\) die untere Schranke \(\Phi\) der oberen Summen \(\sum\mu_i\delta_i\) und \(\lowint f\) die obere Schranke \(\Psi\) der unteren Summen \(\sum\lambda_i\delta_i\) ist. Denn \(\upint f=\int\bar{f}\) ist die untere Schranke der oberen Summen \(\sum\bar{\mu}_i\delta_i\geqq\mu_i\delta_i\)\Sic{h40}, also \(\geqq\Phi\), was mit (9) kombiniert \(\upint f=\Phi\) ergibt; ebenso \(\lowint f=\Psi\).

Hieraus mit Hilfe von (10) oder durch Verwendung approximierender integrabler Funktionen findet man die Ungleichungen
\[\left\{\begin{aligned}\upint(f+g)&\leqq\upint f+\upint g,\\\lowint(f+g)&\geqq\lowint f+\lowint g.\end{aligned}\right.\tag{15}\]
Vertauscht man \(g\) mit \(-g\), so liefert die erste
\[\upint(f-g)\leqq\upint f-\lowint g\]
oder mit Ersetzung von \(f\) durch \(f+g\) die erste der beiden Formeln
\[\left\{\begin{aligned}\upint(f+g)&\geqq\upint f+\lowint g,\\\lowint(f+g)&\leqq\upint f+\lowint g.\end{aligned}\right.\tag{16}\]
Diese Summenformeln für Funktionen entsprechen denen für Mengen (\Go{de-K10-3}{§ 3}, (3)), was übrigens cum grano salis zu verstehen ist: sind \(B_1\) und \(B_2\) die Ordinatenmengen der nichtnegativen Funktionen \(f_1(x)\) und \(f_2(x)\), so ist \(B=\gS(B_1,B_2)\) die Ordinatenmenge nicht von \(f_1(x)+f_2(x)\), sondern von \(f(x)=\max[f_1(x),f_2(x)]\), und \(B'=\gD(B_1,B_2)\) die von \(f'(x)=\min[f_1(x),f_2(x)]\).

Auf die Theorie der \emph{uneigentlichen} Integrale, wo Argument und Funktion unbeschränkt sein können,\Fn{Man wird hier sogar zweckmäßig die uneigentlichen Funktionswerte \(+\infty\), \(-\infty\) zulassen; dem Wert \(+\infty\) entspricht als Ordinate eine Halbgerade \(y\geqq0\).} wollen wir nicht eingehen; wir bemerken nur, daß bei Zugrundelegung derselben Definitionen wie \Go{de-f-432}{S. 432} mit \(\int f(x)\) auch \(\int|f(x)|\) existiert, also nur die sogenannten \emph{absolut konvergenten} Integrale auf diese Weise in Betracht gezogen werden. Die weitere Behandlung ist der hier gegebenen analog, wenn auch nicht alles buchstäblich zu übertragen ist; z. B. wird man bei der Zerlegung in Horizontal- und Vertikalstreifen auch abzählbar viele Summanden berücksichtigen müssen.

\UnitStart{K10-6}{2}{§ 6. Differentiation und Integration}{0}
\NFolio{443}\SecTitle{§ 6. Differentiation und Integration.}
In dem abgeschlossenen Intervall \((a,b)\) sei eine reelle Funktion \(f(x)\) definiert.\Fn{In diesem Paragraphen ist die Beschränkung auf Funktionen einer reellen Variablen nicht nur formaler Natur.} Man teile das Intervall durch Einschiebung von Zwischenpunkten
\[a=x_0<x_1<x_2<\ldots<x_{n-1}<x_n=b\]
und bilde die Summe der Beträge der Funktionsdifferenzen
\[v_0=\sum|f(x_i)-f(x_{i-1})|\quad(i=1,2,\ldots,n).\]
Wenn diese \(v_0\), für alle Intervallteilungen, eine beschränkte Menge bilden, so heißt die Funktion von \emph{beschränkter Variation}; die obere Schranke \(v\) der \(v_0\) heißt die (totale) Variation von \(f(x)\) im Intervall \((a,b)\).

Bezeichnet man mit \(p_0\) die Summe der positiven, mit \(-n_0\) die Summe der negativen unter den Differenzen \(f(x_i)-f(x_{i-1})\) (natürlich \(p_0=0\), wenn keine positiven existieren), so ist
\[v_0=p_0+n_0,\quad f(b)-f(a)=p_0-n_0.\]
Die oberen Schranken \(p\), \(n\) der Zahlen \(p_0\), \(n_0\) bei allen Intervallteilungen heißen die positive und negative Variation von \(f(x)\). Da \(f(b)-f(a)\) von der Intervallteilung unabhängig ist, so folgt aus
\[p_0=\frac{1}{2}v_0+\frac{1}{2}[f(b)-f(a)],\quad n_0=\frac{1}{2}v_0-\frac{1}{2}[f(b)-f(a)],\]
daß diese Gleichungen auch beim Übergang zu den oberen Schranken bestehen bleiben, also
\[v=p+n,\quad f(b)-f(a)=p-n.\]
Ist \(f(x)\) im Intervall \((a,b)\) von beschränkter Variation, so auch in jedem Intervall \((a,x)\) für \(a\leqq x\leqq b\). Werden die totale, positive, negative Variation in diesem Intervall mit \(v(x)\), \(p(x)\), \(n(x)\) bezeichnet, so sind dies offenbar monoton wachsende Funktionen, d. h. \(v(x)\leqq v(x')\) für \(x<x'\). Es folgt daraus, daß eine Funktion beschränkter Variation
\[f(x)=f(a)+p(x)-n(x)\]
als \emph{Differenz (oder Summe) zweier monotoner Funktionen} dargestellt werden kann, übrigens, wie man unmittelbar erkennt, eine stetige Funktion beschränkter Variation als Differenz stetiger monotoner Funktionen. Umgekehrt ist eine monotone Funktion jedenfalls von beschränkter Variation, da hier stets \(v_0=|f(b)-f(a)|\) ist, und die Summe oder Differenz zweier Funktionen von beschränkter Variation ist wieder eine solche.

\NFolio{444}Bilden wir eine \emph{wohlgeordnete, abgeschlossene} Menge
\[X=\{x_0,x_1,\ldots,x_\xi,\ldots,x_\eta\}\]
mit \(x_0=a\), \(x_\eta=b\). Ist \(f(x)\) in \((a,b)\) \emph{stetig und von beschränkter Variation} \(v\), so ist
\[f(b)-f(a)=\sum_\xi[f(x_{\xi+1})-f(x_\xi)]\quad(\xi<\eta).\tag{1}\]
Für endliches \(\eta\) ist dies evident. Ist \(\eta\) unendlich, so ist es abzählbar, da jede wohlgeordnete lineare Punktmenge höchstens abzählbar ist (\Go{de-f-279}{S. 279}). Da nun die Summe der Beträge endlich vieler Glieder der Reihe rechterhand stets \(\leqq v\) ist, so ist diese Reihe absolut konvergent, ebenso ihre Teilreihen. Hiernach ist durch Induktion leicht zu beweisen, daß die behauptete Formel für die angenommene Menge \(X\) vom Typus \(\eta+1\) gilt, wenn sie für alle Mengen des Typus \(\xi+1\) \((\xi<\eta)\) richtig ist. Der Schluß von \(\eta\) auf \(\eta+1\) ist evident. Ist \(\eta\) hingegen Limeszahl und zwar Limes der Folge \(0=\eta_0<\eta_1<\eta_2<\ldots\), so erhält man durch Spaltung in Teilreihen (die wegen der absoluten Konvergenz zulässig ist)
\[\sum_\xi=\sum_{\xi_1}+\sum_{\xi_2}+\ldots,\]
wobei diese Indices gemäß den Ungleichungen
\[\eta_0\leqq\xi_1<\eta_1,\ \eta_1\leqq\xi_2<\eta_2,\ldots\]
variieren, also
\[\begin{aligned}\sum_\xi&=[f(x_{\eta_1})-f(x_{\eta_0})]+[f(x_{\eta_2})-f(x_{\eta_1})]+\ldots\\&=\lim f(x_{\eta_n})-f(x_0).\end{aligned}\]
Da nun die Menge \(X\) abgeschlossen war, so ist \(\lim x_{\eta_n}=x_\eta\), und da \(f(x)\) stetig sein sollte, \(\lim f(x_{\eta_n})=f(x_\eta)\), mithin
\[\sum_\xi=f(x_\eta)-f(x_0)=f(b)-f(a).\]

Sei jetzt \(f(x)\) eine im Intervall \(A=(a,b)\) definierte Funktion, \emph{deren sämtliche Differenzenquotienten}
\[f(\alpha,\beta)=\frac{f(\beta)-f(\alpha)}{\beta-\alpha}\]
\emph{eine beschränkte Menge bilden}; \(f(x)\) ist offenbar stetig und von beschränkter Variation. Ihre vier Ableitungen (\Go{de-f-396}{S. 396}) sind beschränkt und meßbar, also integrabel. Sei etwa
\[g(x)=\limsup_{h=0}f(x,x+h)\quad(h>0)\]
die obere rechte Ableitung (\(g(b)\) ein beliebiger Wert); wir wollen zeigen, daß
\[\int g(x)=f(b)-f(a).\tag{2}\] \NFolio{445}Nach dem Begriff des oberen Limes gibt es für jedes \(x\) außer \(b\) und jedes positive \(\varepsilon\) beliebig kleine (positive) Werte von \(h\), für die
\[f(x,x+h)>g(x)-\varepsilon,\]
während zugleich für alle hinreichend kleinen Werte von \(h\)
\[f(x,x+h)<g(x)+\varepsilon;\]
es gibt also beliebig kleine \(h\), die beide Ungleichungen erfüllen.

Wählen wir die positive Zahl \(\mu\) so groß, daß für alle \(x\)
\[|g(x)|<\mu\]
und teilen das Intervall \((-\mu,\mu)\) in \(n\) der Einfachheit wegen gleichlange Teilintervalle \((y_{i-1},y_i)\) mit \(y_i=-\mu+\frac{i}{n}\cdot2\mu\); ist \(A_i\) die Menge der Stellen, wo
\[y_{i-1}<g(x)\leqq y_i,\quad(i=1,2,\ldots,n)\]
so ist
\[\sum y_{i-1}f_1(A_i)\leqq\int g(x)\leqq\sum y_if_1(A_i).\tag{3}\]
Die äußeren Glieder unterscheiden sich wegen
\[A=\sum A_i,\quad f_1(A)=\sum f_1(A_i)=b-a\]
um \(\frac{2\mu}{n}(b-a)\), also um beliebig wenig für hinreichend großes \(n\). Wir schließen ferner jede Menge \(A_i\) in ein lineares Gebiet \(G_i\) ein mit
\[f_1(G_i)<f_1(A_i)+\frac{1}{n^2}.\]
Ist \(a\leqq x<b\), und gehört \(x\) zu \(A_i\), so gibt es wegen \(y_{i-1}<g(x)<y_{i+1}\) beliebig kleine positive \(h\) derart, daß \(x+h\leqq b\) und
\[y_{i-1}<f(x,x+h)<y_{i+1};\]
wir wählen unter diesen ein (von \(x\) abhängiges) \(h=h(x)\) derart, daß das Intervall
\[J(x)=\text{ Menge der Punkte }u\text{ mit }x\leqq u<x+h(x)\]
noch dem Gebiet \(G_i\) angehört. Den rechten Endpunkt dieses dem Punkte \(x\) zugeordneten Intervalls bezeichnen wir noch mit
\[\varphi(x)=x+h(x).\]
Man kann nun mit einer endlichen oder abzählbaren Menge \emph{paarweise fremder} Intervalle \(J(x)\) das Gesamtintervall in folgender Weise bedecken. Wir weisen gewissen Ordnungszahlen \(<\omega_1\) Punkte des Intervalls \(A\) zu, indem wir durch Induktion definieren: \(x_0=a\) und für \(\eta>0\)
\[x_\eta=\text{ obere Schranke von }\varphi(x_\xi)\text{ für }\xi<\eta,\]
vorausgesetzt, daß alle \(x_\xi\) definiert und \(<b\) sind. Betrachtungen, \NFolio{446}wie sie dem Leser nun schon geläufig sind, lehren, daß hiermit eine \emph{wohlgeordnete abgeschlossene} Menge
\[X=\{x_0,x_1,\ldots,x_\xi,\ldots,x_\eta\}\]
mit \(x_0=a\) und \(x_\eta=b\) definiert wird; ihr Anfang lautet, falls sie unendlich ist,
\[x_0=a,\ x_1=\varphi(x_0)>x_0,\ x_2=\varphi(x_1)>x_1,\ldots,x_\omega=\lim x_\nu,\ldots.\]
Für \(\xi<\eta\) ist \(J(x_\xi)\) das wie oben bestimmte Intervall zwischen \(x_\xi\) incl. und \(\varphi(x_\xi)=x_{\xi+1}\) excl. Bedeutet noch \(J_i\) die Summe derjenigen Intervalle \(J(x_\xi)\), deren linke Endpunkte \(x_\xi\) zu \(A_i\) gehören, so ist
\[A-\{b\}=\sum_\xi J(x_\xi)=\sum_i J_i;\]
jedes \(J_i\) ist als Intervallsumme meßbar und
\[\sum f_1(J_i)=b-a.\]
Nach Konstruktion ist nun, wenn \(x_\xi\) zu \(A_i\) gehört,
\[\begin{gathered}y_{i-1}<f(x_\xi,x_{\xi+1})<y_{i+1},\\y_{i-1}(x_{\xi+1}-x_\xi)<f(x_{\xi+1})-f(x_\xi)<y_{i+1}(x_{\xi+1}-x_\xi).\end{gathered}\]
Also durch Summation über alle \(\xi<\eta\), wobei drei absolut konvergente Reihen entstehen, und auf Grund von (1)
\[\sum y_{i-1}f_1(J_i)\leqq f(b)-f(a)\leqq\sum y_{i+1}f_1(J_i);\tag{4}\]
die äußeren Glieder dieser Ungleichung unterscheiden sich um \(\frac{4\mu}{n}\cdot(b-a)\).

Endlich vergleichen wir noch die linken Glieder in (3) und (4) mit einander und mit \(\sum y_{i-1}f_1(G_i)\), wobei zu beachten ist, daß \(J_i\) und \(A_i\) Teilmengen von \(G_i\) sind. Demnach ist
\[|\sum y_{i-1}[f_1(G_i)-f_1(A_i)]|\leqq\mu\cdot\sum[f_1(G_i)-f_1(A_i)]<\frac{\mu}{n},\]
ebenso
\[|\sum y_{i-1}[f_1(G_i)-f_1(J_i)]|\leqq\mu\cdot\sum[f_1(G_i)-f_1(J_i)]<\frac{\mu}{n},\]
also
\[|\sum y_{i-1}[f_1(J_i)-f_1(A_i)]|<\frac{2\mu}{n}.\]
Für hinreichend großes \(n\) unterscheiden sich also die sämtlichen in (3) und (4) verglichenen Größen beliebig wenig von einander, womit die Gleichung (2) bewiesen ist.

Dies gilt natürlich für jede der vier Ableitungen. Also:

\emph{Ist \(f(x)\) eine im Intervall \((a,b)\) definierte Funktion mit beschränkten Differenzenquotienten, \(g(x)\) eine ihrer vier Ableitungen, so ist}
\[\int_a^b g(x)=f(b)-f(a).\] \NFolio{447}Für irgend zwei dieser Ableitungen ist \(\int_a^b(g_1(x)-g_2(x))=0\), und da dies \emph{auch für jedes Teilintervall} gilt, so ist (\Go{de-f-438}{S. 438}) \(g_1(x)=g_2(x)\) bis auf eine Menge vom Maße Null. Je zwei dieser Ableitungen und danach alle vier stimmen bis auf eine Menge vom Maße Null überein; bis auf eine Menge vom Maße Null hat also \(f(x)\) eine einzige Ableitung \(f'(x)\) oder \emph{jede Funktion mit beschränkten Differenzenquotienten ist bis auf eine Menge vom Maße Null differenzierbar.}

Ist \(f(x)\) in \((a,b)\) integrabel, so hat ihr Integral
\[F(x)=\int_a^x f(x)\]
beschränkte Differenzenquotienten, denn \(F(\alpha,\beta)=\int_a^\beta f(x):(\beta-\alpha)\)\Sic{h41} ist dem Betrage nach höchstens gleich der oberen Schranke von \(|f(x)|\) im Gesamtintervall. Ist \(g(x)\) eine der Ableitungen von \(F(x)\), so ist
\[\int_a^b g(x)=F(b)=\int_a^b f(x),\]
und daraus folgt wie oben, daß bis auf eine Menge vom Maße Null \(f(x)\) die Ableitung von \(F(x)\) ist. \emph{Jede integrable oder meßbare} (beschränkte) \emph{Funktion ist bis auf eine Menge vom Maße Null eine Ableitung, also Limes einer Folge stetiger Funktionen}; man vergleiche dies mit den Betrachtungen über \Name{Baire}sche Funktionen in \Go{de-K10-4}{§ 4}, IV.

Diese Sätze gewinnen natürlich noch an Interesse, wenn man sie von den durch Beschränkung auf eigentliche Integrale gebotenen Voraussetzungen befreit. Für den vorletzten Satz über die Differenzierbarkeit einer Funktion mit beschränkten Differenzenquotienten ist diese Verallgemeinerung ohne Herbeiziehung uneigentlicher Integrale möglich und gibt den schönen Satz von \Name{Lebesgue}:

\emph{Jede stetige Funktion von beschränkter Variation ist bis auf eine Menge vom Maße Null differenzierbar.}

Es genügt, dies für die monotonen Funktionen zu beweisen. Ist \(y=f(x)\) im Intervall \((x_0,x_1)\) stetig und monoton (nichtabnehmend) mit \(y'\geqq y\) für \(x'>x\), so ist, mit einer willkürlichen positiven Konstanten \(\beta\),
\[t=x+\beta y\]
ebenfalls stetig und monoton (wachsend) mit \(t'>t\) für \(x'>x\). Führen wir \(t\) als unabhängige Variable ein, so werden \(x=x(t)\), \(y=y(t)\) \NFolio{448}Funktionen von \(t\) im Intervall \((t_0,t_1)\) mit beschränkten Differenzenquotienten, denn es folgt für zusammengehörige Werte
\[\begin{gathered}t'-t=x'-x+\beta(y'-y),\\0\leqq\frac{x'-x}{t'-t}\leqq1,\quad0\leqq\frac{y'-y}{t'-t}\leqq\frac{1}{\beta}.\end{gathered}\]
Bis auf eine Menge \(T_0\) (von Zahlen \(t\)) vom Maße Null sind also \(x(t)\), \(y(t)\) gleichzeitig differenzierbar. Ist ferner \(\xi(t)\) die untere rechte Ableitung von \(x(t)\), so ist
\[x_1-x_0=\int_{t_0}^{t_1}\xi(t),\]
und bedeutet \(T_1\) die Menge der Stellen \(t\), wo \(\xi(t)=0\), \(T_2\) die der übrigen, also \((t_0,t_1)=T_1+T_2\), so folgt, weil überall \(\xi(t)\leqq1\),
\[x_1-x_0\leqq f_1(T_2)=t_1-t_0-f_1(T_1),\]
also hat \(T_1\) ein Längenmaß
\[f_1(T_1)\leqq t_1-t_0-(x_1-x_0)=\beta(y_1-y_0).\]
Bis auf die Menge \(T=\gS(T_0,T_1)\) vom Maße \(\leqq\beta(y_1-y_0)\) sind also gleichzeitig die Ableitungen \(\frac{dx}{dt}>0\) und \(\frac{dy}{dt}\), also auch die Ableitung \(\frac{dy}{dx}\) vorhanden. Der Menge \(T\) entspricht als Bild vermöge \(x=x(t)\) eine Menge \(X\) vom äußeren Maße \(\varphi_1(X)\leqq f_1(T)\), wie man unmittelbar erkennt, wenn man \(T\) in ein lineares Gebiet einschließt und beachtet, daß einem \(t\)-Intervall stets ein \(x\)-Intervall von höchstens derselben Länge \(x'-x\leqq t'-t\) entspricht. Die Menge der Stellen \(x\), wo \(\frac{dy}{dx}\) nicht existiert, ist \(\subseteqq X\), hat also ein äußeres Maß \(\leqq\beta(y_1-y_0)\), also, da \(\beta\) beliebig ist, das Maß Null; die monotone Funktion \(y=f(x)\) ist bis auf eine Menge vom Maße Null differenzierbar.

\UnitStart{A}{1}{Anhang}{1}
\NFolio{449}\ChapNo{Anhang.}
\ChapTitle{Nachträge und Anmerkungen.}
Zusammenfassende Darstellungen der Mengenlehre sind:

A. \Name{Schoenflies}, Die Entwickelung der Lehre von den Punktmannigfaltigkeiten. Erster Teil (Leipzig 1900), zweiter Teil (Leipzig 1908). Jahresbericht der Deutschen Mathematiker-Vereinigung, 8. Bd. und 2. Ergänzungsband.\Fn{Als \emph{Bericht} I, II zitiert. Mit Rücksicht auf den gedachten Leserkreis des vorliegenden Buches ist darauf hinzuweisen, daß der \Name{Schoenflies}sche Bericht für Anfänger nicht geeignet ist, während der kritische Leser aus ihm reiche Anregung schöpfen und die erstaunlich umfassende Darstellung eines so ausgedehnten Gebietes nach Verdienst beurteilen wird.}

A. \Name{Schoenflies}, Entwickelung der Mengenlehre und ihrer Anwendungen, erste Hälfte (Leipzig u. Berlin 1913).\Fn{Diese Umarbeitung der entsprechenden Kapitel von Bericht I ist kurz vor beendigtem Satze des vorliegenden Buches erschienen und konnte nur noch in diesem Anhang berücksichtigt werden; sie ist als \emph{Mengenlehre} zitiert.}

W. H. \Name{Young} und \Name{Grace Chisholm Young}, The theory of sets of points (Cambridge 1906).

Wir verweisen den Leser auf diese Werke insbesondere zur Ergänzung unserer Quellenangaben.

\UnitStart{A1}{2}{Erstes Kapitel}{0}
\SecTitle{Erstes Kapitel.}
\Head{\SecMark{A1-1}{§ 1}\Go{de-K1-1}{§ 1}.}
\Go{de-f-1}{S. 1}. G. \Name{Cantor} hat seine Forschungen in zahlreichen kleineren Abhandlungen niedergelegt, von denen ein Teil (in französischer Übersetzung) in Acta math. \textbf{2} (1883) gesammelt ist. Häufiger zu nennen sind die folgenden, als \emph{Punktmengen} und \emph{Beiträge} zitierten:

Über unendliche lineare Punktmannigfaltigkeiten:

I. Math. Ann. \textbf{15} (1879).

II. Math. Ann. \textbf{17} (1880).

III. Math. Ann. \textbf{20} (1882).

IV. Math. Ann. \textbf{21} (1883).

V. Math. Ann. \textbf{21} (1883).

VI. Math. Ann. \textbf{23} (1884). \NFolio{450}V ist auch separat erschienen: Grundlagen einer allgemeinen Mannigfaltigkeitslehre (Leipzig 1883).

Beiträge zur Begründung der transfiniten Mengenlehre:

I. Math. Ann. \textbf{46} (1895).

II. Math. Ann. \textbf{49} (1897). Der Ausdruck Paradoxieen des Unendlichen ist Titel einer Schrift von B. \Name{Bolzano} (Leipzig 1851, 2. Aufl. Berlin 1889).

\Go{de-f-2}{S. 2}. E. \Name{Zermelo}, Untersuchungen über die Grundlagen der Mengenlehre I, Math. Ann. \textbf{65} (1908). Die wirklichen und angeblichen Antinomieen der Mengenlehre haben zu ausgedehnten Kontroversen Anlaß gegeben. Das Paradoxon der „Menge aller Ordnungszahlen“ wurde von C. \Name{Burali-Forti} bemerkt: Una questione sui numeri transfiniti, Rend. Palermo \textbf{11} (1897); das mehr logischen als mathematischen Typus tragende Paradoxon der „Menge aller sich selbst nicht enthaltenden Mengen“ von B. \Name{Russell}, The principles of mathematics I (Cambridge 1903), ch. X. Vgl. die Darstellung bei G. \Name{Hessenberg}, Grundbegriffe der Mengenlehre (Göttingen 1906) und das soeben erschienene nachgelassene Werk von J. \Name{König}, Neue Grundlagen der Logik, Arithmetik und Mengenlehre (Leipzig 1914).

Hierher gehört auch die vielumstrittene Frage, unter welchen Bedingungen ein mathematisches Objekt, etwa eine Zahl, eine Menge, eine Funktion als „definiert“ anzusehen sei (die Frage nach der Definition einer „Definition“). Wir folgen der freien Auffassung \Name{Cantors} (Punktmengen III) und verlangen nicht, daß die logische Disjunktion, ob ein Ding einer Menge angehört oder nicht, mit unseren aktuellen Mitteln wirklich entschieden werden könne. Eine reelle Zahl ist entweder algebraisch oder transzendent, und damit ist die Menge der transzendenten Zahlen „wohldefiniert“, obgleich man zur Zeit der ebengenannten \Name{Cantor}schen Abhandlung noch nicht wußte, daß \(\pi\) zu ihr gehört (die berühmte Arbeit von F. \Name{Lindemann} steht übrigens in demselben Annalenband an späterer Stelle), und heute noch nicht weiß, ob etwa \(\pi^\pi\) zu ihr gehört. Die Funktion \(f(x)\), die für rationales \(x\) gleich 1 und für irrationales gleich 0 ist, ist wohldefiniert, obgleich wir die Werte \(f(2^e)\), \(f(2^\pi)\), \(f(\pi^\pi)\) usw. nicht kennen. Dieser Mengenbegriff und dieser (\Name{Dirichlet}sche) Funktionenbegriff bindet sich weder an „Kriterien, die nur eine endliche Anzahl von Versuchen erfordern“, noch an „analytische Darstellungen“ u. dgl. Bekanntlich ist die gegenteilige, allerengste Einschränkung der mathematischen Definition von L. \Name{Kronecker} gefordert, aber von niemandem je ernstlich durchgeführt worden.

\NFolio{451}\Head{\SecMark{A1-6}{§ 6}\Go{de-K1-6}{§ 6}.}
\Go{de-f-14}{S. 14}. \emph{Zum Inhaltsproblem.} Die Ankündigung am Schlusse des Paragraphen bezog sich auf eine ursprünglich geplante Darstellung der Inhaltstheorie (\Go{de-K10}{Kap. X}), die jetzt zwar durch eine andere, kürzere ersetzt worden ist, über die aber folgende Angaben ein gewisses Interesse zu verdienen scheinen.

Nehmen wir an, den Mengen \(A\) eines Ringes \(\mathfrak{M}\) seien bereits „Inhalte“ \(f(A)\) zugeordnet, die das Symmetrieaxiom erfüllen (\Go{de-f-403}{S. 403}),\Fn{Die Nullmenge soll den Inhalt 0 haben, sodaß aus dem Symmetrieaxiom speziell das Summenaxiom \(f(X_1+X_2)=f(X_1)+f(X_2)\) folgt.} d. h. für
\[A_1=\gS(X_1,X_2),\quad A_2=\gD(X_1,X_2)\]
sei
\[f(X_1)+f(X_2)=f(A_1)+f(A_2).\]
Dann gilt allgemein: \emph{sind \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) Mengen des Ringes und \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\) ihre symmetrischen Grundmengen, so ist}
\[f(X_1)+f(X_2)+\ldots+f(X_m)=f(A_1)+f(A_2)+\ldots+f(A_m).\]
Man beweist dies durch den Schluß von \(m\) auf \(m+1\). Nehmen wir eine \((m+1)^{\text{te}}\) Menge \(Y\) hinzu und bezeichnen die symmetrischen Grundmengen von \(X_1,\penalty300 \ldots,\penalty300 X_m,\penalty300 Y\) mit \(C_1,\penalty300 C_2,\penalty300 \ldots,\penalty300 C_{m+1}\), so ist nach (5), \Go{de-f-12}{S. 12} für \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m+1\)
\[C_i=\gS(A_i,\gD(A_{i-1},Y)),\]
wobei \(A_{m+1}=0\) und unter \(A_0\) eine die Mengen \(X_i\), \(Y\) umfassende Menge, etwa ihre Summe zu verstehen ist. Schreiben wir \(\gD(A_i,Y)=D_i\), so ist
\[\gS(A_i,D_{i-1})=C_i,\quad\gD(A_i,D_{i-1})=D_i,\]
letzteres, weil \(A_i\subseteqq A_{i-1}\). Danach ist
\[f(C_i)+f(D_i)=f(A_i)+f(D_{i-1}),\]
also
\[\begin{aligned}&f(C_1)+f(C_2)+\ldots+f(C_{m+1})\\={}&f(A_1)+f(A_2)+\ldots+f(A_{m+1})+f(D_0)-f(D_{m+1})\\={}&f(A_1)+f(A_2)+\ldots+f(A_m)+f(Y)\\={}&f(X_1)+f(X_2)+\ldots+f(X_m)+f(Y),\end{aligned}\]
weil \(A_{m+1}=D_{m+1}=0\), \(D_0=Y\). Der Satz gilt also für \(m+1\) Mengen, wenn er für \(m\) Mengen gilt.

Hiernach läßt sich zeigen, \emph{daß es, und zwar nur auf eine einzige Weise, möglich ist, auch den Mengen des kleinsten Körpers \(\mathfrak{K}=\mathfrak{M}_\varkappa\) Inhalte zuzuordnen.} Diese Mengen lassen sich nach \Go{de-f-16}{S. 16} in der Form
\[A=(Z_1-Y_1)+(Z_2-Y_2)+\ldots+(Z_m-Y_m)\] \NFolio{452}darstellen, wo \(Z_i\) und \(Y_i\subseteqq Z_i\) Mengen aus \(\mathfrak{M}\) sind. Wenn eine die Inhalte von \(\mathfrak{M}\) unverändert lassende und das Summenaxiom erfüllende Inhaltsbestimmung für \(\mathfrak{K}\) möglich sein soll, so muß \(A\) jedenfalls den Inhalt
\[f(A)=\sum[f(Z_i)-f(Y_i)]\]
bekommen; es ist aber zu zeigen, daß dieser nur von \(A\) und nicht von der gewählten Darstellung abhängt. Ist nun gleichzeitig
\[A=(W_1-V_1)+(W_2-V_2)+\ldots+(W_n-V_n),\]
so hatten wir \Go{de-f-14}{S. 14} gesehen, daß die Mengensysteme \(Z_i\), \(V_k\) und \(Y_i\), \(W_k\) dieselben symmetrischen Grundmengen haben; nach dem verallgemeinerten Symmetriegesetze ist daher
\[\sum f(Z_i)+\sum f(V_k)=\sum f(Y_i)+\sum f(W_k),\]
also in der Tat
\[\sum[f(Z_i)-f(Y_i)]=\sum[f(W_k)-f(V_k)].\]
Da gleichzeitig \(f(A)+f(B)=f(A+B)\), so befolgen die Inhalte der Mengen von \(\mathfrak{K}\) das Summenaxiom und, weil es sich um einen Körper handelt, damit auch das Symmetrieaxiom.

Um auch den weiteren Gang der ursprünglich beabsichtigten Inhaltsdarstellung noch anzudeuten, werde in bezug auf ein bereits mit Inhalten versehenes System \(\mathfrak{M}\) jeder Menge \(A\) durch „Interpolation“ ein äußerer Inhalt \(\varphi(A)\) und ein innerer Inhalt \(\psi(A)\) zugeordnet, nämlich \(\varphi(A)\) als untere Schranke der \(f(P)\) und \(\psi(A)\) als obere Schranke der \(f(Q)\), wo \(P\supseteqq A\) und \(Q\subseteqq A\) Mengen aus \(\mathfrak{M}\) sind. Diese äußeren und inneren Inhalte genügen den Symmetrie- oder Summenformeln \Go{de-K10-2}{Kap. X, § 2}, (1), (2), (3), jenachdem \(\mathfrak{M}\) ein Ring oder ein Körper ist. Es sei dann \(\mathfrak{F}_0\) der Ring der abgeschlossenen Polygone, \(\mathfrak{G}_0\) der Ring der Polygongebiete, \(\mathfrak{K}_0\) der kleinste Körper über \(\mathfrak{F}_0\) oder \(\mathfrak{G}_0\); \(\mathfrak{F}\) der Ring der (beschränkten) abgeschlossenen Mengen, \(\mathfrak{G}\) der Ring der (beschränkten) Gebiete, \(\mathfrak{K}\) der kleinste Körper über \(\mathfrak{F}\) oder \(\mathfrak{G}\). Die elementargeometrisch definierte Inhaltsbestimmung von \(\mathfrak{F}_0\) (oder \(\mathfrak{G}_0\)) läßt sich zu einer solchen von \(\mathfrak{K}_0\) erweitern; die aus \(\mathfrak{K}_0\) (oder \(\mathfrak{F}_0\) oder \(\mathfrak{G}_0\) selbst) durch Interpolation gewonnenen äußeren und inneren Inhalte \(\varphi_0(A)\), \(\psi_0(A)\) entsprechen dem \Name{Peano-Jordan}schen Standpunkt. Die äußeren Inhalte \(\varphi_0(F)\) abgeschlossener Mengen, oder die inneren Inhalte \(\psi_0(G)\) von Gebieten erfüllen das Symmetrieaxiom, und die damit gewonnene Inhaltsbestimmung von \(\mathfrak{F}\) oder \(\mathfrak{G}\) läßt sich nun zu einer (in beiden Fällen übereinstimmenden) Inhaltsbestimmung von \(\mathfrak{K}\) erweitern. Endlich sind dann die aus \(\mathfrak{K}\) durch Interpolation hervorgehenden Zahlen \(\varphi(A)\), \(\psi(A)\) das äußere und innere \Name{Lebesgue}sche Maß von \(A\), wobei \(\mathfrak{K}\) für die Bestimmung von \(\varphi(A)\) auch durch \(\mathfrak{G}\), für die Bestimmung von \(\psi(A)\) auch durch \(\mathfrak{F}\) vertreten werden kann.

\NFolio{453}\Head{\SecMark{A1-8}{§ 8}\Go{de-K1-8}{§ 8}.}
\Go{de-f-18}{S. 18}. Der Ausdruck „fast alle“ von G. \Name{Kowalewski}, Einführung in die Infinitesimalrechnung (Leipzig 1908), S. 14.

\Head{\SecMark{A1-9}{§ 9}\Go{de-K1-9}{§ 9}.}
\Go{de-f-21}{S. 21}. Die Mengen \(\Limsup X_i\) und \(\Liminf X_i\) treten natürlich implicite an vielen Stellen in der mengentheoretischen Literatur auf; wie ich nachträglich sehe, hat sie schon E. \Name{Borel} besonders betrachtet und als ensemble limite complet, ensemble limite restreint bezeichnet: Leçons sur les fonctions de variables réelles (Paris 1905), S. 18.

\UnitStart{A2}{2}{Zweites Kapitel}{0}
\SecTitle{Zweites Kapitel.}
\Head{\SecMark{A2-1}{§ 1}\Go{de-K2-1}{§ 1}.}
\Go{de-f-32}{S. 32}. Das geordnete Paar \((a,b)\) ist die natürliche Grundlage der Funktionsbeziehung. Wenn man es vermeiden und nur mit Mengen operieren will, so kann man eine Funktion \(b=f(a)\) zunächst nur dann definieren, wenn die von \(a\), \(b\) durchlaufenen Mengen \(A\), \(B\) kein gemeinsames Element haben, und erst durch Vermittlung zweier solcher Funktionen den allgemeinen Fall realisieren; so verfährt E. \Name{Zermelo}, Untersuchungen über die Grundlagen der Mengenlehre I, Math. Ann. \textbf{65} (1908). Da aber schon bei der grundlegenden Relation „\(a\) ist Element von \(b\)“ (\(a\varepsilon b\), \Name{Zermelo}) die Reihenfolge von \(a\), \(b\) wesentlich ist, so scheint mir die Ausschaltung des geordneten Paares illusorisch.

\UnitStart{A3}{2}{Drittes Kapitel}{0}
\SecTitle{Drittes Kapitel.}
\Head{\SecMark{A3-1}{§ 1}\Go{de-K3-1}{§ 1}.}
\Go{de-f-46}{S. 46}. Diese Erklärungen der Mächtigkeit bei \Name{Cantor}, Beiträge I, S. 481 und B. \Name{Russell}, The principles of mathematics I (Cambridge 1903), S. 115. \Name{Cantor} bezeichnet im Sinne jener doppelten Abstraktion die Mächtigkeit von \(M\) mit \(\overline{\bar{M}}\), den Ordnungstypus mit \(\bar{M}\). Die sogenannte Definition durch Abstraktion (wobei man auf Grund einer symmetrischen, transitiven Relation die Dinge in „Klassen“ einteilt und das den Individuen einer Klasse Gemeinsame als selbständiges Gedankending hypostasiert) ist in der Mathematik typisch, leidet aber häufig an einer gewissen Unklarheit.

\Head{\SecMark{A3-2}{§ 2}\Go{de-K3-2}{§ 2}.}
\Go{de-f-48}{S. 48}. Wenn man wie \Name{Schoenflies} (Bericht I, S. 15, Mengenlehre, S. 33) unter \(A'\), \(B'\) \emph{echte} Teilmengen versteht (\(A'\subset A\), \(B'\subset B\)), so muß man zwischen endlichen und unendlichen Mengen unterscheiden; \NFolio{454}bei jenen ist der Fall (1) ausgeschlossen und (4) gibt Äquivalenz, bei diesen umgekehrt (nachdem der Wohlordnungssatz bewiesen und alle Mengen als vergleichbar erkannt sind). Es ist dies nicht der einzige Grund, aus dem wir den Sprachgebrauch, zu den Teilmengen von \(A\) die Menge \(A\) selbst nicht mitzurechnen, für durchaus unzweckmäßig halten.

Über die Literatur zum Äquivalenzsatz vgl. \Name{Schoenflies}, Mengenlehre, S. 34.

\Head{\SecMark{A3-4}{§ 4}\Go{de-K3-4}{§ 4}.}
\Go{de-f-57}{S. 57}. J. \Name{König}, Zum Kontinuumproblem, Math. Ann. \textbf{60} (1904\Sic{h42}).

\Head{\SecMark{A3-5}{§ 5}\Go{de-K3-5}{§ 5}.}
\Go{de-f-61}{S. 61}. \Name{Cantor}, Über eine Eigenschaft des Inbegriffs aller reellen algebraischen Zahlen, Journ. f. Math. \textbf{77} (1874).

\Go{de-f-62}{S. 62}. Der Leser, der sich für weitere Kuriositäten des Unendlichen interessiert, sei z. B. auf J. \Name{Richard}, Sur la philosophie des mathématiques (Paris 1903) verwiesen.

\Go{de-f-64}{S. 64}. Die Unabzählbarkeit des Kontinuums entdeckte \Name{Cantor} schon 1874 (Zitat zu \Go{de-f-61}{S. 61}). Der Beweis des Textes stammt ebenfalls von ihm: Über eine elementare Frage der Mannigfaltigkeitslehre, Jahresber. d. Deutschen Math.-Vg. \textbf{1} (1892).

\Go{de-f-65}{S. 65}. \Name{Cantor}, Ein Beitrag zur Mannigfaltigkeitslehre, Journ. f. Math. \textbf{84} (1877\Sic{h43}). Hier ist zuerst die Kontinuumhypothese in der Form ausgesprochen, daß jede unendliche lineare Punktmenge entweder abzählbar oder von der Mächtigkeit des Kontinuums sei. Ebenda ist die Entdeckung mitgeteilt, daß auch die Ebene und der mehrdimensionale Raum nur die Mächtigkeit des Kontinuums haben.

\UnitStart{A4}{2}{Viertes Kapitel}{0}
\SecTitle{Viertes Kapitel.}
Zur Theorie der geordneten Mengen vergleiche man \Name{Cantors} Beiträge, ferner (insbesondere auch zu \Go{de-K6}{Kap. VI}) F. \Name{Hausdorff}, Untersuchungen über Ordnungstypen I--V, Berichte der Sächs. Ges. d. Wiss. \textbf{58} (1906), \textbf{59} (1907); Grundzüge einer Theorie der geordneten Mengen, Math. Ann. \textbf{65} (1908), sowie neuere Arbeiten von P. \Name{Mahlo} in den ebengenannten Leipziger Berichten (seit 1909).

\Head{\SecMark{A4-1}{§ 1}\Go{de-K4-1}{§ 1}.}
\Go{de-f-70}{S. 70}. Daß eine Menge stets geordnet werden kann, d. h. daß es Funktionen \(f(p)\) oder Paarmengen \(P\) der bezeichneten Art gibt, erscheint hier noch fraglich; später (\Go{de-K5-7}{Kap. V, § 7}) wird aber bewiesen, daß jede Menge sogar wohlgeordnet werden kann.

\Go{de-f-79}{S. 79}. Für \(\omega+\omega\) schreibt \Name{Cantor} anfänglich \(2\omega\), in den Beiträgen \(\omega2\).

\NFolio{455}\Head{\SecMark{A4-5}{§ 5}\Go{de-K4-5}{§ 5}.}
\Go{de-f-90}{S. 90}. R. \Name{Dedekind}, Stetigkeit und irrationale Zahlen (Braunschweig 1872).

\Head{\SecMark{A4-7}{§ 7}\Go{de-K4-7}{§ 7}.}
\Go{de-f-97}{S. 97}. Der Beweis, daß die Mächtigkeit von \(T(\aleph_0)\geqq\aleph\), ist von \Name{Cantor}; daß sie \(\leqq\aleph\), von F. \Name{Bernstein}; beide mitgeteilt in \Name{Bernsteins} Dissertation, Untersuchungen aus der Mengenlehre (Halle 1901). Der Satz läßt sich ohne Schwierigkeit dahin verallgemeinern, daß die Typenklasse \(T(\aleph_\alpha)\) die Mächtigkeit \(2^{\aleph_\alpha}\) hat; die Zahlenklasse \(Z(\aleph_\alpha)\) hat die Mächtigkeit \(\aleph_{\alpha+1}\leqq2^{\aleph_\alpha}\) (vgl. \Go{de-f-122}{S. 122}).

\Go{de-f-99}{S. 99}. Satz II von \Name{Cantor}, Beiträge I, S. 504. Die Menge \(R_a\) der rationalen Zahlen \(>a\) hat also stets den Typus \(\eta\); eine ähnliche Abbildung von \(R_0\) auf \(R_a\) läßt sich offenbar zu einer stetigen, umkehrbar eindeutigen Abbildung \(y=f(x)\) der ganzen Halbgeraden \(x>0\) auf die Halbgerade \(y>a\) vervollständigen, bei der \(y\) mit \(x\) zugleich rational oder irrational ist (wie es für rationales \(a\) die triviale Abbildung \(y=a+x\) tut).

Ordnet man einer beliebigen Folge natürlicher Zahlen \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) einerseits den unendlichen dyadischen Bruch
\[x=\left(\frac{1}{2}\right)^{a_1}+\left(\frac{1}{2}\right)^{a_1+a_2}+\left(\frac{1}{2}\right)^{a_1+a_2+a_3}+\ldots,\]
andererseits den Kettenbruch
\[y=1:(a_1+1)-1:(a_2+1)-1:(a_3+1)-\ldots\]
zu, so ist dadurch (mit Hinzufügung von \(f(0)=0\)) eine im Intervall \((0,1)\) stetige monotone Funktion \(y=f(x)\) definiert, bei der einem dyadisch rationalen \(x\) ein rationales \(y\), einem rationalen, aber nicht dyadischen \(x\) ein quadratisch irrationales \(y\) entspricht. Vgl. H. \Name{Minkowski}, Zur Geometrie der Zahlen, Verh. d. Heidelberger Kongr. (Leipzig 1905).

\UnitStart{A5}{2}{Fünftes Kapitel}{0}
\SecTitle{Fünftes Kapitel.}
Zur Theorie der wohlgeordneten Mengen vgl. außer \Name{Cantors} Beiträgen insbesondere G. \Name{Hessenberg}, Grundbegriffe der Mengenlehre (Göttingen 1906), die erste allgemein gehaltene Darstellung.

\Head{\SecMark{A5-3}{§ 3}\Go{de-K5-3}{§ 3}.}
\Go{de-f-114}{S. 114}. Weiteres über Normalfunktionen bei O. \Name{Veblen}, Continuous increasing functions of finite and transfinite ordinals, Trans. Amer. Math. Soc. \textbf{9} (1908). Ferner sei verwiesen auf E. \Name{Jacobsthal}, Über den Aufbau der transfiniten Arithmetik, Math. Ann. \textbf{66} (1908); Zur Arithmetik der transfiniten Zahlen, Math. Ann. \textbf{67} (1909).

\NFolio{456}\Head{\SecMark{A5-5}{§ 5}\Go{de-K5-5}{§ 5}.}
\Go{de-f-127}{S. 127}. Den ersten (umständlicheren) Beweis der Gleichung \(\aleph_\alpha^2=\aleph_\alpha\) gab G. \Name{Hessenberg}, Grundbegriffe der Mengenlehre, S. 593; der auf dem Diagonalverfahren beruhende Beweis wurde zuerst von Ph. \Name{Jourdain} publiziert, On the multiplication of Alephs, Math. Ann. \textbf{65} (1908).

\Head{\SecMark{A5-7}{§ 7}\Go{de-K5-7}{§ 7}.}
E. \Name{Zermelo}, Beweis, daß jede Menge wohlgeordnet werden kann, Math. Ann. \textbf{59} (1904); Neuer Beweis für die Möglichkeit einer Wohlordnung, Math. Ann. \textbf{65} (1908).

\UnitStart{A6}{2}{Sechstes Kapitel}{0}
\SecTitle{Sechstes Kapitel.}
\Head{\SecMark{A6-2}{§ 2}\Go{de-K6-2}{§ 2}.}
\Go{de-f-146}{S. 146}. Den Existenzbeweis für Mengen vorgeschriebener Spezies habe ich geführt in den Grundzügen einer Theorie der geordneten Mengen, Math. Ann. \textbf{65} (1908), § 21. Anzahl der Spezies und Geschlechter § 22.

\Head{\SecMark{A6-3}{§ 3}\Go{de-K6-3}{§ 3}.}
\Go{de-f-158}{S. 158}. Jede beschränkte, perfekte, nirgendsdichte Menge reeller Zahlen hat, der Größe nach geordnet, den Typus \(2^{\omega^*}\).

\Head{\SecMark{A6-10}{§ 10}\Go{de-K6-10}{§ 10}.}
Hierzu vgl. F. \Name{Hausdorff}, Die Graduierung nach dem Endverlauf, Abhandl. der Sächs. Ges. d. Wiss. \textbf{31} (1909); Untersuchungen über Ordnungstypen V (Über Pantachietypen), Berichte der Sächs. Ges. d. Wiss. \textbf{59} (1907), wo man auch Literaturangaben und eine Kritik der vielfach unzutreffenden Vorstellungen über das Graduierungsproblem findet.

\Head{\SecMark{A6-11}{§ 11}\Go{de-K6-11}{§ 11}.}
\Go{de-f-199}{S. 199}. H. \Name{Hahn}, Über die nichtarchimedischen Größensysteme, Ber. d. Wiener Ak. d. Wiss. \textbf{116} (1907). Vgl. auch die dort zitierten Arbeiten, insbesondere G. \Name{Veronese}, Fondamenti di geometria (Padua 1891), deutsch von A. \Name{Schepp} (Leipzig 1894).

\UnitStart{A7}{2}{Siebentes Kapitel}{0}
\SecTitle{Siebentes Kapitel.}
\Head{\SecMark{A7-1}{§ 1}\Go{de-K7-1}{§ 1}.}
\Go{de-f-210}{S. 210}. Auf den Limesbegriff stützt sich die Theorie von M. \Name{Fréchet}, Sur quelques points du calcul fonctionnel, Thèse (Paris 1906) \(=\) Rend. Palermo \textbf{22} (1906). Die Grundzüge der hier \NFolio{457}entwickelten Umgebungstheorie habe ich im Sommersemester 1912 in einer Vorlesung über Mengenlehre an der Universität Bonn vorgetragen.

\Go{de-f-211}{S. 211}. H. \Name{Weyl}, Die Idee der \Name{Riemann}schen Fläche (Leipzig u. Berlin 1913).

\Go{de-f-214}{S. 214}. Bei einer beliebigen geordneten Menge (die also auch ein erstes oder letztes Element haben kann) sind alle Strecken (auch Anfangs- und Endstrecken), die \(x\) enthalten, als Umgebungen von \(x\) aufzufassen. Bei diesen zweiseitigen Umgebungen würde übrigens die Ordnung etwas in den Hintergrund gedrängt werden. Aber auch die rechtsseitigen Umgebungen von \(x\), durch \(x\leqq y\) oder \(x\leqq y<b\) definiert, wie die linksseitigen, durch \(y\leqq x\) oder \(a<y\leqq x\) definierten, erfüllen die Umgebungsaxiome. --- Mit der Übertragung der Punktmengentheorie auf geordnete Mengen beschäftigen sich A. \Name{Haar} und D. \Name{König}, Über einfach geordnete Mengen, Journ. f. Math. \textbf{139} (1908\Sic{h44}); H. \Name{Hahn}, Über einfach geordnete Mengen, Ber. d. Wiener Ak. d. Wiss. \textbf{122} (1913).

\Head{\SecMark{A7-3}{§ 3}\Go{de-K7-3}{§ 3}.}
\Go{de-f-229}{S. 229}. Man kann in naheliegender Verallgemeinerung die Menge \(D=\gD_P P_\alpha\) betrachten, wo \(P\) alle in \(A\) enthaltenen Mengen einer gewissen Art oder \(Q=A-P\) alle in \(A\) enthaltenen Mengen der entsprechenden Art durchläuft. Z. B., mit Bezug auf spätere Textstellen: \(Q\) eine Menge \(F_\sigma\), oder \(Q\) eine Menge erster Kategorie in bezug auf \(A\). Unter gewissen Umständen ist \(D=0\) das hinreichende (jedenfalls notwendige) Kriterium dafür, daß \(A\) selbst eine Menge \(Q\) ist.

\Head{\SecMark{A7-4}{§ 4}\Go{de-K7-4}{§ 4}.}
\Go{de-f-230}{S. 230}. Der Satz I findet sich angedeutet bei \Name{Cantor}, Punktmengen II.

\Go{de-f-231}{S. 231}. Für den \Name{Borel}schen Satz sind viele, zum Teil unbegreiflich komplizierte Beweise gegeben worden, vgl. \Name{Schoenflies}, Mengenlehre, S. 234.

\Head{\SecMark{A7-5}{§ 5}\Go{de-K7-5}{§ 5}.}
\Go{de-f-234}{S. 234}. Wir hoffen hier in die Limesbildungen etwas System gebracht zu haben; die abgeschlossenen Limites (zu denen aber noch in \Go{de-K8-6}{Kap. VIII, § 6} der metrische Limes hinzutritt) sind, mehr oder minder klar, schon vielfach behandelt worden, z. B. \Name{Schoenflies}, Bericht II, S. 109, während mir zu den Limesgebieten nur ein Ansatz von C. \Name{Carathéodory} bekannt ist: Untersuchungen über die konformen Abbildungen von festen und veränderlichen Gebieten, Math. Ann. \textbf{72} (1912), S. 124.

\NFolio{458}\Head{\SecMark{A7-6}{§ 6}\Go{de-K7-6}{§ 6}.}
Die auf eine \emph{beliebige} Teilmenge \(M\) des Raumes \(E\) bezüglichen Relativbegriffe spielen in diesem Buch eine systematische Rolle; Keime dazu, in der Regel unter unnötigen Voraussetzungen über \(M\) (z. B. daß \(M\) perfekt oder nirgendsdicht sei) finden sich auch anderwärts. Die relative Ableitung in bezug auf eine beliebige Menge \(M\) im euklidischen Raume bei \Name{Schoenflies}, Mengenlehre, S. 262.

\Head{\SecMark{A7-7}{§ 7}\Go{de-K7-7}{§ 7}.}
\Go{de-f-244}{S. 244}. Für den Zusammenhang einer Menge gibt \Name{Cantor}, Punktmengen V, S. 575 die hier auf \Go{de-f-300}{S. 300}, Anm. erwähnte Definition, die sich mit der unserigen nicht deckt, da z. B. nach ihr die Menge der rationalen Zahlen zusammenhängend ist. Sodann definiert C. \Name{Jordan}, Cours d'analyse I, 2. Aufl. (Paris 1893), S. 25 und unabhängig von ihm \Name{Schoenflies}, Beiträge zur Theorie der Punktmengen I, Math. Ann. \textbf{58} (1902\Sic{h45}) eine abgeschlossene (perfekte) Menge als zusammenhängend, wenn sie sich nicht in zwei abgeschlossene Teilmengen spalten läßt; ferner nennt E. \Name{Study}, Geometrie der Dynamen (Leipzig 1903), S. 248 eine Punktmenge ein Kontinuum, wenn je zwei Punkte einer abgeschlossenen zusammenhängenden Teilmenge von ihr angehören. Ein Kontinuum ist auch in unserem Sinne zusammenhängend, aber nicht umgekehrt; z. B. ist die aus den Punkten \(x>0\), \(y=\sin\frac{1}{x}\) und dem Koordinatenanfang \(x=y=0\) bestehende Punktmenge \(B\) zusammenhängend, aber kein Kontinuum. Das stetige Bild eines Kontinuums braucht kein Kontinuum zu sein (die gegenteilige Behauptung bei \Name{Schoenflies}, Bericht II, S. 153, trifft allerdings dann zu, wenn man nur mit \emph{beschränkten} euklidischen Mengen operiert). Die aus den Punkten \(x>0\), \(y=\frac{1}{x}\sin\frac{1}{x}\) und der Ordinatenachse \(x=0\) bestehende Punktmenge \(A\) ist abgeschlossen und zusammenhängend; ordnet man jedem Punkt \((x,y)\) von ihr den Punkt \((x,xy)\) als Bild zu, so wird die obengenannte Menge \(B\) stetiges Bild von \(A\), ohne ein Kontinuum zu sein.

\Head{\SecMark{A7-8}{§ 8}\Go{de-K7-8}{§ 8}.}
\Go{de-f-254}{S. 254}. \Name{Cantor}, Punktmengen V, S. 590.

\Head{\SecMark{A7-9}{§ 9}\Go{de-K7-9}{§ 9}.}
\Go{de-f-259}{S. 259}. Nimmt man statt der Zahlenfolge einen Zahlenkomplex oder eine reelle Funktion \(f(x)\), so hätte man \(y\) als eine Zahl \(u_\alpha\), \(u_\beta\), \(u_\gamma\) zu bezeichnen, wenn die Ungleichung \(y>f(x)\) für kein \(x\), resp. nur endlich viele, resp. höchstens abzählbar viele \(x\) erfüllt ist; als eine \NFolio{459}Zahl \(v_\alpha\), \(v_\beta\), \(v_\gamma\), wenn diese Ungleichung für mindestens ein \(x\), resp. unendlich viele, resp. unabzählbar viele \(x\) erfüllt ist. Von den durch die Zerlegungen \(T=U_\alpha+V_\alpha=U_\beta+V_\beta=U_\gamma+V_\gamma\) bestimmten Zahlen \(\xi_\alpha\), \(\xi_\beta\), \(\xi_\gamma\) spielt im allgemeinen nur \(\xi_\alpha\), die untere Schranke der Funktion, eine Rolle; sie ist zugleich die untere Schranke der von den \emph{verschiedenen} Funktionswerten gebildeten Zahlen\emph{menge}. Die Zahl \(\xi_\beta\) wäre nach Analogie als \(\liminf f(x)\) zu bezeichnen, hat aber nichts mit dem sonst in der Analysis gebräuchlichen \(\liminf_{x=a}f(x)\) zu schaffen, bei dem die \Go{de-f-395}{S. 395} (für \(\limsup\)) beschriebene Einteilung der reellen Zahlen zugrunde liegt.

\UnitStart{A8}{2}{Achtes Kapitel}{0}
\SecTitle{Achtes Kapitel.}
\Head{\SecMark{A8-3}{§ 3}\Go{de-K8-3}{§ 3}.}
Kugeln mit rationalen Mittelpunkten und Radien oder Würfel mit rationalen Eckpunkten sind schon mehrfach (von F. \Name{Bernstein}, L. E. J. \Name{Brouwer} u. a.) zur Vereinfachung der Theorie euklidischer Punktmengen benutzt worden. Unsere Darstellung dürfte erkennen lassen, daß die kleinste Mächtigkeit einer im Raume dichten Menge, oder eines mit dem gegebenen gleichwertigen Systems von Umgebungen, von zentraler Bedeutung und die Quelle aller Mächtigkeitstheoreme ist.

\Go{de-f-269}{S. 269}. Satz II verbunden mit \Go{de-K8-9}{§ 9}, IV enthält den sogenannten \Name{Cantor}schen Hauptsatz (Punktmengen VI, S. 471), daß eine abgeschlossene Menge \(A\) in einen höchstens abzählbaren und einen perfekten Bestandteil zerfällt (\(A=A_s+A_k=A_s+A_\gamma\)).

\Go{de-f-270}{S. 270}. Satz III von \Name{Cantor}, Punktmengen III mit Hilfe der Gebietsvolumina bewiesen.

\Go{de-f-271}{S. 271}. Satz IV von F. \Name{Bernstein}, Untersuchungen aus der Mengenlehre (Halle 1901), S. 44.

\Go{de-f-272}{S. 272}. Die Sätze V, VI gehen auf W. H. \Name{Young}, F. \Name{Bernstein} und E. \Name{Lindelöf} zurück, vgl. \Name{Schoenflies}, Mengenlehre, S. 236, 244.

\Go{de-f-273}{S. 273}. Der Satz IX gilt übrigens für jeden metrischen Raum, auch ohne die Voraussetzung einer abzählbaren dichten Teilmenge.

\Head{\SecMark{A8-4}{§ 4}\Go{de-K8-4}{§ 4}.}
\Go{de-f-275}{S. 275}. E. \Name{Lindelöf}, Remarques sur un théorème fondamental de la théorie des ensembles, Acta Math. \textbf{29} (1905).

G. \Name{Cantor}, Über verschiedene Theoreme aus der Theorie der Punktmengen in einem \(n\)-fach ausgedehnten stetigen Raume \(G_n\), Acta Math. \textbf{7} (1885).

\NFolio{460}\Go{de-f-284}{S. 284}. \emph{Reduzible Mengen.} Die \Go{de-f-281}{S. 281} erwähnte Darstellung von \(A-A_l\) oder der Menge \(A\) selbst, falls sie reduzibel ist, als Differenzensumme abgeschlossener Mengen lautet
\[A=\sum_\xi(M_{2\xi}-M_{2\xi+1}),\tag{1}\]
wo
\[M_{2\xi}=A_{\xi\alpha},\quad M_{2\xi+1}=\psi(A_\xi)_\alpha;\]
dies geht aus der Formel
\[M-\varphi(M)=M_\alpha-\psi(M)_\alpha\]
hervor, aus der zugleich wegen \(M_\alpha\supseteqq\psi(M)_\alpha\supseteqq\varphi(M)_\alpha\) folgt, daß die Mengen \(M_\xi\) \emph{absteigend wohlgeordnet} sind, d. h. \(M_\xi\supseteqq M_\eta\) für \(\xi<\eta\). Umgekehrt ist aber auch jede Menge der Form (1) mit absteigend wohlgeordneten, abgeschlossenen \(M_\xi\) reduzibel, wobei die Summe über alle Zahlen \(\xi<\eta\) bei beliebigem \(\eta\) erstreckt werden kann: in Wahrheit werden ja nach einer höchstens abzählbaren Menge von Schritten die \(M_\xi\) gleich und die Summanden in (1) verschwinden. Wenn nämlich \(M\) abgeschlossen und \(A\) in \(M-B\) abgeschlossen ist, so ist \(\psi(A)=\gD(A_\alpha,B)\) in \(B\) abgeschlossen (vgl. \Go{de-f-282}{S. 282} unten); wenn also \(M\) und \(M'\) abgeschlossen, \(M\supseteqq M'\supseteqq C\) und \(A\) in \(M-M'+C\) abgeschlossen ist, so ist \(\psi(A)\) in \(M'-C\) und \(\varphi(A)\) in \(C\) abgeschlossen. Hiernach ist, wenn mit absteigenden, abgeschlossenen \(M_\xi\) die Gleichung (1) oder
\[A=(M_0-M_1)+(M_2-M_3)+(M_4-M_5)+\ldots\]
besteht, \(\varphi(A)\) in \((M_2-M_3)+(M_4-M_5)+\ldots\), \(\varphi\varphi(A)\) in \((M_4-M_5)+\ldots\), also nach leichtem Induktionsbeweis jedes Residuum \(A_\xi\) in
\[(M_{2\xi}-M_{2\xi+1})+\ldots\]
abgeschlossen, sodaß \(A_\xi\) schließlich verschwindet und \(A\) reduzibel ist. \emph{Die reduziblen Mengen sind also identisch mit den Differenzensummen absteigend wohlgeordneter, abgeschlossener Mengen}; man kann diese Mengen als naturgemäße Übertragung der endlichen \emph{Differenzenketten} mit assoziativem Gesetz (\Go{de-f-9}{S. 9}) ins Abzählbare ansehen. Während aber jede Summe von endlich vielen Differenzen abgeschlossener Mengen sich auch als endliche Differenzenkette mit absteigenden abgeschlossenen Mengen darstellen ließ, ist das gleiche bei unendlicher Gliederzahl nicht richtig. Z. B. ist die Menge \(R\) der rationalen Zahlen wohl als Summe von abzählbar vielen Differenzen abgeschlossener Mengen (mit Minuenden aus je einem Punkt und verschwindenden Subtrahenden) darstellbar, nicht aber mit absteigend wohlgeordneten abgeschlossenen Mengen, da ja eben \(R\) nicht reduzibel ist.

\NFolio{461}Der Leser möge zur Übung das Komplement \(N-A\) in bezug auf eine abgeschlossene Menge \(N\) wieder als Differenzenkette darstellen: es ist
\[\begin{gathered}N-A=\sum_\xi(N_{2\xi}-N_{2\xi+1}),\\N_0=N,\quad N_\eta=\gD_\xi M_\xi\quad(\xi<\eta),\end{gathered}\]
wobei der Einfachheit wegen \(M_0\subseteqq N\) und die \(M_\xi\) schließlich verschwindend angenommen sind (die erste Annahme ist durch Schneiden von \(A\) mit \(N\) zu realisieren, die zweite evident zulässig).

\emph{Die reduziblen Mengen bilden einen Körper.} Wir zeigen zunächst, daß der Durchschnitt \(P=\gD(A,B)\) reduzibler Mengen wieder reduzibel ist. Das letzte Residuum \(P_l\) ist in \(P\) abgeschlossen, der Durchschnitt von \(P\) mit einer abgeschlossenen Menge \(F\); \(P_l=\gD(P,F)\) ist der Durchschnitt von \(\gD(A,F)\) und \(\gD(B,F)\), welche Mengen mit \(A\) und \(B\) ebenfalls reduzibel sind. Ändern wir die Bezeichnung dahin, daß wir die Durchschnitte von \(A\), \(B\), \(P\) mit \(F\) jetzt wieder \(A\), \(B\), \(P\) nennen, so haben wir zu zeigen, daß der Durchschnitt \(P=\gD(A,B)\) reduzibler Mengen der Gleichung \(\varphi(P)=P\) nur dann genügen kann, wenn er verschwindet.

Allgemein folgt aus \(P=\gD(A,B)\) nach leichter Rechnung oder Überlegung: \(\psi(P)\subseteqq\gS(\psi(A),\psi(B))\).

Nehmen wir nun an, \(P\) verschwinde nicht, und setzen \(\psi(P)=Q\), also
\[P_\alpha=P+Q=Q_\alpha.\]
Es ist dann \(Q\subseteqq\gS(\psi(A),\psi(B))\) oder
\[Q=\gS(A',B'),\quad A'=\gD(\psi(A),Q),\quad B'=\gD(\psi(B),Q).\]
Wir unterscheiden zwei Fälle:

(\(\alpha\)) \(A'\) und \(B'\) seien beide in \(Q\) dicht.

Wir behaupten, daß dann jedes Residuum \(A_\xi\) von \(A\) die Teilmenge \(P\) enthält: \(A_\xi\supseteqq P\). Für \(A_0=A\) ist dies richtig und offenbar auch für jedes \(A_\eta\) mit Limeszahlindex, wenn es für alle \(\xi<\eta\) richtig ist; der Induktionsbeweis kann sich also auf den Schluß von \(\xi\) auf \(\xi+1\) beschränken. Wenn \(A_\xi\supseteqq P\), so ist \(A_{\xi\alpha}\supseteqq P_\alpha\supseteqq Q\supseteqq A'\). Nun haben \(A_\xi\) und \(A'\) keinen Punkt gemein, denn \(A_\xi\subseteqq A\), \(A'\subseteqq\psi(A)\). Durch Tilgung von \(A_\xi\) aus \(A_{\xi\alpha}\) wird also kein Punkt von \(A'\) mitgetilgt, d. h. es ist noch
\[A_{\xi\alpha}-A_\xi\supseteqq A',\quad\psi(A_\xi)\supseteqq A'.\]
Da nun \(A'\) in \(Q\) dicht ist, so folgt
\[\psi(A_\xi)_\alpha\supseteqq A'_\alpha=Q_\alpha\supseteqq P.\]
\(\psi(A_\xi)\) hat mit \(P\) keinen Punkt gemein; denn \(P\subseteqq A\), \(\psi(A_\xi)\subseteqq\psi(A)\) \NFolio{462}(weil \(A_\xi\) in \(A\) abgeschlossen ist, ist \(\psi(A_\xi)\) in \(\psi(A)\) abgeschlossen). Nach derselben Schlußweise wie soeben ist also noch
\[\psi(A_\xi)_\alpha-\psi(A_\xi)\supseteqq P,\quad\varphi(A_\xi)=A_{\xi+1}\supseteqq P.\]
Hiermit ist der Induktionsbeweis geliefert; dann ist aber \(A_l\supseteqq P\) und \(A\) wäre nicht reduzibel.

(\(\beta\)) Eine der Mengen \(A'\), \(B'\) ist nicht in \(Q\) dicht.

Sei etwa \(B'\) in \(Q\) nicht dicht; d. h. es gibt ein \emph{nichtverschwindendes} Relativgebiet \(Q'=\gD(Q,G)\), das keinen Punkt von \(B'\) enthält und demzufolge ganz zu \(A'\) gehört: \(Q'\subseteqq A'\). Wir setzen auch \(P'=\gD(P,G)\) und erinnern uns (\Go{de-f-241}{S. 241}) der Formeln
\[P'_\alpha\supseteqq\gD(P_\alpha,G),\quad Q'_\alpha\supseteqq\gD(Q_\alpha,G),\]
also
\[P'_\alpha\supseteqq P'+Q',\quad Q'_\alpha\supseteqq P'+Q';\]
auch \(P'\) verschwindet nicht.

Wir behaupten jetzt, daß jedes Residuum \(A_\xi\) die Menge \(P'\) enthält: wieder ist nur der Schluß von \(\xi\) auf \(\xi+1\) erforderlich, der genau so wie zuvor verläuft. Aus \(A_\xi\supseteqq P'\) folgt \(A_{\xi\alpha}\supseteqq P_\alpha'\supseteqq Q'\), und da \(A_\xi\subseteqq A\) und \(Q'\subseteqq A'\subseteqq\psi(A)\) keinen Punkt gemein haben: \(\psi(A_\xi)\supseteqq Q'\). Sodann \(\psi(A_\xi)_\alpha\supseteqq Q_\alpha'\supseteqq P'\), und da \(P'\subseteqq A\) und \(\psi(A_\xi)\subseteqq\psi(A)\) keinen Punkt gemein haben, \(\varphi(A_\xi)\supseteqq P'\). Auch hier würde also \(A_l\supseteqq P'\) und \(A\) nicht reduzibel sein.

Da nun das Komplement einer reduziblen Menge wieder reduzibel ist, so ist neben dem Durchschnitt auch die Summe und die Differenz zweier reduzibler Mengen wieder reduzibel; die reduziblen Mengen bilden einen Körper.

Wir fügen gleich hier noch folgendes hinzu. In einem metrischen Raume mit abzählbarer dichter Teilmenge ist eine reduzible Menge sowohl ein \(F_\sigma\) als auch ein \(G_\delta\) (\Go{de-f-306}{S. 306}). In einem \emph{vollständigen} Raume mit abzählbarer dichter Teilmenge ist dies umkehrbar, d. h. eine Menge \(A\), die gleichzeitig ein \(F_\sigma\) und \(G_\delta\) ist, reduzibel, sodaß hier also der Körper der reduziblen Mengen einfach der Durchschnitt der Ringe \(\mathfrak{F}_\sigma\), \(\mathfrak{G}_\delta\) ist. In der Tat: sei \(A_l=P\) das letzte Residuum, \(Q=\psi(P)\), ferner
\[M=P_\alpha=P+Q=Q_\alpha;\]
diese Menge ist perfekt, da \(P\) insichdicht ist (\Go{de-f-281}{S. 281}), also, falls sie nicht verschwindet, in bezug auf sich selbst von zweiter Kategorie (\Go{de-f-328}{S. 328}). Andrerseits aber ist \(P\) in \(A\) abgeschlossen, also selbst gleichzeitig ein \(F_\sigma\) und \(G_\delta\), ebenso \(Q\), und beide in \(M\) dicht; also müßte \(P\), als \(F_\sigma\) mit dichtem Komplement, in bezug auf \(M\) von erster Kategorie sein, ebenso \(Q\), und \(M\) in bezug auf sich selbst von erster Kategorie. Dieser Widerspruch zeigt, daß \(P\) nicht von Null verschieden sein kann.

\NFolio{463}\Head{\SecMark{A8-5}{§ 5}\Go{de-K8-5}{§ 5}.}
\Go{de-f-287}{S. 287}. D. \Name{Hilbert}, Grundzüge einer allgemeinen Theorie der linearen Integralgleichungen IV, Gött. Nachr. \textbf{8} (1906).

\Go{de-f-288}{S. 288}. Die Definition \(\overline{xy}=\frac{1}{n}\) subsumiert die Untersuchungen von R. \Name{Baire} über Elementfolgen unter unsere Theorie; vgl. \Name{Schoenflies}, Mengenlehre, S. 386.

\Go{de-f-290}{S. 290}. Nennt man zwei, nicht identisch verschwindende Funktionen \(x(t)\), \(y(t)\) \emph{orthogonal}, wenn \(\int_0^1 x(t)y(t)dt=0\), so ist in diesem Falle
\[\overset{\frown}{xy}^2\geqq\int_0^1 x(t)^2dt>0,\]
\(x\) also nicht Häufungselement von Funktionen, die zu \(x\) orthogonal sind. Eine Menge paarweise orthogonaler Funktionen ist also isoliert, demnach höchstens abzählbar. Vgl. F. \Name{Riesz}, Sur les ensembles de fonctions, Compt. r. \textbf{143} (1906), S. 738.

\Head{\SecMark{A8-6}{§ 6}\Go{de-K8-6}{§ 6}.}
\Go{de-f-293}{S. 293}. Zur Definition von \(\overline{AB}\) vgl. D. \Name{Pompéju}, Sur la continuité des fonctions de variables complexes, Ann. Fac. Toulouse (2) \textbf{7} (1905).

\Go{de-f-298}{S. 298}. Zum Folgenden vgl. L. E. J. \Name{Brouwer}, On the structure of perfect sets of points, Amsterdam Akad. Proc. \textbf{12} (1910).

\Head{\SecMark{A8-7}{§ 7}\Go{de-K8-7}{§ 7}.}
\Go{de-f-304}{S. 304}. E. \Name{Borel}, Leçons sur les fonctions de variables réelles (Paris 1905), S. 17. \Name{Schoenflies} nennt nur die Mengen \(G_\delta\) \Name{Borel}sche Mengen (Mengenlehre, S. 350).

\Go{de-f-306}{S. 306}. Daß eine separierte Menge ein \(G_\delta\) ist, dürfte zuerst von W. H. \Name{Young} bemerkt sein, Theory of sets (Cambridge 1906), S. 67, Theorem 35a.

\Go{de-f-308}{S. 308}. E. \Name{Borel}, Leçons sur la théorie des fonctions (Paris 1898), S. 63, 93.

Die Menge \(D\) der Stellen, wo die Reihe (\(\alpha\)) nicht konvergiert, ist, falls \(A\) insichdicht ist, zu \(A\) dicht (im allgemeinen Falle zum Kern \(A_k\) dicht). Man wähle nämlich die \emph{wachsenden} natürlichen Zahlen \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) und die positiven Zahlen \(\delta_p,\penalty300 \delta_q,\penalty300 \delta_r,\penalty300 \ldots\) folgendermaßen:
\NFolio{464}\[\begin{aligned}p&\text{ beliebig;}\\2\delta_p&<\gamma_p;\\q&\text{ so, daß }|a_q-a_p|<\delta_p;\\2\delta_q&<\gamma_q,\delta_p,|a_1-a_q|;\\r&\text{ so, daß }|a_r-a_q|<\delta_q;\\2\delta_r&<\gamma_r,\delta_q,|a_2-a_r|\text{ usw.}\end{aligned}\]
Dann ist
\[x=a_p+(a_q-a_p)+(a_r-a_q)+\ldots\]
konvergent, und zwar
\[|x-a_p|<\delta_p+\delta_q+\delta_r+\ldots<\delta_p(1+\frac{1}{2}+\frac{1}{4}+\ldots)=2\delta_p,\]
ebenso
\[\begin{aligned}&|x-a_q|<2\delta_q<|a_1-a_q|,\\&|x-a_r|<2\delta_r<|a_2-a_r|\text{ usw.,}\end{aligned}\]
wonach \(x\) von \(a_1,a_2,\ldots\) verschieden ist; ferner ist für \(n=p,\penalty300 q,\penalty300 r,\penalty300 \ldots\)
\[\left|\frac{c_n}{x-a_n}\right|>\frac{\gamma_n}{2\delta_n}>1,\]
also die Reihe (\(\alpha\)) nicht konvergent. Da man \(p\) beliebig und \(\delta_p\) beliebig klein wählen kann, so liegt in jeder Umgebung eines Punktes von \(A\) ein Punkt von \(D\).

\Go{de-f-310}{S. 310}. Das erste Beispiel einer solchen Reihe (\(\alpha\)) dürfte von H. \Name{Bruns} stammen, Bemerkungen zur Theorie der allgemeinen Störungen, Astr. Nachr. \textbf{109} (1884): es ist die Reihe
\[\sum\frac{\alpha^p\beta^q}{qx-p}=\sum\frac{c_{pq}}{x-\frac{p}{q}},\quad c_{pq}=\frac{\alpha^p\beta^q}{q},\]
wobei \(\alpha\), \(\beta\) zwei feste positive Zahlen \(<1\) sind und \(p\), \(q\) alle natürlichen Zahlen durchlaufen. Die Menge \(A\) ist die der positiven rationalen Zahlen, wobei das Auftreten jeder solchen in unendlich vielen Reihengliedern nur eine unwesentliche formale Differenz gegenüber unserer Darstellung ist. Beschränken wir uns auf positive \(x\), so ist die Menge \(D\) der Nichtkonvergenzstellen dicht, hat aber das Längenmaß Null, weil \(\sum c_{pq}^{\frac{1}{2}}\) konvergiert; die Menge \(C\) der Konvergenzstellen umfaßt alle irrationalen algebraischen Zahlen, weil \(\sum\frac{c_{pq}}{\vartheta^q}\) für geeignetes \(\vartheta<1\) (nämlich \(\beta<\vartheta<1\)) konvergiert.

\Head{\SecMark{A8-8}{§ 8}\Go{de-K8-8}{§ 8}.}
\Go{de-f-315}{S. 315}. G. \Name{Cantor}, Über die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen, Math. Ann. \textbf{5} (1872); E. \Name{Heine}, Die Elemente der Funktionenlehre, Journ. f. Math. \textbf{74} (1872). Ch. \Name{Méray}, Nouveau précis d'analyse infinitésimale (Paris 1872).

\NFolio{465}\Head{\SecMark{A8-9}{§ 9}\Go{de-K8-9}{§ 9}.}
\Go{de-f-318}{S. 318}. \Name{Cantor}, Punktmengen VI, S. 488.

\Go{de-f-319}{S. 319}. W. H. \Name{Young}, Theory of sets, S. 64, Theorem 31.

\Go{de-f-320}{S. 320}. Die nächste Verschärfung des \Name{Young}schen Satzes, die sich noch mit denselben Hilfsmitteln beweisen läßt, lautet:

\emph{In einem vollständigen Raume mit abzählbarer dichter Teilmenge ist eine Menge \(G_{\delta\sigma\delta}\), wenn sie unabzählbar ist, von der Mächtigkeit des Kontinuums.}

Die fragliche Menge sei
\[P=\gD(A,B,C,\ldots),\]
wobei
\[\begin{aligned}A&=\gS(A_0,A_1,A_2,\ldots),&B&=\gS(B_0,B_1,B_2,\ldots),\ldots\\A_i&=\gD(A_{i1},A_{i2},\ldots),&B_k&=\gD(B_{k1},B_{k2},\ldots),\ldots\end{aligned}\]
und die Mengen \(A_{in},B_{kn},\ldots\) Gebiete sind. Wir können die \(A_i\) mit dem Index aufsteigend annehmen (\(A_0\subseteqq A_1\subseteqq A_2\subseteqq\ldots\)), indem wir andernfalls \(A_i\) durch \(\gS(A_0,\penalty300 A_1,\penalty300 \ldots,\penalty300 A_i)\) ersetzen, welche Menge als Summe endlich vieler \(G_\delta\) wieder ein \(G_\delta\) ist. Gleiches gilt für die \(B_k,C_l,\ldots\). Wir setzen noch
\[P_i=\gD(A_i,B,C,D,\ldots),\ P_{ik}=\gD(A_i,B_k,C,D,\ldots),\ldots.\]
Ist nun \(P=\gS_i P_i\) unabzählbar, so ist mindestens eine der Mengen \(P_i\) unabzählbar. Da \(P_0\subseteqq P_1\subseteqq P_2\subseteqq\ldots\) und \(P=\gS(P_i,P_{i+1},\ldots)\), so können wir mit eventueller Nummernänderung bereits \(P_0\) als unabzählbar annehmen. Es seien \(x_1\), \(x_2\) zwei zu \(P_0\) gehörige Verdichtungspunkte von \(P_0\) (deren Existenz durch \Go{de-K8-3}{§ 3}, I gesichert ist). Wir umgeben sie mit abgeschlossenen Kugeln \(V_1\), \(V_2\), die keinen Punkt gemein haben und dem Gebiet \(G_1=A_{01}\supseteqq A_0\supseteqq P_0\) angehören; \(U_1\), \(U_2\) seien die entsprechenden Kugelgebiete mit gleichem Radius. In \(U_1\) liegen unabzählbar viele Punkte von \(P_0=\gS_k P_{0k}\), also unabzählbar viele von mindestens einem \(P_{0k}\); ebenso liegen in \(U_2\) unabzählbar viele Punkte von einem \(P_{0k}\); wegen \(P_{00}\subseteqq P_{01}\subseteqq P_{02}\subseteqq\ldots\) können wir wieder annehmen, daß bereits \(P_{00}\) unabzählbar viele Punkte mit \(U_1\) und \(U_2\) gemein habe. Nun seien (für \(p=1,2\)) \(x_{p1}\), \(x_{p2}\) zwei zu \(\gD(P_{00},U_p)\) gehörige Verdichtungspunkte dieser Menge. Wir umgeben sie mit abgeschlossenen Kugeln \(V_{p1}\), \(V_{p2}\), die keinen Punkt gemein haben, in \(V_p\) und außerdem in dem Gebiet
\[G_2=\gD(A_{02},B_{01},B_{02})\supseteqq\gD(A_0,B_0)\supseteqq P_{00}\]
liegen. In dem zu \(V_{pq}\) (\(p,q=1,2\)) gehörigen Kugelinnern \(U_{pq}\) liegen unabzählbar viele Punkte von \(P_{00}=\gS_l P_{00l}\), also von mindestens einem \(P_{00l}\); abermals können wir annehmen, daß dies für alle vier \NFolio{466}Kombinationen \(p\), \(q\) bereits auf \(P_{000}\) zutreffe. Sind dann \(x_{pq1}\), \(x_{pq2}\) zwei zu \(\gD(P_{000},U_{pq})\) gehörige Verdichtungspunkte dieser Menge, so umgeben wir sie mit abgeschlossenen Kugeln \(V_{pq1}\), \(V_{pq2}\), die keinen Punkt gemein haben, in \(V_{pq}\) und außerdem in dem Gebiet
\[G_3=\gD(A_{03},B_{03},C_{01},C_{02},C_{03})\supseteqq\gD(A_0,B_0,C_0)\supseteqq P_{000}\]
liegen, und fahren so fort. Für jede aus den Ziffern 1, 2 gebildete Folge \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) hat man dann
\[V_p\subseteqq G_1,\ V_{pq}\subseteqq G_2,\ V_{pqr}\subseteqq G_3,\ldots;\]
läßt man überdies die Radien der \(V\) nach 0 konvergieren, so ist die dyadische Menge \(\gD(\sum V_p,\penalty300 \sum V_{pq},\penalty300 \sum V_{pqr},\penalty300 \ldots)\) Teilmenge des Durchschnitts
\[\gD(G_1,G_2,G_3,\ldots)=\gD(A_0,B_0,C_0,\ldots);\]
dieser Durchschnitt und die Menge
\[P=\gD(A,B,C,\ldots)\supseteqq\gD(A_0,B_0,C_0,\ldots)\]
ist also (mindestens und auch höchstens) von der Mächtigkeit des Kontinuums.

In einem Raume ohne abzählbare dichte Teilmenge versagt dieser Beweis, weil dann eine unabzählbare Menge keine Verdichtungspunkte zu haben braucht. So ist der \Go{de-f-289}{S. 289} erwähnte Raum von \(\aleph_1\) Dimensionen mit den Punkten
\[x=(x_0,x_1,\ldots,x_\omega,\ldots)\]
vollständig, was ebenso wie für den \Name{Hilbert}schen Raum bewiesen wird (\Go{de-f-317}{S. 317}); die Menge der Punkte, die nur eine Eins und sonst lauter Nullen als Koordinaten haben, ist von der Mächtigkeit \(\aleph_1\) und hat keinen Verdichtungspunkt, nicht einmal einen Häufungspunkt, da ihre Punkte paarweise die Entfernung \(\sqrt{2}\) haben. Auf sie ist also das Beweisverfahren nicht anwendbar, obwohl alle sonstigen Voraussetzungen zutreffen (die Menge ist divergent, also abgeschlossen, folglich ein \(G_\delta\) und erst recht ein \(G_{\delta\sigma}\) oder \(G_{\delta\sigma\delta}\)); wäre der Satz auch in diesem Falle richtig, so wäre damit das Kontinuumproblem im \Name{Cantor}schen Sinne gelöst.

In einem vollständigen Raume mit abzählbarer dichter Teilmenge sind demgemäß die Mengen \(G_{\delta\sigma\delta}\) und offenbar auch noch die Mengen \(G_{\delta\sigma\delta\sigma}\) entweder endlich, abzählbar oder von der Mächtigkeit des Kontinuums; das trifft also auf die Mengen \(G\), \(G_\delta\), \(G_{\delta\sigma}\), \(G_{\delta\sigma\delta}\), \(G_{\delta\sigma\delta\sigma}\) und \(F\), \(F_\sigma\), \(F_{\sigma\delta}\), \(F_{\sigma\delta\sigma}\) zu. Der Versuch scheint nicht aussichtslos, das gleiche für alle \Name{Borel}schen Mengen zu beweisen, d. h. die aus den Gebieten oder abgeschlossenen Mengen durch Summen- und Durchschnittsbildung über Folgen hervorgehen.

\NFolio{467}\Go{de-f-321}{S. 321}. In der euklidischen Ebene ist die Menge der Punkte mit rationalem \(x\) ein \(F_\sigma\) (Summe einer Folge von Geraden), aber kein \(G_\delta\), da sonst ihr Durchschnitt mit einer Geraden \(y=\text{const}\) ein lineares \(G_\delta\) wäre. Die Menge der Punkte mit irrationalem \(x\) ist ein \(G_\delta\), aber kein \(F_\sigma\). Die Menge der Punkte mit rationalem \(x\) und irrationalem \(y\) ist weder ein \(F_\sigma\) noch ein \(G_\delta\), wohl aber von der Form \(\gD(F_\sigma,G_\delta)\), also sowohl ein \(F_{\sigma\delta}\) wie ein \(G_{\delta\sigma}\).

\Go{de-f-323}{S. 323}. Vgl. das Zitat zu \Go{de-f-298}{S. 298}.

\Go{de-f-328}{S. 328}. R. \Name{Baire}, Sur les fonctions de variables réelles, Annali di Mat. (3) \textbf{3} (1899).

\Head{\SecMark{A8-11}{§ 11}\Go{de-K8-11}{§ 11}.}
\Go{de-f-343}{S. 343}. Ohne die Voraussetzungen über \(F\) kann der Satz VI versagen. Die Summe der Rechtecke \Go{de-fig-6}{Fig. 6}, \Go{de-f-249}{S. 249} (ohne die beiden Geraden) trennt einen rechts davon gelegenen Punkt von einem links gelegenen, obwohl es kein einzelnes Rechteck tut.

\Go{de-f-346}{S. 346}. L. E. J. \Name{Brouwer}, Zur Analysis situs, Math. Ann. \textbf{68} (1910), S. 427.

\Go{de-f-354}{S. 354}. C. \Name{Jordan}, Cours d'Analyse I (2. Aufl., Paris 1893), S. 91. Von dem \Name{Jordan}schen Satz sind, teilweise unter einschränkenden Annahmen, viele Beweise gegeben worden, vgl. \Name{Schoenflies}, Bericht II, S. 168; \Name{Young}, Theory of sets, S. 225. Der hier reproduzierte von L. E. J. \Name{Brouwer}, Beweis des \Name{Jordan}schen Kurvensatzes, Math. Ann. \textbf{69} (1910); methodisch steht ihm am nächsten der von O. \Name{Veblen}, Theory of plane curves in non-metrical analysis situs, Trans. Amer. Math. Soc. \textbf{6} (1905).

\UnitStart{A9}{2}{Neuntes Kapitel}{0}
\SecTitle{Neuntes Kapitel.}
\Head{\SecMark{A9-1}{§ 1}\Go{de-K9-1}{§ 1}.}
\Go{de-f-363}{S. 363}. Daß die Menge der Maximalwerte höchstens abzählbar ist, bemerkte \Name{Schoenflies}, Bericht I, S. 157.

\Go{de-f-368}{S. 368}. Die Erweiterung einer in \(P\) gleichmäßig stetigen Funktion bei T. \Name{Brodén}, Beiträge zur Theorie der stetigen Funktionen einer reellen Veränderlichen, Journ. f. Math. \textbf{118} (1897). Der Gegenstand ist vielfach behandelt worden, in besonders einfacher Weise von G. \Name{Faber}, Über stetige Funktionen I, II, Math. Ann. \textbf{66} (1908) und \textbf{69} (1910).

\Head{\SecMark{A9-2}{§ 2}\Go{de-K9-2}{§ 2}.}
\Go{de-f-369}{S. 369}. G. \Name{Peano}, Sur une courbe qui remplit toute une aire plane, Math. Ann. \textbf{36} (1890). D. \Name{Hilbert}, Über die stetige Abbildung einer Linie auf ein Flächenstück, Math. Ann. 38 (1891). \NFolio{468}Die allgemeine Untersuchung der stetigen Kurven von \Name{Schoenflies}, Bericht II, Kap. VI.

\Go{de-f-373}{S. 373}. \Name{Schoenflies}, Bericht II, Kap. V.

\Go{de-f-374}{S. 374}. Die ersten Beispiele gaben W. F. \Name{Osgood}, A Jordan curve of positive area, Trans. Amer. Math. Soc. \textbf{4} (1902\Sic{h47}), und H. \Name{Lebesgue}, Sur le problème des aires, Bull. Soc. Math. \textbf{31} (1903). Nach F. \Name{Riesz}, Sur les ensembles discontinus, Compt. r. \textbf{141} (1905), S. 650 kann man durch jede beschränkte punkthafte abgeschlossene Menge eine \Name{Jordan}sche Kurve legen.

\Go{de-f-377}{S. 377}. Zum Dimensionenproblem vgl. \Name{Schoenflies}, Bericht II, S. 164.

\Go{de-f-378}{S. 378}. L. E. J. \Name{Brouwer}, Beweis der Invarianz der Dimensionenzahl, Math. Ann. \textbf{70} (1911); Beweis der Invarianz des \(n\)-dimensionalen Gebiets, Beweis des \Name{Jordan}schen Satzes für den \(n\)-dimensionalen Raum, Über \Name{Jordan}sche Mannigfaltigkeiten, Math. Ann. \textbf{71} (1912); Beweis der Invarianz der geschlossenen Kurve, Math. Ann. \textbf{72} (1912) u. a. Die den Leser zu vielen eigenen Ergänzungen zwingende Kürze der \Name{Brouwer}schen Publikationen ist bei dem Mangel einer sonstigen einwandfreien und ausführlichen Darstellung sehr zu bedauern.

\Go{de-f-379}{S. 379}. E. \Name{Jürgens}, Allgemeine Sätze über Systeme von zwei eindeutigen und stetigen reellen Funktionen von zwei reellen Veränderlichen (Leipzig 1879).

\Go{de-f-381}{S. 381}. Das Beispiel in der Anmerkung von E. \Name{Study}, Vorlesungen über ausgewählte Gegenstände der Geometrie II (Konforme Abbildung einfach-zusammenhängender Bereiche) (Leipzig und Berlin 1913), S. 45.

\Head{\SecMark{A9-4}{§ 4}\Go{de-K9-4}{§ 4}.}
\Go{de-f-384}{S. 384}. Wenn für jedes \(\varepsilon\) die Gleichung\Sic{h46} \(\eta_n<\varepsilon\) für \emph{unendlich viele} \(n\) und alle \(x\) erfüllt ist, nennt man die Folge \emph{einfach gleichmäßig} konvergent; vgl. U. \Name{Dini}, Grundlagen für eine Theorie der Funktionen einer veränderlichen reellen Größe (deutsch von J. \Name{Lüroth} und A. \Name{Schepp}, Leipzig 1892), S. 137. Wenn \(f(x)\) mit keinem \(f_n(x)\) identisch ist, ist einfach gleichmäßige und uniforme Konvergenz dasselbe.

\Go{de-f-386}{S. 386}. C. \Name{Arzelà}, Sulle serie di funzioni di variabili reali, Rend. Bologna (2) \textbf{7} (1903).

\Go{de-f-388}{S. 388}. In IV sind Sätze und Beweise von \Name{Osgood}, \Name{Baire}, \Name{Van Vleck} u. a. zusammengeflossen.

\Go{de-f-389}{S. 389}. R. \Name{Baire}, Leçons sur les fonctions discontinues (Paris 1905); vgl. auch das Zitat zu \Go{de-f-328}{S. 328}. Die im Text nicht bewiesene Hälfte des \Name{Baire}schen Satzes kommt darauf hinaus, daß für eine \NFolio{469}Funktion \(f(x)\), die nicht Limes stetiger Funktionen ist, eine in \(A\) abgeschlossene Menge \(P\) existiert, in der \(f(x|P)\) überall unstetig ist. Dies hat besonders einfach H. \Name{Lebesgue} bewiesen, Démonstration d'un théorème de M. \Name{Baire}, Note II in E. \Name{Borel}, Leçons sur les fonctions de variables réelles (Paris 1905).

\UnitStart{A10}{2}{Zehntes Kapitel}{0}
\SecTitle{Zehntes Kapitel.}
\Head{\SecMark{A10-1}{§ 1}\Go{de-K10-1}{§ 1}.}
\Go{de-f-400}{S. 400}. H. \Name{Hankel}, Untersuchungen über die unendlich oft oszillierenden und unstetigen Funktionen, Math. Ann. \textbf{20} (1882). G. \Name{Cantor}, Punktmengen VI, S. 473. G. \Name{Peano}, Applicazioni geometriche del calcolo infinitesimale (Turin 1887), S. 153. C. \Name{Jordan}, Remarques sur les intégrales définies, Journal de Math. (4) \textbf{8} (1892). E. \Name{Borel}, Leçons sur la théorie des fonctions (Paris 1898), S. 46; Leçons sur les fonctions de variables réelles (Paris 1905), S. 16. H. \Name{Lebesgue}, Intégrale, longueur, aire, Thèse (Paris 1902) \(=\) Annali di Mat. (3) \textbf{7} (1902); Leçons sur l'intégration (Paris 1904).

\Go{de-f-402}{S. 402}. \emph{Die Unlösbarkeit des Inhaltproblems.} Wir zeigen, daß es nicht möglich ist, allen Punktmengen auf einer Kugelfläche \(K\) Inhalte zuzuordnen, die den Forderungen (\(\alpha\)), (\(\gamma\)) von \Go{de-f-401}{S. 401} genügen und wobei \(f(K)\) positiv ausfällt. Der Beweis beruht auf der merkwürdigen Tatsache, \emph{daß eine Kugelhälfte und ein Kugeldrittel kongruent sein können}, oder daß (von einer abzählbaren Menge abgesehen) \(K\) in drei Mengen \(A\), \(B\), \(C\) gespalten werden kann, die sowohl untereinander als auch mit \(B+C\) kongruent sind. Nun müßte eine abzählbare Menge \(Q\) jedenfalls den Inhalt 0 haben; denn wählt man eine Drehungsachse, die durch keinen Punkt von \(Q\) geht, und einen Drehungswinkel, der keiner der geographischen Längendifferenzen zweier Punkte von \(Q\) gleich ist, so erhält man eine Drehung, die \(Q\) in eine Teilmenge von \(P=K-Q\) überführt, und durch Wiederholung dieses Verfahrens erkennt man, daß \(K\) beliebig viele, paarweise fremde, mit \(Q\) kongruente Teilmengen hat, also \(f(Q)\leqq\frac{1}{n}f(K)\) für \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) und demnach \(f(Q)=0\) ist. Bei der angegebenen Zerlegung
\[K=Q+A+B+C\]
müßte also \(f(A)\) gleichzeitig \(=\frac{1}{2}f(K)\) und \(=\frac{1}{3}f(K)\) sein, was der Annahme \(f(K)>0\) widerspricht.

Um eine solche Zerlegung herzustellen, verstehen wir unter \(\varphi\) eine Halbdrehung (um \(\pi\)) und unter \(\psi\) eine Dritteldrehung (um \(\frac{2}{3}\pi\)) um eine von der ersten verschiedene Achse. Sie erzeugen eine Gruppe \(G\) \NFolio{470}von Drehungen, deren Elemente wir nach der Faktorenzahl geordnet (wobei \(\varphi\), \(\psi\), \(\psi^2\) als einfache Faktoren gezählt werden) so schreiben:
\[1|\varphi,\psi,\psi^2|\varphi\psi,\varphi\psi^2,\psi\varphi,\psi^2\varphi|\ldots.\tag{G}\]
Bei geeigneter Wahl der Drehungsachsen bestehen außer \(\varphi^2=\psi^3=1\) keine Relationen zwischen \(\varphi\) und \(\psi\). Da dies der Nerv der ganzen Betrachtung ist, wollen wir es ausführlich beweisen. Die Produkte von zwei oder mehr Faktoren sind von einer der vier Formen
\[\begin{aligned}\alpha&=\varphi\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n}\\\beta&=\psi^{m_1}\varphi\psi^{m_2}\varphi\ldots\psi^{m_n}\varphi\\\gamma&=\varphi\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n}\varphi\\\delta&=\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n},\end{aligned}\]
wo \(n\) eine natürliche Zahl und \(m_1,\penalty300 m_2,\penalty300 \ldots,\penalty300 m_n\) gleich 1 oder 2 sind. Eine Relation \(\varrho=\sigma\) zwischen zwei formal verschiedenen Produkten würde \(\varrho\sigma^{-1}=1\) zur Folge haben, d. h. ein von der Identität 1 formal verschiedenes Produkt müßte tatsächlich \(=1\) sein; dies Produkt müßte mindestens zwei Faktoren haben, und die fragliche Relation könnte in der Form \(\alpha=1\) angenommen werden (aus \(\beta=1\) würde \(\varphi\beta\varphi=\alpha=1\), aus \(\gamma=1\) ebenso \(\varphi\gamma\varphi=\delta=1\), aus \(\delta=1\) schließlich \(\psi^{-m_1}\delta\psi^{m_1}=\alpha'=1\) folgen). Es ist also zu zeigen, daß bei geeigneter Wahl der beiden Drehungsachsen alle Produkte \(\alpha\) von 1 verschieden sind.

Legen wir durch den Kugelmittelpunkt ein rechtwinkliges Achsensystem, die \(\psi\)-Achse in die \(z\)-Achse, die \(\varphi\)-Achse in die \(xz\)-Ebene, bezeichnen den Winkel beider mit \(\frac{1}{2}\vartheta\) und setzen
\[\lambda=\cos\frac{2}{3}\pi=-\frac{1}{2},\quad\mu=\sin\frac{2}{3}\pi=\frac{\sqrt{3}}{2},\]
so lauten die unseren Drehungen entsprechenden orthogonalen Transformationen
\[\left\{\begin{aligned}x'&=x\lambda-y\mu\\y'&=x\mu+y\lambda\\z'&=z\end{aligned}\right.\tag{\(\psi\)}\]
\[\left\{\begin{aligned}x'&=-x\cos\vartheta+z\sin\vartheta\\y'&=-y\\z'&=x\sin\vartheta+z\cos\vartheta\end{aligned}\right.\tag{\(\varphi\)}\]
\[\left\{\begin{aligned}x'&=-x\lambda\cos\vartheta+y\mu+z\lambda\sin\vartheta\\y'&=-x\mu\cos\vartheta-y\lambda+z\mu\sin\vartheta\\z'&=x\sin\vartheta+z\cos\vartheta.\end{aligned}\right.\tag{\(\varphi\psi\)}\]
Durch Vertauschung von \(\mu\) mit \(-\mu\) tritt \(\psi^2\) an Stelle von \(\psi\). Nun bedeute \(\alpha\) ein Produkt von \(n\) Doppelfaktoren \(\varphi\psi\) oder \(\varphi\psi^2\), \(\alpha'=\alpha\varphi\psi\) \NFolio{471}oder \(\alpha'=\alpha\varphi\psi^2\) ein Produkt von \(n+1\) solchen; der Punkt mit den Koordinaten 0, 0, 1 gehe durch \(\alpha\) in \(x\), \(y\), \(z\), durch \(\alpha'\) in \(x'\), \(y'\), \(z'\) über, sodaß zwischen diesen Koordinaten die Gleichungen (\(\varphi\psi\)) oder die durch Vertauschung von \(\mu\) mit \(-\mu\) daraus hervorgehenden Gleichungen (\(\varphi\psi^2\)) bestehen. Wir behaupten, daß \(\frac{x}{\sin\vartheta}\), \(\frac{y}{\sin\vartheta}\) Polynome \((n-1)^{\text{ten}}\) Grades, \(z\) ein Polynom \(n^{\text{ten}}\) Grades in \(\cos\vartheta\) ist, also
\[\begin{aligned}x&=\sin\vartheta(a\cos\vartheta^{n-1}+\ldots)\\y&=\sin\vartheta(b\cos\vartheta^{n-1}+\ldots)\\z&=c\cos\vartheta^n+\ldots.\end{aligned}\]
Dies ist nämlich für \(n=1\) richtig, da der Punkt 0, 0, 1 durch \(\varphi\psi\) oder \(\varphi\psi^2\) in den Punkt \(\lambda\sin\vartheta\), \(\pm\mu\sin\vartheta\), \(\cos\vartheta\) übergeht, und überträgt sich von \(n\) auf \(n+1\), da nach den Gleichungen (\(\varphi\psi\)) oder (\(\varphi\psi^2\))
\[\begin{aligned}x'&=\sin\vartheta(a'\cos\vartheta^n+\ldots)\\y'&=\sin\vartheta(b'\cos\vartheta^n+\ldots)\\z'&=c'\cos\vartheta^{n+1}+\ldots\end{aligned}\]
ist. Für die höchsten Koeffizienten bestehen dabei die Formeln
\[\begin{gathered}a'=\lambda(c-a),\quad b'=\pm\mu(c-a),\quad c'=c-a,\\c'-a'=(1-\lambda)(c-a)=\frac{3}{2}(c-a),\end{gathered}\]
aus denen man durch wiederholte Anwendung \(c-a=(\frac{3}{2})^n\) schließt. Die \(z\)-Koordinate des Punktes 0, 0, 1 wird also durch ein aus \(n\) Doppelfaktoren bestehendes Produkt \(\alpha\) in
\[z=\left(\frac{3}{2}\right)^{n-1}\cos\vartheta^n+\ldots\]
transformiert und reduziert sich jedenfalls nicht identisch (für alle \(\vartheta\)) auf den Wert 1. Es gibt also nur endlich viele Werte von \(\cos\vartheta\), für die \(\alpha=1\) sein könnte, und es ist möglich, mit Vermeidung von höchstens abzählbar vielen Werten den Winkel \(\vartheta\) so zu wählen, daß kein Produkt \(\alpha\) gleich 1 wird.

Die hiernach nicht nur formal, sondern wirklich paarweise verschiedenen Drehungen (G) verteilen wir nunmehr auf drei Klassen \(A\), \(B\), \(C\) in der Weise, daß von zwei Drehungen \(\varrho\), \(\varrho\varphi\) die eine zu \(A\), die andere zu \(B+C\) und von drei Drehungen \(\varrho\), \(\varrho\psi\), \(\varrho\psi^2\) je eine zu \(A\), \(B\), \(C\) gehört. Diese Verteilung ist möglich. Wenn sie nämlich für die Produkte von höchstens \(n\) Faktoren bereits geglückt ist (soweit die fraglichen Drehungen \(\varrho\), \(\varrho\varphi\) usw. höchstens \(n\) Faktoren haben), so läßt sie sich auch für die Produkte von höchstens \(n+1\) Faktoren durchführen; denn ein Produkt von \(n+1\) Faktoren ist entweder \(=\varrho\varphi\), wo \(\varrho\) ein mit \(\psi\) oder \(\psi^2\) endigendes \NFolio{472}Produkt von \(n\) Faktoren ist, und werde, jenachdem \(\varrho\) zur Klasse \(A\), \(B\), \(C\) gehört, der Klasse \(B\), \(A\), \(A\) zugewiesen, oder es ist \(=\sigma\psi\) oder \(\sigma\psi^2\), wo \(\sigma\) ein mit \(\varphi\) endigendes Produkt von \(n\) Faktoren ist, und dann werde, jenachdem \(\sigma\) zu \(A\), \(B\), \(C\) gehört, \(\sigma\psi\) der Klasse \(B\), \(C\), \(A\) und \(\sigma\psi^2\) der Klasse \(C\), \(A\), \(B\) zugewiesen. Eine Kollision dieser Bestimmungen ist ausgeschlossen. Der Anfang des Verfahrens ist aus folgender Aufstellung ersichtlich (wenn wir die Identität 1 zur Klasse \(A\) rechnen):
\[\begin{array}{c|c|r|r|r|c}A&1&&\psi\varphi,\psi^2\varphi,\varphi\psi^2&\varphi\psi\varphi\phantom{,\psi\varphi\psi,\psi^2\varphi\psi}&\ldots\\B&&\varphi,\psi&&\varphi\psi^2\varphi,\psi\varphi\psi,\psi^2\varphi\psi&\ldots\\C&&\psi^2&\varphi\psi&\psi\varphi\psi^2,\psi^2\varphi\psi^2&\ldots\end{array}\]

Endlich sei \(Q\) die abzählbare Menge der Fixpunkte (Drehungspole) der von 1 verschiedenen Drehungen unserer Gruppe und \(K=P+Q\). Ein Punkt \(x\) von \(P\) geht durch die Drehungen (G) in die paarweise verschiedenen Punkte
\[x,x\varphi,x\psi,x\psi^2,\ldots\]
über, deren Menge \(P_x\) heiße, und zwei solche Mengen \(P_x\), \(P_y\) sind entweder identisch oder haben keinen Punkt gemein. Aus jeder Menge \(P_x\) werde genau ein Punkt \(x\) ausgewählt und auf diese Weise die Menge \(M=\{x,y,\ldots\}\) gebildet; dann ist
\[P=M+M\varphi+M\psi+M\psi^2+\ldots.\]
Endlich zerfällt, gemäß der obigen Klasseneinteilung der Drehungen, \(P\) ebenfalls in drei Mengen, die wir wieder mit \(A\), \(B\), \(C\) bezeichnen wollen:
\[\begin{gathered}P=A+B+C,\\\begin{aligned}A&=M+M\psi\varphi+M\psi^2\varphi+M\varphi\psi^2+\ldots\\B&=M\varphi+M\psi+\ldots\\C&=M\psi^2+M\varphi\psi+\ldots\end{aligned}\end{gathered}\]
und nach Konstruktion ist
\[A\varphi=B+C,\quad A\psi=B,\quad A\psi^2=C,\]
also die Mengen \(A\), \(B\), \(C\), \(B+C\) kongruent, womit der Beweis vollendet ist.

Eine den Forderungen (\(\alpha\)), (\(\beta\)), (\(\gamma\)) von \Go{de-f-401}{S. 401} genügende, alle beschränkten Mengen umfassende Inhaltsbestimmung ist also im drei- (und mehr-)dimensionalen euklidischen Raume unmöglich, da sie sonst auch auf der Kugel möglich wäre (indem man einer Menge auf der Kugel das Volumen des entsprechenden konischen Körpers als Inhalt zuordnet). Für die gerade Linie und die Ebene muß die Frage offen bleiben, da die Struktur der Bewegungsgruppe in diesen Fällen das obige Verfahren nicht zuläßt.

\NFolio{473}\Head{\SecMark{A10-4}{§ 4}\Go{de-K10-4}{§ 4}.}
\Go{de-f-418}{S. 418}. Beispiele unmeßbarer Mengen bei \Name{Schoenflies}, Mengenlehre, S. 374; das erste stammt von G. \Name{Vitali}, Sul problema della misura dei gruppi di punti di una retta (Bologna 1905).

\Go{de-f-419}{S. 419}. E. \Name{Borel}, Les probabilités dénombrables et leurs applications arithmétiques, Rend. Palermo \textbf{27} (1909).

\Go{de-f-422}{S. 422}. Das Kettenbruchproblem ist von H. \Name{Gyldén}, A. \Name{Wiman}, T. \Name{Brodén}, E. \Name{Borel} und F. \Name{Bernstein} behandelt worden.

\Go{de-f-429}{S. 429}. M. \Name{Fréchet}, Sur quelques points du calcul fonctionnel, Rend. Palermo \textbf{22} (1906). H. \Name{Lebesgue}, Contribution à l'étude des correspondances de M. \Name{Zermelo}, Bull. Soc. Math. \textbf{35} (1907).

\Head{\SecMark{A10-5}{§ 5}\Go{de-K10-5}{§ 5}.}
Für das Folgende vgl. die zu \Go{de-f-400}{S. 400} zitierten Werke von H. \Name{Lebesgue}.

\UnitStart{R}{1}{Register}{1}
\NFolio{474}\ChapTitle{Register.}
\Center{(Verweisung auf Seitenzahlen.)}
\begin{multicols}{2}
\IdxE{abgeschlossen \Go{de-f-221}{221}.}
\IdxE{Ableitung einer Menge \Go{de-f-220}{220}, einer Funktion \Go{de-f-395}{395}.}
\IdxE{Abschnitt \Go{de-f-103}{103}.}
\IdxE{abzählbar \Go{de-f-34}{34}, \Go{de-f-47}{47}, \Go{de-f-59}{59}, \Go{de-f-97}{97}.}
\IdxE{Abzählbarkeitsaxiome \Go{de-f-263}{263}.}
\IdxE{Adhärenz \Go{de-f-227}{227}, \Go{de-f-278}{278}.}
\IdxE{ähnlich \Go{de-f-73}{73}.}
\IdxE{Alef \Go{de-f-47}{47}, \Go{de-f-122}{122}.}
\IdxE{Analysis situs \Go{de-f-376}{376}.}
\IdxE{Anfangszahl \Go{de-f-124}{124}, reguläre, singuläre \Go{de-f-130}{130}.}
\IdxE{Äquivalenz \Go{de-f-33}{33}, \Go{de-f-46}{46}, ---satz \Go{de-f-48}{48}.}
\IdxE{Argument \Go{de-f-35}{35}, \Go{de-f-147}{147}.}
\IdxE{assoziatives Gesetz \Go{de-f-6}{6}, \Go{de-f-9}{9}, \Go{de-f-19}{19}, \Go{de-f-39}{39}, \Go{de-f-76}{76}, \Go{de-f-80}{80}, \Go{de-f-158}{158}.}
\IdxE{Ausfüllung \Go{de-f-92}{92}.}
\IdxE{äußerer Punkt \Go{de-f-250}{250}.}
\IdxE{Äußeres eines Polygons \Go{de-f-336}{336}, einer geschlossenen Kurve \Go{de-f-346}{346}.}
\IdxGap
\IdxE{Bairesche Funktion \Go{de-f-389}{389}.}
\IdxE{benachbart \Go{de-f-83}{83}, \Go{de-f-87}{87}.}
\IdxE{Berührungspunkt \Go{de-f-219}{219}.}
\IdxE{beschränkt \Go{de-f-26}{26}, \Go{de-f-256}{256}, \Go{de-f-290}{290}, total --- \Go{de-f-311}{311}.}
\IdxE{Bild, ---menge \Go{de-f-43}{43}, \Go{de-f-358}{358}.}
\IdxE{Borelsche Menge \Go{de-f-305}{305}, ---r Satz \Go{de-f-231}{231}, \Go{de-f-272}{272}.}
\IdxE{Breite \Go{de-f-290}{290}.}
\IdxGap
\IdxE{Charakter \Go{de-f-143}{143}.}
\IdxGap
\IdxE{Diagonalverfahren \Go{de-f-18}{18}, \Go{de-f-67}{67}.}
\IdxE{dicht \Go{de-f-84}{84}, \Go{de-f-89}{89}, \Go{de-f-249}{249}.}
\IdxE{Differenz \Go{de-f-4}{4}, ---enkette \Go{de-f-8}{8}, \Go{de-f-16}{16}.}
\IdxE{Dimension \Go{de-f-65}{65}, ---enzahl \Go{de-f-377}{377}.}
\IdxE{Dirichletsche Funktion \Go{de-f-267}{267}.}
\IdxE{Distanz \Go{de-f-303}{303}.}
\IdxE{distributives Gesetz \Go{de-f-6}{6}, \Go{de-f-19}{19}, \Go{de-f-41}{41}, \Go{de-f-80}{80}, \Go{de-f-81}{81}.}
\IdxE{divergent \Go{de-f-230}{230}.}
\IdxE{Dreiecksaxiom \Go{de-f-211}{211}.}
\IdxE{Dualität \Go{de-f-8}{8}.}
\IdxE{Durchschnitt \Go{de-f-5}{5}, \Go{de-f-19}{19}, \Go{de-f-36}{36}, ---ssatz \Go{de-f-230}{230}, \Go{de-f-318}{318}.}
\IdxE{dyadisch \Go{de-f-322}{322}.}
\IdxGap
\IdxE{eindeutig \Go{de-f-33}{33}, \Go{de-f-358}{358}, umkehrbar --- \Go{de-f-33}{33}.}
\IdxE{Element \Go{de-f-2}{2}, ausgezeichnetes \Go{de-f-134}{134}, ---enkomplex \Go{de-f-35}{35}.}
\IdxE{Entfernung (obere, untere) \Go{de-f-291}{291}, \Go{de-f-293}{293}, ---saxiome \Go{de-f-211}{211}.}
\IdxE{erreichbar, geradlinig --- \Go{de-f-347}{347}.}
\IdxE{Exponent \Go{de-f-150}{150}.}
\IdxGap
\IdxE{fast alle \Go{de-f-18}{18}.}
\IdxE{finale Ordnung \Go{de-f-191}{191}.}
\IdxE{Folge \Go{de-f-17}{17}.}
\IdxE{fremd \Go{de-f-5}{5}, paarweise --- \Go{de-f-6}{6}, \Go{de-f-19}{19}, \Go{de-f-36}{36}.}
\IdxE{Fundamentalfolge \Go{de-f-314}{314}, ---menge \Go{de-f-313}{313}.}
\IdxE{Funktion \Go{de-f-33}{33}, \Go{de-f-43}{43}, \Go{de-f-358}{358}.}
\IdxGap
\IdxE{Gebiet \Go{de-f-215}{215}.}
\IdxE{geordnet \Go{de-f-71}{71}, teilweise --- \Go{de-f-139}{139}.}
\IdxE{Geschlecht \Go{de-f-144}{144}.}
\IdxE{geschlossene Kurve \Go{de-f-346}{346}.}
\IdxE{gleichwertig \Go{de-f-260}{260}.}
\IdxE{Grad \Go{de-f-157}{157}.}
\IdxE{Grenze \Go{de-f-218}{218}, obere, untere \Go{de-f-26}{26}, \Go{de-f-258}{258}, ---punkt \Go{de-f-218}{218}.}
\IdxGap
\IdxE{Häufungspunkt \Go{de-f-219}{219}.}
\IdxE{Hauptelement, ---komplex \Go{de-f-153}{153}.}
\IdxE{homogen \Go{de-f-173}{173}.}
\IdxGap
\IdxE{\NFolio{475}Index \Go{de-f-35}{35}, \Go{de-f-147}{147}.}
\IdxE{Induktion \Go{de-f-113}{113}.}
\IdxE{Inhalt, äußerer \Go{de-f-403}{403}, innerer \Go{de-f-405}{405}.}
\IdxE{initiale Ordnung \Go{de-f-189}{189}.}
\IdxE{innerer Punkt \Go{de-f-214}{214}.}
\IdxE{Inneres einer Menge \Go{de-f-214}{214}, eines Polygons \Go{de-f-336}{336}, einer geschl. Kurve \Go{de-f-346}{346}.}
\IdxE{insichdicht \Go{de-f-221}{221}.}
\IdxE{integrabel \Go{de-f-431}{431}.}
\IdxE{Integral (oberes, unteres) \Go{de-f-431}{431}.}
\IdxE{Intervall \Go{de-f-84}{84}, \Go{de-f-89}{89}.}
\IdxE{inverse Funktion \Go{de-f-33}{33}, --- Ordnung \Go{de-f-71}{71}.}
\IdxE{irrationaler Punkt \Go{de-f-212}{212}.}
\IdxE{isoliert \Go{de-f-221}{221}, \Go{de-f-222}{222}.}
\IdxE{isomer \Go{de-f-173}{173}.}
\IdxGap
\IdxE{Jordansche Kurve \Go{de-f-372}{372}, \Go{de-f-374}{374}, ---r Satz \Go{de-f-354}{354}.}
\IdxGap
\IdxE{Kardinalzahl \Go{de-f-46}{46}, \Go{de-f-122}{122}.}
\IdxE{Kategorie, Menge erster und zweiter \Go{de-f-328}{328}.}
\IdxE{Kern \Go{de-f-220}{220}, \Go{de-f-226}{226}, ---punkt \Go{de-f-226}{226}.}
\IdxE{Kettenbruch \Go{de-f-65}{65}, \Go{de-f-109}{109}, \Go{de-f-185}{185}, \Go{de-f-422}{422}.}
\IdxE{Klasse einer Funktion \Go{de-f-30}{30}, \Go{de-f-390}{390}.}
\IdxE{Kogredienz \Go{de-f-215}{215}}
\IdxE{Kohärenz \Go{de-f-227}{227}, \Go{de-f-278}{278}.}
\IdxE{koinitial \Go{de-f-86}{86}.}
\IdxE{Koinzidenzaxiom \Go{de-f-211}{211}.}
\IdxE{kommutatives Gesetz \Go{de-f-6}{6}, \Go{de-f-20}{20}, \Go{de-f-38}{38}.}
\IdxE{kompakt \Go{de-f-230}{230}.}
\IdxE{Komplement \Go{de-f-4}{4}.}
\IdxE{Komplex \Go{de-f-35}{35}.}
\IdxE{Komponente \Go{de-f-245}{245}, \Go{de-f-299}{299}.}
\IdxE{konfinal \Go{de-f-86}{86}.}
\IdxE{kongruent \Go{de-f-13}{13}, \Go{de-f-96}{96}, \Go{de-f-152}{152}, \Go{de-f-250}{250}, \Go{de-f-400}{400}.}
\IdxE{Kontinuumproblem \Go{de-f-65}{65}.}
\IdxE{konvergent \Go{de-f-21}{21}, \Go{de-f-27}{27}, \Go{de-f-232}{232}, \Go{de-f-233}{233}, gleichmäßig --- \Go{de-f-384}{384}, uniform --- \Go{de-f-384}{384}.}
\IdxE{konvex \Go{de-f-245}{245}, \Go{de-f-329}{329}.}
\IdxE{Körper \Go{de-f-15}{15}.}
\IdxE{kritischer Index \Go{de-f-148}{148}, \Go{de-f-161}{161}, ---e Zahl \Go{de-f-114}{114}.}
\IdxGap
\IdxE{lexikographisch \Go{de-f-78}{78}, \Go{de-f-148}{148}.}
\IdxE{Limes (oberer, unterer) einer Folge \Go{de-f-26}{26}, \Go{de-f-233}{233}, einer Menge \Go{de-f-87}{87}, \Go{de-f-232}{232}, einer Mengenfolge \Go{de-f-21}{21}, \Go{de-f-234}{234}, \Go{de-f-295}{295}, abgeschlossener --- \Go{de-f-236}{236}, \Go{de-f-264}{264}, ---gebiet \Go{de-f-236}{236}, ---zahl \Go{de-f-106}{106}, \Go{de-f-132}{132}.}
\IdxE{Lücke \Go{de-f-90}{90}.}
\IdxGap
\IdxE{Mächtigkeit \Go{de-f-46}{46}, \Go{de-f-122}{122}, erste \Go{de-f-55}{55}, \Go{de-f-59}{59}, zweite \Go{de-f-65}{65}, \Go{de-f-138}{138}, des Kontinuums \Go{de-f-47}{47}, \Go{de-f-62}{62}, abgeschlossener Mengen \Go{de-f-318}{318}.}
\IdxE{Maß, äußeres \Go{de-f-408}{408}, inneres \Go{de-f-410}{410}.}
\IdxE{Maximalpotenz \Go{de-f-154}{154}, ---produkt \Go{de-f-153}{153}.}
\IdxE{Mengenkomplex \Go{de-f-36}{36}.}
\IdxE{meßbare Funktion \Go{de-f-426}{426}, --- Menge \Go{de-f-405}{405}, \Go{de-f-408}{408}.}
\IdxE{monoton \Go{de-f-114}{114}, \Go{de-f-443}{443}.}
\IdxGap
\IdxE{nichtarchimedisch \Go{de-f-195}{195}.}
\IdxE{nirgendsdicht \Go{de-f-251}{251}.}
\IdxE{Normalfunktion \Go{de-f-114}{114}, ---typus \Go{de-f-179}{179}.}
\IdxE{Nullmenge \Go{de-f-3}{3}.}
\IdxGap
\IdxE{offen \Go{de-f-83}{83}.}
\IdxE{Ordnung \Go{de-f-70}{70}, nach ersten Differenzen \Go{de-f-80}{80}, \Go{de-f-148}{148}, ---stypus \Go{de-f-73}{73}, ---szahl \Go{de-f-102}{102}.}
\IdxGap
\IdxE{Paar, geordnetes \Go{de-f-32}{32}, ---menge \Go{de-f-71}{71}, \Go{de-f-139}{139}.}
\IdxE{Partialprodukt \Go{de-f-157}{157}.}
\IdxE{Peanosche Kurve \Go{de-f-369}{369}.}
\IdxE{perfekt \Go{de-f-221}{221}.}
\IdxE{Polygon \Go{de-f-336}{336}, \Go{de-f-403}{403}, \Go{de-f-406}{406}.}
\IdxE{Potenz \Go{de-f-37}{37}, \Go{de-f-53}{53}, \Go{de-f-118}{118}, \Go{de-f-172}{172}, ---regeln \Go{de-f-40}{40}, \Go{de-f-53}{53}, \Go{de-f-118}{118}.}
\IdxE{Produkt \Go{de-f-37}{37}, \Go{de-f-53}{53}, \Go{de-f-78}{78}, \Go{de-f-119}{119}, \Go{de-f-151}{151}, \Go{de-f-153}{153}, \Go{de-f-156}{156}, \Go{de-f-171}{171}.}
\IdxE{Punkt, \(\alpha\)-, \(\beta\)-, \(\gamma\)-Punkt \Go{de-f-219}{219}, \Go{de-f-233}{233}.}
\IdxE{punkthaft \Go{de-f-322}{322}.}
\IdxGap
\IdxE{Quasikomponente \Go{de-f-248}{248}.}
\IdxE{Querschnitt \Go{de-f-348}{348}.}
\IdxGap
\IdxE{Rand \Go{de-f-214}{214}, ---element \Go{de-f-83}{83}, ---menge \Go{de-f-215}{215}, ---punkt \Go{de-f-214}{214}.}
\IdxE{rationale Ordnungszahl \Go{de-f-185}{185}, ---r Punkt \Go{de-f-212}{212}.}
\IdxE{Raum, euklidischer \Go{de-f-212}{212}, Hilbertscher \Go{de-f-287}{287}, metrischer \Go{de-f-211}{211}, topologischer \Go{de-f-213}{213}, vollständiger \Go{de-f-315}{315}.}
\IdxE{reduzibel \Go{de-f-281}{281}.}
\IdxE{reelle Funktion \Go{de-f-27}{27}, --- Zahl \Go{de-f-92}{92}.}
\IdxE{relativ abgeschlossen \Go{de-f-240}{240}, --- meßbar \Go{de-f-415}{415}.}
\IdxE{Relativgebiet \Go{de-f-240}{240}, ---theorie \Go{de-f-241}{241}.}
\IdxE{Residuum \Go{de-f-281}{281}.}
\IdxE{Rest \Go{de-f-103}{103}, ---folge \Go{de-f-17}{17}.}
\IdxE{Ring \Go{de-f-14}{14}.}
\IdxGap
\IdxE{schließlich \Go{de-f-18}{18}.}
\IdxE{Schnitt \Go{de-f-90}{90}.}
\IdxE{Schranke (obere, untere) \Go{de-f-26}{26}, \Go{de-f-258}{258}.}
\IdxE{separiert \Go{de-f-226}{226}.}
\IdxE{Spezies \Go{de-f-144}{144}.}
\IdxE{Sprung \Go{de-f-90}{90}.}
\IdxE{stetig, ---es Bild \Go{de-f-360}{360}, ---e Funktion \Go{de-f-68}{68}, \Go{de-f-359}{359}, ---e Kurve \Go{de-f-369}{369}, ---e Menge \Go{de-f-26}{26}, \Go{de-f-90}{90}, beiderseits --- \Go{de-f-364}{364}, gleichmäßig --- \Go{de-f-367}{367}, halb ---, oberhalb ---, unterhalb --- \Go{de-f-393}{393}.}
\IdxE{Strecke \Go{de-f-329}{329}, Anfangs---, End---, Mittel--- \Go{de-f-83}{83}, ---nzug \Go{de-f-332}{332}, \Go{de-f-336}{336}.}
\IdxE{Stück \Go{de-f-87}{87}, Anfangs---, End--- \Go{de-f-88}{88}.}
\IdxE{\NFolio{476}Summe \Go{de-f-5}{5}, \Go{de-f-19}{19}, \Go{de-f-36}{36}, \Go{de-f-52}{52}, \Go{de-f-75}{75}.}
\IdxE{Symmetrieaxiom \Go{de-f-211}{211}.}
\IdxE{symmetrische Grundmenge \Go{de-f-10}{10}, \Go{de-f-20}{20}, ---r Limes \Go{de-f-142}{142}, --- Lücke \Go{de-f-142}{142}.}
\IdxE{System \Go{de-f-3}{3}, \Go{de-f-14}{14}, \(\delta\)-, \(\sigma\)-System \Go{de-f-23}{23}.}
\IdxGap
\IdxE{Teilfolge \Go{de-f-17}{17}, ---funktion \Go{de-f-358}{358}, ---komplex \Go{de-f-162}{162}, ---menge \Go{de-f-3}{3}, echte \Go{de-f-4}{4}, größte geordnete \Go{de-f-140}{140}.}
\IdxE{transitives Gesetz \Go{de-f-4}{4}.}
\IdxE{trennen \Go{de-f-334}{334}.}
\IdxE{Typenklasse \Go{de-f-97}{97}.}
\IdxE{Typus \Go{de-f-73}{73}.}
\IdxGap
\IdxE{Umgebung, sphärische, ---saxiome \Go{de-f-213}{213}.}
\IdxE{unabzählbar \Go{de-f-56}{56}.}
\IdxE{unstetig, punktweise --- \Go{de-f-382}{382}.}
\IdxE{unvergleichbar \Go{de-f-51}{51}, \Go{de-f-139}{139}.}
\IdxE{Urbild, ---menge \Go{de-f-43}{43}, \Go{de-f-358}{358}.}
\IdxGap
\IdxE{Variation, beschränkte \Go{de-f-443}{443}.}
\IdxE{verbinden \Go{de-f-334}{334}.}
\IdxE{Verdichtungspunkt \Go{de-f-219}{219}.}
\IdxE{vergleichbar \Go{de-f-51}{51}, \Go{de-f-105}{105}, \Go{de-f-122}{122}.}
\IdxE{verschwinden \Go{de-f-3}{3}.}
\IdxE{Vollpotenz, ---produkt \Go{de-f-151}{151}.}
\IdxGap
\IdxE{Wahrscheinlichkeit \Go{de-f-417}{417}.}
\IdxE{Weg \Go{de-f-336}{336}.}
\IdxE{wohlgeordnet \Go{de-f-102}{102}, \Go{de-f-133}{133}.}
\IdxGap
\IdxE{Zahlenfolge \Go{de-f-26}{26}, \Go{de-f-191}{191}, ---klasse \Go{de-f-123}{123}, ---komplex \Go{de-f-35}{35}, \Go{de-f-194}{194}.}
\IdxE{zerstreut \Go{de-f-95}{95}.}
\IdxE{zusammenhängend \Go{de-f-244}{244}, \Go{de-f-298}{298}, \Go{de-f-351}{351}, \Go{de-f-380}{380}.}
\IdxE{zwischen \Go{de-f-4}{4}, \Go{de-f-83}{83}, Zwischengebiet \Go{de-f-352}{352}.}
\end{multicols}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{German}
\bookmark[dest=Hausdorff-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{T}{1}{Title page and dedication}{1}
\begingroup\centering\color{Ink}\vspace*{12mm}{\LARGE PRINCIPLES\par OF\par SET THEORY\par}\vskip 8mm{\small BY\par}\vskip 4mm{\Large FELIX HAUSDORFF\par}\vskip 3mm{\small PROFESSOR OF MATHEMATICS AT THE UNIVERSITY OF GREIFSWALD\par}\vskip 8mm{\small WITH 53 FIGURES IN THE TEXT\par}\vskip 18mm{LEIPZIG\par VEIT \& COMP.\par 1914\par}\vskip 8mm{\footnotesize Printed by Metzger \& Wittig in Leipzig.\par}\vskip 16mm\hbox to\linewidth{\hfil\vbox{\hsize=40mm\Rule}\hfil}\vskip 16mm{\large TO THE CREATOR OF SET THEORY\par GEORG CANTOR\par IN GRATEFUL ADMIRATION\par}\endgroup
\UnitStart{V}{1}{Preface}{1}
\NFolio{V}\ChapTitle{Preface.}
This book is meant to be a textbook, not a survey: it tries to present the essentials of set theory without assuming advanced preparation, with proofs worked out in full, and in return makes no claim to cover the whole subject. In deciding where to draw the line --- a decision in which, after all, personal considerations are bound to play a part --- I have given set theory itself preference over its applications; some readers may therefore feel that too much room has been given to ordered sets and too little, say, to real functions of a real variable. As for my practice of always proving and never merely reporting, I have not overlooked the danger pointed out in Voltaire's well-known remark; but in a field where nothing whatever is self-evident, where the truth is often paradoxical and the plausible false, there is hardly any means but deduction without gaps to protect oneself and the reader from illusions. In order to make the most sparing use possible of the human privilege of error, I have taken over nothing without checking it, and I have left out a number of things that seemed credible to me only on personal credit; but even when the accounts I had to fit into my plan were already complete and on the whole sound, I often had to rework them thoroughly before they met the standards of precision I had in mind.

Given this program, I believe the book can be read with profit by anyone who has some power of abstract thought, and in particular, or in addition, by students midway through their mathematics studies; on the other hand, I would consider it to have missed its purpose if I could not hope to offer my fellow specialists some new things as well, at least in method \NFolio{VI}and form. To link scattered details into a logical chain and bring them into a system, to free earlier results from assumptions that are needlessly special and complicate matters, and to seek greater simplicity and generality --- this is, after all, the least one can ask of anyone working on material that has been treated before. I hope I have met these demands within certain limits and brought out at least a few new sides of the subject; so as not to refer only to the book as a whole in support of this claim, let me mention here, for example, symmetric sets, the formation of limits of sequences of sets, the neighborhood theory of point sets, the systematic development of relative concepts, reducible sets, and the treatment of the content of point sets.

The references have been relegated to an appendix, which also contains some additions of no little consequence. I thought I could keep the references within limits that will seem decidedly narrow in our historical and philological age, not merely for external reasons but because there was also a difficulty in the work itself: that of reconstructing after the fact the seeds and suggestions that had sometimes changed considerably in the course of the exposition. In particular, many theorems about linear point sets have, through the axiomatization of the theory of point sets, been so transformed, generalized, taken apart and put together again in a different setting that a simple citation cannot give a true picture.

Mr. J. O. Müller (Bonn) spared himself no trouble in helping to read a set of the book's proofs, and Mr. W. Blaschke (Prague) drew most of the figures; I owe both colleagues my warm thanks.

\emph{Greifswald}, March 15, 1914.

\Right{\textbf{Felix Hausdorff.}}
\UnitStart{I}{1}{Contents of the print}{1}
\NFolio{VII}\ChapTitle{Contents.}
\TocChap{\emph{First Chapter.} \textbf{Sets and Operations on Them: Sum, Intersection, Difference.}}
\TocLine{K1-1}{§ 1.}{The Concept of a Set}{1}
\TocLine{K1-2}{§ 2.}{Subsets, Differences}{3}
\TocLine{K1-3}{§ 3.}{Sum and Intersection}{5}
\TocLine{K1-4}{§ 4.}{The Principle of Duality}{7}
\TocLine{K1-5}{§ 5.}{Difference Chains}{8}
\TocLine{K1-6}{§ 6.}{Symmetric Sets}{10}
\TocLine{K1-7}{§ 7.}{Rings and Fields}{14}
\TocLine{K1-8}{§ 8.}{Sequences}{17}
\TocLine{K1-9}{§ 9.}{Sequences of Sets}{19}
\TocLine{K1-10}{§ 10.}{\(\sigma\)-Systems and \(\delta\)-Systems}{23}
\TocLine{K1-11}{§ 11.}{Sequences of Real Numbers and Functions}{25}
\TocChap{\emph{Second Chapter.} \textbf{Sets and Operations on Them: Function, Product, Power.}}
\TocLine{K2-1}{§ 1.}{Single-Valued Functions}{32}
\TocLine{K2-2}{§ 2.}{Sum, Intersection, Product, Power}{35}
\TocLine{K2-3}{§ 3.}{The Laws of Operation}{37}
\TocLine{K2-4}{§ 4.}{Functions That Are Not Single-Valued}{43}
\TocChap{\emph{Third Chapter.} \textbf{Cardinal Numbers, or Cardinalities.}}
\TocLine{K3-1}{§ 1.}{Equivalence and Cardinal Number}{45}
\TocLine{K3-2}{§ 2.}{Comparison of Cardinal Numbers}{47}
\TocLine{K3-3}{§ 3.}{Sum, Product, Power}{51}
\TocLine{K3-4}{§ 4.}{Inequalities between Cardinalities}{54}
\TocLine{K3-5}{§ 5.}{The Cardinalities \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\)}{59}
\TocChap{\emph{Fourth Chapter.} \textbf{Ordered Sets. Order Types.}}
\TocLine{K4-1}{§ 1.}{Order}{69}
\TocLine{K4-2}{§ 2.}{Operations on Ordered Sets}{74}
\TocLine{K4-3}{§ 3.}{The Segments of an Ordered Set}{83}
\TocLine{K4-4}{§ 4.}{The Pieces of an Ordered Set}{85}
\TocLine{K4-5}{§ 5.}{Continuity}{90}
\TocLine{K4-6}{§ 6.}{Dense, Continuous and Scattered Sets}{92}
\TocLine{K4-7}{§ 7.}{Countable Types}{97}
\TocChap{\emph{Fifth Chapter.} \textbf{Well-Ordered Sets. Ordinal Numbers.}}
\TocLine{K5-1}{§ 1.}{Well-Ordering}{101}
\TocLine{K5-2}{§ 2.}{The Comparability of the Ordinal Numbers}{103}
\TocLine{K5-3}{§ 3.}{Transfinite Induction}{112}
\TocLine{K5-4}{§ 4.}{Powers and Products}{117}
\TocLine{K5-5}{§ 5.}{Alephs and Number Classes}{122}
\TocLine{K5-6}{§ 6.}{The Initial Numbers}{129}
\TocLine{K5-7}{§ 7.}{The Well-Ordering Theorem}{133}
\TocChap{\NFolio{VIII}\emph{Sixth Chapter.} \textbf{Relations between Ordered and Well-Ordered Sets.}}
\TocLine{K6-1}{§ 1.}{Partially Ordered Sets}{139}
\TocLine{K6-2}{§ 2.}{Characters of Elements and Gaps}{142}
\TocLine{K6-3}{§ 3.}{General Products and Powers}{147}
\TocLine{K6-4}{§ 4.}{The Associative Law}{158}
\TocLine{K6-5}{§ 5.}{Arbitrary Sets of Complexes}{161}
\TocLine{K6-6}{§ 6.}{Decompositions of Products}{168}
\TocLine{K6-7}{§ 7.}{Powers with Well-Ordered Argument}{172}
\TocLine{K6-8}{§ 8.}{Normal Types}{180}
\TocLine{K6-9}{§ 9.}{Rational Ordinal Numbers}{185}
\TocLine{K6-10}{§ 10.}{Initial and Final Ordering}{189}
\TocLine{K6-11}{§ 11.}{Complexes of Real Numbers}{194}
\TocChap{\emph{Seventh Chapter.} \textbf{Point Sets in General Spaces.}}
\TocLine{K7-1}{§ 1.}{Neighborhoods}{209}
\TocLine{K7-2}{§ 2.}{Interior Points and Border Points}{214}
\TocLine{K7-3}{§ 3.}{The \(\alpha\)-, \(\beta\)- and \(\gamma\)-Points}{219}
\TocLine{K7-4}{§ 4.}{Divergent, Compact and Convergent Sets}{229}
\TocLine{K7-5}{§ 5.}{Sequences of Points and of Sets}{233}
\TocLine{K7-6}{§ 6.}{Relative Concepts}{240}
\TocLine{K7-7}{§ 7.}{Connectedness}{244}
\TocLine{K7-8}{§ 8.}{Density}{249}
\TocLine{K7-9}{§ 9.}{Sets of Real Numbers}{256}
\TocChap{\emph{Eighth Chapter.} \textbf{Point Sets in Special Spaces.}}
\TocLine{K8-1}{§ 1.}{Equivalent Systems of Neighborhoods}{260}
\TocLine{K8-2}{§ 2.}{The First Axiom of Countability}{263}
\TocLine{K8-3}{§ 3.}{The Second Axiom of Countability}{268}
\TocLine{K8-4}{§ 4.}{Point Sets and Ordinal Numbers}{275}
\TocLine{K8-5}{§ 5.}{Sets with the Character of a Space}{284}
\TocLine{K8-6}{§ 6.}{Metric Spaces: Distances and Connectedness}{290}
\TocLine{K8-7}{§ 7.}{Metric Spaces: Borel Sets}{304}
\TocLine{K8-8}{§ 8.}{Metric Spaces: Conditions for Compact Sets}{311}
\TocLine{K8-9}{§ 9.}{Complete Spaces}{318}
\TocLine{K8-10}{§ 10.}{Euclidean Spaces}{328}
\TocLine{K8-11}{§ 11.}{The Euclidean Plane}{335}
\TocChap{\emph{Ninth Chapter.} \textbf{Mappings or Functions.}}
\TocLine{K9-1}{§ 1.}{Continuous Functions}{358}
\TocLine{K9-2}{§ 2.}{Curves. Number of Dimensions}{369}
\TocLine{K9-3}{§ 3.}{Discontinuous Functions}{382}
\TocLine{K9-4}{§ 4.}{Convergent Sequences of Functions}{384}
\TocLine{K9-5}{§ 5.}{Classes of Functions}{390}
\TocLine{K9-6}{§ 6.}{The Points of Convergence of a Sequence of Functions}{396}
\TocChap{\emph{Tenth Chapter.} \textbf{Contents of Point Sets.}}
\TocLine{K10-1}{§ 1.}{The Problem of Determining Content}{399}
\TocLine{K10-2}{§ 2.}{The Peano–Jordan Content}{403}
\TocLine{K10-3}{§ 3.}{The Lebesgue Measure}{408}
\TocLine{K10-4}{§ 4.}{Examples and Applications}{417}
\TocLine{K10-5}{§ 5.}{The Lebesgue Integral}{430}
\TocLine{K10-6}{§ 6.}{Differentiation and Integration}{443}
\TocLast{A}{\emph{Appendix.} \textbf{Additions and Notes}}{449}
\TocLast{R}{\emph{Index}}{474}
\UnitStart{K1}{1}{Chap. I. Sets and Operations on Them: Sum, Intersection, Difference}{1}
\NFolio{1}\ChapNo{First Chapter.}
\ChapTitle{Sets and Operations on Them: Sum, Intersection, Difference.}
\UnitStart{K1-1}{2}{§ 1. The Concept of a Set}{2}
\SecTitle{§ 1. The Concept of a Set.}
A set is a gathering of things into a whole, that is, into a new thing. This, to be sure, will hardly pass for a definition, but only for an intuitive illustration of the concept of a set, pointing to simple examples such as the set of inhabitants of a city or the set of hydrogen atoms in the sun. Both these sets are \emph{finite}; they consist of a finite number of objects, though in the second case the number is enormously large. It is to Georg Cantor's credit that he brought \emph{infinite}, that is, nonfinite sets into consideration as well, and so, stepping past popular prejudices and philosophical decrees, founded a new science, set theory; for a theory of finite sets alone would, after all, be nothing more than arithmetic and combinatorics. The set of natural numbers and the set of points of space are the most immediate examples of infinite sets.

Set theory is the foundation of all mathematics; differential and integral calculus, analysis and geometry in fact work constantly with infinite sets, even if their language perhaps disguises it. As to the foundation of this foundation, that is, a sound grounding of set theory itself, there is not yet complete agreement. The most immediate difficulties and prejudices may indeed be taken as settled: many apparent “paradoxes of the infinite” are paradoxical only so long as we cling to the unwarranted demand that the same laws should hold for finite and infinite sets without distinction. The natural differences between the two domains do not entail a contradiction within the infinite. There is, however, a genuine paradox that has yet to be satisfactorily cleared up and to which the naive concept of a set, \NFolio{2}with its gathering of arbitrarily many elements into a set, ultimately leads. In a typical form, though one that still lacks mathematical precision, this paradox runs as follows: if for every set of things there is one more thing distinct from all of them, then the totality of all things is obviously not itself a set. A system of things of this kind, one that cannot be taken as a set, is formed, as we shall see, by the (finite and infinite) cardinal numbers, or equally by the ordinal numbers. E. Zermelo made the attempt this calls for, to curb the boundless formation of sets by suitable requirements. Since, however, these extremely penetrating investigations cannot yet be counted as finished, and since this approach would probably involve great difficulties in introducing the beginner to set theory, we shall allow the naive concept of a set here, but in practice keep to the restrictions that cut off the path to that paradox.

So we take arbitrary things \(a\), \(b, \ldots\), finitely or infinitely many, and bring them together into a set \(A\); these things are called the \emph{elements} of the set \(A\). We also say that \(a\) belongs to \(A\), that \(a\) lies in \(A\), that \(a\) is contained in \(A\), or that \(A\) has the element \(a\), that \(A\) contains \(a\). \emph{Pure} set theory takes no account at all of the nature of these elements; we recommend, however, that the reader think of them wherever possible as mathematical objects (points, figures, numbers, functions and the like).

Two sets \(A\), \(B\) are considered equal \((A=B)\) if and only if they contain exactly the same elements, that is, if every element of either is also an element of the other. An equation of this kind, \(A=B\), when it identifies two sets defined in formally different ways, may well tell us something quite substantial: if we like, we could dress up any mathematical truth, however deep, as an equation between sets. For example, Fermat's famous last theorem, whether true or not, can in any case be replaced by the assertion: the set of primes \(p\) for which the equation \(x^p+y^p=z^p\) can be solved in natural numbers \(x\), \(y\), \(z\) is identical with the set of even primes (both sets consist of the single number 2).

The set consisting of the elements \(a\), \(b, \ldots\) is denoted by
\[A=\{a,b,\ldots\};\]
the dots indicate that there are further elements. The set \(\{a,b\}\) consists of the two elements \(a\), \(b\). At first we must distinguish carefully the set \(\{a\}\), which consists of the single element \(a\), from this \NFolio{3}element itself, if only because we want and need to allow sets (systems) whose elements are themselves sets. The set \(a=\{1,2\}\) consists of the two elements 1, 2, while the set \(\{a\}\) consists of the single element \(a\). In many cases, though, there is no harm at all in treating the two things as one.

Besides sets that have elements, we also allow a set \(0\), the \emph{empty set}, which has no element; the equation \(A=0\) thus means that the set \(A\) has no element either, that it \emph{vanishes}, is empty.\Fn{We cannot accept the expression “the set \(A\) does not exist.” It exists, but there are no elements of it.} Here too we can make the same remark as in the general case: the equation \(A=0\) can be a significant assertion if, that is, the definition of the set \(A\) does not immediately show that it vanishes. Fermat's theorem asserts: the set of natural numbers \(n>2\) for which the equation \(x^n+y^n=z^n\) is solvable in natural numbers \(x\), \(y\), \(z\) is the empty set.

\UnitStart{K1-2}{2}{§ 2. Subsets, Differences}{0}
\SecTitle{§ 2. Subsets, Differences.}
If all the elements of the set \(A\) are also elements of the set \(B\), we say that \(A\) is contained in \(B\)\Fn{It has been urged that the relation of a set to its subsets and its relation to its elements should be expressed differently: for example, that a set \emph{contains} its subsets and \emph{has} its elements, or that it \emph{comprises} its subsets and \emph{contains} its elements. We consider such a shackling of the language hard to carry out, and superfluous.}, that \(A\) is a \emph{subset} of \(B\), a set \emph{below} \(B\), or that \(B\) contains \(A\), that \(B\) is a set \emph{above} \(A\). We express this by either of the two formulas
\[A\subseteqq B \text{ or } B\supseteqq A;\]
the signs \(\subset\) \(\supset\) are reminiscent of the usual signs \(<\) \(>\) for less than and greater than, but are to be distinguished from them. \emph{We count the set \(B\) itself and the empty set among the subsets of \(B\)}: an important convention that will prove useful in many places.

The subsets of the 4-element set \(\{a,\penalty300 b,\penalty300 c,\penalty300 d\}\) are:
\[\begin{gathered} 0 \\ \{a\}\quad\{b\}\quad\{c\}\quad\{d\} \\ \{a,b\}\quad\{a,c\}\quad\{a,d\}\quad\{b,c\}\quad\{b,d\}\quad\{c,d\} \\ \{a,b,c\}\quad\{a,b,d\}\quad\{a,c,d\}\quad\{b,c,d\} \\ \{a,b,c,d\}.\end{gathered}\]
Their number is \(1+4+6+4+1=16=2^4\).

\NFolio{4}The number of subsets with \(m\) elements of a set with \(n\) elements is the binomial coefficient
\[\binom{n}{m}=\frac{n(n-1)(n-2)\ldots(n+1-m)}{1.2.3.\ldots m}, \quad \left(\binom{n}{0}=1\right),\]
and the number of all subsets of a set with \(n\) elements is
\[\binom{n}{0}+\binom{n}{1}+\binom{n}{2}+\ldots+\binom{n}{n}=(1+1)^n=2^n.\]

If two sets are at the same time subsets of each other, they are identical, that is, from
\[A\subseteqq B, \quad B\subseteqq A\]
it follows that
\[A=B.\]
The identity of two sets will very often be proved in this form.

If \(A\) is a subset of \(B\), but \(B\) is not a subset of \(A\), so that the two sets cannot be equal, we also write
\[A\subset B \text{ or } B\supset A;\]
in this case \(A\) will sometimes be called a \emph{proper} subset of \(B\). Thus \(B\) contains at least one element that is not also an element of \(A\). This notation also lets us express the requirement that a set \(B\) not be zero, and hence have at least one element, namely by
\[0\subset B \text{ or } B\supset 0.\]
If \(A\subseteqq B\), then either \(A\subset B\) or \(A=B\).

If \(A\subset B\), \(B\subset C\), then also \(A\subset C\); the relation expressed by the sign \(\subset\) is said to obey the \emph{transitive} law. The same holds for the sign \(\supset\). If \(A\subseteqq B\subseteqq C\), we sometimes call \(B\) a set \emph{between} \(A\) and \(C\).

If \(A\) is a subset of \(B\), then by
\[B-A\]
we mean the set of those elements of \(B\) that are not elements of \(A\); we call this set the \emph{complement of \(A\) in \(B\)}, and so have defined the \emph{difference} of two sets on the assumption that the subtrahend is a subset of the minuend. This set \(B-A\) is itself a subset of \(B\), which in the extreme cases may be \(0\) or \(B\), namely when \(A\) is identical with \(B\) or \(0\), and its complement is again the original set \(A\):
\[B-(B-A)=A.\]

When differences are taken repeatedly, the subtrahend is always assumed to be a \NFolio{5}subset of the minuend. For example,
\[C-(B-A)\]
means the set of elements of \(C\) that do not belong to \(B-A\), so that we are assuming
\[A\subseteqq B, \quad B-A\subseteqq C.\]

\UnitStart{K1-3}{2}{§ 3. Sum and Intersection}{0}
\SecTitle{§ 3. Sum and Intersection.}
Let \(A\) and \(B\) be two arbitrary sets. By their \emph{sum}
\[S=\gS(A,B)\]
we mean the set of elements that belong to at least one of the two sets; by their \emph{intersection}
\[D=\gD(A,B)\]
we mean the set of elements that belong to both sets at once.\Fn{The sum corresponds to an either-or, the intersection to a both-and. In mathematical logic, taking intersections is usually thought of as a kind of multiplication.}

If, for example (\Go{en-fig-1}{Fig. 1}), \(A\) is the set of points of the rectangle \(abcd\), that is, all points of the plane of the drawing lying in the interior or on the border of this rectangle, and \(B\) is similarly the rectangular area \(pqrs\), then their sum is the \textbf{T}-shaped area bounded by \(agpqhbcda\), and their intersection is the area of the small rectangle \(ghrs\).

\Figs{\HF{1}}
If the sets \(A\), \(B\) have no element in common, so that their intersection is the empty set \((D=0)\), we call the two sets \emph{disjoint}; in this case and only in this case do we also write their sum in the form
\[S=A+B.\]
If \(S=A+B\), then \(A=S-B\), and conversely. If \(A\), \(B\) are finite sets, with \(A\) consisting of \(m\) and \(B\) of \(n\) elements, then \(A+B\) consists of \(m+n\) elements.

In general, \(D\) is a subset of \(A\) and of \(B\), and both these sets are subsets of \(S\) \((D\subseteqq A\subseteqq S, \quad D\subseteqq B\subseteqq S)\). If \(A\) is a subset of \(B\), then \(D=A\), \(S=B\), and conversely either of these two equations implies the other and the inequality \(A\subseteqq B\).

It is evident how to extend the operations of taking sums and intersections to more than two sets, even to infinitely many. Let us first restrict ourselves to the case of a system \NFolio{6}of finitely many sets \(A_1\), \(A_2, \ldots, A_m\) (which need not be pairwise distinct).

The sum
\[S=\gS(A_1,A_2,\ldots,A_m)=\gS_i A_i \quad (i=1,2,\ldots,m)\]
is the set of elements that belong to at least one set \(A_i\); the intersection
\[D=\gD(A_1,A_2,\ldots,A_m)=\gD_i A_i\]
is the set of elements that belong to all the sets \(A_i\) at once. Only in the case where the sets \(A_i\) are \emph{pairwise disjoint}, that is,
\[\gD(A_i,A_k)=0 \text{ for } i\neq k,\]
do we also write the sum in the form
\[S=A_1+A_2+\ldots+A_m=\sum_i A_i\]
(using the Greek summation sign \(\sum\) instead of the German \(\gS\)).\Fn{The index \(i\) under the signs \(\gS\), \(\gD\), \(\sum\) may sometimes be left out as well.}

Each of the two operations \(\gS\), \(\gD\) obeys the \emph{commutative} law, that is, the order of the sets \(A_i\) does not matter. It also obeys the \emph{associative} law, which lets us write a sum of sums as a sum and an intersection of intersections as an intersection, and is expressed by the formula
\[\begin{aligned} &\gS[\gS(A_1,A_2,\ldots,A_m),\gS(B_1,B_2,\ldots,B_n),\gS(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gS(A_1,A_2,\ldots,A_m,B_1,B_2,\ldots,B_n,C_1,C_2,\ldots,C_p,\ldots)\end{aligned}\]
and by a corresponding formula for intersections. The proof of these formulas can be left to the reader. Finally, \emph{each} of the two operations \(\gS\), \(\gD\) obeys the \emph{distributive} law \emph{with respect to the other}, that is, a sum of intersections can be written as an intersection of sums, and conversely. The formulas for this are:
\[\begin{aligned} &\gD[\gS(A_1,A_2,\ldots,A_m),\gS(B_1,B_2,\ldots,B_n),\gS(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gS_{ikl\ldots}[\gD(A_i,B_k,C_l,\ldots)], \end{aligned}\tag{1}\]
\[\begin{aligned} &\gS[\gD(A_1,A_2,\ldots,A_m),\gD(B_1,B_2,\ldots,B_n),\gD(C_1,C_2,\ldots,C_p),\ldots] \\ &=\gD_{ikl\ldots}[\gS(A_i,B_k,C_l,\ldots)], \end{aligned}\tag{2}\]
where in the expressions on the right \(i\) is to run through the numbers \(1\ldots m\), \(k\) through the numbers \(1\ldots n\), \(l\) through the numbers \(1\ldots p\), and so on, so that the number of sets under the sum or intersection sign is the product of the numbers \(m\), \(n\), \(p, \ldots\).

\NFolio{7}We give the proof of the first formula, writing its left side for short as
\[L=\gD({\gS}_A,{\gS}_B,{\gS}_C,\ldots)\]
and denoting its right side by \(R\). An element of \(L\) belongs at once to \({\gS}_A\), to \({\gS}_B\), to \({\gS}_C\), and so on, hence to at least one \(A_i\), one \(B_k\), one \(C_l\), and so on, hence to at least one \(\gD(A_i,\penalty300 B_k,\penalty300 C_l,\penalty300 \ldots)\), and so to \(R\); consequently \(L\subseteqq R\). Conversely, an element of \(R\) belongs to at least one \(\gD(A_i,\penalty300 B_k,\penalty300 C_l,\penalty300 \ldots)\), hence at once to \(A_i\), \(B_k\), \(C_l\), and so on, hence at once to \({\gS}_A\), \({\gS}_B\), \({\gS}_C\), and so on, and so to \(L\); consequently \(R\subseteqq L\) and therefore \(L=R\).

The second formula could be proved by similar reasoning, but it also follows from the principle of duality we shall discuss in \Go{en-K1-4}{§ 4}.

We may give a few special cases of the distributive law. Thus we have
\[\gD[\gS(A_1,A_2,\ldots,A_m),B]=\gS[\gD(A_1,B),\gD(A_2,B),\ldots,\gD(A_m,B)]\]
and
\[\gS[\gD(A_1,A_2,\ldots,A_m),B]=\gD[\gS(A_1,B),\gS(A_2,B),\ldots,\gS(A_m,B)].\]
If the sets \(A_i\) are pairwise disjoint, so are the sets \(\gD(A_i,B)\); in this case, then, the first equation becomes
\[\gD(A_1+A_2+\ldots+A_m,B)=\gD(A_1,B)+\gD(A_2,B)+\ldots+\gD(A_m,B).\]

If \(A_1\subseteqq B_1\), \(A_2\subseteqq B_2, \ldots, A_m\subseteqq B_m\), then
\[\gS_i A_i\subseteqq \gS_i B_i, \quad \gD_i A_i\subseteqq \gD_i B_i.\]

\UnitStart{K1-4}{2}{§ 4. The Principle of Duality}{0}
\SecTitle{§ 4. The Principle of Duality.}
If the sets \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\) are subsets of a set \(M\) and \(\bar{A}_1,\penalty300 \bar{A}_2,\penalty300 \ldots,\penalty300 \bar{A}_m\) are their complements in \(M\), so that
\[M=A_i+\bar{A}_i,\]
then
\[\begin{aligned} M&=\gS(A_1,A_2,\ldots,A_m)+\gD(\bar{A}_1,\bar{A}_2,\ldots,\bar{A}_m) \\ &=\gD(A_1,A_2,\ldots,A_m)+\gS(\bar{A}_1,\bar{A}_2,\ldots,\bar{A}_m); \end{aligned}\]
for the elements of \(M\) belong either to at least one \(A_i\) or to none, that is, either to the sum of the \(A_i\) or to the intersection of the \(\bar{A}_i\), and the same holds if we interchange the \(A_i\) and the \(\bar{A}_i\). We can put these formulas briefly as follows: the complement of a sum is the intersection of the complements, and the complement of an intersection is the sum of the complements. If, then, \(P\) is a set formed from the sets \(A_i\) by repeatedly taking sums and intersections, we get its complement \(\bar{P}\) by replacing the \(A_i\) by their complements \(\bar{A}_i\), the sign \(\gS\) by \(\gD\), and the sign \(\gD\) by \(\gS\). Furthermore, \NFolio{8}\(P=Q\), \(P\subset Q\), \(P\supset Q\) imply \(\bar{P}=\bar{Q}\), \(\bar{P}\supset\bar{Q}\), \(\bar{P}\subset\bar{Q}\), respectively, so every equation between sets remains true if we replace all the sets by their complements and interchange the signs \(\gS\), \(\gD\); every inequality remains true if we also interchange the signs \(\subset\) \(\supset\). This fact, which lets us derive a second relation from every relation between sets\Fn{Or rather infinitely many, since the complements depend on the choice of the set \(M\).}, may be called the \emph{principle of duality}, after the familiar analogy in geometry. A relation that holds identically, that is, for \emph{arbitrary} sets, gives a second such relation even without passing to the complements, simply by interchanging the signs \(\gS\), \(\gD\) and, where appropriate, the two inequality signs. In this way, for example, the second formula of the associative or distributive law follows directly from the first. As an example of an inequality we cite the simple one \(A\subseteqq\gS(A,B)\), from which \(A\supseteqq\gD(A,B)\) follows by duality.

\UnitStart{K1-5}{2}{§ 5. Difference Chains}{0}
\SecTitle{§ 5. Difference Chains.}
We now write the sets formed by repeatedly taking differences, already mentioned in \Go{en-K1-2}{§ 2}, in the following way, leaving out the parentheses:
\[\begin{aligned} A_1-(A_2-A_3)&=A_1-A_2+A_3 \\ A_1-(A_2-A_3+A_4)&=A_1-A_2+A_3-A_4,\end{aligned}\]
and so on. Thus we define a \emph{difference chain} of \(m\) terms by recursion, using the formula
\[A_1-A_2+A_3-\ldots\pm A_m=A_1-(A_2-A_3+\ldots\mp A_m).\]
The assumption remains that at each step the subtrahend is to be contained in the minuend. If we put
\[A_i-A_{i+1}+\ldots\pm A_m=B_i,\]
then the sets \(B_i\) are defined by the system of equations
\[\left\{\begin{aligned} A_1&=B_1+B_2 \\ A_2&=B_2+B_3 \\ &\ldots \\ A_{m-1}&=B_{m-1}+B_m \\ A_m&=B_m\end{aligned}\right.\tag{1}\]
in the order \(B_m,\penalty300 B_{m-1},\penalty300 \ldots,\penalty300 B_2,\penalty300 B_1\), provided the system can be solved, that is, provided \(B_i\subseteqq A_{i-1}\). If \(C\) is another set and we put
\[\gD(A_i,C)=A_i', \quad \gD(B_i,C)=B_i',\]
\NFolio{9}then the special formula of the distributive law given at the end of \Go{en-K1-3}{§ 3} shows that the system of equations (1) also holds for the sets \(A_i'\), \(B_i'\); thus again
\[B_1'=A_1'-A_2'+A_3'-\ldots\pm A_m',\]
or
\[\begin{aligned} &\gD(A_1-A_2+A_3-\ldots\pm A_m,C)= \\ &\quad\gD(A_1,C)-\gD(A_2,C)+\gD(A_3,C)-\ldots\pm\gD(A_m,C), \end{aligned}\]
the distributive law for difference chains.

Certain special difference chains also obey the \emph{associative} law. For if
\[A_1\supseteqq A_2\supseteqq A_3\supseteqq\ldots\supseteqq A_m,\tag{2}\]
then system (1) can certainly be solved, since \(B_i\subseteqq A_i\subseteqq A_{i-1}\). In this case the system
\[\begin{aligned} A_1&=C_1+C_2 \\ A_2&=C_2+C_3 \\ &\ldots \\ A_{i-2}&=C_{i-2}+C_{i-1} \\ A_{i-1}&=C_{i-1}+C_i \\ A_i&=C_i\end{aligned}\]
can also be solved and defines the difference chain of \(i\) terms
\[C_1=A_1-A_2+A_3-\ldots\pm A_i.\]
By comparing it with (1) we find in succession (assuming \(i<m\)):
\[\begin{aligned} C_i&=B_i+B_{i+1}, \\ C_{i-1}+C_i&=B_{i-1}+B_i \text{ or } \\ C_{i-1}+B_i+B_{i+1}&=B_{i-1}+B_i \text{ or } \\ C_{i-1}+B_{i+1}&=B_{i-1}, \\ C_{i-2}+C_{i-1}&=B_{i-2}+B_{i-1} \text{ or } \\ C_{i-2}+C_{i-1}&=B_{i-2}+C_{i-1}+B_{i+1} \text{ or } \\ C_{i-2}&=B_{i-2}+B_{i+1} \text{ and so on}, \end{aligned}\]
so that
\[B_{i+1}=C_i-B_i=B_{i-1}-C_{i-1}=C_{i-2}-B_{i-2}=\ldots.\]
Finally, for even \(i\) we get
\[B_{i+1}=B_1-C_1, \quad B_1=C_1+B_{i+1},\]
and for odd \(i\)
\[B_{i+1}=C_1-B_1, \quad B_1=C_1-B_{i+1},\]
so that in either case
\[\begin{aligned} &A_1-A_2+A_3-\ldots\pm A_m= \\ &\quad=(A_1-A_2+\ldots\pm A_i)\mp(A_{i+1}-A_{i+2}+\ldots\pm A_m). \end{aligned}\]
We may therefore split the terms of the difference chain into two groups if the \(A_i\) satisfy condition (2). By \NFolio{10}applying this repeatedly we find
\[\begin{aligned} A_1-A_2+\ldots\pm A_m&=(A_1-A_2)+(A_3-A_4)+\ldots+(A_{m-1}-A_m) \\ \text{ or }&=(A_1-A_2)+(A_3-A_4)+\ldots+A_m, \end{aligned}\]
according as \(m\) is even or odd; here the associative law for sums is also used.

A simple application of difference chains shows \emph{that taking intersections can be reduced to taking sums and differences}. For if
\[S=\gS(A,B), \quad D=\gD(A,B)\]
and we put
\[A'=A-D, \quad B'=B-D,\]
then \(A'\) is the set of elements that belong to \(A\) and not to \(B\), and similarly for \(B'\). But then we obviously have
\[\begin{aligned} S&=A'+B'+D=A+B'=A'+B, \\ D&=A-A'=A-(S-B),\end{aligned}\]
or
\[D=A-S+B=B-S+A.\]
The same formulas tell us how to find the set \(A\) whose intersection and sum with a known set \(B\) are known, namely
\[A=S-B+D;\]
here the right side is a special difference chain with the associative law.

\UnitStart{K1-6}{2}{§ 6. Symmetric Sets}{0}
\SecTitle{§ 6. Symmetric Sets.}
Let \(X_1\), \(X_2, \ldots, X_m\) be \(m\) arbitrary sets. We already know sets, namely the sum and the intersection of the \(X_i\), that depend on the \(X_i\) in a commutative way, that is, in such a way that they remain unchanged under any change in the order of these sets. Following the example of algebra, we may call such sets \emph{symmetric} functions of \(X_1\), \(X_2, \ldots, X_m\), and just as in algebra, certain of the simplest among them play a special part. We call them \emph{elementary symmetric sets} and define them as follows. Let (for \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\)) \(U_i\) be the set of elements that occur in exactly \(i\) sets of the system \(X_1\), \(X_2, \ldots, X_m\), and let
\[A_i=U_i+U_{i+1}+\ldots+U_m\]
be the set of elements that occur in at least \(i\) sets \(X\); these sets \(A_1\), \(A_2, \ldots, A_m\) are to be called the elementary symmetric sets of the \(X\). Obviously \(A_1\supseteqq A_2\supseteqq\ldots\supseteqq A_m\), and \(A_1\) is the sum, \(A_m\) the intersection of the sets \(X\).

\NFolio{11}The essential property of the elementary symmetric sets is that they can be formed from the \(X\) by taking only \emph{sums and intersections}.\Fn{The \(U_i\), on the other hand, require differences.} For if \(i\), \(k\), \(l, \ldots\) denote \emph{distinct} numbers from the list \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) and we put
\[D_i=X_i, \quad D_{ik}=\gD(X_i,X_k), \quad D_{ikl}=\gD(X_i,X_k,X_l),\ldots,\tag{1}\]
the representation of the elementary symmetric sets as \emph{sums of intersections} follows directly from the definition:
\[\left\{\begin{aligned} A_1&=\gS_i D_i=\gS(D_1,D_2,D_3,\ldots), \\ A_2&=\gS_{ik} D_{ik}=\gS(D_{12},D_{13},D_{23},\ldots), \\ A_3&=\gS_{ikl} D_{ikl}=\gS(D_{123},D_{124},\ldots), \\ &\ldots \\ A_m&=D_{12\ldots m}. \end{aligned}\right.\tag{2}\]

A second representation follows by the principle of duality. Let \(M\) be a set containing all the \(X_i\), let \(\bar{X}_i=M-X_i\) be the complement of \(X_i\) in \(M\), and let \(U_0\) be the set of elements of \(M\) that belong to none of the \(X_i\), so that
\[M=U_0+U_1+\ldots+U_m;\]
for \(U_i\), with \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m\), is also the set of those \emph{elements of \(M\)} that occur in exactly \(i\) sets \(X\).

Then \(U_{m-i}\) is the set of elements of \(M\) that are contained in exactly \(m-i\) sets \(X\), and hence in exactly \(i\) complements \(\bar{X}\), and
\[U_0+U_1+\ldots+U_{m-i}=\bar{A}_{m-i+1} \quad (i=1,2,\ldots,m)\]
is the set of elements contained in at least \(i\) sets \(\bar{X}\); so \(\bar{A}_m\), \(\bar{A}_{m-1}, \ldots, \bar{A}_1\) are, in this order, the elementary symmetric sets of the complements. If we apply representation (2) to them and take the complements, we get the following representation of the \(A_i\) as \emph{intersections of sums}:
\[S_i=X_i, \quad S_{ik}=\gS(X_i,X_k), \quad S_{ikl}=\gS(X_i,X_k,X_l),\ldots\tag{3}\]
\[\left\{\begin{aligned} A_m&=\gD_i S_i=\gD(S_1,S_2,S_3,\ldots), \\ A_{m-1}&=\gD_{ik} S_{ik}=\gD(S_{12},S_{13},S_{23},\ldots), \\ A_{m-2}&=\gD_{ikl} S_{ikl}=\gD(S_{123},S_{124},\ldots), \\ &\ldots \\ A_1&=S_{12\ldots m}.\end{aligned}\right.\tag{4}\]

If \(X_1\), \(X_2, \ldots, X_m\) is a system of sets with elementary symmetric sets \(A_1\), \(A_2, \ldots, A_m\), and \(Y_1\), \(Y_2, \ldots, Y_n\) is a second \NFolio{12}system with elementary symmetric sets \(B_1\), \(B_2, \ldots, B_n\), we can combine the two into a system
\[Z_1,Z_2,\ldots,Z_{m+n}=X_1,X_2,\ldots,X_m,Y_1,Y_2,\ldots,Y_n.\]
The elementary symmetric sets \(C_1\), \(C_2, \ldots, C_{m+n}\) of this system can be expressed in terms of the \(A\), \(B\) by taking sums and intersections (again by analogy with algebra). For this it is convenient to extend the series of elementary symmetric sets forward with zero \((A_{m+1}=A_{m+2}=\ldots=0)\) and backward with
\[A_0=B_0=C_0=M,\]
where \(M\) is any set comprising the sets \(X\), \(Y\). We then have the equation \((i=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\)
\[\left\{\begin{aligned} C_i=\gS[&\gD(A_i,B_0),\gD(A_{i-1},B_1),\gD(A_{i-2},B_2),\ldots, \\ &\gD(A_1,B_{i-1}),\gD(A_0,B_i)], \end{aligned}\right.\tag{5}\]
as a little thought shows. For an element of the set on the right is certainly in some \(\gD(A_{i-k},B_k)\), hence in at least \(i-k\) sets \(X\) and at least \(k\) sets \(Y\), and so in at least \(i\) sets \(Z\); it therefore belongs to \(C_i\). Conversely, an element of \(C_i\) is contained in at least \(i\) sets \(Z\). Suppose it is contained in exactly \(p\) sets \(X\) and \(q\) sets \(Y\); then \(p+q\geqq i\). If \(q\leqq i\), then \(p\geqq i-q\), and the element is contained in \(\gD(A_{i-q},B_q)\); if \(q>i\), then it is contained in \(\gD(A_0,B_i)\), so in either case it belongs to the set on the right in (5).

Conversely, we can express the \(A\) in terms of the \(B\), \(C\), but we have to use differences. For if \(A_{ik}\) is the set of elements contained in at least \(i\) sets \(X\) and in exactly \(k\) sets \(Y\), then
\[A_i=A_{i0}+A_{i1}+A_{i2}+\ldots.\]

On the other hand,
\[A_{ik}=\gD(C_{i+k},B_k-B_{k+1});\]
for the right side is the set of elements contained in at least \(i+k\) sets \(Z\) and in exactly \(k\) sets \(Y\), and these are just the elements of \(A_{ik}\). So we have
\[A_i=\gD(C_i,B_0-B_1)+\gD(C_{i+1},B_1-B_2)+\ldots,\]
or
\[\left\{\begin{aligned} A_i=C_i&-\gD(C_i,B_1)+\gD(C_{i+1},B_1)-\gD(C_{i+1},B_2)+\ldots \\ &+\gD(C_{i+n-1},B_{n-1})-\gD(C_{i+n-1},B_n)+\gD(C_{i+n},B_n), \end{aligned}\right.\tag{6}\]
where we have left out the parentheses because each of the sets \NFolio{13}on the right contains the next as a subset, so that we have a special difference chain with the associative law.\Fn{A special case of (6) is finding a set from its sum and its intersection with a known set (at the end of \Go{en-K1-5}{§ 5}).}

For the moment, let us call two systems of sets \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) and \(U_1\), \(U_2, \ldots, U_p\) with the same elementary symmetric sets \(A_1\), \(A_2, \ldots\) (we must remember our convention for the \(A\) with indices \(>m\), \(p\)) \emph{congruent}, and indicate this by the sign
\[X_1,X_2,\ldots,X_m\equiv U_1,U_2,\ldots,U_p.\tag{\(\alpha\)}\]
Then from \((\alpha)\) and
\[Y_1,Y_2,\ldots,Y_n\equiv V_1,V_2,\ldots,V_q\tag{\(\beta\)}\]
it follows by (5) that
\[X_1,\ldots,X_m,Y_1,\ldots,Y_n\equiv U_1,\ldots,U_p,V_1,\ldots,V_q;\tag{\(\gamma\)}\]
conversely, from \((\beta)\) and \((\gamma)\) we get \((\alpha)\) back by (6).

Thus: congruent systems added to congruent systems give congruent systems; congruent systems removed from congruent systems give congruent systems.

The simplest congruence is
\[X+Y\equiv X,Y\]
when \(X\) and \(Y\) are disjoint; for both the system consisting of the one set \(X+Y\) and the system consisting of the two sets \(X\), \(Y\) have the elementary symmetric sets \(X+Y,\penalty300 0,\penalty300 0,\penalty300 \ldots\) (for two sets the system of elementary symmetric sets consists of the sum, the intersection, and zeros). Applying this simplest congruence repeatedly, we see that the equations
\[Z_1=X_1+Y_1, \quad Z_2=X_2+Y_2,\ldots, \quad Z_n=X_n+Y_n\tag{7}\]
imply the congruence
\[Z_1,Z_2,\ldots,Z_n\equiv X_1,X_2,\ldots,X_n,Y_1,Y_2,\ldots,Y_n.\]
Equations (5), (6) then hold between the elementary symmetric sets \(A\), \(B\), \(C\) of the \(X\), \(Y\), \(Z\). For example, \(A_1\) is expressed in terms of the symmetric sets \(B\), \(C\) of the \(Y\), \(Z\) as follows (bearing in mind that \(B_i\subseteqq C_i\)):
\[\left\{\begin{aligned} &\gS(Z_1-Y_1,Z_2-Y_2,\ldots,Z_n-Y_n)= \\ &\quad=C_1-\gD(C_1,B_1)+\gD(C_2,B_1)-\gD(C_2,B_2)+\ldots \\ &\quad\quad+\gD(C_n,B_{n-1})-\gD(C_n,B_n) \\ &\quad=C_1-B_1+\gD(C_2,B_1)-B_2+\ldots+\gD(C_n,B_{n-1})-B_n. \end{aligned}\right.\tag{8}\]

\NFolio{14}Finally, we make one more application: if
\[\left\{\begin{aligned} &(Z_1-Y_1)+(Z_2-Y_2)+\ldots+(Z_n-Y_n) \\ &\quad=(W_1-V_1)+(W_2-V_2)+\ldots+(W_p-V_p), \end{aligned}\right.\tag{9}\]
then
\[Z_1,\ldots,Z_n,V_1,\ldots,V_p\equiv W_1,\ldots,W_p,Y_1,\ldots,Y_n.\tag{10}\]

For if we put
\[\begin{gathered} Z_i=X_i+Y_i, \quad W_k=U_k+V_k, \\ P=X_1+X_2+\ldots+X_n=U_1+U_2+\ldots+U_p, \end{gathered}\]
then
\[\begin{aligned} Z_1,\ldots,Z_n&\equiv X_1,\ldots,X_n,Y_1,\ldots,Y_n \\ &\equiv P,Y_1,\ldots,Y_n, \end{aligned}\]
and likewise
\[W_1,\ldots,W_p\equiv P,V_1,\ldots,V_p,\]
so that by combining the systems we have
\[Z_1,\ldots,Z_n,P,V_1,\ldots,V_p\equiv W_1,\ldots,W_p,P,Y_1,\ldots,Y_n.\]
From this, by leaving out \(P\) (the inference from \((\beta)\), \((\gamma)\) to \((\alpha)\)), we get formula (10).

These considerations about symmetric sets will play a part in the theory of the \emph{content} of point sets.

\UnitStart{K1-7}{2}{§ 7. Rings and Fields}{0}
\SecTitle{§ 7. Rings and Fields.}
In what follows we shall consider sets whose elements are themselves sets, or, as we shall say for clarity, \emph{systems} of sets. We denote these systems by capital German letters, and the sets that belong to them, as before, by capital Latin letters; we disregard the trivial cases in which the system contains no set or contains only the empty set, and so exclude the systems \(0\) and \(\{0\}\).

\emph{A system of sets is called a ring}\Fn{The terms ring and field are borrowed from the theory of algebraic numbers, on the strength of a rough analogy that should not be pressed too far.} \emph{if the sum and the intersection of any two sets of the system again belong to the system.} The sum and the intersection of finitely many sets of the system then also belong to the system.

We are not yet in a position to give particularly interesting examples: let the most obvious one suffice, the system of all subsets of a given set \(M\). The reader will find others in the theory of point sets, for example the system of all bounded point sets, of all closed sets, of all regions.

\NFolio{15}If \(\mathfrak{M}\) is an arbitrary system of sets, there are certainly rings over \(\mathfrak{M}\) (that is, rings containing \(\mathfrak{M}\) as a subsystem), and among them a smallest one, namely one contained as a subsystem in every other. To see this, extend the operations of taking sums and intersections in the evident way to systems of arbitrarily many sets, and consider the sum \(N\) of all the sets of \(\mathfrak{M}\); the system \(\mathfrak{N}\) of all subsets of \(N\) is then a ring over \(\mathfrak{M}\). Now, as the definition shows, the intersection of arbitrarily many rings is again a ring. So the intersection of all rings between\Fn{We avoid the apparently simpler definition, the intersection of all rings over \(\mathfrak{M}\), because the totality of all those rings cannot be taken as a set (\Go{en-K1-1}{§ 1}).} \(\mathfrak{M}\) and \(\mathfrak{N}\) (that is, all rings \(\supseteqq\mathfrak{M}\) and \(\subseteqq\mathfrak{N}\)) is again a ring over \(\mathfrak{M}\), which we shall denote by \(\mathfrak{R}=\mathfrak{M}_\varrho\). It is contained as a subsystem in every ring \(\mathfrak{R}'\) over \(\mathfrak{M}\); for the intersection \(\gD(\mathfrak{R}',\mathfrak{N})\) is a ring between \(\mathfrak{M}\) and \(\mathfrak{N}\), so that \(\mathfrak{R}\subseteqq\gD(\mathfrak{R}',\mathfrak{N})\subseteqq\mathfrak{R}'\). Thus \(\mathfrak{R}\) is, in the sense explained above, \emph{the smallest ring over the system \(\mathfrak{M}\)}.

We get this smallest ring \(\mathfrak{R}\) by forming all \emph{sums of intersections}
\[\gS(D_1,D_2,\ldots,D_n),\]
where \(D_i\) denotes the intersection of finitely many sets of the system \(\mathfrak{M}\). These sets must obviously belong to every ring over \(\mathfrak{M}\), and hence also to the smallest ring; on the other hand, they already form a ring themselves, since by the associative law the sum, and by the distributive law the intersection, of two such sets is again of this form.

The same ring is also formed by the \emph{intersections of sums}
\[\gD(S_1,S_2,\ldots,S_n),\]
where \(S_i\) is the sum of finitely many sets of \(\mathfrak{M}\).

\emph{A system of sets is called a field if the sum and the difference of two sets of the system again belong to the system.}

Then the intersection of any two sets of the system also belongs to the system; for if we put
\[S=\gS(A,B), \quad D=\gD(A,B),\]
then (\Go{en-K1-5}{§ 5})
\[D=B-(S-A).\]

A field, then, is certainly a ring, but not conversely.

As before, we see that over a given system \(\mathfrak{M}\) of sets there is a smallest field \(\mathfrak{K}=\mathfrak{M}_\varkappa\), which obviously \NFolio{16}contains the smallest ring \(\mathfrak{R}=\mathfrak{M}_\varrho\) and is identical with \(\mathfrak{R}_\varkappa=\mathfrak{M}_{\varrho\varkappa}\), the smallest field over \(\mathfrak{R}\). To form it, then, we assume that the given system is already a ring, and adjoin the empty set if it is not already in it.

Here the considerations about symmetric sets will easily get us to our goal. Let us consider on the one hand the \emph{sums of differences}
\[S=\gS(X_1-Y_1,X_2-Y_2,\ldots,X_m-Y_m)\]
formed from sets of the ring \(\mathfrak{R}\), so that \(X_i\) and \(Y_i\) \((\subseteqq X_i)\) are to belong to the ring \(\mathfrak{R}\), and on the other hand the \emph{special difference chains}
\[K=A_1-A_2+A_3-\ldots\pm A_n,\]
where \(A_1\supseteqq A_2\supseteqq\ldots\supseteqq A_n\) and these sets are to belong to \(\mathfrak{R}\). Then every \(K\) is an \(S\), for by the associative law
\[K=(A_1-A_2)+(A_3-A_4)+\ldots;\]
conversely, every \(S\) is a \(K\), for formula (8) of \Go{en-K1-6}{§ 6} writes \(S\) as such a difference chain, whose terms are elementary symmetric sets of the \(X\), \(Y\) or intersections of such sets, and hence belong to the ring \(\mathfrak{R}\) just as the sets \(X\), \(Y\) themselves do. What matters here is that the elementary symmetric sets require only sums and intersections, not differences (\Go{en-K1-6}{§ 6}).

The sets \(S\) or \(K\) must belong to the smallest field \(\mathfrak{K}\); we now show that they already form a field themselves. The sum of two sets \(S\) is an \(S\); this follows from the associative law. But the difference \(K-K_1\) of two sets \(K\) is also a \(K\). For if we put
\[\begin{aligned} K&=A_1-(A_2-A_3+\ldots\mp A_n)=A_1-K_2, \\ K_2&=A_2-A_3+\ldots\mp A_n, \end{aligned}\]
then
\[K-K_1=(A_1-K_2)-K_1=A_1-(K_1+K_2)=A_1-K_3,\]
since we already know that the sum of two sets \(K\) is a \(K\). Here
\[K_3=B_2-B_3+\ldots\mp B_p,\]
where \(B_2\supseteqq B_3\supseteqq\ldots\supseteqq B_p\) and these sets belong to \(\mathfrak{R}\). Moreover, we may assume \(B_2\subseteqq A_1\), since otherwise we can replace \(K_3\) by
\[K_3=\gD(K_3,A_1)=\gD(B_2,A_1)-\gD(B_3,A_1)+\ldots\mp\gD(B_p,A_1),\]
and so we get \(K-K_1\) again as a special difference chain
\[K-K_1=A_1-B_2+B_3-\ldots\pm B_p.\]
Thus the sets \(S\) or \(K\) form a field, and consequently the smallest field \(\mathfrak{R}_\varkappa\).

\UnitStart{K1-8}{2}{§ 8. Sequences}{0}
\NFolio{17}\SecTitle{§ 8. Sequences.}
A system of things
\[a_1,a_2,a_3,\ldots,a_n,\ldots,\tag{1}\]
in which, then, a thing corresponds to each natural number \(1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 n,\penalty300 \ldots\), is called a \emph{sequence}. The elements \(a_n\) of the sequence need not all be distinct. A sequence, then, is not a set; it does, of course, determine a set, namely the set of distinct elements that occur in it, but in the sequence these elements may occur more than once, perhaps infinitely often, and they also occur in a definite arrangement. A sequence is an \emph{assignment} of elements of a set to the natural numbers, a \emph{function} defined on the set of natural numbers (cf. \Go{en-K2}{Chap. II}).

The number \(n\) is called the index or number of the element \(a_n\).

By permuting a sequence we get other sequences with the same elements occurring with the same frequency. For if
\[m_1,m_2,m_3,\ldots,m_n,\ldots\]
is a sequence of natural numbers in which every natural number occurs exactly once, then
\[a_{m_1},a_{m_2},a_{m_3},\ldots,a_{m_n},\ldots\]
is a \emph{permutation} of sequence (1). If, for example, we let each odd number change places with the even number that follows it, we get the permuted sequence
\[a_2,a_1,a_4,a_3,\ldots,a_{2n},a_{2n-1},a_{2n+2},a_{2n+1},\ldots.\]

If
\[p_1,p_2,\ldots,p_n,\ldots\]
is an increasing sequence of natural numbers \((p_1<p_2<\ldots)\), we call the sequence
\[a_{p_1},a_{p_2},\ldots,a_{p_n},\ldots\]
a \emph{subsequence} of sequence (1). A subsequence of the special form
\[a_p,a_{p+1},a_{p+2},\ldots,\]
in which the indices are all the natural numbers from a certain number \(p\) onward, is called a \emph{remainder} of sequence (1). For example,
\[a_2,a_4,a_6,\ldots,a_{2n},\ldots\]
or
\[a_1,a_4,a_9,\ldots,a_{nn},\ldots\]
is a subsequence, and
\[a_7,a_8,a_9,\ldots,a_{n+6},\ldots\]
a remainder of sequence (1).

If the elements of a subsequence of (1) have a certain property, we say that \emph{infinitely many} \(a_n\) have this property, or that \(a_n\) has this property \emph{infinitely often}. If the elements of a remainder of (1) have a certain property, \NFolio{18}we say that \emph{almost all} \(a_n\) have this property, or that \(a_n\) \emph{eventually} has this property.

For example, in the sequence
\[1,1,2,\frac{1}{2},3,\frac{1}{3},\ldots,n,\frac{1}{n},\ldots\]
we have \(a_n<\frac{1}{100}\) infinitely often, whereas in the sequence
\[1,\frac{1}{2},\frac{1}{3},\ldots,\frac{1}{n},\ldots\]
we have \(a_n<\frac{1}{100}\) eventually.

We can combine a sequence \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n,\penalty300 \ldots\) and a second sequence \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n,\penalty300 \ldots\) into a single combined sequence, for example like this:
\[a_1,b_1,a_2,b_2,\ldots,a_n,b_n,\ldots.\]

Obviously the same holds if a finite system takes the place of one of the sequences. Three, four, or any finite number of sequences can likewise be combined into a single sequence. We can even combine a \emph{sequence} of \emph{sequences} into a single sequence. Imagine these sequences first written one beneath another:
\[\begin{gathered} a_1,a_2,a_3,a_4,\ldots \\ b_1,b_2,b_3,b_4,\ldots \\ c_1,c_2,c_3,c_4,\ldots \\ d_1,d_2,d_3,d_4,\ldots \\ \ldots,\end{gathered}\]
and read this array \emph{diagonally} from the top edge to the left edge:
\[a_1; \quad a_2,b_1; \quad a_3,b_2,c_1; \quad a_4,b_3,c_2,d_1;\ldots\]
(the diagonals are separated here by semicolons). This gives a combined sequence in which each element of the individual sequences occurs exactly once. A sequence of sequences of this kind, or double sequence, is often written with double indices:
\[\begin{gathered} a_{11},a_{12},a_{13},a_{14},\ldots \\ a_{21},a_{22},a_{23},a_{24},\ldots \\ a_{31},a_{32},a_{33},a_{34},\ldots \\ a_{41},a_{42},a_{43},a_{44},\ldots \\ \ldots,\end{gathered}\]
and its diagonal arrangement into a single sequence
\[a_{11}; \quad a_{12},a_{21}; \quad a_{13},a_{22},a_{31}; \quad a_{14},a_{23},a_{32},a_{41};\ldots\]
then consists in ordering the \(a_{mn}\) first by the sum of the indices \(m+n\) and then by the first index \(m\); that is, \(a_{mn}\) comes before \(a_{pq}\) if \(m+n<p+q\) or if \(m+n=p+q\), \(m<p\). It is clear that a sequence of double sequences \NFolio{19}or a triple sequence, whose elements are numbered with three indices, and likewise a sequence of higher multiplicity, can be arranged into a single sequence in the same way.

\UnitStart{K1-9}{2}{§ 9. Sequences of Sets}{0}
\SecTitle{§ 9. Sequences of Sets.}
When the elements of a sequence
\[X_1,X_2,\ldots,X_i,\ldots\tag{1}\]
are sets, we can extend to such a sequence of sets the operations we have developed for a finite system of sets. The sum
\[\gS_i X_i=\gS(X_1,X_2,\ldots) \quad (i=1,2,\ldots)\]
is the set of elements that occur in at least one \(X_i\), the intersection
\[\gD_i X_i=\gD(X_1,X_2,\ldots)\]
the set of elements that occur in all the \(X_i\) at once. If the \(X_i\) are pairwise disjoint, we also write the sum in the form
\[\sum_i X_i=X_1+X_2+\ldots.\]

The associative law says that
\[\begin{gathered} \gS[\gS_i X_i,\gS_i Y_i,\ldots]=\gS_i U_i, \\ \gD[\gD_i X_i,\gD_i Y_i,\ldots]=\gD_i U_i \end{gathered}\]
if \(U_1\), \(U_2, \ldots\) is a combined sequence formed from the sequences \(X_1\), \(X_2, \ldots\); \(Y_1\), \(Y_2, \ldots\); \(\ldots\) as in \Go{en-K1-8}{§ 8}; these sequences may themselves form a finite system or a sequence, and finite systems may be admitted in their place as well. If we have only a finite number of finite systems, then the combined system \(U_1\), \(U_2, \ldots\) is also only finite, and we are back in the earlier case (\Go{en-K1-3}{§ 3}). For the distributive law we content ourselves with giving a special case:
\[\begin{aligned} \gD[\gS_i X_i,\gS_k Y_k]&=\gS_{ik}\gD(X_i,Y_k) \\ &=\gS[\gD(X_1,Y_1),\gD(X_1,Y_2),\gD(X_2,Y_1),\ldots],\end{aligned}\]
together with the corresponding formula that comes from interchanging \(\gS\) and \(\gD\). The intersection of two sums of sequences can thus be written as another such sum, since the double sequence of intersections \(\gD(X_i,Y_k)\) can be arranged into a single sequence. The same holds for the intersection of three or any finite number of such sums; not, however, if \NFolio{20}we have a sequence of these sums. In that case the distributive law would take the form
\[\gD[\gS_i X_i,\gS_k Y_k,\gS_l Z_l,\ldots]=\gS_{ikl\ldots}\gD(X_i,Y_k,Z_l,\ldots),\]
but on the right the sum must extend over all \emph{sequences} of natural numbers \(i\), \(k\), \(l, \ldots\); the set of these sequences, however, cannot be arranged into a single sequence (\Go{en-K3-5}{Chap. III, § 5}). The second formula of the distributive law comes from the first by duality in this case too (interchanging \(\gS\) and \(\gD\)).

Sum and intersection also obey the commutative law, that is, they remain unchanged under permutation of the sequence, or are \emph{symmetric} functions of the sets \(X_i\). Alongside them we might again consider other sets of this kind, in particular the \emph{elementary symmetric sets} of the sequence. Let us make use of a set \(M\) containing all the sets \(X_i\); let \(\bar{X}_i\) be the complement of \(X_i\) in \(M\). For \(p=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\), let \(U_p\) be the set of elements of \(M\) that occur in exactly \(p\) sets \(X\) (and hence in infinitely many complements \(\bar{X}\)); let \(V_p\) be the set of elements of \(M\) that occur in exactly \(p\) complements \(\bar{X}\) (and hence in infinitely many sets \(X\)), and \(W\) the set of elements that occur in infinitely many sets \(X\) and in infinitely many complements \(\bar{X}\). Then
\[M=U_0+U_1+U_2+\ldots+W+V_0+V_1+V_2+\ldots.\]
Further,
\[A_p=U_p+U_{p+1}+\ldots+W+V_0+V_1+V_2+\ldots\]
is the set of elements of \(M\) that occur in at least \(p\) sets \(X\);
\[A_\infty=W+V_0+V_1+V_2+\ldots\]
is the set of those that occur in infinitely many \(X\);
\[B_\infty=V_0+V_1+V_2+\ldots\]
is the set of those that occur in almost all \(X\) (\Go{en-K1-8}{§ 8}), and finally
\[B_p=V_0+V_1+\ldots+V_{p-1} \quad (B_0=0)\]
is the set of those that occur in almost all \(X\) with at most \(p-1\) exceptions. Let us call the sets \(A_1\), \(A_2, \ldots, A_\infty\), \(B_1\), \(B_2, \ldots, B_\infty\), which incidentally do not depend on the choice of the set \(M\) (whereas \(A_0=M\)), the elementary symmetric sets of the \(X\), and think of them as written in the order
\[A_1,A_2,\ldots,A_\infty,B_\infty,\ldots,B_2,B_1,\]
in which each contains all the following ones as subsets; \(A_1\) is the sum, \(B_1\) the intersection of all the \(X\). We see at once that
\[\bar{B}_1,\bar{B}_2,\ldots,\bar{B}_\infty,\bar{A}_\infty,\ldots,\bar{A}_2,\bar{A}_1\]
are the elementary symmetric sets of the complements \(\bar{X}\).

\NFolio{21}Here too, we can express the elementary symmetric sets in terms of the \(X\) by taking sums and intersections alone. If once more, for \emph{distinct} natural numbers \(i\), \(k\), \(l, \ldots\), we put
\[\begin{gathered} D_i=X_i, \quad D_{ik}=\gD(X_i,X_k), \quad D_{ikl}=\gD(X_i,X_k,X_l),\ldots \\ S_i=X_i, \quad S_{ik}=\gS(X_i,X_k), \quad S_{ikl}=\gS(X_i,X_k,X_l),\ldots,\end{gathered}\]
the definition gives directly, as in \Go{en-K1-6}{§ 6}, (2),
\[\begin{aligned} A_1&=\gS_i D_i=\gS(D_1,D_2,D_3,\ldots) \\ A_2&=\gS_{ik} D_{ik}=\gS(D_{12},D_{13},D_{23},\ldots) \\ A_3&=\gS_{ikl} D_{ikl}=\gS(D_{123},D_{124},\ldots) \\ &\ldots.\end{aligned}\]
If we apply this representation to the \(\bar{B}_p\) as elementary symmetric sets of the \(\bar{X}_i\) and take the complements, we get
\[\begin{aligned} B_1&=\gD_i S_i=\gD(S_1,S_2,S_3,\ldots) \\ B_2&=\gD_{ik} S_{ik}=\gD(S_{12},S_{13},S_{23},\ldots) \\ B_3&=\gD_{ikl} S_{ikl}=\gD(S_{123},S_{124},\ldots) \\ &\ldots.\end{aligned}\]

There remain the two sets \(A_\infty\), \(B_\infty\) to be expressed, and these are the most important ones. \(A_\infty\) was the set of elements that belong to \emph{infinitely many} \(X\), \(B_\infty\) the set of those that belong to \emph{almost all} \(X\) (all with at most finitely many exceptions). Following the example of analysis (cf. \Go{en-K1-11}{§ 11} on this), it seems not inappropriate to call \(A_\infty\) the \emph{upper limit} (limes superior), \(B_\infty\) the \emph{lower limit} (limes inferior), and, if they are equal, both the \emph{limit} of the sequence of sets.\Fn{These notions of limit rest only on whether elements belong to sets; later we shall meet others that rest on the positions of the elements relative to one another.} We write
\[\begin{aligned} A_\infty&=\Limsup_i X_i, \\ B_\infty&=\Liminf_i X_i\end{aligned}\]
and, if the two sets are equal (in general \(A_\infty\supseteqq B_\infty\)),
\[A_\infty=B_\infty=\Lim_i X_i;\]
in the latter case the sequence of sets is called \emph{convergent}.\Fn{The index \(i\) under the limit sign may sometimes be left out.}

\NFolio{22}First, by definition, we could express \(A_\infty\) as the sum of all intersections of infinitely many \(X_i\), and \(B_\infty\), dually, as the intersection of all sums of infinitely many \(X_i\); we shall do without these formulas, since both involve a system of sets that does not form a sequence. On the other hand, \(B_\infty\) is by definition the sum of all intersections of almost all \(X_i\), and \(A_\infty\), dually, the intersection of all sums of almost all \(X_i\); we prefer these formulas, and we can simplify them further by considering only \emph{remainder sequences} of (1). For if we put
\[\begin{aligned} \Sigma_i&=\gS(X_i,X_{i+1},X_{i+2},\ldots), \\ \Delta_i&=\gD(X_i,X_{i+1},X_{i+2},\ldots), \end{aligned}\]
then
\[\begin{aligned} A_\infty&=\gD_i \Sigma_i=\gD(\Sigma_1,\Sigma_2,\Sigma_3,\ldots), \\ B_\infty&=\gS_i \Delta_i=\gS(\Delta_1,\Delta_2,\Delta_3,\ldots). \end{aligned}\]
Indeed, an element that belongs to almost all \(X_i\) belongs, for some \(i\), to \(\Delta_i\), hence to \(\gS_i \Delta_i\); and an element of \(\gS_i \Delta_i\) belongs to some \(\Delta_i\), hence to almost all \(X_i\). This proves the formula for \(B_\infty\), from which the other follows dually.

As the definition shows, the two sets \(\Limsup X_i\), \(\Liminf X_i\) remain unchanged when the \(X_i\) are permuted, and also when finitely many sets are added, left out, or replaced by others.

If, further, \(Y_1\), \(Y_2, \ldots\) is a subsequence of \(X_1\), \(X_2, \ldots\), then
\[\Limsup X_i\supseteqq\Limsup Y_i\supseteqq\Liminf Y_i\supseteqq\Liminf X_i.\]
For an element that belongs to infinitely many \(Y_i\) also belongs to infinitely many \(X_i\), and an element that belongs to almost all \(X_i\) also belongs to almost all \(Y_i\). If in particular \(\Lim X_i\) exists, so that the two outer sets in the last formula agree, the inner ones do too, and so \(\Lim Y_i\) also exists, in fact \(=\Lim X_i\). Every subsequence of a convergent sequence of sets is again convergent and has the same limit.

We give some examples of convergent sequences. If the \(X_i\) form an ascending sequence, that is,
\[X_1\subseteqq X_2\subseteqq\ldots,\]
then
\[\Delta_i=X_i, \quad \Sigma_i\subseteqq\Sigma_{i+1};\]
on the other hand, in general \(\Sigma_i\supseteqq\Sigma_{i+1}\), so \(\Sigma_i=\Sigma_{i+1}=\Sigma_1\). Thus
\[\begin{gathered} A_\infty=\Sigma_1=\gS(X_1,X_2,\ldots)=B_\infty, \\ \Lim X_i=\gS(X_1,X_2,\ldots). \end{gathered}\]
\NFolio{23}If the \(X_i\) form a descending sequence \((X_1\supseteqq X_2\supseteqq\ldots)\), we similarly find
\[\Lim X_i=\gD(X_1,X_2,\ldots).\]
If the \(X_i\) are pairwise disjoint, then \(\Lim X_i=0\).

\UnitStart{K1-10}{2}{§ 10. σ-Systems and δ-Systems}{0}
\SecTitle{§ 10. \(\sigma\)-Systems and \(\delta\)-Systems.}
In \Go{en-K1-7}{§ 7} we called a system of sets a ring if the sum and the intersection of two (and hence also of finitely many) sets of the system again belong to the system. We now make the same demand for a \emph{sequence} of sets of the system; here, though, it is convenient to split it into two separate demands, one for the sum and one for the intersection.

\emph{A system of sets is called a \(\sigma\)-system if the sum of every sequence of sets of the system again belongs to the system; a \(\delta\)-system if the intersection of every sequence of sets of the system again belongs to the system.}

In a \(\sigma\)-system the sum of two or finitely many sets of the system belongs to the system as well, since after all we can write
\[\gS(A,B)=\gS(A,B,A,B,A,B,\ldots);\]
likewise for the intersection in a \(\delta\)-system.

A ring or field that is also a \(\sigma\)-system is called a \(\sigma\)-ring or \(\sigma\)-field, and similarly in the other case.

As in \Go{en-K1-7}{§ 7}, we see that for a given system of sets \(\mathfrak{M}\) there is a smallest \(\sigma\)-system and a smallest \(\delta\)-system containing \(\mathfrak{M}\); we call them \(\mathfrak{M}_\sigma\) and \(\mathfrak{M}_\delta\), respectively.

The system \(\mathfrak{M}_\sigma\) consists of the sets
\[M_\sigma=\gS_i M_i=\gS(M_1,M_2,\ldots),\]
where the \(M_i\) are sets of the system \(\mathfrak{M}\). Indeed, these sets must belong to every \(\sigma\)-system over \(\mathfrak{M}\); on the other hand, they already form a \(\sigma\)-system themselves, since by the associative law the sum of a sequence of sets \(M_\sigma\) is the sum of a double sequence of sets \(M\), and so is again an \(M_\sigma\).

The system \(\mathfrak{M}_\delta\) likewise consists of the intersections
\[M_\delta=\gD_i M_i=\gD(M_1,M_2,\ldots)\]
of sequences of sets of the system \(\mathfrak{M}\).

\emph{If \(\mathfrak{R}\) is a ring, then \(\mathfrak{R}_\sigma\) is also a ring} (and hence a \(\sigma\)-ring). Since we already know that the sum of two sets from \(\mathfrak{R}_\sigma\) again belongs to \(\mathfrak{R}_\sigma\), we need only show that the same holds for the intersection. If
\[A=\gS_i A_i, \quad B=\gS_k B_k\]
\NFolio{24}are two sets from \(\mathfrak{R}_\sigma\), then by the distributive law
\[\gD(A,B)=\gS_{ik}\gD(A_i,B_k)\]
is again a set in \(\mathfrak{R}_\sigma\), since the intersections \(\gD(A_i,B_k)\) belong to the ring \(\mathfrak{R}\) and form a double sequence.

More simply than in the general case, the sets of \(\mathfrak{R}_\sigma\) can be written as sums of \emph{ascending} sequences of sets from \(\mathfrak{R}\). For instead of \(\gS_i A_i\) we can write \(\gS_i B_i\), where
\[B_i=\gS(A_1,A_2,\ldots,A_i)\]
again belongs to the ring \(\mathfrak{R}\) and \(B_1\subseteqq B_2\subseteqq B_3\subseteqq\ldots\).

Likewise \(\mathfrak{R}_\delta\) is a \(\delta\)-ring, and its sets are the intersections of descending sequences of sets from \(\mathfrak{R}\).

On the other hand, if \(\mathfrak{K}\) is a field, neither \(\mathfrak{K}_\sigma\) nor \(\mathfrak{K}_\delta\) need be a field; we shall meet examples of this in the theory of point sets.

\emph{A \(\sigma\)-field is also a \(\delta\)-field, but not conversely.}

Indeed, let \(\mathfrak{K}\) be a \(\sigma\)-field; we have to show that the intersection of every sequence of sets \(B_i\) of the system \(\mathfrak{K}\) again belongs to \(\mathfrak{K}\). We may assume this sequence to be descending \((B_1\supseteqq B_2\supseteqq\ldots)\). Now let \(M\) be a set in \(\mathfrak{K}\) above all the \(B_i\) (for example, \(B_1\) itself). If we put
\[M=A_i+B_i,\]
then (\Go{en-K1-4}{§ 4})
\[\begin{gathered} M=A+B, \\ A=\gS(A_1,A_2,\ldots), \quad B=\gD(B_1,B_2,\ldots). \end{gathered}\]
Because our system is a field, along with the \(B_i\) it also contains the \(A_i\); because it has the \(\sigma\)-property, it contains \(A\) as well; and because it is a field it contains \(B\) in turn.

The example of all bounded sets of space shows that a \(\delta\)-field need not be a \(\sigma\)-field. The proof just given may fail in the reverse direction: for every descending sequence of sets of a system there must be a set \(M\) of the system containing them all, but there need not be one for every ascending sequence.\Fn{The field property is not invariant under the principle of duality, since the concept of difference that enters into its definition gives preference to the sum over the intersection. The complements of the sets of a field do not in general form a field.} But if, above every ascending sequence of sets, a \(\delta\)-field contains a set comprising them all, as it does, for example, if it contains a largest set, then it is also a \(\sigma\)-field.

\NFolio{25}In this section we defined \(\sigma\)-systems and \(\delta\)-systems, and in \Go{en-K1-7}{§ 7} rings (\(\varrho\)-systems) and fields (\(\varkappa\)-systems); a system can have several of these properties at once. If, for example, a system is both a \(\sigma\)-system and a \(\delta\)-system, let us call it a \((\sigma\delta)\)-system or a \((\delta\sigma)\)-system. A \((\varrho\sigma)\)-system is a \(\sigma\)-ring, a \((\varkappa\sigma)\)-system a \(\sigma\)-field. A simple explicit representation of the sets of such systems, like those we gave for rings, fields, \(\sigma\)-systems and \(\delta\)-systems, does not seem to be available when two of the properties \(\varkappa\), \(\sigma\), \(\delta\) come together. Consider, for example, the smallest \((\sigma\delta)\)-system over a given system \(\mathfrak{M}\). In this system, which we shall call \(\mathfrak{M}_{(\sigma\delta)}=\mathfrak{M}_{(\delta\sigma)}\), we have to include the following sets: the sets \(M_\sigma\), sums of sequences of sets \(M\) (of the system \(\mathfrak{M}\)); the sets \(M_{\sigma\delta}\), intersections of sequences of sets \(M_\sigma\); the sets \(M_{\sigma\delta\sigma}\), sums of sequences of sets \(M_{\sigma\delta}\), and so on. These sets form in turn the smallest \(\sigma\)-system \(\mathfrak{M}_\sigma\) over \(\mathfrak{M}\), the smallest \(\delta\)-system \(\mathfrak{M}_{\sigma\delta}\) over \(\mathfrak{M}_\sigma\), the smallest \(\sigma\)-system \(\mathfrak{M}_{\sigma\delta\sigma}\) over \(\mathfrak{M}_{\sigma\delta}\), and so on. But the process does not end there: the entire system
\[\mathfrak{N}=\gS(\mathfrak{M},\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta},\mathfrak{M}_{\sigma\delta\sigma},\ldots)\]
is contained in the system we seek, and so, beyond it, are \(\mathfrak{N}_\sigma\), \(\mathfrak{N}_{\sigma\delta}\), \(\mathfrak{N}_{\sigma\delta\sigma}, \ldots\), the sum \(\mathfrak{P}\) of all these systems, then \(\mathfrak{P}_\sigma\), \(\mathfrak{P}_{\sigma\delta}\), \(\mathfrak{P}_{\sigma\delta\sigma}, \ldots\), their sum \(\mathfrak{Q}\), finally the sum
\[\gS(\mathfrak{M},\mathfrak{N},\mathfrak{P},\mathfrak{Q},\ldots),\]
then again the smallest \(\sigma\)-system over it, and so on. Thus, by a rule of formation that we shall later come to know as that of \emph{well-ordered sets}, we get a set of systems that in general do not form a sequence, and only their total sum would give us the system \(\mathfrak{M}_{(\sigma\delta)}\) we have in mind.

As we see from \Go{en-K1-9}{§ 9}, the \emph{upper limit} of a sequence of sets \(M\) is a set \(M_{\sigma\delta}\), and the \emph{lower} limit a set \(M_{\delta\sigma}\).

\UnitStart{K1-11}{2}{§ 11. Sequences of Real Numbers and Functions}{0}
\SecTitle{§ 11. Sequences of Real Numbers and Functions.}
Every real number \(x\) determines the two sets:\Fn{In what follows the German letters denote sets, not systems of sets.}
\[\begin{aligned} X&=\text{ set of real numbers }<x, \\ \mathfrak{X}&=\text{ set of real numbers }\leqq x. \end{aligned}\]
If the set \(W\) of real numbers is decomposed into two (nonvanishing) subsets \((W=U+V)\) in such a way that every number of \(U\) is less than every number of \(V\), then, as we know, there is a number \(x\) that is either the greatest number of the set \(U\) or the least of the set \(V\); so \(U\) is \NFolio{26}either an \(\mathfrak{X}\) or an \(X\). This property, a consequence of introducing the irrational numbers, is called the \emph{continuity} (in Dedekind's sense) of the set \(W\); we shall come back to it in the theory of ordered sets.

The sum of arbitrarily many \(U\) is a \(U\) or the whole set of numbers \(W\), and the intersection of arbitrarily many \(U\) is a \(U\) or zero. The sum of arbitrarily many \(X\) is an \(X\) or \(W\), and the intersection of finitely many \(X\) is an \(X\); the intersection of arbitrarily many \(\mathfrak{X}\) is an \(\mathfrak{X}\) or zero, and the sum of finitely many \(\mathfrak{X}\) is an \(\mathfrak{X}\).

Of the numbers \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) let \(y=\min x_i\) be the least and \(z=\max x_i\) the greatest. Then obviously the corresponding sets satisfy
\[\begin{gathered} Y=\gD X_i, \quad \mathfrak{Y}=\gD\mathfrak{X}_i, \\ Z=\gS X_i, \quad \mathfrak{Z}=\gS\mathfrak{X}_i. \end{gathered}\]
Now consider a \emph{sequence of numbers} \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_i,\penalty300 \ldots\). If it is \emph{bounded below}, that is, if there are numbers \(u\) that do not exceed any \(x_i\) (\(u\leqq x_i\) for every \(i\)), then \(\gD\mathfrak{X}_i\) does not vanish and there is a number \(y_1\), the greatest of these numbers \(u\), for which
\[\mathfrak{Y}_1=\gD\mathfrak{X}_i.\]
This number \(y_1\), which stands in the same relation to a sequence of numbers as the minimum does to finitely many numbers, is called the \emph{greatest lower bound}\Fn{This is M. Pasch's terminology; cf. also \Go{en-K7-9}{Chap. VII, § 9}.} of the sequence of numbers \(x_1,x_2,\ldots\). Furthermore,
\[Y_1\subseteqq\gD X_i\subseteqq\gD\mathfrak{X}_i=\mathfrak{Y}_1;\]
the intersection of the sets \(X_i\) can be either \(Y_1\) or \(\mathfrak{Y}_1\).

Similarly, for a sequence of numbers bounded above, the least upper bound \(z_1\) is defined by
\[Z_1=\gS X_i\subseteqq\gS\mathfrak{X}_i\subseteqq\mathfrak{Z}_1.\]

For a sequence of numbers bounded below, let \(y_i\) be the greatest lower bound of the remainder sequence \(x_i,\penalty300 x_{i+1},\penalty300 x_{i+2},\penalty300 \ldots\). If the \(y_i\) form a sequence bounded above, let \(y\) be their least upper bound; \(y\) is called the \emph{lower limit} of the sequence of numbers \(x_1,x_2,\ldots\), and we write
\[y=\liminf x_i.\]
By the formulas for the bounds we have
\[\begin{aligned} &Y_i\subseteqq\gD(X_i,X_{i+1},\ldots)\subseteqq\gD(\mathfrak{X}_i,\mathfrak{X}_{i+1},\ldots)=\mathfrak{Y}_i, \\ &Y=\gS Y_i\subseteqq\gS\mathfrak{Y}_i\subseteqq\mathfrak{Y}, \end{aligned}\]
hence
\[Y\subseteqq\gS_i\gD(X_i,X_{i+1},\ldots)\subseteqq\gS_i\gD(\mathfrak{X}_i,\mathfrak{X}_{i+1},\ldots)\subseteqq\mathfrak{Y},\]
or
\[Y\subseteqq\Liminf X_i\subseteqq\Liminf\mathfrak{X}_i\subseteqq\mathfrak{Y}.\]
\NFolio{27}The lower limit of the sequence of sets \(X_i\) or \(\mathfrak{X}_i\) thus determines the number \(y=\liminf x_i\) in this sense: it is identical with one of the two sets \(Y\) or \(\mathfrak{Y}\).

In the same way we have, for
\[\begin{gathered} z=\limsup x_i: \\ Z\subseteqq\Limsup X_i\subseteqq\Limsup\mathfrak{X}_i\subseteqq\mathfrak{Z}. \end{gathered}\]
This connection also justifies the names we have given the sets in question.

If the sequence of numbers is \emph{bounded} (below and above), both numbers \(y\), \(z\) exist. If they are equal, the sequence of numbers is convergent, \(y=z=\lim x_i\); the sequence of sets \(X_i\) or \(\mathfrak{X}_i\) need not then be convergent, it is true, but its upper and lower limits can differ at most by the one element \(y\). Conversely, it follows from the existence of \(\Lim X_i\) or \(\Lim\mathfrak{X}_i\) that the sequence of numbers converges.

Let us now consider a \emph{real function} defined on an arbitrary set \(T\), that is, let a real number \(x=x(t)\) be assigned to every element \(t\) of \(T\) (cf. \Go{en-K2}{Chap. II}). Such a function determines\Fn{Of course, for each \(t\) it also determines the sets of real numbers \(<x(t)\) and \(\leqq x(t)\); but looking at those would add nothing whatever to what went before. So instead of collecting, for a fixed \(t\), all \(u\) that satisfy the condition \(u<x(t)\) or \(u\leqq x(t)\), we fix \(u\) and collect all \(t\).}, for each real number \(u\), the two sets:
\[\begin{aligned} X(u)&=\text{ set of those elements }t,\text{ for which }x(t)>u, \\ \mathfrak{X}(u)&=\text{ set of those elements }t,\text{ for which }x(t)\geqq u. \end{aligned}\]
To illustrate, we might take \(T\) to be the set of real numbers and represent the function \(x=x(t)\) in the usual way as a point set (“curve”) in the plane, using rectangular coordinates (\(t\) as abscissa, \(x\) as ordinate). To each real number \(u\) there corresponds a straight line \(x=u\) parallel to the axis of abscissas; the points of the curve lying above this line, projected onto the axis of abscissas, give the set \(X(u)\) or \(\mathfrak{X}(u)\), according as we exclude or include the points where the curve meets the line.

\Figs{\HF{2}}
The system of sets \(X(u)\) and \(\mathfrak{X}(u)\), for every \(u\), in turn determines the function, since \(\mathfrak{X}(u)-X(u)\) is the set of those \(t\) for which \(x(t)=u\). Incidentally, the \(X\) can be expressed in terms of the \(\mathfrak{X}\) \NFolio{28}and vice versa, so knowing just one of the two systems of sets determines the function.\Fn{The \(X(u)\) or \(\mathfrak{X}(u)\) cannot be chosen quite arbitrarily; we invite the reader to state the necessary and sufficient conditions.} For if \(k\) runs through all the natural numbers, then
\[\begin{aligned} X(u)&=\gS_k X\left(u+\frac{1}{k}\right)=\gS_k\mathfrak{X}\left(u+\frac{1}{k}\right), \\ \mathfrak{X}(u)&=\gD_k X\left(u-\frac{1}{k}\right)=\gD_k\mathfrak{X}\left(u-\frac{1}{k}\right). \end{aligned}\]
Thus every \(\mathfrak{X}\) is the intersection of a sequence of sets \(X\), or an \(X_\delta\), and every \(X\) is the sum of a sequence of sets \(\mathfrak{X}\), or an \(\mathfrak{X}_\sigma\). The sum of arbitrarily many \(X\) (with the function \(x(t)\) held fixed) is an \(X\) or the whole set \(T\), and the intersection of finitely many \(X\) is an \(X\); the intersection of arbitrarily many \(\mathfrak{X}\) is an \(\mathfrak{X}\) or zero, and the sum of finitely many \(\mathfrak{X}\) is an \(\mathfrak{X}\).

Let us now consider several real functions \(x_i(t)\) defined on the same set \(T\) --- indeed, let us go straight to a sequence of such functions, assuming that the numbers \(x_i(t)\) form a bounded sequence of numbers for each \(t\). Let \(y_1(t)\) be the greatest lower bound and \(z_1(t)\) the least upper bound of this sequence of numbers, and further let
\[y(t)=\liminf x_i(t), \quad z(t)=\limsup x_i(t).\]
Let the sets corresponding to these functions be \(Y_1(u)\), \(\mathfrak{Y}_1(u)\), and so on. Again we have
\[\begin{gathered} Y_1(u)\subseteqq\gD X_i(u)\subseteqq\gD\mathfrak{X}_i(u)=\mathfrak{Y}_1(u), \\ Z_1(u)=\gS X_i(u)\subseteqq\gS\mathfrak{X}_i(u)\subseteqq\mathfrak{Z}_1(u). \end{gathered}\]
For if \(y_1(t)>u\), then for every \(i\) we have \(x_i(t)>u\) (but not conversely); if, however, \(y_1(t)\geqq u\), then for every \(i\) we have \(x_i(t)\geqq u\), and conversely. Further, if \(z_1(t)>u\), then for at least one \(i\) we have \(x_i(t)>u\), and conversely; if, on the other hand, for at least one \(i\) we have \(x_i(t)\geqq u\), then we also have \(z_1(t)\geqq u\) (but not conversely).

These relations give us, just as before, the following:
\[\begin{gathered} Y(u)\subseteqq\Liminf X_i(u)\subseteqq\Liminf\mathfrak{X}_i(u)\subseteqq\mathfrak{Y}(u), \\ Z(u)\subseteqq\Limsup X_i(u)\subseteqq\Limsup\mathfrak{X}_i(u)\subseteqq\mathfrak{Z}(u). \end{gathered}\]
This does not yet, it is true, determine the sets \(Y(u)\) and so on. But if we again let \(k\) run through all the natural numbers, we have
\[\begin{aligned} Y(u)&=\gS_k Y\left(u+\frac{1}{k}\right)\subseteqq\gS_k\Liminf_i X_i\left(u+\frac{1}{k}\right) \\ &\subseteqq\gS_k\Liminf_i\mathfrak{X}_i\left(u+\frac{1}{k}\right)\subseteqq\gS_k\mathfrak{Y}\left(u+\frac{1}{k}\right)=Y(u), \end{aligned}\]
\NFolio{29}so that
\[\begin{aligned} Y(u)&=\gS_k\Liminf_i X_i\left(u+\frac{1}{k}\right)=\gS_k\Liminf_i \mathfrak{X}_i\left(u+\frac{1}{k}\right),\\ \mathfrak{Y}(u)&=\gD_k\Liminf_i X_i\left(u-\frac{1}{k}\right)=\gD_k\Liminf_i \mathfrak{X}_i\left(u-\frac{1}{k}\right),\\ Z(u)&=\gS_k\Limsup_i X_i\left(u+\frac{1}{k}\right)=\gS_k\Limsup_i \mathfrak{X}_i\left(u+\frac{1}{k}\right),\\ \mathfrak{Z}(u)&=\gD_k\Limsup_i X_i\left(u-\frac{1}{k}\right)=\gD_k\Limsup_i \mathfrak{X}_i\left(u-\frac{1}{k}\right). \end{aligned}\]
To see how these sets are built, we denote all the \(X_i(u)\) by \(X\) and all the \(\mathfrak{X}_i(u)\) by \(\mathfrak{X}\), and recall that the upper limit of a sequence of sets \(M\) is an \(M_{\sigma\delta}\), and the lower limit an \(M_{\delta\sigma}\) (\Go{en-K1-10}{§ 10}). Thus
\[Y(u),\quad \mathfrak{Y}(u),\quad Z(u),\quad \mathfrak{Z}(u)\]
are sets of the form
\[X_{\delta\sigma},\quad X_{\delta\sigma\delta},\quad X_{\sigma\delta\sigma},\quad X_{\sigma\delta}\]
or
\[\mathfrak{X}_{\delta\sigma},\quad \mathfrak{X}_{\delta\sigma\delta},\quad \mathfrak{X}_{\sigma\delta\sigma},\quad \mathfrak{X}_{\sigma\delta}.\]
Let us also find the corresponding sets for a sum of two functions
\[x_{12}(t)=x_1(t)+x_2(t).\]
For each individual \(t\), the inequality \(x_{12}(t)>u\) is equivalent to the existence of two rational numbers \(r_1,r_2\) satisfying the conditions
\[x_1(t)>r_1,\quad x_2(t)>r_2,\quad r_1+r_2>u\]
(if \(x_1+x_2>u\), choose first \(r_1\) and then \(r_2\) in accordance with the inequalities \(x_1>r_1>u-x_2\) and \(x_2>r_2>u-r_1\); conversely, if there are two such rational numbers, then \(x_1+x_2>u\)). Thus
\[X_{12}(u)=\gS\gD[X_1(r_1),X_2(r_2)],\]
with the sum taken over all rational numbers \(r_1,r_2\) whose sum is \(>u\); it is easy to see that we also have
\[X_{12}(u)=\gS\gD[\mathfrak{X}_1(r_1),\mathfrak{X}_2(r_2)].\]
We get the set \(\mathfrak{X}_{12}(u)\) most simply by considering its complement \(T-\mathfrak{X}_{12}(u)\), the set of those \(t\) for which \(x_{12}(t)<u\); this inequality is equivalent to the existence of two rational numbers for which
\[x_1(t)<\varrho_1,\quad x_2(t)<\varrho_2,\quad \varrho_1+\varrho_2<u.\]
Accordingly we have
\[T-\mathfrak{X}_{12}(u)=\gS\gD[T-\mathfrak{X}_1(\varrho_1),T-\mathfrak{X}_2(\varrho_2)],\]
or
\[\mathfrak{X}_{12}(u)=\gD\gS[\mathfrak{X}_1(\varrho_1),\mathfrak{X}_2(\varrho_2)],\]
\NFolio{30}and likewise
\[\mathfrak{X}_{12}(u)=\gD\gS[X_1(\varrho_1),X_2(\varrho_2)],\]
with the intersections taken over all rational numbers \(\varrho_1\), \(\varrho_2\) with a sum \(<u\).

If for the moment we denote the sum and the intersection of \emph{finitely} many sets \(M\) by \(M_s,M_d\), and bear in mind that the pairs of rational numbers just mentioned can be arranged in a sequence (\Go{en-K3-5}{Chap. III, § 5}), we see that \(X_{12}\) is an \(X_{d\sigma}\) or an \(\mathfrak{X}_{d\sigma}\), and \(\mathfrak{X}_{12}\) an \(X_{s\delta}\) or an \(\mathfrak{X}_{s\delta}\).

Let us simplify these results a little further. For short, let us say that a function \(x(t)\) is of class \((M,\mathfrak{M})\) if every \(X(u)\) is an \(M\) and every \(\mathfrak{X}(u)\) an \(\mathfrak{M}\), where \(M\) and \(\mathfrak{M}\), which of course denote subsets of \(T\), are to range over certain systems of sets. Let us now assume in particular \emph{that the \(M\) form a \(\sigma\)-ring and the \(\mathfrak{M}\) a \(\delta\)-ring.}\Fn{For example, looking ahead to \Go{en-K9}{Chap. IX}, let the \(M\) be the relative regions in \(T\) and the \(\mathfrak{M}\) the sets closed in \(T\); the functions of class \((M,\mathfrak{M})\) are then the continuous functions. Here the later assumption that the \(M\) and the \(\mathfrak{M}\) are to be complements of one another is also satisfied.} Now let us look for the simplest way of representing the sets we have derived so far: for example, \(Y(u)\) is an \(M_{\delta\sigma}\) or an \(\mathfrak{M}_{\delta\sigma}\), but since \(\mathfrak{M}_\delta\) is an \(\mathfrak{M}\), it is also an \(\mathfrak{M}_\sigma\); \(X_{12}(u)\) is an \(M_{d\sigma}=M_\sigma=M\). In this way we see that the sum of two functions of class \((M,\mathfrak{M})\) is of the same class; the lower limit \(y(t)\) of a sequence of functions of class \((M,\mathfrak{M})\) is of class \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\), the upper limit \(z(t)\) of class \((M_{\delta\sigma},M_\delta)\). The sum of two lower limits is again of class \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\), since the \(\mathfrak{M}_\sigma\) after all form a \(\sigma\)-ring and the \(\mathfrak{M}_{\sigma\delta}\) a \(\delta\)-ring. The limit \(x'(t)\) of a convergent sequence of functions \(x(t)\) of class \((M,\mathfrak{M})\) is, since it is a \(y(t)\) as well as a \(z(t)\), of class \((\mathfrak{M}_\sigma,M_\delta)\); the limit \(x''(t)\) of a convergent sequence of functions \(x'(t)\) is of class \((M_{\delta\sigma},\mathfrak{M}_{\sigma\delta})\), and so on.

Let us assume further \emph{that the \(M\) and the \(\mathfrak{M}\) are complements of one another} (every \(T-M\) is an \(\mathfrak{M}\), every \(T-\mathfrak{M}\) an \(M\)). Then \(-x(t)\) is of class \((T-\mathfrak{M},T-M)=(M,\mathfrak{M})\), and hence of the same class as \(x(t)\); the difference of two such functions \(x(t)\) is also of the same class. The negative of the lower limit, \(-y(t)\), is of the same class \((T-\mathfrak{M}_{\sigma\delta},T-\mathfrak{M}_\sigma)=(M_{\delta\sigma},M_\delta)\) as an upper limit, as also follows from the formula \(-y(t)=\limsup(-x_i(t))\). The sum of two functions \(z(t)\), or the difference \(z(t)-y(t)\), is of the same class \((M_{\delta\sigma},M_\delta)\); in particular, the set of elements \(t\) for which \(z(t)-y(t)>0\) is a set \(M_{\delta\sigma}\). But this means: \NFolio{31}\emph{the set of elements \(t\) at which a sequence of functions of class \((M,\mathfrak{M})\) does not converge is an \(M_{\delta\sigma}\), so the set of those at which it does converge is an \(\mathfrak{M}_{\sigma\delta}\).}

We did assume, it is true, that the \(x_i(t)\) form a bounded sequence of numbers for each \(t\); this restriction is easily removed by mapping the set of all real numbers onto a finite interval. For example, let us assign to each function \(x(t)\) the function
\[\xi(t)=\frac{2}{\pi}\operatorname{arctg}x(t)\quad (-1<\xi(t)<1).\]
The set of elements \(t\) for which \(\xi(t)>v\) is an \(X(u)\) or \(T\) or \(0\); likewise, the set of \(t\) for which \(\xi(t)\geqq v\) is an \(\mathfrak{X}(u)\) or \(T\) or \(0\). So if we add the two sets \(T\) and \(0\) to the sets \(M,\mathfrak{M}\) if necessary, then along with \(x(t)\), the function \(\xi(t)\) is also of class \((M,\mathfrak{M})\). If now \(x_i(t)\) is an arbitrary sequence of functions, then \(y(t)=\liminf x_i(t)\) need not exist for every \(t\), or it may, as it is customary to define it, have one of the values \(\pm\infty\), whereas \(\eta(t)=\liminf\xi_i(t)\) always exists and is equal either to \(\frac{2}{\pi}\operatorname{arctg}y(t)\) or to \(\pm 1\). The corresponding statements hold for \(z(t)\) and \(\zeta(t)\). The set of convergence of the \(x_i(t)\) is therefore the set of convergence of the \(\xi_i(t)\) with the exclusion of those \(t\) for which \(\eta(t)=\zeta(t)=\pm 1\), or the intersection of the set of convergence of the \(\xi_i(t)\) with the set of those \(t\) for which both \(\eta(t)>-1\) and \(\zeta(t)<1\). The inequality \(\eta(t)>-1\) holds on a set \(\mathfrak{M}_\sigma\), because \(\eta(t)\), like \(y(t)\), is of class \((\mathfrak{M}_\sigma,\mathfrak{M}_{\sigma\delta})\); \(\zeta(t)<1\) holds on a set \(T-M_\delta=\mathfrak{M}_\sigma\); so the set of convergence of the sequence \(x_i(t)\) is a set \(\gD(\mathfrak{M}_{\sigma\delta},\mathfrak{M}_\sigma,\mathfrak{M}_\sigma)=\mathfrak{M}_{\sigma\delta}\).

If the sets \(N\) form a \((\sigma\delta)\)-system and their complements are again sets of the system\Fn{This hypothesis holds for the sets measurable in Lebesgue's sense (\Go{en-K10}{Chap. X}); the functions of class \((N,N)\) are the “measurable” functions.} (\(T-N\) is again an \(N\)), then the upper and lower limits of a sequence of functions of class \((N,N)\) are again functions of class \((N,N)\); if the sequence converges, its limit is again such a function; the set of places at which it converges is a set \(N\).

\UnitStart{K2}{1}{Chap. II. Sets and Operations on Them: Function, Product, Power}{1}
\NFolio{32}\ChapNo{Second Chapter.}
\ChapTitle{Sets and Operations on Them: Function, Product, Power.}
\UnitStart{K2-1}{2}{§ 1. Single-Valued Functions}{2}
\SecTitle{§ 1. Single-Valued Functions.}
From two distinct elements \(a,b\) we can form the set or \emph{pair} \(\{a,b\}=\{b,a\}\); the two elements appear in it symmetrically, on an equal footing. But we can also join them in an asymmetric combination that favors one element over the other: we can form the \emph{ordered pair}
\[p=(a,b),\]
which is to be distinguished from the pair in reverse order
\[p^*=(b,a).\]
If the two elements are equal, we can combine them on the one hand into the set \(\{a\}\) and on the other into the ordered pair \((a,a)\), which in this case is identical with its reverse. Two ordered pairs \(p=(a,b)\) and \(p'=(a',b')\) are taken to be equal if and only if \(a=a'\), \(b=b'\).

The double indices \((i,k)\) on the elements of a determinant and the rectangular coordinates \((x,y)\) of points in the plane are ordered pairs of numbers. This concept is thus fundamental in mathematics, and psychology would add that the ordered, asymmetric, selective combination of two things is even more primitive than their unordered, symmetric, collective combination. Thinking, speaking, reading, and writing are bound to a temporal succession that imposes itself on us before we can disregard it. The word is there before the set of its letters, the ordered pair \((a,b)\) before the pair \(\{a,b\}\).

Incidentally, if we like, we can reduce the concept of an ordered pair to that of a set. If \(1,2\) are two elements distinct from each other and from \(a\) and \(b\), the \emph{pair of pairs}
\[\{\{a,1\},\{b,2\}\}\]
has exactly the formal properties of the ordered pair \((a,b)\), namely that \(a\) and \(b\) cannot be interchanged when the two elements are distinct. This asymmetry comes from the pairing with the elements \(1,2\) and, since we do \NFolio{33}after all write successively rather than simultaneously, can be expressed in the notation \((a,b)\) by putting the element paired with \(1\) in the first place and the one paired with \(2\) in the second.

From two nonvanishing sets \(A,B\) we can form ordered pairs \(p=(a,b)\) whose first element \(a\) is an element of \(A\) and whose second element \(b\) is an element of \(B\). If both sets are finite, with \(A\) consisting of \(m\) elements and \(B\) of \(n\), there are \(mn\) such pairs\Fn{In what follows we again leave out the adjective “ordered.”}; this suggests defining the \emph{multiplication} of sets in general in this way (\Go{en-K2-2}{§ 2}).

First let us consider a set \(P\) of such pairs in which each element \(a\) of \(A\) occurs as the first element of one and only one pair \(p\) in \(P\). In this way each element \(a\) determines one and only one element \(b\), namely the one with which it is joined in a pair \(p=(a,b)\); we denote this element, determined by \(a\), dependent on \(a\), assigned to \(a\), by
\[b=f(a)\]
and say that this defines a \emph{single-valued function} of \(a\) \emph{in} \(A\) (i.e., for all elements of \(A\)). We take two such functions \(f(a),f'(a)\) to be equal if and only if the corresponding sets of pairs \(P,P'\) are equal, that is, if for \emph{every} \(a\) we have \(f(a)=f'(a)\).

Conversely, under our assumptions an element \(b\) is joined in a pair \(p=(a,b)\) to none, one, or several (possibly infinitely many) of the elements \(a\). But if the set \(P\) is such that each element \(b\) also occurs as the second element of exactly one pair, then \(b\) too determines a single element joined to it,
\[a=\varphi(b),\]
and we have a second single-valued function, defined in \(B\). These two functions are said to be \emph{inverse} to each other, or each the inverse of the other, and such functions are called \emph{one-to-one} or one-one. Between finite sets this relationship is obviously possible only if the two sets have the same number of elements, and this suggests ascribing the same number of elements to infinite sets in this case as well (\Go{en-K3}{Chap. III}). We call two sets between whose elements such a one-to-one relationship is possible \emph{equivalent}, in symbols:
\[A\sim B\quad\text{ or }\quad B\sim A.\]
\NFolio{34}Every set is equivalent to itself, as we see by assigning each element to itself \((a=f(a))\). Equivalence is a \emph{transitive} relation, that is,
\[\text{from } A\sim B,\ B\sim C\text{ it follows that }A\sim C;\]
for the one-to-one relationship between \(a\) and \(b\), and between \(b\) and \(c\), also supplies one between \(a\) and \(c\).

Leaving a closer look at equivalent sets for \Go{en-K3}{Chap. III}, we draw the reader’s attention above all to the fact \emph{that an infinite set \(A\) can be equivalent to a subset \(B\) different from itself} (and is even always equivalent to such a subset, as we shall see). Put in the admittedly somewhat provocative form --- \(A\) has as many elements as \(B\) --- this is one of those “paradoxes of the infinite” to which the unprepared intellect takes exception. For example, the set of \emph{all} natural numbers \(a\) is equivalent to the set of \emph{even} natural numbers, as we can see from the one-to-one relationship
\[b=2a,\quad a=\frac{1}{2}b,\]
which corresponds to the set of pairs
\[(1,2)\ (2,4)\ (3,6)\ldots.\]
The sets of natural numbers divisible by \(1000\) \((1000a)\), of squares \((a^2)\), of \(1000\)th powers \((a^{1000})\), of powers of \(1000\) \((1000^a)\), of the numbers \(a^a\), of prime numbers, and so on, however sparsely they may be represented in the set of all natural numbers, are also equivalent to that set. Sets that are equivalent to the set of natural numbers, and so can be put in the form of a \emph{sequence} of distinct elements
\[f(1)\ f(2)\ldots f(a)\ldots,\]
are called \emph{countable}.

Two line segments can always be put in one-to-one correspondence, for example projectively, and so are equivalent, their lengths playing no part. A line segment and an arbitrarily small subsegment, a kilometer and a millimeter, the globe of the sun and a drop of water have in this sense “the same number of points.”

The set of points \(\mathfrak{x}\) of a straight line is equivalent to the set of real numbers \(x\), and the set of points \(\mathfrak{p}\) of a plane to the set of ordered pairs of numbers \(p=(x,y)\). A single-valued function \(y=f(x)\) belongs to a set \(P\) of pairs \(p\); the corresponding set \(\mathfrak{P}\) of points \(\mathfrak{p}\) is the “curve represented by the equation \(y=f(x)\).”

\UnitStart{K2-2}{2}{§ 2. Sum, Intersection, Product, Power}{0}
\NFolio{35}\SecTitle{§ 2. Sum, Intersection, Product, Power.}
By means of a single-valued function, we assign to the elements \(i\) of a (nonvanishing) set \(J\) elements
\[a_i=f(i).\]
Since the term function will sometimes be less suitable for what follows, we will also call this assignment a \emph{complex of elements}\Fn{If the \(a_i\) are real numbers, we have a complex of numbers, which in some circumstances (after suitable arithmetical operations have been introduced) is also called a complex number.}; borrowing the language of the theory of functions, let us call the set \(J\) the \emph{argument} of the complex or function and each of its elements \(i\) the \emph{index} of the assigned element \(a_i\).

If we want to indicate particular indices and accordingly write
\[J=\{i,k,l,\ldots\},\]
the complex would be denoted unambiguously by the set of ordered pairs
\[\{(i,a_i),(k,a_k),(l,a_l),\ldots\};\tag{1}\]
here the order makes no difference. If we want to use the less cumbersome notation
\[(a_i,a_k,a_l,\ldots),\tag{2}\]
we must bear in mind that for a particular complex, whose elements may also be denoted without indices or with different numbers (say \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) or \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\)), the assignment to the indices may no longer be apparent; we therefore agree on an \emph{ordered notation}, of the kind we have used for ordered pairs and, tacitly, already in \Go{en-K1}{Chap. I}, by stipulating that the elements we specify are to be assigned in order from left to right to particular indices \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\). So in this ordered notation (2) the order is no longer immaterial; the complexes
\[(a,b,c,\ldots)=\{(i,a),(k,b),(l,c),\ldots\}\]
and
\[(b,c,a,\ldots)=\{(i,b),(k,c),(l,a),\ldots\}\]
are different.\Fn{The theory of ordered sets (\Go{en-K4}{Chap. IV}) is not yet needed to define an ordered notation. We do not order the set \(J\), but only the few (two or three!), at any rate finitely many, of its elements that we specify, or, more concretely still, we order a combination of written signs (letters, parentheses, dots, commas).}

\NFolio{36}If we assign \emph{sets}
\[A_i=F(i)\]
rather than individual elements to the indices \(i\), we speak of a \emph{complex of sets}
\[(A_i,A_k,A_l,\ldots).\tag{3}\]
We have already dealt with such complexes of sets in \Go{en-K1}{Chap. I} for the case in which \(J\) is the set of natural numbers \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) or of all natural numbers.

We say that the \emph{complex of elements (2)} is \emph{contained in the complex of sets (3)} (assuming the same argument \(J\)), or that it \emph{belongs} to it, if for every \(i\), \(a_i\) is an element of \(A_i\). A complex of sets contains complexes of elements if and only if none of its sets is the empty set.

For a complex of sets, the definition of \emph{sum} and \emph{intersection}, already anticipated in passing, follows at once. The sum
\[\gS_i^J A_i=\gS(A_i,A_k,A_l,\ldots)\]
is the set of elements that occur in at least one \(A_i\) (i.e., in \(A_i\) for at least one index \(i\)); the intersection
\[\gD_i^J A_i=\gD(A_i,A_k,A_l,\ldots)\]
is the set of elements that occur in all the \(A_i\) at once. If the \(A_i\) are \emph{pairwise disjoint}, that is,
\[\gD(A_i,A_k)=0\text{ for }i\neq k,\]
we also write the sum in the form
\[\sum_i^J A_i=A_i+A_k+A_l+\ldots.\]
Example: let \(i\) be a real number (\(0\leqq i\leqq 1\)), and let \(A_i\) be the set of real numbers \(\geqq i\). The sum is \(A_0\), the intersection \(A_1\).

Every set is the sum of its one-element subsets:
\[J=\sum_i^J\{i\}=\{i\}+\{k\}+\{l\}+\ldots.\]
Specifying the argument above the signs \(\gS\), \(\gD\) (and later \(\gP\)) lets us replace the index below these signs by any symbol, for example
\[\gS_i^J A_i=\gS_k^J A_k.\]
\NFolio{37}But the argument, like the index, can sometimes be left out.

We define the \emph{product}
\[\gP_i^J A_i=A_iA_kA_l\ldots\]
as the set of all \emph{complexes of elements contained in the complex of sets}, i.e., of all complexes of elements \((a_i,\penalty300 a_k,\penalty300 a_l,\penalty300 \ldots)\) for which each \(a_i\) is an element of \(A_i\); and if all the sets \(A_i\) are identical, \(A_i=A\), we define the product as the \emph{power}
\[\gP_i^J A=A^J\]
with base \(A\) and exponent \(J\). In other words: the product is the set of all single-valued functions \(f(i)\) for which, for every \(i\), \(f(i)\) is an element of \(A_i\); the power is the set of all single-valued functions \(f(i)\) for which, for every \(i\), \(f(i)\) is an element of \(A\). When we write the product without the sign \(\gP\), we can also use multiplication dots.

The following is an important example of the concept of a power. Let the base \(A\) consist of two elements \(1,2\). Each complex of elements, or each single-valued function \(f(i)\) whose value may be only one of the two values \(1,2\), decomposes \(J\) into two complementary subsets
\[J=J_1+J_2,\]
where \(J_1\) is the set of those \(i\) for which \(f(i)=1\) and \(J_2\) the set of those for which \(f(i)=2\). Conversely, every subset \(J_1\) of \(J\) determines its complement \(J_2\) and hence the function \(f(i)\). The set of functions \(f(i)\), or the power \(\{1,2\}^J\), is thus equivalent to the set of all subsets of \(J\).\Fn{A finite set of \(m\) elements has \(2^m\) subsets (cf. \Go{en-f-4}{p. 4}).}

\UnitStart{K2-3}{2}{§ 3. The Laws of Operation}{0}
\SecTitle{§ 3. The Laws of Operation.}
First we ask what happens if we replace the \emph{argument} by an equivalent set. Let \(J\sim K\), with each element \(k\) of \(K\) corresponding one-to-one to an element \(i=\varphi(k)\) of \(J\); we now assign to the element \(k\) the set \(B_k=A_i=A_{\varphi(k)}\), giving us two complexes of sets \((A_i,\ldots)\) and \((B_k,\ldots)\) with arguments \(J\) and \(K\). Very simple reasoning shows that the sum and intersection remain unchanged and that the product goes over into an equivalent one: \NFolio{38}\[\left\{\begin{aligned} \gS_k^K B_k&=\gS_i^J A_i,\\ \gD_k^K B_k&=\gD_i^J A_i,\\ \gP_k^K B_k&\sim\gP_i^J A_i. \end{aligned}\right.\tag{1}\]
We can ask no more of the product, since complexes of elements with different arguments are different.

We can call these formulas the \emph{commutative} laws of the three operations and state them as follows: \emph{Two complexes of sets with the same sets occurring with the same multiplicity}\Fn{That is, the set of indices \(i\) for which \(A_i=X\) is equivalent to the set of indices \(k\) for which \(B_k=X\), for every set \(X\).} \emph{give the same sum, the same intersection, and equivalent products.} The formulas show that the sum and intersection actually depend only on the sets in the complex, not on their assignment to the elements of the argument, and that even multiplicity plays no part; accordingly we can also speak of the sum and intersection of a \emph{set} of sets (where there is no assignment to an argument to begin with). The product, on the other hand, depends on the assignment not just formally but in fact, and the sign \(ABC\ldots\) in general represents different but equivalent sets, depending on how we have agreed to assign the sets to some indices or other. Every product \(AB\) is equivalent to the set of ordered pairs \((a,b)\) in which \(a\) ranges over the set \(A\) and \(b\) over the set \(B\).

Even when \(K=J\), so that we have a one-to-one mapping of \(J\) onto itself, a \emph{permutation} of \(J\), the corresponding products are in general only equivalent, not identical.

Let us examine, secondly, how \(\gS,\gD,\gP\) behave when the sets \(A_i\) in the complex are replaced by \emph{equivalent} sets \(B_i\) (with the argument unchanged). The simplest examples show that the sum and intersection need not even go over into equivalent sets here\Fn{A set of \(4\) elements and a set of \(3\) elements can have an intersection of \(0\), \(1\), \(2\), \(3\) elements and, correspondingly, a sum of \(7\), \(6\), \(5\), \(4\) elements.}; if, however, the \(A_i\) and, separately, the \(B_i\) are \emph{pairwise disjoint}, the sums are equivalent:
\[\sum_i^J A_i\sim\sum_i^J B_i.\tag{2}\]
\NFolio{39}The product goes over into an equivalent one in \emph{every} case:
\[\gP_i^J A_i\sim\gP_i^J B_i.\tag{3}\]
If, for example, all the \(A_i\) are equivalent to the same set \(A\), their product is equivalent to the power \(A^J\).

\emph{The associative laws.} Let the argument itself now be a sum of pairwise disjoint (nonvanishing) summands:
\[J=\sum_m^M J_m.\tag{4}\]
Before stating the associative laws that follow from this, we note that by (2) \(J\) is equivalent to a set \(P\) of ordered pairs \((m,n)\), in which \(m\) ranges over the set \(M\) and, for fixed \(m\), \(n\) ranges over a set \(N_m\) equivalent to \(J_m\). For if \(P_m\) is the set of pairs with fixed \(m\), we have
\[P=\sum_m^M P_m,\quad P_m\sim N_m\sim J_m,\]
so \(P\sim J\). If in particular all the \(J_m\) are equivalent to one and the same set \(N\), we can put \(N_m=N\) and get
\[\sum_m^M J_m\sim MN\quad\text{ for }\quad J_m\sim N.\tag{5}\]
A sum of pairwise disjoint, equivalent summands is thus equivalent to a product (just as a product of equal factors is a power).

Under assumption (4), then, the associative laws hold:
\[\left\{\begin{aligned} \gS_i^J A_i&=\gS_m^M\gS_i^{J_m}A_i,\\ \gD_i^J A_i&=\gD_m^M\gD_i^{J_m}A_i,\\ \gP_i^J A_i&\sim\gP_m^M\gP_i^{J_m}A_i. \end{aligned}\right.\tag{6}\]
For when we decompose the argument \(J\) into partial arguments \(J_m\), we likewise decompose the complex \(a=(a_i,\ldots)\) into partial complexes \(b_m\), each \(b_m\) bringing together only the \(a_i\) assigned to the elements of \(J_m\), and put these partial complexes together into an overall complex \(b=(b_m,\ldots)\) that corresponds one-to-one to the complex \(a\). For example, for
\[J=\{1,2,3,4,5\}=\{1,2,3\}+\{4,5\}=J_1+J_2\]
we have
\[\begin{aligned} a&=(a_1,a_2,a_3,a_4,a_5),\\ b_1&=(a_1,a_2,a_3),\quad b_2=(a_4,a_5),\\ b&=(b_1,b_2)=((a_1,a_2,a_3),(a_4,a_5)). \end{aligned}\]
\NFolio{40}If we let each \(a_i\) range over the set \(A_i\) (to prove just the product formula), then \(a\), \(b_m\), \(b\) range respectively over the sets
\[\gP_i^J A_i,\quad B_m=\gP_i^{J_m}A_i,\quad \gP_m^M B_m,\]
and because of the one-to-one relationship between \(a\) and \(b\), the first and third sets are equivalent.

We get a more convenient notation for some purposes if we replace \(J\) by an equivalent set of \emph{ordered pairs} (which, after all, by (1) changes nothing as far as equivalence is concerned); we may assume that \(J\) is itself such a set and consists of the pairs \((m,n)\), where \(m\) ranges over the set \(M\) and, for fixed \(m\), \(n\) ranges over a set \(N_m\); for the set of pairs with fixed \(m\) we have \(J_m\sim N_m\). If we write \(mn\) for \((m,n)\) to make the notation shorter still and denote the set assigned to this index pair or double index by \(A_{mn}\), we have
\[\left\{\begin{aligned} \gS_{mn}^J A_{mn}&=\gS_m^M\gS_n^{N_m}A_{mn},\\ \gD_{mn}^J A_{mn}&=\gD_m^M\gD_n^{N_m}A_{mn},\\ \gP_{mn}^J A_{mn}&\sim\gP_m^M\gP_n^{N_m}A_{mn}. \end{aligned}\right.\tag{7}\]
Special cases of the associative law for products, besides formulas like
\[(AB)C\sim A(BC)\sim ABC,\]
are the associative \emph{laws of powers.} If we take all \(A_i=A\) in (6), we get
\[A^J\sim\gP_m^M A^{J_m},\tag{8}\]
or, indicating some elements of \(M\) by numerals,
\[A^{J_1+J_2+\cdots}\sim A^{J_1}A^{J_2}\ldots.\]
If in this formula we take all the \(J_m\) to be equivalent, \(J_m\sim N\), we get
\[A^J\sim A^{MN},\quad \gP_m^M A^{J_m}\sim\gP_m^M A^N=(A^N)^M,\]
\[A^{MN}\sim(A^N)^M.\tag{9}\]
If we put all \(N_m=N\) in (7), we get
\[\gP_{mn}^J A_{mn}\sim\gP_m^M\gP_n^N A_{mn}.\]

By the commutative law, the left side of this formula goes over into an equivalent set if we replace the argument \(J\), the set of pairs \(i=(m,n)\), by the equivalent argument \(J^*\), \NFolio{41}the set of reversed pairs \(i^*=(n,m)\), and now assign the set \(A_{mn}\) to this pair. In this way we get
\[\gP_n^N\gP_m^M A_{mn}\sim\gP_m^M\gP_n^N A_{mn},\]
and if we take all the \(A_{mn}\) with fixed \(m\) to be equal (\(A_{mn}=A_m\)),
\[(\gP_m^M A_m)^N\sim\gP_m^M A_m^N,\tag{10}\]
or
\[(A_1A_2\ldots)^N\sim A_1^NA_2^N\ldots.\]

\emph{The distributive laws.} Whereas the associative laws concern sums of sums, intersections of intersections, and products of products, and express them again as sums, intersections, and products, so that they have the form
\[\gS\gS=\gS,\quad \gD\gD=\gD,\quad \gP\gP\sim\gP,\]
the distributive laws link two of these operations at a time and let us express a sum of intersections as an intersection of sums and vice versa, a sum of products as a product of sums and vice versa, and an intersection of products as a product of intersections and vice versa (or at least relate the two). So we have three distributive laws, a relation between
\[\begin{gathered} \gS\gD\text{ and }\gD\gS,\\ \gS\gP\text{ and }\gP\gS,\\ \gD\gP\text{ and }\gP\gD, \end{gathered}\]
and each divides into two laws, depending on whether, for example, we want to turn \(\gS\gD\) into \(\gD\gS\) or the other way around. We are already familiar with the distributive law between \(\gS\) and \(\gD\) in the simplest cases.

We use the double-index notation of (7). The intersection of the sets
\[S_m=\gS_n^{N_m}A_{mn}\]
consists of the elements that, for every \(m\), belong to at least one set \(A_{mn}\), and so is the sum of all the intersections
\[\gD_m^M A_{mn}\]
formed by taking for \(n\) an arbitrary element of \(N_m\). So, indicating again some elements of \(M\) by numerals, we must take, for the complex of sets
\[(N_1,N_2,\ldots,N_m,\ldots),\]
\NFolio{42}an arbitrary complex of elements belonging to it,
\[q=(n_1,n_2,\ldots,n_m,\ldots),\]
let it range over the set
\[Q=\gP_m^M N_m,\]
and with this set as argument form the sum over all the intersections
\[\gD_m^M A_{mn_m}.\]
This, together with duality, gives us the two distributive formulas
\[\gD_m^M\gS_n^{N_m}A_{mn}=\gS_q^Q\gD_m^M A_{mn_m},\tag{11}\]
\[\gS_m^M\gD_n^{N_m}A_{mn}=\gD_q^Q\gS_m^M A_{mn_m}.\tag{12}\]

In just the same way\Fn{Since the distributive laws between \(\gP\) and \(\gS\), and between \(\gP\) and \(\gD\), are hardly ever used, we confine ourselves to stating them briefly.} we prove the formulas
\[\gP_m^M\gS_n^{N_m}A_{mn}=\gS_q^Q\gP_m^M A_{mn_m},\tag{13}\]
\[\gP_m^M\gD_n^{N_m}A_{mn}=\gD_q^Q\gP_m^M A_{mn_m}.\tag{14}\]

Notice that the only products on the right have the same argument \(M\) as on the left. If, conversely, we want to transform \(\gS\gP\) or \(\gD\gP\), it is advisable to restrict ourselves to this simple case in which all the products have the same argument \(M\). We then find
\[\gS_n^N\gP_m^M A_{mn}\subseteqq\gP_m^M\gS_n^N A_{mn},\tag{15}\]
\[\gD_n^N\gP_m^M A_{mn}=\gP_m^M\gD_n^N A_{mn}.\tag{16}\]

The inequality sign in (15) is unavoidable; we illustrate formulas (13)--(16) with simple examples whose interpretation we can leave to the reader.
\[\begin{aligned} &\gS(A,B).\gS(C,D)=\gS(AC,BC,AD,BD),\\ &\gD(A,B).\gD(C,D)=\gD(AC,BC,AD,BD),\\ &\gS(AC,BD)\subseteqq\gS(A,B).\gS(C,D),\\ &\gD(AC,BD)=\gD(A,B).\gD(C,D) \end{aligned}\]

\NFolio{43}The fact that intersection and sum behave differently with respect to the product, so that in a formula with the signs \(\gD\), \(\gS\), \(\gP\) we may not interchange \(\gD\) and \(\gS\), is no departure from the law of duality. For that law rests on taking complements; but the complement of a product is not the product of the complements, i.e., for
\[M=A_i+B_i\]
we have
\[M^J\supseteqq\gP_i^J A_i+\gP_i^J B_i,\]
with the equality sign in general ruled out.

\UnitStart{K2-4}{2}{§ 4. Functions That Are Not Single-Valued}{0}
\SecTitle{§ 4. Functions That Are Not Single-Valued.}
When we form a set of ordered pairs \(p=(a,b)\) from two sets \(A\), \(B\), we get a single-valued function \(f(a)\) if each element \(a\) occurs as the first element of exactly one pair \(p\). If we drop this assumption and choose the set \(P\) arbitrarily, an element \(a\) may now occur in one pair \(p\), but also in several or in none; as we put it, it may be joined to one or several elements \(b\), or to none. If \(b=f(a)\) denotes an element joined to \(a\), or \emph{an image} of \(a\) (not \emph{the} image), then \(a\) may have one or several images \(f(a)\), or none; so in general this function is not single-valued: for certain elements \(a\) it has no value (i.e., it is not defined at all) and for the others it is single-valued or many-valued. The same can be said of the inverse function \(a=\varphi(b)\), which is to denote one of the elements \(a\) joined to \(b\), or \emph{a preimage} of \(b\). Even the inverse function of a single-valued function is in general not single-valued.

Still, with the set of pairs \(P\) given, each subset \(X\) of \(A\) uniquely determines the set
\[F(X)\]
of all images of all elements of \(X\); we call this \emph{the image set} of \(X\). Likewise, each subset \(Y\) of \(B\) uniquely determines the set
\[\Phi(Y)\]
of all preimages of all elements of \(Y\), \emph{the preimage set} of \(Y\). In particular, a single element \(a\) determines the set \(F(\{a\})\) of its images\Fn{To denote this set simply by \(F(a)\) could lead to clashes if an element of \(A\) were also a set containing another element, for example if \(A\) is the set of elements and subsets of another set. We generally ignore this admittedly unusual case in praxi without saying so.} and a single element \(b\) determines the set \(\Phi(\{b\})\) of its \NFolio{44}preimages. Each set \(F(X)\) is a subset of \(B\), but it may also be zero; likewise, \(0\subseteqq\Phi(Y)\subseteqq A\).

We have not assumed that all elements of \(A\) have images; let \(A_0\) be the set of those that have images, and likewise, for \(X\subseteqq A\), let
\[X_0=\gD(X,A_0)\]
be the set of elements of \(X\) that have images. So \(F(X)=F(X_0)\). Similarly, let \(B_0\) and \(Y_0=\gD(Y,B_0)\) be the sets of those elements of \(B\) and \(Y\) that have preimages, so that \(\Phi(Y)=\Phi(Y_0)\).

Obviously we have
\[\begin{aligned} X_0&\subseteqq\Phi(F(X_0)),\\ Y_0&\subseteqq F(\Phi(Y_0)). \end{aligned}\]

To prove the second formula, for example: an element \(b\) of \(Y_0\) has a preimage \(a\) in \(\Phi(Y_0)\), so \(b\) is an image of \(a\) and belongs to \(F(\Phi(Y_0))\). We can draw no conclusion in the other direction: an element \(b\) of \(F(\Phi(Y_0))\) has a preimage \(a\) in \(\Phi(Y_0)\), and \(a\) has an image \(b'\) in \(Y_0\), but \(b\) may be different from \(b'\) and need not belong to \(Y_0\). If, however, the function \(f(a)\) is \emph{single-valued} in \(A_0\), then \(b=b'\); so we then have the equality sign in the second formula:
\[Y_0=F(\Phi(Y_0)).\]

We can write the formulas above in the form
\[\begin{aligned} \gD(X,A_0)&\subseteqq\Phi(F(X)),\\ \gD(Y,B_0)&\subseteqq F(\Phi(Y));\end{aligned}\]
we have the equality sign in the second if \(f(a)\) is \emph{not many-valued} in \(A\) (i.e., if it has no value or is single-valued).

If we have a system or a complex of sets \(X_1\), \(X_2\), \(\ldots\) (subsets of \(A\)), and if
\[X=\gS(X_1,X_2,\ldots),\quad X'=\gD(X_1,X_2,\ldots)\]
are their sum and intersection, then
\[\begin{aligned} F(X)&=\gS(F(X_1),F(X_2),\ldots),\\ F(X')&\subseteqq\gD(F(X_1),F(X_2),\ldots). \end{aligned}\]

Similarly, we have
\[\begin{gathered} Y=\gS(Y_1,Y_2,\ldots),\quad Y'=\gD(Y_1,Y_2,\ldots)\\ \begin{aligned} \Phi(Y)&=\gS(\Phi(Y_1),\Phi(Y_2),\ldots),\\ \Phi(Y')&\subseteqq\gD(\Phi(Y_1),\Phi(Y_2),\ldots). \end{aligned} \end{gathered}\]

Again we prove the second group of formulas; the equation for sums is evident. If \(a\) is an element of \(\Phi(Y')\), then \(a\) has an image \(b\) in \(Y'\), so \(b\) belongs to all the \(Y_i\) and \(a\) to all the \(\Phi(Y_i)\). Again, we can draw no conclusion in the other direction: if \(a\) is an element of the intersection on the right, and hence an element of every \(\Phi(Y_i)\), \NFolio{45}then \(a\) has an image \(b_i\) in \(Y_i\), but these images may differ and need not belong to \(Y'\). If, however, we again assume that the function \(f(a)\) is single-valued in \(A_0\), then all the \(b_i\) are identical, \(b_i=b\), and \(b\) belongs to \(Y'\), so \(a\) belongs to \(\Phi(Y')\). Thus the formula
\[\Phi(Y')=\gD(\Phi(Y_1),\Phi(Y_2),\ldots)\]
holds if the function \(f(a)\) is \emph{single-valued} in \(A_0\) or \emph{not many-valued} in \(A\). In this case, if \(\gD Y_i=0\), then \(\gD\Phi(Y_i)=0\) as well; in particular, if the \(Y_i\) are pairwise disjoint, so are the \(\Phi(Y_i)\), and the formula for sums then reads
\[\Phi(Y_1+Y_2+\ldots)=\Phi(Y_1)+\Phi(Y_2)+\ldots.\]

\UnitStart{K3}{1}{Chap. III. Cardinal Numbers, or Cardinalities}{1}
\ChapNo{Third Chapter.}
\ChapTitle{Cardinal Numbers, or Cardinalities.}
\UnitStart{K3-1}{2}{§ 1. Equivalence and Cardinal Number}{2}
\SecTitle{§ 1. Equivalence and Cardinal Number.}
If we want to \emph{compare} a set of apples with a set of pears with respect to the number of objects, at the primitive stage we do it by putting an apple together with a pear, then a second apple with a second pear, and continuing the procedure to the end, that is, until one of the two sets is exhausted. If the other is exhausted at the same time, we have as many apples as pears. Now this is nothing but forming a set of \emph{pairs} \(p=(a,b)\) in which each apple \(a\) and each pear \(b\) occurs in at most one pair; and if, in particular, we manage to form the set of pairs \(P\) so that each \(a\) and each \(b\) occurs in exactly one pair, we have established the equality in number of the apples and pears or (\Go{en-K2-1}{Chap. II, § 1}) the \emph{equivalence} of the two sets \(A\) and \(B\).

But if the apples and the pears are in different places, and there are difficulties about transporting the one set to the other, the inventive human mind will, at the next higher stage, make use of an intermediate set of conveniently portable objects, be they stones, shells or bits of wood, and from the equivalences \(A\sim C\), \(B\sim C\) infer the equivalence \(A\sim B\). Finally, though, even this earthly remnant is overcome, and in place of the intermediate set comes a system of spoken, written, or thought \emph{signs}, the \NFolio{46}numerals \(1,2,\ldots\). \emph{Comparing} thus becomes \emph{counting}, and equivalent sets now acquire a common property, the number of their elements.

These remarks, which make no claims whatever in psychology or in cultural history, are meant only to make clear that equivalence is the natural basis for comparing sets and that with its help one could even make the apparently paradoxical attempt to count infinite sets as well.

We already know that two sets equivalent to a third are also equivalent to each other, or that equivalence satisfies the transitive law:
\[\text{from } A\sim B,\ B\sim C\text{ it follows that }A\sim C.\]
Sets in a system that are equivalent to a given set and hence also to one another have something in common, which for finite sets is the number of elements and which, in the general case too, we call the number, or \emph{cardinal number}, or \emph{cardinality}. As to the absolute nature of this newly introduced something, any number of different views are possible. G. Cantor defines the cardinality of a set as the general concept that arises by abstracting from the individual nature\Fn{and from the arrangement; we need not abstract from the latter, since we did not include order as an original part of the concept of a set at all, but on the contrary let an ordered set arise from a set only by adding further stipulations. This incidentally illustrates our remark (\Go{en-f-32}{p. 32}) that ordered sets are psychologically there before unordered ones.} of its elements. B. Russell defines it outright as the totality or class of “all” sets equivalent to that set; we find this questionable given the boundless and antinomic nature of this class. If we bring in analogous examples from other areas of mathematics, the present situation is no clearer; for if we ascribe to congruent pairs of points a common “distance,” to parallel straight lines a common “direction,” to similar figures a common “shape,” these concepts can, after all, in fact also be made precise by segments, angles, or numbers. On the other hand, we could of course dispense with the concept of cardinality and confine ourselves entirely to considering equivalent sets, but this would make expression considerably less convenient. Incidentally, it should be pointed out that these difficulties exist already for finite sets, where there is, after all, \NFolio{47}no shortage whatever of different views of the concept of number. We shall simply take the formal point of view and say: to a system of sets \(A\) we assign, in a single-valued way, a system of things \(\mathfrak{a}\) such that the same thing corresponds to equivalent sets and only to them, i.e., \(A\sim B\) always implies \(\mathfrak{a}=\mathfrak{b}\), and conversely. We call these new things or signs cardinal numbers or cardinalities; we say: \(A\) has cardinality \(\mathfrak{a}\), \(A\) is of cardinality \(\mathfrak{a}\), \(\mathfrak{a}\) is the cardinality of \(A\), or even (using \(\mathfrak{a}\) as a number word) \(A\) has \(\mathfrak{a}\) elements.

If \(n\) is a natural number\Fn{A complete set theory must also develop the theory of finite sets ab ovo, and thus lay the foundations of ordinary arithmetic and its extensions. In our account we leave aside this part of the program, which has, after all, been treated adequately before and outside set theory, and take the system of natural numbers, integers, rational numbers, real numbers, and complex numbers as known.}, we assign to a finite set consisting of \(n\) elements the number \(n\) as its cardinality. To the empty set \(0\) we assign the number \(0\) as its cardinality.

We give the set of natural numbers \(1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) the cardinality \(\aleph_0\) (pronounced aleph-zero). The sets of this cardinality, which are therefore equivalent to the set of natural numbers or can be represented as \emph{sequences} of distinct elements, are called \emph{countable}, as we have already mentioned.

We give the set of real numbers, or the equivalent set of points on a straight line, the cardinality \(\aleph\) (aleph), also called (to use an expression we will justify later) the \emph{cardinality of the continuum}.

\UnitStart{K3-2}{2}{§ 2. Comparison of Cardinal Numbers}{0}
\SecTitle{§ 2. Comparison of Cardinal Numbers.}
We have defined equality of cardinal numbers by the equivalence of the corresponding sets. If we now have two nonequivalent sets \(A\), \(B\), and hence two different cardinalities \(\mathfrak{a}\), \(\mathfrak{b}\), is it possible to characterize one as the larger and the other as the smaller? Or, as one puts it, do cardinal numbers have the \emph{character of magnitudes}?

When we compared a set of apples and a set of pears by putting them together in pairs, there were, after all, only three possibilities. Either the two sets are exhausted at the same time, or pears are left over, or apples are left over. In the first case \(A\sim B\), in the second \(A\) is equivalent to a proper (i.e., different from \(B\)) subset of \(B\), and in the third \(B\) to a proper subset of \(A\). For the finite numbers \(\mathfrak{a}\), \(\mathfrak{b}\), using \NFolio{48}the familiar meanings of the signs \(<\) (less than) and \(>\) (greater than), we have \(\mathfrak{a}=\mathfrak{b}\) in the first case, \(\mathfrak{a}<\mathfrak{b}\) in the second, and \(\mathfrak{a}>\mathfrak{b}\) in the third.

If we were to follow this example and define \(\mathfrak{a}<\mathfrak{b}\) whenever \(A\) is equivalent to a proper subset of \(B\), we would be doing something highly ill-advised, namely allowing a cardinal number to be smaller than itself. Our examples (\Go{en-K2-1}{Chap. II, § 1}) showed, after all, that a set can quite well be equivalent to one of its proper subsets, for example the set of natural numbers \(n\) to the set of squares \(n^2\). This property can obviously belong only to infinite sets and, as we shall see (\Go{en-K3-4}{§ 4}), always belongs to them. So if we want to keep the usual meaning of the signs \(=\) \(<\) \(>\), and in particular insist that at most one of the three cases
\[\mathfrak{a}=\mathfrak{b},\quad \mathfrak{a}<\mathfrak{b},\quad \mathfrak{a}>\mathfrak{b}\]
can ever occur, we will have to give up assigning every proper subset of \(A\) a cardinal number \(<\mathfrak{a}\); we must violate the hallowed axiom “totum parte majus,” just as, more generally, we must be prepared for arithmetic with infinite cardinal numbers to differ in many respects from arithmetic with finite ones, without seeing in this the slightest objection to these infinite numbers.

Comparing sets has led us to consider, along with a set, its subsets as well. If \(A'\) denotes an arbitrary subset (\(0\subseteqq A'\subseteqq A\)) of \(A\), and \(B'\) one of \(B\), then there are obviously four possible relations between the two sets, of which one and only one must hold, so that they form a “complete disjunction”:
\[\text{There is an }A'\sim B,\text{ and there is a }B'\sim A.\tag{1}\]
\[\text{There is no }A'\sim B,\text{ but there is a }B'\sim A.\tag{2}\]
\[\text{There is an }A'\sim B,\text{ but there is no }B'\sim A.\tag{3}\]
\[\text{There is no }A'\sim B,\text{ and there is no }B'\sim A.\tag{4}\]
The first step we have to take is to prove the equivalence \(A\sim B\) in case (1). For this we have

\textbf{Theorem I} (\emph{Equivalence theorem}): \emph{Two sets, each of which is equivalent to a subset of the other, are themselves equivalent.}

So let
\[A'\sim B,\quad B'\sim A,\]
and the assertion is
\[A\sim B.\]
The one-to-one relationship that holds between \(B\) and \(A'\) \NFolio{49}maps the subset \(B'\) of \(B\) onto a subset \(A''\) of \(A'\), so that
\[A\supseteqq A'\supseteqq A'',\quad A''\sim B'\sim A.\]
We can state the assertion in the form \(A\sim A'\), and thus the whole theorem in the form:

If \(A\supseteqq A'\supseteqq A''\) and \(A\sim A''\), then \(A\sim A'\) as well; or, if \(A\) is equivalent to a subset \(A''\), it is also equivalent to every subset \(A'\) between \(A\) and \(A''\) (i.e., contained in \(A\) and containing \(A''\)).

If we further put
\[A''=P,\quad A'-A''=Q,\quad A-A'=R,\]
the theorem to be proved reads: if \(P+Q+R\sim P\), then \(P+Q\sim P\) as well.

We assume, for all three sets, \(P,Q,R\supset 0\), since in every other case the theorem is trivial.

The one-to-one mapping between \(P+Q+R\) and \(P\) assigns to each subset \(X\) of \(P+Q+R\) a subset \(Y=f(X)\) of \(P\), and by the remarks in \Go{en-K2-4}{Chap. II, § 4},
\[f(X_1+X_2+\ldots)=f(X_1)+f(X_2)+\ldots.\]
So we have
\[\begin{gathered} \begin{aligned} P&=f(P+Q+R)=f(P)+f(Q)+f(R)=P_1+Q_1+R_1\\ P_1&=f(P_1+Q_1+R_1)=f(P_1)+f(Q_1)+f(R_1)=P_2+Q_2+R_2\\ P_2&=f(P_2+Q_2+R_2)=f(P_2)+f(Q_2)+f(R_2)=P_3+Q_3+R_3 \end{aligned}\\ \text{and so on},\end{gathered}\]
where we have put
\[P_1=f(P),\quad P_2=f(P_1),\quad P_3=f(P_2),\ldots\]
(and similarly for the other sets).

\Figs{\HF{3}}
Here \(P\supset P_1\supset P_2\supset\ldots\). Now let
\[P_\omega=\gD(P,P_1,P_2,\ldots).\]
An element \(p\) of \(P\) then either belongs to all the \(P_n\) (\(n=1,2,\ldots\)), and hence to \(P_\omega\), or, if it does not, there is a least number \(n\) such that \(p\) no longer belongs to \(P_n\) but still belongs to \(P_{n-1}\), and hence to
\[P_{n-1}-P_n=Q_n+R_n\]
\NFolio{50}(with \(P_0=P\)). So
\[\begin{aligned} P&=P_\omega+\sum_n(P_{n-1}-P_n)\\ &=P_\omega+\sum_n(Q_n+R_n). \end{aligned}\]
By the associative law and the law of equivalence for sums, it follows that
\[\begin{aligned} P&=P_\omega+Q_1+R_1+Q_2+R_2+Q_3+R_3+\ldots\\ &\sim P_\omega+Q+R_1+Q_1+R_2+Q_2+R_3+\ldots\\ &=Q+P, \end{aligned}\]
hence \(P\sim P+Q\), which was to be proved.

This proof is due to F. Bernstein. From the point of view described in the note on \Go{en-f-47}{p. 47}, which assigns the theory of finite sets to set theory as well, one would prove so fundamental a theorem \emph{before} introducing the sequence of natural numbers, in the following way, after E. Zermelo. For the moment let us call \(X\) a “normal” subset of \(P+Q+R\) if it comprises \(Q\) and its image set \(f(X)\); because \(f(X)\subseteqq P\), this condition is expressed by
\[X\supseteqq f(X)+Q.\]
We see at once that \(X'=f(X)+Q\) is again a normal subset, that the intersection of arbitrarily many normal subsets is again normal, and that there are normal subsets, for example \(P+Q+R\). If \(X\) is now the intersection of all normal subsets, or the \emph{smallest} normal subset, then by what we have just said we must have
\[X=f(X)+Q;\]
and if, since \(f(X)\subseteqq P\), we put
\[P=Y+f(X),\]
we have
\[\begin{aligned} P+Q&=Y+f(X)+Q=Y+X\\ &\sim Y+f(X)=P. \end{aligned}\]
To connect the two proofs, we need only note that a normal subset must contain its own image set, and hence also the image set of each of its subsets; since it is to contain \(Q\), it contains \(f(Q)=Q_1\) too, and \(f(Q_1)=Q_2\) and so on, and the smallest normal subset is
\[X=Q+Q_1+Q_2+\ldots.\]
After the proof of the equivalence theorem, we return to the fourfold disjunction above.

In case (1), then, \(\mathfrak{a}=\mathfrak{b}\).

In case (2) we define \(\mathfrak{a}<\mathfrak{b}\).

In case (3) we define \(\mathfrak{a}>\mathfrak{b}\).

\NFolio{51}This does give us three relations that exclude one another, so that at most one of them can hold; but we have not yet shown that one of them really \emph{must} hold, for we have to reckon with the possibility of the fourth case, in which we would have no choice but to declare the two sets \(A,B\) and their cardinalities \emph{incomparable} (which for the time being we will express by the sign \(\mathfrak{a}\parallel\mathfrak{b}\)). For finite sets the fourth case is ruled out, since the forming of pairs has to come to an end and one set is then put in one-to-one correspondence with a subset of the other. Only later, in the theory of \emph{well-ordered} sets, will we be able to show in general that the fourth case is ruled out altogether, and that the fourfold disjunction thus becomes a threefold one, the trichotomy
\[\mathfrak{a}=\mathfrak{b}\text{ or }\mathfrak{a}<\mathfrak{b}\text{ or }\mathfrak{a}>\mathfrak{b}.\]
For now we can at best make this plausible to ourselves in a vague way by saying: take an element \(a_1\) and an element \(b_1\), which are joined to make a pair \(p_1\), then a second element \(a_2\) and a second element \(b_2\), a third element \(a_3\) and a third element \(b_3\), and so on. If we do not reach an end, so that for every natural number \(n\) we can form a pair \(p_n=(a_n,b_n)\) without exhausting either set, then we must carry the procedure further. But it is precisely this continuation beyond the sequence of natural numbers, until one of the two sets is used up, that is still an entirely nebulous demand here, and it must follow an ordering that we will make precise only later.

If \(A\) is equivalent to a subset of \(B\), so that case (1) or (2) holds, we write
\[\mathfrak{a}\leqq\mathfrak{b},\]
which means, then, that either \(\mathfrak{a}=\mathfrak{b}\) or \(\mathfrak{a}<\mathfrak{b}\).

If
\[\mathfrak{a}=\mathfrak{b},\quad \mathfrak{a}<\mathfrak{b},\quad \mathfrak{a}>\mathfrak{b},\quad (\mathfrak{a}\parallel\mathfrak{b}),\]
then, respectively,
\[\mathfrak{b}=\mathfrak{a},\quad \mathfrak{b}>\mathfrak{a},\quad \mathfrak{b}<\mathfrak{a},\quad (\mathfrak{b}\parallel\mathfrak{a}).\]

From \(\mathfrak{a}=\mathfrak{b}\) and \(\mathfrak{b}\varrho\mathfrak{c}\) it follows that \(\mathfrak{a}\varrho\mathfrak{c}\), if \(\varrho\) is one of the four relations.

From \(\mathfrak{a}<\mathfrak{b}\) and \(\mathfrak{b}<\mathfrak{c}\) it follows that \(\mathfrak{a}<\mathfrak{c}\) (transitive law).

\UnitStart{K3-3}{2}{§ 3. Sum, Product, Power}{0}
\SecTitle{§ 3. Sum, Product, Power.}
We saw that \(\gS(A,B)\) and \(\gD(A,B)\) need not themselves go over into equivalent sets when \(A,B\) are replaced by equivalent sets. But we do have \(A+B\sim A'+B'\), provided \(A\sim A'\), \(B\sim B'\), and \(A\) has no elements in common with \(B\), nor \(A'\) with \(B'\).

\NFolio{52}We therefore define the sum \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}\) of two cardinal numbers \(\mathfrak{a}\), \(\mathfrak{b}\) as the cardinality of a set \(A+B\), where \(A\) and \(B\) are any two \emph{disjoint} sets of cardinalities \(\mathfrak{a}\) and \(\mathfrak{b}\). By what we have just noted, \(\mathfrak{a}+\mathfrak{b}\) depends only on \(\mathfrak{a}\) and \(\mathfrak{b}\), not on the sets \(A\) and \(B\) chosen.

In general: if cardinal numbers \(\mathfrak{a}_i\) are assigned to the elements \(i\) of a set \(J\) (and so form a complex with argument \(J\)), we mean by the \emph{sum}
\[\sum_i^J\mathfrak{a}_i=\mathfrak{a}_i+\mathfrak{a}_k+\mathfrak{a}_l+\ldots\]
the cardinality of the sum of sets
\[\sum_i^J A_i=A_i+A_k+A_l+\ldots,\]
where the \(A_i\) are \emph{pairwise disjoint} sets of cardinalities \(\mathfrak{a}_i\). The sum of the numbers does not depend on the choice of these sets, since the sum of the sets goes over into an equivalent sum when the \(A_i\) are replaced by equivalent sets, again pairwise disjoint. The commutative and associative laws can be read off at once from \Go{en-K2-3}{Chap. II, § 3}.

\emph{Examples.} In \Go{en-K1-8}{Chap. I, § 8} we saw that a sequence can be combined with a finite set or a sequence to make a sequence again. This gives the equations (with \(n\) a natural number)
\[\aleph_0+n=\aleph_0+\aleph_0=\aleph_0,\]
the first examples of the differences we said to expect between finite and infinite numbers. The infinite \(\aleph_0\) thus does not increase at all when the finite \(n\) is added to it; but even adding it to itself does not make it any larger. From the further reasoning in the section cited, or by using the associative law, we find also
\[\aleph_0+\aleph_0+\aleph_0=(\aleph_0+\aleph_0)+\aleph_0=\aleph_0+\aleph_0=\aleph_0,\]
and in general
\[\sum_i^{\{1,\ldots,n\}}\aleph_0=\aleph_0+\aleph_0+\ldots+\aleph_0=\aleph_0.\]
But even a \emph{sequence} of sequences or of finite sets \(\supset 0\) gives a sequence again when they are combined. So if we assign to each natural number \(i\) a cardinal number \(\mathfrak{a}_i\) that is either a natural number or \(=\aleph_0\), then
\[\mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots=\aleph_0,\]
for example
\[\begin{aligned} 1+1+1+\ldots&=\aleph_0,\\ 2+2+2+\ldots&=\aleph_0,\\ 1+2+3+\ldots&=\aleph_0,\\ \aleph_0+\aleph_0+\aleph_0+\ldots&=\aleph_0. \end{aligned}\]

\NFolio{53}We define the \emph{product}
\[\gP_i^J\mathfrak{a}_i=\mathfrak{a}_i\mathfrak{a}_k\mathfrak{a}_l\ldots\]
as the cardinality of the product of sets
\[\gP_i^J A_i=A_iA_kA_l\ldots,\]
where \(A_i\) is a set of cardinality \(\mathfrak{a}_i\). Again, the choice of these sets makes no difference.

In particular, \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) is the cardinality of any product\Fn{with an arbitrary two-element argument.} \(AB\), or of the set of ordered pairs \((a,b)\).

The sum \(\sum_i^J\mathfrak{a}_i\) becomes, when all \(\mathfrak{a}_i=\mathfrak{a}\), the product \(\mathfrak{a}\mathfrak{i}\) (\(\mathfrak{i}\) being the cardinality of \(J\)).

For these facts, as for the commutative and associative laws and the distributive law (between sum and product), we content ourselves with recalling the corresponding formulas in \Go{en-K2-3}{Chap. II, § 3}.

We define the \emph{power} \(\mathfrak{a}^{\mathfrak{i}}\) as the cardinality of \(A^J\) when \(A,J\) are of cardinalities \(\mathfrak{a},\mathfrak{i}\) --- the choice of these sets again makes no difference.

If all \(\mathfrak{a}_i=\mathfrak{a}\), the product \(\gP_i^J\mathfrak{a}_i\) becomes the power \(\mathfrak{a}^{\mathfrak{i}}\).

From \Go{en-K2-3}{Chap. II, § 3}, already cited several times, we take the laws of powers:
\[\begin{aligned} \mathfrak{a}^{\mathfrak{b}_1}\cdot\mathfrak{a}^{\mathfrak{b}_2}\ldots&=\mathfrak{a}^{\mathfrak{b}_1+\mathfrak{b}_2+\cdots},\\ (\mathfrak{a}^{\mathfrak{b}})^{\mathfrak{c}}&=\mathfrak{a}^{\mathfrak{b}\mathfrak{c}},\\ \mathfrak{a}_1^{\mathfrak{b}}\cdot\mathfrak{a}_2^{\mathfrak{b}}\ldots&=(\mathfrak{a}_1\mathfrak{a}_2\ldots)^{\mathfrak{b}}. \end{aligned}\]

\emph{Examples.}
\[\begin{aligned} 2\aleph_0&=\aleph_0+\aleph_0=\aleph_0,\\ 3\aleph_0&=\aleph_0+\aleph_0+\aleph_0=\aleph_0,\\ n\aleph_0&=\aleph_0+\aleph_0+\ldots+\aleph_0=\aleph_0 \end{aligned}\]

Turning a double sequence into a single one gives
\[\aleph_0\aleph_0=\aleph_0+\aleph_0+\aleph_0+\ldots=\aleph_0,\]
hence
\[\aleph_0^2=\aleph_0\aleph_0=\aleph_0,\]
and likewise
\[\begin{aligned} \aleph_0^3&=\aleph_0\aleph_0\aleph_0=\aleph_0,\\ \aleph_0^n&=\aleph_0\aleph_0\ldots\aleph_0=\aleph_0. \end{aligned}\]

If \(i\) ranges over the natural numbers, then
\[\gP_i\mathfrak{a}_i=\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\]
is \NFolio{54}the cardinality of the set of all complexes of elements or sequences \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\), with each \(a_i\) ranging over a set \(A_i\) of cardinality \(\mathfrak{a}_i\); if all these cardinalities are equal (\(\mathfrak{a}_i=\mathfrak{a}\)), we get the power
\[\gP_i\mathfrak{a}=\mathfrak{a}\mathfrak{a}\mathfrak{a}\ldots=\mathfrak{a}^{\aleph_0}.\]
For example, \(2^{\aleph_0}\) is the cardinality of the set of all sequences formed from two elements, say the digits \(0,1\); \(10^{\aleph_0}\) is the cardinality of the set of all sequences formed from \(10\) elements, say the digits \(0,\penalty300 1,\penalty300 \ldots,\penalty300 9\), or, if we assign to each such sequence \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\) the decimal fraction
\[0.a_1a_2a_3\ldots=\frac{a_1}{10}+\frac{a_2}{10^2}+\frac{a_3}{10^3}+\ldots,\]
then \(10^{\aleph_0}\) is the cardinality of the set of these decimal fractions, where two decimal fractions are still to be considered different even if they represent the same real number (e.g., \(0.4999\ldots\) and \(0.5000\ldots\)).

The cardinality of the set of all sequences of natural numbers is
\[\aleph_0^{\aleph_0}=\aleph_0\aleph_0\aleph_0\ldots.\]

If \(A\) has cardinality \(\mathfrak{a}\), then the set of all subsets of \(A\) has cardinality \(2^{\mathfrak{a}}\) (\Go{en-K2-2}{Chap. II, § 2}, end).

\UnitStart{K3-4}{2}{§ 4. Inequalities between Cardinalities}{0}
\SecTitle{§ 4. Inequalities between Cardinalities.}
We still know very little about comparing cardinal numbers; we collect the relevant theorems here.

First, it follows directly from the definitions of sum and product that, when the argument is the same,
\[\begin{gathered} \sum_i\mathfrak{a}_i\leqq\sum_i\mathfrak{b}_i,\\ \gP_i\mathfrak{a}_i\leqq\gP_i\mathfrak{b}_i\end{gathered}\]
if, for every \(i\), \(\mathfrak{a}_i\leqq\mathfrak{b}_i\). Even if, for every \(i\), \(\mathfrak{a}_i<\mathfrak{b}_i\), the equality sign cannot be ruled out in these formulas,\Fn{Cf. Theorem IV, however.} as the example for sums (\(i=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\))
\[\sum_i 1=\sum_i 2=\aleph_0\]
shows; we shall see later that \(\gP_i 2=\gP_i 3\) as well (\Go{en-K3-5}{§ 5}, (1)).

In particular,
\[\begin{aligned} \mathfrak{a}&=\mathfrak{a}+0\leqq\mathfrak{a}+\mathfrak{b},\\ \mathfrak{a}&=\mathfrak{a}.1\leqq\mathfrak{a}\mathfrak{b}\quad\text{ for }\quad\mathfrak{b}>0. \end{aligned}\]

A product vanishes only when one of its factors vanishes. For the complex of sets \((A_1,A_2,\ldots)\), if all \(A_i\supset 0\), contains at least one complex of elements \((a_1,a_2,\ldots)\).

\NFolio{55}With the associative law we can also compare sums and products with different arguments. For example,
\[\begin{gathered} \sum_i^{J_1+J_2}\mathfrak{a}_i=\sum_i^{J_1}\mathfrak{a}_i+\sum_i^{J_2}\mathfrak{a}_i\geqq\sum_i^{J_1}\mathfrak{a}_i,\\ \gP_i^{J_1+J_2}\mathfrak{a}_i=\gP_i^{J_1}\mathfrak{a}_i.\gP_i^{J_2}\mathfrak{a}_i\geqq\gP_i^{J_1}\mathfrak{a}_i, \end{gathered}\]
the latter only if, for every element \(i\) of \(J_2\), \(\mathfrak{a}_i>0\).

For powers it follows that
\[\mathfrak{a}^{\mathfrak{i}}\leqq(\mathfrak{a}+\mathfrak{b})^{\mathfrak{i}},\quad \mathfrak{a}^{\mathfrak{i}}\leqq\mathfrak{a}^{\mathfrak{i}+\mathfrak{k}}.\]

We now go on to prove the following theorems:

I. \emph{Every infinite cardinality is \(\geqq\aleph_0\); i.e., every infinite set contains a countable subset.}

For the infinite set \(A\) contains at least one element \(a_1\); the set \(A_1=A-\{a_1\}\) is still infinite and in turn contains an element \(a_2\) different from \(a_1\); the set
\[A_2=A_1-\{a_2\}=A-\{a_1,a_2\}\]
in turn contains an element \(a_3\) different from \(a_1\) and \(a_2\), and so on. Since for every natural number \(n\) the set \(A_n=A-\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\}\) is still infinite and contains a further element \(a_{n+1}\), \(A\) contains the set \(\{a_1,a_2,\ldots\}\), which is equivalent to the set \(\{1,2,\ldots\}\) of natural numbers.\Fn{Compare with this the later proof (\Go{en-K5}{Chap. V}) that every set can be well-ordered.}

In view of I, \(\aleph_0\) can be called the \emph{smallest} infinite cardinality; it is also called the \emph{first cardinality.}

Every infinite subset of a countable set (for example, the set of prime numbers) is countable. For its cardinality is \(\leqq\aleph_0\), but by I also \(\geqq\aleph_0\), so by the equivalence theorem it is \(=\aleph_0\).

By the above, every infinite set \(A\) can be written in the form
\[A=B+C,\]
where \(C=\{c_1,c_2,\ldots\}\) is a countable set. Or, every infinite cardinality \(\mathfrak{a}\) can be written in the form
\[\mathfrak{a}=\mathfrak{b}+\aleph_0.\]
It follows that for every natural number \(n\) we have
\[\mathfrak{a}+n=(\mathfrak{b}+\aleph_0)+n=\mathfrak{b}+(\aleph_0+n)=\mathfrak{b}+\aleph_0=\mathfrak{a},\]
and likewise
\[\mathfrak{a}+\aleph_0=(\mathfrak{b}+\aleph_0)+\aleph_0=\mathfrak{b}+(\aleph_0+\aleph_0)=\mathfrak{b}+\aleph_0=\mathfrak{a};\]
so every infinite cardinal number remains unchanged when we add a finite one or \(\aleph_0\).

\NFolio{56}\emph{Every infinite set is equivalent to a proper subset of itself.} For example, the decomposition above already gives
\[\begin{aligned} A&=B+\{c_1,c_2,c_3,\ldots\}\\ &\sim B+\{c_2,c_3,c_4,\ldots\}\\ &\sim B+\{c_2,c_4,c_6,\ldots\},\end{aligned}\]
and the like. Conversely, a set equivalent to one of its proper subsets is necessarily infinite, i.e., not finite. Following R. Dedekind, equivalence to a proper subset is sometimes taken as the \emph{definition} of infinite sets.

If we remove finitely many elements from an infinite set \(A\), a set equivalent to \(A\) remains. For if
\[\mathfrak{a}=\mathfrak{b}+n,\]
then \(\mathfrak{b}\), like \(\mathfrak{a}\), is infinite, so by the preceding result
\[\mathfrak{b}=\mathfrak{b}+n=\mathfrak{a}.\]

If we remove a countable set from an \emph{uncountable}\Fn{By this we mean an \emph{infinite} set that is not countable.} set \(A\), a set equivalent to \(A\) remains. For if
\[\mathfrak{a}=\mathfrak{b}+\aleph_0,\]
then under our assumptions \(\mathfrak{b}\) is infinite, so
\[\mathfrak{b}=\mathfrak{b}+\aleph_0=\mathfrak{a}.\]

II. \emph{We always have \(2^{\mathfrak{a}}>\mathfrak{a}\), that is, the set of subsets of a set \(A\) is of greater cardinality than \(A\) itself.}

Let \(\mathfrak{A}\) denote the system of subsets of \(A\). To begin with, \(A\) is equivalent to a subsystem of \(\mathfrak{A}\), since each element \(a\) corresponds one-to-one to the subset \(\{a\}\) consisting of this single element \(a\). So in any case \(\mathfrak{a}\leqq 2^{\mathfrak{a}}\).

But we show as follows that \(\mathfrak{a}=2^{\mathfrak{a}}\) cannot hold (so that \(\mathfrak{a}<2^{\mathfrak{a}}\) must hold): if a system \(\mathfrak{A}'\) of subsets is equivalent to \(A\) (\(\mathfrak{A}'\subseteqq\mathfrak{A}\), \(\mathfrak{A}'\sim A\)), then \(\mathfrak{A}'\) cannot be identical with the whole system \(\mathfrak{A}\). In fact, let each element \(a\) correspond one-to-one to a subset \(A_a\), so that these subsets form the system \(\mathfrak{A}'\). The set
\[B=A-\sum_a^A\gD(\{a\},A_a)\]
is then a subset of \(A\) and consists of those elements \(a\) that are not elements of the corresponding set \(A_a\); that is, if \(a\) belongs to \(A_a\), it does not belong to \(B\), and if \(a\) does not belong to \(A_a\), it belongs to \(B\). Consequently, \(B\) is different from every \(A_a\) and does not belong to the system \(\mathfrak{A}'\).

We see, then, that infinite sets are not all \NFolio{57}of the same cardinality; the infinite is not simply the undifferentiated negation of the finite, but, like the finite, is capable of gradation. From an infinite cardinality \(\mathfrak{a}\) (e.g., \(\aleph_0\)) we get successively higher ones by forming
\[\begin{aligned} \mathfrak{a}_1&=2^{\mathfrak{a}}>\mathfrak{a},\\ \mathfrak{a}_2&=2^{\mathfrak{a}_1}>\mathfrak{a}_1,\\ \mathfrak{a}_3&=2^{\mathfrak{a}_2}>\mathfrak{a}_2\text{ and so on}.\end{aligned}\]

Incidentally, the theorem also holds for finite cardinal numbers, for example
\[\begin{aligned} 1&=2^0>0,\\ 2&=2^1>1,\\ 4&=2^2>2,\\ 8&=2^3>3\text{ and so on}.\end{aligned}\]

III. \emph{If \((\mathfrak{a}_i,\mathfrak{a}_k,\ldots)\) is a complex of cardinal numbers in which for each cardinal number \(\mathfrak{a}_i\) there is a larger one \(\mathfrak{a}_k>\mathfrak{a}_i\), then the sum}
\[\sum_i\mathfrak{a}_i\]
\emph{is greater than every number in the complex.}

Indeed,
\[\sum_i\mathfrak{a}_i\geqq\mathfrak{a}_k>\mathfrak{a}_i.\]

The same holds for a \emph{set} of cardinal numbers; such a set therefore never comprises all cardinal numbers, and the totality of all cardinal numbers cannot be considered a set (cf. \Go{en-K1-1}{Chap. I, § 1}).

Thus the process of ascending to ever higher cardinalities never comes to an end. If, for example, starting from a cardinality \(\mathfrak{a}\), we have formed by the method just given the sequence of ascending cardinalities
\[\mathfrak{a}<\mathfrak{a}_1<\mathfrak{a}_2<\ldots,\]
then
\[\mathfrak{b}=\mathfrak{a}+\mathfrak{a}_1+\mathfrak{a}_2+\ldots\]
is a cardinality above all the \(\mathfrak{a}_i\), from which we can again form \(2^{\mathfrak{b}}>\mathfrak{b}\) and so on.

IV. (J. König’s theorem.) \emph{If \((\mathfrak{a}_1,\penalty300 \mathfrak{a}_2,\penalty300 \ldots,\penalty300 \mathfrak{a}_i,\penalty300 \ldots)\) and \((\mathfrak{b}_1,\penalty300 \mathfrak{b}_2,\penalty300 \ldots,\penalty300 \mathfrak{b}_i,\penalty300 \ldots)\) are two complexes of numbers with the same argument and if, for every \(i\), \(\mathfrak{a}_i<\mathfrak{b}_i\), then}
\[\sum_i\mathfrak{a}_i<\gP_i\mathfrak{b}_i.\]

Proof. The sum is the cardinality of a set
\[S=\sum_i A_i=A_1+A_2+\ldots+A_i+\ldots,\]
\NFolio{58}where the \(A_i\) are pairwise disjoint sets of cardinalities \(\mathfrak{a}_i\); the product is the cardinality of a set
\[P=\gP_i B_i=B_1B_2\ldots B_i\ldots,\]
where the \(B_i\) are sets of cardinalities \(\mathfrak{b}_i\). Here \(A_i\) is equivalent to a subset of \(B_i\), and since we can replace the \(A_i\) or the \(B_i\) by equivalent sets, we may assume \(A_i\subset B_i\) and write
\[B_i=A_i+C_i,\]
where \(C_i\supset 0\), since otherwise we would have \(\mathfrak{a}_i=\mathfrak{b}_i\).

The elements of \(P\) are the different complexes of elements
\[p=(b_1,b_2,\ldots,b_i,\ldots),\]
where \(b_i\) is to range over the set \(B_i\).

First, \(S\) is equivalent to a subset of \(P\), so
\[\sum_i\mathfrak{a}_i\leqq\gP_i\mathfrak{b}_i.\]
For if by \(c_i\) we mean a particular fixed element of \(C_i\), while \(a_i\) ranges over all the elements of \(A_i\), the complexes
\[\begin{gathered} (a_1,c_2,c_3,\ldots,c_i,\ldots)\\ (c_1,a_2,c_3,\ldots,c_i,\ldots)\\ \ldots\\ (c_1,c_2,c_3,\ldots,a_i,\ldots)\\ \ldots\end{gathered}\]
form pairwise disjoint sets equivalent to \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_i,\penalty300 \ldots\), respectively; for example, since \(a_1\neq c_1\), \(a_2\neq c_2\), no complex in the first row can coincide with one in the second row. So the set of all these complexes is a subset of \(P\) equivalent to
\[A_1+A_2+\ldots+A_i+\ldots=S.\]

But to see that \(S\sim P\) cannot hold, we argue as before: let \(Q\) be a subset of \(P\) equivalent to \(S\) (\(Q\subseteqq P\), \(Q\sim S\)); then \(Q\) cannot be identical with the whole set \(P\). By the one-to-one relationship between \(S\) and \(Q\), each \(A_i\) corresponds to an equivalent subset \(Q_i\) of \(Q\), and we have
\[Q=Q_1+Q_2+\ldots+Q_i+\ldots.\]

Let \(p=(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_i,\penalty300 \ldots)\) be a complex belonging to \(Q_i\), and let us look in particular at the element \(b_i\) corresponding to the index \(i\). Since \(A_i\sim Q_i\), there corresponds to each element \(a_i\) of \(A_i\) an element \(b_i\) of this kind, and to each element \(a_i'\) of \(A_i\) an element \(b_i'\) in turn, not necessarily different from \(b_i\). As \(p\) ranges over the set \(Q_i\), all these elements \(b_i\) form a set \(D_i\) \NFolio{59}\(\,(\subseteqq B_i\)), whose elements are assigned to the elements \(a_i\) in a single-valued but not necessarily one-to-one way, and whose cardinality therefore satisfies \(\mathfrak{d}_i\leqq\mathfrak{a}_i\). If we now put
\[B_i=D_i+E_i,\]
then \(E_i\supset 0\), since otherwise we would have \(\mathfrak{b}_i\leqq\mathfrak{a}_i\). If, finally, we choose from each set \(E_i\) an arbitrary element \(e_i\), then
\[(e_1,e_2,\ldots,e_i,\ldots)\]
is a complex of elements that does not belong to \(Q_i\), since a complex belonging to \(Q_i\) is of the form
\[(b_1,b_2,\ldots,d_i,\ldots)\]
and \(d_i\neq e_i\). Since this holds for each \(i\), the former complex does not belong to \(Q=\sum_i Q_i\) either, and so \(Q\) is not identical with \(P\).

We can take Theorem II as a special case of this Theorem IV. Indeed,
\[\mathfrak{a}=\sum_a^A 1<\gP_a^A 2=2^{\mathfrak{a}},\]
for example
\[\aleph_0=1+1+1+\ldots<2.2.2.\ldots=2^{\aleph_0}.\]

Another application concerns the sum \(\mathfrak{a}=\mathfrak{a}_1+\mathfrak{a}_2+\ldots\) and the product \(\mathfrak{b}=\mathfrak{a}_1\mathfrak{a}_2\ldots\) of an ascending sequence of cardinalities, where
\[0<\mathfrak{a}_1<\mathfrak{a}_2<\ldots.\]
Here we have
\[\mathfrak{a}_n<\mathfrak{a}_{n+1}<\mathfrak{a},\]
so
\[\begin{aligned} \mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots&<\mathfrak{a}_2\mathfrak{a}_3\mathfrak{a}_4\ldots=1.\mathfrak{a}_2\mathfrak{a}_3\mathfrak{a}_4\ldots\\ &\leqq\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\leqq\mathfrak{a}\mathfrak{a}\mathfrak{a}\ldots, \end{aligned}\]
that is,
\[\mathfrak{a}<\mathfrak{b}\leqq\mathfrak{a}^{\aleph_0}.\]
The sum is thus smaller than the product, and the product is at most equal to the \(\aleph_0\)th power of the sum.

\UnitStart{K3-5}{2}{§ 5. The Cardinalities ℵ₀, 2^ℵ₀, 2^2^ℵ₀}{0}
\SecTitle{§ 5. The Cardinalities \(\aleph_0\), \(2^{\aleph_0}\), \(2^{2^{\aleph_0}}\).}
There is still a little more to say about these most important cardinalities. Since we have already had occasion to use them as examples of general facts, some repetition is unavoidable.

The \emph{first cardinality} \(\aleph_0\), that of countable sets, belongs to every set that can be represented as a sequence, and so also to the sum of two, three, or \(n\) sequences, to a sequence of sequences or double sequence, or to the product of two sequences, the product \NFolio{60}of three or \(n\) sequences. We give a few more examples besides those already mentioned.

The set of \emph{integers}
\[\ldots,-3,-2,-1,0,1,2,3,\ldots\]
is countable, since it can be put in the form of the sequence
\[0,1,-1,2,-2,3,-3,\ldots.\]
Or again: it consists of the set of negative integers (which is equivalent to the set of positive integers), the number \(0\), and the set of positive integers, and thus has cardinality
\[\aleph_0+1+\aleph_0=\aleph_0.\]

The set of \emph{rational numbers} is countable. Consider, for example, the \emph{positive} rational numbers \(p/q\) (\(p,q\) relatively prime natural numbers); they can be written as a sequence by ordering them, say, first by the sum of numerator and denominator, then by numerator, that is, by putting \(p/q\) before \(p'/q'\) if either \(p+q<p'+q'\) or \(p+q=p'+q'\) and \(p<p'\). This gives the sequence
\[\frac{1}{1},\frac{1}{2},\frac{2}{1},\frac{1}{3},\frac{3}{1},\frac{1}{4},\frac{2}{3},\frac{3}{2},\frac{4}{1},\frac{1}{5},\frac{5}{1},\ldots.\]
We can also say: if we let the ordered pair of numbers \((p,q)\) correspond to each rational number \(p/q\), we get an infinite set of pairs of numbers (not all of them, since \(p\) and \(q\) are to be relatively prime). Since the set of \emph{all} pairs has cardinality \(\aleph_0\aleph_0=\aleph_0\), every infinite subset of it likewise has cardinality \(\aleph_0\).

The set of all rational numbers consists of the positive ones, the negative ones, and the number \(0\), and thus again has cardinality \(\aleph_0\).

The set of all rational numbers \(r\) in an interval (\(a\leqq r\leqq b\), with \(a<b\)) is also countable, since it is infinite. For example, we can put the rational numbers between \(0\) and \(1\) into a sequence in a second way, by ordering them first by denominator, then by numerator:
\[\frac{0}{1},\frac{1}{1},\frac{1}{2},\frac{1}{3},\frac{2}{3},\frac{1}{4},\frac{3}{4},\frac{1}{5},\frac{2}{5},\frac{3}{5},\frac{4}{5},\ldots.\]
The equivalence of the set of integers to the far more comprehensive set of rational numbers is one of those facts of set theory that strike us as astonishing, even paradoxical, on first acquaintance: especially when we have the geometric picture before us (the assignment between numbers and points on a straight line) and call to mind, on the one hand, the isolated “integer” points lying at finite distances from one another and, on the other, \NFolio{61}the “rational” points scattered along the whole line like dust of more than microscopic fineness.

The set of \emph{algebraic} numbers is countable, though it in turn comprises infinitely more than the set of rational numbers. Let the (real or complex) algebraic number \(x\) satisfy the equation of the \(n\)th degree
\[x^n+r_1x^{n-1}+r_2x^{n-2}+\ldots+r_{n-1}x+r_n=0,\tag{\(\alpha\)}\]
where \(n\) is a natural number and \(r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n\) are rational numbers. It is called an algebraic number of the \(n\)th degree if it satisfies an equation of the \(n\)th degree and none of lower degree; there can be only one equation of lowest degree of the form above, and it is irreducible, that is, its left-hand side cannot be factored into a product of expressions of the same form of lower degree. If we restrict ourselves, then, to irreducible equations, there is a single equation (\(\alpha\)) for each algebraic number \(x\), and for each equation (\(\alpha\)) there are \(n\) algebraic numbers, its \(n\) distinct roots. Let us now assign to the equation (\(\alpha\)) the complex of rational numbers \((r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n)\). There are \(\aleph_0^n=\aleph_0\) such complexes in all, among them infinitely many, hence again \(\aleph_0\), that correspond to irreducible equations; that is, there are \(\aleph_0\) irreducible equations of the \(n\)th degree and \(n\cdot\aleph_0=\aleph_0\) algebraic numbers of the \(n\)th degree, and so, finally,
\[\sum_n\aleph_0=\aleph_0+\aleph_0+\aleph_0+\ldots=\aleph_0\]
algebraic numbers altogether. The rational numbers are the algebraic numbers of the first degree.

The set of all \emph{finite complexes} that can be formed from the elements of a finite or countable set \(A\) is countable. For the cardinality of the set of complexes \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) with \(n\) elements is \(\mathfrak{a}^n\), where \(\mathfrak{a}\) is the cardinality of \(A\) and hence a natural number or \(\aleph_0\), and the cardinality of the set of all complexes is
\[\sum_n\mathfrak{a}^n=\aleph_0.\]
We can see how to apply this to the preceding examples; if, for instance, we number the \(n\) roots of the irreducible equation (\(\alpha\)) in some way, we can assign to its \(k\)th root the \((n+1)\)-element complex \((r_1,\penalty300 r_2,\penalty300 \ldots,\penalty300 r_n,\penalty300 k)\). This line of thought has often been applied to things outside mathematics as well. From an “alphabet,” that is, a finite set of “letters,” we can form a countable set of finite complexes of letters, that is, “words,” among which there are of course meaningless ones such as abracadabra. If we add further elements to the letters, such as \NFolio{62}punctuation marks, printing spaces, digits, musical notes, and so on, we see that the set of all books, catalogs, symphonies, and operas is countable too, and would remain countable even if we wanted to use countably many signs (but only finitely many for each complex). If, on the other hand, with finitely many signs, we limit the complexes to a maximum number of elements, say by declaring words of more than a hundred letters and books of more than a million words inadmissible, then these sets become finite, and if, with Giordano Bruno, we assume an infinite set of worlds, with inhabitants who talk, write, and make music, then it follows with mathematical certainty that on infinitely many of these worlds the same opera must be performed, with the same libretto and the same names of the composer, the librettist, the members of the orchestra, and the singers.

\emph{The cardinality of the continuum.} We called \(\aleph\) the cardinality of the set of all real numbers or of all points on a straight line.\Fn{We may now follow the practice of analytic geometry and treat real numbers \(x\) and points of a straight line, and likewise ordered pairs of numbers \((x,y)\) and points of a plane, and so on, as synonyms, although strictly speaking it is a matter not of identity but only of equivalence.} Now a function such as \(y=\operatorname{tg}x\), for example, where \(x\) runs through the interval \(-\frac{\pi}{2}<x<\frac{\pi}{2}\) and \(y\) through all real numbers, maps the whole straight line one-to-one onto a finite \emph{segment} (without endpoints), and a slight modification shows that the length of this segment plays no part. Thus every segment, however small, is also, as a point set, of cardinality \(\aleph\), and every point set on the straight line (linear point set) that contains a segment has a cardinality that is both \(\leqq\aleph\) and \(\geqq\aleph\), hence \(=\aleph\).

If we form the sum of a finite set or a sequence\Fn{for example, of all the segments \(n-1<x\leqq n\) (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)), which together make up the half-line \(x>0\).} of pairwise disjoint segments, we accordingly get
\[\begin{aligned} 2\aleph&=\aleph+\aleph=\aleph,\\ n\aleph&=\aleph+\aleph+\ldots+\aleph=\aleph,\\ \aleph_0\aleph&=\aleph+\aleph+\aleph+\ldots=\aleph. \end{aligned}\]

We saw that the set of decimal fractions
\[0.a_1a_2a_3\ldots\]
has cardinality \(10^{\aleph_0}\). Now to each such decimal fraction there corresponds a real number \(x\) in the interval \(0\leqq x\leqq 1\), and conversely to each \NFolio{63}such real number there corresponds one decimal fraction or two (for example, \(\frac{1}{2}=0.4999\ldots\) or \(=0.5000\ldots\)). If \(\aleph'\) is the cardinality of the set of real numbers to which two decimal fractions correspond (incidentally, \(\aleph'=\aleph_0\)), then
\[10^{\aleph_0}=\aleph+\aleph',\]
and this is on the one hand \(\geqq\aleph\) and on the other \(\leqq\aleph+\aleph=\aleph\), so
\[10^{\aleph_0}=\aleph.\]
Since the fact that we have ten fingers obviously has no influence on set theory, we can just as well use dyadic fractions, triadic fractions, and so on, instead of decimal ones, to represent the real numbers, and thus we get
\[\aleph=2^{\aleph_0}=3^{\aleph_0}=\ldots=(n+1)^{\aleph_0}\tag{1}\]
for every natural number \(n\) (whereas \(1^{\aleph_0}=1\)).

This formula (1), which reveals a remarkable connection between \(\aleph_0\) and \(\aleph\), between the first cardinality and that of the continuum, is fundamental to set theory and deserves a close look.

Let us put the representation of real numbers by dyadic fractions, which corresponds to the formula \(\aleph=2^{\aleph_0}\), into a somewhat different form. A dyadic fraction
\[x=\frac{d_1}{2}+\frac{d_2}{4}+\frac{d_3}{8}+\ldots,\quad d_i=0\text{ or }1\]
represents a real number \(x\) (\(0\leqq x\leqq 1\)); conversely, to each such number \(x\) there corresponds one dyadic fraction or two, for example,
\[\frac{1}{2}=\frac{1}{2}+\frac{0}{4}+\frac{0}{8}+\frac{0}{16}+\ldots=\frac{0}{2}+\frac{1}{4}+\frac{1}{8}+\frac{1}{16}+\ldots,\]
just as with decimal fractions. To remove this ambiguity, we agree to allow only dyadic fractions that contain \emph{infinitely many} ones; in the last formula, then, we are to choose the second representation. With this convention, every dyadic fraction now gives a real number \(x\) in the interval
\[0<x\leqq 1,\]
and conversely every such number \(x\) gives a dyadic fraction.

If, in the formula
\[x=\sum_n\frac{d_n}{2^n},\]
we write only the terms for which \(d_n=1\) and leave out the others with \(d_n=0\), we get
\[x=\left(\frac{1}{2}\right)^{p_1}+\left(\frac{1}{2}\right)^{p_2}+\left(\frac{1}{2}\right)^{p_3}+\ldots,\]
\NFolio{64}where \(p_1<p_2<p_3<\ldots\) denotes an ascending sequence of natural numbers. Finally, by putting
\[a_1=p_1,\quad a_2=p_2-p_1,\quad a_3=p_3-p_2,\ldots,\]
we transform this into
\[x=\left(\frac{1}{2}\right)^{a_1}+\left(\frac{1}{2}\right)^{a_1+a_2}+\left(\frac{1}{2}\right)^{a_1+a_2+a_3}+\ldots,\tag{2}\]
where the \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) form a sequence of natural numbers. Since we will often have occasion to use this representation, we will write it a little more briefly as
\[x=[a_1,a_2,a_3,\ldots].\tag{2}\]
So now to each real number \(x\) between \(0\) (excluded) and \(1\) (included) there corresponds one-to-one a sequence of natural numbers \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\), and from the known cardinality of the set of these sequences we get the equation
\[\aleph=\aleph_0^{\aleph_0}.\]

Now the theorem in \Go{en-K3-4}{§ 4}, II gives from (1), first of all,
\[\aleph=2^{\aleph_0}>\aleph_0:\]
\emph{the continuum (the set of real numbers) is not countable.} The real numbers therefore cannot be put into a sequence. To make this important fact clear to ourselves once more, naturally doing no more than varying the basic idea of the proof in \Go{en-K3-4}{§ 4}, II, we will show that for every sequence of real numbers there is another real number different from them all. Let
\[\begin{gathered}a=0.a_1a_2a_3\ldots\\ b=0.b_1b_2b_3\ldots\\ c=0.c_1c_2c_3\ldots\\ \ldots\end{gathered}\]
be a sequence of real numbers in the interval \(0,1\), written, say, as decimal fractions. We can then give, without further ado, a \emph{decimal fraction}
\[x=0.x_1x_2x_3\ldots\]
different from all of these, simply by choosing
\[x_1\neq a_1,\quad x_2\neq b_2,\quad x_3\neq c_3,\ldots;\]
and by avoiding the digits \(0\) and \(9\) we can see to it at the same time that \(x\) differs from \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) in \emph{value} as well.

By the remarks following \Go{en-K3-4}{§ 4}, I, if we remove finitely or countably many real numbers, there still remains a set of cardinality \(\aleph\). If we remove the countable set of rational numbers, what remains is the set of \emph{irrational} numbers; if we remove the countable set \NFolio{65}of (real) algebraic numbers, what remains is the set of \emph{transcendental} numbers. Both sets have cardinality \(\aleph\), and so there are, so to speak, infinitely more irrational numbers than rational ones, and infinitely more transcendental numbers than algebraic ones.

We can also give a simple assignment between the set of all real numbers \(x\) in the interval \(0<x\leqq 1\) and the set of all irrational numbers \(y\) in the same interval \(0<y<1\): to the sequence of natural numbers \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\) we assign, on the one hand, the number \(x\) given by (2) and, on the other, the \emph{continued fraction}
\[y=\cfrac{1}{a_1+\cfrac{1}{a_2+\cfrac{1}{a_3+\ldots}}}.\]

We saw that \(\aleph>\aleph_0\). Many years ago G. Cantor conjectured that \(\aleph\) is the cardinality immediately following \(\aleph_0\), that is, that every uncountable set has cardinality \(\geqq\aleph\). Later we will meet, by a different route, a cardinality that immediately follows \(\aleph_0\), the \emph{second cardinality} \(\aleph_1\). We will then know that \(\aleph\geqq\aleph_1\); Cantor's conjecture, then, is that \(\aleph=\aleph_1\). Proof or disproof of this conjecture, the \emph{continuum problem}, has so far resisted every effort.

Since the points of the plane can be put in one-to-one correspondence with the ordered pairs \((x,y)\) of real numbers, their set has cardinality \(\aleph\aleph=\aleph^2\). In much the same elementary way as we mapped the straight line one-to-one onto a segment (without endpoints), we can also map the plane onto a square, a rectangle, or a circle (that is, onto the interior of these figures), and so we see that every plane point set that contains a square, every \emph{two-dimensional} point set (as we will call it for short, pending a fuller discussion of the concept of dimension), has the same cardinality \(\aleph^2\). But now, by (1) and the laws of powers,
\[\aleph^2=\aleph\aleph=2^{\aleph_0}\cdot 2^{\aleph_0}=2^{\aleph_0+\aleph_0}=2^{\aleph_0}=\aleph;\]
\emph{the plane, then, has just the same cardinality as the straight line}, the square the same as the segment, a two-dimensional point set the same as a one-dimensional one. This discovery of G. Cantor's, likewise highly paradoxical, which seems to overturn the concept of dimension altogether and to do away with the distinction between lines and surfaces, is one we want to see directly \NFolio{66}for ourselves once more, doing nothing more, after all, than translating the abstract formula above back into the corresponding operations on sets.

Using the representation (2), we can directly assign to an ordered pair \(p=(x,y)\) of two real numbers
\[\begin{gathered}x=[a_1,a_2,a_3,\ldots]\\ y=[b_1,b_2,b_3,\ldots]\end{gathered}\]
a third number
\[t=[a_1,b_1,a_2,b_2,a_3,b_3,\ldots],\]
which in this way (because the representation (2) is unique, that is, because the correspondence between \(x\) and the sequence of numbers \(a_1,a_2,\ldots\) is one-to-one) becomes a single-valued function
\[t=F(p)=f(x,y)\]
of \(p\) or of \(x,y\). Conversely, if
\[t=[c_1,c_2,c_3,c_4,\ldots]\]
is given, we get from it
\[\begin{gathered}x=[c_1,c_3,c_5,\ldots]\\ y=[c_2,c_4,c_6,\ldots],\end{gathered}\]
and \(x,y,p\) become single-valued functions of \(t\):
\[p=\Phi(t),\quad x=\varphi(t),\quad y=\psi(t).\]
We have thus established a one-to-one correspondence between the segment
\[0<t\leqq 1\]
and the (half-bordered) square
\[0<x\leqq 1,\quad 0<y\leqq 1.\]
Passing between \(x,y\) and \(t\) is, after all, nothing but passing between a pair of sequences and a single sequence, and so is the concrete interpretation of the formula \(\aleph_0+\aleph_0=\aleph_0\), on which the equation \(\aleph^2=\aleph\) rested. The “functions” that occur here, though, bear very little resemblance to those the reader knows from the elements of analysis, which, after all, would give a “curve” as the point set
\[x=\varphi(t),\quad y=\psi(t),\]
not a surface as here; there is no question of continuity, let alone differentiability, and when we try to picture how they run, intuition fails us.

We will have to come back to these matters in the theory of functions.

\NFolio{67}That space, or the set of complexes of numbers \((x,y,z)\), and more generally \(n\)-dimensional space, or the set of complexes \((x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) of real numbers, likewise has only cardinality \(\aleph\) is now nothing new, given the formula
\[\aleph^n=\aleph\aleph\ldots\aleph=\aleph.\]
But even the set of \emph{sequences} of real numbers
\[(x_1,x_2,x_3,\ldots),\]
or, if we care to put it that way, of points of \(\aleph_0\)-dimensional space, has no greater cardinality, for we have
\[\aleph^{\aleph_0}=\left(2^{\aleph_0}\right)^{\aleph_0}=2^{\aleph_0\aleph_0}=2^{\aleph_0}=\aleph.\]
If we want to verify this too by a one-to-one assignment between the set of those sequences and the set of real numbers \(t\), we again use the representation (2), restricting ourselves to the intervals
\[0<x_n\leqq 1,\quad 0<t\leqq 1.\]
From
\[\begin{gathered}x_1=[a_{11},a_{12},a_{13},\ldots]\\ x_2=[a_{21},a_{22},a_{23},\ldots]\\ x_3=[a_{31},a_{32},a_{33},\ldots]\\ \ldots\end{gathered}\]
we then get, by the earlier \emph{diagonal procedure} (\Go{en-f-18}{p. 18}), which turns a double sequence into a single one,
\[\begin{aligned}t&=[a_{11},a_{12},a_{21},a_{13},a_{22},a_{31},\ldots]\\ &=f(x_1,x_2,x_3,\ldots)\end{aligned}\]
as a single-valued function of the sequence \((x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 \ldots)\), and conversely, from
\[\begin{gathered}t=[c_1,c_2,c_3,c_4,\ldots]:\\ x_1=[c_1,c_2,c_4,\ldots]=\varphi_1(t)\\ x_2=[c_3,c_5,c_8,\ldots]=\varphi_2(t)\\ x_3=[c_6,c_9,c_{13},\ldots]=\varphi_3(t)\\ \ldots,\end{gathered}\]
as single-valued functions of \(t\).

If \(\mathfrak{a}_1,\penalty300 \mathfrak{a}_2,\penalty300 \mathfrak{a}_3,\penalty300 \ldots\) form a sequence of cardinalities lying between \(2\) and \(\aleph\) (\(2\leqq\mathfrak{a}_n\leqq\aleph\)), then
\[\gP\mathfrak{a}_n=\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots=\aleph;\]
for this product is at once \(\geqq 2^{\aleph_0}=\aleph\) and \(\leqq\aleph^{\aleph_0}=\aleph\). The formula still holds if infinitely many \(\mathfrak{a}_n\) lie between \(2\) and \(\aleph\) and the rest are \(=1\). For example,
\[1\cdot 2\cdot 3\cdot 4\ldots=\aleph.\]
\NFolio{68}We note also that \(\aleph\) certainly cannot be the sum of an ascending sequence of cardinalities, for by \Go{en-K3-4}{§ 4}, IV, such a sum \(\mathfrak{a}\) satisfies \(\mathfrak{a}<\mathfrak{a}^{\aleph_0}\), whereas \(\aleph=\aleph^{\aleph_0}\).

\emph{The cardinality \(2^{\aleph}\).} It is again \(>\aleph\). By definition it is the cardinality of the set of all single-valued functions \(f(x)\) of a real variable \(x\) when the function can take two values, for example \(1\) and \(2\). It is also the cardinality of the system of all subsets of a set of cardinality \(\aleph\), for example, of the system of all linear, plane, or spatial point sets.

The set of all real functions of a real variable, so that \(f(x)\) can take all real numbers as values, likewise has only cardinality
\[\aleph^{\aleph}=(2^{\aleph_0})^{\aleph}=2^{\aleph_0\aleph}=2^{\aleph}.\]

The set of systems of functions
\[\begin{gathered}y_1=f_1(x_1,x_2,\ldots,x_m)\\ y_2=f_2(x_1,x_2,\ldots,x_m)\\ \ldots\\ y_n=f_n(x_1,x_2,\ldots,x_m)\end{gathered}\]
also has only this cardinality. For we may take the complexes
\[x=(x_1,x_2,\ldots,x_m),\quad y=(y_1,y_2,\ldots,y_n)\]
as points of an \(m\)- and an \(n\)-dimensional space, respectively; the set of functions \(y=f(x)\) has cardinality \(\aleph^{\aleph}=2^{\aleph}\). The same still holds for countably many real functions of countably many real variables.

Special classes of functions can of course have smaller cardinality. Thus, to anticipate a later result, the set of \emph{continuous} functions \(f(x)\) has only cardinality \(\aleph\). For a continuous function is determined by its values \(f(r)\) at the rational places \(r\). Since the set of all real functions \(f(r)\) (including those that give no continuous function \(f(x)\)) has cardinality \(\aleph^{\aleph_0}=\aleph\), the set of all continuous functions has cardinality \(\leqq\aleph\); on the other hand, it also has cardinality \(\geqq\aleph\), since the continuous functions \(f(x)=\) constans alone form a set of cardinality \(\aleph\), and so, finally, it has cardinality \(\aleph\).

We close this chapter with a list of formulas that brings together all the sums \(\mathfrak{a}+\mathfrak{b}\), products \(\mathfrak{a}\mathfrak{b}\), and powers \(\mathfrak{a}^{\mathfrak{b}}\) that can be formed from a natural number \(n\), from \(\aleph_0\), and from \(\aleph\), except for combinations of two natural numbers. \NFolio{69}\[1^{\aleph_0}=1^{\aleph}=1.\tag{\(\alpha\)}\]
\[n+\aleph_0=n\cdot\aleph_0=\aleph_0^n=\aleph_0+\aleph_0=\aleph_0\cdot\aleph_0=\aleph_0.\tag{\(\beta\)}\]
\[\begin{aligned}(n+1)^{\aleph_0}&=\aleph_0^{\aleph_0}=n+\aleph=n\cdot\aleph=\aleph^n\\ &=\aleph_0+\aleph=\aleph_0\cdot\aleph=\aleph^{\aleph_0}\\ &=\aleph+\aleph=\aleph\cdot\aleph=\aleph.\end{aligned}\tag{\(\gamma\)}\]
\[(n+1)^{\aleph}=\aleph_0^{\aleph}=\aleph^{\aleph}=2^{\aleph}.\tag{\(\delta\)}\]
Any of these formulas that have not yet occurred are easy to prove using the equivalence theorem.

\UnitStart{K4}{1}{Chap. IV. Ordered Sets. Order Types}{1}
\ChapNo{Fourth Chapter.}
\ChapTitle{Ordered Sets. Order Types.}
\UnitStart{K4-1}{2}{§ 1. Order}{2}
\SecTitle{§ 1. Order.}
Our aim of \emph{counting} infinite sets too is one we have so far achieved only very imperfectly. We have, it is true, assigned a cardinality or cardinal number to every set, but we are not yet sure that two different cardinalities are always comparable, that one is the larger and the other the smaller. Moreover, counting a finite set is more than merely establishing the final result, that the set consists of so many things: in the act of counting we assign numerals or number words to the elements themselves. This is where the two meanings of number come in: as an \emph{ordinal number}, or the number given to an element, and as a \emph{cardinal number}, or the stock of elements of a set; as we count \(1,\penalty300 2,\penalty300 3,\penalty300 4,\penalty300 5\), we name the individual objects, and the result is that we find the set consists of \(5\) objects. In both respects we still lack for infinite sets an instrument such as the \emph{sequence of natural numbers} provides for finite ones: a system of signs in a fixed order, signs with which to name the elements of a set and whose arrangement lets us distinguish not only, in one set, the earlier element from the later, but also, among different sets, the smaller from the larger.

We will have to go step by step in trying to put these remarks on the process of counting to use for infinite sets, and note first of all that counting is a form of \NFolio{70}ordering, an operation by which, of two distinct elements, one is placed \emph{before} the other and the other after it.

This process of ordering can now be carried over directly to arbitrary sets. We order a set by giving a rule that specifies which of two distinct elements, \(a\) and \(b\), is the earlier and which the later. If \(a\) is to be the earlier and \(b\) the later, we write
\[a<b\quad\text{ or }\quad b>a;\]
we read this as “\(a\) before \(b\),” “\(b\) after \(a\),” but see no need for any signs other than the usual ones for less than and greater than. If, conversely, \(b\) is the earlier element and \(a\) the later, we must write
\[b<a\quad\text{ or }\quad a>b.\]
But there is still an important requirement: if \(a\) stands before \(b\) and \(b\) before \(c\), then \(a\) must also stand before \(c\), so
\[\text{from }a<b,b<c\text{ it follows that }a<c.\]
The sign \(<\) (and likewise \(>\)) must, as we say, obey the \emph{transitive} law.

How can we give such a rule for ordering? Well, this is nothing new to us at all, but falls under our general \emph{concept of a function}. On the one side we have the set of ordered pairs
\[p=(a,b)\]
formed from two distinct elements (\(a\neq b\)) of a set, so that \(p\) differs from the reversed pair
\[p^*=(b,a);\]
on the other side we have a set consisting of two elements, which this time are denoted, in what may seem an odd way, by \(<\) and \(>\). We now form a single-valued function \(f(p)\) that is to take one of the “values” \(<\) or \(>\), except that for brevity we write
\[\begin{gathered}\text{instead of }f(p)=<\quad :\quad a<b,\\ \text{instead of }f(p)=>\quad :\quad a>b,\end{gathered}\]
and that \(f(p)\) is not entirely arbitrary: \(f(p^*)\) must always have the value other than that of \(f(p)\), so \(f(p^*)\neq f(p)\), and the transitive law must hold as well: if \(p=(a,b)\), \(q=(b,c)\), \(r=(a,c)\) and \(f(p)=f(q)\), then \(f(p)=f(r)\) too.

This becomes clearer still if we recall that a two-valued function determines a decomposition of its argument into two complementary subsets, and conversely. We then have \NFolio{71}simply this: let a set \(P\) of ordered pairs and its complement \(P^*\) be given in such a way that \(P+P^*\) is the set of all ordered pairs (formed from distinct elements of the set \(A\)). These sets are to have the following specific properties:

(\(\alpha\)) of two pairs \(p,p^*\) that are reverses of each other, one belongs to \(P\) and the other to \(P^*\),

(\(\beta\)) if \(p=(a,b)\) and \(q=(b,c)\) belong to \(P\), so does \(r=(a,c)\).

If we then express the fact that \(p=(a,b)\) belongs to \(P\) or to \(P^*\) by writing
\[a<b\quad\text{ or }\quad a>b,\]
then \(P\) determines an order on the set \(A\), just as conversely every order determines the set \(P\) of pairs \((a,b)\) for which \(a<b\) holds, and so the other set \(P^*\) as well, and satisfies the conditions (\(\alpha\)), (\(\beta\)). Let us call \(P\) the \emph{ordering set of pairs} for the ordered set \(A\). To give a very simple example: if we form the following sets from the pairs of the set \(\{a,b,c\}\),
\[\begin{aligned}P&:(a,b),(b,c),(a,c)\\ P^*&:(b,a),(c,b),(c,a),\end{aligned}\]
then our requirements (\(\alpha\)), (\(\beta\)) are met and the order \(a<b<c\) is defined.

In this and the next two chapters we denote \emph{ordered} sets by capital Latin letters; by the equation \(A=A'\) we then mean not merely, as before, that the two sets have the same elements, but also that they have the same order, that is, that the ordering sets of pairs \(P,P'\) are identical.

As we see, the set \(P^*\) satisfies exactly the same conditions as \(P\). If we take it instead of \(P\) as the ordering set of pairs, we get the set \(A^*\) with the \emph{reverse} order of \(A\); for if in \(A\) we have \(a<b\), then in \(A^*\) we have \(a>b\).

The order of a set has nothing to do with time, magnitude, and so on, even if we use such temporal or spatial-sounding prepositions as “before” and “after”; it can be fixed arbitrarily. Even sets that we usually think of as being in a fixed, “natural” order can be reordered at will. We give some examples of orderings of the set of natural numbers. For brevity (as we will often do) we indicate the order simply by the order in which we write the elements, so that, when \(a<b\), \(a\) stands to the left of \(b\); the accompanying signs \(\omega\) and so on will be explained later:
\[\begin{array}{ll}(\omega)&1\quad 2\quad 3\quad 4\quad\ldots\\ (\omega^*)&\ldots\quad 4\quad 3\quad 2\quad 1\end{array}\]
\NFolio{72}\[\begin{array}{ll}(\omega+\omega)&1\quad 3\quad 5\quad 7\quad\ldots\quad 2\quad 4\quad 6\quad 8\quad\ldots\\ (\omega+\omega^*)&1\quad 3\quad 5\quad 7\quad\ldots\quad\ldots\quad 8\quad 6\quad 4\quad 2\\ (\omega^*+\omega)&\ldots\quad 8\quad 6\quad 4\quad 2\quad 1\quad 3\quad 5\quad 7\quad\ldots\\ (\omega\omega)&1\quad 2\quad 4\quad\ldots\quad 3\quad 5\quad 8\quad\ldots\quad 6\quad 9\quad 13\quad\ldots.\end{array}\]
First the numbers stand in their “natural” order, then in reverse; in the third line the odds precede the evens, both in their natural order; in the fourth and fifth lines the odd numbers are in their natural order and the even numbers in reverse, the odds before the evens in one case and the other way around in the other. The last line was formed by using the familiar diagonal procedure to put the sequence of numbers into a double sequence
\[\begin{array}{rrrrrr}1&2&4&7&11&\ldots\\ 3&5&8&12&\ldots&\\ 6&9&13&\ldots&&\\ 10&14&\ldots&&&\\ 15&\ldots&&&&\\ \ldots&&&&&\end{array}\]
and ordering the elements of each row from left to right and the rows themselves from top to bottom.\Fn{For example, we could just as well order the real numbers, instead of in their natural order, so that every rational number comes \emph{before} every irrational one, while the rational numbers among themselves and the irrational numbers among themselves are in their natural order.}

We would also point out a third definition of order, again somewhat different in form. The set \(P\) of pairs determines (\Go{en-K2-4}{Chap. II, § 4}) the set \(F(a)\) of elements \(b\) that occur as second elements paired with the first element \(a\); or, in other words, the set \(F(a)\) of elements of \(A\) that are \(>a\). Conversely, assigning a subset \(F(a)\) of \(A\) to each element \(a\) defines an order under suitable conditions, and it is enough to give the following rule:

If \(b\) is an element of \(F(a)\), then \(F(b)\) is a proper subset of \(F(a)\); for \(a\neq b\) either \(b\) is an element of \(F(a)\) or \(a\) is an element of \(F(b)\).

If we then express the fact that \(b\) is an element of \(F(a)\) by \(a<b\), it follows that for \(a\neq b\) either \(a<b\) and \(F(b)\subset F(a)\), or \(b<a\) and \(F(a)\subset F(b)\), so the two cases exclude each other. If \(a<b,b<c\), then \(c\) is an element of \(F(b)\subset F(a)\), hence also an element of \(F(a)\), and therefore \(a<c\). The system of sets \(F(a)\) thus defines an order on the set \(A\).

Two ordered sets \(A,B\) are called \emph{similarly ordered} or \emph{similar}, in symbols
\[A\simeq B\quad\text{ or }\quad B\simeq A,\]
\NFolio{73}if there is a one-to-one correspondence \(b=f(a)\), \(a=\varphi(b)\) between them in which the order of corresponding elements is the same, that is, if along with \(a<a'\) we have \(f(a)<f(a')\).

For example, the two sequences of numbers taken in their natural order
\[1\quad 2\quad 3\quad 4\quad\ldots\quad\text{ and }\quad 2\quad 3\quad 4\quad 5\quad\ldots\]
are similar, since to each number \(a\) of the first we can assign the number \(b=a+1=f(a)\) of the second.

If \(A\simeq B\), \(B\simeq C\), then \(A\simeq C\) as well.

We call what similar sets have in common the \emph{order type}, just as we called what equivalent sets have in common the cardinality. That is, we assign to each set \(A\) a sign \(\alpha\) in such a way that the same sign corresponds to similar sets and only to such sets, so that along with \(A\simeq B\) we also have \(\alpha=\beta\), and conversely along with \(\alpha=\beta\) we also have \(A\simeq B\). This sign \(\alpha\) is called the order type (or type) of the set \(A\).

Similarity implies equivalence, but not conversely; from \(A\simeq B\) it follows that \(A\sim B\), and from \(\alpha=\beta\) that \(\mathfrak{a}=\mathfrak{b}\). We may therefore also say that a type \(\alpha\) has cardinality \(\mathfrak{a}\).

If \(A\) has type \(\alpha\), the set \(A^*\) with the reverse order is to have type \(\alpha^*\).

A finite set of \(n\) elements (\(n>1\)) can be ordered in various ways, but all the ordered sets that arise in this way are similar to one another. In any arrangement there must be a first element that stands \emph{before} all the others; for in a set with no first element there is an earlier one for every element, so the set contains a descending sequence \(a_1>a_2>a_3>\ldots\) and is therefore infinite. Thus in a finite ordered set \(A\) there is a first element \(a_1\), in \(A-\{a_1\}\) again a first element \(a_2\), and so on; that is, \(A\) appears in the arrangement \(a_1<a_2<\ldots<a_n\) and is similar to the set of natural numbers \(1,\penalty300 2,\penalty300 \ldots,\penalty300 n\) taken in their natural order. We denote the type of this set of numbers by \(n\), so that every ordered set of \(n\) elements has type \(n\). There is no harm in denoting the cardinal number and the order type in the same way here.\Fn{If infinite sets occur in an equation, in which case we distinguish between cardinality and type, we can tell from this very distinction whether the equation is meant to be between types or between cardinalities, for example,
\[1+1+1+\ldots=\omega,\quad 1+1+1+\ldots=\aleph_0.\]
If only finite sets occur, it makes no difference whether we take the numbers to be types or cardinalities.} --- A set with a single element, which therefore, \NFolio{74}depending on how we look at it, either cannot be ordered for lack of pairs or is eo ipso already ordered, is to have type \(1\), and the empty set type \(0\).

We denote the type of the set of natural numbers in its natural order by \(\omega\), and so in reverse order by \(\omega^*\).

In contrast to finite sets, every infinite set can be ordered so as to give several (infinitely many) sets of different types. For example, besides the arrangements already given above, the sequence of natural numbers admits the following ones, alongside which we again put the type symbols to be explained later:
\[\begin{array}{ll}(\omega)&1\quad 2\quad 3\quad 4\quad\ldots\\ (\omega+1)&2\quad 3\quad 4\quad 5\quad\ldots\quad 1\\ (\omega+2)&3\quad 4\quad 5\quad 6\quad\ldots\quad 1\quad 2\\ (\omega+3)&4\quad 5\quad 6\quad 7\quad\ldots\quad 1\quad 2\quad 3\\ \ldots&.\end{array}\]
In the first arrangement there is no element that is not followed by infinitely many others; in the second there is one such element (\(1\)), in the third two (\(1,2\)), in the fourth three (\(1,2,3\)), and so on; all these types are therefore different. For an arbitrary infinite set we can argue similarly.

\UnitStart{K4-2}{2}{§ 2. Operations on Ordered Sets}{0}
\SecTitle{§ 2. Operations on Ordered Sets.}
The ordered set \(A\) also imposes a definite order on all its subsets \(A'\), namely the order the elements of \(A'\) have as elements of \(A\), or the order we get by selecting from the ordering set of pairs \(P\) the set \(P'\) of those pairs that consist only of elements of \(A'\). In this sense we can also speak of the ordered sum and ordered intersection
\[S=\gS(A_1,A_2,\ldots),\quad D=\gD(A_1,A_2,\ldots)\]
of ordered sets \(A_i\), provided all these sets are subsets of an ordered set \(A\).

An infinite set can be not only equivalent but also similar to a proper subset. For example, the sequence of numbers \(1\quad 2\quad 3\quad 4\quad\ldots\) in its natural order is similar to the set of squares \(1\quad 4\quad 9\quad 16\quad\ldots\). The set of all real numbers in its natural order is similar to the set of positive numbers or to the set of real numbers in an interval without endpoints, as the functions
\[\begin{aligned}y&=\log x\quad(x>0)\\ y&=\operatorname{tg}x\quad\left(-\frac{\pi}{2}<x<\frac{\pi}{2}\right)\end{aligned}\]
show.

\NFolio{75}If, on the other hand, we have two ordered sets \(A,B\) that we do not yet know to be subsets of an encompassing ordered set, it is in general impossible to define the ordered sets
\[S=\gS(A,B)\quad\text{ and }\quad D=\gD(A,B).\]
Only if the ordering that \(D\) receives as a subset of \(A\) agrees with the one it receives from \(B\) is \(D\) uniquely defined as an ordered set in this way; and only then can we also order \(S\), though in general in various ways, so that \(A\) and \(B\), as subsets of \(S\), receive precisely the order they already had.

Let us restrict ourselves to the case \(D=0\) and single out one particular ordering of \(S\) from among those still possible.

By the \emph{sum} \(A+B\) of two disjoint ordered sets we mean the sum of the two sets \(A,B\) in the order we get when we put every element \(a\) before every element \(b\), but leave the order among the elements \(a\) and among the elements \(b\) as it was.

In other words, we combine the ordering sets of pairs of \(A\) and \(B\) and add the set of pairs \((a,b)\). We see at once that if \(A\simeq A'\), \(B\simeq B'\), and if \(A\) is disjoint from \(B\) and \(A'\) from \(B'\), then
\[A+B\simeq A'+B'.\]
This justifies defining the sum \(\alpha+\beta\) of two types as the type of the sum \(A+B\), where \(A,B\) are two disjoint sets of types \(\alpha,\beta\).

\emph{Here the commutative law no longer holds}; the ordered sets \(B+A\) and \(A+B\), though composed of the same elements if taken simply as sets, are different and in general not even similar (\(\beta+\alpha\neq\alpha+\beta\)).

We go straight on to define a sum with an arbitrary argument. We assign to the elements \(i\) of an \emph{ordered} set \(J\) \emph{pairwise disjoint} ordered sets \(A_i\), and then by the \emph{sum}
\[S=\sum_i^J A_i\]
we mean the sum of the sets \(A_i\) in the following arrangement: two elements of \(A_i\) keep in \(S\) the order they had in \(A_i\); but for an element \(a_i\) of \(A_i\) and an element \(a_k\) of \(A_k\) (\(i\neq k\)) we have
\[a_i\lessgtr a_k\text{ in }S,\text{ according as }i\lessgtr k\text{ in }J.\]
The ordering set of pairs of \(S\) is thus formed by combining \NFolio{76}all the ordering sets of pairs of the \(A_i\) and adding the pairs \((a_i,a_k)\) for \(i<k\).

Here the \emph{associative law} holds again: for
\[J=\sum_m^M J_m\]
we have
\[\sum_i^J A_i=\sum_m^M\sum_i^{J_m}A_i.\]
Indeed, if we denote the left and right sides of the last formula by \(L\) and \(R\), we already know that the two sets have the same elements. To see that their order is identical as well, we distinguish the following cases for two distinct elements \(a,b\):

(1) They belong to the same set \(A_i\): their order in \(L\) and \(R\) is then the same as in \(A_i\).

(2) They belong to different sets \(A_i\), with \(a\) in \(A_i\) and \(b\) in \(A_k\). The order of \(a,b\) in \(L\) is the same as that of \(i,k\) in \(J\). This case divides into two subcases:

(21) The indices \(i,k\) belong to the same set \(J_m\). The order of \(a,b\) in \(R\) is the same as that of \(i,k\) in \(J_m\), and that is also the order of \(i,k\) in \(J\).

(22) The indices \(i,k\) belong to different sets \(J_m\), with \(i\) in \(J_m\) and \(k\) in \(J_n\). The order of \(a,b\) in \(R\) is the same as that of \(m,n\) in \(M\), and hence the same as that of \(i,k\) in \(J\).

Special cases of the associative law are
\[A+(B+C)=(A+B)+C=A+B+C.\]

No \emph{commutative} law holds; even if we keep the assignment of the \(A_i\) to the \(i\) and merely form from \(J\) another set \(J'\) with the same elements in a different order, the ordered sets
\[\sum_i^J A_i\text{ and }\sum_i^{J'}A_i\]
are different and in general not similar. We may replace \(J\) only by a \emph{similar} set \(K\): if \(i=\varphi(k)\) denotes a one-to-one, similar mapping of \(J\) onto \(K\), and we assign to the element \(k\) the set \(B_k=A_{\varphi(k)}\), then
\[\sum_k^K B_k=\sum_i^J A_i.\]
Moreover, the sum
\[\sum_i^J A_i\]
becomes a \emph{similar} sum if we replace the \(A_i\) by \emph{similar}, again pairwise disjoint \NFolio{77}sets; this justifies defining the sum of types
\[\sum_i^J\alpha_i\]
as the type of the sum of sets
\[\sum_i^J A_i,\]
where the \(A_i\) are pairwise disjoint sets of type \(\alpha_i\).

If we want to single out some indices in
\[\sum_i^J A_i\]
and accordingly write the sum using plus signs, the convention of writing from left to right is to govern the order of the indices in \(J\) as well as that of the summands; thus, to express that \(i<k<l\), we would write:
\[\begin{gathered}J=\{\ldots,i,\ldots,k,\ldots,l,\ldots\},\\ \sum_i^J A_i=\ldots+A_i+\ldots+A_k+\ldots+A_l+\ldots.\end{gathered}\]
The dots indicate that there may be further elements before \(i\), between \(i\) and \(k\), and so on; the absence of such dots would thus indicate, for example, that \(i\) is the first element of \(J\), that \(k\) immediately follows \(i\), and so on.

\emph{Examples.} \(\omega\) was the type of the set of natural numbers in their natural order. If we put an element \(0\) before it, we get the type \(1+\omega\) of the set \(\{0,\penalty300 1,\penalty300 2,\penalty300 \ldots\}\), which, however, is similar to the sequence of natural numbers. So we have
\[1+\omega=\omega\]
and likewise, by the associative law, for example,
\[\begin{gathered}2+\omega=(1+1)+\omega=1+(1+\omega)=1+\omega=\omega,\\ n+\omega=\omega.\end{gathered}\]
If instead we put an element after the sequence of numbers, we get the type \(\omega+1\) of the set \(\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 0\}\), which has a last element and is therefore not similar to the sequence of numbers; so \(\omega+1\neq\omega\) and
\[\omega+1\neq 1+\omega,\]
which illustrates the failure of the commutative law. The ordered sets on \Go{en-f-74}{p. 74} of types \(\omega,\penalty300 \omega+1,\penalty300 \omega+2,\penalty300 \omega+3,\penalty300 \ldots\) are all different. On \Go{en-f-71}{pp. 71}, 72 we gave sets of types \(\omega,\penalty300 \omega^*,\penalty300 \omega+\omega,\penalty300 \omega+\omega^*,\penalty300 \omega^*+\omega\) which, as one readily sees, are likewise \NFolio{78}different from one another and from the types \(\omega+n\). \(\omega^*+\omega\) is the type of the sequence of integers
\[\ldots,-3,-2,-1,0,1,2,3,\ldots\]
in their natural order.

If we assign to each natural number \(i\) a natural number \(\alpha_i\), then
\[\sum_i\alpha_i=\alpha_1+\alpha_2+\alpha_3+\ldots=\omega;\]
for as the sets \(A_i\) we can take the following sets of natural numbers:
\[\begin{aligned}A_1&=\{1,\ldots,\alpha_1\}\\ A_2&=\{\alpha_1+1,\ldots,\alpha_1+\alpha_2\}\\ A_3&=\{\alpha_1+\alpha_2+1,\ldots,\alpha_1+\alpha_2+\alpha_3\}\\ &\ldots,\end{aligned}\]
so that \(\sum_i A_i\) is simply the sequence of natural numbers. For example,
\[\begin{gathered}1+1+1+\ldots=\omega,\\ 2+2+2+\ldots=\omega,\\ 1+2+3+\ldots=\omega.\end{gathered}\]

\emph{Products of finitely many factors.} What we defined as the product of two sets \(A,B\) was in essence\Fn{Strictly speaking, we had to specify an assignment to an argument with two elements, say \(\{1,2\}\); we took this assignment to be expressed by the order in which we wrote the elements.} the set of ordered pairs \((a,b)\), where \(a\) runs through the set \(A\) and \(b\) through the set \(B\). To order the product when the sets are ordered, we can use a procedure that has aptly been called the \emph{lexicographic} arrangement. The order of words in a dictionary is, after all, that we order them first by the alphabetical order of their first letters, if these agree by the order of the second letters, if these agree too by the order of the third letters, and so on. Applying this to our pairs \((a,b)\), in which \(a\) is the first and \(b\) the second element, we define the order by putting
\[(a,b)<(a',b')\]
if either
\[a<a'\text{ in }A\]
or
\[a=a',\quad b<b'\text{ in }B.\]
We denote the product ordered in this way by \(BA\); it must be distinguished from the set \(AB\) of lexicographically ordered pairs \((b,a)\), to which it is equivalent, but in general not \NFolio{79}similar.\Fn{The order of the factors is of course a matter of convention; G. Cantor himself changed his notation, and we have followed his second usage, which has also been fairly generally accepted elsewhere. It would, incidentally, also be possible to define \(AB\) as the ordered set of pairs \((a,b)\), but they would then have to be ordered “antilexicographically,” not by the first but by the last element at which they differ, that is, so that \((a,b)<(a',b')\) if either \(b<b'\) or \(b=b'\), \(a<a'\). This modification would be less convenient for the later extension of the concept of a product.} So the commutative law does not hold for multiplication of ordered sets either. If we replace \(A,B\) by \emph{similar} sets \(A',B'\), then the product \(BA\) also becomes a \emph{similar} product \(B'A'\). This justifies defining the product \(\beta\alpha\) of two types as the type of the product \(BA\), where \(A,B\) are any two sets of types \(\alpha,\beta\).

If \(P\) is any set of ordered pairs \((a,b)\), where \(a\) runs through a set \(A\) and, for fixed \(a\), \(b\) runs through a set \(B_a\), then, provided \(A\) and each \(B_a\) are ordered, we can also order the set \(P\) lexicographically.\Fn{The various \(B_a\) need not belong to one and the same ordered set.} If \(P_a\) is the set of pairs with \(a\) fixed, then obviously
\[P=\sum_a^A P_a,\quad P_a\simeq B_a.\]
If all \(B_a=B\), then \(P=BA\); if we denote the types of \(A,B\) by \(\alpha,\beta\), then
\[\sum_a^A\beta=\beta\alpha:\]
the sum of equal summands \(\beta\), over an argument of type \(\alpha\), gives the product \(\beta\alpha\). This relation between sum and product is useful in remembering what the order of the factors in a product means: we get \(\beta\alpha\) by putting a set of type \(\beta\) in place of every element of \(A\), by “inserting \(\beta\) into \(\alpha\).”

For the set \(P\) defined above, the associative law for sums gives
\[\sum_a^A P_a=\sum_i^J\sum_a^{A_i}P_a,\text{ if }A=\sum_i^J A_i,\]
and in particular, if all \(B_a=B\) are equal,
\[BA=\sum_i^J BA_i\]
or
\[B\sum_i^J A_i=\sum_i^J BA_i.\]
\NFolio{80}A product whose \emph{last} (second) factor is a sum can thus be expanded into a sum of products: that is the part of the \emph{distributive} law between sum and product that still holds for ordered sets. In particular,
\[B(A_1+A_2)=BA_1+BA_2.\]
The sets \((B_1+B_2)A\) and \(B_1A+B_2A\), on the other hand, are indeed identical as unordered sets, but different as ordered sets and in general not similar (for this as well as for the failure of the commutative law, cf. the examples below).

We likewise define the product of finitely many factors.\Fn{Even if we had a \emph{sequence} of sets, the lexicographic procedure would still apply. We put off this case, however, until we develop the general concept of a product (\Go{en-K6-3}{Chap. VI, § 3}).} We assign to the numbers \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\) the sets \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\), thus forming a complex of sets \((A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m)\), and order the set of corresponding complexes of elements \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) lexicographically, that is,
\[(a_1,a_2,\ldots,a_m)<(b_1,b_2,\ldots,b_m)\]
if either
\[a_1<b_1\text{ in }A_1,\]
or
\[a_1=b_1,\quad a_2<b_2\text{ in }A_2,\]
or
\[a_1=b_1,\quad a_2=b_2,\quad a_3<b_3\text{ in }A_3\text{ and so on}.\]
Another expression that captures the nature of this arrangement is ordering by the first elements that differ, or \emph{by first differences}.

We denote the product \(\gP A_i\) ordered in this way by
\[A_mA_{m-1}\cdots A_2A_1\]
and its type, which depends only on the types \(\alpha_i\) of the sets \(A_i\), by
\[\alpha_m\alpha_{m-1}\cdots\alpha_2\alpha_1.\]
The commutative law does not hold, but the \emph{associative} law does; we can restrict ourselves to a special case from which the general formula can be derived, since there are only finitely many factors. Namely,
\[(CB)A\simeq C(BA)\simeq CBA\]
and hence
\[(\gamma\beta)\alpha=\gamma(\beta\alpha)=\gamma\beta\alpha;\]
for the complex \((a,b,c)\), the ordered pair \((p,\penalty300 c)=\left((a,\penalty300 b),\penalty300 c\right)\), whose first element is itself an ordered pair \(p=(a,b)\), and the \NFolio{81}ordered pair \((a,\penalty300 q)=\left(a,\penalty300 (b,\penalty300 c)\right)\) correspond one-to-one, and the lexicographic arrangement is the same in all three cases when \(a,\penalty300 b,\penalty300 c,\penalty300 p,\penalty300 q\) run through the sets \(A,\penalty300 B,\penalty300 C,\penalty300 BA,\penalty300 CB\) respectively.

The \emph{distributive} law again lets us expand only the \emph{last factor}, for example,
\[CB\sum_i^J A_i=\sum_i^J CBA_i.\]
We add the formulas, which are easy to see, for the \emph{reversal} of a sum or a product. We have
\[\left(\sum_i^J A_i\right)^*=\sum_i^{J^*}A_i^*,\]
for example,
\[(A_1+A_2)^*=A_2^*+A_1^*,\]
and
\[\begin{gathered}(BA)^*=B^*A^*,\\ (CBA)^*=C^*B^*A^*\quad\text{ and so on}.\end{gathered}\]
For the sum, then, we must reverse not only the summands but also the argument, that is, the order of the summands; for the product we reverse only the factors, not their order.

By the definitions we have given for sum and product of cardinalities on the one hand and of order types on the other, the type \(\sum_i\alpha_i\) has cardinality \(\sum_i\mathfrak{a}_i\) if \(\mathfrak{a}_i\) is the cardinality of the type \(\alpha_i\), and the product \(\beta\alpha\) has cardinality \(\mathfrak{b}\mathfrak{a}=\mathfrak{a}\mathfrak{b}\) if \(\mathfrak{a},\mathfrak{b}\) are the cardinalities of the types \(\alpha,\beta\).

We cannot yet define the ordered product for a general argument; that must wait until later, as must the definition of a \emph{power} with an arbitrary ordered base and an ordered exponent. There is of course no objection, though, to writing \(\alpha\alpha=\alpha^2\), \(\alpha\alpha\alpha=\alpha^3\), and so on, even now.

\emph{Examples.} We have
\[\begin{aligned}2\omega&=2+2+2+\ldots=\omega,\\ \omega 2&=\omega+\omega.\end{aligned}\]
For if \(A=\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots\}\) is the sequence of natural numbers of type \(\omega\), and \(B=\{1,2\}\) a set of two elements and hence of type \(2\), then \(\beta\alpha=2\omega\) is the type of the lexicographically ordered set of pairs \((a,b)\), whereas \(\alpha\beta=\omega 2\) is the type of the lexicographically ordered \NFolio{82}set of pairs \((b,a)\). The first set \(BA\) consists of the pairs
\[(1,1)(1,2)(2,1)(2,2)(3,1)(3,2)\ldots\]
in the order given here (from left to right), the second set \(AB\) of the pairs
\[(1,1)(1,2)(1,3)\ldots(2,1)(2,2)(2,3)\ldots.\]
The first set is similar to the sequence of natural numbers, the second is not, so
\[2\omega\neq\omega 2\]
(failure of the commutative law). From this very fact it also follows that
\[(1+1)\omega=2\omega=\omega\neq\omega+\omega=1\omega+1\omega,\]
an example of the failure of the distributive law for the first factor.

Likewise, for every natural number \(n\),
\[\begin{aligned}n\omega&=n+n+n+\ldots=\omega,\\ \omega n&=\omega+\omega+\ldots+\omega,\end{aligned}\]
and the types \(\omega n\) are all different, since a set of type \(\omega n\) has exactly \(n\) elements \emph{without an immediate predecessor} (\Go{en-K4-3}{§ 3}).

The type
\[\omega^2=\omega\omega=\omega+\omega+\omega+\ldots\]
is that of the lexicographically ordered set of pairs
\[(1,1)(1,2)(1,3)\ldots(2,1)(2,2)(2,3)\ldots(3,1)(3,2)(3,3)\ldots\ldots,\]
and so that of a sequence (of type \(\omega\)) of sequences of type \(\omega\). The last set in the list on \Go{en-f-72}{p. 72} is another set of this type.

Again, for example,
\[\omega+\omega^2=\omega(1+\omega)=\omega\omega=\omega^2,\]
whereas
\[\omega^2+\omega=\omega(\omega+1)\]
is a new type.

By the associative law for sums,
\[\begin{aligned}(\omega+\omega)\omega&=(\omega+\omega)+(\omega+\omega)+(\omega+\omega)+\ldots\\ &=\omega+\omega+\omega+\omega+\ldots=\omega^2,\end{aligned}\]
or by the associative law for products,
\[(\omega+\omega)\omega=(\omega 2)\omega=\omega(2\omega)=\omega\omega=\omega^2.\]
On the other hand,
\[\omega(\omega+\omega)=\omega\omega 2=\omega^2 2=\omega^2+\omega^2\]
is a new type.

Here we have more than once asserted that types are different without justifying it in detail, something we will do in due course in the theory \NFolio{83}of ordinal numbers (\Go{en-K5}{Chap. V}). Most of the cases so far fall under the more general one that two \emph{polynomials} of the form
\[\omega^n a_0+\omega^{n-1}a_1+\ldots+\omega^2a_{n-2}+\omega a_{n-1}+a_n,\]
in which the “degree” \(n\) is a natural number, the “coefficients” \(a_0\ldots a_n\) are integers \(\geqq 0\), and \(a_0>0\), are equal only if the degree and the coefficients agree on both sides.

If we reverse the set \(\{1,\penalty300 2,\penalty300 3,\penalty300 \ldots,\penalty300 0\}\), we get \(\{0,\penalty300 \ldots,\penalty300 3,\penalty300 2,\penalty300 1\}\), so that
\[(\omega+1)^*=1+\omega^*=1^*+\omega^*,\]
and not \(=\omega^*+1\), which is \(=(1+\omega)^*=\omega^*\).

Likewise,
\[(\omega+\omega)^*=\omega^*+\omega^*,\]
so
\[(\omega 2)^*=\omega^*2=\omega^*2^*,\]
and not \(=2^*\omega^*=(2\omega)^*=\omega^*\).

The reverse of
\[\omega\omega=\omega+\omega+\omega+\ldots\]
is
\[\omega^*\omega^*=\ldots+\omega^*+\omega^*+\omega^*.\]

\UnitStart{K4-3}{2}{§ 3. The Segments of an Ordered Set}{0}
\SecTitle{§ 3. The Segments of an Ordered Set.}
Every element \(a\) of the ordered set \(A\) determines the set \(A^a\) of elements that precede it and the set \(A_a\) of elements that follow it; in the sense of ordered addition we have
\[A=A^a+\{a\}+A_a.\]
We call \(A^a\) the \emph{initial segment} belonging to \(a\) and \(A_a\) the \emph{final segment}. If \(A^a=0\), then \(a\) is the first element (initial element) of \(A\), and conversely: of course \(A\) need not have a first element. The same holds for \(A_a\) and the last element, if there is one. We call the first or last element a \emph{border element}; \(A\) can have two border elements, one, or none. We call a nonvanishing set with no border elements \emph{open}; an open set is certainly infinite.

Two elements \(a<b\) of \(A\) determine the set
\[A_a^b=\gD(A_a,A^b)\]
of elements that are both \(>a\) and \(<b\), or lie \emph{between} \(a\) and \(b\); we call it the \emph{middle segment} belonging to \(a,b\). We have
\[A=A^a+\{a\}+A_a^b+\{b\}+A_b.\]
If \(A_a^b=0\), so that no element lies between \(a\) and \(b\), these elements are called \emph{adjacent} (consecutive), \(a\) the \emph{imme-} \NFolio{84}\emph{diate predecessor} of \(b\), and \(b\) the \emph{immediate successor} of \(a\). Sets without adjacent elements (excluding the empty set and sets with one element) are called \emph{dense}; a dense set is certainly infinite. Between two elements of a dense set lie infinitely many others.

The sets of real, rational, or irrational numbers in their natural order are dense.

Initial, final, and middle segments are collectively called \emph{segments}. So we do not count the elements that determine them as part of them; if we wish to include those elements, we will occasionally speak of \emph{intervals}.

We give the initial and final segments of a \emph{sum} and of a \emph{product}. If
\[A=\sum_i^J A_i,\]
if \(a_i\) is an element of \(A_i\), and if the decompositions
\[\begin{gathered}A_i=B_i+\{a_i\}+C_i,\\ J=K+\{i\}+L\end{gathered}\]
hold (so that \(K\) is the initial segment of \(J\) belonging to \(i\), \(B_i\) is the initial segment of \(A_i\) belonging to \(a_i\), and likewise \(L\) and \(C_i\) are the corresponding final segments), then by the associative law
\[A=\sum_k^K A_k+B_i+\{a_i\}+C_i+\sum_l^L A_l,\]
so
\[\sum_k^K A_k+B_i,\quad C_i+\sum_l^L A_l\]
are the initial and final segments, respectively, of \(A\) determined by \(a_i\).

For a product
\[A=A_mA_{m-1}\cdots A_2A_1,\]
that is, the lexicographically ordered set of complexes of elements
\[a=(a_1,a_2,\ldots,a_{m-1},a_m),\]
the decomposition \(A=B+\{a\}+C\) brought about by \(a\) is found from the decompositions
\[A_i=B_i+\{a_i\}+C_i\quad(i=1,2,\ldots,m)\]
in the following way, which, to keep the notation simple, we illustrate with a product of three factors. First, by the distributive law,
\[A_3A_2A_1=A_3A_2B_1+A_3A_2\{a_1\}+A_3A_2C_1.\]
In the middle set, since the last factor consists of one element and the corresponding complexes therefore have a fixed first element \NFolio{85}\(a_1\), we can plainly apply the distributive law to the next-to-last factor and get
\[A_3A_2\{a_1\}=A_3B_2\{a_1\}+A_3\{a_2\}\{a_1\}+A_3C_2\{a_1\},\]
and likewise
\[A_3\{a_2\}\{a_1\}=B_3\{a_2\}\{a_1\}+\{a_3\}\{a_2\}\{a_1\}+C_3\{a_2\}\{a_1\}.\]
The middle set in the last formula now consists of the one complex \(a=(a_1,a_2,a_3)\); this therefore determines in \(A\) the initial segment
\[B=A_3A_2B_1+A_3B_2\{a_1\}+B_3\{a_2\}\{a_1\}\]
and the final segment
\[C=C_3\{a_2\}\{a_1\}+A_3C_2\{a_1\}+A_3A_2C_1.\]
The corresponding decomposition of the type is:
\[\begin{aligned}\alpha&=\alpha_3\alpha_2\alpha_1,\\ \alpha_i&=\beta_i+1+\gamma_i,\quad\alpha=\beta+1+\gamma:\\ \beta&=\alpha_3\alpha_2\beta_1+\alpha_3\beta_2+\beta_3,\\ \gamma&=\gamma_3+\alpha_3\gamma_2+\alpha_3\alpha_2\gamma_1.\end{aligned}\]
It is easy to get these formulas directly from the lexicographic order too.

\UnitStart{K4-4}{2}{§ 4. The Pieces of an Ordered Set}{0}
\SecTitle{§ 4. The Pieces of an Ordered Set.}
If \(a\) is an element and \(M\) a nonvanishing subset of \(A\), we use
\[a<M\quad\text{ or }\quad M>a\]
to express that \(a\) precedes every element \(m\) of \(M\); \(a>M\) or \(M<a\) is to be understood analogously. For two nonvanishing subsets \(M,N\), let
\[M<N\quad\text{ or }\quad N>M\]
mean that every element \(m\) precedes every element \(n\).\Fn{To prevent this from conflicting with the relations \(a\lessgtr b\) between elements already defined, we will assume that no element of \(A\) is also a subset of \(A\), or at least that, of two distinct elements of \(A\), it is never the case that one is a set and the other an element of that set. If \(m\) should then be both an element and a nonvanishing subset \(M\) of \(A\), we have \(m=M=\{m\}\), and the relations \(a<m\) and \(a<M\) do not conflict. The reader will find this assumption so self-evident that they will think even mentioning it superfluous (cf. \Go{en-f-43}{p. 43}, note); dispensing with it would require a more cumbersome and less suggestive notation in what follows.}

A nonvanishing subset \(M\) of \(A\) determines three further subsets of \(A\): \NFolio{86}\[\begin{aligned}A^M&=\text{ set of elements }x<M,\\ A_M&=\text{ set of elements }z>M,\\ |M|&=\text{ set of the remaining elements }y.\end{aligned}\]
Among the \(y\) are the elements of \(M\) themselves, so \(|M|\) is nonempty, whereas either or both of the first two sets may vanish. For such elements as are present, we always have \(x<y<z\), and so the sum formula
\[A=A^M+|M|+A_M\]
holds, as in the decomposition of \(A\) by an element.

If, for example, \(A\) is the set of real numbers in their natural order and \(M\) the set of rational numbers \(>0\) and \(<1\), then we have
\[\begin{aligned}A^M&\text{ the set of real numbers }\leqq 0,\\ A_M&\text{ the set of real numbers }\geqq 1,\\ |M|&\text{ the set of real numbers }>0\text{ and }<1.\end{aligned}\]
If \(A^M=0\), so that there is no element \(x<M\), we might call \(M\) an initial set of \(A\) (by analogy with an initial element); we prefer to say: \emph{\(A\) is coinitial with \(M\).} If \(A_M=0\), so that there is no element \(z>M\), we say: \emph{\(A\) is cofinal with \(M\).}\Fn{We have thus, as the reader should note, defined one-sided relations of a set to a nonvanishing subset; the expression “\(A\) is coinitial or cofinal with \(M\)” tacitly assumes \(A\supseteqq M\supset 0\). Of course we could also give a symmetric definition: the two nonvanishing subsets \(M,N\) are called coinitial if \(A^M=A^N\). Although this would put fewer restrictions on usage, we have found it better to keep to the definition in the text.} For example, the set of real numbers is cofinal with the set of natural numbers, since no real number is greater than all the natural numbers, and it is both coinitial and cofinal with the set of integers. Everything said about either of the two relations coinitial and cofinal also applies to the other with the corresponding interchanges (for example, of the signs \(\lessgtr\)).

We can leave the proof of the \emph{transitivity} of these relations to the reader:

I. \emph{If \(A\) is coinitial with \(B\) and \(B\) with \(C\), then \(A\) is coinitial with \(C\) too.}

II. \emph{If \(A\supseteqq B\supseteqq C\) and \(A\) is coinitial with \(C\), then \(A\) is coinitial with \(B\) and \(B\) with \(C\) as well.}

If \(M\) has no last element but \(A_M\) has a first element \(z\) (so that \(z\) is the first element \(>M\)), we write
\[z=\limsup M\]
\NFolio{87}and call \(z\) an \emph{upper limit}; \(z\) is also an upper limit of the initial segment \(A^z\) and of all sets with which it is cofinal. Similarly, a lower limit
\[x=\liminf M\]
is defined by requiring \(A^M\) to have a last element \(x\) and \(M\) to have no first element. The elements of \(A\) thus fall into four kinds: they are either upper limits only, or lower limits only, or both, or neither. For example, in the set of real or rational numbers every element is a limit on both sides; in the set
\[\left\{\frac{0}{1},\frac{1}{2},\frac{2}{3},\frac{3}{4},\ldots,1\right\}\]
only \(1\) is an upper limit.

Two nonvanishing subsets \(M,N\) of \(A\) for which \(M<N\) determine the set
\[A_M^N=\gD(A_M,A^N)\]
of all elements that are both \(>M\) and \(<N\), and so lie between \(M\) and \(N\). The sum formula
\[A=A^M+|M|+A_M^N+|N|+A_N\]
evidently holds, as in the decomposition of \(A\) by two elements; at the same time,
\[\begin{aligned}A^N&=A^M+|M|+A_M^N,\\ A_M&=A_M^N+|N|+A_N.\end{aligned}\]
If \(A_M^N=0\), so that there is no element between \(M\) and \(N\), the two subsets are called \emph{adjacent}; for example, in the set of real numbers the set of rational numbers \(<0\) and the set of rational numbers \(\geqq 0\) are adjacent. For adjacent subsets \(M<N\) we have
\[A=A^N+A_M.\]

By a \emph{piece} of an ordered set \(A\) we mean a subset \(M\) that, along with any two elements, contains every element between them (so if the elements \(a<b\) belong to \(M\), then \(A_a^b\subset M\) is to hold). We count the empty set and subsets consisting of a single element as pieces too.

If \(M\) is a nonvanishing piece, then every element of \(A-M\) must be either \(<M\) or \(>M\), as follows at once from the definition. Hence
\[A=A^M+M+A_M;\]
the set \(|M|\) defined earlier is in this case identical with \(M\). Thus for each piece \(M\) a representation as a sum \(A=P+M+Q\) is possible (also for \(M=0\), though the representation is then not uniquely \NFolio{88}determined); conversely, it is evident that in this, as in every representation as a sum \(A=\sum A_i\), each summand is a piece.

The intersection of arbitrarily many pieces is again a piece. The sum of two disjoint pieces, neither of which is zero, is a piece only if the two summands are adjacent; the sum of two pieces with elements in common is always a piece. The sum of arbitrarily many pieces, any two of which have at least one element in common, is certainly a piece.

We call a subset \(M\) an \emph{initial piece} of \(A\) if, along with every element, it contains every earlier element (if \(a\) belongs to \(M\), then \(A^a\subset M\) is to hold); a \emph{final piece} is defined correspondingly. We count the empty set as both an initial and a final piece. For a nonvanishing initial or final piece we have, respectively,
\[A=M+A_M\quad\text{ or }\quad A=A^M+M,\]
that is, a representation as a sum \(A=M+Q\) or \(A=P+M\) (the same holds for \(M=0\)); conversely, the first or last summand of a sum \(A\) is an initial or final piece of \(A\), respectively.

Initial and final pieces are special cases of pieces; segments are special cases of pieces, initial segments in particular being special cases of initial pieces, and final segments of final pieces. The sum and intersection of arbitrarily many initial pieces (final pieces) are again pieces of the same kind. Of two distinct initial pieces (final pieces), one is a subset of the other.

The sets \(A^M\), \(A_M\), \(|M|\), \(A_M^N\) defined above are all pieces of \(A\). The set \(|M|\) is the piece that is both coinitial and cofinal with \(M\); \(A^M+|M|\) is the initial piece that is cofinal with \(M\), and \(|M|+A_M\) the final piece coinitial with \(M\). For adjacent sets \(M<N\), \(A^N\) is cofinal with \(M\), and \(A_M\) is coinitial with \(N\).

We again give the initial and final pieces of a \emph{sum} and of a \emph{product}, that is, the decompositions
\[A=B+C\]
(let \(B\) and \(C\) be nonempty). For brevity we note first: for a nonvanishing subset \(A'\) of \(A\) we have
\[A'=\gD(A',B)+\gD(A',C)=B'+C';\]
if \(B',C'\) are both nonempty, we say that \(A'\) is decomposed, otherwise that \(A'\) remains undecomposed. Now if
\[A=\sum_i^J A_i,\]
where, to avoid needless elaboration, we assume that all the summands \NFolio{89}are \(\supset 0\), then \emph{either} every summand remains undecomposed, in which case
\[\begin{gathered}J=K+L,\\ B=\sum_k^K A_k,\quad C=\sum_l^L A_l;\end{gathered}\]
\emph{or} one summand \(A_i\) (and only one) is decomposed, in which case
\[\begin{gathered}J=K+\{i\}+L,\quad A_i=B_i+C_i,\\ B=\sum_k^K A_k+B_i,\quad C=C_i+\sum_l^L A_l.\end{gathered}\]
For a product, where we will again restrict ourselves to three factors
\[A=A_3A_2A_1,\]
we have to distinguish the following cases: \emph{either} the set of complexes \((a_1,a_2,a_3)\) with fixed \(a_1\) always remains undecomposed, \emph{or} one of these sets is decomposed but the set of complexes with fixed \(a_1\) and \(a_2\) always remains undecomposed, \emph{or} one of these latter sets is decomposed as well. Accordingly, we have either
\[\begin{gathered}A_1=B_1+C_1,\\ B=A_3A_2B_1,\quad C=A_3A_2C_1;\end{gathered}\]
or
\[\begin{gathered}A_1=B_1+\{a_1\}+C_1,\quad A_2=B_2+C_2,\\ B=A_3A_2B_1+A_3B_2\{a_1\},\quad C=A_3C_2\{a_1\}+A_3A_2C_1;\end{gathered}\]
or
\[\begin{gathered}A_1=B_1+\{a_1\}+C_1,\quad A_2=B_2+\{a_2\}+C_2,\quad A_3=B_3+C_3,\\ B=A_3A_2B_1+A_3B_2\{a_1\}+B_3\{a_2\}\{a_1\},\\ C=C_3\{a_2\}\{a_1\}+A_3C_2\{a_1\}+A_3A_2C_1.\end{gathered}\]
We add here the definition of \emph{relative density}. The relations of being coinitial and cofinal can also be defined as follows: the (nonvanishing) set \(A\) is coinitial with \(M\) if for every element \(a\) of \(A\) there is an element \(m\) of \(M\) such that \(m\leqq a\), or if every \emph{initial interval} \(A^a+\{a\}\) contains at least one element of \(M\). \(A\) is cofinal with \(M\) if for every \(a\) there is an \(m\geqq a\), or if every \emph{final interval} \(\{a\}+A_a\) contains at least one element of \(M\). Following this analogy, we give the following definition (though with a change in wording) for a set \(A\) consisting of at least two elements: the set \(M\subseteqq A\) is called \emph{dense in \(A\)} if for every pair of elements \(a<b\) of \(A\) there is a pair of elements \(m<n\) of \(M\) such that \(a\leqq m<n\leqq b\), or if every \emph{middle interval} \(\{a\}+A_a^b+\{b\}\) contains at least two elements of \(M\). Here again the \emph{transitivity theorems} hold:

\NFolio{90}III. \emph{If \(C\) is dense in \(B\) and \(B\) is dense in \(A\), then \(C\) is dense in \(A\) too.}

IV. \emph{If \(A\supseteqq B\supseteqq C\) and \(C\) is dense in \(A\), then \(C\) is dense in \(B\) and \(B\) is dense in \(A\).}

When \(A\) is an (absolutely) \emph{dense} set, we can put it more simply: \(M\) is dense in \(A\) if there is always an element of \(M\) between any two elements of \(A\). For example, the set of rational numbers is dense in the set of real numbers.

\UnitStart{K4-5}{2}{§ 5. Continuity}{0}
\SecTitle{§ 5. Continuity.}
A decomposition into two nonvanishing pieces
\[A=P+Q\]
is to be called a \emph{jump} if \(P\) has a last element and \(Q\) a first; a \emph{cut} if \(P\) has a last element and \(Q\) no first, or conversely if \(P\) has no last element and \(Q\) a first; a \emph{gap} if \(P\) has no last element and \(Q\) no first.

We say that two adjacent subsets \(M<N\) determine the decomposition
\[A=A^N+A_M=P+Q\]
(\(P\) is the initial piece cofinal with \(M\), and \(Q\) the final piece coinitial with \(N\)). They determine a jump if \(M\) has a last element \(m\) and \(N\) a first element \(n\), in which case \(m,n\) are adjacent elements; a cut if \(M\) has a last element \(m=\liminf N\) and \(N\) no first, or if \(M\) has no last element and \(N\) a first element \(n=\limsup M\); a gap if \(M\) has no last element and \(N\) no first.

A \emph{dense} set, we said, is a set without adjacent elements, that is, without jumps. Its decompositions, then, are cuts or gaps. The set of rational numbers, for example, is dense; its cuts are, if \(r\) is a rational number,
\[P=A^r+\{r\},\quad Q=A_r\]
and
\[P=A^r,\quad Q=\{r\}+A_r.\]
But it has gaps too; for if \(i\) is an irrational number, \(P\) the set of rational numbers \(<i\), and \(Q\) that of rational numbers \(>i\), then \(P+Q\) gives a gap. Something similar holds for the set of irrational numbers.

A set (excluding the empty set and sets with one element) that has neither jumps nor gaps, so that every decomposition is a cut, is called (in Dedekind's sense) \emph{continuous}; a continuous set, then, is dense and without gaps. The set of all real numbers is continuous\Fn{Hence the names number continuum, cardinality of the continuum.}; after all, it is precisely by introducing \NFolio{91}the irrational numbers in Dedekind's way that the gaps in the set of rational numbers are filled. This procedure can be carried over to an arbitrary dense set as follows.

Of two distinct initial pieces of a set \(A\), as we have already noted, one is a (proper) subset of the other; this gives an order to the initial pieces themselves, by defining as the “earlier” of two the one that is a subset of the other. But the set of initial pieces thus ordered always has adjacent elements, namely \(A^a\) and \(A^a+\{a\}\), that is, the initial segment and the initial interval of \(A\) belonging to an element \(a\).

Let us now take \(A\) to be an \emph{open, dense} set and restrict ourselves to those initial pieces \(P\) that are different from \(0\) and \(A\) and \emph{have no last element}. These \(P\) form an ordered set \(\mathfrak{P}\), which we want to show is open, dense, and \emph{continuous} and contains a subset \(\mathfrak{A}\) that is dense in \(\mathfrak{P}\) and similar to \(A\). Indeed, to each \(P\) there corresponds a final piece \(Q\) different from \(0\) and \(A\) (\(A=P+Q\)); it either has a first element \(a\), in which case \(P=A^a\) is an initial segment and \(P+Q\) a cut, or it has no first element and \(P+Q\) is a gap. The \(P\) that determine cuts, the initial segments, correspond one-to-one by \(P=A^a\) to the elements \(a\) of \(A\) and have the same order, so they form a set \(\mathfrak{A}\subseteqq\mathfrak{P}\) similar to \(A\); the \(P\) that determine gaps form the complement \(\mathfrak{B}=\mathfrak{P}-\mathfrak{A}\). Now if \(P\) is one of our initial pieces and \(p\) an element of \(P\), then \(A^p\subset P\), so \(\mathfrak{P}\) has no first element (and is coinitial with \(\mathfrak{A}\)); if, further, \(q\) is an element of \(Q=A-P\) but not its first (\(Q\) always has infinitely many elements, since \(A\) is open), then \(P\subset A^q\), so \(\mathfrak{P}\) has no last element (and is cofinal with \(\mathfrak{A}\)). Thus \(\mathfrak{P}\) is an \emph{open} set. If \(P_1\subset P_2\) and \(p\) is an element of \(P_2-P_1\) but not its first, then \(P_1\subset A^p\subset P_2\); this says that \(\mathfrak{P}\) is \emph{dense} and that \(\mathfrak{A}\) is \emph{dense} in \(\mathfrak{P}\). Finally, let
\[\mathfrak{P}=\mathfrak{P}_1+\mathfrak{P}_2\]
be a decomposition of \(\mathfrak{P}\) into two nonvanishing pieces, so that \(P_1\subset P_2\) holds throughout for their elements. The sum \(P\) of all the sets \(P_1\) is again an initial piece of \(A\); like them, it is different from \(0\) and \(A\) and has no last element. So \(P\) is an element of \(\mathfrak{P}\). Here, as we see at once, \(P_1\subseteqq P\subseteqq P_2\); therefore if \(P\) is a \(P_1\), it is the last one, and if it is a \(P_2\), it is the first one. The decomposition \(\mathfrak{P}=\mathfrak{P}_1+\mathfrak{P}_2\) is therefore in any case not a gap; the set \(\mathfrak{P}\) is dense and without gaps, hence continuous.

\NFolio{92}We can put this procedure in a form that is a little easier to picture, though at the cost of no longer determining the result uniquely: we get a set \(B\) disjoint from \(A\) and equivalent to the set \(\mathfrak{B}\) of initial pieces \(P\) that determine gaps, and transfer the order of \(\mathfrak{P}=\mathfrak{A}+\mathfrak{B}\)\Fn{Here the sums are to be understood only in the sense of addition of unordered sets; after all, the elements of \(\mathfrak{A}\) and \(\mathfrak{B}\) are intermingled.} to the equivalent set \(A+B\), with the one-to-one correspondence between \(A\) and \(\mathfrak{A}\) given by the association of \(a\) with \(A^a\). The set \(A+B\) then arises from \(A\) by \emph{filling the gaps}, that is, by inserting into each gap \(P+Q\) an element \(b\) (\(P<b<Q\)), which orders the \(b\) in relation to the \(a\) and to one another.

If \(A\) is the set of rational numbers, then \(B\) is that of the irrational numbers, and \(A+B\) that of the real numbers. What the elements \(b\) really “are” admittedly remains unsettled, but is also immaterial, since all that matters is their order in relation to the \(a\) and to one another (and their laws of arithmetic); incidentally, we can also call the initial pieces \(P\) themselves “real numbers,” those that determine cuts rational real numbers, and those that determine gaps irrational real numbers, and then agree, at the risk of confusing \(a\) with \(A^a\), to drop the adjective “real.”

\UnitStart{K4-6}{2}{§ 6. Dense, Continuous and Scattered Sets}{0}
\SecTitle{§ 6. Dense, Continuous and Scattered Sets.}
We first want to find the conditions under which a sum
\[A=\sum_i^J A_i\]
is \emph{dense}. To avoid trivial complications once again, we assume that none of the summands \(A_i\) is zero.

First, no summand may contain adjacent elements; each \(A_i\) must therefore either be dense or consist of a single element.

Moreover, if the argument contains two adjacent elements \(i<k\), it must not be the case that \(A_i\) has a last element and \(A_k\) a first element.

These conditions are also sufficient. The first ensures that there is an element between \(a\) and \(b\) when \(a,b\) belong to the same set \(A_i\); the second, when \(a\) and \(b\) belong to different sets \(A_i,A_k\). Both conditions are satisfied, for example, if all the \(A_i\) and \(J\) are dense, or if, for arbitrary \(J\), all the \(A_i\) are dense \NFolio{93}and have no last element (whether or not they have a first), or if they are dense and have no first element. Thus: \emph{A sum of dense sets over a dense argument is itself a dense set; a sum of dense sets that have no last (first) element is a dense set.}

If we take the summands to be similar, it follows that a (nonempty) product \(BA\) is dense if both factors are dense, or if the first factor \(B\) is dense and has no last (first) element. The extension to a product of arbitrarily many factors is obvious.

\emph{Examples.} We denote the type of the (naturally ordered) set of \emph{rational} numbers by \(\eta\), and that of the \emph{real} numbers by \(\lambda\). Both are open and dense, and \(\lambda\) is also continuous. Simple linear and projective transformations show that these types are reversible (\(\eta^*=\eta\), \(\lambda^*=\lambda\)); they also show that \(\lambda\) is the type of a segment of real numbers (the set of numbers \(x<a\), \(x>a\), \(a<x<b\)), and \(\eta\) the type of a segment of rational numbers (\(x<a\) and so on for rational \(x,a,b\)). \(1+\lambda\) and \(\lambda+1\) are the types of intervals open at one end;
\[\vartheta=1+\lambda+1\]
is the type of an interval with endpoints (\(a\leqq x\leqq b\) for \(a<b\)). By putting segments or intervals end to end, we get formulas like these,
\[\begin{aligned}\lambda&=\lambda+1+\lambda,\\ 1+\lambda&=1+\lambda+1+\lambda=(1+\lambda)2=(1+\lambda)n\\ &=1+\lambda+1+\lambda+1+\lambda+\ldots=(1+\lambda)\omega,\\ \lambda+1&=(\lambda+1)2=(\lambda+1)n=(\lambda+1)\omega^*,\\ \lambda&=(\lambda+1)\omega=(1+\lambda)\omega^*\end{aligned}\]
and the same ones for \(\eta\).

By contrast, the types \(\lambda+\lambda=\lambda 2\), \(\lambda n\), \(\lambda\omega\) are distinct from one another and from \(\lambda\), since they have one gap, \(n-1\) gaps, and infinitely many gaps, respectively. By our general remarks all these types are dense, as are \(\lambda\eta\), \((1+\lambda)\eta\), \((\lambda+1)\eta\), \(\vartheta\eta\), \(\lambda^2\), \(\eta^2\), and so on. On the other hand, \(2\lambda\), \(\vartheta 2=1+\lambda+2+\lambda+1\), and the like are nondense.

Our second question is when a sum
\[A=\sum_i^J A_i\]
with nonvanishing summands is \emph{continuous}. By the formulas in \Go{en-K4-4}{§ 4} there are two kinds of decompositions \(A=B+C\) into two nonvanishing pieces. In decompositions of the form \NFolio{94}\[\begin{gathered}J=K+\{i\}+L,\quad A_i=B_i+C_i,\\ B=\sum_k^K A_k+B_i,\quad C=C_i+\sum_l^L A_l\end{gathered}\]
where \(B_i,C_i\) are nonempty, for \(B+C\) to be a cut in \(A\), \(B_i+C_i\) must be a cut in \(A_i\). \emph{So each summand must either be continuous or consist of a single element.}

For decompositions
\[\begin{gathered}J=K+L,\\ B=\sum_k^K A_k,\quad C=\sum_l^L A_l\end{gathered}\]
(\(K,L\supset 0\)) we have to distinguish the following cases:

(\(\alpha\)) \(K\) has no last element, and \(L\) no first. Then \(B\) too would have no last element, and \(C\) no first. So we must rule out this case: \emph{the argument must be without gaps.}

(\(\beta\)) \(K\) has a last element \(k_0\), and \(L\) has no first. Since \(C\) then has no first element either, \(B\) must have a last element, that is, \(A_{k_0}\) must have a last element.

(\(\gamma\)) \(K\) has no last element, and \(L\) has a first \(l_0\). Here \(A_{l_0}\) must have a first element.

(\(\delta\)) \(K\) has a last element \(k_0\), and \(L\) has a first \(l_0\). Then \(A_{k_0}\) must have a last element and \(A_{l_0}\) no first, or \(A_{k_0}\) no last element and \(A_{l_0}\) a first.

These necessary and sufficient conditions are rather involved. We get simple sufficient conditions if we rule out case (\(\delta\)): then \(J\) is continuous (apart from the trivial case in which \(J\) has only one element), and since each element \(i\) of \(J\) can play the role of \(k_0\) or \(l_0\), \(A_i\) must have a first and a last element. Thus:

\emph{A sum over a continuous argument is continuous if each summand either consists of one element or is a continuous set with two border elements.}

If we take all the summands to be similar, we get the following: a product \(BA\) is continuous if \(A\) and \(B\) are continuous and \(B\) has a first and a last element.

For example, the type \(\vartheta=1+\lambda+1\) is continuous, so \(\vartheta\lambda\) is too, and so is \(\vartheta^2\); since the latter again has a first and a last element, so is \(\vartheta^2\cdot\vartheta=\vartheta^3\), and in general \(\vartheta^n\) for every natural number \(n\).

By contrast, \(\lambda+\lambda=\lambda 2\) is discontinuous, for this very decomposition \(\lambda+\lambda\) defines a gap; it is the type of the set of real numbers with one number omitted, for example, of the negative and positive \NFolio{95}numbers without zero. The type \(\lambda^2\) is also discontinuous, for since it is an open type, the decomposition
\[\lambda^2=\lambda(\lambda+1+\lambda)=\lambda^2+(\lambda+\lambda^2)\]
defines a gap. \(\lambda^n\) too is a discontinuous type.

We call a set \emph{scattered} if it contains no dense subset. In particular, finite sets (among which we include the empty set) are scattered. Every subset of a scattered set is itself scattered.

Let us ask again under what conditions a sum
\[A=\sum_i^J A_i\]
with nonvanishing summands is \emph{scattered}. The summands, as subsets of \(A\), must be scattered; so must the argument, for \(A\) contains a subset similar to \(J\), consisting of one element from each of the sets \(A_i\).

Conversely, this is also sufficient: \emph{a sum of scattered sets over a scattered argument is itself a scattered set.} In proving this assertion we can drop the assumption \(A_i\supset 0\). If \(B\) is to be a dense subset of
\[A=\sum_i^J A_i\]
where \(J\) and the \(A_i\) are scattered, we write
\[B_i=\gD(A_i,B),\quad B=\sum_i^J B_i\]
and, retaining only the indices for which \(B_i\supset 0\), we have
\[B=\sum_k^K B_k.\]
By our initial conditions for a sum to be dense, the \(B_k\) must be dense or contain only one element. Since they are subsets of \(A_k\), they cannot be dense and must therefore each consist of one element:
\[B=\sum_k^K\{b_k\}\simeq K.\]
So \(B\) cannot be dense, since \(K\), as a subset of \(J\), is not dense. This proves the assertion.

With this we can prove a theorem important to the structure of ordered sets, namely:

\emph{Every ordered set is either scattered or a sum of scattered sets over a dense argument.}

\NFolio{96}Let \(A\) be an arbitrary ordered set. For the moment let us call an element \(a\) \emph{congruent} to \(b\) (\(a\equiv b\)) if

either \(b=a\)

or, for \(b>a\), the middle segment \(A_a^b\) is scattered

or, for \(b<a\), the middle segment \(A_b^a\) is scattered.\Fn{In particular, these middle segments may also be zero.} First, it follows from \(a\equiv b\) that \(b\equiv a\) as well.

Moreover, if \(a\equiv b\), \(b\equiv c\), then \(a\equiv c\) as well. To show this, we may assume that all three elements are distinct and, further, that \(a<c\) (by reversing all three congruences otherwise); there are then three possible positions for \(b\):
\[b<a<c,\quad a<b<c,\quad a<c<b.\]
In the first and third cases we conclude that \(A_a^c\), as a subset of \(A_b^c\) or \(A_a^b\), respectively, is scattered. In the second case we use the property of sums and conclude that
\[A_a^c=A_a^b+\{b\}+A_b^c\]
is again scattered as a sum of three scattered sets.

We now gather all elements congruent to a given element \(a\) into a set \(A(a)\), which in any case contains the element \(a\) itself. If \(b\) is any element of \(A(a)\) distinct from \(a\), then \(A(b)=A(a)\), for \(a\equiv b\), and all elements congruent to \(b\) are also congruent to \(a\), and conversely. So two such sets that have an element in common are identical.

Each set \(A(a)\) is itself a \emph{scattered} set. For if it contained a dense subset \(B\), and \(b<c\) were two elements of \(B\), then \(B_b^c\) would also be dense, and yet it is a subset of the scattered set \(A_b^c\).

Finally, \(A(a)\) is a \emph{piece} of \(A\). For if \(b<c\) are two of its elements and \(d\) an element between them, then \(A_b^d\), as a subset of \(A_b^c\), is scattered, so \(d\equiv b\equiv a\); \(d\) belongs to \(A(a)\).

Two distinct sets \(A(a),A(b)\) have no element in common, as noted above; if \(a<b\), all the elements of \(A(a)\) precede all those of \(A(b)\) \(\left(A(a)<A(b)\right)\). If we take one element from each set \(A(a)\), these form a subset \(J\) of \(A\), and we have
\[A=\sum_i^J A(i).\]
Now \(J\) may consist of a single element, in which case \(A\) itself is scattered. If not, \(J\) can contain no adjacent elements \(i<k\) \NFolio{97}; for otherwise \(A(i)+A(k)\) would be scattered, and so would \(A_i^k\), hence \(i\equiv k\), although \(i\), \(k\) were assumed incongruent. So in this case \(J\) is dense, and \(A\) is a sum of scattered sets with a dense argument.

\UnitStart{K4-7}{2}{§ 7. Countable Types}{0}
\SecTitle{§ 7. Countable Types.}
We call the set of types of a given cardinality \(\mathfrak{a}\) a \emph{class of types} and denote it by \(T(\mathfrak{a})\). The classes of types of finite cardinality each consist of just one type: \(T(0)\) of the type \(0\), \(T(n)\) of the type \(n\). We already know many distinct representatives of the class \(T(\aleph_0)\) of countable types; we will now show that it contains infinitely many types, and in fact has the \emph{cardinality of the continuum}.

First, every class of types \(T(\mathfrak{a})\) is of cardinality \(\leqq 2^{\mathfrak{a}\mathfrak{a}}\). For let us consider in turn the sets with the following elements:

\((\alpha)\) the different types of cardinality \(\mathfrak{a}\);

\((\beta)\) the orderings, distinct in type, of a set \(A\) of cardinality \(\mathfrak{a}\);

\((\gamma)\) all orderings of the set \(A\);

\((\delta)\) all sets of pairs \(P\) (\Go{en-K4-1}{§ 1}) that give rise to an ordering of \(A\);

\((\varepsilon)\) all sets of pairs \(P\) made up of ordered pairs \((a,b)\) with \(a\neq b\);

\((\zeta)\) all sets of pairs \(P\) made up of ordered pairs \((a,b)\).

Here \(\alpha\sim\beta\subseteqq\gamma\sim\delta\subseteqq\varepsilon\subseteqq\zeta\), and \(\zeta\) is the system of subsets of the set of all ordered pairs. This set of all pairs has cardinality \(\mathfrak{a}\mathfrak{a}=\mathfrak{a}^2\), so the set \(\zeta\) has cardinality \(2^{\mathfrak{a}\mathfrak{a}}\), and the set we are looking for has cardinality \(\leqq 2^{\mathfrak{a}\mathfrak{a}}\).

The class \(T(\aleph_0)\) is therefore of cardinality
\[\leqq 2^{\aleph_0\aleph_0}=2^{\aleph_0}=\aleph.\]
We will show that it is also of cardinality \(\geqq\aleph\), hence of cardinality exactly \(\aleph\).

To this end, for example, if \(a=(a_1,a_2,\ldots)\) is a sequence of natural numbers, we consider the type
\[\alpha=\sum_i(a_i+\eta)=a_1+\eta+a_2+\eta+a_3+\eta+\ldots\]
of the set
\[\begin{aligned} A=\{1,2,\ldots,a_1\}+R_1+{}&\{a_1+1,\ldots,a_1+a_2\}+R_2+{}\\ &\{a_1+a_2+1,\ldots,a_1+a_2+a_3\}+R_3+\ldots \end{aligned}\]
where all the \(R_i\) are to be similar to the set of rational numbers and disjoint from one another and from the set \(J\) of natural numbers. Thus \(A\) is a particular arrangement of the sum \(J+R\) formed from \(J\) and
\[R=R_1+R_2+R_3+\ldots\]
\NFolio{98}(but not in the order \(J+R\) or \(R+J\)).

We claim that the sequences of numbers \(a\) and these sets \(A\), or their types \(\alpha\), correspond one-to-one; that is, distinct sequences of numbers have distinct corresponding types, or again, \(A\) can be similar to
\[B=\{1,2,\ldots,b_1\}+R_1+\{b_1+1,\ldots,b_1+b_2\}+R_2+\ldots\]
only if \(a_1=b_1\), \(a_2=b_2\), \(a_3=b_3,\ldots\). So let us assume that the two ordered sets \(A\) and \(B\), which after all consist of the same elements, are similar. The elements of \(R\) have no adjacent element in either \(A\) or \(B\), whereas the elements of \(J\) have at least one adjacent element in both ordered sets. The mapping \(b=f(a)\) can therefore only map the sets \(R\), \(J\) each onto itself; that is, \(f(r)\) is an \(r\) and \(f(i)\) an \(i\). Because the mapping is a similarity, the latter is possible only if
\[f(1)=1, f(2)=2, \ldots, f(i)=i, \ldots.\]

On the other hand, the elements of \(J\) that have no immediate successor in \(A\) must be mapped onto just such elements in \(B\). These elements are, in order,
\[\begin{aligned} &\text{in } A\text{: } a_1,a_1+a_2,a_1+a_2+a_3,\ldots,\\ &\text{in } B\text{: } b_1,b_1+b_2,b_1+b_2+b_3,\ldots.\end{aligned}\]
So it follows that
\[\begin{aligned} b_1&=f(a_1)=a_1,\\ b_1+b_2&=f(a_1+a_2)=a_1+a_2, b_2=a_2\end{aligned}\]
and so on.

Thus, since the types \(\alpha\) are countable, \(T(\aleph_0)\) contains a subset equivalent to the set of all sequences of natural numbers; this class of types is therefore of cardinality \(\geqq\aleph_0^{\aleph_0}=\aleph\) and hence of cardinality exactly \(=\aleph\).

Of course, other types could be chosen in place of the types \(\alpha\) above; we invite the reader to try, for example,
\[\sum_i(a_i+\omega^*+\omega)=a_1+\omega^*+\omega+a_2+\omega^*+\omega+\ldots.\]

\emph{Countable dense types.} We know four of them, namely
\[\eta, 1+\eta, \eta+1, 1+\eta+1,\]
and it is a very remarkable fact (with no analogue, or only a very limited one, for higher cardinalities) that there are no other countable dense types, and in particular that \NFolio{99}every \emph{open} countable dense type is \(=\eta\). To see this, we prove the following two theorems:

I. \emph{An open dense set contains, for every countable set, a similar subset.}

II. \emph{Two open dense countable sets are similar.}

Let \(B\) be an open dense set and \(A\) a countable set with an arbitrary ordering, which we can therefore write as a sequence
\[A=\{a_1,a_2,a_3,\ldots\},\]
though the order of precedence of the \(a_i\) in \(A\) need not be that of their indices.

To \(a_1\) we assign an arbitrary element \(b_1\) of \(B\). To \(a_2\) we must assign an element \(b_2\) that is \(\lessgtr b_1\) according as \(a_2\lessgtr a_1\); such elements \(b_2\) certainly exist, since \(b_1\) is neither the first nor the last element of \(B\), and we suppose one of them chosen. Next we must assign to \(a_3\) a \(b_3\) with the same order of precedence relative to \(b_1,b_2\) as \(a_3\) has relative to \(a_1,a_2\); such elements \(b_3\) also certainly exist, whether \(a_3\) lies between \(a_1\) and \(a_2\), precedes them both, or follows them both, since after all in \(B\) no element is first or last and no two elements are adjacent.

We can already see what matters here and what ensures that the procedure can go on indefinitely. Suppose we have already assigned to \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) suitable images \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\). The next element \(a_{n+1}\) either lies between two of the elements \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\), or precedes them all, or follows them all: in every case we can choose an element \(b_{n+1}\) in the corresponding position relative to \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\), since \(B\) has no first or last element and no adjacent elements. So we can assign to each element \(a_i\) a suitable \(b_i\); \(A\) is similar to a subset of \(B\) (I).

To prove II, we now take two open, dense, countable sets
\[\begin{aligned} A&=\{a_1,a_2,a_3,\ldots\}\\ B&=\{b_1,b_2,b_3,\ldots\}\end{aligned}\]
(the indices of the \(b\) do not now have the same meaning as before) and apply the procedure just described so that we \emph{alternately} assign to an \(a_i\) a \(b_k\) and to a \(b_k\) an \(a_i\), taking care, by working through the indices in order, that no element of either set is passed over. So to \(a_1=a'\) we assign any element \(b'\); then let \(b''\) be the one with the lowest index among the \(b_k\) still available, that is, in the set \(B-\{b'\}\) (e.g. if \(b'=b_1\) was chosen, \(b''=b_2\); in every other \NFolio{100}case \(b''=b_1\)), and we assign to it an \(a''\) that has the same order relative to \(a'\) as \(b''\) has relative to \(b'\). Then let \(a'''\) be the one with the lowest index among the \(a_i\) still available, that is, in the set \(A-\{a',a''\}\), and let \(b'''\) be a suitable image for it; then again let \(b''''\) be the unmapped \(b_k\) with the lowest index and \(a''''\) a suitable image, and so on. The existence of suitable images\Fn{We can also stipulate that for these we always choose the one with the lowest index among the eligible \(a_i\), \(b_k\), and so fix the mapping completely.} is guaranteed by the openness and density of both sets, and choosing the lowest indices prevents any element from being passed over; we can see, after all, that after the first \(2n\) steps the elements \(a_1,\ldots,a_n\) and \(b_1,\ldots,b_n\) are sure to have been mapped. So \(A\) is similar to \(B\), which proves II.

Since every dense set leaves an open dense set once any border elements have been removed, there are only the four countable dense types listed above.

From this follow formulas like these:
\[\begin{aligned} \eta&=\eta+\eta=\eta2=\eta n\\ &=\eta+\eta+\eta+\ldots=\eta\omega. \end{aligned}\]
In general, \(\eta\alpha=\eta\) if \(\alpha\) is a \emph{countable} type. For all these types are dense by \Go{en-K4-6}{§ 6}, and are also open and countable.

Likewise, as we already know,
\[\begin{aligned} \eta&=\eta+1+\eta,\\ 1+\eta&=(1+\eta)2=(1+\eta)n=(1+\eta)\omega; \end{aligned}\]
in general, \((1+\eta)\alpha=1+\eta\) or \(=\eta\), according as \(\alpha\) has a first element or not.

\((1+\eta+1)n\) is dense only for \(n=1\); \((1+\eta+1)\alpha\) only if \(\alpha\) is dense, in which case \((1+\eta+1)\alpha=\alpha\).

We will indeed meet an analogue of Theorems I and II for higher cardinalities later on (\Go{en-K6-8}{Chap. VI, § 8}), but only by imposing further conditions besides density. That there are certainly infinitely many open dense types in, for example, the class of types \(T(\aleph)\) is already clear from the examples
\[\lambda, \lambda2=\lambda+\lambda, \lambda3=\lambda+\lambda+\lambda, \ldots,\]
of which the first type contains no \emph{gaps}, the second one, the third two, and so on.

There are no countable \emph{continuous} types at all; for continuous types are, after all, dense, and the four countable dense types are discontinuous.

We can say even more. By I, an open dense \NFolio{101}set \(A\) contains a subset \(B\) similar to the set of rational numbers. If \(B=P+Q\) is a decomposition of \(B\) that defines a gap, then, if \(A\) is to be continuous, there must be \emph{at least} one element of \(A\) between \(P\) and \(Q\); for if \(P\), \(Q\) were adjacent in \(A\), they would define a gap \(A=A^Q+A_P\) there as well. Thus \(A\) contains a subset \(C\) that comes from \(B\) by filling the gaps, that is, a subset similar to the set of real numbers. On the other hand, we also see that if \(B\) is dense in \(A\), there can be \emph{at most} one element of \(A\) between \(P\) and \(Q\). This gives the theorem:

III. \emph{Every continuous set contains a subset similar to the set of real numbers. Every open continuous set in which a countable set is dense is similar to the set of real numbers.}

The types \(\vartheta=1+\lambda+1\) and \(\vartheta^2\) are, as we saw (\Go{en-f-94}{p. 94}), both continuous, but distinct. For in \(\vartheta\) a countable subset is dense, whereas in \(\vartheta^2\) there is no such subset. Indeed, \(\vartheta^2\) is the type of the lexicographically ordered set of pairs of real numbers \((a,b)\); a subset dense in this set must contain at least one pair for each \(a\) (indeed, a set of pairs dense in the set of all pairs with this particular \(a\)), so it is of the cardinality of the continuum. The proof that all the powers \(\vartheta^n\) are distinct types is not quite so simple.

\UnitStart{K5}{1}{Chap. V. Well-Ordered Sets. Ordinal Numbers}{1}
\ChapNo{Fifth Chapter.}
\ChapTitle{Well-Ordered Sets. Ordinal Numbers.}
\UnitStart{K5-1}{2}{§ 1. Well-Ordering}{2}
\SecTitle{§ 1. Well-Ordering.}
In trying (\Go{en-K4-1}{Chap. IV, § 1}) to extend the properties of the natural number sequence to infinite sets, we first considered the aspect of \emph{order}. But the number sequence is a very special ordered set, and its function as an instrument for counting depends on just such a special property: once we have counted up to \(n\), it is the turn of the next number \(n+1\). In other words, we have here an ordered set \(A\) such that in every decomposition \(A=P+Q\) the final piece \(Q\) (if it contains elements) has a \emph{first} element. We extend this property to arbitrary sets. Let an ordered set \(A\) \NFolio{102}be called \emph{well-ordered} and its order type an \emph{ordinal number if every nonempty final piece has a first element.}

We can also say: \emph{\(A\) is well-ordered if every nonempty subset \(A'\) has a first element.} This condition is obviously sufficient, but also necessary; for (\Go{en-K4-4}{Chap. IV, § 4}) \(A'\) determines the final piece coinitial with it, whose first element is also the first element of \(A'\). The definition includes the requirement that \(A\) itself have a first element. Every \emph{initial piece} of the well-ordered set, if it is not \(A\) itself, is an \emph{initial segment}, for then \(A-A'\) has a first element \(a\) and \(A'=A^a\).

Every finite set is well-ordered; we count the empty set as well-ordered too. So \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) are ordinal numbers.

The natural number sequence is well-ordered, so \(\omega\) too is an ordinal number. The same is true of \(\omega+n\), \(\omega+\omega\), and the like, whereas the types \(\omega^*,\eta,\lambda\) are not ordinal numbers. In a well-ordered set there is no subset of type \(\omega^*\) (this too could be taken as a definition).

Every subset of a well-ordered set is well-ordered.

\emph{A sum of well-ordered sets over a well-ordered argument is well-ordered.} For if
\[A=\sum_i^J A_i\]
where \(J\) and the \(A_i\) are well-ordered, then \(A\), if it is \(\supset 0\), has a first element. Indeed, if \(K\) is the set of indices \(i\) for which \(A_i\supset 0\), then
\[A=\sum_k^K A_k;\]
now \(K\) has a first element \(k_0\) (as a subset of \(J\)), and \(A_{k_0}\) has a first element, which is then also the first element of \(A\). Every subset \(A'\) of \(A\) is again such a sum
\[A'=\sum_i^J\gD(A_i,A')=\sum_i^J A_i'\]
where \(J\) and the \(A_i'(\subseteqq A_i)\) are well-ordered, and so, if it is \(\supset 0\), it has a first element; thus \(A\) is well-ordered.

If we take the summands to be similar, it follows that \emph{a product of well-ordered sets is well-ordered.}

Thus a sum of ordinal numbers with a well-ordered argument is again an ordinal number, and so is a product of ordinal numbers. Examples: \(\omega+n\), \(\omega+\omega\), \(\omega n\), \(\omega\omega=\omega^2\), \(\omega^n\),
\[\sum_n\omega^n=\omega+\omega^2+\omega^3+\ldots\text{ and so on}.\]

\UnitStart{K5-2}{2}{§ 2. The Comparability of the Ordinal Numbers}{0}
\NFolio{103}\SecTitle{§ 2. The Comparability of the Ordinal Numbers.}
Each element \(x\) of a well-ordered set \(A\) different from \(0\) determines the initial segment
\[X=A^x\]
of elements \(<x\) and the final interval
\[A-X=\{x\}+A_x\]
of elements \(\geqq x\); here (following Cantor's terminology) we also call \(X\) the \emph{section} of \(A\) determined by \(x\), and \(A-X\) the \emph{remainder} of \(A\) determined by \(x\). We always have \(A\supset X\). If \(x\) is the first element of \(A\), then \(X=0\), \(A-X=A\).

I. \emph{A well-ordered set is never similar to one of its sections.}

This theorem is a special case of the following:

II. \emph{If \(a'=f(a)\) is a similar mapping of the well-ordered set \(A\) onto one of its subsets \(A'\), then no element can be mapped onto an earlier one, that is, we can never have \(f(a)<a\).}

For if there were elements for which \(f(a)<a\) held, the set of these elements, as a subset of \(A\) different from \(0\), would have a first element \(a\). We would then have
\[a'=f(a)<a,\quad a'<a\]
and so, by similarity of the mapping,
\[f(a')<f(a),\quad f(a')<a';\]
contrary to our assumption, there would be a still earlier element \(a'\) before \(a\) with the property in question.

I follows at once from Theorem II, which we have just proved; for if \(a'=f(a)\) were a similar mapping of \(A\) onto \(A'=A^x\), then \(f(x)\) would of course have to belong to \(A'\), and so we would have \(f(x)<x\).

For two ordinal numbers \(\alpha,\beta\) we now define the relation
\[\alpha<\beta\text{ or }\beta>\alpha\tag{1}\]
(\(\alpha\) is less than \(\beta\), \(\beta\) is greater than \(\alpha\)) to hold when the set \(A\) of type \(\alpha\) is similar to a section of the set \(B\) of type \(\beta\). Obviously, the sets \(A,B\) themselves do not matter: they can be replaced by similar sets.

From \(\alpha<\beta\), \(\beta<\gamma\) it follows that \(\alpha<\gamma\); for if \(A\) is similar to a section of \(B\), and \(B\) to a section of \(C\), then \(A\) is similar to a section of a section of \(C\), and hence to a section of \(C\). The sign \(<\) (and likewise \(>\)) obeys the transitive law.

It follows at once from I that \(\alpha<\alpha\) never holds, that is, the relations \(\alpha<\beta\) and \(\alpha=\beta\) exclude each other. So do the relations \(\alpha>\beta\) and \(\alpha=\beta\).

\NFolio{104}The relations \(\alpha<\beta\) and \(\alpha>\beta\) also exclude each other; for from \(\alpha<\beta\), \(\beta<\alpha\) we would get \(\alpha<\alpha\) (by the transitive law).

So of the three relations between ordinal numbers
\[\alpha\gtreqqless\beta\]
at most one can hold. We now show that one of them must in fact hold, that is, that two ordinal numbers are always comparable.

Here we introduce a notation that we will keep throughout what follows:
\[W(\alpha)=\text{ set of ordinal numbers }<\alpha.\]
First we show that every well-ordered (nonempty) set \(A\) of type \(\alpha\) is similar to \(W(\alpha)\). To each element \(x\) of \(A\) there correspond a section \(X\) and an ordinal number \(\xi<\alpha\); for \(x<x'\), \(x\) is an element of \(X'\), so \(X\) is a section of \(X'\) and \(\xi<\xi'\). On the other hand, to each ordinal number \(\xi\) less than \(\alpha\) there corresponds at least one section \(X\) of \(A\) and, by what we have just established, no more than one. By assigning to \(x\) the type \(\xi\) of the corresponding section we thus get a similar mapping of the set \(A\) onto the set \(W(\alpha)\) of all ordinal numbers \(<\alpha\), that is, \(W(\alpha)\) is well-ordered and of type \(\alpha\). Note that \(W(\alpha)\) must include the number \(0\), as the type of the section belonging to the first element of \(A\). This assignment lets us write the set \(A\) with indices in the form
\[A=\{a_0,a_1,\ldots,a_\xi,\ldots\}\]
where each number \(\xi(<\alpha)\) corresponds one-to-one to an element \(a_\xi\) and the order of the elements in \(A\) is identical with the order of their indices by size (\(a_\xi\lessgtr a_\eta\) for \(\xi\lessgtr\eta\)).

For a natural number \(n\) we have \(W(n)=\{0,\penalty300 1,\penalty300 \ldots,\penalty300 n-1\}\), for to the \(p\)th element of the set \(A\) \((p=1,\penalty300 2,\penalty300 \ldots,\penalty300 n)\) there corresponds as its section the set of the \(p-1\) preceding elements, and thus the ordinal number \(p-1\). \(W(n)\) is of type \(n\). Likewise,
\[W(\omega)=\{0,1,2,\ldots\}\]
since if \(A\) is of type \(\omega\), say the natural number sequence, then to its \(p\)th element there again corresponds the ordinal number \(p-1\). \(W(\omega)\) is of type \(\omega\).

\(W(0)\) is to be set \(=0\), that is, the empty set, while \(W(1)\) is the set consisting of the single number \(0\), namely \(\{0\}\).

With the sets \(W(\alpha)\) the proof of comparability is now easy. Every section of \(W(\alpha)\) is determined by an element \(\xi\) of \(W(\alpha)\) and so consists of all the numbers \(<\alpha\) that are also \NFolio{105}\(<\xi\), hence, since \(\xi<\alpha\), of all the numbers \(<\xi\), and it is therefore identical with \(W(\xi)\). Every initial piece of \(W(\alpha)\) is either \(W(\alpha)\) itself or a section, that is, a \(W(\xi)\) with \(\xi\leqq\alpha\). With this in hand, let \(\alpha\) and \(\beta\) be two ordinal numbers. The intersection \(D=\gD\left(W(\alpha),W(\beta)\right)\) is an initial piece of both sets, since together with a number \(\xi\), every number \(<\xi\) also belongs to \(D\). So \(D=W(\delta)\) with \(\delta\leqq\alpha\), \(\delta\leqq\beta\). This gives four cases:
\[\begin{aligned} &\delta=\alpha,\quad\delta=\beta:\alpha=\beta,\\ &\delta<\alpha,\quad\delta=\beta:\alpha>\beta,\\ &\delta=\alpha,\quad\delta<\beta:\alpha<\beta,\\ &\delta<\alpha,\quad\delta<\beta. \end{aligned}\]
But the fourth case is ruled out, since then \(\delta\) would belong to both \(W(\alpha)\) and \(W(\beta)\), and thus to \(D=W(\delta)\), whereas this set comprises only the numbers \(<\delta\).

This proves the comparability theorem:

III. \emph{Two ordinal numbers \(\alpha,\beta\) are always comparable, that is, one and only one of the three relations
\[\alpha<\beta,\quad\alpha=\beta,\quad\alpha>\beta\]
holds between them.} In particular, if \(A\subseteqq B\), then \(\alpha\leqq\beta\). For if \(\alpha>\beta\), so that \(B\) were similar to a section \(B'\) of \(A\) determined by the element \(x\), then in the similar mapping \(b'=f(b)\) of \(B\) onto \(B'\) we would have \(f(x)<x\), contrary to II.

Of course, \(A\subset B\) can hold and still \(\alpha=\beta\), since \(A\) need not be similar to a section of \(B\). For example, the infinite subsets of the natural number sequence all have type \(\omega\).

IV. \emph{Every set of ordinal numbers is a well-ordered set when these numbers are ordered by size.}

A nonvanishing set \(W\) of ordinal numbers has a first element; for if \(\alpha\) belongs to \(W\) and is not already the least number, then \(\gD\left(W,W(\alpha)\right)\), as a nonempty subset of the well-ordered set \(W(\alpha)\), has a least number, and this is the least number of \(W\). Since the same holds for every subset of \(W\), \(W\) is well-ordered and, if it is of type \(\beta\), can be written in the form
\[W=\{\alpha_0,\alpha_1,\ldots,\alpha_\eta,\ldots\}\quad(\eta<\beta)\tag{2}\]
where the order of the numbers \(\alpha_\eta\) by size is also the order of their indices.

There are ordinal numbers greater than any given ordinal number. If \(A,C\) are well-ordered \NFolio{106}and disjoint and \(C\) is nonempty, then \(A\) is a section of \(A+C\), so
\[\alpha+\gamma>\alpha\text{ for }\gamma>0;\]
conversely, every number \(\beta>\alpha\) can be expressed in this form \(\beta=\alpha+\gamma\), for if \(A\) is similar to a section \(A'\) of \(B\), then \(B=A'+C\). Since \(C\) must have at least one element, \(\alpha+1\) is the \emph{next greater} number after \(\alpha\).

For every set \(W\) of ordinal numbers there are also greater ordinal numbers.\Fn{Thus the totality of \emph{all} ordinal numbers is not a set (\Go{en-K1-1}{Chap. I, § 1}).} For the set (2), for example,
\[\alpha=\sum_\eta(\alpha_\eta+1)\]
is a number \(>W\); for we have, for each \(\eta\), \(\alpha\geqq\alpha_\eta+1>\alpha_\eta\). Among the numbers \(>W\) there is a least one, for if \(\alpha\) is not already the least, the set of numbers in \(W(\alpha)\) that are \(>W\) has a least number, and this is the one we are looking for. The reader can easily check, incidentally, that the least number \(\sigma>W\) is the type of the set
\[W(\sigma)=\gS_\eta W(\alpha_\eta+1).\]

An ordinal number \(\lambda>0\) with no immediate predecessor is called a \emph{limit number}; it is the type of a nonvanishing set \(W(\lambda)\) with no last element. The least limit number is \(\omega\). If the nonvanishing set \(W\) of ordinal numbers has no last element, then the next greater number is a limit number, which we denote by\Fn{In the sense of \Go{en-K4-4}{Chap. IV, § 4} we should write \(\limsup W\); for well-ordered sets, however, there are never any lower limits.}
\[\lambda=\lim W\]
or, in notation (2), also by
\[\lambda=\lim_\eta\alpha_\eta=\lim_\eta^{W(\beta)}\alpha_\eta\]
(where \(\beta\) too is a limit number). Every limit number \(\lambda\) is the limit of \(W(\lambda)\) and of those sets with which \(W(\lambda)\) is \emph{cofinal}. For example, \(\omega\) is the limit of the set \(W(\omega)\) of all finite numbers \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu,\penalty300 \ldots\), but also of any infinite set of finite numbers \(\alpha_0<\alpha_1<\alpha_2<\ldots\), so \(\omega=\lim\nu=\lim\alpha_\nu\).

The following relation holds between \emph{sum} and \emph{limit}. If to each number \(\eta<\beta\) an ordinal number \(\delta_\eta\) is assigned, consider the sums \((\alpha_0=0)\)
\[\alpha_\eta=\sum_\xi^{W(\eta)}\delta_\xi,\quad\alpha_\beta=\sum_\eta^{W(\beta)}\delta_\eta,\]
\NFolio{107}that is,
\[\begin{gathered} \alpha_1=\delta_0,\quad\alpha_2=\delta_0+\delta_1,\quad\alpha_3=\delta_0+\delta_1+\delta_2,\ldots\\ \alpha_\omega=\delta_0+\delta_1+\delta_2+\ldots,\quad\alpha_{\omega+1}=\delta_0+\delta_1+\delta_2+\ldots+\delta_\omega,\ldots.\end{gathered}\]
In general, \(\alpha_\beta\) is then the least number that is \(\geqq\alpha_{\eta+1}\) for every \(\eta\). It is evident that \(\alpha_\beta\geqq\alpha_{\eta+1}\), and that \(\alpha_\beta\) is the least such number follows from the formula given in \Go{en-K4-3}{Chap. IV, § 3} for the sections (initial segments) of a sum: every number \(<\alpha_\beta\) is of the form \(\alpha_\eta+\delta_\eta'\) (\(\delta_\eta'\) is a section of \(\delta_\eta\)), hence a section of \(\alpha_\eta+\delta_\eta=\alpha_{\eta+1}\), and accordingly \(<\alpha_{\eta+1}\) for a particular \(\eta\).

If in particular every \(\delta_\eta>0\), then \(\alpha_\xi<\alpha_\eta\) for \(\xi<\eta\); if, in addition, \(\beta\) is a limit number, then a number that is \(\geqq\alpha_{\eta+1}\) is also \(>\alpha_\eta\) (for every \(\eta\)) and conversely, so in this case
\[\alpha_\beta=\lim\alpha_\eta:\]
the whole sum is the limit of the set of its “partial sums.” For example, for \(\beta=\omega\) we have the formula
\[\delta_0+\delta_1+\delta_2+\ldots=\lim_\nu(\delta_0+\delta_1+\ldots+\delta_\nu),\]
which is analogous to the definition of the sum of a convergent series in analysis. For instance, for \(\delta_\nu=\omega^\nu\) \((\delta_0=1)\) we get
\[\begin{gathered} \delta_0+\delta_1=1+\omega=\omega,\\ \delta_0+\delta_1+\delta_2=\omega+\omega^2=\omega(1+\omega)=\omega^2\text{ and so on},\\ 1+\omega+\omega^2+\omega^3+\ldots=\lim_\nu\omega^\nu. \end{gathered}\]
We add here a few formulas that are important for calculating with ordinal numbers.

(A) \emph{Inequalities.} From \(\alpha<\beta\) it follows that
\[\begin{aligned} \mu+\alpha&<\mu+\beta,\\ \alpha+\mu&\leqq\beta+\mu,\\ \mu\alpha&<\mu\beta\text{ for }\mu>0,\\ \alpha\mu&\leqq\beta\mu. \end{aligned}\]
For if \(\alpha<\beta\), then \(\beta=\alpha+\gamma\) \((\gamma>0)\) and vice versa, as we have already seen; consequently,
\[\begin{aligned} \mu+\beta&=\mu+\alpha+\gamma>\mu+\alpha,\\ \mu\beta&=\mu\alpha+\mu\gamma>\mu\alpha \end{aligned}\]
the latter only when \(\mu\gamma>0\), that is, when \(\mu>0\). So a summand or a nonzero factor may be put on the left of an inequality. If we put a summand or factor on the right, the subset property gives us only \(\leqq\), not \(<\); examples are
\[1+\omega=2+\omega,\quad 1\omega=2\omega.\]

\NFolio{108}Reversing these assertions gives:
\[\begin{array}{llllll} \text{From }&\mu+\alpha<\mu+\beta&\text{ or }&\alpha+\mu<\beta+\mu&\text{ it follows that }&\alpha<\beta.\\ \text{From }&\mu+\alpha=\mu+\beta&&&\text{ it follows that }&\alpha=\beta.\\ \text{From }&\mu\alpha<\mu\beta&\text{ or }&\alpha\mu<\beta\mu&\text{ it follows that }&\alpha<\beta.\\ \text{From }&\mu\alpha=\mu\beta&\text{ and }&\mu>0&\text{ it follows that }&\alpha=\beta. \end{array}\]

From \(\alpha+\mu=\beta+\mu\) we can infer \(\alpha=\beta\) only for finite \(\mu\) (by repeatedly inferring from \(\alpha+1=\beta+1\) that \(\alpha=\beta\)); for infinite \(\mu\geqq\omega\) we have \(\alpha+\mu=\alpha+1+\mu=\alpha+2+\mu=\ldots\). From \(\alpha\mu=\beta\mu\) we can infer \(\alpha=\beta\) only when \(\mu=\nu+1\) is neither \(0\) nor a limit number; for if we assume \(\alpha\leqq\beta\), then \(\alpha\nu+\alpha=\beta\nu+\beta\geqq\alpha\nu+\beta\), so \(\alpha\geqq\beta\) and hence \(\alpha=\beta\). For \(\mu=0\), on the other hand, we always have \(\alpha\mu=\beta\mu\), and for a limit number \(\mu=\omega\pi\) (cf. \Go{en-f-109}{p. 109}) we have \(\alpha\mu=\alpha2\mu=\alpha3\mu=\ldots\).

(B) \emph{Subtraction.} If \(\beta>\alpha\), we can, as we have seen, write \(\beta=\alpha+\xi\), and the number \(\xi\) is then uniquely defined (\(\alpha+\xi=\alpha+\xi'\) implies \(\xi=\xi'\)). We denote this unique solution of the equation
\[\alpha+\xi=\beta\]
for \(\beta>\alpha\) by
\[\xi=-\alpha+\beta\]
(not \(\beta-\alpha\)), so that
\[\alpha+(-\alpha+\beta)=\beta;\]
we extend this to the case \(\beta=\alpha\) too, and then have to set \(\xi=0\). \(\xi\) is the type of the set \(W(\beta)-W(\alpha)\).

The equation
\[\eta+\alpha=\beta,\]
on the other hand, does not always have a solution \(\eta\), even under the assumption \(\beta\geqq\alpha\), which is necessary in any case; for example, the equation \(\eta+1=\omega\) cannot be solved, since \(\omega\) is the type of a set with no last element. When it can be solved, it follows from what we said above that for finite \(\alpha\) it has a single solution and for infinite \(\alpha\) infinitely many, namely, besides \(\eta\), at least \(\eta+1\), \(\eta+2,\ldots\). If the equation can be solved, we denote its \emph{least} solution by
\[\eta=\beta-\alpha\]
so that
\[(\beta-\alpha)+\alpha=\beta.\]
In particular, the immediate predecessor of a number \(\beta\), if it has one, is to be denoted by \(\beta-1\), the immediate predecessor of this number, if any, by \(\beta-2\), and so on.

(C) \emph{Division.} If \(\alpha>0\), \(\beta>0\), every number \(\zeta<\alpha\beta\) can be expressed in the form
\[\zeta=\alpha\eta+\xi\quad(\xi<\alpha,\eta<\beta).\]
\NFolio{109}This follows from the representation given in \Go{en-K4-3}{Chap. IV, § 3} for the sections (initial segments) of a product.

If \(\alpha>0\), every ordinal number \(\zeta\) can be expressed in the form
\[\zeta=\alpha\eta+\xi\quad(\xi<\alpha).\tag{3}\]
For if \(\beta\) is any number \(>\zeta\), so that \(\zeta<\beta=1\cdot\beta\leqq\alpha\beta\), we are in the case just described.

What is more, \(\xi,\eta\) are uniquely determined by \(\alpha,\zeta\). For if
\[\alpha\eta+\xi=\alpha\eta'+\xi'\quad(\xi<\alpha,\xi'<\alpha),\]
then first \(\eta=\eta'\) must hold: if, say, \(\eta<\eta'\), we would have
\[\alpha\eta+\xi<\alpha\eta+\alpha=\alpha(\eta+1)\leqq\alpha\eta'\leqq\alpha\eta'+\xi'.\]
From \(\alpha\eta+\xi=\alpha\eta+\xi'\) it then follows that \(\xi=\xi'\).

Formula (3) is exactly analogous to the corresponding formula for finite numbers; in a sense \(\eta\) is the quotient and \(\xi\) the remainder when \(\zeta\) is divided by \(\alpha\).

For example, in the case \((\alpha=2)\) every number can be expressed in one of the two forms \(2\eta\), \(2\eta+1\), so is “even” or “odd”; or, in the case \((\alpha=\omega)\), every number can be expressed in the form \(\omega\eta+\nu\) \((\nu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\), so a limit number can be expressed in the form \(\omega\eta\).

We can continue this procedure and get a chain of formulas analogous to the \emph{Euclidean algorithm} or the continued fraction expansion of rational numbers. By what we have just seen, two numbers \(\alpha_0,\alpha_1\) \((\alpha_1>0)\) determine two numbers \(\eta_1,\alpha_2\) such that
\[\alpha_0=\alpha_1\eta_1+\alpha_2\quad(\alpha_1>\alpha_2).\]
If \(\alpha_2>0\) still, then \(\alpha_1,\alpha_2\) in turn determine two numbers \(\eta_2,\alpha_3\) such that
\[\alpha_1=\alpha_2\eta_2+\alpha_3\quad(\alpha_2>\alpha_3).\]
If \(\alpha_3>0\) still, we get in turn
\[\alpha_2=\alpha_3\eta_3+\alpha_4\quad(\alpha_3>\alpha_4)\text{ and so on}.\]
Because \(\alpha_1>\alpha_2>\alpha_3>\ldots\), the process must come to an end after finitely many steps, since there is no set of ordinal numbers of type \(\omega^*\) (every set of ordinal numbers is well-ordered). So for some natural number \(n\) we must get
\[\begin{aligned} \alpha_{n-2}&=\alpha_{n-1}\eta_{n-1}+\alpha_n\quad(\alpha_{n-1}>\alpha_n>0),\\ \alpha_{n-1}&=\alpha_n\eta_n. \end{aligned}\]

\NFolio{110}Example: for \(\alpha_0=\omega3+7\), \(\alpha_1=\omega2+5\) we find:
\[\begin{aligned} \omega3+7&=(\omega2+5)\cdot1&&+(\omega+7),\\ \omega2+5&=(\omega+7)\cdot1&&+(\omega+5),\\ \omega+7&=(\omega+5)\cdot1&&+2,\\ \omega+5&=2\cdot(\omega+2)&&+1,\\ 2&=1\cdot2. \end{aligned}\]

We return to this continued fraction process later (\Go{en-K6-9}{Chap. VI, § 9}).

(D) \emph{Limit formulas.} Let \(W=\{\alpha_0,\penalty300 \alpha_1,\penalty300 \ldots,\penalty300 \alpha_\eta,\penalty300 \ldots\}\) be a set of ordinal numbers ordered by size with no last term, so that its type \(\beta\) is a limit number. Then
\[\lim_\eta(\mu+\alpha_\eta)=\mu+\lim_\eta\alpha_\eta\tag{4}\]
and
\[\lim_\eta\mu\alpha_\eta=\mu\cdot\lim_\eta\alpha_\eta\quad(\mu>0).\tag{5}\]

Proof. Let \(\alpha_\beta=\lim\alpha_\eta\), the first number that follows all the numbers of \(W\). First, if \(\xi<\eta<\beta\), then \(\alpha_\xi<\alpha_\eta\), so
\[\begin{aligned} \mu+\alpha_\xi&<\mu+\alpha_\eta,\\ \mu\alpha_\xi&<\mu\alpha_\eta\quad(\text{for }\mu>0); \end{aligned}\]
the numbers \(\mu+\alpha_\eta\) and, for \(\mu>0\), the numbers \(\mu\alpha_\eta\) thus each form a set (of type \(\beta\)) of ordinal numbers again. Moreover,
\[\mu+\alpha_\beta>\mu+\alpha_\eta;\]
thus the number \(\mu+\alpha_\beta\) is greater than all the numbers \(\mu+\alpha_\eta\). But it is the least number with this property. For if a number is to be \(>\mu+\alpha_\eta\) for every \(\eta\), and hence certainly \(>\mu\), we can take it in the form \(\mu+\alpha\), and it follows from \(\mu+\alpha>\mu+\alpha_\eta\) that \(\alpha>\alpha_\eta\), hence \(\alpha\geqq\alpha_\beta\), so \(\mu+\alpha\geqq\mu+\alpha_\beta\).

Likewise, for \(\mu>0\),
\[\mu\alpha_\beta>\mu\alpha_\eta.\]
To see that \(\mu\alpha_\beta\) is again the least number of this kind, we can take any number \(\zeta\) by (3) in the form
\[\zeta=\mu\alpha+\nu\quad(\nu<\mu).\]
If \(\zeta>\mu\alpha_\eta\) is to hold, then it follows that
\[\mu\alpha_\eta<\mu\alpha+\nu<\mu(\alpha+1),\]
so \(\alpha+1>\alpha_\eta\), and hence \(\alpha+1\geqq\alpha_\beta\). Since \(\alpha_\beta\) is a limit number, equality here is ruled out, so \(\alpha+1>\alpha_\beta\), \(\alpha\geqq\alpha_\beta\) and
\[\zeta\geqq\mu\alpha\geqq\mu\alpha_\beta.\]
This proves the formulas in question.

We cannot put the summand or factor \(\mu\) on the right in these \NFolio{111}formulas, if only because the numbers \(\alpha_\eta+\mu\) and \(\alpha_\eta\mu\) need not even form a well-ordered set with no last term.

Examples: if \(\nu\) runs through the finite ordinal numbers \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots\), then
\[\lim\nu=\omega,\]
and so
\[\begin{aligned} \lim(\omega+\nu)&=\omega+\omega=\omega2,\\ \lim(\omega2+\nu)&=\omega2+\omega=\omega3,\\ \lim\omega\nu&=\omega\omega=\omega^2\text{ and so on}.\end{aligned}\]

We close this section by laying out the \emph{beginning of the number sequence}, that is, the set \(W(\alpha)\) for sufficiently large \(\alpha\). First come the finite numbers
\[0,1,2,\ldots.\]
These are followed, as the type of the set of these numbers, by the number \(\omega\), which in turn is followed by \(\omega+1\), \(\omega+2\), and so on, thus
\[\omega,\omega+1,\omega+2,\ldots.\]
After these numbers comes, as the type of the set
\[\{0,1,2,\ldots,\omega,\omega+1,\omega+2,\ldots\},\]
which consists of two sequences, the number \(\omega+\omega=\omega2\), and accordingly
\[\omega2,\omega2+1,\omega2+2,\ldots.\]
After these in turn, as the type of a set consisting of three sequences, comes the number \(\omega3\), so
\[\omega3,\omega3+1,\omega3+2,\ldots\text{ and so on}.\]
The set of all these sequences, a sequence of sequences, has type
\[\omega+\omega+\omega+\ldots=\omega\omega=\omega^2,\]
and this is the first number after all the numbers \(\omega\nu_1+\nu_0\) (\(\nu_0,\nu_1\) finite), but also the first after all the numbers \(\omega\nu\).

The sequence of ordinal numbers always proceeds by the principle that \(\alpha\) is the type of the set \(W(\alpha)\) of all preceding numbers. Let us indicate the next few steps. Immediately after \(\omega^2\) come \(\omega^2+1,\penalty300 \omega^2+2,\penalty300 \ldots,\penalty300 \omega^2+\omega\) and so on, that is, the numbers
\[\omega^2+\omega\nu_1+\nu_0\]
in the same order as the numbers \(\omega\nu_1+\nu_0\) before \(\omega^2\). The set of all these numbers and of the preceding ones now consists of two double sequences of type \(\omega^2\), so it has type \(\omega^2+\omega^2=\omega^22\). So now come the numbers
\[\omega^22+\omega\nu_1+\nu_0,\]
\NFolio{112}then the numbers
\[\omega^23+\omega\nu_1+\nu_0\text{ and so on},\]
and after all the numbers so far,
\[\omega^2\nu_2+\omega\nu_1+\nu_0\quad(\nu_0,\nu_1,\nu_2\text{ finite}),\]
there follows as their limit the type of a sequence of double sequences, that is,
\[\omega^2+\omega^2+\omega^2+\ldots=\omega^2\omega=\omega^3,\]
the type of a triple sequence and, at the same time, for example, the first number after all the numbers \(\omega^2\nu\) \((\lim\omega^2\nu=\omega^2\omega=\omega^3)\).

Thus the beginning of \(W(\alpha)\) for sufficiently large \(\alpha\) consists of the \emph{polynomials} in \(\omega\)
\[\omega^m\nu_m+\omega^{m-1}\nu_{m-1}+\ldots+\omega^2\nu_2+\omega\nu_1+\nu_0\]
with finite coefficients \(\nu_0\nu_1\ldots\nu_m\). The next number after all of these, or the limit of the set \(\{\omega,\penalty300 \omega^2,\penalty300 \omega^3,\penalty300 \ldots\}\), cannot be expressed in the form we have used so far and, unless we want to keep to a representation like
\[\omega+\omega^2+\omega^3+\ldots,\]
calls for a new symbol. The definition of \emph{products} and \emph{powers} to be discussed in \Go{en-K5-4}{§ 4} lets us put off introducing this symbol until later and still use the symbol \(\omega^\omega\) for the number now in question.

\UnitStart{K5-3}{2}{§ 3. Transfinite Induction}{0}
\SecTitle{§ 3. Transfinite Induction.}
At this point the reader will be glad to take a brief look back and will not withhold their admiration from G. Cantor's brilliant creation, the system of ordinal numbers. The last considerations about the beginning of this system show that the seemingly paradoxical idea of continuing the process of counting beyond the finite number sequence really can be carried out, and not in some hazy fashion with dubious symbols for infinity like \(\infty\), but according to a precise law that at each place in the number system uniquely determines the next number as the type of the set of all the preceding numbers. For well-ordered sets this also fulfills the requirement that counting should “count” not just the whole set but its elements too, assigning them definite number symbols as numbers or indices; for the elements of a well-ordered set \(A\) of type \(\alpha\) are counted in just this sense by the numbers in the set \(W(\alpha)\), that is, they are represented one-to-one.

We will see the scope of this theory of ordinal numbers in many other places. Here we must first point out a far-reaching analogy with the sequence of finite numbers \NFolio{113}(by which, for the sake of formal agreement, we mean the sequence of natural numbers including \(0\), that is, the sequence \(\nu=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\)): the applicability of what is called \emph{mathematical induction}. The reader knows from countless examples the \emph{inference from \(\nu\) to \(\nu+1\)}, which says that a statement \(f(\nu)\) about the finite number \(\nu\) is true for every \(\nu\) if \(f(0)\) is true and if from the truth of \(f(\nu)\) we can infer that of \(f(\nu+1)\). In the realm of finite and infinite ordinal numbers there is a similar way to reason, namely:\Fn{A statement (e.g. \(\alpha+1>\alpha\)) can refer to \emph{every} ordinal number, although the totality of all ordinal numbers is not a consistent set; the same holds for a function of \(\alpha\).}

\emph{A statement \(f(\alpha)\) about the ordinal number \(\alpha\) is true for every \(\alpha\) provided \(f(0)\) is true and provided we can infer the truth of \(f(\alpha)\) from the truth of all \(f(\xi)\) for \(\xi<\alpha\).}

Indeed, if, say, \(f(\beta)\) were false, the set of numbers in \(W(\beta+1)\) (that is, numbers \(\leqq\beta\)) for which \(f(\alpha)\) is false would be nonempty, and as a set of ordinal numbers it would have a first element \(\alpha\); so \(\alpha\) would be the least number for which \(f(\alpha)\) is false. Here \(\alpha>0\), since \(f(0)\) was assumed true. For all numbers \(\xi<\alpha\), \(f(\xi)\) is true, but by hypothesis the truth of \(f(\alpha)\) was to follow from this, and so we must reject the assumption that \(f(\alpha)\) is false.

We will often have occasion to use this mathematical induction in the realm of finite and infinite ordinal numbers (transfinite induction).

But we can not only draw \emph{inferences} inductively; we can also \emph{define} inductively. If \(f(\alpha)\) now stands not for a statement about \(\alpha\) but for a thing assigned to the number \(\alpha\), a \emph{function} of \(\alpha\) (for example, \(f(\alpha)\) can again be an ordinal number determined by \(\alpha\), say \(f(\alpha)=\alpha^2\), or a set determined by \(\alpha\), such as \(f(\alpha)=W(\alpha)\), and the like), then the procedure for inductive definition is as follows:

\emph{\(f(\alpha)\) is defined for every \(\alpha\) provided \(f(0)\) is defined and provided the definitions of all \(f(\xi)\) for \(\xi<\alpha\) give a definition of \(f(\alpha)\) as well.}

It is evident how to change the wording of these theorems if we want to prove the assertion \(f(\alpha)\) or define the function \(f(\alpha)\) only for the numbers \(\alpha\geqq\beta\) (instead of \(\alpha\geqq0\)); we then have to assume \(f(\beta)\), rather than \(f(0)\), to be true or defined, respectively.

We will make an application of transfinite induction \NFolio{114}that will recur in several special cases below. Suppose that to each ordinal number \(\alpha\) we have already assigned a second ordinal number \(f(\alpha)\). We call the function \(f(\alpha)\) so defined a \emph{normal function}\Fn{We could also call it a monotonic \emph{continuous} function, by analogy with the continuity condition \(f(\lim x)=\lim f(x)\) for real functions of a real variable.} if it \emph{increases monotonically}, that is,
\[f(\alpha)<f(\beta)\text{ for }\alpha<\beta,\]
and if it satisfies the \emph{limit condition}
\[f(\alpha)=\lim f(\xi)\text{ for }\alpha=\lim\xi,\]
where \(\xi\) is to run through the set \(W(\alpha)\) or through a subset with which \(W(\alpha)\) is cofinal. By \Go{en-K5-2}{§ 2}, (A) (D), for example, \(f(\alpha)=\mu+\alpha\) and \(f(\alpha)=\mu\alpha\) (the latter for \(\mu>0\)) are normal functions.

By monotonicity we always have
\[f(\alpha)\geqq\alpha;\]
for if \(f(\alpha)<\alpha\) held, the function \(\xi'=f(\xi)\) would give a similar mapping of the set \(W(\alpha+1)\) onto a subset of \(W(\alpha)\), contrary to the theorem in \Go{en-K5-2}{§ 2}, II.

On the other hand, the limit property implies that we cannot have \(f(\alpha)>\alpha\) throughout: there must be numbers \(\alpha\), and indeed infinitely many, for which \(f(\alpha)=\alpha\). Let us call these the \emph{critical} numbers for the normal function \(f(\alpha)\), and those for which \(f(\alpha)>\alpha\) ordinary numbers. For if \(\alpha_0\) is an ordinary number, we form
\[\alpha_1=f(\alpha_0),\quad\alpha_2=f(\alpha_1),\quad\alpha_3=f(\alpha_2),\ldots.\]
Then, since \(f(\alpha)\) increases monotonically and \(\alpha_0\) is an ordinary number, we have
\[\begin{aligned} &\alpha_0<\alpha_1,\quad f(\alpha_0)<f(\alpha_1),\\ &\alpha_1<\alpha_2,\quad f(\alpha_1)<f(\alpha_2),\\ &\alpha_2<\alpha_3,\quad f(\alpha_2)<f(\alpha_3)\text{ and so on}.\end{aligned}\]
If we now form the limit
\[\alpha=\lim\alpha_\nu=\lim\alpha_{\nu+1},\]
then by the limit property of normal functions it follows that
\[f(\alpha)=\lim f(\alpha_\nu)=\lim\alpha_{\nu+1}=\alpha.\]
So \(\alpha\) is a critical number, and, incidentally, the least critical number \(>\alpha_0\); for if \(\beta=f(\beta)\) and \(\beta>\alpha_0\), then \(f(\beta)>f(\alpha_0)\), so \(\beta>\alpha_1\), then \(f(\beta)>f(\alpha_1)\), so \(\beta>\alpha_2\), and so on, hence \(\beta\geqq\lim\alpha_\nu\).

This reasoning further shows that for every set of critical numbers there is a greater critical number; for if \(K\) \NFolio{115}is a set of critical numbers and \(\alpha_0\) a number that follows all the numbers of \(K\), then either \(\alpha_0\) is itself critical or, if it is an ordinary number, the procedure above gives a critical number \(\alpha>\alpha_0\).

The limit of a set of critical numbers is again a critical number; for if \(\alpha_\beta=\lim_\eta\alpha_\eta\) \((\eta<\beta)\) and the \(\alpha_\eta\) are critical numbers, then
\[f(\alpha_\beta)=\lim_\eta f(\alpha_\eta)=\lim_\eta\alpha_\eta=\alpha_\beta.\]

We now define a function \(\varkappa_\alpha=g(\alpha)\) by transfinite induction as follows: let \(\varkappa_0\) be the least critical number for the normal function \(f(\alpha)\), and for \(\alpha>0\) let \(\varkappa_\alpha\) be the least critical number that follows all the critical numbers \(\varkappa_\xi\) (for \(\xi<\alpha\)). Each critical number is thus given an index, namely the type of the set of all the preceding critical numbers. It is evident that the function \(g(\alpha)\) is again a normal function; that it increases with its index follows from the definition, and for \(\alpha=\lim\xi\) we have \(\varkappa_\alpha=\lim\varkappa_\xi\), for the right-hand side is a critical number and the least number \(>\varkappa_\xi\), hence the least critical number \(>\varkappa_\xi\). So again \(g(\alpha)\geqq\alpha\), there are in turn critical numbers \(\alpha=g(\alpha)\) for this normal function, and from them comes a third normal function \(h(\alpha)\), and so on.

\emph{Examples.} If \(\mu\) is a fixed ordinal number, then \(f(\alpha)=\mu+\alpha\) is a normal function. Suppose \(\mu>0\) (for \(\mu=0\), with \(f(\alpha)=\alpha\), all numbers are critical), so \(f(0)>0\), and thus the number \(0\) is ordinary. The least critical number is the limit of
\[f(0)=\mu,f(\mu)=\mu2,f(\mu2)=\mu3,\ldots,\]
that is, the number \(\mu\omega\); indeed,
\[f(\mu\omega)=\mu+\mu\omega=\mu(1+\omega)=\mu\omega.\]
From there on all numbers are critical, as is easy to see, so
\[\varkappa_\alpha=g(\alpha)=\mu\omega+\alpha.\]
The function \(f(\alpha)=\alpha+\mu\), assuming \(\mu>0\), always gives \(f(\alpha)>\alpha\); from this we can conclude that it is not a normal function. In fact, \(f(\alpha)\) need not increase monotonically, nor does it have the limit property (for example, for \(\mu=1\), \(f(\omega)=\omega+1\) is not the limit of the numbers \(f(0),\penalty300 f(1),\penalty300 f(2),\penalty300 \ldots=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)).

If \(\mu>0\), then \(f(\alpha)=\mu\alpha\) is also a normal function. Leaving aside the trivial case \(\mu=1\), where all numbers are critical, let us assume \(\mu>1\). Then the number \(0\) is critical, because \(f(0)=0\); the \NFolio{116}number \(1\) is ordinary, because \(f(1)=\mu>1\), and the first critical number \(>1\) is thus the limit\Fn{Anticipating the definition of powers in the next section, we would denote this limit by \(\mu^\omega\), which does indeed give
\[f(\mu^\omega)=\mu\cdot\mu^\omega=\mu^{1+\omega}=\mu^\omega.\]
} of the sequence
\[1,f(1)=\mu,f(\mu)=\mu^2,f(\mu^2)=\mu^3,\ldots.\]
If we call this first critical number different from \(0\) by the name \(\varkappa\) (so \(\varkappa_0=0\), \(\varkappa_1=\varkappa\)), we can easily determine all the critical numbers. By \Go{en-K5-2}{§ 2} (C), every number \(\alpha\) can be expressed in the form
\[\alpha=\varkappa\eta+\xi\quad(\xi<\varkappa).\]
It follows that
\[f(\alpha)=\mu(\varkappa\eta+\xi)=\mu\varkappa\eta+\mu\xi=\varkappa\eta+\mu\xi.\]
Now for \(0<\xi<\varkappa\) the number \(\xi\) is ordinary, so \(\mu\xi>\xi\), and hence
\[f(\alpha)>\varkappa\eta+\xi=\alpha.\]
Therefore \(\alpha\) can be critical only for \(\xi=0\), that is, the critical numbers must be of the form \(\varkappa\eta\), and this condition is also sufficient. Hence
\[\varkappa_\alpha=g(\alpha)=\varkappa\alpha;\]
the critical numbers are \(0,\penalty300 \varkappa,\penalty300 \varkappa2,\penalty300 \varkappa3,\penalty300 \ldots\).

The function \(f(\alpha)=\alpha\mu\), \(\mu>1\), is not a normal function, since for \(\alpha>0\) we always have \(f(\alpha)>\alpha\).

The function \(f(\alpha)=\alpha^2\) is not one either, since for \(\alpha>1\) we always have \(f(\alpha)>\alpha\).

We get more general normal functions by \emph{iteration} of a function that is not itself a normal function. Suppose that to each ordinal number \(\alpha\) there is assigned a second ordinal number \(\varphi(\alpha)>\alpha\). We then define the function \(f(\alpha)\) by induction as follows: \emph{let \(f(0)\) be any given ordinal number, and for \(\alpha>0\) let \(f(\alpha)\) be the least number that is \(\geqq\varphi\left(f(\xi)\right)\) for every \(\xi<\alpha\).}

For \(\alpha<\beta\) we have
\[\varphi\left(f(\beta)\right)>f(\beta)\geqq\varphi\left(f(\alpha)\right)>f(\alpha);\]
thus \(f(\alpha)\) and \(\varphi\left(f(\alpha)\right)\) are monotonically increasing functions. Consequently, for a number \(\alpha+1\) with an immediate predecessor,
\[f(\alpha+1)=\varphi\left(f(\alpha)\right);\]
for when \(\xi<\alpha+1\) (that is, \(\xi\leqq\alpha\)), we have \(\varphi\left(f(\xi)\right)\leqq\varphi\left(f(\alpha)\right)\). For a limit number \(\alpha\), on the other hand,
\[f(\alpha)=\lim_\xi f(\xi)\quad(\xi<\alpha),\]
so \(f(\alpha)\) is a normal function. For by definition we must have
\[f(\alpha)\geqq\varphi\left(f(\xi)\right)=f(\xi+1)>f(\xi),\]
\NFolio{117}so \(f(\alpha)\) must exceed every \(f(\xi)\). Conversely, a number that exceeds every \(f(\xi)\) also exceeds every \(f(\xi+1)\) (since \(\xi+1\) belongs to \(W(\alpha)\) along with \(\xi\)), and so is certainly \(\geqq\varphi\left(f(\xi)\right)\). The least of these numbers is \(\lim f(\xi)\), so \(f(\alpha)\) agrees with this limit.

The first of the \(f(\alpha)\), if we write \(f(\alpha)=\beta_\alpha\) for short, are the numbers
\[\begin{gathered} \beta_0,\beta_1=\varphi(\beta_0),\beta_2=\varphi(\beta_1),\beta_3=\varphi(\beta_2),\ldots\\ \beta_\omega=\lim\beta_\nu,\beta_{\omega+1}=\varphi(\beta_\omega),\ldots.\end{gathered}\]

If the generating function \(\varphi(\alpha)\) does not satisfy the inequality \(\varphi(\alpha)>\alpha\) throughout, but only for \(\alpha\geqq\alpha_0\), then we must also choose \(f(0)\geqq\alpha_0\); in all other respects nothing changes.

If, for example, we choose \(\varphi(\alpha)=\alpha+\mu\) for \(\mu>0\) as the generating function and set \(f(0)=0\), we get
\[\beta_0=0,\beta_1=\mu,\beta_2=\mu2,\ldots,\beta_\omega=\mu\omega,\beta_{\omega+1}=\mu(\omega+1),\ldots,\]
and in general \(f(\alpha)=\mu\alpha\); multiplication has thus been derived from iterated addition. This shows us how to define exponentiation by iterated multiplication.

\UnitStart{K5-4}{2}{§ 4. Powers and Products}{0}
\SecTitle{§ 4. Powers and Products.}
For unordered sets we have defined powers and products as sets of complexes of elements; for ordered sets, to be able to arrange these sets of complexes of elements lexicographically, we confined ourselves to products of finitely many factors. In the next chapter we will also define ordered products of infinitely many factors, as lexicographically ordered \emph{subsets} of those sets of complexes (which in general cannot be ordered lexicographically as a whole). The definition of products and powers of ordinal numbers to be given in this section seems to stand entirely on its own and in isolation; in the next chapter, however, we will fit it into the general system as a special case. We have made this remark in advance to warn the reader from the outset against a mistaken inference about \emph{cardinalities}: whereas by our definitions the type \(\alpha+\beta\) has cardinality \(\mathfrak{a}+\mathfrak{b}\) and the type \(\alpha\beta\) has cardinality \(\mathfrak{a}\mathfrak{b}\) (if \(\alpha,\beta\) have cardinalities \(\mathfrak{a},\mathfrak{b}\)), it is by no means the case that the power \(\alpha^\beta\) we now define will have cardinality \(\mathfrak{a}^{\mathfrak{b}}\) --- which from our present standpoint is explained by the fact that for the moment we are not working with those sets of complexes at all, and in the next chapter will be explained by the fact that the set of type \(\alpha^\beta\) is only a part of that set of complexes of cardinality \(\mathfrak{a}^{\mathfrak{b}}\). For example, we will have \(2^\omega=\omega\), whereas \(2^{\aleph_0}>\aleph_0\).

\NFolio{118}We first define the \emph{power} \(\mu^\alpha\) by induction, treating it, for fixed base \(\mu\), as a function of the exponent \(\alpha\) and expressing \(\mu^\alpha\) by means of all the \(\mu^\xi\) for \(\xi<\alpha\). To exclude trivial cases, we take the base to be \(>1\).\Fn{We would define \(1^\alpha\) to be \(=1\), and \(0^\alpha\) for \(\alpha>0\) to be \(=0\) in any case; as for \(0^0\), either of the two values \(0\) and \(1\) seems admissible. Of course, the only purpose of these definitions is to make the power formulas below hold in general.} We then define \(\mu^0=1\) and, for \(\alpha>0\), \emph{\(\mu^\alpha\) as the least number \(\geqq\mu^\xi\cdot\mu\).}

This is thus a special case (cf. the end of \Go{en-K5-3}{§ 3}) of generating a normal function \(f(\alpha)\) by iterating a function \(\varphi(\alpha)>\alpha\). For if we set \(\varphi(\alpha)=\alpha\mu\), with \(\mu>1\), then \(\varphi(\alpha)>\alpha\) at least for \(\alpha\geqq1\); so if we define \(f(0)=1\) and \(f(\alpha)\) as the least number \(\geqq f(\xi)\cdot\mu\), then \(f(\alpha)\) agrees with \(\mu^\alpha\) as just defined. Exponentiation is defined by iterated multiplication.

Since \(\mu^\alpha\) is a normal function, we have
\[\mu^\alpha<\mu^\beta\text{ for }\alpha<\beta,\tag{1}\]
\[\mu^\alpha=\lim\mu^\xi\text{ for }\alpha=\lim\xi,\tag{2}\]
where \(\xi\) is to run through the set \(W(\alpha)\) or a subset with which \(W(\alpha)\) is cofinal; in fuller notation we write
\[\mu^{\alpha_\beta}=\lim_\eta\mu^{\alpha_\eta}\text{ for }\alpha_\beta=\lim_\eta\alpha_\eta.\tag{3}\]
Finally, for a number with a predecessor,
\[\mu^{\alpha+1}=\mu^\alpha\cdot\mu.\tag{4}\]

\emph{Examples.} We always have
\[\mu^1=\mu^0\cdot\mu=\mu,\quad\mu^2=\mu^1\cdot\mu=\mu\cdot\mu,\quad\mu^3=\mu^2\cdot\mu=\mu\cdot\mu\cdot\mu,\ldots,\]
and we have already made use of this.

\(\mu^\omega\) is the limit of the set of these numbers, for example,
\[\begin{aligned} 2^\omega&=\lim2^\nu=\omega,\text{ likewise }\omega=3^\omega=4^\omega=\ldots;\\ \omega^\omega&=\lim\omega^\nu=\omega+\omega^2+\omega^3+\ldots.\end{aligned}\]
Further, \(\mu^{\omega+1}=\mu^\omega\cdot\mu\), for example,
\[\begin{aligned} 2^{\omega+1}&=2^\omega\cdot2=\omega\cdot2=\omega+\omega,\\ \omega^{\omega+1}&=\omega^\omega\cdot\omega=\omega^\omega+\omega^\omega+\omega^\omega+\ldots.\end{aligned}\]

The \emph{power rules}
\[\mu^\alpha\cdot\mu^\beta=\mu^{\alpha+\beta},\quad(\mu^\alpha)^\beta=\mu^{\alpha\beta}\tag{5}\]
hold and can be seen as special cases of the associative law of multiplication; since the commutative law does not hold, the rule valid for finite numbers,
\[\mu^\alpha\cdot\nu^\alpha=(\mu\nu)^\alpha,\]
\NFolio{119}does not hold here (for example, even \(\mu^2\nu^2=\mu\mu\nu\nu\) and \((\mu\nu)^2=\mu\nu\mu\nu\) are different in general).

We prove the power rules again by induction, showing that they hold for \(\beta>0\) if they hold for every \(\eta<\beta\) (they hold for \(\beta=0\)). Instead of going back to the general definition of a power, we can also use formulas (2), (3), and (4).

If \(\beta=\gamma+1\) has an immediate predecessor \(\gamma=\beta-1\), then
\[\begin{gathered} \mu^\alpha\cdot\mu^\beta=\mu^\alpha\cdot\mu^{\gamma+1}=\mu^\alpha\cdot\mu^\gamma\cdot\mu=\mu^{\alpha+\gamma}\cdot\mu=\mu^{\alpha+\gamma+1}=\mu^{\alpha+\beta},\\ (\mu^\alpha)^\beta=(\mu^\alpha)^{\gamma+1}=(\mu^\alpha)^\gamma\cdot\mu^\alpha=\mu^{\alpha\gamma}\cdot\mu^\alpha=\mu^{\alpha\gamma+\alpha}=\mu^{\alpha(\gamma+1)}=\mu^{\alpha\beta}; \end{gathered}\]
the proof of the second formula already uses the first.

If \(\beta\) is a limit number, \(\beta=\lim\eta\), then
\[\begin{aligned} \mu^\alpha\cdot\mu^\beta&=\mu^\alpha\cdot\lim\mu^\eta=\lim\mu^\alpha\cdot\mu^\eta=\lim\mu^{\alpha+\eta}\\ &=\mu^{\lim(\alpha+\eta)}=\mu^{\alpha+\lim\eta}=\mu^{\alpha+\beta}, \end{aligned}\]
and for \(\alpha>0\) (the power rules are trivial for \(\alpha=0\))
\[(\mu^\alpha)^\beta=\lim(\mu^\alpha)^\eta=\lim\mu^{\alpha\eta}=\mu^{\lim\alpha\eta}=\mu^{\alpha\cdot\lim\eta}=\mu^{\alpha\beta}.\]

To define a \emph{product} of ordinal numbers, we again suppose that to each ordinal number \(\alpha\) an ordinal number \(\mu_\alpha\) is assigned, and regard the product to be defined,
\[\prod_\xi^{W(\alpha)}\mu_\xi=\mu_0\mu_1\ldots\mu_\xi\ldots,\]
as a function of \(\alpha\), which we also call the exponent of the product (not the argument). We define this function \(f(\alpha)\), whose values for the first numbers are thus
\[f(1)=\mu_0,\quad f(2)=\mu_0\mu_1,\quad f(3)=\mu_0\mu_1\mu_2,\ldots,\]
by induction as the first number \(\geqq f(\xi)\cdot\mu_\xi\) for all \(\xi<\alpha\). The reader will easily see that, as in (2) and (4),
\[f(\alpha+1)=f(\alpha)\cdot\mu_\alpha\]
and that, if all factors are \(>1\), for a limit number \(\alpha\) we have
\[f(\alpha)=\lim_\xi f(\xi).\]
We will not develop the associative law for this multiplication, since we will have to prove it in general later (\Go{en-K6-4}{Chap. VI, § 4}).

\emph{Examples}:
\[\begin{gathered} 2\cdot2\cdot2\ldots=\lim2^\nu=2^\omega=\omega,\\ 1\cdot2\cdot3\cdot4\ldots=\lim\nu!=\omega,\\ \omega\cdot\omega\cdot\omega\ldots=\lim\omega^\nu=\omega^\omega,\\ \omega\omega\omega\ldots\omega\omega\omega\ldots=\omega^{\omega+\omega}=\omega^{\omega2}=\omega^\omega\cdot\omega^\omega=(\omega^\omega)^2,\\ \omega^\omega\cdot\omega^\omega\cdot\omega^\omega\ldots=(\omega^\omega)^\omega=\omega^{\omega\omega}=\omega^{\omega^2}\text{ and so on}.\end{gathered}\]

\NFolio{120}With the powers of a base \(\beta>1\), every ordinal number can be expressed much as every finite number can be expressed by powers of \(10\) in the usual decimal representation. Let \(\beta^\alpha\) be the first power of \(\beta\) that is \(>\zeta\) (there are such powers, since \(f(\alpha)=\beta^\alpha\) is a normal function, so \(\beta^\alpha\geqq\alpha\) and, for example, \(\beta^{\zeta+1}\geqq\zeta+1>\zeta\)). Here \(\alpha\) cannot be a limit number; otherwise for \(\xi<\alpha\) we would also have \(\xi+1<\alpha\), and hence
\[\beta^\xi<\beta^{\xi+1}\leqq\zeta<\beta^\alpha,\]
so \(\zeta\) would be a number between \(\beta^\xi\) and \(\beta^\alpha\) (for every \(\xi\)), whereas \(\beta^\alpha=\lim\beta^\xi\) is, after all, the first number after all the \(\beta^\xi\). So if we rule out the case \(\alpha=0\), \(\zeta=0\), then \(\alpha\) is a number with an immediate predecessor. Writing it now as \(\alpha+1\), we find accordingly that \(\zeta>0\) uniquely determines a number \(\alpha\) such that
\[\beta^\alpha\leqq\zeta<\beta^{\alpha+1}.\]
As a number \(<\beta^\alpha\cdot\beta\), \(\zeta\) can be expressed (\Go{en-K5-2}{§ 2}, (C)) in the form
\[\zeta=\beta^\alpha\eta+\zeta_1\quad(\eta<\beta,\zeta_1<\beta^\alpha),\]
where \(\eta\) and \(\zeta_1\) are also uniquely determined by \(\zeta\). If \(\zeta_1=0\), the expansion is complete; if \(\zeta_1>0\), then \(\zeta_1\) in turn determines three numbers \(\alpha_1,\eta_1,\zeta_2\) such that
\[\begin{aligned} &\beta^{\alpha_1}\leqq\zeta_1<\beta^{\alpha_1+1},\\ &\zeta_1=\beta^{\alpha_1}\eta_1+\zeta_2\quad(\eta_1<\beta,\zeta_2<\beta^{\alpha_1}); \end{aligned}\]
if \(\zeta_2>0\) still, we next get
\[\begin{aligned} &\beta^{\alpha_2}\leqq\zeta_2<\beta^{\alpha_2+1},\\ &\zeta_2=\beta^{\alpha_2}\eta_2+\zeta_3\quad(\eta_2<\beta,\zeta_3<\beta^{\alpha_2})\text{ and so on}.\end{aligned}\]
Here
\[\zeta\geqq\beta^\alpha>\zeta_1\geqq\beta^{\alpha_1}>\zeta_2\geqq\beta^{\alpha_2}>\ldots,\]
hence
\[\begin{aligned} &\zeta>\zeta_1>\zeta_2>\ldots,\\ &\alpha>\alpha_1>\alpha_2>\ldots,\end{aligned}\]
and \(\eta,\penalty300 \eta_1,\penalty300 \eta_2,\penalty300 \ldots\) are \(>0\). Since there is no set of ordinal numbers of type \(\omega^*\), after a finite series of steps the procedure must lead to a last term different from \(0\),
\[\zeta_n=\beta^{\alpha_n}\eta_n,\]
and we have thus found the representation of \(\zeta\)
\[\zeta=\beta^\alpha\eta+\beta^{\alpha_1}\eta_1+\beta^{\alpha_2}\eta_2+\ldots+\beta^{\alpha_n}\eta_n\]
where
\[\alpha>\alpha_1>\alpha_2>\ldots>\alpha_n(\geqq0)\]
and
\[0<\eta,\eta_1,\eta_2,\ldots,\eta_n<\beta;\]
\NFolio{121}the coefficients \(\eta\) and the exponents \(\alpha\) alike are uniquely determined by \(\zeta\). Thus, for example, with base \(\beta=2\), every number \(>0\) can be expressed in the form
\[\zeta=2^\alpha+2^{\alpha_1}+2^{\alpha_2}+\ldots+2^{\alpha_n}\]
and with base \(\omega\) in the form
\[\zeta=\omega^\alpha\nu+\omega^{\alpha_1}\nu_1+\omega^{\alpha_2}\nu_2+\ldots+\omega^{\alpha_n}\nu_n\]
with \emph{natural} coefficients \((=1,\penalty300 2,\penalty300 3,\penalty300 \ldots)\).

But it may happen that this representation does not express the number \(\zeta\) in terms of smaller numbers at all, and that the first exponent is once again \(\zeta\) itself: \(\zeta=\beta^\zeta\). This happens when \(\zeta\) is a \emph{critical} number for the \emph{normal function} \(f(\alpha)=\beta^\alpha\) (still assuming \(\beta>1\)). Since \(f(0)=1>0\) for every \(\beta\), the number \(0\) is always ordinary, and the first critical number is the limit of the sequence
\[f(0)=1,f(1)=\beta,f(\beta)=\beta^\beta,f(\beta^\beta)=\beta^{\beta^\beta},\ldots.\]
For \(\beta=2\), the first critical number is therefore \(\omega=2^\omega\); and likewise for \(\beta=3,4,\ldots\). For \(\beta=\omega\) it is the limit of
\[1,\omega,\omega^\omega,\omega^{\omega^\omega},\ldots,\]
and for this number \(\varkappa\), \(\varkappa=\omega^\varkappa\) would be the representation with base \(\omega\), so here the exponent is again \(\varkappa\) itself.\Fn{G. Cantor calls these critical numbers for the normal function \(f(\alpha)=\omega^\alpha\) \emph{epsilon numbers}.} This number is the first after \(\omega\) to require a new symbol, whereas all the earlier ones can be expressed in terms of \(\omega\) by the laws of operation, including exponentiation; we saw before that without exponentiation \(\omega^\omega\) would already call for a new symbol. In any case, we know that forming \emph{finite complexes} of symbols in a finite or countable system of symbols can only ever designate a countable set of things, even if we admit several alphabets, digits on, above, and below the line (exponents and indices), periods, commas, brackets, strokes, spaces, and so on, as symbols; so once we have formed all the ordinal numbers that can be designated with a given system of symbols, the first ordinal number not designated, for example, the first greater one, calls for a new symbol.

Note that we have spoken here only of finite complexes of symbols of the system. As soon as we introduce sequences and their limit elements, sums of infinitely many summands, and the like, the set of things designated need no longer be countable; but the fact that for a set of numbers designated in this way the next greater ordinal number calls for a new symbol of course still holds.

\UnitStart{K5-5}{2}{§ 5. Alephs and Number Classes}{0}
\NFolio{122}\SecTitle{§ 5. Alephs and Number Classes.}
For the time being, we will use \emph{cardinal number} to mean only the cardinality of a well-ordered set.\Fn{Earlier we treated cardinal number and cardinality as synonyms, and the distinction we are making at the moment will disappear again once we have proved the well-ordering theorem (\Go{en-K5-7}{§ 7}).} The cardinal numbers include the natural numbers (and zero) as the cardinalities of finite sets; the cardinalities of infinite well-ordered sets are called \emph{alephs}, after the first letter of the Hebrew alphabet. We already know one such aleph, namely the cardinality \(\aleph_0\) of the set of natural numbers, and we know that it is the smallest infinite cardinality of all, and thus in particular the smallest aleph.

Let \(A,B\) be two well-ordered sets of types \(\alpha,\beta\) and cardinalities \(\mathfrak{a},\mathfrak{b}\). By the comparability of ordinal numbers, three cases are possible:

\emph{Either} \(\alpha=\beta\), and \(A\) is similar to \(B\); then \(A\) is also equivalent to \(B\), so \(\mathfrak{a}=\mathfrak{b}\).

\emph{Or} \(\alpha<\beta\), and \(A\) is similar to a section of \(B\), so \(A\) is equivalent to a subset of \(B\), hence \(\mathfrak{a}\leqq\mathfrak{b}\).

\emph{Or} \(\alpha>\beta\), and \(B\) is similar to a section of \(A\) and equivalent to a subset of \(A\), hence \(\mathfrak{a}\geqq\mathfrak{b}\).

In every case, then, the two cardinal numbers \(\mathfrak{a}\) and \(\mathfrak{b}\) are \emph{comparable} (\Go{en-K3-2}{Chap. III, § 2}). Until now, after all, we have not been able to prove that any two cardinalities whatever are comparable; now we can see the way to do it: as soon as we have proved (\Go{en-K5-7}{§ 7}) that every set can be well-ordered, so that every cardinality is a cardinal number, this gap will be filled.

The table
\[\begin{array}{llll} \text{from }&\alpha<\beta,&\alpha=\beta,&\alpha>\beta\\ \text{it follows }&\mathfrak{a}\leqq\mathfrak{b},&\mathfrak{a}=\mathfrak{b},&\mathfrak{a}\geqq\mathfrak{b}\end{array}\]
gives us, in the other direction,
\[\begin{array}{lll} \text{from }&\mathfrak{a}<\mathfrak{b},&\mathfrak{a}>\mathfrak{b}\\ \text{it follows }&\alpha<\beta,&\alpha>\beta, \end{array}\]
whereas nothing follows from \(\mathfrak{a}=\mathfrak{b}\); that is, in this case any of the three relations \(\alpha\lesseqqgtr\beta\) is still possible. For example, we already know a large set of distinct ordinal numbers
\[\omega,\omega+1,\omega+2,\ldots,\omega2,\omega3,\ldots,\omega^2,\omega^3,\ldots,\]
all of which have the same cardinality \(\aleph_0\).

We denote the set of all distinct ordinal numbers of a given cardinality \(\mathfrak{a}\) by \(Z(\mathfrak{a})\) and call it a \NFolio{123}\emph{number class}; it is thus a subset of the \emph{class of types} \(T(\mathfrak{a})\), which in turn comprises all the distinct order types of this cardinality \(\mathfrak{a}\) (\Go{en-K4-7}{Chap. IV, § 7}). For example, the ordinal numbers just mentioned belong to the number class \(Z(\aleph_0)\), whereas the class of types \(T(\aleph_0)\) also contains types of sets that are not well-ordered, such as \(\omega^*\) and \(\eta\). If \(\mathfrak{a}\) should happen not to be a cardinal number (a possibility we will rule out later), and so were the cardinality of a set that cannot be well-ordered in any way, then \(Z(\mathfrak{a})\) would be the empty set.

\emph{Every set \(K\) of cardinal numbers, ordered by magnitude, is a well-ordered set.} For if \(\mathfrak{a},\mathfrak{b},\ldots\) are the elements of \(K\), if \(A,B,\ldots\) are any well-ordered sets of these cardinalities, and if \(\alpha,\beta,\ldots\) are their types, then \(\mathfrak{a}\lessgtr\mathfrak{b}\) implies \(\alpha\lessgtr\beta\); so the set \(K\) is similar to the set of ordinal numbers \(\alpha,\beta,\ldots\) and is well-ordered by \Go{en-K5-2}{§ 2}. In particular, there is a smallest cardinal number in \(K\).

For every cardinal number \(\mathfrak{a}\) there is a larger one, and in particular a next larger one. In proving this assertion we cannot simply appeal to the earlier result \(2^{\mathfrak{a}}>\mathfrak{a}\) as long as we do not yet know that \(2^{\mathfrak{a}}\) too is a cardinal number. So we argue as follows: let \(\beta\) be the first ordinal number (\Go{en-f-106}{p. 106}) above the number class \(Z(\mathfrak{a})\); let \(\mathfrak{b}\) be the cardinality of \(\beta\), and \(\alpha\) any ordinal number of cardinality \(\mathfrak{a}\). Then \(\beta>\alpha\) implies \(\mathfrak{b}\geqq\mathfrak{a}\); but we cannot have \(\mathfrak{b}=\mathfrak{a}\), for then \(\beta\) would still belong to \(Z(\mathfrak{a})\), so \(\mathfrak{b}>\mathfrak{a}\). This shows that \(\mathfrak{b}\) is a cardinal number with the desired property; moreover, it is the smallest. For if \(\mathfrak{c}\) is the cardinal number of a well-ordered set (of type \(\gamma\)) and is \(>\mathfrak{a}\), then \(\gamma>\alpha\) for every \(\alpha\), so \(\gamma\geqq\beta\) and hence \(\mathfrak{c}\geqq\mathfrak{b}\).

For every set \(K\) of cardinal numbers there is a cardinal number above them all, and in particular a least such number. Since \(K\) is a set well-ordered by magnitude, of type \(\beta\), we can write it in the form
\[K=\{\mathfrak{a}_0,\mathfrak{a}_1,\ldots,\mathfrak{a}_\eta,\ldots\}\quad(\eta<\beta).\]
If \(K\) has a largest cardinal number \(\mathfrak{a}_{\beta-1}\), then the cardinal number immediately following it is also the smallest cardinal number above \(K\). If \(K\) has no last element and \(\alpha_\eta\) is an ordinal number of cardinality \(\mathfrak{a}_\eta\), then the ordinal numbers \(\alpha_\eta\) in turn form a set of type \(\beta\). Let the limit of these numbers be
\[\alpha_\beta=\lim_\eta\alpha_\eta\]
and let \(\mathfrak{a}_\beta\) be the corresponding cardinality. Then, for every \(\eta<\beta\), we have
\[\alpha_\beta>\alpha_{\eta+1},\mathfrak{a}_\beta\geqq\mathfrak{a}_{\eta+1}>\mathfrak{a}_\eta,\]
so \(\mathfrak{a}_\beta\) really is greater than all the elements of \(K\). At the same time, \(\mathfrak{a}_\beta\) is the \NFolio{124}smallest cardinal number of this kind, for if \(\mathfrak{a}\) is the cardinal number of a well-ordered set of type \(\alpha\), and \(\mathfrak{a}>\mathfrak{a}_\eta\) for every \(\eta\), then also \(\alpha>\alpha_\eta\), so \(\alpha\geqq\alpha_\beta\) and \(\mathfrak{a}\geqq\mathfrak{a}_\beta\). Here too we write, as with ordinal numbers,
\[\mathfrak{a}_\beta=\lim\mathfrak{a}_\eta.\]

We now assign an aleph to each ordinal number, that is, we define a function \(f(\alpha)=\aleph_\alpha\) by transfinite induction as follows: let \(\aleph_0\) be the smallest aleph, long familiar to us, the cardinality of countable sets, and, for \(\alpha>0\), let \(\aleph_\alpha\) be the smallest aleph above all the \(\aleph_\xi\) \((\xi<\alpha)\). In this way every aleph gets an index, namely the type of the set of all preceding alephs. We have
\[\aleph_\alpha<\aleph_\beta\text{ for }\alpha<\beta\]
and
\[\aleph_\alpha=\lim\aleph_\xi\text{ for }\alpha=\lim\xi,\]
where \(\xi\) is to range over the set \(W(\alpha)\) or a subset with which \(W(\alpha)\) is cofinal. Thus the function \(\aleph_\alpha\) has, in analogous form, the two properties of a \emph{normal function}. The first aleph \(\aleph_0\) is followed immediately by \(\aleph_1\), then by \(\aleph_2\), and so on; all the alephs with finite indices are followed immediately by \(\aleph_\omega=\lim\aleph_\nu\); then come \(\aleph_{\omega+1},\penalty300 \aleph_{\omega+2},\penalty300 \ldots,\penalty300 \aleph_{\omega2}\) and so on.

Every cardinality less than a cardinal number is itself a cardinal number, for a well-ordered set gives all its subsets a well-ordering too. With this in mind, we can say that \(\aleph_\alpha\) is not only \emph{the} \emph{aleph} immediately following all the \(\aleph_\xi\) \((\xi<\alpha)\), but \emph{a} \emph{cardinality} immediately following all the \(\aleph_\xi\), in the sense that there is no cardinality between all the \(\aleph_\xi\) and \(\aleph_\alpha\); for such a cardinality would itself be an aleph. As long as we have not yet proved that all cardinalities are comparable, however, we may not call \(\aleph_\alpha\) \emph{the} cardinality immediately following all the \(\aleph_\xi\), since there could be several such cardinalities, incomparable with one another.

In particular, \(\aleph_{\alpha+1}\) is a cardinality immediately following \(\aleph_\alpha\); by contrast, the inequality \(2^{\mathfrak{a}}>\mathfrak{a}\) we found earlier left us entirely in the dark as to whether there is another cardinality between these two. In the simplest case, the question whether there is a cardinality between \(\aleph_0\) and \(2^{\aleph_0}\) is, after all, nothing other than the continuum problem (\Go{en-K3-5}{Chap. III, § 5}).

The number class \(Z(\aleph_\alpha)\) of ordinal numbers of cardinality \(\aleph_\alpha\) has a smallest number \(\omega_\alpha\), which we call the \emph{initial number} of this number class or the initial number belonging to \(\aleph_\alpha\); the index \(\alpha\) of the initial number \(\omega_\alpha\) also gives the type of the set \NFolio{125}of all preceding initial numbers. The smallest infinite ordinal number \(\omega\) is the initial number of the number class \(Z(\aleph_0)\), so it could also be denoted by \(\omega_0\); then come the initial numbers
\[\omega_1,\omega_2,\ldots,\omega_\omega,\omega_{\omega+1}\text{ and so on}.\]
It is easy to see that the limit of a set of initial numbers is again an initial number, so that the function \(f(\alpha)=\omega_\alpha\) is a \emph{normal function}. The number class \(Z(\aleph_\alpha)\) consists of the numbers \(\mu\) for which
\[\omega_\alpha\leqq\mu<\omega_{\alpha+1};\]
with our standing notation \(W(\alpha)\) for the set of ordinal numbers \(<\alpha\), we have
\[Z(\aleph_\alpha)=W(\omega_{\alpha+1})-W(\omega_\alpha),\]
from which, conversely, in the sense of addition of ordered sets, it follows that
\[W(\omega_{\alpha+1})=W(\omega_\alpha)+Z(\aleph_\alpha).\tag{1}\]
Furthermore,
\[W(\omega_\alpha)=W(\omega_0)+\sum_\xi^{W(\alpha)}Z(\aleph_\xi),\tag{2}\]
for all the numbers in \(W(\omega_\alpha)\) have cardinality \(<\aleph_\alpha\) and are thus either finite or of one of the cardinalities \(\aleph_\xi\) for \(\xi<\alpha\). Thus, for example,
\[W(\omega_1)=W(\omega_0)+Z(\aleph_0),\]
that is, \(W(\omega_1)\) consists of the finite numbers and the ordinal numbers of cardinality \(\aleph_0\), or, to put it another way, \(\omega_1\) is the type and \(\aleph_1\) the cardinality of the set of numbers
\[0,1,2,\ldots,\omega,\omega+1,\ldots,\omega2,\ldots,\omega^2,\ldots.\]
The diagram should give some idea of how the numbers are grouped into number classes and of the divisions the initial numbers make in the number system.\Fn{G. Cantor calls \(Z(\aleph_0)\) the second number class, \(Z(\aleph_1)\) the third, and so on, counting all the finite numbers in the first number class. By our definition, each finite number \(\nu\) forms a number class \(Z(\nu)\) on its own, and we have, in order, the classes \(Z(0),\penalty300 Z(1),\penalty300 Z(2),\penalty300 \ldots,\penalty300 Z(\aleph_0),\penalty300 Z(\aleph_1),\penalty300 \ldots\)}

\Figs{\HS}
\NFolio{126}By (1), \(Z(\aleph_\alpha)\) is a \emph{remainder} (cf. \Go{en-f-103}{p. 103}) of \(W(\omega_{\alpha+1})\) and has type \(-\omega_\alpha+\omega_{\alpha+1}\) and cardinality \(\leqq\aleph_{\alpha+1}\) (\(W(\omega_\alpha)\) has type \(\omega_\alpha\) and cardinality \(\aleph_\alpha\)). We will show at once that \(Z(\aleph_\alpha)\) too has type \(\omega_{\alpha+1}\) and cardinality \(\aleph_{\alpha+1}\).

We saw in passing (\Go{en-f-109}{p. 109}) that every limit number \(\alpha\) can be written in the form \(\omega\beta\); for the corresponding cardinalities it follows that
\[\mathfrak{a}=\aleph_0\mathfrak{b},\quad\aleph_0\mathfrak{a}=\aleph_0\aleph_0\mathfrak{b}=\aleph_0\mathfrak{b}=\mathfrak{a},\]
so the cardinality of every limit number is unchanged on multiplication by \(\aleph_0\).

On the other hand, every initial number is a limit number; for if \(\omega_\alpha=\beta+1\), then \(\beta\) would have smaller cardinality than \(\beta+1\), whereas for every infinite cardinality we have \(\mathfrak{b}=\mathfrak{b}+1\). Accordingly, for every aleph we have
\[\aleph_0\aleph_\alpha=\aleph_\alpha,\tag{3}\]
and, a fortiori, by the equivalence theorem,
\[\begin{aligned} n\aleph_\alpha&=\aleph_\alpha\quad(n=1,2,3,\ldots)\\ \aleph_\alpha+\aleph_\alpha&=\aleph_\alpha\\ \aleph_\alpha+\mathfrak{b}&=\aleph_\alpha\quad(\mathfrak{b}\leqq\aleph_\alpha).\end{aligned}\]
From this last formula we infer that
\[\mathfrak{x}+\mathfrak{y}<\aleph_\alpha\text{ for }\mathfrak{x}<\aleph_\alpha,\mathfrak{y}<\aleph_\alpha.\tag{4}\]
For \(\mathfrak{x},\mathfrak{y}\) are cardinal numbers, so they are comparable in any case; let us say \(\mathfrak{x}\geqq\mathfrak{y}\). If \(\mathfrak{x}\) is then an aleph \(=\aleph_\xi\) \((\xi<\alpha)\), it follows from the last formula that
\[\mathfrak{x}+\mathfrak{y}=\aleph_\xi+\mathfrak{y}=\aleph_\xi<\aleph_\alpha;\]
if \(\mathfrak{x}\), and hence \(\mathfrak{y}\) too, is finite, then \(\mathfrak{x}+\mathfrak{y}\) is also finite, so
\[\mathfrak{x}+\mathfrak{y}<\aleph_0\leqq\aleph_\alpha.\]
Now let us decompose \(W(\omega_\alpha)\) in any way into a section and a remainder, that is, let us put
\[\omega_\alpha=\xi+\eta\quad(\eta>0)\]
and correspondingly
\[\aleph_\alpha=\mathfrak{x}+\mathfrak{y}.\]
Since \(\xi<\omega_\alpha\), and by the nature of initial numbers, \(\mathfrak{x}<\aleph_\alpha\); but then we must have \(\mathfrak{y}=\aleph_\alpha\), since for \(\mathfrak{y}<\aleph_\alpha\) we would also have \(\mathfrak{x}+\mathfrak{y}<\aleph_\alpha\) by (4). So \(\eta\geqq\omega_\alpha\) and at the same time \(\eta\leqq\omega_\alpha\), hence \(\eta=\omega_\alpha\); that is, every remainder of \(W(\omega_\alpha)\) likewise has\Fn{This property of being equal to their remainders belongs not only to initial numbers but to all powers of base \(\omega\) and only to these. We leave it to the reader to prove this, using the way shown on \Go{en-f-120}{p. 120} of placing an ordinal number between two powers of \(\omega\).} type \(\omega_\alpha\).

\NFolio{127}Thus by (1), as announced, \(Z(\aleph_\alpha)\) has type \(\omega_{\alpha+1}\) and cardinality \(\aleph_{\alpha+1}\); for example, the set of all ordinal numbers
\[\omega,\omega+1,\ldots,\omega2,\ldots,\omega^2,\ldots\]
of cardinality \(\aleph_0\) has type \(\omega_1\) and cardinality \(\aleph_1\).

Since \(Z(\aleph_0)\) is a subset of \(T(\aleph_0)\), a class of types which by \Go{en-K4-7}{Chap. IV, § 7} has the cardinality of the continuum, it follows that
\[2^{\aleph_0}\geqq\aleph_1;\]
the question whether the equality sign holds here is the continuum problem.

From (2) we also get
\[\omega_\alpha=\omega_0+\sum_\xi^{W(\alpha)}\omega_{\xi+1},\tag{5}\]
\[\aleph_\alpha=\aleph_0+\sum_\xi^{W(\alpha)}\aleph_{\xi+1}.\tag{6}\]

We have already met an aleph equation in (3), together with several consequences; we now have to prove the most important equation of this kind,
\[\aleph_\alpha^2=\aleph_\alpha\cdot\aleph_\alpha=\aleph_\alpha,\tag{7}\]
which says \emph{that the square of every aleph is equal to the aleph itself}. We again use transfinite induction. For \(\alpha=0\), equation (7) is true; we show that it is true for \(\alpha\) if it is true for all \(\xi<\alpha\). The proof is a direct adaptation of the diagonal procedure by which we turned a double sequence into a single sequence and so proved the equation \(\aleph_0\aleph_0=\aleph_0\). We consider the set \(P\) of all ordered pairs \((\xi,\eta)\) with \(\xi<\eta<\omega_\alpha\); if we order them lexicographically, then \(P=\sum_\xi P_\xi\), where \(P_\xi\) denotes the set of pairs with \(\xi\) fixed, that is, the set of pairs
\[(\xi,\xi+1)(\xi,\xi+2)\ldots(\xi,\eta)\ldots\quad(\xi<\eta<\omega_\alpha).\]
This set is similar to \(W(\omega_\alpha)-W(\xi+1)\), that is, to a remainder of \(W(\omega_\alpha)\), and so has type \(\omega_\alpha\); \(P\) has type \(\sum_\xi\omega_\alpha=\omega_\alpha\omega_\alpha=\omega_\alpha^2\) and cardinality \(\aleph_\alpha^2\). On the other hand, let \(Q\) be the lexicographically ordered set of reversed pairs \((\eta,\xi)\), so that \(Q=\sum_\eta Q_\eta\), where \(Q_\eta\) denotes the set of pairs with \(\eta\) fixed, that is, the pairs
\[(\eta,0)(\eta,1)\ldots(\eta,\xi)\ldots\quad(\xi<\eta)\]
\((Q_0=0)\). This set is similar to \(W(\eta)\), so it is of type \(\eta\), and \(Q\) is of type \(\sum_\eta\eta\), a sum which, by \Go{en-f-107}{p. 107}, is the limit of its partial sums
\[\beta_\eta=\sum_\xi^{W(\eta)}\xi\leqq\sum_\xi^{W(\eta)}\eta=\eta^2.\]
\NFolio{128}Now \(\eta^2<\omega_\alpha\); for apart from the case of a finite \(\eta\), where this inequality is trivial, \(\eta\) has cardinality \(\aleph_\beta<\aleph_\alpha\), and \(\eta^2\) has cardinality \(\aleph_\beta^2=\aleph_\beta<\aleph_\alpha\), since for the induction we assumed \(\aleph_\beta\) equal to its square. Thus every \(\beta_\eta<\omega_\alpha\), so the limit of these numbers \(\beta_\eta\) is \(\leqq\omega_\alpha\), and \(Q\) has type \(\leqq\omega_\alpha\) and cardinality \(\leqq\aleph_\alpha\). But \(Q\) is equivalent to \(P\) and has cardinality \(\aleph_\alpha^2\geqq\aleph_\alpha\), hence \(\aleph_\alpha^2=\aleph_\alpha\) (\(Q\), incidentally, is thus of type \(\omega_\alpha\)).

By the associative law, the equation we have just proved also gives
\[\aleph_\alpha^n=\aleph_\alpha\]
for every natural number \(n\). About further powers of \(\aleph_\alpha\) we still know nothing whatever. Take the exponent \(\aleph_0\), for example. There are undoubtedly infinitely many alephs for which
\[\aleph_\alpha^{\aleph_0}>\aleph_\alpha.\]
The first example is \(\aleph_0\) itself; another is \(\aleph_\omega\), for by (6) we have
\[\aleph_\omega=\aleph_0+\aleph_1+\aleph_2+\aleph_3+\ldots,\]
and for the sum
\[\mathfrak{a}=\mathfrak{a}_1+\mathfrak{a}_2+\mathfrak{a}_3+\ldots\]
of an ascending sequence of cardinalities we saw on \Go{en-f-59}{p. 59} that \(\mathfrak{a}<\mathfrak{a}^{\aleph_0}\). The same holds, as is immediately clear, for every aleph that is the limit or the sum of an ascending sequence of alephs (that is, of a set of alephs of type \(\omega\)). On the other hand, there are also infinitely many cardinalities for which \(\mathfrak{a}^{\aleph_0}=\mathfrak{a}\); one such is the cardinality of the continuum \(\mathfrak{a}=2^{\aleph_0}\), and in general every power \(\mathfrak{a}=\mathfrak{b}^{\aleph_0}\). So if we look ahead and allow these cardinalities to count as alephs too, there are also infinitely many alephs for which
\[\aleph_\alpha^{\aleph_0}=\aleph_\alpha.\]
The question whether \(\aleph_1\) belongs to the one category or the other, that is, whether
\[\aleph_1^{\aleph_0}>\aleph_1\text{ or }\aleph_1^{\aleph_0}=\aleph_1,\]
is again the continuum problem, for since \(\aleph_1\leqq2^{\aleph_0}\) we have
\[2^{\aleph_0}\leqq\aleph_1^{\aleph_0}\leqq(2^{\aleph_0})^{\aleph_0}=2^{\aleph_0},\]
so \(\aleph_1^{\aleph_0}\) is the cardinality of the continuum.

Formula (7) also tells us more about the \emph{extent} of the number classes \(Z(\aleph_\alpha)\) or of the sets \(W(\omega_{\alpha+1})\). We can state the theorem:

I. \emph{A sum of ordinal numbers \(<\omega_{\alpha+1}\) over an argument \(<\omega_{\alpha+1}\) is itself still \(<\omega_{\alpha+1}\).}

\NFolio{129}Let \(\beta<\omega_{\alpha+1}\) and let an ordinal number \(\mu_\eta<\omega_{\alpha+1}\) be assigned to each number \(\eta<\beta\). Then the sum \(\mu=\sum_\eta\mu_\eta\) with argument \(W(\beta)\) is, as asserted, still \(<\omega_{\alpha+1}\). If \(\mathfrak{m}\), \(\mathfrak{m}_\eta\), \(\mathfrak{b}\) are the cardinalities of \(\mu\), \(\mu_\eta\), \(\beta\), then \(\mathfrak{b}<\aleph_{\alpha+1}\), so \(\mathfrak{b}\leqq\aleph_\alpha\) and likewise \(\mathfrak{m}_\eta\leqq\aleph_\alpha\). Hence
\[\mathfrak{m}=\sum_\eta\mathfrak{m}_\eta\leqq\sum_\eta\aleph_\alpha=\aleph_\alpha\cdot\mathfrak{b}\leqq\aleph_\alpha^2=\aleph_\alpha<\aleph_{\alpha+1},\]
so we do indeed have \(\mu<\omega_{\alpha+1}\).

An immediate consequence is:

II. \emph{If \(W\) is a set of type \(\beta<\omega_{\alpha+1}\) consisting of ordinal numbers \(<\omega_{\alpha+1}\), then the first number above \(W\) is still \(<\omega_{\alpha+1}\).}

For if \(W=\{\mu_0,\penalty300 \mu_1,\penalty300 \ldots,\penalty300 \mu_\eta,\penalty300 \ldots\}\), then the first number above \(W\) is at most \(\sum(\mu_\eta+1)<\omega_{\alpha+1}\), since not only \(\mu_\eta\) but also \(\mu_\eta+1\) is less than \(\omega_{\alpha+1}\).

We can also say: under the stated hypotheses, \(W(\omega_{\alpha+1})\) is never \emph{cofinal} with its subset \(W\).

For example, the set \(W(\omega_1)\) contains, along with each number \(\mu\), the next larger number \(\mu+1\), and along with each set of numbers \(\{\mu_0,\penalty300 \mu_1,\penalty300 \mu_2,\penalty300 \ldots\}\) of type \(\omega\), its limit \(\mu_\omega=\lim\mu_\nu\); the same holds for the number class \(Z(\aleph_0)\). The set \(W(\omega_2)\) or the number class \(Z(\aleph_1)\) has the same properties, but in addition contains, along with each set of numbers of type \(\omega_1\), its limit; and so on.

The sets \(W(\omega_\alpha)\) can behave differently from the sets \(W(\omega_{\alpha+1})\). For example, the set \(W(\omega_\omega)\) contains the numbers \(\omega_0,\penalty300 \omega_1,\penalty300 \omega_2,\penalty300 \ldots\), which form a set of type \(\omega\), but not their limit \(\omega_\omega\). The initial number \(\omega_\omega\) is “singular” (\Go{en-K5-6}{§ 6}).

\UnitStart{K5-6}{2}{§ 6. The Initial Numbers}{0}
\SecTitle{§ 6. The Initial Numbers.}
We first prove the important theorem:

I. \emph{Every ordered set of cardinality \(\aleph_\alpha\) is cofinal with a well-ordered subset of type \(\leqq\omega_\alpha\).}\Fn{We also say that the set \(A\) is cofinal with the type \(\beta\) if \(A\) is cofinal with a set of type \(\beta\); the type \(\alpha\) is cofinal with the type \(\beta\) if one (and hence every) set of type \(\alpha\) is cofinal with a set of type \(\beta\).}

Before we prove the theorem, a few examples:

If the set has a last element, then it is cofinal with the subset consisting of that last element; the set is cofinal with \(1\). The set of rational numbers, of \NFolio{130}cardinality \(\aleph_0\), is cofinal with the set of natural numbers, so the type \(\eta\) is cofinal with \(\omega=\omega_0\). The set of real numbers, whose cardinality (anticipating the well-ordering theorem) is an unknown \(\aleph_\alpha>\aleph_0\), is likewise cofinal with the set of natural numbers of type \(\omega<\omega_\alpha\). The set \(W(\omega_\omega)\), of cardinality \(\aleph_\omega\), is cofinal with the subset of initial numbers \((\omega_0,\penalty300 \omega_1,\penalty300 \omega_2,\penalty300 \ldots)\) of type \(\omega<\omega_\omega\).

Our ordered set \(A\), of cardinality \(\aleph_\alpha\) and hence equivalent to \(W(\omega_\alpha)\), can be written in the form
\[A=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\omega_\alpha),\]
where the order of the elements in \(A\) need not agree with the order of the indices by magnitude. Thus for \(\xi<\eta\) we may have \(a_\xi\lessgtr a_\eta\). If, in particular, \(a_\xi<a_\eta\), and if for a given \(\eta\) this holds for all \(\xi<\eta\), let us for the moment call \(a_\eta\) a distinguished element; a distinguished element, then, is one that comes, in \(A\), after all the elements with a smaller index. We count the element \(a_0\) among the distinguished elements as well. Now let \(B\) be the set of distinguished elements. These elements have the order of their indices, so \(B\) is well-ordered and of a type \(\leqq\omega_\alpha\). We claim that \(A\) is cofinal with \(B\), that is, no element of \(A\) comes after all the elements of \(B\). If there were any such elements, let \(a_\eta\) be the one with smallest index. Then for \(\xi<\eta\) we always have \(a_\xi<a_\eta\), for if \(a_\xi>a_\eta\) for any \(\xi\), then \(a_\xi\) would already come after all the elements of \(B\). So we get the contradiction that \(a_\eta\) is a distinguished element, though it is supposed to come after all the elements of \(B\) and so not to belong to \(B\). This proves Theorem I.

We call an ordinal number \(>0\) \emph{singular} if it is cofinal with a smaller one, and \emph{regular} if it is cofinal with no smaller one.

Every finite number \(>0\), and indeed every type of a set with a last element, is cofinal with \(1\), so \(1\) is the only \emph{finite} regular number.

\emph{Every infinite regular ordinal number is an initial number.} For if \(\alpha\) has cardinality \(\aleph_\xi\) and is \(>\omega_\xi\), then by Theorem I, \(\alpha\) is cofinal with a number \(\beta\leqq\omega_\xi<\alpha\), so it is singular. Thus among the numbers in \(Z(\aleph_\xi)\), at most the initial number \(\omega_\xi\) can be regular.

We have seen, conversely, that not every initial number is regular: \(\omega_\omega\) is cofinal with \(\omega\) and hence singular. But we have the following:

\NFolio{131}\emph{Every initial number whose index is not a limit number is regular.} It is evident, of course, that \(\omega_0=\omega\) cannot be cofinal with a smaller, and hence finite, number, since \(W(\omega)\) has no last element. On the other hand, Theorem II of \Go{en-K5-5}{§ 5} says that \(W(\omega_{\alpha+1})\) is cofinal with no subset \(W\) of smaller type, so that \(\omega_{\alpha+1}\) is cofinal with no smaller ordinal number: \(\omega_{\alpha+1}\) is regular.

For initial numbers with a limit index, recall that \(\omega_\alpha\) is a normal function (\Go{en-f-125}{p. 125}); so for a limit number \(\alpha=\lim\xi\) we have \(\omega_\alpha=\lim\omega_\xi\), and \(W(\omega_\alpha)\) is cofinal with the set \(\{\omega_0,\penalty300 \omega_1,\penalty300 \ldots,\penalty300 \omega_\xi,\penalty300 \ldots\}\) of type \(\alpha\). \emph{Every initial number \(\omega_\alpha\) with a limit index is cofinal with its index \(\alpha\).} Hence it is singular if \(\omega_\alpha>\alpha\), and could be regular only if \(\omega_\alpha=\alpha\), that is, if \(\alpha\) is a \emph{critical} number for the normal function \(\omega_\alpha\). By \Go{en-K5-3}{§ 3}, the first of these critical numbers is the limit of the numbers
\[\omega=\omega_0,\quad \omega'=\omega_\omega,\quad \omega''=\omega_{\omega'},\ldots,\]
since 0 is not a critical number \((\omega_0>0)\), and this number \(\varkappa=\omega_\varkappa\), though of unimaginably large cardinality, is still singular, since as the limit of a sequence it is cofinal with \(\omega\). So if there are regular initial numbers with limit indices (and so far no one has managed to find a contradiction in this assumption), the smallest of them is of such exorbitant magnitude that it will hardly ever come into play for the usual purposes of set theory.

Among the ordinal numbers with which an ordered set \(A\) is cofinal\Fn{For the time being, before we have proved the well-ordering theorem, we would still have to allow for the possibility that there are no such ordinal numbers. For every set that can be well-ordered, the existence of such numbers is guaranteed by Theorem I.}, one is the smallest; it must be regular, for if it were cofinal with a smaller number, \(A\) would be cofinal with that number too (\Go{en-K4-4}{Chap. IV, § 4}, I). So \(A\) is cofinal with a regular number; if it has no last element, with a regular initial number.

On the other hand, \(A\) cannot be cofinal with two different regular numbers at once. For if \(A\) is cofinal both with the initial number \(\omega_\gamma\) and with \(\beta<\omega_\gamma\), then, as we will show in a moment, \(\omega_\gamma\) is cofinal with \(\beta\); but then \(A\) cannot be cofinal both with a regular initial number \(\omega_\gamma\) and with a smaller number \(\beta\), and so cannot be cofinal with two regular numbers at once. To prove the assertion just made, suppose that \(A\) is cofinal with a subset \(B\) of type \(\beta\) and with a subset \(C\) \NFolio{132}of type \(\omega_\gamma\). The sum \(S=\gS(B,C)\) is then also cofinal with \(B\) and \(C\); it is obviously well-ordered and has a type \(\geqq\omega_\gamma\). But it is easy to see that \(S\), like \(C\), is of type \(\omega_\gamma\). Let \(S'\) be the section of \(S\) determined by an element \(s\), and let
\[B'=\gD(B,S'),\quad C'=\gD(C,S'),\quad S'=\gS(B',C').\]
Since \(S\) is cofinal with \(B\), there are elements \(b\geqq s\); if \(b\) is the first of these, then \(B'\) is the section of \(B\) determined by \(b\). Thus \(B'\) and \(C'\) are sections of \(B\) and \(C\); their types are smaller than \(\beta\) and \(\omega_\gamma\), or at any rate both smaller than \(\omega_\gamma\), and their cardinalities are \(<\aleph_\gamma\), so by \Go{en-K5-5}{§ 5}, (4) the sum of their cardinalities is again \(<\aleph_\gamma\). Hence every section of \(S\) also has cardinality \(<\aleph_\gamma\), and the type of \(S\) cannot be \(>\omega_\gamma\); so it is \(=\omega_\gamma\). Since \(S\) is cofinal with \(B\), \(\omega_\gamma\) is cofinal with \(\beta\), which was to be proved.

This gives us the theorem:

II. \emph{Every ordered set} (that can be well-ordered) \emph{is cofinal with one and only one regular ordinal number; if it has no last element, with one and only one regular initial number.}

This theorem has far-reaching consequences for the analysis of ordered sets. Applied in particular to well-ordered sets, it assigns to each nonzero ordinal number \(\alpha\) the regular number \(\leqq\alpha\) with which \(\alpha\) is cofinal. If \(\alpha\) is cofinal with 1, then \(W(\alpha)\) has a last element, or \(\alpha\) has an immediate predecessor \(\alpha-1\). If \(\alpha\) is cofinal with the regular initial number \(\omega_\xi\), then \(W(\alpha)\) is cofinal with a subset of type \(\omega_\xi\); so \(\alpha\) is the limit of a set of type \(\omega_\xi\) or, more briefly, an \(\omega_\xi\)-\emph{limit}, an \(\omega_\xi\)-\emph{number}. Every number of the number class \(Z(\aleph_\alpha)\) is cofinal either with 1 or with a regular initial number \(\leqq\omega_\alpha\). Thus, for example, the numbers of \(Z(\aleph_0)\) either have an immediate predecessor or are \(\omega\)-numbers; the numbers of \(Z(\aleph_1)\) either have an immediate predecessor or are \(\omega\)-numbers or \(\omega_1\)-numbers, and so on; compare the remarks on the extent of the number classes at the end of \Go{en-K5-5}{§ 5}. Theorems I, II there have the following counterparts here, for arbitrary regular initial numbers:

III. \emph{If \(\omega_\alpha\) is a regular initial number and \(W\) is a set of type \(\beta<\omega_\alpha\) consisting of ordinal numbers \(<\omega_\alpha\), then the first number above \(W\) is still \(<\omega_\alpha\).}

This is just another way of saying that \(W(\omega_\alpha)\) is not cofinal with \(W\), that \(\omega_\alpha\) is not cofinal with \(\beta\).

IV. \emph{A sum of ordinal numbers \(<\omega_\alpha\) over an} \NFolio{133}\emph{argument \(<\omega_\alpha\) is itself still \(<\omega_\alpha\) if \(\omega_\alpha\) is a regular initial number.}

For if \(\beta<\omega_\alpha\) and an ordinal number \(\mu_\eta<\omega_\alpha\) is assigned to each number \(\eta<\beta\) (these need not have the order of precedence of their indices, nor need they be pairwise distinct), then the set \(W\) of distinct \(\mu_\eta\), ordered by magnitude, has a type \(\beta'\) whose cardinality is at most the cardinality \(\mathfrak{b}\) of \(\beta\), so \(\beta'<\omega_\alpha\). By III, the first number \(\mu\) above \(W\) is still \(<\omega_\alpha\) and has cardinality \(\mathfrak{m}<\aleph_\alpha\). Hence \(\sum_\eta\mu_\eta\leqq\sum_\eta\mu=\mu\beta\); the cardinality \(\mathfrak{m}\mathfrak{b}\) of this product is (apart from the trivial case in which both factors are finite) either \(\leqq\mathfrak{m}^2=\mathfrak{m}<\aleph_\alpha\) or \(\leqq\mathfrak{b}^2=\mathfrak{b}<\aleph_\alpha\). So \(\mu\beta<\omega_\alpha\) and, a fortiori, \(\sum\mu_\eta<\omega_\alpha\).

But Theorem IV also holds \emph{only} for regular initial numbers, apart from a trivial exception; that is, if \(\alpha>2\) and every sum of numbers \(<\alpha\) over an argument \(<\alpha\) is itself \(<\alpha\), then \(\alpha\) is a regular initial number.\Fn{For \(\alpha=2\) the argument is of type 1, and the two possible sums 0 and 1 really are \(<2\). For \(\alpha=0\) or 1 the theorem makes no sense at all.} For if \(\alpha\) has an immediate predecessor \(\alpha-1\), then one of the possible sums is
\[(\alpha-1)+(\alpha-1)>(\alpha-1)+1=\alpha.\]
If \(\alpha\) is a limit number and cofinal with \(\beta<\alpha\), then \(W(\alpha)\) is cofinal with a subset \(W\) of type \(\beta\), and the sum of all the numbers in \(W\) is greater than each number in \(W\), so it is \(\geqq\lim W=\alpha\).

\UnitStart{K5-7}{2}{§ 7. The Well-Ordering Theorem}{0}
\SecTitle{§ 7. The Well-Ordering Theorem.}
\textbf{Every set can be well-ordered.}

G. Cantor stated this theorem as a “law of thought,” but rigorous proofs, two of them, came only with E. Zermelo.

The usual way of making the theorem plausible used to go something like this. From the infinite set \(A\) pick an element arbitrarily and call it \(a_0\), then take from \(A-\{a_0\}\) an element \(a_1\), from \(A-\{a_0,a_1\}\) a further element \(a_2\), and so on. This is possible for every finite number. If the set \(\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) is not yet the whole set \(A\), then from \(A-\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) we can choose a further element \(a_\omega\); if this still does not exhaust \(A\), we can choose an element \(a_{\omega+1}\), and so on. This procedure must come to an end sometime, for there are numbers greater than every member of the set \(W\) of ordinal numbers to which we can assign elements of \(A\), and so we can no longer assign elements of \(A\) to those numbers. We can now \NFolio{134}easily show (see below) that all the elements of \(A\) have then been used up, so that \(A\) is equivalent to \(W\).

We cannot share most of the objections that have been raised against this reasoning. Still, the set \(W\) just mentioned certainly needs a more careful definition: since we cannot speak of the set of all ordinal numbers, we cannot simply assume that all the ordinal numbers with a given property form a set. Moreover, as described above, the procedure gives the unwelcome impression that it takes place \emph{in time}, something we must of course abstract away from; in praxi, after all, human thought could never come to choose the element \(a_\omega\) if it first had to choose infinitely many elements \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\) and to waste an infinitely long time on this succession of acts of choice or thought, each of which takes some minimum of time. We must not cling to such practical, psychological conditions: in the sense of transfinite induction, the element \(a_\omega\) is determined by the set \(W_\omega=\{a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots\}\) of preceding elements as some element or other of \(A-W_\omega\), and we must think of each individual act of determination, and of their order as it runs parallel to the order of the ordinal numbers, as altogether outside time. To support this timeless way of looking at it, E. Zermelo had the happy idea of choosing in advance, from \emph{every} nonempty subset \(A'\) of \(A\), one of its elements
\[a'=f(A'),\]
so that, instead of waiting, so to speak, to see whether and when the set \(A'\) gets its turn, we have the element to be chosen from each set ready prae limine, whether its turn comes or not. The system of successive acts of choice is thus replaced by a system of simultaneous acts of choice, of course just as impossible to carry out in actual thinking.

The proof of the well-ordering theorem thus takes the following form. To every nonempty subset \(A'\) of \(A\) an element \(a'=f(A')\) belonging to it is uniquely assigned; we call this the \emph{distinguished} element of \(A'\). The set \(A\) itself also has a distinguished element \(f(A)\).

Further, let \(Z\) be the set of all types\Fn{There is no objection to this set; it is the sum of all number classes \(Z(\mathfrak{x})\) for \(\mathfrak{x}\leqq\mathfrak{a}\), if \(\mathfrak{a}\) is the cardinality of \(A\).} that can be given to subsets of \(A\) by well-ordering them, and let \(\zeta\) be the smallest number not belonging to \(Z\). If \(\eta\) is a number in \(Z\) and \(\xi<\eta\), then obviously \(\xi\) is also a number in \(Z\); \NFolio{135}conversely, then, no number \(>\zeta\) belongs to \(Z\) either, while by definition every number \(<\zeta\) belongs to \(Z\). Accordingly, \(Z=W(\zeta)\). Since the set \(A\) is of course assumed to be \(\supset 0\), and hence has subsets of type 1, we have \(\zeta\geqq 2\) (for infinite \(A\) it is easy to see that \(\zeta\) is a limit number).

We now assign elements \(a_\alpha\) of \(A\) to all or some of the elements \(\alpha\) of \(Z\) in the following way, determined by transfinite induction:

Let the element \(a_0=f(A)\) correspond to the number 0.

If \(\alpha>0\), if an element \(a_\xi\) has been assigned to each number \(\xi<\alpha\), and if the set \(W_\alpha\) of these elements is not identical with \(A\), let
\[a_\alpha=f(A-W_\alpha)=f(A_\alpha),\]
where we have set \(A=W_\alpha+A_\alpha\). If, on the other hand, \(W_\alpha=A\) or there is a number \(\xi\) to which no element of \(A\) has been assigned, let no element of \(A\) be assigned to the number \(\alpha\) either.\Fn{If we like, we can adjoin an element \(b\) distinct from all elements of \(A\) and put \(a_\alpha=b\) when no element of \(A\) corresponds to the number \(\alpha\), so that the function \(a_\alpha\) is defined for all numbers \(\alpha\) of \(Z\).}

This settles for every number \(\alpha\) in \(Z\) whether an element of \(A\) corresponds to it or not, and in the first case that element \(a_\alpha\) is uniquely determined. Our instructions also show that if an element \(a_\alpha\) corresponds to the number \(\alpha\), then an element \(a_\xi\) corresponds to each smaller number \(\xi\), and that \(a_\alpha\neq a_\xi\), since \(a_\xi\) belongs to \(W_\alpha\) and \(a_\alpha\) to the complement \(A-W_\alpha\).

Now let \(W\) be the set of those numbers in \(Z\) to which elements of \(A\) correspond, and let \(\alpha\) be the smallest number not belonging to \(W\). Thus \(W\subseteqq Z\) and \(\alpha\leqq\zeta\). Then no number \(>\alpha\) belongs to \(W\) either, so just as for \(Z\) we have \(W=W(\alpha)\). To each number \(\xi<\alpha\) there corresponds an element \(a_\xi\), and for \(\xi<\eta<\alpha\) we have \(a_\xi\neq a_\eta\). If we give the elements \(a_\xi\) the order of their indices, then \(W_\alpha=\{a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_\xi,\penalty300 \ldots\}\) becomes a well-ordered subset of \(A\) of type \(\alpha\); since we assumed that \(\zeta\) is no longer the type of a well-ordered subset of \(A\), we must have \(\alpha<\zeta\). Moreover, we now have \(W_\alpha=A\), for if \(W_\alpha\subset A\) then we would still have to assign the element \(a_\alpha=f(A-W_\alpha)\) to the number \(\alpha\). So we have presented \(A\) as a well-ordered set of type \(\alpha\), which was to be proved.

Zermelo’s first proof follows much the same lines as the one just given, but avoids introducing the set \(Z\) at the outset and defining \(a_\alpha\) by \NFolio{136}transfinite induction. Here the argument goes as follows: there are certainly well-ordered subsets of \(A\)
\[W_\alpha=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad (\xi<\alpha)\]
such that \(a_\xi=f(A-W_\xi)\), in particular \(a_0=f(A)\); the sum of all these \(W_\alpha\) is again such a set and is identical with \(A\). We will be content with this description, but we will not forgo reproducing Zermelo’s second proof here, since it has the great advantage of taking nothing at all from the theory of ordinal numbers for granted. To make it easier to follow, let us say in advance that the proof orders the set in a way similar to the one mentioned in \Go{en-K4-1}{Chap. IV, § 1}, by setting up the system of its \emph{remainders} or final pieces.

I. From each nonempty subset \(A\) of \(M\) we choose an element \(a=f(A)\), the \emph{distinguished} element of \(A\). We call the set
\[A'=A-\{f(A)\},\]
which remains after removing the distinguished element from \(A\), the \emph{successor} of \(A\).

II. A system \(\mathfrak{S}\) of subsets of \(M\) is called a \emph{chain} if

1. \(M\) itself belongs to \(\mathfrak{S}\),

2. the successor \(A'\) of a set \(A\) belonging to \(\mathfrak{S}\) again belongs to \(\mathfrak{S}\),

3. the intersection of arbitrarily many sets in \(\mathfrak{S}\) again belongs to \(\mathfrak{S}\).

There are certainly chains: for example, the system of all subsets of \(M\) is such a chain.

The intersection of arbitrarily many chains is obviously itself a chain. We call the intersection of all chains the \emph{smallest chain} \(\mathfrak{K}\). So if a subsystem \(\mathfrak{K}'\subseteqq\mathfrak{K}\) turns out to be a chain, we must have \(\mathfrak{K}'=\mathfrak{K}\).

III. An element \(A\) of \(\mathfrak{K}\) is called a \emph{normal} element if each other element \(B\) of \(\mathfrak{K}\) is either contained in it as a subset or contains it as a subset, that is, if either \(A\supset B\) or \(A\subset B\). There are certainly normal elements, for example \(M\). With respect to a normal element \(A\), we divide the other elements of \(\mathfrak{K}\) into the elements \(U\supset A\) and the elements \(V\subset A\).

IV. The successor \(U'\) of every element \(U\) is \(\supseteqq A\).

Otherwise we would have \(U'\subset A\) (since \(U'\) is an element of \(\mathfrak{K}\) and so is \(\supeqsub A\)), and from \(U\supset A\supset U'\) it would follow that \(U-U'\) consists of at least two elements, whereas this set consists of just the one element \(f(U)\).

\NFolio{137}V. The elements of \(\mathfrak{K}\) that are \(\supseteqq A\) and those that are \(\subseteqq A'\) together form a chain \(\mathfrak{K}'\).

The assertion presupposes \(A\supset 0\). Our system \(\mathfrak{K}'\) consists of the elements \(U\), of \(A\), and of those elements \(W\) among the \(V\) that are \(\subseteqq A'\). We have to show that \(\mathfrak{K}'\) is a chain, that is, that it has the properties in II.

1. \(M\) is \(\supseteqq A\), so it is a \(U\) or \(A\).

2. \(U'\) is \(\supseteqq A\) by IV, so it is a \(U\) or \(A\).

\(A'\) is a \(W\).

\(W'\subset W\subseteqq A'\) is a \(W\).

3. The intersection of arbitrarily many elements of \(\mathfrak{K}'\), if one of them is a \(W\), is itself a \(W\); otherwise it is a \(U\) or \(A\).

This proves the assertion. Now since \(\mathfrak{K}'\subseteqq\mathfrak{K}\), we have \(\mathfrak{K}'=\mathfrak{K}\), that is,

VI. If \(A\) is a normal element \(\supset 0\), then every element of \(\mathfrak{K}\) is either \(\supseteqq A\) or \(\subseteqq A'\), and so is \(\supeqsub A'\). The successor of a normal element is again normal.

VII. The intersection of arbitrarily many normal elements is again normal.

Let \(D=\gD(A_1,A_2,\ldots)=\gD_i A_i\) be the intersection of an arbitrary set of normal elements, and \(B\) an arbitrary element of \(\mathfrak{K}\). For each \(i\) we have \(B\supeqsub A_i\). Either, for at least one \(i\), we have \(B\supseteqq A_i\), and then also \(B\supseteqq D\). Or, for every \(i\), we have \(B\subset A_i\), and then also \(B\subseteqq D\). So \(D\) is normal.

By VI and VII, and since \(M\) is normal, all the normal elements of \(\mathfrak{K}\) again form a chain \(\mathfrak{K}'\subseteqq\mathfrak{K}\); once more, then, \(\mathfrak{K}'=\mathfrak{K}\), in other words:

VIII. All elements of \(\mathfrak{K}\) are normal; so for two elements \(A,B\) of \(\mathfrak{K}\) we always have one of the relations \(A\subeqsup B\).

This orders \(\mathfrak{K}\): of two distinct elements we define the later one to be the one contained as a subset in the other, so \(A\lessgtr B\) for \(A\supsub B\). Thus the most inclusive set \(M\) is the first element of \(\mathfrak{K}\).

IX. This ordering is a well-ordering. We have to prove that every final piece of \(\mathfrak{K}\), if it has any elements at all, has a first element. Let \(\mathfrak{K}=\mathfrak{U}+\mathfrak{V}\); let \(U\) and \(V\) denote elements of \(\mathfrak{U}\) and \(\mathfrak{V}\), and let \(U<V\), hence \(U\supset V\). By assumption there really are elements \(V\), and we may likewise assume that there are elements \(U\), since otherwise \(M\) would be the first element of \(\mathfrak{V}=\mathfrak{K}\). Let \(D\) be the intersection of all \(U\), so that \(D\supseteqq V\) for every \(V\). If \(D\) is itself a \(V\), then it is the first \(V\). If \(D\) is a \(U\), so that we still have \(D\supset V\), then \(D\) is the last \(U\). Then the \NFolio{138}successor \(D'\) is a \(V\), in fact the first, for if there were an earlier \(V\supset D'\), it would follow from \(D\supset V\supset D'\) that \(D-D'\) consists of at least two elements, whereas this set has just the one element \(f(D)\). So \(\mathfrak{V}\) has a first element (\(D\) or \(D'\)).

X. There is a one-to-one correspondence between the elements of \(M\) and the nonempty elements of \(\mathfrak{K}\), so that the well-ordering of \(\mathfrak{K}\) also well-orders \(M\).

Each element \(A\supset 0\) of \(\mathfrak{K}\) determines its distinguished element \(a=f(A)\). For \(A\neq B\) we have \(a\neq b\), for if, say, \(A\supset B\), then \(B\subseteqq A'\) and \(b\) belongs to \(A'\), but \(a\) does not. So to an element \(a\) of \(M\) there can correspond at most one element \(A\) of \(\mathfrak{K}\) such that \(a=f(A)\). Conversely, to each \(a\) there really does correspond such an \(A\). For if \(A=F(a)\) is the intersection of all sets in \(\mathfrak{K}\) that contain the element \(a\) (among them, for example, \(M\)), then we must have \(a=f(A)\), since otherwise we would have \(A'\subset A\), and this smaller set would still contain \(a\). The relations \(a=f(A)\), \(A=F(a)\) thus put each \(a\) in one-to-one correspondence with an element \(A\supset 0\) of \(\mathfrak{K}\).

So if we define \(a<b\) for \(A\supset B\) \(\left(A=F(a),B=F(b)\right)\), the set \(M\) is well-ordered. For \(a<b\), \(b\) is an element of \(B\) and hence also of \(A\). Conversely, if \(a\neq b\) and \(b\) is an element of \(A\), then \(A\supset B\) (for if \(A\subset B\), we would have \(A\subseteqq B'\), and \(b\) would not be an element of \(A\)) and \(a<b\). Once \(M\) has been well-ordered, then, the set \(A=F(a)\) turns out to be the set of elements \(\geqq a\), that is, the remainder belonging to \(a\), and conversely its distinguished element \(a=f(A)\) turns out to be the first element of \(A\).

To avoid misunderstandings, we should point out that for an arbitrary subset \(A\) of \(M\) not belonging to \(\mathfrak{K}\), its distinguished element \(a=f(A)\) need not be the first element of \(A\) under the well-ordering.

With the well-ordering theorem we have finally reached the desired simplicity in the construction of set theory. We now recognize all infinite cardinalities as alephs and all cardinalities as pairwise comparable; \(\aleph_{\alpha+1}\) is \emph{the} (and no longer merely a) cardinality immediately following \(\aleph_\alpha\), so, for example, \(\aleph_1\) is the second infinite cardinality. Actually carrying out a well-ordering by means of an actually specified system of distinguished elements \(a=f(A)\), though, still lies altogether beyond our powers; consider, for example, in the simplest case, that of well-ordering the continuum (the set of real numbers), what general law we are to use to pick an element from \emph{every} set of real numbers. So we should not be surprised that we are apparently still very far from the goal of actually well-ordering the continuum and \NFolio{139}assigning its cardinality its proper place among the alephs (cf. \Go{en-K10-4}{Chap. X, § 4}).

An example we offer the reader as an exercise: from each set of natural numbers choose as the distinguished element the number that has the fewest prime factors and, among those with the same number of prime factors, is the smallest. This well-orders the set of natural numbers with type \(\omega^2\).

\UnitStart{K6}{1}{Chap. VI. Relations between Ordered and Well-Ordered Sets}{1}
\ChapNo{Sixth Chapter.}
\ChapTitle{Relations between Ordered and Well-Ordered Sets.}
\UnitStart{K6-1}{2}{§ 1. Partially Ordered Sets}{2}
\SecTitle{§ 1. Partially Ordered Sets.}
Suppose that between any two distinct elements \(a,b\) of a set \(A\) there now holds, not one and only one of two relations \((a<b,a>b)\) as in ordered sets, but one and only one of \emph{three} relations
\[a<b,\quad a>b,\quad a\parallel b,\]
which we will read as follows: \(a\) before \(b\), \(a\) after \(b\), \(a\) incomparable with \(b\). We assume the same properties for the first two as in the case of ordered sets, which necessarily makes the third relation symmetric, that is,
\[\begin{aligned}&\text{from }a<b,\quad a>b,\quad a\parallel b\text{ it follows, respectively, that }b>a,\quad b<a,\quad b\parallel a;\\&\text{from }a<b,\quad b<c\text{ it follows that }a<c\text{ (transitive law)}.\end{aligned}\]

We call such a set a \emph{partially ordered} set; ordered sets are special cases of partially ordered sets, namely when there are no pairs of incomparable elements (including the case in which the set has just one element). We can also define the partial ordering by \emph{sets of pairs}, splitting the set of all ordered pairs \(p=(a,b)\) of distinct elements into three parts \(P,P^*,Q\) by the following rules:

Of two reversed pairs \((a,b)\) and \((b,a)\), \emph{either} one belongs to \(P\) and the other to \(P^*\), \emph{or} both belong to \(Q\); if the pairs \((a,b)\) and \((b,c)\) belong to \(P\), then \((a,c)\) also belongs to \(P\). If we then denote the membership of a pair \((a,b)\) in \NFolio{140}\(P,P^*,Q\) by \(a<b\), \(a>b\), \(a\parallel b\), respectively, the above conditions are satisfied.

A partially ordered set \(A\) has (totally) \emph{ordered subsets}, at least those consisting of one element, for example. An ordered subset that is not contained as a proper subset in any other ordered subset, and so cannot be extended to an ordered subset by adding other elements, we call a \emph{largest ordered subset}. We will have to prove that such subsets exist.

Here too each nonvanishing subset \(B\) of \(A\) determines the set \(A^B\) of elements \(<B\) (those that precede every element of \(B\)) and the set \(A_B\) of elements \(>B\). If \(A^B=0\) or \(A_B=0\), we again call \(A\) coinitial or cofinal with \(B\), respectively, though of Theorems I, II in \Go{en-K4-4}{Chap. IV, § 4} only the second retains its validity without restriction; the first can be modified as follows:

I. \emph{If \(B\) is an ordered subset of \(A\), and \(A\) is coinitial with \(B\) and \(B\) with \(C\), then \(A\) is also coinitial with \(C\).}

For to every element \(b\) there corresponds an element \(c\leqq b\) (if \(B\) were not ordered, we could conclude only that there is a \(c\) that is \(=b\) or \(<b\) or \(\parallel b\)); so if \(a<c\) for every \(c\), then \(a<b\) for every \(b\) as well.

If \(B\) is a largest ordered subset of \(A\), then \(A\) is both coinitial and cofinal with \(B\).

To prove that there are largest ordered subsets of \(A\), we use the well-ordering theorem, specializing its procedure as follows (\Go{en-K5-7}{Chap. V, § 7}): as the distinguished element \(a'=f(A')\) of a nonempty subset \(A'\) of \(A\), we choose, \emph{if possible}, an element that is \emph{comparable} with all elements of \(B'=A-A'\) (\(a'\lessgtr b'\) in the underlying partial ordering of \(A\)); if no such element \(a'\) is available, we choose some other element. This choice of distinguished elements determines a well-ordering
\[A=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\]
in which
\[\begin{aligned}a_0&=f(A),\\a_\alpha&=f(A_\alpha)=f(A-B_\alpha),\\B_\alpha&=\{a_0,\ldots,a_\xi,\ldots\}\quad (\xi<\alpha).\end{aligned}\]
Now if \(A\) is not itself a totally ordered set, then there must be a first element \(a_\alpha\) that is not comparable with all the earlier ones (\(a_\alpha\parallel a_\xi\) for at least one \(\xi<\alpha\)). On the other hand, for \(\xi<\eta<\alpha\), \(a_\eta\) is comparable with \(a_\xi\), so the set \(B_\alpha\) is an ordered \NFolio{141}subset of \(A\), and in fact a largest ordered subset; for if \(B_\alpha\) could be extended, so that there were elements in \(A_\alpha=A-B_\alpha\) comparable with all elements of \(B_\alpha\), then by our rule \(a_\alpha\) would be such an element.

We have thus proved the existence of largest ordered subsets \(B\) for a partially ordered set \(A\); of course there can be several different ones.\Fn{If comparability is transitive, that is, if two elements comparable with a third are also comparable with each other, then \(A\) splits into pairwise disjoint summands, each of which is a largest ordered subset.} It is also evident that, given an ordered subset \(C\) of \(A\), there is at least one largest ordered subset \(B\) of \(A\) that in turn contains \(C\) as a subset: to get one, we add to the preceding rule for distinguished elements the further rule that they are to belong to the set \(C\) if possible.

If \(B\) is a largest ordered subset of \(A\) and \(B\) is cofinal with \(C\), then \(A\) too is cofinal with \(C\) (Theorem I). We know from \Go{en-K5-6}{Chap. V, § 6}, II, that \(B\) is cofinal with certain ordinal numbers, including a regular number; thus a partially ordered set too is cofinal with ordinal numbers, in particular with regular numbers, but unlike a totally ordered set it can be cofinal with different regular numbers.\Fn{If, for example, \(A=B+C\), \(B\) is an ordered set of type \(\omega\) and \(C\) an ordered set of type \(\omega_1\), and if we let these sets keep their order in \(A\) while making each element \(b\) incomparable with each element \(c\), then \(A\) is cofinal with both \(B\) and \(C\) and hence with both \(\omega\) and \(\omega_1\).}

To give one application of these considerations, with others to follow later, we take an \emph{ordered} set \(M\) of at least two elements and its pairs of elements \(p=(a,b)\) for \(a<b\). We partially order the set \(P\) of these pairs by the following rule: let \(p<p'\) if
\[a<a'<b'<b,\]
that is, if \(a'\) and \(b'\) lie between \(a\) and \(b\); let \(p>p'\) if \(p'<p\); in every other case, let \(p\parallel p'\) (if \(p,p'\) are distinct, that is, if \(a=a'\), \(b=b'\) do not hold at the same time). If \(Q\) is an ordered subset of \(P\), of type \(\alpha\), we see at once that the left elements \(a\) of the pairs \(p=(a,b)\) of the set \(Q\) form a subset \(A\) of \(M\) of type \(\alpha\), and the right elements \(b\) a subset \(B\) of the inverse type \(\alpha^*\), while at the same time \(A<B\), every element of \(A\) preceding every element of \(B\). If in particular \(P\) is cofinal with \(Q\), then \NFolio{142}this means that there is \emph{at most} one element of \(M\) between all the elements \(a\) and all the elements \(b\); for from two such elements we could form a pair that comes after every pair in \(Q\). As we have shown above, we can take \(Q\) to be well-ordered, and in particular \(\alpha\) to be a regular number, so that \(\alpha=1\) or \(\alpha=\omega_\xi\), where \(\omega_\xi\) is a regular initial number \(\leqq\omega_\mu\) and \(\aleph_\mu\) is the cardinality of \(M\) (and so, since \(\aleph_\mu^2=\aleph_\mu\), of \(P\) as well). Thus for \(\alpha=1\) there is a pair of elements in \(M\) between which there is one further element or none, that is, there are adjacent elements. For \(\alpha=\omega_\xi\) the sets \(A<B\), of types \(\omega_\xi\) and \(\omega_\xi^*\), are \emph{either} adjacent and so determine a gap, which, in keeping with later usage (\Go{en-K6-2}{§ 2}), we call an \(\omega_\xi\omega_\xi^*\)-gap and describe as a \emph{symmetric gap}, as opposed to \(\omega_\xi\omega_\eta^*\)-gaps with \(\omega_\xi\neq\omega_\eta\). \emph{Or} a single element
\[c=\limsup A=\liminf B\]
lies between \(A\) and \(B\), and by analogy we call it an \(\omega_\xi\omega_\xi^*\)-limit or an \(\omega_\xi\omega_\xi^*\)-element or a \emph{symmetric limit}. Since \(P\) can be cofinal with different regular numbers, several of these cases can occur at once in the same set \(M\). In any case, if we set the finite sets aside, we have the theorem:

II. \emph{In every ordered set of cardinality \(\aleph_\alpha\) there are adjacent elements or symmetric gaps (\(\omega_\xi\omega_\xi^*\)-gaps) or symmetric limits (\(\omega_\xi\omega_\xi^*\)-elements), where \(\omega_\xi\) is a regular initial number \(\leqq\omega_\alpha\).}

In a dense set there are symmetric gaps or limits, and in a continuous set, symmetric limits. For example, in the set of real numbers in its natural order, every element is an \(\omega\omega^*\)-element; in the set of rational numbers, besides \(\omega\omega^*\)-elements, there are also \(\omega\omega^*\)-gaps. A well-ordered set has no subsets of type \(\omega_\xi^*\), and so of the three things just mentioned, only adjacent elements occur.

\UnitStart{K6-2}{2}{§ 2. Characters of Elements and Gaps}{0}
\SecTitle{§ 2. Characters of Elements and Gaps.}
By \Go{en-K5-6}{Chap. V, § 6}, every ordered set \(M\) is cofinal with one and only one regular number \(\varrho\); \(\varrho\) is either 1 (if the set has a last element) or a regular initial number \(\omega_\xi\). The inversely ordered set \(M^*\) is likewise cofinal with one and only one regular number \(\sigma\) (\(\sigma=1\) or \(\sigma=\omega_\eta\)), that is, \(M\) itself is coinitial with the inverse type \(\sigma^*\). The two regular numbers \(\varrho,\sigma\) are uniquely determined by \(M\).

\NFolio{143}We can use this remark to analyze ordered sets more closely. If we decompose the ordered set \(A\) in any way into two nonempty pieces
\[A=P+Q,\]
then \(P\) is cofinal with a regular number \(\varrho\) and \(Q\) is coinitial with the inverse type \(\sigma^*\) of a regular number \(\sigma\); we call the pair of types \((\varrho,\sigma^*)\) the \emph{character} of this decomposition \(A=P+Q\). For example, the decomposition of the naturally ordered set of real numbers
\[P=\text{ set of numbers }\leqq 0,\quad Q=\text{ set of numbers }>0\]
has character \((1,\omega^*)\), since \(P\) has a last element and \(Q\) is coinitial with \(\omega^*\) (for example, with the set of real numbers \(1>\frac{1}{2}>\frac{1}{3}>\ldots\)). The decomposition
\[P=\text{ set of numbers }<0,\quad Q=\text{ set of numbers }\geqq 0\]
has character \((\omega,1)\).

If the decomposition \(P+Q\) has character \((\varrho,\sigma^*)\), then \(P\) is cofinal with a set \(P'\) of type \(\varrho\), and \(Q\) is coinitial with a set \(Q'\) of type \(\sigma^*\); the sets \(P'<Q'\) are then adjacent.

Conversely, if \(P'<Q'\) are adjacent subsets, then by \Go{en-K4-4}{Chap. IV, § 4} they determine a decomposition \(A=P+Q\), in which \(P\) is cofinal with \(P'\) and \(Q\) coinitial with \(Q'\). If this decomposition has character \((\varrho,\sigma^*)\), then \(P'\) is cofinal with \(\varrho\) and \(Q'\) coinitial with \(\sigma^*\) as well.

A \emph{jump} has character \((1,1)\), a \emph{cut} character \((\omega_\xi,1)\) or \((1,\omega_\eta^*)\), a \emph{gap} character \((\omega_\xi,\omega_\eta^*)\).

In the same way we can assign characters to the \emph{elements} of the set \(A\). If \(a\) is an element of \(A\) but is neither the first nor the last, we consider the decomposition
\[A=P+\{a\}+Q,\]
where \(P\) is the initial segment determined by \(a\), \(Q\) the final segment, and both sets are nonempty. If \(P\) is then cofinal with \(\varrho\) and \(Q\) coinitial with \(\sigma^*\) (\(\varrho,\sigma\) regular numbers), we say that the element \(a\) has \emph{character} \((\varrho,\sigma^*)\).

An element with an immediate predecessor and successor has character \((1,1)\). An element that is only an upper limit has character \((\omega_\xi,1)\); an element that is only a lower limit has character \((1,\omega_\eta^*)\). An element that is both has character \((\omega_\xi,\omega_\eta^*)\).

As above, we can replace \(P,Q\) by the sets \(P',Q'\) if \(P\) is cofinal with \(P'\) and \(Q\) coinitial with \(Q'\).

The expressions \(\varrho\sigma^*\)-decomposition, \(\varrho\sigma^*\)-element, \(\omega_\xi\omega_\eta^*\)-gap, \(\omega_\xi\omega_\eta^*\)-limit should be immediately clear.

\NFolio{144}For \(\varrho=\sigma\) we speak of \emph{symmetric} decompositions, elements, and so on. A symmetric decomposition is either a jump or a symmetric gap of character \((\omega_\xi,\omega_\xi^*)\); a symmetric element either has two neighbors or is a symmetric limit of character \((\omega_\xi,\omega_\xi^*)\).

If the initial segment \(P\) of \(a\) is cofinal with \(\omega_\xi\), no matter how \(Q\) behaves (it may even be empty\Fn{If we wanted our characters to cover the cases \(P=0\), \(Q=0\) that we have excluded so far, we would then have to put \(\varrho=0\), \(\sigma=0\); we prefer not to do so, and thus assign no character to any first or last element of the set.}), then we call \(a\), as before, an \(\omega_\xi\)-limit or an \(\omega_\xi\)-element; if \(Q\) is coinitial with \(\omega_\eta^*\), we call it an \(\omega_\eta^*\)-limit or an \(\omega_\eta^*\)-element.

Let \(A\) be an \emph{open dense} set. Every element then has a character \((\omega_\xi,\omega_\eta^*)\), and among the decompositions we consider only the gaps. Thus we need consider only characters formed from regular initial numbers, and we write these a little more conveniently as
\[c_{\xi\eta}=(\omega_\xi,\omega_\eta^*).\]
We call the set of characters of elements \(U\), and the set of characters of gaps (which is empty in the case of a continuous set) \(V\); we call the pair of sets \((U,V)\) the \emph{species} and the sum of the two sets
\[W=\gS(U,V)\]
the \emph{genus} of the set \(A\). This gives us a classification of open dense sets by genus, and a further subdivision by species.

For the set of real numbers, for example, since every element has character \((\omega,\omega^*)=c_{00}\) and there are no gaps, we have
\[U=\{c_{00}\},\quad V=0,\quad W=\{c_{00}\}.\]
For the set of rational numbers we have
\[U=\{c_{00}\},\quad V=\{c_{00}\},\quad W=\{c_{00}\};\]
the two sets thus have the same genus but different species. The set of irrational numbers has the same species as the set of rational numbers.

We list a few more types with their associated sets \(U,V,W\) (\(\eta\) the type of the set of rational numbers), leaving the verification to the reader:
\[\begin{array}{rlll}\eta(\omega_1+\omega_1^*):&U=\{c_{00}\},&V=\{c_{00},c_{11}\},&W=\{c_{00},c_{11}\}.\\\eta\omega_1+1+\eta\omega_1^*:&U=\{c_{00},c_{11}\},&V=\{c_{00}\},&W=\{c_{00},c_{11}\}.\\\eta\omega_2:&U=\{c_{00}\},&V=\{c_{00},c_{10}\},&W=\{c_{00},c_{10}\}.\\\eta\omega_2+1+\eta\omega_2^*:&U=\{c_{00},c_{22}\},&V=\{c_{00},c_{01},c_{10}\},&W=\{c_{00},c_{01},c_{10},c_{22}\}.\end{array}\]

\NFolio{145}The sets of characters \(U,V,W\) are not quite arbitrary sets, but must satisfy certain conditions. For example, \(W\) cannot consist of the single element \(c_{11}\). For then, according as \(c_{11}\) is the character of a gap or of an element, we would have one of the two decompositions
\[A=P+Q,\quad A=P+\{a\}+Q,\]
where \(P\) is cofinal with \(\omega_1\) and \(Q\) coinitial with \(\omega_1^*\). If \(P\) is cofinal with the set
\[\{a_0,a_1,\ldots,a_\omega,\ldots\}\]
of type \(\omega_1\), then its section
\[\{a_0,a_1,\ldots\}\]
of type \(\omega\) is a subset of \(A\), and further elements (for example \(a_\omega\)) certainly come after all its elements. Thus, according as there is or is not a first element that comes after them all, this subset would have to lead to an element or a gap of character \((\omega,\omega_\eta^*)=c_{0\eta}\). The same holds for \(Q\), so \(W\) cannot contain the character \(c_{11}\) without also containing at least one character \(c_{0\eta}\) and one character \(c_{\xi 0}\).

In general, we see in the same way that if a character \(c_{\alpha\beta}\) occurs in \(W\), and \(\omega_\xi\) is any regular initial number \(<\omega_\alpha\), then \(W\) must contain at least one character \(c_{\xi\eta}\); if \(\omega_\eta\) is a regular initial number \(<\omega_\beta\), then \(W\) must contain at least one character \(c_{\xi\eta}\).

Conversely, if \(\omega_\alpha\) is the smallest regular initial number for which no character \(c_{\alpha\beta}\) occurs in \(W\) (while for every regular initial number \(\omega_\xi<\omega_\alpha\) a character \(c_{\xi\eta}\) is present), then no corresponding character occurs in \(W\) for larger regular initial numbers either, and the same holds for the smallest regular initial number \(\omega_\beta\) for which no character \(c_{\alpha\beta}\) occurs in \(W\). If for all regular initial numbers \(\omega_\xi<\omega_\alpha\), \(\omega_\eta<\omega_\beta\) we form the characters \(c_{\xi\eta}\) and arrange them in an array
\[\begin{array}{ccccc}c_{00}&c_{01}&\ldots&c_{0\eta}&\ldots\\c_{10}&c_{11}&\ldots&c_{1\eta}&\ldots\\.&.&\ldots&.&\ldots\\c_{\xi 0}&c_{\xi 1}&\ldots&c_{\xi\eta}&\ldots\\.&.&\ldots&.&\ldots,\end{array}\]
then \(W\) must contain at least one element from every row and column of this array.

But Theorem II of \Go{en-K6-1}{§ 1} also requires that symmetric characters exist; so \(W\) must also contain at least one element from the “main diagonal”
\[c_{00}\quad c_{11}\quad\ldots\quad c_{\zeta\zeta}\quad\ldots\]
of the array.

\NFolio{146}It can be shown that these conditions on \(W\) are not only necessary but sufficient; that is, if \(W\) contains at least one element from each row, each column, and the main diagonal of the array above, and if \(U,V\) are two sets whose sum is given by \(\gS(U,V)=W\) and of which \(U\) is of course nonempty, then there certainly are open dense sets of species \((U,V)\) and genus \(W\). We will forgo giving the rather complicated proof and content ourselves, later, with constructing a few particularly interesting sets, and for the moment, with a count.

For a genus \(W\) with \(\mathfrak{w}\) characters\Fn{That is, as a set of characters \(W\) has cardinality \(\mathfrak{w}\), which may be finite or an aleph. The notation \(\mathfrak{a}-1\) that occurs below hardly needs explanation, though we have not otherwise defined subtraction of cardinalities.} there are \(3^{\mathfrak{w}}-1\) species. For if we put
\[\begin{gathered}\gD(U,V)=W_0,\\U=W_0+W_1,\quad V=W_0+W_2,\\W=W_0+W_1+W_2,\end{gathered}\]
then the set of all decompositions \(W=W_0+W_1+W_2\), except for the one \(W=0+0+W\), is equivalent to the set of all admissible pairs \((U,V)\); but the set of all decompositions, including the one we ruled out, has cardinality \(3^{\mathfrak{w}}\).

For given numbers \(\alpha,\beta\) of cardinalities \(\mathfrak{a},\mathfrak{b}\), the set of species has cardinality
\[s(\alpha,\beta)\geqq 3^{\mathfrak{a}\mathfrak{b}}-1.\]
For the whole array above, with \(\mathfrak{a}\mathfrak{b}\) characters\Fn{Among the numbers \(<\omega_\alpha\) there are as many initial numbers as regular initial numbers.}, is certainly one of the admissible genera. So if even one of the numbers \(\alpha,\beta\) is infinite, the set of species has at least the cardinality of the continuum.

The set of genera has cardinality
\[g(\alpha,\beta)\geqq 2^{(\mathfrak{a}-1)(\mathfrak{b}-1)}.\]
For taking the first row and column of the array together with an arbitrary subset of what remains also gives an admissible genus. If one of the numbers \(\alpha,\beta\) is infinite and the other \(>1\), then the set of genera too has at least the cardinality of the continuum. If \(\alpha=1\) or \(\beta=1\), the array consists of only one row or column and there is only one genus.

\NFolio{147}In the smallest cases there are the following genera:
\[\begin{array}{lllll}\alpha=1,\beta=1.&W=\{c_{00}\}&\text{with}&3^1-1=2&\text{species}\\\alpha=1,\beta=2.&W=\{c_{00},c_{01}\}&\Dito&3^2-1=8&\Dito\\\alpha=2,\beta=1.&W=\{c_{00},c_{10}\}&\Dito&3^2-1=8&\Dito\\\alpha=2,\beta=2.&W=\{c_{00},c_{11}\}&\Dito&3^2-1=8&\Dito\\&W=\{c_{00},c_{01},c_{10}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{01},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{10},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{01},c_{10},c_{11}\}&\Dito&3^3-1=26&\Dito\\&W=\{c_{00},c_{01},c_{10},c_{11}\}&\Dito&3^4-1=80&\Dito.\end{array}\]
Thus to these 4 cases there correspond
\[\begin{array}{rrrrrrl}&g(\alpha,\beta)=&1,&1,&1,&6&\text{genera}\\\text{with}&s(\alpha,\beta)=&2,&8,&8,&192&\text{species}.\end{array}\]
So for sets whose characters of elements and gaps are formed from \(\omega\) and \(\omega_1\), the two lowest initial numbers, there are already 9 genera with 210 species, and these numbers grow extremely rapidly if we admit higher characters.

One more thing should be noted. If the numbers \(\alpha,\beta\) have their previous meaning, then the set \(A\) cannot be cofinal with any ordinal number \(>\omega_\alpha\), since otherwise it would contain a subset of type \(\omega_\alpha\) with still further elements following it, and this subset would give rise to a character \(c_{\alpha\eta}\) of an element or a gap. So \(A\) is cofinal with a regular initial number \(\leqq\omega_\alpha\) and coinitial with the inverse of a regular initial number \(\leqq\omega_\beta\); the equality sign, however, is not to be ruled out. For example, the type \(\eta\omega_1\) (\(\eta\) the type of the set of rational numbers) has genus \(W=\{c_{00}\}\) but is cofinal with \(\omega_1\).

\UnitStart{K6-3}{2}{§ 3. General Products and Powers}{0}
\SecTitle{§ 3. General Products and Powers.}
The theory of well-ordered sets now also lets us generalize the formation of products of ordered sets, which so far has been limited to a finite number of factors. This is as desirable for a systematic treatment as it is indispensable as a means of constructing order types.

As in \Go{en-K2-2}{Chap. II, § 2}, where we were dealing with unordered sets, we assign to each element \(i\) (an \emph{index}) of a nonempty ordered set \(J\), the \emph{argument},
\[J=\{\ldots,i,\ldots,k,\ldots,l,\ldots\}\quad (i<k<l),\]
\NFolio{148}a nonempty ordered set \(A_i\), and so get a \emph{complex of sets}
\[(\ldots,A_i,\ldots,A_k,\ldots,A_l,\ldots).\]
If we assign to each index \(i\) an element \(a_i\) belonging to \(A_i\), we get a \emph{complex of elements} belonging to the complex of sets above:
\[a=(\ldots,a_i,\ldots,a_k,\ldots,a_l,\ldots).\]
The set \(A\) of these complexes of elements, which to begin with is admittedly unordered, was defined as the product
\[A=\gP_i^J A_i\]
of the sets \(A_i\).

Let us recall once more the \emph{lexicographic} order that we could give the product when \(J\) was finite. If we denote the elements of \(J\) by \(1,\penalty300 2,\penalty300 \ldots,\penalty300 m\), then for two distinct complexes of elements
\[a=(a_1,a_2,\ldots,a_m)\text{ and }b=(b_1,b_2,\ldots,b_m),\]
where \(a_i\) and \(b_i\) are elements of \(A_i\), we set \(a\lessgtr b\) whenever
\[\begin{aligned}\text{either }&a_1\lessgtr b_1,\\\text{or }&a_1=b_1,\quad a_2\lessgtr b_2,\\\text{or }&a_1=b_1,\quad a_2=b_2,\quad a_3\lessgtr b_3\text{ and so on}.\end{aligned}\]
In other words, if \(i\) is the first index for which \(a_i\neq b_i\) (so that, for \(h<i\), we have \(a_h=b_h\)), then \(a\lessgtr b\) is to hold according as (in \(A_i\)) \(a_i\lessgtr b_i\); we give the complexes of elements the order of their first differing elements, we order them “by first differences.”

It may be useful to point out that it makes no difference here whether or not two sets \(A_i,A_k\) belonging to different indices have elements in common, or whether or not there is any order between the elements \(a_i,a_k\); the only order that affects the lexicographic order of the complexes of elements is the order between elements \(a_i,b_i\) of the same set \(A_i\). The same holds in what follows.

We can, to be sure, extend this lexicographic order to the general case, but --- in general this makes the set \(A\) of complexes of elements only a \emph{partially} ordered set (\Go{en-K6-1}{§ 1}). If two distinct complexes of elements have a first place where they differ, that is, if there is a “critical” index \(i\) for which \(a_i\neq b_i\), while, for \(h<i\), we have \(a_h=b_h\), then \NFolio{149}we can define \(a\lessgtr b\) according as \(a_i\lessgtr b_i\). It is evident that \(a<b\) also implies \(b>a\). The transitive law
\[\text{from }a<b,\quad b<c\text{ it follows that }a<c\]
is immediate as well. For if
\[\begin{aligned}&a_i<b_i,\quad a_h=b_h\text{ for }h<i,\\&b_l<c_l,\quad b_k=c_k\text{ for }k<l,\end{aligned}\]
then
\[\begin{aligned}\text{for }i\leqq l:\quad&a_i<b_i,\quad b_i\leqq c_i,\text{ so }a_i<c_i,\\&a_h=b_h,\quad b_h=c_h,\text{ so }a_h=c_h\text{ for }h<i;\\\text{for }i\geqq l:\quad&a_l\leqq b_l,\quad b_l<c_l,\text{ so }a_l<c_l,\\&a_k=b_k,\quad b_k=c_k,\text{ so }a_k=c_k\text{ for }k<l.\end{aligned}\]
So in either case \(a<c\), and the critical index for \(a,c\) is the earlier of the two critical indices for \(a,b\) and \(b,c\) if they are different; otherwise it is the same as both.

But if the set of indices for which \(a_i\neq b_i\) has no first element, we would have to call \(a\) and \(b\) lexicographically incomparable (\(a\parallel b\)), so in general the set of complexes of elements is only partially ordered.

We denote this partially ordered set, as we did the unordered set before, by
\[A=\gP_i^J A_i.\]
Here, though, we have to adopt a convention about the order of the factors, an inconvenient but unavoidable one. We saw that, when
\[J=\{1,2,\ldots,m\}\]
is finite, the lexicographically ordered product has to be denoted not by \(A_1A_2\ldots A_m\) but by
\[A_m\ldots A_2A_1,\]
if we want to respect the usual notation for products and yet not replace the lexicographic order by the antilexicographic order, by last differences (which would have the great disadvantage that in what follows we would have to speak not of well-ordered sets but of their inverses). Accordingly, here too, when we write the product out, we must think of the order of the factors as the reverse of the order of the indices in the argument; thus if, as above, we show a few of the indices (\(i<k<l\)), we must write
\[A=\gP_i^J A_i=\ldots A_l\ldots A_k\ldots A_i\ldots.\]
\NFolio{150}If, for example, \(J\) is well-ordered, of type \(\iota\), and in particular
\[J=W(\iota)=\{0,1,\ldots,\eta,\ldots\}\quad (\eta<\iota),\]
then
\[\gP_\eta^{W(\iota)}A_\eta=\ldots A_\eta\ldots A_1A_0.\]
To make this inconvenience a little less troublesome, we introduce, alongside the argument \(J\), the inverse argument or \emph{exponent}
\[E=J^*=\{\ldots,l,\ldots,k,\ldots,i,\ldots\},\]
and, using the sign \(\prod\) as well as \(\gP\), denote the product by
\[\gP_i^J A_i=\prod_i^E A_i,\]
so that the order of the factors is the same as that of the indices in the exponent.

If all the factors are equal (\(A_i=M\)), we accordingly denote the resulting power by
\[M^{J^*}=M^E.\]

There is nothing to stop us from defining similarity for partially ordered sets just as we do for ordered sets, and from speaking of their types, as we shall do for the moment. We can see that replacing the factors by similar sets changes the product to a similar one, so its type depends only on the types \(\alpha_i\) of the \(A_i\); accordingly we denote the type of the product by
\[\alpha=\gP_i^J\alpha_i=\prod_i^E\alpha_i=\ldots\alpha_l\ldots\alpha_k\ldots\alpha_i\ldots.\]
Replacing the argument by a similar set, in the sense made precise on \Go{en-f-76}{p. 76}, does not change the type of the product either. So the type of the power depends only on the type \(\mu\) of the base \(M\) and on the type \(\iota\) of the argument \(J\) or the type \(\varepsilon=\iota^*\) of the exponent \(E\), and is to be denoted by
\[\mu^{\iota^*}=\mu^\varepsilon.\]

Let us ask first when these types are really order types, types of totally ordered sets. If every \(A_i\) consists of at least two elements, then for every nonvanishing subset \(K\) of \(J\) we can give two complexes of elements \(a,b\) that differ at the indices in \(K\) and nowhere else (that is, \(K\) is the set of \(i\) for which \(a_i\neq b_i\)). So if \(a,b\) are always to be lexicographically comparable, every \(K\) must have a \NFolio{151}first element, that is, \emph{the argument \(J\) must be well-ordered}\Fn{If there are also factors with only one element, the indices of the remaining factors must form a well-ordered subset of \(J\). The case in which a factor, and hence the product, vanishes is of course still excluded.}, which conversely is also sufficient. When the argument is well-ordered, then, the whole product and the whole power can be ordered lexicographically, and the types in question are order types, with the corresponding cardinalities (for which the order of the factors makes no difference)
\[\gP_i^J\mathfrak{a}_i=\ldots\mathfrak{a}_l\ldots\mathfrak{a}_k\ldots\mathfrak{a}_i\ldots=\ldots\mathfrak{a}_i\ldots\mathfrak{a}_k\ldots\mathfrak{a}_l\ldots\]
and \(\mathfrak{m}^{\mathfrak{i}}=\mathfrak{m}^{\mathfrak{e}}\), respectively. We call them \emph{full products} and \emph{full powers}; as the notation already suggests, they are not to be confused with those defined in \Go{en-K5-4}{Chap. V, § 4}. The latter, as we shall see, have, just the other way around, a well-ordered \emph{exponent}, whereas we are now assuming a well-ordered \emph{argument}.

\emph{Examples.} The power \(\omega^{\omega^*}\) with base \(\omega\) and argument \(\omega\) is the type of the set of complexes of elements
\[a=(a_0,a_1,a_2,\ldots)\]
in lexicographic order, where each \(a_\eta\) ranges through the set of natural numbers. If, just as in \Go{en-K3-5}{Chap. III, § 5}, we assign to this complex of elements, or sequence of natural numbers, the real number
\[x=\left(\frac{1}{2}\right)^{a_0}+\left(\frac{1}{2}\right)^{a_0+a_1}+\left(\frac{1}{2}\right)^{a_0+a_1+a_2}+\ldots,\]
then \(0<x\leqq 1\), and conversely every such number \(x\) corresponds to a unique sequence of numbers \(a\). It is easy to see that the lexicographic order of the \(a\) is the reverse of the natural order of the \(x\) (for \(a<b\) we have \(x>y\)). Since the set of numbers \(x\) in their natural order has type \(\lambda+1\) (\(\lambda\) being the type of the set of real numbers, or of an open segment of numbers), we have
\[\omega^{\omega^*}=(\lambda+1)^*=1+\lambda^*=1+\lambda.\]
The product
\[\ldots\omega^*\omega\omega^*\omega=\gP_\eta^{W(\omega)}\alpha_\eta\quad\begin{aligned}&(\alpha_0=\alpha_2=\alpha_4=\ldots=\omega,\\&\alpha_1=\alpha_3=\alpha_5=\ldots=\omega^*)\end{aligned}\]
is the type of the lexicographically ordered set of complexes of elements
\[a=(a_0,-a_1,a_2,-a_3,\ldots),\]
where the \(a_\eta\) are again natural numbers in their natural order. We now assign to the sequence of numbers \(a\) the uniquely determined continued fraction
\[x=a_0+1:a_1+1:a_2+1:a_3+\ldots,\]
\NFolio{152}which represents an irrational number \(x>1\); conversely, every irrational number \(x>1\) can be expanded in one and only one way as such a continued fraction and so determines a unique sequence of numbers \(a\). The lexicographic order of the \(a\) is the same as the natural order of the \(x\) (for \(a<b\) we have \(x<y\)). The product above is therefore the type of the set of irrational numbers \(>1\), or equally of the set of all irrational numbers.

These examples already show how our present standpoint widens the range of types that can be represented in product or power form.

Let us now turn to the general case, where the product is only partially ordered. The natural thing then is to look at the \emph{largest ordered subsets} (\Go{en-K6-1}{§ 1}); but there are several of them, in general infinitely many, and we shall see, not for the lexicographic ordering but for a related one, how little can be said about these subsets in general (\Go{en-K6-10}{§ 10}). It is better, then, to pick out from the whole set \(A\) particular ordered subsets that are more narrowly specified, and to define these as products. For a given argument and given factors, this gives us several products that depend on still further stipulations. With the lexicographic order and its variants there is no avoiding this, and no one has yet managed to put anything better in their place. On the other hand, we can even see an advantage in the ambiguity of forming products, since it widens the range of types that can be represented in product form.

First, a preliminary: for two complexes of elements \(a,b\), let \(J_{ab}\) be the set of indices \(i\) where \(a_i\neq b_i\), and \(K_{ab}=J-J_{ab}\) its complement, that is, the set of \(i\) where \(a_i=b_i\). Since \(a_i=b_i\), \(b_i=c_i\) also imply \(a_i=c_i\), we have
\[\gD(K_{ab},K_{bc})\subseteqq K_{ac},\]
and so, conversely,
\[\gS(J_{ab},J_{bc})\supseteqq J_{ac}.\]
Now two complexes of elements \(a,b\) are lexicographically comparable (\(a\lesseqqgtr b\)) if \(J_{ab}\), when nonempty, has a first element, and this condition is more than met if we go so far as to assume that \(J_{ab}\) is \emph{well-ordered}. In that case let us call the two complexes of elements \(a\) and \(b\) \emph{congruent} and write
\[a\equiv b,\quad b\equiv a;\]
two complexes of elements are thus congruent if they differ only on a well-ordered set of indices.

\NFolio{153}\emph{Here, then, the transitive law holds}, which does not hold for lexicographic comparability as such\Fn{For example, we may have \(a<b\), \(b>c\) and \(a\parallel c\).}:
\[\text{from }a\equiv b,\quad b\equiv c\text{ it follows that }a\equiv c.\]
For if \(J_{ab},J_{bc}\) are well-ordered subsets of \(J\), so is their sum, and so is its subset \(J_{ac}\).

If, then, we collect all complexes of elements congruent to a given complex of elements \(a\) into a set that we shall call \((A,a)\), all the complexes of this set are congruent to one another; for \(a\equiv b\) we have \((A,a)=(A,b)\), and two distinct sets \((A,\penalty300 a),\penalty300 (A,\penalty300 b)\) have no element in common, so that the whole set \(A\) splits into a sum of such parts \((A,a)\).

Since all the complexes of the set \((A,a)\) are pairwise comparable, it is an ordered subset of \(A\); moreover, it is a \emph{largest} ordered subset. To show this, we note first that every ordered set \(M\) can be decomposed into two complementary sets \(P,Q\), with \(P\) well-ordered and \(Q\) without a first element (we must allow for the possibilities \(P=0\) and \(Q=0\)). To get such a decomposition, for example, define \(Q\) to be the sum of all subsets (\(\supseteqq 0\)) without a first element; then obviously \(Q\) itself has no first element, and \(P=M-Q\) can no longer have a nonempty subset without a first element, so it is well-ordered.

If, then, \(x\) is a complex of elements not congruent to \(a\), we decompose the set \(J_{ax}\), which is not well-ordered, into \(P\) and \(Q\) in the way just described, with \(Q\) turning out to be nonempty. We then define a complex of elements \(b\) by setting \(b_i=x_i\) for indices belonging to \(P\), and \(b_i=a_i\) everywhere else. Then, as is easy to see,
\[J_{ab}=P,\quad J_{bx}=Q,\]
so that \(b\equiv a\) and \(b\parallel x\). Thus \(x\) is incomparable with at least one complex in \((A,a)\), and this ordered set cannot be enlarged.

We now call such a largest ordered subset \((A,a)\) a product as well, namely a \emph{maximal product}; we say that this product belongs to the \emph{principal complex} \(a\), whose elements \(a_i\) we call the \emph{principal elements} of the corresponding sets \(A_i\). To each choice of the principal elements, or of the principal complex, there corresponds a definite maximal product, while conversely any complex belonging to \((A,a)\) can be taken as the principal complex. For \NFolio{154}a more explicit notation, it is convenient either to append the principal complex \(a\) to the set \(A\) written out in full, following the pattern \((A,a)\), or to append to the individual factors \(A_i\) their principal elements \(a_i\), and so to write
\[\begin{aligned}(A,a)&=(\gP_i^J A_i,a)=\gP_i^J(A_i,a_i)\\&=(\ldots A_k\ldots A_i\ldots,a)=\ldots(A_k,a_k)\ldots(A_i,a_i)\ldots,\end{aligned}\]
where we can also write \(\prod_i^E\) for \(\gP_i^J\).

We shall not speak of \emph{maximal powers} in the general case (\(A_i=M\)),
\[\begin{aligned}(M^{J^*},a)&=\gP_i^J(M,a_i)\\&=\ldots(M,a_k)\ldots(M,a_i)\ldots,\end{aligned}\]
since these sets would have the character of powers only to a limited extent. We shall do so only when the principal element is also the same element of the base for every index (\(a_i=m\)), so that we have a special, “constant” principal complex
\[a=(\ldots,m,\ldots,m,\ldots),\]
and in this case we also denote the power by
\[(M,m)^{J^*}=(M,m)^E.\]

To find a suitable notation for the types of these sets as well, note that the product \((A,a)\) changes to a similar one if we replace the factors \(A_i\) by similar sets \(A_i'\) and, correspondingly, the complex of elements \(a\) by the complex of elements \(a'\) whose elements \(a_i'\) are the images of the elements \(a_i\) under the similarity mapping of \(A_i\) onto \(A_i'\). Now the decompositions of the sets
\[A_i=B_i+\{a_i\}+C_i\]
bring about decompositions of their types,
\[\alpha_i=\beta_i+1+\gamma_i\]
(\(\beta_i\) being the type of the initial segment \(B_i\) determined by \(a_i\), and \(\gamma_i\) that of the final segment \(C_i\)). It follows that the type of \((A,a)\) depends only on these decompositions of the types, or on the complex of all of them. This leads us to write
\[\begin{aligned}\gP_i^J(\beta_i+1+\gamma_i)&=\prod_i^E(\beta_i+1+\gamma_i)\\&=\ldots(\beta_l+1+\gamma_l)\ldots(\beta_k+1+\gamma_k)\ldots(\beta_i+1+\gamma_i)\ldots\end{aligned}\]
for the product type and
\[(\pi+1+\varrho)^{\iota^*}=(\pi+1+\varrho)^\varepsilon\]
\NFolio{155}for the type of the power, where \(\mu=\pi+1+\varrho\) is the decomposition, brought about by the principal element \(m\), of the type of \(M=P+\{m\}+R\). We must use parentheses here to guard against possible ambiguities; for example, we must distinguish the two decompositions
\[\omega+2+\omega^*=\omega+1+(1+\omega^*)=(\omega+1)+1+\omega^*.\]

The most important example of maximal products comes when the \emph{exponent} \(E=J^*\) is well-ordered. Here the set \(J_{ab}\) for two congruent complexes of elements is well-ordered, but so is the inverse set \(J_{ab}^*\); consequently it is finite. Consider, for example, the type \((\pi+1+\varrho)^\omega\). Here \(E\) is of type \(\omega\) and can in particular be taken to be
\[W(\omega)=\{0,1,2,\ldots\},\]
so that
\[J=\{\ldots,2,1,0\},\]
and from among the lexicographically ordered complexes of elements
\[(\ldots,x_2,x_1,x_0)\]
we have to collect those that differ from
\[(\ldots,m,m,m)\]
at only a finite number of places. Again let \(M=P+\{m\}+R\), and let \(x_i,y_i,z_i\) denote arbitrary elements of \(M,P,R\). The set that forms our power then breaks up (cf. the general considerations in \Go{en-K6-5}{§ 5}) into pieces, of which we give representatives:
\[\begin{gathered}\vdots\\(\ldots,m,y_3,x_2,x_1,x_0),\\(\ldots,m,m,y_2,x_1,x_0),\\(\ldots,m,m,m,y_1,x_0),\\(\ldots,m,m,m,m,y_0),\\(\ldots,m,m,m,m,m),\\(\ldots,m,m,m,m,z_0),\\(\ldots,m,m,m,z_1,x_0),\\(\ldots,m,m,z_2,x_1,x_0),\\(\ldots,m,z_3,x_2,x_1,x_0),\\\vdots.\end{gathered}\]
At the places marked by dots in the complexes stand principal elements \(m\); every complex precedes the complexes in the lines that follow, and the complexes in each line (as \(x_i,y_i,z_i\) range through the sets \(M,P,R\)) are of course to be ordered lexicographically. \NFolio{156}The sets that arise this way are similar to finite products; for example, the set of complexes in the first line is similar to the set of complexes \((y_3,\penalty300 x_2,\penalty300 x_1,\penalty300 x_0)\), or to the product \(M\cdot M\cdot M\cdot P\), and has type \(\mu^3\pi\). So we get the formula
\[\begin{aligned}(\pi+1+\varrho)^\omega=\ldots&+\mu^3\pi+\mu^2\pi+\mu\pi+\pi\\&+1+\varrho+\mu\varrho+\mu^2\varrho+\mu^3\varrho+\ldots.\end{aligned}\]
If in particular \(\pi=0\), so that the principal element is the first element of the base, then
\[(0+1+\varrho)^\omega=1+\varrho+\mu\varrho+\mu^2\varrho+\mu^3\varrho+\ldots.\]
If, more particularly still, \(\mu=1+\varrho\) is an ordinal number, then this power too is an ordinal number, namely, for \(\mu>1\) (\(\varrho>0\)), the limit (cf. \Go{en-f-107}{p. 107}) of the numbers
\[\begin{aligned}&1,\\&1+\varrho=\mu,\\&1+\varrho+\mu\varrho=\mu+\mu\varrho=\mu^2,\\&1+\varrho+\mu\varrho+\mu^2\varrho=\mu^2+\mu^2\varrho=\mu^3\text{ and so on,},\end{aligned}\]
that is, Cantor’s \(\mu^\omega\) (\Go{en-K5-4}{Chap. V, § 4}). We shall prove later (\Go{en-K6-6}{§ 6}) in general that maximal powers with well-ordered exponent, well-ordered base, and its first element as principal element are nothing other than Cantor’s powers as defined there, and the same holds, analogously, for products.

We could content ourselves with the maximal products we have found, whose way of being formed will be admitted to be quite simple and natural; but it is better to go a step further and define certain subsets of the \((A,a)\) as \emph{partial products}, which in general will no longer be largest ordered subsets of the whole set \(A\). It is just the last example, where the \(J_{ab}\) turned out to be \emph{finite}, that suggests this. After all, we can now simply \emph{require} that the \(J_{ab}\) be finite, thus tightening the congruence condition; if we indicate this new condition by the notation
\[a\equiv b\quad (\omega),\]
the transitive law still holds, for the finiteness of \(J_{ab}\) and \(J_{bc}\) implies that of \(J_{ac}\subseteqq\gS(J_{ab},J_{bc})\). This remark suggests the general procedure of defining, for an \emph{ordinal number} \(\mu\),
\[a\equiv b\quad (\mu)\]
\Fn{Read: \(a\) congruent to \(b\) for \(\mu\).}, if the set \(J_{ab}\) of indices where \(a\) and \(b\) differ \emph{is well-ordered and of a type \(<\mu\).} \NFolio{157}But here, if the transitive law is to hold, not every choice of \(\mu\) is admissible; which \(\mu\) are admissible also depends on the type of the argument \(J\). Among the numbers admissible in general, independently of \(J\), are the \emph{initial numbers}; for if \(J_{ab}\) and \(J_{bc}\) are of a type \(<\omega_\xi\), and hence of cardinality \(<\aleph_\xi\), the same holds for their sum and for \(J_{ac}\). But to make sure of the proof of the associative law later on, we restrict ourselves further to \emph{regular} initial numbers \(\omega_\xi\). If we collect all complexes congruent to a given complex of elements \(a\) for \(\omega_\xi\), which are thus also congruent to one another for \(\omega_\xi\), we get an ordered subset \((A,a)_\xi\) of \(A\), which we call a partial product with principal complex \(a\) of \emph{degree} \(\xi\); \emph{we also append the degree \(\xi\) at the lower right of the expanded notations for \((A,a)\) above.} For \(\xi<\eta\), \((A,a)_\xi\) is a subset of \((A,a)_\eta\). The least degree, 0, corresponds to the requirement that the sets \(J_{ab}\) be \emph{finite}. For sufficiently large \(\xi\) the partial product becomes the maximal product with the same principal complex. For if \(J\) is of cardinality \(\aleph_\beta\), then \emph{every} well-ordered subset of \(J\) is of a type \(<\omega_{\beta+1}\), and \((A,a)_{\beta+1}=(A,a)\); this can, however, happen at an earlier degree. With a well-ordered exponent we already have \((A,a)_0=(A,a)\). Finally, we should point out that for a well-ordered argument there is indeed only a single maximal product \((A,a)=A\), equal to the full product, but that even here there can be different partial products of lower degrees.

As an example, consider the power
\[(0+1+1)_0^{\omega^*}\]
with a base of two elements (which we call \(0,1\)), the first of them the principal element, with a well-ordered argument of type \(\omega\), and of degree 0. We get this type by taking, from among the complexes of elements
\[a=(a_0,a_1,a_2,\ldots)\quad (a_i=0\text{ or }1),\]
those that contain only finitely many ones. If we assign to this sequence of numbers the dyadic fraction
\[x=\frac{a_0}{2}+\frac{a_1}{4}+\frac{a_2}{8}+\ldots,\]
which represents a dyadic rational number \(\geqq 0\) and \(<1\), and note that conversely each such \(x\) corresponds to a unique \(a\), and further that the natural order of the \(x\) agrees with the lexicographic order of the \(a\), we find
\[(0+1+1)_0^{\omega^*}=1+\eta,\]
\NFolio{158}for the set of \(x\) is countable and dense, and has a first but no last element (\Go{en-K4-7}{Chap. IV, § 7}).

The next partial power is the full power
\[(0+1+1)_1^{\omega^*}=2^{\omega^*},\]
for every subset of \(J\) is of a type \(\leqq\omega<\omega_1\); this power is the type of the lexicographically ordered set of all \(a\). Here each \(a\), taken as a dyadic fraction, corresponds to a real number \(x\) (\(0\leqq x\leqq 1\)); conversely, the dyadic rational numbers \(x\) between 0 and 1 (both excluded) correspond to two adjacent complexes of elements, for example the number \(\frac{1}{2}\) to the two complexes
\[(0,1,1,1,\ldots)\text{ and }(1,0,0,0,\ldots),\]
while the dyadically irrational numbers between \(0,1\), and the two numbers \(0,1\) themselves, correspond to only one \(a\) each. So the power \(2^{\omega^*}\) is the type of a set we get from the set of real numbers \(0\leqq x\leqq 1\) by imagining each of the numbers
\[\frac{1}{2},\frac{1}{4},\frac{3}{4},\frac{1}{8},\frac{3}{8},\frac{5}{8},\frac{7}{8},\ldots\]
replaced by a pair of adjacent elements.

\UnitStart{K6-4}{2}{§ 4. The Associative Law}{0}
\SecTitle{§ 4. The Associative Law.}
We now have to answer the natural question of what entitles us to call the various sets defined in \Go{en-K6-3}{§ 3} products and powers. The first thing is to prove the associative law: without changing the type of a product, we can decompose the argument into pieces, combine the factors for these pieces into intermediate products, and put these together again into a new product --- though with certain rules for the principal elements of the intermediate products, and provided all the products have the same degree.

Let us decompose the argument \(J\) into a sum
\[J=\sum_k^K J_k\]
with second argument \(K\) and with all its summands nonempty and pairwise disjoint. Every complex of elements with elements \(a_i\) then determines, when we consider only the indices \(i\) belonging to \(J_k\), a partial complex \(b_k\), and assigning these \(b_k\) to the indices \(k\) gives a new complex \(b\), which differs from \(a\) only in that its elements are grouped into intermediate complexes.\NFolio{159}\Fn{Cf. the corresponding remarks in the proof of the associative law for unordered products in \Go{en-K2-3}{Chap. II, § 3} (\Go{en-f-39}{p. 39}).} As we let the \(a_i\) range through the sets \(A_i\), \(a\) ranges through the product \(\gP_i^J A_i\), \(b_k\) through the product \(\gP_i^{J_k}A_i\), and \(b\) through the product of these products
\[\gP_k^K\gP_i^{J_k}A_i,\]
whose equivalence with \(\gP_i^J A_i\) we already know as the associative law for unordered products.

Now let \(a\) and \(x\) be two complexes, \(b\) and \(y\) the new complexes corresponding to them, and \(J'\) the set of indices \(i\) for which \(a_i\neq x_i\). We then have
\[J'=\sum_k^K J_k',\quad J_k'=\gD(J',J_k),\]
and \(J_k'\) is the set of indices \(i\) belonging to \(J_k\) where \(a_i\neq x_i\), and hence the places where the complexes \(b_k\) and \(y_k\) differ. If \(J_k'=0\), then \(b_k=y_k\), and conversely. Thus the set \(K'\) of second indices \(k\) where \(J_k'\supset 0\) is the set of places \(k\) where \(b_k\neq y_k\), and we have
\[J'=\sum_k^{K'}J_k'.\]
From this representation we see at once:

If \(J'\) is well-ordered and of a type \(<\omega_\xi\) (\(\omega_\xi\) a regular initial number), then the \(J_k'\) and \(K'\) are also well-ordered and \(<\omega_\xi\). Conversely, if all the \(J_k'\) and \(K'\) are well-ordered and \(<\omega_\xi\), then \(J'\) too is well-ordered and \(<\omega_\xi\). The converse follows from the theorem in \Go{en-K5-6}{Chap. V, § 6}, IV, whose discussion now also makes clear why we had to restrict ourselves to regular initial numbers \(\omega_\xi\).

If, then, we now let \(x\) range only through the set
\[\gP_i^J(A_i,a_i)_\xi=(\gP_i^J A_i,a)_\xi\tag{1}\]
of complexes congruent to \(a\) for \(\omega_\xi\), then \(y_k\) ranges only through the set
\[B_k=\gP_i^{J_k}(A_i,a_i)_\xi=(\gP_i^{J_k}A_i,b_k)_\xi\tag{2}\]
of partial complexes congruent to \(b_k\) for \(\omega_\xi\), and \(y\) only through the set
\[\gP_k^K(B_k,b_k)_\xi=(\gP_k^K B_k,b)_\xi\tag{3}\]
\NFolio{160}of complexes congruent to \(b\) for \(\omega_\xi\). So the two products (1) and (3) are equivalent and, moreover, similar, since the lexicographic order of the \(x\), as we can see directly from the formula for \(J'\) above, is the same as the lexicographic order of the \(y\), provided the \(y_k\) too are ordered lexicographically.

This is the general associative law. To make its original wording more precise, we must therefore add that the principal complexes \(b_k\) of the intermediate products \(B_k\) serve in the second product as the principal elements \(b_k\) of the factors \(B_k\), and that all the products must be chosen of the same degree.

We note a few special cases. If \(K\) consists of just two elements 1, 2, then the second product is the full product \(B_2B_1\), so that for \(J=J_1+J_2\) we have
\[\gP_i^J(A_i,a_i)_\xi\simeq\gP_i^{J_2}(A_i,a_i)_\xi\cdot\gP_i^{J_1}(A_i,a_i)_\xi.\]
If \(J\) has a first element, we can thus separate off the last factor of the product, and find that the distributive law holds for general products as well (\Go{en-K4-2}{Chap. IV, § 2}).

If we set all \(A_i=M\), \(a_i=m\), so that we are dealing with powers of the base \(M\) with principal element \(m\), and introduce the exponents
\[\begin{gathered}F=K^*,\quad E_k=J_k^*,\\E=J^*=(\sum_k^K J_k)^*=\sum_k^F E_k,\end{gathered}\]
then
\[\begin{gathered}(M,m)_\xi^E\simeq\prod_k^F(B_k,b_k)_\xi,\\B_k=(M,m)_\xi^{E_k}.\end{gathered}\tag{4}\]
In particular, for \(J=J_1+J_2\), \(E=E_2+E_1\), we have
\[(M,m)_\xi^E\simeq(M,m)_\xi^{E_2}\cdot(M,m)_\xi^{E_1},\tag{5}\]
so that we multiply powers, without changing the type, by adding the exponents (or the arguments, but these in reverse order).

If in (4) we suppose that the \(J_k\) or the \(E_k\) are all \emph{similar},
\[J_k\simeq H,\quad E_k\simeq D,\quad D=H^*,\]
then
\[B_k\simeq(M,m)_\xi^D=N,\]
with the principal complex \(b_k\) corresponding to the principal complex \(n\) of this power \(N\), which consists entirely of principal elements \(m\). Accordingly,
\[\prod_k^F(B_k,b_k)_\xi\simeq(N,n)_\xi^F,\]
\NFolio{161}and since \(E=\sum_k^F E_k\simeq DF\), we finally have
\[(M,m)_\xi^{DF}\simeq(N,n)_\xi^F,\quad N=(M,m)_\xi^D.\tag{6}\]
We thus raise a power to a power by multiplying the exponents (or arguments); but we must pay attention to the choice of the principal element of \(N\).

We have thus developed the analogues of the formulas for powers in \Go{en-K2-3}{Chap. II, § 3}; of course, no commutative formula corresponding to formula (10) can hold.

\UnitStart{K6-5}{2}{§ 5. Arbitrary Sets of Complexes}{0}
\SecTitle{§ 5. Arbitrary Sets of Complexes.}
To use our products (and powers) to form sets of a prescribed kind, we must examine these products more closely, and in particular determine which sets they are cofinal and coinitial with, and what the characters of their decompositions are (\Go{en-K6-2}{§ 2}). The investigation becomes more general and at the same time simpler if we consider an entirely arbitrary \emph{lexicographically ordered} set \(A\) of complexes
\[x=(\ldots,x_i,\ldots)\]
with argument \(J\), where \(x_i\) ranges through the set \(A_i\), that is, an arbitrary ordered subset of the whole product \(\gP_i^J A_i\). Thus for two distinct complexes \(x,y\) in \(A\) we assume only lexicographic comparability: that is, the set of places where \(x_i\neq y_i\) has a first element \(i\), and
\[\begin{aligned}&x_h=y_h\text{ for }h<i,\quad x_i\neq y_i,\\&x\lessgtr y\text{ for }x_i\lessgtr y_i.\end{aligned}\]
We again call this first place of difference the \emph{critical index} between \(x\) and \(y\), and denote it by
\[i=f(x,y)\text{ for }x<y.\]
We found that for \(x<y<z\) we have
\[f(x,z)\leqq f(x,y),\quad f(x,z)\leqq f(y,z)\]
and that equality holds in at least one of these formulas.

To begin with, this makes it easy to describe the decomposition
\[A=Y+\{x\}+Z\tag{1}\]
brought about by a particular element \(x\) of \(A\). The complexes \(y\) belonging to \(Y\) (\(y<x\)) are grouped according to the critical index \(i=f(y,x)\), and we let \(Y^{(i)}\) be the set of \(y\) for which \(f(y,x)=i\), with \(Y^{(i)}=0\), of course, if there is no such \(y\). Now \(y\leqq y'\) always implies \(f(y,x)\leqq f(y',x)\), so that \(f(y,x)>f(y',x)\) \NFolio{162}implies \(y>y'\); hence \(Y\) is the sum of the sets \(Y^{(i)}\) in the order of their indices. The same holds for the \(z\), but with the signs reversed; so \(Z\) is the sum of the \(Z^{(i)}\) in the reverse order of their indices, or in the order the indices have in the \emph{exponent} \(J^*=E\). Accordingly,
\[Y=\sum_i^J Y^{(i)},\quad Z=\sum_i^{J^*}Z^{(i)}.\tag{2}\]
The same formulas hold if \(x\) is a complex \emph{not belonging to \(A\)} but lexicographically comparable with all complexes in \(A\), except that (1) is replaced by the formula
\[A=Y+Z;\tag{3}\]
\(Y\) is the set of complexes \(y\) in \(A\) for which \(y<x\), and \(Y^{(i)}\) the set of those for which \(f(y,x)=i\), and \(Z,Z^{(i)}\) are defined correspondingly.

With these preliminaries in place, we have to determine the most general form of the decompositions (3) of \(A\) into two pieces, both of which we assume to be nonempty. We agree on the following notation: if \(G\) is a nonvanishing subset of \(J\), let
\[x_G=(\ldots,x_g,\ldots)\]
be a complex that assigns elements \(x_g\) of \(A_g\) only to the indices \(g\) of \(G\), so that \(x_G\) is an element of the product \(\gP_g^G A_g\). For \(G\subset J\), \(x_G\) is only a \emph{partial complex}, which in general can be completed in different ways to a \emph{full complex} \(x\) (for \(G=J\), \(x_G=x\) is already a full complex). We denote by \([x_G]\) the set of complexes of \(A\) that have the prescribed elements \(x_g\) at the places \(g\) (that is, the complexes \(u\) for which \(u_G=x_G\)).

Let us now take \(G\), in particular, to be an \emph{initial piece} of \(J\). It is evident that for two complexes \(u<v\) in \(A\) the \emph{initial complexes} \(u_G,v_G\) are also lexicographically comparable and that \(u_G\leqq v_G\). So these initial complexes of \(A,Y,Z\) again form lexicographically ordered sets of complexes \(A_G,Y_G,Z_G\), with \(y_G\leqq z_G\). Thus the sets \(Y_G,Z_G\) can have at most one element in common; if they have one, we denote it by \(x_G\) and call \(G\), for the moment, say, a \emph{distinguished} initial piece. Then of course \(x_G\) is the last \(y_G\) and the first \(z_G\), so \(y_G\leqq x_G\leqq z_G\). The reader can see how this works by thinking of a dictionary divided into two volumes: to fix the dividing point between the volumes, we ask what initial letters the last words of the first volume \NFolio{163}and the first words of the second volume have in common.

If \(F\) is a nonvanishing initial piece \(\subset G\) and \(G\) is a distinguished initial piece, then so is \(F\), and the initial complex \(x_F\) is the beginning of \(x_G\).

Now form the set \(H\) of all elements of \(J\) that occur in at least one distinguished initial piece, or the sum of all distinguished initial pieces. We begin with the more general assumption \(H\supset 0\), thus assuming that distinguished initial pieces \(G\) exist. As a sum of initial pieces, \(H\) is again an initial piece. Each index \(h\) of \(H\), since it belongs to a \(G\), has an element \(x_h\) assigned to it (the same for all such \(G\)), namely the corresponding element of \(x_G\). The complex
\[x_H=(\ldots,x_h,\ldots)\]
of these elements is again lexicographically comparable with all the corresponding initial complexes \(y_H,z_H\), and
\[y_H\leqq x_H\leqq z_H.\]
For suppose, for example, that \(y_H=x_H\) does not hold, so that at some place \(y_h\neq x_h\), and let \(G\) be a distinguished initial piece containing the index \(h\). Then \(y_G\neq x_G\), so \(y_G<x_G\); the first place of difference between these last two complexes is also the first place of difference between \(y_H\) and \(x_H\), and we have \(y_H<x_H\) as well.

We now have the following representation: first the complexes \(y\) are grouped according to the critical index \(f(y_H,x_H)\), and we let \(Y^{(h)}\) be the set of those for which \(f(y_H,x_H)=h\); there may also be, following all the others, the set \(\bar{Y}\) of those for which \(y_H=x_H\). The same holds for \(Z\). So
\[Y=\sum_h^H Y^{(h)}+\bar{Y},\quad Z=\bar{Z}+\sum_h^{H^*}Z^{(h)}.\tag{4}\]
Let us also put
\[\bar{A}=\bar{Y}+\bar{Z}=[x_H],\tag{5}\]
the set of complexes of \(A\) beginning with \(x_H\).

Apparently we have gained nothing, but have only reduced the decomposition (3) to (5); it is easy to see, however, that the latter has a quite simple character. We distinguish according as one of the sets \(\bar{Y},\bar{Z}\) vanishes or not.

If one of these sets vanishes, we may have
\[\bar{Y}=\bar{Z}=\bar{A}=0,\tag{6}\]
\NFolio{164}or \(\bar{A}\) may be nonempty and we may have
\[\bar{Y}=0,\quad \bar{Z}=\bar{A}\tag{7}\]
or
\[\bar{Y}=\bar{A},\quad \bar{Z}=0.\tag{8}\]
On this point we note: if \(\bar{Y}=0\) ((6) or (7)), then
\[Y=\sum_h^H Y^{(h)}=\sum_h^{H_0}Y^{(h)},\]
where \(H_0\) denotes the set of \(h\) to which nonvanishing \(Y^{(h)}\) correspond, that is, the set of indices \(f(y_H,x_H)\) that actually occur. It is easy to see that \(H\) is then cofinal with \(H_0\) and that neither set has a last element. For every \(h\) belongs to some distinguished initial piece \(G\), and for that piece there is a \(y\) with \(y_G=x_G\); but since \(y_H<x_H\) (not \(=x_H\)), we have \(f(y_H,x_H)>h\), so for every \(h\) there is an \(h_0>h\). A corresponding remark applies to \(Z\) if \(\bar{Z}\) vanishes.

Now let \(\bar{Y}\) and \(\bar{Z}\) both be nonempty, so that \(\bar{A}\) itself is split by the decomposition. If \(y,z\) are two complexes from these sets, so that \(y_H=z_H=x_H\), then the critical index \(f(y,z)\) is an element \(k\) of the final piece \(K=J-H\) (\(J=H+K\)); but \(k\) must then be the first element of \(K\), since otherwise there would be more initial elements in common, and \(J^k\supset H\) would be another distinguished initial piece. So this case requires that \(K\) have a first element \(k\) and that for the complexes of \(\bar{Y}\) and \(\bar{Z}\) we have \(f(y,z)=k\), thus
\[y=(\ldots,x_h,\ldots,y_k,\ldots)\text{ and }z=(\ldots,x_h,\ldots,z_k,\ldots)\]
with \(y_k<z_k\). If, for an arbitrary element \(a_k\) of \(A_k\), we again use square brackets to denote the set of complexes in \(A\) or \(\bar{A}\) beginning with
\[(\ldots,x_h,\ldots,a_k)=(x_H,a_k),\]
then
\[\bar{Y}=\sum_{a_k}^{Y_k}[x_H,a_k],\quad \bar{Z}=\sum_{a_k}^{Z_k}[x_H,a_k],\tag{9}\]
where
\[A_k=Y_k+Z_k\tag{10}\]
is a decomposition of the factor \(A_k\) into two nonempty pieces (since some of the summands in (9) may vanish, the pieces can in general be chosen in different ways so that every \(y_k\) that actually occurs belongs to \(Y_k\) and every \(z_k\) that actually occurs belongs to \(Z_k\)).

\NFolio{165}This leaves the case excluded until now, in which there is no distinguished initial piece at all. We see that the case last established for \(K\) must then hold for the whole of \(J\) itself, so that \(J\) must have a first element \(k\) and \(f(y,z)=k\) must hold. This gives us the decomposition
\[Y=\sum_{a_k}^{Y_k}[a_k],\quad Z=\sum_{a_k}^{Z_k}[a_k].\tag{9'}\]

To illustrate these considerations on decompositions, which are now complete, we give an example in which \(A\) consists of complexes \(u=(u_0,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots,\penalty300 u_\omega)\) with argument \(J=W(\omega+1)\) of type \(\omega+1\); the elements are numbers in their natural order. Let \(Y\) then consist of the complexes (ordered from top to bottom)
\[\begin{gathered}(0,u,u,u,\ldots,u)\\(1,0,u,u,\ldots,u)\\(1,1,0,u,\ldots,u)\\(1,1,1,0,\ldots,u)\\\ldots,\end{gathered}\]
where the elements denoted by \(u\) play no part and can be chosen arbitrarily (and can differ), and let \(Z\) consist of the complexes
\[\begin{gathered}\ldots\\(1,1,1,2,\ldots,u)\\(1,1,2,u,\ldots,u)\\(1,2,u,u,\ldots,u)\\(2,u,u,u,\ldots,u).\end{gathered}\]

Here, for every natural number \(n\), \(G=W(n)\) is a distinguished initial piece with \(x_G=(1,\penalty300 1,\penalty300 \ldots,\penalty300 1)\); further, \(H=W(\omega)\) and
\[x_H=(1,1,1,\ldots),\]
and we are in case (6). If we also admit into our set of complexes some complexes that begin with \(x_H\), then, in accordance with cases (7), (8), (9), they can all be counted as belonging to \(Z\), or all as belonging to \(Y\), or be distributed between the two sets.

We still have to consider the decompositions \(A=A+0=0+A\) in much the same way, to answer the question of which sets \(A\) is cofinal and coinitial with. We restrict ourselves to \(A=A+0\).

If \(G\supset 0\) is again an initial piece of \(J\) and we consider the set of initial complexes \(y_G\) for the complexes \(y\) of \(A\), this (lexicographically ordered) set may have a \emph{last} \NFolio{166}element \(x_G\); we then again call \(G\) a distinguished initial piece. If once again we begin by assuming there are such \(G\), we arrive as before at their sum \(H\) and at a complex \(x_H\) such that we always have \(y_H\leqq x_H\), and further at the representation
\[A=\sum_h^H A^{(h)}+\bar{A},\quad \bar{A}=[x_H],\tag{10}\]
where \(A^{(h)}\) is the set of complexes \(y\) in \(A\) for which \(f(y_H,x_H)=h\), and \(\bar{A}\) the set of those that begin with \(x_H\) (\(y_H=x_H\)). We again put \(J=H+K\).

If \(A\) has a last element \(x\), then \(J\) itself is a distinguished initial piece, \(H=J\), \(x_H=x\), and \(\bar{A}\) consists of the single element \(x\).

If \(A\) has no last element, then \(\bar{A}\) may or may not be empty. If \(\bar{A}=0\), we have
\[A=\sum_h^H A^{(h)}=\sum_h^{H_0}A^{(h)},\tag{11}\]
where the latter notation singles out the nonvanishing summands, so that \(H_0\) is the set of critical indices \(f(y_H,x_H)\) that actually occur. Exactly as before, it follows that \(H\) is cofinal with \(H_0\) and that neither set has a last element. Thus, as we point out for the sake of a theorem to be stated later, in this case \(A\) is cofinal with a set similar to \(H_0\subseteqq J\).\Fn{A sum \(\sum_i^J A_i\) with nonvanishing summands is, if \(J\) has no last element, cofinal with a set similar to \(J\) (we get such a set by choosing an element from each \(A_i\)); otherwise it is of course cofinal with the last summand.}

If \(\bar{A}\) is nonempty (and has no last element), then \(K\) is certainly nonempty, since two complexes in \(\bar{A}\) have a critical index not belonging to \(H\). We must distinguish here, too, according as \(K\) has a first element or not.

If \(K\) has a first element \(k\), then again, as in (9),
\[\bar{A}=\sum_{a_k}^{A_k}[x_H,a_k]=\sum_{a_k}^{A_{k0}}[x_H,a_k],\tag{12}\]
and the set \(A_{k0}\) of elements \(a_k\) to which nonvanishing summands correspond cannot have a last element, since otherwise \(H+\{k\}\) would be a distinguished initial piece; so \(A\) is now cofinal with a set similar to \(A_{k0}\subseteqq A_k\).

If \(K\) has no first element, let \(x\) be an arbitrary complex of \(\bar{A}\) and \(K_0\) the set of critical indices \(f(x,z)\) for \(z>x\). \NFolio{167}Then (as also happens in the preceding case, incidentally) \(K\) is coinitial with \(K_0\); for otherwise \(K\) would have a nonvanishing initial piece \(L\) containing no \(f(x,z)\), so that we would have \(z_{H+L}=x_{H+L}\) and \(H+L\) would be a distinguished initial piece of \(J\). Thus \(K_0\) has no first element, the reversed set \(K_0^*\) has no last element, and from the representation (1) with
\[Z=\sum_i^{J^*}Z^{(i)}=\sum_i^{K_0^*}Z^{(i)}\tag{13}\]
it now follows that \(A\) is cofinal with a set similar to \(K_0^*\subseteqq J^*\).

Finally, there is again the case set aside until now, in which there is no distinguished initial piece at all. It is then evident that one of the cases last established for \(K\) must hold for the whole argument \(J\); so either \(J\) has a first element \(k\) and
\[A=\sum_{a_k}^{A_k}[a_k],\tag{12'}\]
or \(J\) has no first element and formula (13) applies. Our last discussion has thus given the theorem:

\emph{An arbitrary lexicographically ordered set of complexes with argument \(J\) and factors \(A_i\)} (that is, an ordered subset of the product \(\gP_i^J A_i\)) \emph{is always cofinal with a set that is similar to a subset of either the argument \(J\), the exponent \(J^*=E\), or a factor \(A_i\).}

We can replace the word cofinal by coinitial without any other change.

Of course, more than one of these three cases can occur at the same time, for example all three if \(A\) has a last element.

We again give three simple examples, in which \(A\) is of type \(\omega\) and is similar in case \((\alpha)\) to the argument \(W(\omega)\), in case \((\beta)\) to the exponent \(W(\omega)\), and in case \((\gamma)\) to a factor \(W(\omega)\).
\[\begin{array}{ccc}(\alpha)&(\beta)&(\gamma)\\(0,0,0,0,\ldots)&(\ldots,0,0,0,0)&(7,2,0,\ldots)\\(1,0,0,0,\ldots)&(\ldots,0,0,0,1)&(7,2,1,\ldots)\\(1,1,0,0,\ldots)&(\ldots,0,0,1,0)&(7,2,2,\ldots)\\(1,1,1,0,\ldots)&(\ldots,0,1,0,0)&(7,2,3,\ldots)\\(1,1,1,1,\ldots)&(\ldots,1,0,0,0)&(7,2,4,\ldots)\\\ldots&\ldots&\ldots\end{array}\]
In \((\alpha)\) the complex \(x_H\) is \((1,\penalty300 1,\penalty300 1,\penalty300 1,\penalty300 \ldots)\) and in \((\gamma)\) it is \((7,2)\); in \((\beta)\) there is no distinguished initial piece.

\UnitStart{K6-6}{2}{§ 6. Decompositions of Products}{0}
\NFolio{168}\SecTitle{§ 6. Decompositions of Products.}
We can now easily apply the considerations of the preceding section to the case where the set \(A\) is a product
\[A=\gP_i^J(A_i,a_i)_\xi\]
of degree \(\xi\) with principal complex \(a=(\ldots,a_i,\ldots)\), thus consisting of all and only those complexes \(x\) that are congruent to \(a\) for \(\omega_\xi\). All the sets that occurred in the formulas in \Go{en-K6-5}{§ 5} have one of the following three forms:

\((\alpha)\) \([x_H]=\) the set of complexes of \(A\) with a given beginning \(x_H=(\ldots,x_h,\ldots)\), where \(H\) is a nonvanishing initial piece of \(J\).

\((\beta)\) \(Y^{(h)}=\) the set of complexes \(y\) of \(A\) for which \(y_H<x_H\) and the critical index is \(f(y_H,x_H)=h\);

\((\gamma)\) \(Z^{(h)}=\) the set of complexes \(z\) of \(A\) for which \(z_H>x_H\) and the critical index is \(f(x_H,z_H)=h\).

These sets, incidentally, are well defined (though they may be zero) even if we assume nothing at all about \(x_H\); but to avoid pointless generality we assume in cases \((\beta)\) and \((\gamma)\) that for each element \(h\) of \(H\) there is at least one complex in \(A\) that agrees with \(x_H\) at the places \(\leqq h\). If we denote the set of these places by \(G\), and that of the places \(i>h\) by \(L\), so that
\[J=G+L,\quad G=J^h+\{h\},\quad L=J_h,\tag{1}\]
then we are assuming that \([x_G]\) is nonempty.

All these sets, or their types, are now easy to give. For brevity we put, for a nonvanishing subset \(K\) of \(J\),
\[A(K)=\gP_k^K(A_k,a_k)_\xi;\tag{2}\]
that is, the product taken only over the factors \(A_k\), or the set of lexicographically ordered partial complexes
\[u_K=(\ldots,u_k,\ldots)\]
that are congruent to \(a_K\) for \(\omega_\xi\). To avoid having to mention exceptional cases separately every time, we define, for \(K=0\), \(A(0)\) as a set consisting of a single element, or of type 1, much as a power with exponent 0 is set equal to 1.

\((\alpha)\) There is a complex in \(A\) beginning with \(x_H\) only if \(x_H\) is congruent to \(a_H\) for \(\omega_\xi\). So
\[[x_H]=0\quad\text{ for }x_H\not\equiv a_H(\omega_\xi),\]
that is, whenever the set of places where \(x_H\) and \(a_H\) differ \NFolio{169}is not both well-ordered and \(<\omega_\xi\); it may be well-ordered and \(\geqq\omega_\xi\), or not even well-ordered.

But if \(x_H\equiv a_H(\omega_\xi)\), there are complexes in \(A\) that begin with \(x_H\), and in fact they form a product like \(A\) itself, except that the factors \(A_h\) are replaced by sets \(\{x_h\}\) each consisting of one fixed element. If we put
\[J=H+K,\]
then the associative law shows that this product is similar to \(\gP_k^K(A_k,a_k)_\xi\), so that
\[[x_H]\simeq A(K)\text{ for }x_H\equiv a_H(\omega_\xi).\]
The assumption \(K\supset 0\), which we made tacitly at first, is unnecessary under the convention above, since for \(K=0\) \((H=J)\), \(x_H=x\) is a full complex belonging to \(A\), so that both sides of the formula reduce to sets with one element.

\((\beta)\) The sets \(Y^{(h)}\) and \(Z^{(h)}\) depend on the decompositions
\[A_h=Y_h+\{x_h\}+Z_h\]
brought about by the elements \(x_h\). Since, in the notation (1), we have assumed \([x_G]\supset 0\), and hence \(x_G\equiv a_G(\omega_\xi)\), the set \(Y^{(h)}\) consists of the complexes that agree with \(x_H\) at the places before \(h\), that have at place \(h\) an element \(y_h<x_h\) (belonging to \(Y_h\)), and are arbitrary from then on, subject of course to the restriction \(y\equiv a(\omega_\xi)\). The set of these \(y\) again forms a product like \(A\), in which only \(A_h\) has been replaced by \(Y_h\) and the earlier factors by one-element sets. So by the associative law we get
\[Y^{(h)}\simeq A(L)\cdot Y_h=A(J_h)\cdot Y_h,\]
where the first factor is a product over the \emph{final segment} \(J_h\) belonging to \(h\). The second factor may of course vanish (if \(x_h\) is the first element of \(A_h\)) and thus make \(Y^{(h)}\) vanish as well.

\((\gamma)\) Similarly,
\[Z^{(h)}\simeq A(L)\cdot Z_h=A(J_h)\cdot Z_h.\]

For the types of these sets we use the corresponding lowercase Greek letters. If, as before, we denote the decompositions brought about by the principal elements by
\[A_i=B_i+\{a_i\}+C_i,\]
the type of the whole product was set equal to
\[\alpha=\gP_i^J(\beta_i+1+\gamma_i)_\xi;\]
\NFolio{170}for the partial products we have
\[\alpha(K)=\gP_k^K(\beta_k+1+\gamma_k)_\xi\text{ or }\alpha(0)=1.\tag{3}\]
By the formulas in \Go{en-K6-5}{§ 5} and those just found, every decomposition
\[\alpha=\eta+\zeta\]
into two nonempty summands now has the following form. To it corresponds an initial piece \(H\) of \(J=H+K\) with the decompositions
\[\alpha_h=\eta_h+1+\zeta_h,\]
and then
\[\begin{aligned}\eta&=\sum_h^H\alpha(J_h)\eta_h+\overline{\eta},\\\zeta&=\overline{\zeta}+\sum_h^{H^*}\alpha(J_h)\zeta_h,\end{aligned}\]
where \emph{either}
\[\overline{\eta}=\overline{\zeta}=0\quad\text{ for }x_H\not\equiv a_H(\omega_\xi),\tag{a}\]
\emph{or}, for \(x_H\equiv a_H(\omega_\xi)\), one of the following three cases occurs:
\[\overline{\eta}=0,\quad\overline{\zeta}=\alpha(K);\tag{b}\]
\[\overline{\eta}=\alpha(K),\quad\overline{\zeta}=0;\tag{c}\]
\[\overline{\eta}=\alpha(J_k)\eta_k,\quad\overline{\zeta}=\alpha(J_k)\zeta_k.\tag{d}\]
The last case requires that \(k\) be the first element of \(K\) and that there be a decomposition
\[\alpha_k=\eta_k+\zeta_k\]
into two nonempty summands. Finally, we may also have \(H=0\) and
\[\eta=\alpha(J_k)\eta_k,\quad\zeta=\alpha(J_k)\zeta_k,\]
with \(k\) the first element of \(J\).

We noted that in the case \(\overline{\eta}=0\) we have
\[\eta=\sum_h^H\alpha(J_h)\eta_h=\sum_h^{H_0}\alpha(J_h)\eta_h\]
(the latter notation uses nonvanishing summands), where \(H\) is cofinal with \(H_0\) and has no last element. Since \(\eta\) is then cofinal with the type of \(H_0\), for \(\overline{\eta}=0\) both \(\eta\) and \(H\) are cofinal with the same regular initial number. For \(\overline{\zeta}=0\), \(\zeta^*\) and \(H\) are cofinal with the same regular initial number.

The case \(\overline{\eta}=\overline{\zeta}=0\) requires \(x_H\not\equiv a_H(\omega_\xi)\). But since for each initial interval \(G=\{\ldots,h\}\) of \(H\) we still have \(x_G\equiv a_G(\omega_\xi)\), the set \(H_{ax}\) of places where \(x_i\neq a_i\) must be well-ordered and of type \(\omega_\xi\); for each of its sections is well-ordered and \(<\omega_\xi\), so it is itself well-ordered and \(\leqq\omega_\xi\), and in this case therefore \(=\omega_\xi\). Moreover, as is easy to see, \(H\) is cofinal with \(H_{ax}\), \NFolio{171}so that \(H\) is cofinal with \(\omega_\xi\), and hence \(\eta\) and \(\zeta^*\) are cofinal with \(\omega_\xi\). Thus this case always defines a gap of character \(c_{\xi\xi}\).

For the decomposition brought about by a full complex \(x\equiv a(\omega_\xi)\), we prefer to write, as before,
\[\begin{gathered}\alpha=\eta+1+\zeta,\\\eta=\sum_i^J\alpha(J_i)\eta_i,\quad\zeta=\sum_i^{J^*}\alpha(J_i)\zeta_i.\end{gathered}\]
In particular, the principal complex \(a\) brings about the decomposition
\[\begin{aligned}\alpha&=\beta+1+\gamma\\&=\sum_i^J\alpha(J_i)\beta_i+1+\sum_i^{J^*}\alpha(J_i)\gamma_i,\end{aligned}\]
which in a certain sense we can take as a \emph{recursion formula} for products, since the whole product \(\alpha=\alpha(J)\) is reduced to partial products over final segments \(\alpha(J_i)\); admittedly we must take this cum grano salis, since, after all, \(J_i\) is, so to speak, no simpler than \(J\) itself, and all the \(J_i\) may, for example, be similar to \(J\).

But there is an important case in which the recursion formula really does serve as such, namely the case of a \emph{well-ordered exponent}, which in turn includes the case of \emph{Cantor’s products} (\Go{en-K5-4}{Chap. V, § 4}) as a special case. Let us make the following assumptions:

(A) The exponent \(E=J^*\) is well-ordered.

We can then omit the degree \(\xi\), since the products of all degrees agree with the maximal product. If we introduce the exponents instead of the arguments, so that the final segment \(J_i\) corresponds, on reversing the order, to the initial segment or section \(E^i\), and the product sign \(\gP\) is to be replaced by \(\prod\), we have
\[\begin{aligned}\beta&=\sum_i^{E^*}\prod_k^{E^i}(\beta_k+1+\gamma_k)\cdot\beta_i,\\\gamma&=\sum_i^{E}\prod_k^{E^i}(\beta_k+1+\gamma_k)\cdot\gamma_i.\end{aligned}\]
Let \(E\) be of type \(h\), and take it more specifically to be given by\Fn{To avoid introducing new letters, we now take \(h>i>k\) to be ordinal numbers.}
\[\begin{aligned}E&=W(h)=\{0,1,\ldots,i,\ldots\},\quad(i<h)\\E^i&=W(i)=\{0,1,\ldots,k,\ldots\}.\quad(k<i).\end{aligned}\]
Taking the decompositions \(\beta_i+1+\gamma_i\) as given, we shall \NFolio{172}write the products in question, as they depend on the exponent, briefly as
\[f(i)=\Pi_k^{W(i)}(\beta_k+1+\gamma_k)=(\beta_0+1+\gamma_0)(\beta_1+1+\gamma_1)\ldots(\beta_k+1+\gamma_k)\ldots,\]
and likewise denote the whole product by \(f(h)\). So we have
\[\begin{gathered}f(h)=\beta+1+\gamma,\\\beta=\sum_i^{W(h)^*}f(i)\beta_i,\quad\gamma=\sum_i^{W(h)}f(i)\gamma_i,\end{gathered}\]
or
\[\begin{aligned}\beta&=\ldots+f(i)\beta_i+\ldots+f(1)\beta_1+f(0)\beta_0,\\\gamma&=f(0)\gamma_0+f(1)\gamma_1+\ldots+f(i)\gamma_i+\ldots\end{aligned}\]
(where \(f(0)=1\)).

(B) All the principal elements are the first elements of their sets.

So all \(\beta_i=0\), and we are dealing with the products
\[f(i)=\Pi_k^{W(i)}(0+1+\gamma_k)=(0+1+\gamma_0)(0+1+\gamma_1)\ldots(0+1+\gamma_k)\ldots.\]
Then also \(\beta=0\) and
\[f(h)=1+\sum_i^{W(h)}f(i)\gamma_i.\tag{4}\]

(C) All the factors are well-ordered.

Thus the \(\alpha_i=1+\gamma_i\) are ordinal numbers. It follows by induction from (4) that the products \(f(h)\) are then ordinal numbers too. Further, by the considerations on \Go{en-f-107}{p. 107}, \(f(h)\) is the first number that is \(\geqq\) all the numbers
\[\begin{aligned}1+\sum_k^{W(i+1)}f(k)\gamma_k&=1+\sum_k^{W(i)}f(k)\gamma_k+f(i)\gamma_i\\&=f(i)+f(i)\gamma_i=f(i)\alpha_i,\end{aligned}\]
and this is exactly the definition of Cantor’s products
\[\Pi_i^{W(h)}\alpha_i=\alpha_0\alpha_1\ldots\alpha_i\ldots.\]

Thus: \emph{Cantor’s products are maximal products with well-ordered exponent, well-ordered factors, and their first elements as principal elements.}

In particular: \emph{Cantor’s powers are maximal powers with well-ordered exponent, well-ordered base, and its first element as principal element.}

\UnitStart{K6-7}{2}{§ 7. Powers with Well-Ordered Argument}{0}
\SecTitle{§ 7. Powers with Well-Ordered Argument.}
The case of a well-ordered argument is the counterpart to that of a well-ordered exponent. The latter allows only products \NFolio{173}of degree 0, which are at the same time maximal products; the former, like the general case of an arbitrary argument, offers a richer choice of types to construct in the products of different degrees (which eventually become full products at a sufficiently high degree). The discussion, to be sure, branches out accordingly into many separate cases. Here, too, it becomes possible to form \emph{dense} sets from nondense, even scattered factors, for example from finite ones or from ones composed of well-ordered sets and their inverses; in any case, this requires arguments without a last element.\Fn{If the argument has a last element \(l\), then by the associative law the product \(A\) is similar to \(A_l\cdot A'\), where \(A_l\) is the factor corresponding to index \(l\). It therefore has pieces similar to \(A_l\), and if \(A_l\) does not consist of a single element, it can be dense only if \(A_l\) is dense.} We can even achieve certain \emph{homogeneity properties}, such as we observe in the set of real or rational numbers and transfer from there to the space of geometry, properties that say that these structures admit certain transformations. For general ordered sets, whose elements cannot, like numbers, be subjected to operations such as addition and so on, we must first say what we mean by homogeneous. We call a nonempty set \emph{homogeneous if it is similar to all its segments.} Obviously it is enough for it to be similar to all its initial and final segments; for then it is also similar to all final segments of initial segments (or vice versa), that is, to all middle segments. The types \(\eta\) and \(\lambda\) (of the sets of rational and of real numbers) are the simplest examples of homogeneous types. It goes without saying that a homogeneous set has neither a first nor a last element, nor any adjacent elements, so it is open and dense. More generally, we also call a set of more than two elements \emph{isomeric} \emph{if all its middle segments are similar.} An isomeric set is dense but need not be open. Every middle segment of an isomeric set is homogeneous. Examples of isomeric types are \(1+\eta\), \(1+\eta+1\), \(\eta\omega_1\), \((1+\lambda)\omega_1\) and the like.

We shall carry out our investigation only under various restrictive assumptions. First we restrict ourselves to \emph{powers}
\[A=(M,m)_\xi^{J^*};\]
let the type \(\mu\) of the base \(M\) be decomposed by an arbitrary element as
\[\mu=\pi+1+\varrho,\]
\NFolio{174}and in particular by the principal element \(m\) and by an arbitrary element \(n\neq m\) as
\[\mu=\pi_m+1+\varrho_m,\quad\mu=\pi_n+1+\varrho_n.\]
We take the argument \(J\) to be of the type of a regular initial number \(\omega_\sigma\), taking it to be exactly
\[J=W(\omega_\sigma)=\{0,1,\ldots,i,\ldots\}\quad(i<\omega_\sigma),\]
so that the power is of type
\[\alpha=(\pi_m+1+\varrho_m)_\xi^{\omega_\sigma^*}.\]
If we had \(\omega_\sigma<\omega_\xi\), we would be dealing with a full power, which is of less interest; so we assume \(\omega_\sigma\geqq\omega_\xi\).

Since each final piece \(K\) of \(J\), if it does not vanish, is again of type \(\omega_\sigma\)\Fn{We mentioned already on \Go{en-f-126}{p. 126} that this property is not peculiar to initial numbers.}, we have \(\alpha(K)=\alpha\) for such a piece, and in particular \(\alpha(J_i)=\alpha\) for every final segment. So for the decomposition brought about by a complex \(x\) of \(A\) we get
\[\begin{gathered}\alpha=\eta+1+\zeta,\\\eta=\sum_i^J\alpha\eta_i=\alpha\sum_i^J\eta_i,\quad\zeta=\sum_i^{J^*}\alpha\zeta_i=\alpha\sum_i^{J^*}\zeta_i,\end{gathered}\tag{1}\]
where \(\mu=\eta_i+1+\zeta_i\) is the decomposition brought about by \(x_i\). In particular, the principal complex \(a=(m,m,\ldots)\) brings about the decomposition
\[\begin{gathered}(\eta_i=\pi_m,\quad\zeta_i=\varrho_m)\\\alpha=\alpha\pi_m\omega_\sigma+1+\alpha\varrho_m\omega_\sigma^*,\end{gathered}\tag{2}\]
which here, to be sure, is no longer a “recursion formula” (cf. \Go{en-f-171}{p. 171}).

Among the other decompositions, consider first those given by a partial complex
\[x_H=(n,n,\ldots),\]
where \(H=W(\omega_\xi)\) and all \(x_h=n\neq m\). Since \(x_H\) is not congruent to \(a_H=(m,m,\ldots)\) for \(\omega_\xi\), so that no complex beginning with \(x_H\) exists in \(A\), whereas for each initial interval \(G=W(h+1)\) we still have \(x_G\equiv a_G(\omega_\xi)\), the complex \(x_H\) determines a decomposition analogous to (2):
\[\alpha=\alpha\pi_n\omega_\xi+\alpha\varrho_n\omega_\xi^*.\tag{3}\]
This implies, for example,
\[\alpha\pi_n+\alpha=\alpha\pi_n(1+\omega_\xi)+\alpha\varrho_n\omega_\xi^*=\alpha,\]
but by (2) the same also holds for \(\pi_m\). Thus for every \(\pi\) and likewise for every \(\varrho\) we get
\[\alpha(\pi+1)=\alpha(1+\varrho)=\alpha.\tag{4}\]
\NFolio{175}Moreover, by the associative law \(\alpha=\alpha\mu\); if \(\nu\) is the type of any middle segment \(M_p^r\), so that \(\mu=\pi_p+1+\nu+1+\varrho_r\), it follows further that
\[\alpha(1+\nu+1)=\alpha.\tag{5}\]
Thus by (4) and (5), \(\alpha\) remains unchanged on multiplication by any closed \emph{interval} of the base (segment plus endpoints).

If \(\pi\) is nonzero, we can put \(\pi=\pi'+1+\nu'\) and find
\[\alpha\pi=\alpha(\pi'+1)+\alpha\nu'=\alpha+\alpha\nu',\]
or, for an arbitrary middle segment \(\nu\),
\[\alpha\pi=\alpha(1+\nu+1)+\alpha\nu'=\alpha(1+\nu)+\alpha\pi.\]
So if \(\nu\) denotes an arbitrary middle segment, \(\pi\) a nonvanishing initial segment, and \(\varrho\) a nonvanishing final segment, then
\[\alpha\pi=\alpha(1+\nu+\pi),\quad\alpha\varrho=\alpha(\varrho+\nu+1).\tag{6}\]

Further, if \(\omega_\tau\) is a regular initial number \(<\omega_\xi\), then, just as before, it follows from (3), since \(\omega_\tau+\omega_\xi=\omega_\xi\), that
\[\alpha\pi_n\omega_\tau+\alpha=\alpha\pi_n(\omega_\tau+\omega_\xi)+\alpha\varrho_n\omega_\xi^*=\alpha.\]
From this we conclude that, apart from the lowest cases \(\omega_\xi=\omega_0\) and \(\omega_\xi=\omega_1\), \(\alpha\) certainly cannot be homogeneous if \(m\) is the first element of the base \(M\). For then the principal complex \(a\) is the first element of the power \(A\) (\(\pi_m=0,\ \alpha=1+\alpha\varrho_m\omega_\sigma^*\)), and the decomposition just found,
\[\alpha=\alpha\pi_n\omega_\tau+1+\alpha\varrho_m\omega_\sigma^*,\]
shows that there are elements of \(A\) whose initial segment is cofinal with \(\omega_\tau\)\Fn{Apply the note on \Go{en-f-166}{p. 166} to a product. Here \(\pi_n\) is certainly nonzero.}, that is, \(\omega_\tau\)-elements for every regular \(\omega_\tau<\omega_\xi\). For \(\omega_\xi>\omega_1\) this is at odds with homogeneity, which after all requires all elements to have the same character. (Only in the cases \(\omega_\xi=\omega_0,\omega_1\) is \(m\) also usable as the first or last element of the base, and with the help of our powers or their middle segments we can construct homogeneous types whose elements have one of the characters \(c_{00}\), \(c_{01}\), \(c_{10}\), \(c_{11}\), as I have shown elsewhere.)

We now make the further assumption \emph{that} \(m\) \emph{is neither the first nor the last element of the base.} In (1), since we must have \(x\equiv a(\omega_\xi)\), we have \(x_i=m\), \(\eta_i=\pi_m\), \(\zeta_i=\varrho_m\) everywhere except on a set of places of a type \(<\omega_\xi\leqq\omega_\sigma\). In particular, except on such a set of places, \(\eta_i\), \(\zeta_i\) are nonzero, so \(\eta\) is cofinal with \(\omega_\sigma\) and \(\zeta\) coinitial with \(\omega_\sigma^*\). \emph{Every element} \NFolio{176}\emph{of our set \(A\) therefore has the same symmetric character \(c_{\sigma\sigma}\).}

Next, the following argument establishes the \emph{isomerism} of \(A\). In (1) the nonvanishing \(\eta_i\) form a set of type \(\omega_\sigma\), and so, by replacing the argument by a similar one, we can assume that all the \(\eta_i\) are nonzero. Then by (6), if \(\nu\) denotes an arbitrary fixed middle segment of \(\mu\) (we can, for example, put \(\nu=0\) if the base has adjacent elements), we have
\[\alpha\eta_i=\alpha(1+\nu+\eta_i).\]
Since \(\alpha(\eta_i+1)=\alpha\), the beginning of the sum \(\sum_i^J\alpha\eta_i\) is accordingly
\[\begin{aligned}\sum_i^{W(\omega)}\alpha\eta_i&=\alpha(1+\nu+\eta_0+1+\nu+\eta_1+1+\nu+\eta_2+\ldots)\\&=\alpha(1+\nu+1+\nu+1+\nu+\ldots)\\&=\alpha(1+\nu)\omega,\end{aligned}\]
and the whole sum, which by the associative law can of course be decomposed into just such subsums with arguments \(W(\omega i+\omega)-W(\omega i)\), thus comes to \(\alpha(1+\nu)\omega\omega_\sigma\), or
\[\sum_i^J\alpha\eta_i=\alpha(1+\nu)\omega_\sigma\]
(which remains true for \(\omega_\sigma=\omega\) as well). We see that the \(\eta_i\) have been eliminated and that all initial segments of \(\alpha\) have one and the same type, and so do all its final segments, namely
\[\beta=\alpha(1+\nu)\omega_\sigma,\quad\gamma=\alpha(\nu+1)\omega_\sigma^*.\tag{7}\]
It is then easy to describe the middle segments as final segments of initial segments (or vice versa). A final segment of the product \(\alpha\alpha'\alpha''\) has the general type \(\gamma+\alpha\gamma'+\alpha\alpha'\gamma''\), where \(\gamma,\gamma',\gamma''\) are final segments of \(\alpha,\alpha',\alpha''\).\Fn{Cf. \Go{en-K4-3}{Chap. IV, § 3}; these are of course special cases of the formulas given in \Go{en-K6-6}{§ 6} of this chapter.} Applying this to \(\beta\), whose factors \(\alpha,1+\nu,\omega_\sigma\) have the final segments \(\gamma,\nu',\omega_\sigma\), we get as the type of the middle segments of \(A\)
\[\begin{aligned}&\gamma+\alpha\nu'+\alpha(1+\nu)\omega_\sigma\\=&\gamma+\alpha\nu'+\beta\\=&\gamma+\alpha(\nu+1)+\alpha\nu'+\alpha(1+\nu)+\beta\\=&\gamma+\alpha(\nu+1+\nu'+1+\nu)+\beta\\=&\gamma+\alpha(\nu+1+\nu)+\beta\\=&\gamma+\alpha\nu+\beta,\end{aligned}\]
which eliminates the variable \(\nu'\) as well. So \(\alpha\) is an \NFolio{177}isomeric type, and its middle segment type \(\gamma+\alpha\nu+\beta\) is a homogeneous type, cofinal with \(\omega_\sigma\), coinitial with \(\omega_\sigma^*\), and with only \(c_{\sigma\sigma}\)-elements.

In general we cannot count on \(\alpha\) itself being homogeneous. If the base has no last element, then \(\alpha=\alpha\mu\) is cofinal with \(\mu\), or with the regular initial number with which \(\mu\) is cofinal; if it has a last element \(n\neq m\), then by (3) \(\alpha=\alpha\pi_n\omega_\xi\) is cofinal with \(\omega_\xi\). Similarly, \(\alpha\) is coinitial either with \(\mu\) or with \(\omega_\xi^*\). For \(\alpha\) to be homogeneous, it must be cofinal with \(\omega_\sigma\) and coinitial with \(\omega_\sigma^*\).

If the base has a first and a last element (both distinct from the principal element), then in particular we can take the \(\nu\) in the last formulas to mean the middle segment between these two, thus putting \(\mu=1+\nu+1\). From (3), by taking \(n\) to be the last or the first element, we get
\[\alpha=\alpha(1+\nu)\omega_\xi=\alpha(\nu+1)\omega_\xi^*.\]
If in addition \(\omega_\sigma=\omega_\xi\), then by (7) we have \(\alpha=\beta=\gamma\), so \(\alpha\) is homogeneous.

Let us stay with the isomeric \(\alpha\), taking it to be cofinal with \(\omega_\delta\) and coinitial with \(\omega_\varepsilon^*\), where the regular initial numbers \(\omega_\delta\), \(\omega_\varepsilon\) are to be determined as above. We still have to find the \emph{characters of the gaps} in \(\alpha\). By \Go{en-f-170}{p. 170}, all decompositions
\[\alpha=\eta+\zeta\]
into two nonvanishing summands are of the form
\[\eta=\sum_h^H\alpha\eta_h+\overline{\eta},\quad\zeta=\overline{\zeta}+\sum_h^{H^*}\alpha\zeta_h,\]
where one of four cases is possible:
\[\overline{\eta}=0,\quad\overline{\zeta}=0;\tag{a}\]
\[\overline{\eta}=0,\quad\overline{\zeta}=\alpha\text{ or }1;\tag{b}\]
\[\overline{\eta}=\alpha\text{ or }1,\quad\overline{\zeta}=0;\tag{c}\]
\[\overline{\eta}=\alpha\eta_k,\quad\overline{\zeta}=\alpha\zeta_k\quad(\eta_k+\zeta_k=\mu).\tag{d}\]

Case (a) gives, as we saw, a \(c_{\xi\xi}\)-gap (top of \Go{en-f-171}{p. 171}).

Case (b), for \(H=J\), \(\overline{\zeta}=1\), gives the decomposition by an element, which we now set aside. For \(H\subset J\), \(\overline{\zeta}=\alpha\), the set \(H\) is cofinal with a regular initial number \(\omega_\tau<\omega_\sigma\), and \(\eta\) is cofinal with the same one. Since \(\zeta\) is then coinitial with \(\alpha\) and with \(\omega_\varepsilon^*\), this gives a \(c_{\tau\varepsilon}\)-gap (\(\tau<\sigma\)).

Similarly, case (c) gives a \(c_{\delta\tau}\)-gap.

That these gaps, which can occur, actually do occur is shown, for example, by the formulas
\[\alpha=\alpha\pi_n\omega_\xi+\alpha\varrho_n\omega_\xi^*=\alpha\pi_m\omega_\tau+\alpha=\alpha+\alpha\varrho_m\omega_\tau^*\]
\NFolio{178}(the last two follow from (2)). The first, to be sure, gives a \(c_{\xi\xi}\)-gap only if \(\pi_n\) and \(\varrho_n\) are nonzero, and so fails in the one case where the base consists of just three elements, with the middle one as principal element. But instead of the complex
\[x_H=(n,n,\ldots),\quad H=W(\omega_\xi)\]
that led to formula (3), we can choose, say,
\[x_H=(m,n,m,n,\ldots,m,n,\ldots),\]
setting \(x_{2h}=m\), \(x_{2h+1}=n\) (cf. \Go{en-f-109}{p. 109}), and then get
\[\alpha=\alpha(\pi_m+\pi_n)\omega_\xi+\alpha(\varrho_n+\varrho_m)\omega_\xi^*\]
with terms that are certainly nonzero.

Finally, case (d) gives still further gaps. \(\eta_k\) can have a last element or be cofinal with a regular initial number \(\omega_\varphi\), and \(\zeta_k\) can have a first element or be coinitial with \(\omega_\psi^*\). We see at once that to the characters
\[(1,1),\quad(\omega_\varphi,1),\quad(1,\omega_\psi^*),\quad(\omega_\varphi,\omega_\psi^*)\]
of the decomposition \(\mu=\eta_k+\zeta_k\) correspond the characters
\[(\omega_\delta,\omega_\varepsilon^*),\quad(\omega_\varphi,\omega_\varepsilon^*),\quad(\omega_\delta,\omega_\psi^*),\quad(\omega_\varphi,\omega_\psi^*)\]
of the decomposition \(\alpha=\eta+\zeta\), and hence gaps with the characters \(c_{\delta\varepsilon}\), \(c_{\varphi\varepsilon}\), \(c_{\delta\psi}\), \(c_{\varphi\psi}\). This lets us put any prescribed gaps into the power by planting them in the base, which we can do, for example, by including a summand \(\omega_\varphi+\omega_\psi^*\).

Let us summarize the results. The power with base \(\mu\),
\[\alpha=(\pi+1+\varrho)_\xi^{\omega_\sigma^*},\quad\mu=\pi+1+\varrho,\]
where \(\pi,\varrho\) are assumed nonzero and \(\omega_\sigma\geqq\omega_\xi\) (both regular initial numbers), is \emph{isomeric} with \(c_{\sigma\sigma}\)-elements. It is cofinal with \(\omega_\delta\) and coinitial with \(\omega_\varepsilon^*\); here \(\omega_\delta=\omega_\xi\) if the base \(\mu\) has a last element, and is otherwise the regular initial number with which \(\mu\) is cofinal; similarly, \(\omega_\varepsilon=\omega_\xi\) if \(\mu\) has a first element, and is otherwise the regular initial number with which \(\mu^*\) is cofinal. The power \(\alpha\) certainly contains gaps with the characters \(c_{\xi\xi}\), \(c_{\tau\varepsilon}\), \(c_{\delta\tau}\), where \(\omega_\tau\) is any regular initial number \(<\omega_\sigma\); it also contains gaps with the characters \(c_{\delta\varepsilon}\), \(c_{\varphi\varepsilon}\), \(c_{\delta\psi}\), \(c_{\varphi\psi}\) if the base has, respectively, adjacent elements, \(\omega_\varphi\)-elements, \(\omega_\psi^*\)-elements, \(c_{\varphi\psi}\)-gaps.

The simplest case imaginable is probably the one where the base \NFolio{179}has no more than the necessary \emph{three} elements and \(\omega_\sigma=\omega_\xi\). We thus get the power
\[\alpha=(1+1+1)_\xi^{\omega_\xi^*}.\]
Here \(\omega_\sigma=\omega_\delta=\omega_\varepsilon=\omega_\xi\); as we saw, \(\alpha\) is now \emph{homogeneous}, with only \(c_{\xi\xi}\)-elements. The gap characters are \(c_{\xi\xi}\), \(c_{\tau\xi}\), \(c_{\xi\tau}\) for each regular \(\omega_\tau<\omega_\xi\); all other possibilities fall away. We call this type the \emph{homogeneous normal type} corresponding to the regular initial number \(\omega_\xi\), and denote it by
\[\eta_\xi=(1+1+1)_\xi^{\omega_\xi^*}.\tag{8}\]
We get it by forming, from three elements \(l<m<n\), those complexes of elements
\[x=(x_0,x_1,\ldots,x_i,\ldots)\quad(i<\omega_\xi)\]
with argument \(W(\omega_\xi)\) in which, from some index on, we have \(x_i=m\) throughout, and ordering these complexes lexicographically.

The \emph{cardinality} of these normal types is not hard to determine (similar considerations also apply in the general case, incidentally). Let \(h\) be an ordinal number \(<\omega_\xi\) and \(\mathfrak{h}\) its cardinality, or that of the set \(W(h)\). If we form all complexes for which
\[x_g=l\text{ or }n\text{ for }g<h,\quad x_i=m\text{ for }i\geqq h,\]
they all belong to our power; their set has cardinality \(2^{\mathfrak{h}}\), and two such sets corresponding to different \(h\) are disjoint. So, taking the sum over \(W(\omega_\xi)\), for the cardinality \(\mathfrak{y}_\xi\) of \(\eta_\xi\) we have at any rate
\[\mathfrak{y}_\xi\geqq\sum_h 2^{\mathfrak{h}}.\]
On the other hand, if we form the complexes with
\[x_g=l,m,n\text{ for }g<h,\quad x_i=m\text{ for }i\geqq h,\]
their set has cardinality \(3^{\mathfrak{h}}\), and the sum of all these sets, which are no longer pairwise disjoint, gives all the complexes of the power. Thus
\[\mathfrak{y}_\xi\leqq\sum_h 3^{\mathfrak{h}}.\]
For \(\xi=0\) we have
\[\begin{aligned}\mathfrak{y}_0&\geqq 1+2+2^2+2^3+\ldots=\aleph_0,\\\mathfrak{y}_0&\leqq 1+3+3^2+3^3+\ldots=\aleph_0;\end{aligned}\]
so \(\mathfrak{y}_0=\aleph_0\). Since \(\eta_0\) is accordingly a countable, dense, open type, it is identical with the type \(\eta\) of the set of rational numbers.

For infinite \(\mathfrak{h}\) we have
\[2^{\mathfrak{h}}=2^{\aleph_0\mathfrak{h}}=(2^{\aleph_0})^{\mathfrak{h}}=(3^{\aleph_0})^{\mathfrak{h}}=3^{\aleph_0\mathfrak{h}}=3^{\mathfrak{h}},\]
\NFolio{180}and since, as we just saw, the sums \(\sum 2^{\mathfrak{h}}\), \(\sum 3^{\mathfrak{h}}\) taken over finite \(\mathfrak{h}\) also agree, we always have
\[\mathfrak{y}_\xi=\sum_h 2^{\mathfrak{h}}\quad(h<\omega_\xi).\tag{9}\]
We can express \(\mathfrak{y}_\xi\) a little more simply still in the case where \(\omega_\xi>\omega_0\) does not have a limit number as its index.\Fn{On regular initial numbers with limit index, if there are any, cf. \Go{en-f-131}{p. 131}.} If we then write \(\xi+1\) for \(\xi\), we have
\[\mathfrak{y}_{\xi+1}=\sum_h 2^{\mathfrak{h}}\quad(h<\omega_{\xi+1}).\]
Considering just the one term \(h=\omega_\xi\), we have
\[\mathfrak{y}_{\xi+1}\geqq 2^{\aleph_\xi}.\]
On the other hand, for every \(h<\omega_{\xi+1}\), we have \(\mathfrak{h}<\aleph_{\xi+1}\), hence \(\mathfrak{h}\leqq\aleph_\xi\), and accordingly
\[\mathfrak{y}_{\xi+1}\leqq\sum_h 2^{\aleph_\xi}=\aleph_{\xi+1}\cdot 2^{\aleph_\xi}.\]
Since further \(2^{\aleph_\xi}>\aleph_\xi\), and hence \(\geqq\aleph_{\xi+1}\), we have
\[\mathfrak{y}_{\xi+1}\leqq 2^{\aleph_\xi}\cdot 2^{\aleph_\xi}=2^{\aleph_\xi},\]
so
\[\mathfrak{y}_{\xi+1}=2^{\aleph_\xi}.\tag{10}\]
We thus have the normal types
\[\eta_0,\eta_1,\eta_2,\ldots,\eta_{\omega+1},\ldots\]
with the cardinalities
\[\aleph_0,2^{\aleph_0},2^{\aleph_1},\ldots,2^{\aleph_\omega},\ldots.\]

\UnitStart{K6-8}{2}{§ 8. Normal Types}{0}
\SecTitle{§ 8. Normal Types.}
We still have to see in what sense the normal types can be regarded as a natural extension of the type \(\eta\) (of the set of rational numbers) to higher cardinality. Theorems analogous to those in \Go{en-K4-7}{Chap. IV, § 7} hold for them, in particular a theorem that says that under certain conditions a set is sure to be of the normal type.

We begin by generalizing or strengthening the concept of an \emph{open dense} set in a suitable way. That such a set has no last or first element and no adjacent elements can also be expressed like this: it is cofinal or coinitial with no \emph{finite} subset and has no pair of adjacent \emph{finite} subsets. Now if \(\aleph_\xi\) is an arbitrary aleph (not necessarily regular, that is, belonging to a regular initial number \(\omega_\xi\)), we can require that \emph{a set be cofinal with no subset of cardinality \(<\aleph_\xi\)} \NFolio{181}\emph{nor coinitial with any such subset, and that it contain no pair of adjacent subsets both of cardinality \(<\aleph_\xi\): we call such a set an \(\eta_\xi\)-set.} The open dense sets are accordingly called \(\eta_0\)-sets or \(\eta\)-sets. As we can see, our requirement grows more stringent as \(\xi\) increases: an \(\eta_\xi\)-set is also an \(\eta_\tau\)-set for every \(\tau<\xi\); for example, an \(\eta_2\)-set is a special case of an \(\eta_1\)-set, which in turn is a special case of an \(\eta_0\)-set. Incidentally, it follows from the definition that for a \emph{singular} \(\aleph_\xi\) an \(\eta_\xi\)-set is also an \(\eta_{\xi+1}\)-set; for a set with which it is cofinal cannot then have cardinality \(\aleph_\xi\) either, since that set would in turn be cofinal with a well-ordered set \(\leqq\omega_\xi\), and so, because \(\omega_\xi\) is singular, with a set \(<\omega_\xi\) and hence \(<\aleph_\xi\) (and likewise for coinitial and adjacent subsets). Accordingly, we again restrict ourselves to regular \(\aleph_\xi\).

In every decomposition of an \(\eta_\xi\)-set, at least one of the two regular numbers \(\varrho\), \(\sigma\) that make up its character \((\varrho,\sigma^*)\) must have cardinality \(\geqq\aleph_\xi\). Since an element of character \(c_{\alpha\beta}\) entails two decompositions with characters \((\omega_\alpha,1)\) and \((1,\omega_\beta^*)\), both indices (\(\alpha\) and \(\beta\)) must be \(\geqq\xi\); for a gap of character \(c_{\gamma\delta}\) at least one of the indices (\(\gamma\) or \(\delta\)) must be \(\geqq\xi\). Conversely, if these conditions are met, the set itself may not be an \(\eta_\xi\)-set (after all, the cofinality and coinitiality condition still has to be met), but every one of its middle segments certainly is.

In the normal type \(\eta_\xi\) constructed at the end of \Go{en-K6-7}{§ 7}, every element has character \(c_{\xi\xi}\), and the characters of the gaps are
\[c_{0\xi},c_{\xi0},c_{1\xi},c_{\xi1},\ldots,c_{\tau\xi},c_{\xi\tau},\ldots,c_{\xi\xi}\quad(\tau<\xi);\]
thus \(\eta_\xi\) is an \(\eta_\xi\)-type.

We now have the following two theorems, to be compared with those in \Go{en-K4-7}{Chap. IV, § 7}:

I. \emph{An \(\eta_\xi\)-set contains, for every set of cardinality \(\aleph_\xi\), a similar subset.}

II. \emph{Two \(\eta_\xi\)-sets of cardinality \(\aleph_\xi\) are similar.}

Before proving them, we make the following remarks. It is of course evident that an \(\eta_\xi\)-set must have cardinality at least \(\aleph_\xi\). For \(\xi>0\) it is still quite unknown whether there are \(\eta_\xi\)-sets of the least cardinality \(\aleph_\xi\) (there is an \(\eta_0\)-type of cardinality \(\aleph_0\), namely \(\eta_0=\eta\)); Theorem II says only that if there are any, they must all have one and the same type. We shall see further that this type \NFolio{182}must be the normal type \(\eta_\xi\); now since \(\eta_{\xi+1}\) has cardinality \(2^{\aleph_\xi}\), there are \(\eta_{\xi+1}\)-sets of cardinality \(\aleph_{\xi+1}\) if and only if \(2^{\aleph_\xi}=\aleph_{\xi+1}\). But this equation is very much open to question; its lowest case \(2^{\aleph_0}=\aleph_1\) is Cantor's continuum hypothesis.

A further remark about I: that there is a set at all containing subsets of all types of cardinality \(\aleph_\xi\) is in itself nothing remarkable, since for that purpose we need only form the sum of all the types in the class of types \(T(\aleph_\xi)\). What matters is only that an \(\eta_\xi\)-set is enough, for example the normal type \(\eta_\xi\) with its cardinality (that sum, as we note in passing without proof, would have the cardinality \(2^{\aleph_\xi}\) of \(\eta_{\xi+1}\)), and further, if we recall the definition of \(\eta_\xi\), \emph{that every ordered set can be represented as a lexicographically ordered set of complexes with a well-ordered argument and well-ordered factors} (even as a subset of a power with base 3 and a regular initial number as argument).

The proof of Theorems I and II is so completely analogous to the proof in \Go{en-K4-7}{Chap. IV, § 7} that we can be brief. Let \(A\) be an arbitrarily ordered set of cardinality \(\aleph_\xi\), so that, apart from its order, it can be written in the form
\[A=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\quad(\alpha<\omega_\xi),\]
and let \(B\) be an \(\eta_\xi\)-set. We assign to \(a_0\) an arbitrary element \(b_0\) of \(B\) and show by induction that we can assign a \(b_\alpha\) to each \(a_\alpha\), preserving the order, if this has already been done for all numbers \(<\alpha\). The element \(a_\alpha\) divides the set \(A_\alpha=\{a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_\lambda,\penalty300 \ldots\}\) \((\lambda<\alpha)\) into two pieces \(A_\alpha=A_\alpha'+A_\alpha''\); \(A_\alpha'\) is the set of elements of \(A_\alpha\) that precede \(a_\alpha\), and \(A_\alpha''\) the set of those that follow \(a_\alpha\). One of these pieces may be 0. The image \(B_\alpha\) divides correspondingly into \(B_\alpha'+B_\alpha''\), and the image \(b_\alpha\) of the element \(a_\alpha\) is to be chosen so that it falls between \(B_\alpha'\) and \(B_\alpha''\), or, as the case may be, precedes or follows the whole set \(B_\alpha\). But there is always such an element in \(B\), since the sets \(B_\alpha\), \(B_\alpha'\), \(B_\alpha''\) have cardinality \(<\aleph_\xi\), so that \(B\) is neither cofinal nor coinitial with \(B_\alpha\), and \(B_\alpha'\), \(B_\alpha''\) are not adjacent either. This proves I.

If, further,
\[\begin{aligned}A&=\{a_0,a_1,\ldots,a_\alpha,\ldots\}\quad(\alpha<\omega_\xi)\\B&=\{b_0,b_1,\ldots,b_\beta,\ldots\}\quad(\beta<\omega_\xi)\end{aligned}\]
are two \(\eta_\xi\)-sets of cardinality \(\aleph_\xi\), we again use \NFolio{183}alternating mapping. To each ordinal number \(\gamma<\omega_\xi\) we assign a pair \(a^\gamma,b^\gamma\), defining it inductively in terms of the sets
\[\begin{aligned}A^\gamma&=\{a^0,a^1,\ldots,a^\lambda,\ldots\}\\B^\gamma&=\{b^0,b^1,\ldots,b^\lambda,\ldots\}\end{aligned}\quad(\lambda<\gamma)\]
of elements already paired as follows: let \(a^{2\gamma}\) be the element \(a_\alpha\) of lowest index in the set \(A-A^{2\gamma}\), and let \(b^{2\gamma}\) stand in the same order in relation to the elements of \(B^{2\gamma}\) as \(a^{2\gamma}\) does to the elements of \(A^{2\gamma}\); conversely, let \(b^{2\gamma+1}\) be the element \(b_\beta\) of lowest index in the set \(B-B^{2\gamma+1}\), and \(a^{2\gamma+1}\) a suitable image defined as just above. (We start with \(a^0=a_0\) and an arbitrary element \(b^0\).) Such images are sure to exist because \(A\) and \(B\) are \(\eta_\xi\)-sets, and the definition of \(a^{2\gamma}\) and \(b^{2\gamma+1}\) rules out passing over any element; we can easily show, in passing, that \(a_\alpha\) must occur in \(A^{2\alpha+1}\) and \(b_\beta\) in \(B^{2\beta+2}\). So \(A\) is mapped onto \(B\) by a similarity, and II is proved.

We can also make the mapping entirely free of arbitrary choices (given the well-ordering of \(A\) and \(B\) in the form above) by choosing the available elements with the least index for the images \(b^{2\gamma},a^{2\gamma+1}\) as well; in the proof of Theorem I we can do the same by first well-ordering \(B\).

There is also the following theorem:

III. \emph{Every \(\eta_\xi\)-set contains a subset of the normal type \(\eta_\xi\).}

For \(\xi=0\) this is simply a consequence of I, since \(\eta_0\) is countable; for \(\xi>0\), where we do not know whether \(\eta_\xi\) has cardinality \(\aleph_\xi\), it adds something essential, on the strength of which we can say at once: the normal type \(\eta_\xi\) has, as an \(\eta_\xi\)-type, the smallest conceivable cardinality, and if there is an \(\eta_\xi\)-type of cardinality \(\aleph_\xi\), and thus by II only a single one, it must be the normal type \(\eta_\xi\).

Let \(A\) be a set of the normal type \(\eta_\xi\) and \(B\) an \(\eta_\xi\)-set. We recall the representation of \(A\) (\Go{en-K6-7}{§ 7}) as the set of complexes
\[x=(x_0,x_1,\ldots,x_\alpha,\ldots)\quad(\alpha<\omega_\xi)\]
with argument \(W(\omega_\xi)\), where each \(x_\alpha\) is one of three elements \(l<m<n\), and from some index on \(x_\alpha=m\) throughout. Let \(\alpha=\varphi(x)\) denote the least ordinal number \(\alpha\) for which \(x_\beta=m\) whenever \(\beta\geqq\alpha\), and let \(A_\alpha\) denote the set of those complexes of \(A\) for which \(\varphi(x)=\alpha\); then
\[A=\sum_\alpha A_\alpha=A_0+A_1+\ldots+A_\alpha+\ldots\quad(\alpha<\omega_\xi),\]
where the formula is to be understood \NFolio{184}as addition of unordered sets. The set \(A_0\) consists of the single complex \((m,\penalty300 m,\penalty300 m,\penalty300 \ldots)\), the set \(A_1\) of the two \((l,\penalty300 m,\penalty300 m,\penalty300 \ldots)\) and \((n,\penalty300 m,\penalty300 m,\penalty300 \ldots)\), the set \(A_2\) of the six complexes beginning with \(ll\), \(ln\), \(ml\), \(mn\), \(nl\), \(nn\), and so on. The set
\[A^\alpha=A_0+A_1+\ldots+A_\alpha\]
then consists of all complexes for which \(x_\beta=m\) for \(\beta\geqq\alpha\), while the elements corresponding to indices before \(\alpha\) can run through all three values \(l\), \(m\), \(n\); the initial complexes of these complexes, restricted to the argument \(W(\alpha)\), thus run through the full power with base \(\{l,m,n\}\) and argument \(W(\alpha)\), so \(A^\alpha\) is of type \(3^{\alpha^*}\) (of type 1 for \(\alpha=0\)). By the theorem in \Go{en-K6-5}{§ 5} (\Go{en-f-167}{p. 167}), we conclude at once that every (nonvanishing) subset of \(A^\alpha\) is cofinal with a set of cardinality \(<\aleph_\xi\) and coinitial with a set of that kind as well. For it is cofinal with a set similar to a subset of a factor or of the argument or of the exponent; the factors are of type 3, the exponent of type \(\alpha^*\), and their subsets \((\supset 0)\) always have a last element. Our set is thus cofinal either with 1 or with an ordinal number \(\leqq\alpha<\omega_\xi\), which proves the assertion.

The proof of III now proceeds exactly like that of I. We think of the individual sets \(A_\alpha\) as well-ordered and so get a well-ordering of the set
\[A=A_0+A_1+\ldots+A_\alpha+\ldots\]
in which the summands stand in the order of their indices. We show by induction that we can assign to every complex \(x\) of \(A\) an element of \(B\), preserving the order of precedence, if this has already been done for the complexes that precede it (in the well-ordering).\Fn{We start with the single complex of \(A_0\), to which we assign an arbitrary element of \(B\).} The set \(A(x)\) of these complexes is divided by \(x\) into two summands \(A'(x)+A''(x)\) (according to the order of precedence in the ordered set \(A\)), one of which may vanish; and if \(B(x)\), \(B'(x)\), \(B''(x)\) are the corresponding images, we have to look for an element of \(B\) as the image of \(x\) that lies between \(B'(x)\) and \(B''(x)\), or, if one of the summands vanishes, an element before or after \(B(x)\). But such elements are sure to exist. For if, say, \(x\) belongs to the summand \(A_\alpha\), then \(B(x)\), \(B'(x)\), \(B''(x)\) are images of certain subsets of \(A^\alpha\), so when they do not vanish they are cofinal and coinitial with sets \(<\aleph_\xi\); thus, since \(B\) is an \(\eta_\xi\)-set, it is neither cofinal nor coinitial \NFolio{185}with \(B(x)\), and the sets \(B'(x)\), \(B''(x)\) cannot be adjacent either. So \(A\) can be mapped onto a subset of \(B\) by a similarity.

The considerations of this section show that the normal types do indeed play exactly the same role for higher cardinalities as the type \(\eta\) of the set of rational numbers does for cardinality \(\aleph_0\), so far as we can venture on any such extension at all with the problems of cardinality still unresolved.

\UnitStart{K6-9}{2}{§ 9. Rational Ordinal Numbers}{0}
\SecTitle{§ 9. Rational Ordinal Numbers.}
By way of an appendix, we would like to bring up a generalization of the set of positive rational numbers to higher cardinality that is of quite a different kind. If \(\alpha\), \(\beta\) are two ordinal numbers \(>0\), it is natural to form from them an ordered pair \(\alpha|\beta\), in which we call \(\alpha\) the \emph{numerator} and \(\beta\) the \emph{denominator}, and, as with pairs of natural numbers, to give these pairs the character of fractional or rational ordinal numbers by suitably defining equality and inequality, ordering by size, and operations (addition and so on). Among these numbers Cantor's ordinal numbers form a special case, as integral rational ordinal numbers with denominator 1. Now there are, to be sure, difficulties in defining suitable operations, but equality, inequality, and order of precedence can be defined quite naturally if we recall the Euclidean algorithm for ordinal numbers (\Go{en-K5-2}{Chap. V, § 2}) or the \emph{continued fraction expansion}. Let us restrict ourselves to pairs where the numerator is greater than the denominator, and write them as \(\alpha|\alpha_1\) \((\alpha>\alpha_1)\). The numbers \(\alpha,\alpha_1\) uniquely determine the system of formulas
\[\left\{\begin{aligned}\alpha&=\alpha_1\xi_1+\alpha_2\\\alpha_1&=\alpha_2\xi_2+\alpha_3\\&\ldots\\\alpha_{m-2}&=\alpha_{m-1}\xi_{m-1}+\alpha_m\\\alpha_{m-1}&=\alpha_m\xi_m,\end{aligned}\right.\tag{1}\]
in which \(m\) is a natural number,
\[\alpha>\alpha_1>\alpha_2>\ldots>\alpha_{m-1}>\alpha_m\geqq 1,\tag{2}\]
\[\xi_1,\xi_2,\ldots,\xi_{m-1}\geqq 1,\quad\xi_m>1.\tag{3}\]
That is, they determine the “quotient” \(\xi_1\) and the “remainder” \(\alpha_2\) of the “division of \(\alpha\) by \(\alpha_1\)”; then the quotient \(\xi_2\) and the remainder \(\alpha_3\) of the division of \(\alpha_1\) by \(\alpha_2\), and so on up to the last nonvanishing remainder \(\alpha_m\), for which the last division, of \(\alpha_{m-1}\) by \(\alpha_m\), “comes out exactly.” Thus they determine the complex of quotients
\[\xi=(\xi_1,\xi_2,\ldots,\xi_m),\tag{4}\]
\NFolio{186}whose elements are ordinal numbers \(\geqq 1\), with the last satisfying \(\xi_m>1\); and to begin with, we define two pairs of numbers \(\alpha|\alpha_1\) and \(\beta|\beta_1\) to be equal if they determine the same complex of quotients.\Fn{Of course, two complexes \(\xi=(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m)\) and \(\eta=(\eta_1,\penalty300 \eta_2,\penalty300 \ldots,\penalty300 \eta_n)\) are equal if and only if \(m=n\) and \(\xi_1=\eta_1,\penalty300 \xi_2=\eta_2,\penalty300 \ldots,\penalty300 \xi_m=\eta_m\).}

We now see that different pairs \(\alpha|\alpha_1\) correspond to each complex \(\xi\) satisfying conditions (3). For example, if we multiply equations (1) on the left by an arbitrary ordinal number \(\mu>0\), then
\[\mu\alpha=\mu(\alpha_1\xi_1+\alpha_2)=\mu\alpha_1\cdot\xi_1+\mu\alpha_2\]
and \(\mu\alpha>\mu\alpha_1>\mu\alpha_2\), and by continuing we find that the pair \(\mu\alpha|\mu\alpha_1\) has the same complex \(\xi\) as the pair \(\alpha|\alpha_1\) and is therefore to be taken as equal to it; we may multiply numerator and denominator on the left by the same number, or “scale up the fraction.” On the other hand, reading (1) backward shows that specifying the complex of quotients \(\xi\) and the \emph{last remainder} \(\alpha_m\) determines the numbers \(\alpha_{m-1},\penalty300 \ldots,\penalty300 \alpha_2,\penalty300 \alpha_1,\penalty300 \alpha\).\Fn{The last remainder \(\alpha_m\) is, as the reader may verify, the “greatest common left divisor” of \(\alpha\) and \(\alpha_1\).} Equal pairs of numbers, that is, those with the same \(\xi\), can differ only in the corresponding \(\alpha_m\). Among them we single out the \emph{reduced pair} \(\varrho|\varrho_1\) corresponding to the assumption \(\alpha_m=1\), which is thus defined by the equations
\[\left\{\begin{aligned}\varrho&=\varrho_1\xi_1+\varrho_2\\\varrho_1&=\varrho_2\xi_2+\varrho_3\\&\ldots\\\varrho_{m-2}&=\varrho_{m-1}\xi_{m-1}+1\\\varrho_{m-1}&=\xi_m;\end{aligned}\right.\tag{5}\]
we then see that \(\alpha=\alpha_m\varrho\), \(\alpha_1=\alpha_m\varrho_1\). Pairs of numbers are therefore equal if they belong to the same reduced pair, and arise from it by scaling up.

But the analogy with ordinary rational numbers goes further and also lets us define an ordering by size for different pairs of numbers. Recall that in an ordinary continued fraction expansion
\[\frac{\alpha}{\alpha_1}=\xi_1+\cfrac{1}{\xi_2+\cfrac{1}{\xi_3+\ldots}},\]
increasing the first quotient \(\xi_1\) increases the fraction; increasing the second quotient \(\xi_2\), with \(\xi_1\) unchanged, decreases the fraction down to the limiting value \(\xi_1\) reached for \(\lim\xi_2=\infty\); increasing the third quotient, without changing the first two, again \NFolio{187}increases the fraction up to the limiting value \(\xi_1+\frac{1}{\xi_2}\) reached for \(\lim\xi_3=\infty\), and so on. Accordingly we order two different complexes \(\xi\), \(\eta\) in the following way. Let \(\infty\) stand for an element (for example, an ordinal number) that \emph{follows} all the ordinal numbers appearing in \(\xi\) and \(\eta\); first we extend
\[\begin{aligned}\xi&=(\xi_1,\xi_2,\ldots,\xi_m)=(\xi_1,\xi_2,\ldots,\xi_m,\infty,\infty,\infty,\ldots)\\\eta&=(\eta_1,\eta_2,\ldots,\eta_n)=(\eta_1,\eta_2,\ldots,\eta_n,\infty,\infty,\infty,\ldots)\end{aligned}\]
to complexes with the set of all natural numbers as argument and then define \(\xi<\eta\) if
\[\begin{array}{rl}\text{either }&\xi_1<\eta_1\\\text{or }&\xi_1=\eta_1,\quad\xi_2>\eta_2\\\text{or }&\xi_1=\eta_1,\quad\xi_2=\eta_2,\quad\xi_3<\eta_3\quad\text{ and so on}.\end{array}\]
It is easy to prove that \(\xi<\eta\), \(\eta<\zeta\) always imply \(\xi<\zeta\). Thus, for example, the following complexes stand in the order of precedence in which they are written:
\[(2)(2,\omega)(2,3)(2,2)(2,1,2)(2,1,3)(2,1,\omega)(3)\ldots.\]
These stipulations make any set of complexes \(\xi\) into an ordered set. Of course this is a special case of lexicographic ordering, and nothing is changed by the fact that, when the first place of difference is \(n\), for even \(n\) the complexes \(\xi\) and \(\eta\) stand in the reverse order to \(\xi_n\) and \(\eta_n\). If \(W\) is the set of elements \(\xi_1,\xi_2,\ldots\) that appear anywhere in the complexes \(\xi\), counting the element \(\infty\) as well, our set of complexes is a subset of the full product (taken over the set of natural numbers as argument)
\[\gP_i^J A_i=\ldots A_4A_3A_2A_1,\]
where
\[A_1=A_3=\ldots=W,\quad A_2=A_4=\ldots=W^*,\]
and, more specifically, of the product of degree 0
\[\gP_i^J(A_i,\infty)_0\]
with the principal element \(\infty\) in each factor. But it never comprises all the complexes of this product, only those that begin with secondary elements \(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m\) (the last of which is moreover \(>1\)), after which the principal element \(\infty\) occurs without interruption, whereas the product also contains complexes such as \((\infty,\penalty300 2,\penalty300 \infty,\penalty300 \infty,\penalty300 \ldots)\), in which secondary elements still follow a principal element.

\NFolio{188}If, in particular, for a regular initial number \(\omega_\sigma\), we form all pairs of numbers \(\alpha|\alpha_1\) with \(1\leqq\alpha_1<\alpha<\omega_\sigma\), or all complexes (4) formed from numbers in \(W(\omega_\sigma)\) subject to the inequalities (3), then their ordered set \(A\) is to be taken as a generalization of the set of rational numbers \(>1\). We can easily determine the main properties of \(A\).

No complex exceeds all the complexes
\[(2)(3)\ldots(\alpha)\ldots\quad(\alpha<\omega_\sigma);\]
\(A\) is therefore cofinal with the set of these complexes, or with \(\omega_\sigma\). Likewise \(A\) is coinitial with the set of complexes
\[(1,2)(1,3)\ldots(1,\alpha)\ldots\]
or with \(\omega_\sigma^*\).

Every element \(\xi\) is an \(\omega_\sigma\)-element or an \(\omega_\sigma^*\)-element. For \(\xi=(\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m)\) is in any case the limit of the set of complexes
\[(\xi,2)(\xi,3)\ldots(\xi,\alpha)\ldots,\]
where \((\xi,\alpha)\) stands for \((\xi_1,\penalty300 \xi_2,\penalty300 \ldots,\penalty300 \xi_m,\penalty300 \alpha)\). For even \(m\) this set is of type \(\omega_\sigma\) and has \(\xi\) as its upper limit; for odd \(m\) it is of type \(\omega_\sigma^*\) and has \(\xi\) as its lower limit.

If \(\xi_m\) is not a limit number and thus has an immediate predecessor \(\xi_m-1\geqq 1\), put
\[\xi'=(\xi_1,\xi_2,\ldots,\xi_{m-1},\xi_m-1),\]
which, incidentally, may not be a complex of our set (for \(\xi_m=2\)), and consider the set of complexes
\[(\xi',1,2)(\xi',1,3)\ldots(\xi',1,\alpha)\ldots,\]
which is of type \(\omega_\sigma^*\) for even \(m\) and of type \(\omega_\sigma\) for odd \(m\), and in both cases has \(\xi\) as its limit (lower in the first case, upper in the second). Thus the complexes \(\xi\) for which \(\xi_m\) is not a limit number are elements of character \(c_{\sigma\sigma}\).

If \(\xi_m\) is a limit number and cofinal with the regular initial number \(\omega_\tau<\omega_\sigma\), put
\[\xi''=(\xi_1,\xi_2,\ldots,\xi_{m-1})\]
and consider the set of complexes
\[(\xi'',2)(\xi'',3)\ldots(\xi'',\beta)\ldots\quad(\beta<\xi_m),\]
which is of type \(\xi_m^*\) for even \(m\) and of type \(\xi_m\) for odd \(m\), and again has \(\xi\) as its limit.\Fn{For \(m=1\) we of course take the set of complexes \((2)(3)\ldots(\beta)\ldots\).} So if \(\xi_m\) is a limit number and cofinal with \(\omega_\tau\), then \(\xi\) has character \(c_{\sigma\tau}\) for even \(m\), and character \(c_{\tau\sigma}\) for odd \(m\).

Thus the characters of the elements of \(A\) are
\[c_{0\sigma}c_{\sigma0}c_{1\sigma}c_{\sigma1}\cdots c_{\tau\sigma}c_{\sigma\tau}\cdots c_{\sigma\sigma}\quad(\tau<\sigma),\]
\NFolio{189}the same as those that occur, according to \Go{en-f-181}{p. 181}, as characters of gaps in the normal type \(\eta_\sigma\).

The gaps in \(A\) are all of character \(c_{00}\), as we can see by applying the general decomposition formulas of \Go{en-K6-5}{§ 5}; we leave this to the reader.

We can also read off the character of a pair of numbers \(\alpha|\alpha_1\) from its reduced representation. By (1), \(\alpha\) is cofinal with \(\alpha_2\), \(\alpha_2\) with \(\alpha_4\), and so on, and likewise \(\alpha_1\) with \(\alpha_3\), \(\alpha_3\) with \(\alpha_5\), and so on. For even \(m\), then, \(\alpha\) is cofinal with \(\alpha_m\) and \(\alpha_1\) with \(\alpha_{m-1}\); for odd \(m\), \(\alpha\) is cofinal with \(\alpha_{m-1}\) and \(\alpha_1\) with \(\alpha_m\). In the reduced representation \(\alpha_m=1\), \(\alpha_{m-1}=\xi_m\), so one of the two numbers \(\alpha\), \(\alpha_1\) is cofinal with 1 and the other with \(\xi_m\). Hence: if in the reduced representation neither numerator nor denominator is a limit number, the pair has character \(c_{\sigma\sigma}\); if the numerator is a limit number (cofinal with \(\omega_\tau<\omega_\sigma\)), the pair has character \(c_{\tau\sigma}\); if the denominator is a limit number, the pair has character \(c_{\sigma\tau}\). For example, for \(\sigma=1\) the pairs \(3|2\), \(\omega|1\), \(\omega+1|\omega\) have characters \(c_{11}\), \(c_{01}\), \(c_{10}\).

The set \(A\) is not homogeneous, since its elements have different characters; even so, it has some properties akin to homogeneity, for example that the type of a middle segment depends only on the characters of the elements that enclose it; we will not go into this.

It is evident how to adjoin on the left of the pairs \(\alpha|\beta\) with \(\alpha>\beta\) the pairs \(\alpha|\alpha=1|1\) and the pairs \(\alpha|\beta\) with \(\alpha<\beta\), to complete the set \(A\) into an analogue of the set of all positive rational numbers.

\UnitStart{K6-10}{2}{§ 10. Initial and Final Ordering}{0}
\SecTitle{§ 10. Initial and Final Ordering.}
For all its natural simplicity, the lexicographic ordering to which we have kept exclusively so far is not without a certain arbitrariness, and it can be replaced by other principles of ordering. To order complexes \(a=(\ldots,a_i,\ldots)\) with argument \(J\), we could, for instance, agree on the following: if \(J\) has a nonvanishing \emph{initial piece} \(H\) for whose elements \(h\) we have
\[\text{always }a_h\leqq b_h,\quad\text{ but not always }a_h=b_h,\]
then \(a<b\) is to hold, and \(a>b\) is to mean the same as \(b<a\). We see at once that this \emph{initial ordering} obeys the transitive law and contains lexicographic ordering as a special case; but in general it too can order an arbitrary set of complexes only partially.

A modification of this, which we also call initial ordering, but which can no longer be regarded as a generalization \NFolio{190}of lexicographic ordering, consists in strengthening the sign \(\leqq\) in the above requirement to \(<\). Thus if there is a nonempty initial piece \(H\) of the argument on which
\[a_h<b_h\]
holds throughout, then \(a<b\) is to hold.

We are still free to subdivide the case in which neither \(a<b\) nor \(a>b\) holds in a different way from the one we have used up to now (into \(a=b\) and \(a\parallel b\), \Go{en-K6-1}{§ 1}). For applications it is convenient to single out the case in which, on a nonvanishing initial piece \(H\) of \(J\),
\[a_h=b_h\]
holds throughout. In this case, rather than introduce a new sign, we simply define \(a=b\), thus giving the equality sign between complexes a new, broader meaning (in this section only). What warrants this is that certain formal laws hold, laws that we insist the equality sign obey under all circumstances and that we shall set down in a moment. First, though, for the fourth case, where none of \(a<b\), \(a=b\), \(a>b\) holds, we agree to use the earlier sign \(a\parallel b\), now in a narrower sense, and say that \(a\) is incomparable with \(b\), and in the first three cases that \(a\) is comparable with \(b\). Thus we define
\[\left\{\begin{aligned}&a<b,\quad\text{ if in }H\quad a_h<b_h,\\&a=b,\quad\text{ if in }H\quad a_h=b_h,\\&a>b,\quad\text{ if in }H\quad a_h>b_h,\\&a\parallel b\quad\text{ in every other case.}\end{aligned}\right.\tag{1}\]
Here \(H\) means a nonvanishing initial piece of \(J\).

The formal laws of these four signs (let \(\varrho\) stand for any one of them) are:
\[a=a.\tag{2}\]
\[\begin{array}{rl}\text{From }&a<b,\quad a=b,\quad a>b,\quad a\parallel b\\\text{follows }&b>a,\quad b=a,\quad b<a,\quad b\parallel a.\end{array}\tag{3}\]
\[\left\{\begin{array}{clcl}\text{From }&a=b,\quad b\varrho c&\text{ follows }&a\varrho c,\\\Dito&a\varrho b,\quad b=c&\Dito&a\varrho c,\\\Dito&a<b,\quad b<c&\Dito&a<c,\\\Dito&a>b,\quad b>c&\Dito&a>c.\end{array}\right.\tag{4}\]
These laws, whose easy proof we leave to the reader, also show that the equality sign is admissible.

\NFolio{191}Rather than start from lexicographic ordering (by first differences), we might equally well have started from antilexicographic ordering by last differences, generalizing or modifying it to give corresponding \emph{final orderings}; obviously this changes nothing in what we have done so far except that by \(H\) we now mean a nonvanishing \emph{final piece} of the argument \(J\). For applications we prefer the scheme of final ordering as specified by the definitions (1) (\(H\supset 0\) a final piece of \(J\)).

This again makes a product \(\gP_i^J A_i\) into a set that in general is only partially ordered. An ordered subset is defined by the requirement that for any two different (that is, not identical, and hence not equal in the earlier, narrower sense) complexes \(a,b\) in it one of the relations \(a\lessgtr b\) should hold; thus it may contain at most one element of each class of equal complexes, and it may contain no incomparable elements. The concept of a \emph{largest ordered subset} is to be defined as in \Go{en-K6-1}{§ 1}, and we would then have a series of problems before us, just as with lexicographic ordering: namely, to investigate the type of particularly interesting ordered subsets and, possibly, of largest ordered subsets.

We content ourselves with a single, very special example, because it provides a model for a number of problems in analysis that have often been treated, but without definitive success.

Let the argument \(J\) be the set of natural numbers, and let our complexes\Fn{Let \(a\equiv b\) mean that \(a\) and \(b\) are equal in the narrower sense, so that \(a_n=b_n\) throughout.}
\[a\equiv(a_1,a_2,\ldots,a_n,\ldots)\]
have real numbers \(a_n\) as elements, so that they are simply sequences of real numbers. With final ordering, then, we define
\[a<b,\quad a=b,\quad a>b\]
when \emph{eventually} (that is, from some index on)
\[a_n<b_n,\quad a_n=b_n,\quad a_n>b_n\]
holds, and \(a\parallel b\) in every other case. The set of all sequences of real numbers, as we know, has the cardinality of the continuum \(\aleph^{\aleph_0}=\aleph\).

This gives us a very simple theorem:

I. \emph{For every at most countable set of sequences of numbers there is a greater sequence of numbers and a smaller one. For two at most countable sets of sequences of numbers,} \NFolio{192}\emph{if every sequence of numbers in one precedes every sequence of numbers in the other, there is a sequence of numbers lying between the two sets.}

Let \(F=(a,\penalty300 b,\penalty300 c,\penalty300 \ldots)\) be a sequence of complexes, or sequences of numbers.\Fn{If we have only a finite set, think of one of the sequences of numbers as occurring infinitely often.} If we now choose a sequence of numbers \(x\) according to the inequalities
\[\begin{aligned}x_1&>a_1,\\x_2&>a_2,b_2,\\x_3&>a_3,b_3,c_3\text{ and so on},\end{aligned}\]
then \(x>a\), \(x>b\), \(x>c,\ldots\) In the same way we can specify an \(x\) that precedes all the elements of \(F\).

Further, let \(F\) and \(G=(p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) be two such sequences, and let every element of \(F\) precede every element of \(G\), so that
\[a,b,c,\ldots<p,q,r,\ldots.\]
Accordingly we can choose an increasing sequence of natural numbers \(\lambda<\mu<\nu<\pi<\ldots\) such that
\[\begin{aligned}a_n&<p_n&&\text{ for }n\geqq\lambda,\\a_n,b_n&<p_n,q_n&&\text{ for }n\geqq\mu,\\a_n,b_n,c_n&<p_n,q_n,r_n&&\text{ for }n\geqq\nu\text{ and so on}.\end{aligned}\]

If we then choose a sequence of numbers \(x\) according to the inequalities
\[\begin{aligned}a_n&<x_n<p_n&&\text{ for }\lambda\leqq n<\mu,\\a_n,b_n&<x_n<p_n,q_n&&\text{ for }\mu\leqq n<\nu,\\a_n,b_n,c_n&<x_n<p_n,q_n,r_n&&\text{ for }\nu\leqq n<\pi\text{ and so on,},\end{aligned}\]
we have \(a<x<p\), \(b<x<q\), \(c<x<r,\ldots\) or \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots<x<p,\penalty300 q,\penalty300 r,\penalty300 \ldots\), so that \(x\) lies between the elements of \(F\) and \(G\).

For a \emph{largest ordered} set of sequences of numbers it follows at once from I that it cannot be cofinal or coinitial with any set of cardinality \(\leqq\aleph_0\), and that in it two sets of cardinality \(\leqq\aleph_0\) can never be adjacent. It is therefore (\Go{en-K6-8}{§ 8}) an \(\eta_1\)-set, which gives us an important application of the concept. Since it contains a set of the normal type \(\eta_1\) and of cardinality \(2^{\aleph_0}=\aleph\) and is itself contained in the set of all sequences of numbers, of cardinality \(\aleph\), its cardinality is exactly that of the continuum.

That, though, exhausts everything essential that we know about these sets. If the continuum is of the second cardinality \(\aleph_1\), all such sets are of the normal type \(\eta_1\). \NFolio{193}The still open continuum problem on the one hand, and the considerable indeterminacy in the construction of such largest ordered sets on the other, limit our knowledge to this minimum.

We have deliberately formulated our example so as to keep its connection with the theory of ordered sets and to make it easy to carry out a general investigation of sets of complexes with final ordering by the same procedure. On the other hand, when we have to do with real complexes (complexes whose elements are real numbers), we can of course bring into play special properties of the real numbers, for example the operations given by the four rules of arithmetic, and so leave the ground of general set theory. We do so already when we slightly change the definition of the final order of precedence and define \(a\lesseqqgtr b\) to hold if the differences \(a_n-b_n\) eventually become \(\lesseqqgtr 0\); for there can be no talk of a difference between elements of an arbitrary ordered set. We do the same if, restricting ourselves to sequences of positive numbers, we define \(a\lesseqqgtr b\) to hold if the quotient \(a_n/b_n\) eventually becomes \(\lesseqqgtr 1\). From this point of view, of course, many other orderings can be defined. We single out one that occurs especially often in the literature and indicate it by ordering signs in parentheses: restricting ourselves to sequences of positive numbers, we say that
\[a(<)b,\quad a(=)b,\quad a(>)b\]
if
\[\lim\frac{a_n}{b_n}=0,\quad\lim\frac{a_n}{b_n}\neq 0,\quad\lim\frac{b_n}{a_n}=0,\]
while we define \(a(\parallel)b\) to hold if neither \(\lim\frac{a_n}{b_n}\) nor \(\lim\frac{b_n}{a_n}\) exists. Whether we study this “infinitary” ordering directly or reduce it to our final ordering\Fn{For example, \(a(<)b\) means that for every natural number \(m\) the sequence of numbers \(ma\equiv(ma_1,ma_2,\ldots)\) is less than the sequence of numbers \(b\) in the final ordering.}, we readily see that nothing essential changes, and in particular that Theorem I, with its consequences, still holds. The reader can now see that all problems that concern grading the eventual behavior of sequences of numbers, whether their tending to zero or to infinity, their convergence or divergence, and the like, fit the pattern of our example above in the main, and that the peculiar difficulties of these problems are due to possible incomparability and to how little we know of the structure of the largest ordered sets. Exactly the same applies if we replace the sequences of numbers with functions \NFolio{194}of a real variable, and investigations into the growth of functions, convergence and divergence of improper definite integrals, and so on, are also of the same type as our discussion above of final ordering of sequences of numbers.

\UnitStart{K6-11}{2}{§ 11. Complexes of Real Numbers}{0}
\SecTitle{§ 11. Complexes of Real Numbers.}
If we consider complexes \(a=(\ldots,a_i,\ldots)\) with argument \(J\) and suppose that the elements \(a_i\) are \emph{real numbers}, then, as we pointed out in \Go{en-K6-10}{§ 10}, the operations on real numbers can be transferred to these complexes of numbers as well, at least in part. For example, it is natural to define the sum or difference of two complexes as the complex of sums or differences:
\[\left\{\begin{aligned}a+b&=(\ldots,a_i+b_i,\ldots,a_k+b_k,\ldots)\\a-b&=(\ldots,a_i-b_i,\ldots,a_k-b_k,\ldots).\end{aligned}\right.\tag{1}\]
We could do the same for the product, that is,
\[ab=(\ldots,a_ib_i,\ldots,a_kb_k,\ldots),\]
but for the quotient
\[\frac{a}{b}=\left(\ldots,\frac{a_i}{b_i},\ldots,\frac{a_k}{b_k},\ldots\right)\]
only if no element \(b_i\) is zero. So division is defined only very imperfectly in this way, for ideally we would have to exclude only a single complex as a divisor, the zero complex \((\ldots,\penalty300 0,\penalty300 \ldots,\penalty300 0,\penalty300 \ldots)\), made up entirely of zeros, whereas here we have to exclude every complex that contains even one zero. For this reason and others, multiplication and division as just defined play no prominent role, and more suitable definitions have been sought. We remind the reader here only of the multiplication and division of pairs of numbers \(a=(a_1,a_2)\):
\[\begin{aligned}ab&=(a_1b_1-a_2b_2,\quad a_1b_2+a_2b_1),\\\frac{a}{b}&=\left(\frac{a_1b_1+a_2b_2}{b_1^2+b_2^2},\quad\frac{a_2b_1-a_1b_2}{b_1^2+b_2^2}\right)\text{ for }b\neq(0,0),\end{aligned}\]
which in fact exclude only division by the zero pair \((0,0)\) and are evidently nothing other than multiplication and division of ordinary complex numbers \(a_1+ia_2\): following R. Hamilton, all textbooks and lectures now define complex numbers in this way, as pairs of real numbers. We recall further that there is also a system of complexes of four real numbers, Hamilton's quaternions \(a=(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\), among which we can again define multiplication, though noncommutative, with \NFolio{195}corresponding divisions, excluding only division by \((0,\penalty300 0,\penalty300 0,\penalty300 0)\). By a theorem of G. Frobenius, the real numbers, the ordinary complex numbers, and the quaternions are the only systems of complexes of numbers with a finite argument that exclude only division by the zero complex.\Fn{Of course we must add certain conditions to which the operations are subject.} If we set this requirement aside again, even with a finite argument there are very many different ways of defining multiplication and division (two divisions when multiplication is noncommutative). The theory of systems of complex numbers, which treats these questions, is of course far from our subject here, so from our standpoint we will have to forgo bringing multiplication and division of complexes of numbers as well into the range of our general discussion.

Instead we emphasize a different feature, that of \emph{order}, which in turn is of less importance in the theory just mentioned. We return here to \emph{lexicographic} ordering. If we then consider an ordered set of complexes of numbers with addition and subtraction as defined by (1), denote the zero complex \((\ldots,\penalty300 0,\penalty300 \ldots,\penalty300 0,\penalty300 \ldots)\) simply by 0, and call a complex \(a>0\) positive and a complex \(a<0\) negative, we meet, even in the case of pairs of numbers, with a phenomenon that does not occur among the real numbers: a positive element \(a\) may be not only greater than a positive element \(b\), but also greater than every multiple of \(b\), that is, greater than \(b+b\), \(b+b+b,\ldots\). This happens, for example, with \(a=(1,0)\) and
\[b=(0,1),\quad b+b=(0,2),\quad b+b+b=(0,3),\ldots.\]
Such a system is called \emph{non-Archimedean}; the fact that a positive element can be made to exceed any other positive element by taking a sufficiently large multiple of it is usually called the \emph{axiom of Archimedes}. We can also characterize the behavior of \(a\) and \(b\) above by calling \(a\) infinitely large compared with \(b\), and \(b\) infinitely small compared with \(a\).

It is immediately clear that, for an arbitrary argument \(J\), of the positive complexes \(a,b\), \(a\) is always infinitely large compared with \(b\) as soon as the critical index (the first place of difference) between \(a\) and the zero complex precedes the critical index between \(b\) and the zero complex. For if \(i,k\) are these critical \NFolio{196}indices and \(i<k\), then \(a_h=0\) for \(h<i\) and \(a_i>0\), while the complexes \(b\), \(b+b\), \(b+b+b,\ldots\) have zeros at all places \(\leqq i\), so that they are lexicographically \(<a\).

To go into this question a little further, we first set our complexes aside and define a \emph{system of magnitudes} as an \emph{ordered} set on whose elements (magnitudes) an \emph{addition} is defined satisfying the following conditions:

Any two elements \(\alpha\), \(\beta\) of the system uniquely determine a third element \(\alpha+\beta\) of the system. This addition is commutative and associative:
\[\beta+\alpha=\alpha+\beta,\quad(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma).\]
It can be reversed uniquely, that is, two elements \(\alpha\), \(\beta\) of the system uniquely determine a third element \(\beta-\alpha\) of the system for which
\[\alpha+(\beta-\alpha)=\beta.\]
Finally, \(\alpha<\beta\) must always imply \(\gamma+\alpha<\gamma+\beta\). We call such an addition a \emph{normal} addition, for short.

We always have \(\alpha-\alpha=\beta-\beta\); this element of the system is denoted by 0, so that for every element \(\alpha\), \(\alpha+0=\alpha\).

The element \((\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)\) is also denoted by \(\alpha+\beta+\gamma\), and likewise for any finite number of summands. We write
\[1\alpha=\alpha,\quad 2\alpha=\alpha+\alpha,\quad 3\alpha=\alpha+\alpha+\alpha,\ldots;\]
we also set\Fn{Here the 0 on the left is the number 0, the one on the right the element 0 of the system of magnitudes; this ambiguity does no harm.} \(0\alpha=0\), \(-\alpha=0-\alpha\), and, for every natural number \(n\),
\[(-n)\alpha=-(n\alpha)=0-(n\alpha),\]
which defines \(m\alpha\) for every integer \(m\). Every integer linear combination \(m_1\alpha_1+m_2\alpha_2+\ldots+m_n\alpha_n\) of elements of the system is again an element of the system.

From \(\alpha<\beta\) it follows that
\[2\alpha=\alpha+\alpha<\alpha+\beta<\beta+\beta=2\beta,\]
and likewise \(n\alpha<n\beta\) for every natural number \(n\). Conversely, then, \(n\alpha=n\beta\) implies \(\alpha=\beta\); so for an element \(\gamma\) of the system there is at most one element \(\alpha\) such that \(n\alpha=\gamma\). If there is such an element in the system, we denote it by \(\alpha=\frac{1}{n}\gamma\). If there is not, we can always extend the system of magnitudes to one in which every fraction of every element \NFolio{197}occurs. For let us form the pairs \((\alpha,p)\) from the elements of the system and the natural numbers and define
\[(\alpha,p)\lesseqqgtr(\beta,q)\quad\text{ for }\quad q\alpha\lesseqqgtr p\beta,\]
and further
\[(\alpha,p)+(\beta,q)=(q\alpha+p\beta,pq).\]
Then, as we can easily see, these pairs again form a system of magnitudes in which for each element \((\alpha,p)\) there is also an \(n\)th part \((\alpha,pn)\); the elements \(\alpha\) of the old system correspond one-to-one, with addition and order preserved, to the pairs \((\alpha,1)\) of the new system. To simplify matters, let us take the original system itself to be one in which the elements are divisible. Then for every element \(\alpha\), \(\frac{1}{n}\alpha\) is defined as well, and likewise, for every rational number \(r=\frac{m}{n}\) with positive denominator,
\[r\alpha=m\beta,\quad\beta=\frac{1}{n}\alpha.\]
Every rational linear combination \(r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n\) of elements of the system is again an element of the system.

If \(\alpha,\beta\) are two positive elements \((\alpha>0,\beta>0)\), there are three possibilities:

\emph{Either} for every natural number \(n\) we have \(n\alpha<\beta\). Then \(\alpha\) is called infinitely small compared with \(\beta\), for which we write \(\alpha(<)\beta\); in particular, we then also have \(\alpha<\beta\).

\emph{Or} for every natural number \(n\) we have \(\alpha>n\beta\). Then \(\alpha\) is called infinitely large compared with \(\beta\), written \(\alpha(>)\beta\). This case, where \(\alpha>\beta\), rules out the preceding one.

\emph{Or}, third, neither of the first two cases occurs; \(\alpha\) is called finite compared with \(\beta\), written \(\alpha(=)\beta\). Then there are natural numbers \(p,q\) such that \(p\alpha\geqq\beta\) and \(\alpha\leqq q\beta\), and one of these numbers can be taken to be 1.

If neither of the first two cases ever occurs, the system is Archimedean; otherwise it is non-Archimedean.

For elements \(\alpha,\beta\) that are positive or negative (but not zero), we define \(\alpha(\lesseqqgtr)\beta\) according as their \emph{absolute values} satisfy \(|\alpha|(\lesseqqgtr)|\beta|\); by the absolute value \(|\alpha|\) we mean the positive one of the two elements \(\pm\alpha\). If we like, we can define the element 0 to be infinitely small compared with every other element, or we can exclude it from the comparison.

The formal laws for these signs are the same as usual. From the transitive laws we infer that all elements finite compared with an element \(\alpha\neq 0\) are finite compared with one another as well; if we call their set a \emph{class of magnitudes} \(K(\alpha)\), \NFolio{198}then two different classes of magnitudes have no element in common; if \(\alpha\) is infinitely small compared with \(\beta\), then every element of the class \(K(\alpha)\) is infinitely small compared with every element of the class \(K(\beta)\). If in this case we say that the class \(K(\alpha)\) precedes the class \(K(\beta)\), or that \(K(\alpha)\) is the lower and \(K(\beta)\) the higher class, then the classes form an ordered set that in the case of a non-Archimedean system consists of at least two elements, whereas an Archimedean system gives only one class.\Fn{We count the element 0 in no class.} The sum of all the classes is the set of nonzero magnitudes of the system.

If we examine our sets of complexes with argument \(J\) in light of these stipulations, we see at once that we get, in more than one way, non-Archimedean systems of magnitudes whose set of classes is similar to the \emph{exponent} \(E=J^*\). The order, as we said, is to be lexicographic, and addition and subtraction are to be defined by (1). The system of magnitudes we want to form from complexes must in any case, if \(a\) is one of its elements, contain the complex \(a-a\), that is, the zero complex \(0=(\ldots,0,\ldots)\); to construct an \emph{ordered} set, we then proceed according to the principles in \Go{en-K6-3}{§ 3} and first form the set \(A\) of all complexes \(a\) congruent to 0, those, that is, for which the set of indices where \(a_i\neq 0\) is a well-ordered subset of \(J\). This is nothing other than the maximal power
\[A=(M,0)^{J^*}\]
with the set \(M\) of real numbers as base and the number 0 as principal element. Since \(a\equiv 0\), \(b\equiv 0\) also imply \(a\pm b\equiv 0\), the system \(A\) has an addition that meets our requirements, a normal addition, then, since obviously with \(a<b\) we also have \(c+a<c+b\). If \(f(a)\) is the critical index between \(a\) and the zero complex and, say, \(a>b>0\), then \(f(a)\leqq f(b)\); we have already pointed out that for \(f(a)<f(b)\), \(b\) is certainly infinitely small compared with \(a\), and obviously the converse holds too. In general, for two nonzero complexes we have \(a(\lesseqqgtr)b\) according as \(f(a)\gtreqqless f(b)\); each index \(i\) thus corresponds to a class of magnitudes \(K_i\), namely the set of all complexes \(a\) for which \(f(a)=i\), and these classes are in the reverse order of precedence to the indices in \(J\), or the same order of precedence as the indices in \(J^*=E\). The set of classes is therefore similar to \(E\), and we see that we can form non-Archimedean systems of magnitudes with a set of classes of any prescribed type.

But the maximal power is not the only system of this \NFolio{199}kind. Partial powers of degree \(\xi\) do the same, that is, the set
\[A_\xi=(M,0)_\xi^{J^*}\]
of all complexes \(a\) congruent to the zero complex for the regular initial number \(\omega_\xi\) is again a system of magnitudes with a set of classes \(\simeq E\). This is because \(a\equiv 0(\omega_\xi)\), \(b\equiv 0(\omega_\xi)\) again imply \(a\pm b\equiv 0(\omega_\xi)\).

We can vary the base as well; instead of the set of real numbers, it is enough to choose the set of rational numbers or of numbers \(r_1+r_2\sqrt{2}\) (\(r_1,r_2\) arbitrary rational numbers), and the like. The most general system of real numbers admissible for \(M\) must obviously be such that addition and subtraction can be carried out in it, and division by natural numbers too if we require the complexes to be divisible. If \(X\) is an arbitrary set of real numbers and by \(\mu X\) we mean the collection of numbers that can be written as integer linear combinations
\[m_1x_1+m_2x_2+\ldots+m_nx_n\]
of finitely many numbers \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) of the set \(X\), and by \(\varrho X\) the collection of numbers that can likewise be written as rational linear combinations
\[r_1x_1+r_2x_2+\ldots+r_nx_n,\]
then accordingly we must have \(M=\mu M\) or \(M=\varrho M\). For this it is necessary that \(M\) be a system of the form \(\mu X\) or \(\varrho X\), respectively; but this is also sufficient, since \(\mu\mu X=\mu X\) and \(\varrho\varrho X=\varrho X\). Thus for \(M\) we may take any system \(\mu X\) or \(\varrho X\), with an arbitrary\Fn{Of course \(X\) is to be neither the empty set nor a set consisting of the single number \(0\).} set \(X\); and finally we may also let the elements \(a_i\) of the complexes run through different sets \(A_i\) of this kind, thus passing from powers to products. In general, then, the maximal power \(A=(M,0)^E\) (with the set of real numbers as base and the number \(0\) as principal element) and suitable subsets of it give systems of magnitudes with a set of classes \(\simeq E\).

It is interesting, and casts a new light on our concept of products and powers, that conversely, as H. Hahn has proved, the systems of magnitudes last mentioned are also the most general of their kind, or more precisely: \emph{we can map every system of magnitudes with a set of classes \(\simeq E\) one-to-one onto a subset of the maximal power \((M,0)^E\), preserving order of precedence and addition.} Thus if \NFolio{200}we are given an arbitrary system of magnitudes whose set of classes is similar to \(E\), we can assign to its magnitudes \(\alpha,\beta,\ldots\) complexes \(a,b,\ldots\) with argument \(J=E^*\), all congruent to the zero complex, that is, having nonvanishing elements only at places in a well-ordered subset of \(J\), in such a way that with \(\alpha\lessgtr\beta\) we also have \(a\lessgtr b\), and that to the magnitude \(\alpha+\beta\) we assign the complex \(a+b\).

To prove this, we again take the system of magnitudes \(\Gamma\) to allow unrestricted division of its elements (if the theorem holds for such a system, of course it also holds for every subsystem of \(\Gamma\)). If \(\Delta\) is an arbitrary subset of \(\Gamma\), we denote by \(\varrho\Delta\) the set of magnitudes that can be written as rational linear combinations
\[r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n\]
of finitely many magnitudes \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n\) from \(\Delta\), following a notation we used a little earlier. Likewise, if \(D\) is an arbitrary set of complexes, let \(\varrho D\) denote the set of complexes
\[r_1a_1+r_2a_2+\ldots+r_na_n\]
made up of finitely many complexes \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) from \(D\) with rational coefficients.\Fn{Of course, for \(a=(\ldots,\penalty300 a_i,\penalty300 \ldots,\penalty300 a_k,\penalty300 \ldots)\), by \(ta\) we mean the complex \((\ldots,\penalty300 ta_i,\penalty300 \ldots,\penalty300 ta_k,\penalty300 \ldots)\), where \(t\) can be any real number.}

We call the magnitudes \(\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n\) \emph{dependent} if there is a relation
\[r_1\alpha_1+r_2\alpha_2+\ldots+r_n\alpha_n=0\]
between them whose rational coefficients (which here we can also take to be integers) do not all vanish; otherwise we call them \emph{independent}. A set of magnitudes \(\Delta\subseteqq\Gamma\) is called independent if \(n\) distinct magnitudes in it are always independent (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)). It is evident that there are \emph{largest independent} subsets of \(\Gamma\); the proof proceeds exactly as for the existence of largest ordered subsets of a partially ordered set (\Go{en-K6-1}{§ 1}): apply Zermelo's well-ordering procedure so that, as the distinguished element of \(\Gamma'\), \emph{if possible} an element of \(\Gamma-\varrho\Gamma''\) (\(\Gamma''=\Gamma-\Gamma'\)) is chosen. This defines a well-ordering
\[\Gamma=\{\alpha_0,\alpha_1,\ldots\}.\]
Since \(\Gamma\) itself is not an independent system, there is a first element \(\alpha_\lambda\) that can be written as a rational linear combination \NFolio{201}of preceding elements (that is, elements with smaller indices). The set of these preceding elements
\[\Delta=\{\alpha_0,\alpha_1,\ldots,\alpha_\xi,\ldots\}\quad(\xi<\lambda)\tag{2}\]
is then independent; moreover, it is a largest independent subset, for \(\alpha_\lambda\) is the distinguished element of \(\Gamma-\Delta\), and so was to be chosen as an element of \(\Gamma-\varrho\Delta\) if possible, that is, if this set is nonempty. But since \(\alpha_\lambda\) does not belong to this set (it belongs to the set \(\varrho\Delta\) instead), the set must be \(0\); so \(\Gamma=\varrho\Delta\), and every magnitude of the system can thus be expressed linearly with rational coefficients in terms of magnitudes from \(\Delta\). We call such a largest independent subset \(\Delta\) a \emph{basis} of \(\Gamma\). It is clear that, apart from adding or dropping terms with vanishing coefficients, there is only one way to represent an arbitrary magnitude \(\alpha\) in terms of the magnitudes of the basis; that is, if we write
\[\alpha=\sum r_\xi\alpha_\xi,\tag{3}\]
where only a finite number of coefficients \(r_\xi\) are different from \(0\), the \(r_\xi\) are uniquely determined by \(\alpha\), since otherwise subtraction would give a dependence among the magnitudes of the basis.

Introducing a basis \(\Delta\) considerably simplifies our problem of mapping the set of magnitudes \(\Gamma\) onto a set of complexes \(C\), preserving addition and order. We need only assign complexes to the magnitudes of the basis so that their set
\[D=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\lambda)\tag{4}\]
is independent, and then let the complex
\[a=\sum_\xi r_\xi a_\xi\tag{5}\]
correspond to the magnitude (3). For \(\alpha\neq\beta\) we then also have \(a\neq b\), and the complex \(a+b\) corresponds to the magnitude \(\alpha+\beta\). If, further, we choose each complex \(a_\xi\equiv 0\), then \(a\equiv 0\) too. This would thus map \(\Gamma\) one-to-one, preserving addition, onto a subset \(C\) of the maximal power \(A=(M,0)^E\), provided \(J=E^*\) is the argument of the complexes. As for preserving order, the similarity of the mapping, we note first that it is enough for a positive complex to correspond to every positive magnitude and a negative complex to every negative magnitude, for then from \(\alpha-\beta\lessgtr 0\) it also follows that \(a-b\lessgtr 0\), and thus from \(\alpha\lessgtr\beta\) that \(a\lessgtr b\). Further, if \NFolio{202}in the representation (3) \(\eta\) is the greatest ordinal number corresponding to a nonvanishing coefficient \(r_\eta\), then (\(\xi<\eta\))
\[\alpha=\sum_\xi r_\xi\alpha_\xi+r_\eta\alpha_\eta=r_\eta(\alpha_\eta-\beta),\]
where
\[\beta=-\sum_\xi\frac{r_\xi}{r_\eta}\alpha_\xi\]
is a rational linear combination formed from magnitudes of the set
\[\Delta_\eta=\{\alpha_0,\alpha_1,\ldots,\alpha_\xi,\ldots\}\quad(\xi<\eta),\tag{6}\]
and thus a magnitude in \(\varrho\Delta_\eta\). The sign of \(\alpha\) is the same as or opposite to that of \(\alpha_\eta-\beta\), according as \(r_\eta\) is positive or negative. Since the same holds for the corresponding complexes, it follows that to make the mapping a similarity it is enough that \(a_\eta-b\) have the same sign as \(\alpha_\eta-\beta\), where \(b\) is the complex in \(\varrho D_\eta\) corresponding to the magnitude \(\beta\), and
\[D_\eta=\{a_0,a_1,\ldots,a_\xi,\ldots\}\quad(\xi<\eta).\tag{7}\]
That is, it is enough to assign to each magnitude \(\alpha_\eta\) of the basis a complex \(a_\eta\) that stands in the same order in relation to all the complexes \(b\) in the set \(\varrho D_\eta\) as \(\alpha_\eta\) does to the magnitudes \(\beta\) in the set \(\varrho\Delta_\eta\). Thus we have to show by induction that such a choice is possible for \(\eta\) if we have already succeeded for every \(\xi<\eta\), that is, if the set \(\varrho D_\eta\) has been mapped onto \(\varrho\Delta_\eta\) by a similarity. The condition we also imposed above, that the set \(D\) be independent, is automatically secured by this procedure and so need not be considered further.

We do, however, make the mapping more specific with the following stipulation. We assumed the set of classes of the system of magnitudes to be similar to \(J^*\); thus to each index \(i\) there corresponds a class of magnitudes \(K_i\), with the classes in the reverse order to the indices in \(J\). We denote the class index of a magnitude \(\alpha\neq 0\) of the system by \(f(\alpha)\), so that \(i=f(\alpha)\) says that \(\alpha\) belongs to the class \(K_i\). We have \(f(\alpha)\lesseqqgtr f(\beta)\) according as \(\alpha(\gtreqqless)\beta\). On the other hand, for a complex \(a\neq 0\), \(f(a)\) is to mean, as before, the critical index of \(a\) in relation to the complex \(0\); thus \(f(a)=i\) says that \(a_i\) is the first nonvanishing element of \(a\). The mapping is then to satisfy the requirement \(f(\alpha)=f(a)\): to a magnitude of class \(K_i\) there is to correspond a complex with critical index \(i\). We shall show at once that this condition can be met.

We may still make a number of special assumptions about the choice of basis. For example, we can take all the magnitudes of the basis to be positive; further, if \(\beta_\eta\) denotes an arbitrary magnitude in \(\varrho\Delta_\eta\), it is easy to see that the magnitudes \(\alpha_\eta-\beta_\eta\) also form a basis. Finally, we can arrange for \(\Delta\) to contain a given independent \NFolio{203}set of magnitudes \(\Delta'\) as a subset and even as a section (by prescribing, as in \Go{en-K6-1}{§ 1}, that in the well-ordering the distinguished element of \(\Gamma'\) should, if possible, belong to \(\Delta'\)).

If we choose from each class \(K_i\) a positive element \(\varepsilon_i\), these obviously form an independent\Fn{If \(\alpha\) and \(\beta\) belong to one class, then \(\alpha+\beta\) belongs to the same class or to a lower class; if, on the other hand, \(\beta\) is infinitely small compared with \(\alpha\), then \(\alpha+\beta\) belongs to the same class as \(\alpha\). If \(\alpha(>)\beta(>)\gamma(>)\ldots\), then \(\alpha+\beta+\gamma+\ldots(=)\alpha\). Magnitudes of different classes are therefore always independent.} system of magnitudes \(\Delta'\); we begin \(\Delta\) with the section \(\Delta'\). Further, we assign to the magnitude \(\varepsilon_i\) the complex \(e_i\), \emph{which has the number one at place \(i\) and zeros everywhere else}; let \(D'\) be the set of these “unit complexes.” It is evident that the set \(\varrho\Delta'\) is mapped onto the set \(\varrho D'\) by a similarity; for the magnitude
\[r_i\varepsilon_i+r_k\varepsilon_k+\ldots+r_l\varepsilon_l,\]
where we assume \(i<k<\ldots<l\) in \(J\) and the coefficients do not vanish, belongs to the class \(K_i\) and has the sign of \(r_i\); the associated complex
\[r_ie_i+r_ke_k+\ldots+r_le_l,\]
which has the elements \(r_i,\penalty300 r_k,\penalty300 \ldots,\penalty300 r_l\) at the places \(i,\penalty300 k,\penalty300 \ldots,\penalty300 l\) and zeros everywhere else, has the same sign. This also ensures that, in the mapping by a similarity (if it is possible at all, or as far as it is possible), the requirement \(f(\alpha)=f(a)\) posed above is met. For if \(\alpha\), which we may assume to be positive, is an element of the class \(K_i\), so that \(\alpha(=)\varepsilon_i\), there are two positive rational numbers \(r,s\) such that \(r\varepsilon_i<\alpha<s\varepsilon_i\); since then \(re_i<a<se_i\) also holds, the critical index \(f(a)\) is at once \(\leqq f(re_i)=i\) and \(\geqq f(se_i)=i\), and so equal to \(i\).

After this start to the mapping, the inductive proof that it can be continued\Fn{Here, then, we take \(\eta\) to be large enough that \(\Delta'\subseteqq\Delta_\eta\).} proceeds as follows. Suppose that \(\varrho\Delta_\eta\) has already been mapped onto \(\varrho D_\eta\) by a similarity, so that to every magnitude \(\beta\) of the first set there corresponds a complex \(b\equiv 0\) in the second and \(f(\beta)=f(b)\). We show that we can then assign to the basis magnitude \(\alpha_\eta\) a complex \(a_\eta\equiv 0\) that stands in the same order in relation to the complexes \(b\) as \(\alpha_\eta\) does to the magnitudes \(\beta\). For short, write \(\alpha\) for \(\alpha_\eta\) and \(a\) for \(a_\eta\). We must distinguish two cases:

I. \emph{Among the classes of all magnitudes \(\alpha-\beta\)} (as \(\beta\) runs through its set \(\varrho\Delta_\eta\)) \emph{there is a lowest one \(K_i\).}

Thus we always have \(\alpha-\beta(\geqq)\varepsilon_i\) and, for a particular \(\beta_0\), \NFolio{204}\(\alpha-\beta_0(=)\varepsilon_i\). Following the remark above, we can replace \(\alpha\) by \(\alpha-\beta_0\) to make \(\alpha\) itself a member of the lowest class \(K_i\), so that
\[\alpha-\beta(\geqq)\varepsilon_i(=)\alpha;\]
in addition we assume \(\alpha\) positive. Let \(r\) be an arbitrary positive rational number.

Since, by the way we started our mapping, \(r\varepsilon_i\) is one of the magnitudes \(\beta\), so that we never have \(\alpha=r\varepsilon_i\), we have \(\alpha\lessgtr r\varepsilon_i\). We cannot always have \(\alpha<r\varepsilon_i\), that is, \(\alpha(<)\varepsilon_i\), or always have \(\alpha>r\varepsilon_i\); thus we get a division of the numbers \(r\) into two classes such that
\[u\varepsilon_i<\alpha<v\varepsilon_i\]
and \(u<v\). There can be no greatest \(u\), for with this \(u\) and every \(r\) we would have
\[\begin{gathered}u\varepsilon_i<\alpha<(u+r)\varepsilon_i,\\0<\alpha-u\varepsilon_i<r\varepsilon_i,\end{gathered}\]
so that \(\alpha-u\varepsilon_i(<)\varepsilon_i\), whereas we are supposed always to have \(\alpha-\beta(\geqq)\varepsilon_i\). Likewise there is no least number \(v\). This division therefore determines an irrational number \(q\) such that \(u<q<v\), and we now assign to the magnitude \(\alpha\) the complex
\[a=qe_i,\]
which has the number \(q\) at place \(i\) and zeros everywhere else, hence is congruent to the zero complex.

It is easy to see that \(a\) stands in the right order in relation to the complexes \(b\). For example, let \(\beta\) be a magnitude \(<\alpha\). For the numbers \(u\) just mentioned we cannot always have \(u\varepsilon_i<\beta\), since from
\[u\varepsilon_i<\beta<\alpha<v\varepsilon_i\]
it would follow that
\[0<\alpha-\beta<(v-u)\varepsilon_i,\]
hence that \(\alpha-\beta(<)\varepsilon_i\). So there is certainly a number \(u\) for which \(u\varepsilon_i\geqq\beta\). Since the magnitudes \(\beta\) are, by assumption, mapped by a similarity to the corresponding complexes \(b\), we have \(ue_i\geqq b\); moreover, \(qe_i>ue_i\), so \(qe_i>b\), or \(a>b\). Likewise \(\alpha<\beta\) implies \(a<b\).

II. \emph{Among the classes of the magnitudes \(\alpha-\beta\) there is no lowest.}

In other words, among the class indices \(f(\alpha-\beta)\) there is no last one. Let us denote this set of class indices by \(K\), say, and by
\[H=\gS_k^K J^k\]
the sum of the corresponding initial segments of \(J\), or the set of indices \(h\) for which a later class index \(k=f(\alpha-\beta)>h\) \NFolio{205}exists. \(H\) is cofinal with \(K\), has no last element, and is an initial piece \(\subseteqq J\). We have to reason here much as we did in \Go{en-K6-5}{§ 5} for the initial piece \(H\) denoted by the same letter.

Indeed, let \(h\) be an element of \(H\), let \(\beta\) be a magnitude for which \(f(\alpha-\beta)>h\), and let \(b\) be its corresponding complex. We claim that at place \(h\) the complex \(b\) has a fixed element \(a_h\) depending only on that place, not on \(b\), or that for two different such magnitudes \(\beta\) and \(\beta'\) the corresponding complexes \(b\) and \(b'\) agree at place \(h\). In fact, let \(f(\alpha-\beta)\) and \(f(\alpha-\beta')\) both be \(>h\). Since the sum or difference of two magnitudes can never be of a higher class than both magnitudes, at least one of the two inequalities
\[f(\beta'-\beta)\geqq f(\alpha-\beta)\text{ or }\geqq f(\alpha-\beta')\]
holds for the magnitude \(\alpha-\beta-(\alpha-\beta')=\beta'-\beta\), so we certainly have \(f(\beta'-\beta)>h\). For the corresponding complexes, since \(\beta'-\beta\) belongs to the set \(\varrho\Delta_\eta\) and so has already been given its proper image \(b'-b\), we have \(f(b'-b)=f(\beta'-\beta)>h\), and thus indeed \(b_h'=b_h\). We denote this real number, which depends only on \(h\), by \(a_h\).

These numbers \(a_h\) form an initial complex \(a_H=(\ldots,a_h,\ldots)\), which is obviously congruent to the corresponding beginning of the zero complex. For if \(G=\{\ldots,h\}\) is an initial interval of \(H\), there is a magnitude \(\beta\) with \(f(\alpha-\beta)>h\), and so for the corresponding complex \(b\) we have
\[b_i=a_i\text{ for }i\leqq h,\]
and hence \(a_G=b_G\). Now since we assumed \(b\equiv 0\), the set of places in \(G\) where \(a_i\neq 0\) is well-ordered; hence the set of places in \(H\) where \(a_i\neq 0\) is also well-ordered, since each of its sections is well-ordered. If we complete \(a_H\) to a full complex \(a\) by adding zeros at all the places in \(J-H\), this complex is congruent to \(0\); we assign it to the magnitude \(\alpha\) as its image.

We see that \(a\) stands in the right order in relation to the complexes \(b\) as follows. Since there is no last among the class indices \(f(\alpha-\beta)\), they belong to the initial piece \(H\). Let \(\beta\) be an arbitrary magnitude (from \(\varrho\Delta_\eta\)) and let \(f(\alpha-\beta)=h\); there is then certainly also a magnitude \(\beta'\) with \(f(\alpha-\beta')>h\). It follows that \(\alpha-\beta'\) is infinitely small compared with \(\alpha-\beta\), and consequently the difference
\[(\alpha-\beta)-(\alpha-\beta')=\beta'-\beta\]
belongs to the same class as \(\alpha-\beta\) and has the same sign as this magnitude; we have \(f(\beta'-\beta)=h\) and \(\beta'\gtrless\beta\) according as \(\alpha\gtrless\beta\). Let \(b,b'\) be the complexes corresponding to \(\beta,\beta'\). Since \(f(\alpha-\beta')>h\), by the way we defined the numbers \(a_i\) we have
\[a_i=b_i'\text{ for }i\leqq h.\]
\NFolio{206}Since \(f(b'-b)=f(\beta'-\beta)=h\), we have
\[b_i'=b_i\text{ for }i<h,\quad b_h'\neq b_h,\]
so
\[a_i=b_i\text{ for }i<h,\quad a_h\neq b_h;\]
and the sign of \(a_h-b_h=b_h'-b_h\) is the same as that of \(\beta'-\beta\) (since the mapping of the \(\beta\) onto the \(b\) was assumed to be a similarity) and hence the same as that of \(\alpha-\beta\). Thus lexicographically \(a\gtrless b\), according as \(\alpha\gtrless\beta\).

This completes the proof of Hahn's theorem.

In closing, we return once more to \emph{multiplication} in systems of magnitudes, which we had decided not to treat in general; we want only to point out a special definition of the product modeled on the multiplication of \emph{power series}, which obeys all the usual laws of multiplication and also admits a unique inverse operation, apart from division by zero. We take as our system of magnitudes the maximal power \((M,0)^E\), that is, the set of all complexes formed from real numbers\Fn{We could again restrict ourselves to the set of rational numbers or some other suitable sets of numbers.} that are congruent to \(0\) and have argument \(J=E^*\), and now assume that \emph{the argument itself is a system of magnitudes with normal addition}. We then define the product \(c=ab\) of two complexes to be the complex that has at place \(l\) the number
\[c_l=\sum a_ib_k\quad(i+k=l),\tag{8}\]
where the sum is to run over all pairs of indices whose sum is \(l\).

To justify this definition we must first show that each of these sums in fact has only finitely many nonvanishing terms. To begin with, \(i\) need run only through the well-ordered set of indices where \(a_i\neq 0\), and likewise \(k\) only through the well-ordered set of indices where \(b_k\neq 0\). But because of the properties of normal addition, from
\[i+k=i'+k',\quad i<i'\]
we have the reverse inequality \(k>k'\); the set of indices \(k\) that give nonvanishing terms in the sum is thus similar in reverse order to the set of corresponding indices \(i\), so it is at once well-ordered and inversely well-ordered, that is, finite. This defines the real number \(c_l\) for each \(l\).

Next we must show that for \(a\) and \(b\) as given we have \(c\equiv 0\) as well, or that the set of places \(l\) where \(c_l\neq 0\) is well-ordered. To each such \(l\) \NFolio{207}there corresponds at least one pair of indices \(i\) and \(k\) for which \(i+k=l\) and \(a_i,b_k\) are different from \(0\). Now if there were a descending sequence of such \(l\), that is, a sequence
\[i_1+k_1>i_2+k_2>i_3+k_3>\ldots,\]
with the \(i_n\) and \(k_n\) each belonging to a well-ordered subset of \(J\), then the indices \(i_n\) would have a minimum \(i_p\), the indices \(i_{p+n}\) a minimum \(i_q\), the indices \(i_{q+n}\) a minimum \(i_r\), and so on. Thus there would be a sequence of increasing natural numbers such that
\[i_p+k_p>i_q+k_q>i_r+k_r>\ldots,i_p\leqq i_q\leqq i_r\leqq\ldots.\]
But from this it would follow that \(k_p>k_q>k_r>\ldots\), contrary to the fact that the \(k_n\) too belong to a well-ordered set.

We leave it to the reader to show that this multiplication is commutative, associative, and distributive over addition.

A product that contains the zero complex as a factor is itself the zero complex. Conversely, if \(a\) and \(b\) differ from \(0\), then \(c=ab\) also differs from \(0\). For if we introduce the critical indices (with respect to the zero complex) \(f(a)=i_0\) and \(f(b)=k_0\) and put \(l_0=i_0+k_0\), then for \(i+k=l<l_0\) at least one of the inequalities \(i<i_0,k<k_0\) holds, so either \(a_i\) or \(b_k\) is zero and hence \(c_l=0\) as well. For \(l=l_0\), on the other hand, \(c_{l_0}=a_{i_0}b_{k_0}\neq 0\); thus \(c\neq 0\), with \(f(c)=l_0\), or \(f(ab)=f(a)+f(b)\). Here too, then, as with multiplication of ordinary numbers, a product vanishes if and only if a factor vanishes. So, taking the distributive law into account, the equation \(ab=ab'\) for \(a\neq 0\) implies the equation \(b=b'\), and the equation \(ab=c\) for given \(a\neq 0\) and \(c\) can have at most one solution \(b=\frac{c}{a}\).

The unit complexes mentioned above (\Go{en-f-203}{p. 203}) obey the rule \(e_ie_k=e_{i+k}\), as if they were powers of a fixed base with the indices as exponents. The complex \(e_0\) belonging to the index \(0\) (the zero of the system of magnitudes \(J\)), the “principal unit,” plays the role of the number \(1\), since we always have \(ae_0=e_0a=a\).

We still have to show that the equation \(ab=c\) for \(a\neq 0\) always has a solution \(b\) (and only one). If \(f(a)=i\), so that \(a=a_ie_i+\ldots\) (where by \(p+\ldots\) we mean the sum \(p+q\) of \(p\) and a complex of a lower class, thus with \(f(q)>f(p)\)), then we multiply the equation \(ab=c\) by \(\frac{1}{a_i}e_{-i}\), which takes it to an equation \(a'b=c'\) with \(a'=e_0+\ldots\). The second equation in turn implies the first. So we can assume from the outset that \(f(a)=0\) and \(a=e_0+\ldots\).

\NFolio{208}Now consider the set of all complexes \(y\) for which \(c-ay\) is different from zero, and the set of corresponding indices \(f(c-ay)\) or classes. Again we must distinguish whether or not there is a lowest among these classes, and thus whether or not there is a greatest among the indices. If there is a lowest class \(K_i\) and \(y\) is a complex for which
\[\begin{aligned}f(c-ay)&=i,\\c-ay&=z_ie_i+\ldots,\end{aligned}\]
then it follows from
\[a\cdot z_ie_i=z_ie_i+\ldots\]
that \(c-a(y+z_ie_i)\) is of a lower class than \(e_i\) or else is zero. Since the first alternative contradicts our assumption about \(y\), the second must hold, so \(a(y+z_ie_i)=c\), or \(b=y+z_ie_i\) is the solution of our equation.

If there is no lowest among the classes mentioned, then the set \(K\) of indices \(k=f(c-ay)\) has no last element, and we again let \(H\) be the set of all predecessors of elements \(k\) (cf. \Go{en-f-204}{p. 204}). If \(h\) is an element of \(H\), then there is a \(y\) for which \(f(c-ay)>h\), and again we claim that all such \(y\) have a fixed element \(b_h\) at place \(h\). For if \(y\) and \(y'\) are different and \(f(c-ay)\) and \(f(c-ay')\) are both \(>h\), then by exactly the same argument as above, for the difference of the two complexes we have \(f(a(y'-y))>h\); and since the left-hand side is \(=f(a)+f(y'-y)=f(y'-y)\), we have \(f(y'-y)>h\), and \(y_h'=y_h\). Setting this common value \(=b_h\), we again get, by collecting these elements and adding zeros for the indices in \(J-H\), a complex \(b\) whose congruence to \(0\) is proved as above. We claim that this complex \(b\) satisfies the equation \(c=ab\). Otherwise \(b\) itself would be a \(y\), and \(f(c-ab)=h\) an element of \(H\). There would then be a \(y\) for which \(f(c-ay)>h\), and since \(c-ay\) is infinitely small compared with \(c-ab\), the difference between the two would be of the same class as \(c-ab\), that is, \(f(a(y-b))=h\) and \(f(y-b)=h\), so \(y_h\neq b_h\), whereas by the way we determined \(b_h\), \(f(c-ay)>h\) was supposed to imply \(y_h=b_h\). We can also put it this way, by showing that \(c-ab\), if \(\neq 0\), would have to be of a lower class than all the \(c-ay\), and yet \(b\) would itself be a \(y\).

As an example of systems of magnitudes with multiplication, we recommend that the reader work out the simplest case, in which the argument \(J\) is the set of integers \(\ldots,\penalty300 -2,\penalty300 -1,\penalty300 0,\penalty300 1,\penalty300 2,\penalty300 \ldots\); our complexes \(a\equiv 0\) thus have the form
\[a=(\ldots,0,0,a_i,a_{i+1},a_{i+2},\ldots)\quad(a_i\neq 0)\]
with at most finitely many nonvanishing \NFolio{209}elements of negative index, and behave under the four rules of arithmetic like power series
\[a_ix^i+a_{i+1}x^{i+1}+a_{i+2}x^{i+2}+\ldots.\]
If we choose the set of rational or real numbers as argument, the complexes behave like power series with rational or real exponents, but the terms with nonvanishing coefficients, ordered by the size of their exponents, always form a well-ordered set (which in this case is finite or countable). If we choose a lexicographically ordered set of pairs of numbers as argument, the complexes behave like power series in two variables \(x,y\); and we can go on in this way. Non-Archimedean systems of magnitudes of this kind have often been set up by G. Veronese, T. Levi-Civita, D. Hilbert, and others, especially for investigations into the foundations of geometry.

\UnitStart{K7}{1}{Chap. VII. Point Sets in General Spaces}{1}
\ChapNo{Seventh Chapter.}
\ChapTitle{Point Sets in General Spaces.}
\UnitStart{K7-1}{2}{§ 1. Neighborhoods}{2}
\SecTitle{§ 1. Neighborhoods.}
In its application to the point sets of space, in clarifying and sharpening the basic concepts of geometry, set theory has celebrated its finest triumphs, which are conceded even by those who take a skeptical view of abstract set theory.

We must first get clear about the place of the theory of point sets in the system of general set theory. We can treat a set purely as a system of its elements, without any question of relations between those elements; that is the point of view we took in the first three chapters of this book. But we can also, in the second place, consider relations between the elements, and a fundamental example is the theory of ordered sets, to which the next three chapters were devoted. Here, for any two elements, we had one of the three relations \(a\lesseqqgtr b\), and we could regard this as giving a function \(f(a,b)\) of the (ordered) pairs of the set, a function that could, admittedly, take only three (or only two if we restrict ourselves to pairs of distinct elements) \NFolio{210}values. In partially ordered sets a fourth relation, or a fourth possible value of the function, was added. Now there is nothing to stop us from generalizing this idea: we can imagine that an arbitrary function of the pairs of a set is defined, that is, that each pair \((a,b)\) of elements of a set \(M\) is assigned a definite element \(n=f(a,b)\) of a second set \(N\). To generalize still further, we can consider a function of triples, sequences, or complexes of elements of \(M\), of subsets of \(M\), and the like. A theory framed in such general terms would of course bring considerable complications and yield little in the way of positive results. But among the particular examples that have a special claim on our interest, alongside the theory of ordered sets, is precisely the theory of point sets in space, and here again the fundamental relation is a function of pairs of elements, namely the \emph{distance} between two points: a function, however, that can now take infinitely many values. Seen in this light, the theory of point sets, together with the theory of ordered sets, falls under the general scheme of a theory of sets in which \emph{binary relations}, relations between any two elements of the set, are defined.

On the other hand, this is not the only possible point of view. From the concept of distance we can, for example, define the concept of a \emph{convergent sequence of points} and of its \emph{limit}, and in turn we can choose this concept as the foundation of the theory of point sets, dispensing with the concept of distance. Formally, we would then have a set \(M\) in which a function \(f(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n,\penalty300 \ldots)\) of \emph{sequences of elements} is defined, that is, in which certain sequences (the convergent ones) are assigned an element of \(M\) itself (the limit).

Third, by using distance we can assign to each point certain subsets of the space, which we call \emph{neighborhoods} of that point; and again we can make this system of neighborhoods the basis of the whole theory, dispensing with the concept of distance. Here, then, we look at a set \(M\) from the point of view of an assignment between elements and subsets; incidentally, we have shown (\Go{en-K4-1}{Chap. IV, § 1}) that the order of a set can also be defined by a suitable system of subsets.

A theory of point sets in space would of course have a very special character, because of the many properties of ordinary space that come into play, and if we were to confine ourselves from the outset to this one case, \NFolio{211}we would have to develop a new theory each time for point sets on a straight line, in a plane, in a ball, and so on. Experience has shown that we can avoid this pleonasm and set up a more general theory that covers not only these cases but also other sets (Riemann surfaces, spaces of finitely many and of infinitely many dimensions, sets of curves and functions, and others). Nor does this gain in generality bring any increase in complication; on the contrary, it brings a considerable simplification, since, at least for the main outlines of the theory, we need only a very few simple assumptions (axioms). Finally, by taking this logical, deductive route we guard against the errors that so-called \emph{intuition} might lead us into; this alleged source of knowledge --- whose heuristic value, of course, nobody will dispute --- has proved, precisely in the subtler questions of set theory, so often insufficient and unreliable that we may trust what looks evident to it only after careful examination.

Which of the three basic concepts named above, distance, limit, neighborhood, we choose as the basis for our inquiry is to some extent a matter of taste. With distances we can, as we said, define neighborhoods and limits; with neighborhoods we can define limits but not, in general, distances; with limits we can in general define neither neighborhoods nor distances. On this showing, the theory based on distance seems to be the most special, and the theory based on limits the most general; on the other hand, the concept of limit at once brings a connection with the countable (with sequences of elements) into the theory, whereas the theory of neighborhoods dispenses with this connection. For various reasons we prefer to base the fundamental considerations of this chapter on \emph{neighborhoods} and bring in the other two concepts only later; but to give the reader a concrete picture at once, we begin with the special neighborhoods defined by distances.

By a \emph{metric space} we mean a set \(E\) in which any two elements (points) \(x,y\) are assigned a nonnegative real number, their \emph{distance} \(\overline{xy}\geqq 0\); we also require that the following hold:

\Center{\textbf{Distance axioms:}}
\((\alpha)\) \textbf{(Symmetry axiom). We always have \(\overline{yx}=\overline{xy}\).}

\((\beta)\) \textbf{(Coincidence axiom). We have \(\overline{xy}=0\) if and only if \(x=y\).}

\((\gamma)\) \textbf{(Triangle axiom). We always have \(\overline{xy}+\overline{yz}\geqq\overline{xz}\).}

\NFolio{212}In particular, by the \emph{Euclidean \(n\)-dimensional number space} \(E_n\) we mean the set of complexes of real numbers
\[x=(x_1,x_2,\ldots,x_n),\]
in which the distance is defined by
\[\overline{xy}=\sqrt{(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2}\geqq 0,\]
and by a \emph{Euclidean \(n\)-dimensional space} we mean a metric space whose elements \(\xi,\eta,\ldots\) can be put in one-to-one, \emph{distance-preserving} correspondence (\(\overline{\xi\eta}=\overline{xy}\)) with the complexes of numbers \(x,y,\ldots\) just described. We then call \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n\) the rectangular coordinates of the point \(\xi\). From the elements of analytic geometry the reader knows that such a mapping, if possible at all, is possible in infinitely many ways, and how to pass from one to another (coordinate transformation). They also know that certain objects of intuition (the straight line, the plane, space) correspond to the lowest cases (\(n=1,2,3\)), and that the parallel between arithmetic and geometric facts thus established has been developed into a geometric language that also embraces higher-dimensional spaces. Incidentally, in Euclidean spaces we will often take the plane as our intuitive model. Most facts of the theory of point sets in Euclidean spaces apply equally in any number of dimensions; we expressly point out exceptions, where, for example, one-dimensional (linear) point sets occupy a special position.

Once we fix a particular mapping (choice of coordinates) for a Euclidean space, we will take the usual liberty of simply identifying the point \(\xi\) with its image complex \(x\), or the Euclidean space with the number space. Certain concepts are independent of the coordinate system, among them by definition the concept of distance and that of neighborhood, which we are about to introduce; others are not, for example the distinction we will often use between \emph{rational} points, all of whose coordinates are rational, and \emph{irrational} points, with at least one irrational coordinate. The set of rational points has cardinality \(\aleph_0^n=\aleph_0\), so it is countable.

In a metric space \(E\), by \emph{a neighborhood} \(U_x\) of the point \(x\) we mean the set of points \(y\) whose distance from \(x\) is less than a certain positive number \(\varrho\) (\(\overline{xy}<\varrho\)). Such a neighborhood depends on its \emph{center} \(x\) and its \emph{radius} \(\varrho\); as we vary the radius, a point \(x\) has \NFolio{213}infinitely many neighborhoods, though in general they need not all be distinct as point sets. On the straight line \(E_1\), \(U_x\) is a \emph{segment} (without endpoints) with center \(x\) and length \(2\varrho\); in the plane \(E_2\), \(U_x\) is the interior of a \emph{circle} (without the circumference) with center \(x\) and radius \(\varrho\); in space \(E_3\), it is likewise the interior of a \emph{ball}, and this name is also extended to the case of an \(n\)-dimensional Euclidean space and of a metric space.

These \emph{spherical} neighborhoods, as we will call them, have a number of properties, only a very few of which we need at first. As announced a moment ago, we now change our point of view: we set aside the distances by which we defined neighborhoods and accordingly take these properties as our starting axioms.

By a \emph{topological}\Fn{The expression is already in use in a related sense; we want it to suggest that we are dealing with things that can be expressed without measure or number.} space we mean a set \(E\) in which certain subsets \(U_x\) are assigned to the elements (points) \(x\). We call them neighborhoods of \(x\), and the assignment is governed by the following

\Center{\textbf{Neighborhood axioms:}}
(A) \textbf{At least one neighborhood \(U_x\) corresponds to each point \(x\); every neighborhood \(U_x\) contains the point \(x\).}

(B) \textbf{If \(U_x\), \(V_x\) are two neighborhoods of the same point \(x\), there is a neighborhood \(W_x\) that is a subset of both (\(W_x\subseteqq\gD(U_x,V_x)\)).}

(C) \textbf{If the point \(y\) lies in \(U_x\), there is a neighborhood \(U_y\) that is a subset of \(U_x\) (\(U_y\subseteqq U_x\)).}

(D) \textbf{For two distinct points \(x,y\) there are two neighborhoods \(U_x\), \(U_y\) with no point in common (\(\gD(U_x,U_y)=0\)).}

It is very easy to show that spherical neighborhoods in a metric space satisfy these axioms; we will give the proof all the same.

(A) The set \(U_x\) of points \(y\) for which \(\overline{xy}<\varrho\) certainly contains the point \(x\). Incidentally, it really need not contain any other point (\(x\) may be an “isolated point” of \(E\), \Go{en-K7-3}{§ 3}), and two neighborhoods with different radii need not be distinct.

(B) Of two neighborhoods with different radii, the one with the smaller radius is a subset of the other. In any case, we can take one of the two sets \(U_x,V_x\) itself for \(W_x\).

\NFolio{214}(C) If \(U_x\) has radius \(\varrho\) and \(y\) lies in \(U_x\) (\(\overline{xy}<\varrho\)), choose a positive number \(\sigma\leqq\varrho-\overline{xy}\). The neighborhood \(U_y\) with radius \(\sigma\) is then contained in \(U_x\), that is, \(\overline{yz}<\sigma\) implies \(\overline{xz}<\varrho\), since by the triangle axiom we have
\[\overline{xz}\leqq\overline{xy}+\overline{yz}<\overline{xy}+\sigma\leqq\varrho.\]
It is essential here that \(U_x\) be defined by \(\overline{xy}<\varrho\) (not \(\leqq\varrho\)), and thus, for example, in the Euclidean plane, as a disk without its circumference.

(D) If \(x\neq y\), so that \(\overline{xy}>0\), choose a positive number \(\varrho\leqq\frac{1}{2}\overline{xy}\). The neighborhoods \(U_x,U_y\) with radii \(\varrho\) then have no point in common, for at such a point \(z\) we would have
\[\overline{xy}\leqq\overline{xz}+\overline{yz}<2\varrho,\]
contrary to the choice of \(\varrho\).

This proves the assertion and shows that a metric space is a special case of a topological space. We will see on several occasions later that satisfying the neighborhood axioms is by no means a privilege of spherical neighborhoods. Let one example suffice here, which at the same time shows how we can treat \emph{ordered} sets with the same formalism as point sets: if \(E\) is an ordered set, open for simplicity (that is, without a first or last element), take as a neighborhood of \(x\) any \emph{middle segment} \(E_a^b\) that contains the element \(x\), that is, for \(a<x<b\), the set of elements \(y\) for which \(a<y<b\). These neighborhoods satisfy our axioms, whereas in general distances cannot be defined.

In this chapter, then, we assume only the neighborhood axioms, that is, a topological space. The examples, however, with which we illustrate the general theory, and which we distinguish by setting them in smaller type to avoid confusion, are taken from Euclidean space, the plane, or the straight line.

\UnitStart{K7-2}{2}{§ 2. Interior Points and Border Points}{0}
\SecTitle{§ 2. Interior Points and Border Points.}
If \(A\) is now a point set, that is, a subset of \(E\), we call a point \(x\) an \emph{interior point} of \(A\) if \(A\) contains a neighborhood \(U_x\). By neighborhood axiom (A), \(x\) itself then belongs to \(A\). A point of \(A\) that is not an interior point is called a \emph{border point} of \(A\). The set \(A_i\) of interior points of \(A\) is also called the \emph{interior} of \(A\), the set \(A_r\) of border points the \emph{border} of \(A\), and we have the decomposition into interior and border
\[A=A_i+A_r.\tag{1}\]

\KlA
\NFolio{215}\emph{Examples}: Let \(A\) be the area enclosed by a circle in the plane \(E\), including the circumference. Then the points on the circumference are border points, the others interior points.

Let \(A\) be the set of \emph{rational} points of the plane \(E\) (cf. \Go{en-f-212}{p. 212}). Since every \(U_x\) also contains irrational points, \(A\) has no interior points at all; we have \(A_i=0\), \(A_r=A\).

Let \(A\) be the half-plane above the axis of abscissas (\(y>0\)). Every point is an interior point, so \(A_i=A\), \(A_r=0\).

\KlE
The examples show that \(A_i\) or \(A_r\) can also be empty. We call a set without border points, all of whose points are therefore interior points, a \emph{region}.\Fn{This does not agree with the usual terminology introduced by Weierstrass, which also requires a region to be connected (\Go{en-K7-7}{§ 7}). A region in Weierstrass's sense is for us a connected region, and what we call a region would in the usual terminology generally be a region set or a sum of regions. But the concept of a set without border points is so fundamental that it definitely deserves a noun of its own.} A region \(A\) is thus defined by \(A_r=0\) or \(A_i=A\). Conversely, we call a set without interior points a \emph{border set} (\(A_i=0\), \(A_r=A\)). We count the empty set both as a region and as a border set (\(A_i=A_r=A=0\)).

\KlA
\emph{Examples.} The upper half-plane (\(y>0\)) is a region, as is the interior of a circle, a square, or an ellipse, without the points on the perimeter. The circumference of a circle, the set of rational points, and the set of irrational points are border sets.

\KlE
\emph{The whole space \(E\) is a region, and so is every neighborhood \(U_x\).} This follows immediately from axioms (A) and (C).

If \(A\subseteqq B\), then \(A_i\subseteqq B_i\); for an interior point of \(A\) is also an interior point of \(B\) (\(U_x\subseteqq A\subseteqq B\)).\Fn{Of course, border points of \(A\) can be interior points of \(B\) as well.} Since we will often have to appeal to this simple property, we call it \emph{cogredience} (of \(A_i\) with \(A\)); that is, if the sets \(A,B,\ldots\) of a system of sets are assigned other sets \(A',B',\ldots\), and if \(A\subseteqq B\) implies \(A'\subseteqq B'\), we call \(A'\) cogredient with \(A\).

\emph{Every subset of a border set is again a border set} (\(A\subseteqq B\), \(B_i=0\) imply \(A_i=0\)).

\emph{Iteration.} If we repeat the decomposition into interior and border and indicate this by double indices, it follows that
\[\left\{\begin{aligned}A_{ii}&=A_i,&A_{ir}&=0,\\A_{ri}&=0,&A_{rr}&=A_r,\end{aligned}\right.\tag{2}\]
or in words: \emph{the interior of an arbitrary set is a} \NFolio{216}\emph{region, the border of an arbitrary set is a border set.}

For if \(x\) is an interior point of \(A\), there is a neighborhood \(U_x=U\subseteqq A\); since \(U\) is a region, we have \(U=U_i\subseteqq A_i\) (by cogredience), so \(x\) is an interior point of \(A_i\). Thus \(A_i\subseteqq A_{ii}\subseteqq A_i\), which gives \(A_{ii}=A_i\). --- Further, since \(A_r\subseteqq A\), cogredience gives \(A_{ri}\subseteqq A_i\); on the other hand, \(A_{ri}\subseteqq A_r\), so \(A_{ri}\subseteqq\gD(A_i,A_r)=0\).

\emph{Behavior under sums and intersections.} If \(A,B,\ldots\) are the sets of an arbitrary finite or infinite complex of sets, and
\[S=\gS(A,B,\ldots),\quad D=\gD(A,B,\ldots)\]
are their sum and their intersection, then it follows directly from cogredience that
\[S_i\supseteqq\gS(A_i,B_i,\ldots),\quad D_i\subseteqq\gD(A_i,B_i,\ldots).\tag{3}\]
Beyond this, for two (or finitely many) sets and their intersection
\[D=\gD(A,B),\]
we have
\[D_i=\gD(A_i,B_i).\tag{4}\]
Indeed, a point \(x\) that belongs to \(\gD(A_i,B_i)\) has a neighborhood \(U_x\subseteqq A\) and a neighborhood \(V_x\subseteqq B\). By neighborhood axiom (B) there is a neighborhood \(W_x\) contained as a subset in \(\gD(U_x,V_x)\) and hence in \(D\), so \(x\) is an interior point of \(D\). Thus
\[\gD(A_i,B_i)\subseteqq D_i,\]
and together with the second formula in (3) this gives equality.

I. \emph{The sum of arbitrarily many regions is again a region, and so is the intersection of finitely many regions.}

For if \(A_i=A\), \(B_i=B\), \(\ldots\), the first formula in (3) gives \(S_i\supseteqq S\), and since in general \(S_i\subseteqq S\), we have \(S_i=S\), so \(S\) is a region too. From (4) we have further \(D_i=D\), so in the case of finitely many sets \(D\) too is a region.

It is trivial that the intersection of arbitrarily many border sets is again a border set, for any subset of a border set is already a border set.

Alongside (3) we also get corresponding formulas for the borders, namely
\[S_r\subseteqq\gS(A_r,B_r,\ldots),\quad D_r\supseteqq\gD(A_r,B_r,\ldots).\tag{5}\]
For a point of \(S_r\) belongs to \(S\), hence to at least one summand, say to \(A\); but it cannot belong to \(A_i\), since then it would belong to \(S_i\), so it belongs to \(A_r\) and to \(\gS(A_r,B_r,\ldots)\). Further, a point of \(\gD(A_r,B_r,\ldots)\) belongs to \(D\) but not to \(D_i\), since otherwise it would be a point of \(A_i\) and not of \(A_r\), so it belongs to \(D_r\).

\NFolio{217}The intersection of \emph{all} neighborhoods of \(x\) consists of the point \(x\) alone,
\[\{x\}=\gD(U_x,V_x,\ldots),\tag{6}\]
as is easy to show from axiom (D). A suitable subsystem of such neighborhoods (for example, in a metric space, those with radii \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\)) can have the same property.

By I, the sum of arbitrarily many neighborhoods is a region. Conversely, every nonempty region can also be expressed as a sum of neighborhoods. For if \(G\) is such a region and \(U_x,V_y,\ldots\) are \emph{all} the neighborhoods contained in \(G\) (\(U_x\subseteqq G\), \(V_y\subseteqq G\), \(\ldots\)), then
\[G=\gS(U_x,V_y,\ldots).\tag{7}\]
Indeed, if we denote the set on the right by \(\mathfrak{S}\), then first of all \(\mathfrak{S}\subseteqq G\). On the other hand, we also have \(G\subseteqq\mathfrak{S}\); for if \(x\) is a point of \(G\), there is a neighborhood \(U_x\subseteqq G\), and by definition \(U_x\subseteqq\mathfrak{S}\), so \(x\) is a point of \(\mathfrak{S}\). This proves the equation above; a suitable subsystem of the neighborhoods contained in \(G\) may have the same property.

\KlA
The set of interior points of arbitrarily many circles, no matter how the circles are situated relative to one another, is therefore a region, and indeed the most general region (in the plane). By I, if two circles cross, the interior of the resulting circular-arc digon is also a region.

An example like this shows that a formula corresponding to (4) does not hold for \(S=\gS(A,B)\): two squares \(A,B\) joined along one side (including their perimeters) form a rectangle \(S\) whose interior contains not only the interior points of \(A\) and \(B\) but also the points of the common side, apart from its endpoints.

Formula (6) shows that the intersection of infinitely many, or even just countably many, regions need not be a region.

Even the sum of just two border sets need not be a border set. The set of rational points and the set of irrational points have the region \(E\) as their sum.

\KlE
In connection with Theorem I we make one more simple remark, to which we will return repeatedly in what follows. If a system of sets \(M\) (like the system of regions here) has the property that the \emph{sum} of arbitrarily many sets of the system again belongs to the system, then for an arbitrary set \(A\) that contains at least one \(M\) as a subset we can define the \emph{largest set \(M\) contained in \(A\)}. For the sum of all sets \(M\subseteqq A\) is itself an \(M\) that is a subset of \(A\), and in turn it contains every such \(M\) as a subset. \NFolio{218}This is how we could define the largest region \(M\) contained in \(A\), but it is nothing new: it is simply the interior of \(A\). For from \(M\subseteqq A\), \(M_i=M\) we get \(M\subseteqq A_i\); on the other hand, \(A_i\) is itself a region, so \(M\supseteqq A_i\), and hence \(M=A_i\).

If, on the other hand, a system of sets \(M\) (like the system of border sets) has the property that the \emph{intersection} of arbitrarily many sets of the system again belongs to the system, then for a set \(A\) that is contained as a subset in at least one \(M\) we can define the \emph{smallest set \(M\) containing \(A\)}. For the intersection of all sets \(M\supseteqq A\) is itself such a set and is contained in every other as a subset. Thus, if \(A\) is contained in a border set and is therefore itself a border set, we can define the smallest border set \(\supseteqq A\), which of course is just \(A\) itself; we will meet a less trivial example in the closed sets (\Go{en-K7-3}{§ 3}). Regions do not have the intersection property; the intersection of all regions \(\supseteqq A\) is (as follows easily from axiom (D)) \(A\) itself, and so in general is not a region.

If \(A\) is a point set and \(B\) its complement, so that
\[\left\{\begin{aligned}E&=A+B\\&=A_i+A_r+B_i+B_r,\end{aligned}\right.\tag{8}\]
the interior points of \(B\) are sometimes also called \emph{exterior} points for \(A\) or of \(A\). The border points of \(A\) and of \(B\) are called \emph{boundary points} of \(A\) (and hence also of \(B\)), and the set of these boundary points,
\[A_g=A_r+B_r=B_g,\tag{9}\]
is called the \emph{boundary} of \(A\) or of \(B\). The boundary of a set is thus the sum of its border and the border of its complement.\Fn{Unfortunately, usage varies widely among authors as to border points, boundary points, accumulation points, and condensation points.} A region, for example, has no border (other than \(0\)), but in general it does have a boundary, namely the border of its complement.

\KlA
\emph{Examples.} The circumference \(K\) of a circle divides the plane into the interior \(J\) and the exterior \(L\) (\(E=J+K+L\)). If \(K=K_1+K_2\) is an arbitrary decomposition of \(K\) into two disjoint sets, let \(A=J+K_1\), so that \(B=L+K_2\). Here we have
\[\begin{gathered}A_i=J,\quad A_r=K_1,\quad B_i=L,\quad B_r=K_2,\\A_g=B_g=K_1+K_2=K,\end{gathered}\]
so the circumference of the circle is the boundary of both sets.

\NFolio{219}Let \(A\) be the set of rational points and \(B\) the set of irrational points. Here we have
\[\begin{gathered}A_i=0,\quad A_r=A,\quad B_i=0,\quad B_r=B,\\A_g=B_g=A+B=E,\end{gathered}\]
and the boundary of both sets is the whole plane.

\KlE
The boundary of a \emph{sum} or an \emph{intersection} of sets has in general no simple relation to the boundaries of the individual sets. If, however, we are dealing with regions \(G_1,G_2,\ldots\) whose sum and intersection are
\[G=\gS(G_1,G_2,\ldots),\quad G'=\gD(G_1,G_2,\ldots)\]
(in the case of infinitely many regions, we expressly assume that \(G'\) is also a region), and if the complements of these regions are denoted by the letter \(F\) and their boundaries by \(H\), then
\[F=\gD(F_1,F_2,\ldots),\quad F'=\gS(F_1,F_2,\ldots),\]
and by formula (5)
\[H\supseteqq\gD(H_1,H_2,\ldots),\quad H'\subseteqq\gS(H_1,H_2,\ldots).\tag{10}\]
We get a somewhat more informative formula for \(H\) in the case of \emph{pairwise disjoint} regions
\[G=G_1+G_2+G_3+\ldots.\]
Here
\[F_1=F+G_2+G_3+\ldots,\]
and the border points of \(F_1\), since the points of \(G_2,G_3,\ldots\) are interior points of the set on the right, are also border points of \(F\), so \(H_1\subseteqq H\) and hence
\[H\supseteqq\gS(H_1,H_2,\ldots).\tag{11}\]

\UnitStart{K7-3}{2}{§ 3. The α-, β- and γ-Points}{0}
\SecTitle{§ 3. The \(\alpha\)-, \(\beta\)- and \(\gamma\)-Points.}
Let \(A\) again be an arbitrary point set and \(x\) a point of \(E\). We define:

\emph{\(x\) is called an \(\alpha\)-point (point of contact) of \(A\) if every neighborhood \(U_x\) contains at least one point of \(A\);}

\emph{\(x\) is called a \(\beta\)-point (accumulation point) of \(A\) if every neighborhood \(U_x\) contains infinitely many points of \(A\);}

\emph{\(x\) is called a \(\gamma\)-point (condensation point) of \(A\) if every neighborhood \(U_x\) contains an uncountably infinite number of points of \(A\).}\Fn{Within a theory set up in general terms, these are only the first three members of a scale corresponding to the scale of the alephs. We could therefore continue: \(x\) is called a \(\beta\)-, \(\gamma\)-, \(\delta\)-, \(\ldots\) point of \(A\) if every neighborhood \(U_x\) contains at least \(\aleph_0,\penalty300 \aleph_1,\penalty300 \aleph_2,\penalty300 \ldots\) points of \(A\). In Euclidean space we would have to reckon with the likelihood that all the sets \(A_\delta\) and those that follow are empty, so that this general theory would have no positive result to offer beyond the special theory. On the other hand, in a neighborhood theory of ordered sets (\Go{en-f-214}{p. 214}), for example, we would also have to consider condensation points of higher order.}

\NFolio{220}We will denote the sets of these points by
\[A_\alpha,\quad A_\beta,\quad A_\gamma,\]
respectively. G. Cantor calls \(A_\beta\) the \emph{derived set} of \(A\), and more recently \(A_\gamma\) has been called the \emph{kernel} of \(A\), a term we will use in a different sense. The set \(A_\alpha\) has received little attention so far, to the detriment of formal simplicity.

\KlA
\emph{Examples.} If \(A\) is the set of rational points of the plane \(E\), then
\[A_\alpha=A_\beta=E,\quad A_\gamma=0.\]

If \(A\) is the set of irrational points, then
\[A_\alpha=A_\beta=A_\gamma=E.\]

If \(J,K,L\) have the same meaning as on \Go{en-f-218}{p. 218} and \(A=J+K_1\), then
\[A_\alpha=A_\beta=A_\gamma=J+K.\]

If \(A\) is the set of integer points (points with integer coordinates), then
\[A_\alpha=A,\quad A_\beta=A_\gamma=0.\]

If \(A\) is the set of points whose coordinates are reciprocals of integers (thus of the form \(\frac{1}{m}\), where \(m\) is an integer \(\gtrless 0\)), and \(a\) denotes the origin of the coordinate system, then
\[A_\alpha=A+\{a\},\quad A_\beta=\{a\},\quad A_\gamma=0.\]

\KlE
Every point of the set \(A\) itself is also an \(\alpha\)-point, since its neighborhoods contain the point itself. On the other hand, it is clear that a \(\beta\)-point is also an \(\alpha\)-point and a \(\gamma\)-point also a \(\beta\)-point. We therefore have
\[A_\alpha\supseteqq A,\quad A_\alpha\supseteqq A_\beta\supseteqq A_\gamma.\tag{1}\]
More precisely, in addition to these inequalities we have the equation
\[A_\alpha=\gS(A,A_\beta).\tag{2}\]
For by (1), \(A_\alpha\supseteqq\gS(A,A_\beta)\); we must therefore show that, conversely, \(A_\alpha\subseteqq\gS(A,A_\beta)\) as well, that is, that a point \(x\) belonging to neither \(A\) nor \(A_\beta\) does not belong to \(A_\alpha\) either. Since the point \(x\) is assumed not to belong to \(A_\beta\), it has a neighborhood \(U_0\) containing only finitely many points \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m\) of \(A\) (if \(U_0\) contains no point of \(A\), the assertion is already proved). \NFolio{221}Since \(x\) is not a point of \(A\) either, we have \(a_1\neq x\), and by axiom (D) there is a neighborhood \(U_1\) of \(x\) that does not contain the point \(a_1\); we define \(U_2,\ldots,U_m\) similarly. By axiom (B) there is a neighborhood
\[U\subseteqq\gD(U_0,U_1,U_2,\ldots,U_m);\]
this intersection, and therefore also \(U\), contains no point of \(A\), so \(x\) is not an \(\alpha\)-point of \(A\), and equation (2) is proved.

Let us also put
\[A_h=\gD(A,A_\beta);\tag{3}\]
this, then, is the set of points of \(A\) itself that are at the same time accumulation points. Comparing (2) and (3) shows that
\[A_\alpha-A=A_\beta-A_h\]
is the set of accumulation points of \(A\) that do not belong to \(A\) itself, and
\[A_\alpha-A_\beta=A-A_h\]
is the set of points of \(A\) that are not accumulation points. We call these points of \(A\) \emph{isolated} points; by the proof of formula (2), an isolated point \(a\) has a neighborhood \(U_a\) that contains no point of \(A\) other than \(a\) itself, which explains the name. If we also denote the set of isolated points\Fn{The letter \(i\) has already been taken for interior points.} by \(A_j\), we have
\[A=A_h+A_j,\quad A_\alpha=A_\beta+A_j.\tag{4}\]

We now turn to defining special categories of sets according to how \(A\) stands in relation to \(A_\beta\) (between \(A\) and \(A_\alpha\) we always have the relation \(A\subseteqq A_\alpha\), after all). In general neither of these sets is a subset of the other, that is, there are accumulation points that do not belong to \(A\), and points of \(A\) that are not accumulation points (but are isolated points). We name the sets for which one of the three relations \(A\subeqsup A_\beta\) holds as follows: the set \(A\) is called

\Center{\emph{closed} if \(A\supseteqq A_\beta\),}
\Center{\emph{dense in itself}\Fn{In German we write this as one word, \emph{insichdicht}, to avoid confusion: later we will call a set dense in another set under conditions that make every set dense in the set itself. If we did not wish to keep departures from Cantor's terminology to a minimum, we would prefer to call a set dense in itself an \emph{accumulated} set.} if \(A\subseteqq A_\beta\),}
\Center{\emph{perfect} if \(A=A_\beta\).}
\noindent Thus the set \(A\) is closed if it \NFolio{222}contains its accumulation points; dense in itself if each of its points is an accumulation point; perfect if both are true. All these inequalities can be replaced by equations.

If the set is closed, \(A\supseteqq A_\beta\), then by (2) \(A_\alpha=A\). Conversely, if \(A=A_\alpha\), then by (1) \(A\supseteqq A_\beta\).

If the set is dense in itself, \(A\subseteqq A_\beta\), then by (2) \(A_\alpha=A_\beta\). Conversely, if \(A_\alpha=A_\beta\), then by (1) \(A\subseteqq A_\beta\).

So these sets can also be defined by the equations: \(A\) is called

\Center{\emph{closed} if \(A=A_\alpha\),}
\Center{\emph{dense in itself} if \(A_\alpha=A_\beta\),}
\Center{\emph{perfect} if \(A=A_\beta(=A_\alpha)\).}
These properties can also be described with the help of the set \(A_h\) defined in (3). For a closed set, \(A_h=A_\beta\); for a set dense in itself, \(A_h=A\), so \(A_j=0\): a set dense in itself has no isolated points. This suggests defining a fourth special property as the counterpart to being dense in itself: the set \(A\) is called \emph{isolated} if it consists only of isolated points and so has no point in common with the set of its accumulation points (\(\gD(A,A_\beta)=0\)). To set these two concepts side by side once more, then, the set \(A\) is called

\Center{\emph{dense in itself} if \(A_j=0\), \(A=A_h\),}
\Center{\emph{isolated} if \(A_h=0\), \(A=A_j\).}
\noindent We must again point out explicitly that we do not rule out the possibility that one of the sets we have defined may vanish. Thus we call a set with no accumulation points at all (\(A_\beta=0\)), in particular every \emph{finite} set, closed and isolated. The empty set would therefore have to be called closed, dense in itself, perfect, and isolated all at once; in \Go{en-K7-2}{§ 2} it also appeared as a region and a border set.\Fn{How to treat the empty set is of course a matter of taste; whatever position we take, we will not be able to avoid occasional awkwardness. On the other hand, we consider it inadvisable under any circumstances to exclude, for example, the finite sets from the closed sets, as is customary in some quarters.}

\KlA
\emph{Examples} (cf. \Go{en-f-220}{p. 220}). The set of rational points and the set of irrational points are both dense in themselves, but not closed. The set of integer points is closed and isolated. The set \(J+K_1\) (the interior of a circle plus a part of its circumference \(K\)) is dense in itself, but not closed for \(K_1\subset K\); the set \(J+K\) is also closed, and hence perfect. If \(a\) is a point outside the circle, the set \NFolio{223}\(J+K+\{a\}\) is closed, but not dense in itself; the set of its isolated points is \(\{a\}\).

\KlE
\emph{Cogredience.} If \(A\subseteqq B\), then also
\[A_\alpha\subseteqq B_\alpha,\quad A_\beta\subseteqq B_\beta,\quad A_\gamma\subseteqq B_\gamma,\]
as follows immediately from the definition; and by taking intersections, the middle formula together with \(A\subseteqq B\) itself gives
\[A_h\subseteqq B_h.\]
The sets \(A_\alpha,\penalty300 A_\beta,\penalty300 A_\gamma,\penalty300 A_h\) (but not \(A_j\)) are thus cogredient with \(A\). Every subset of an isolated set is again isolated.

\emph{Iteration.} If we apply the same processes once more to the sets we have obtained and indicate this by double indices (for example, \(A_{\alpha\beta}\) is the set of \(\beta\)-points of \(A_\alpha\)), we have\Fn{We will be able to give further formulas of this kind only in the next chapter (\Go{en-f-270}{p. 270}).}
\[A_{\alpha\alpha}=A_\alpha,\quad A_{\beta\alpha}=A_\beta,\quad A_{\gamma\alpha}=A_\gamma,\tag{5}\]
\[A_{\alpha\beta}=A_\beta.\tag{5'}\]
To prove formulas (5), we assume that \(x\) is an \(\alpha\)-point of \(A_\alpha\), \(A_\beta\), or \(A_\gamma\) and show that \(x\) is then also a point of the corresponding set. Every neighborhood \(U_x\) contains at least one point \(y\) of \(A_\alpha\), \(A_\beta\), or \(A_\gamma\), as the case may be, and by axiom (C) there is a neighborhood \(U_y\subseteqq U_x\). Then \(U_y\) contains at least one, infinitely many, or uncountably many points of \(A\), respectively, and the same therefore holds for \(U_x\), which shows that \(x\) is a point of \(A_\alpha\), \(A_\beta\), or \(A_\gamma\), respectively. It follows that
\[A_{\alpha\alpha}\subseteqq A_\alpha,\quad A_{\beta\alpha}\subseteqq A_\beta,\quad A_{\gamma\alpha}\subseteqq A_\gamma,\]
and together with the general relation \(M\subseteqq M_\alpha\) this gives equality. Formulas (5) say:

\emph{The sets \(A_\alpha,A_\beta,A_\gamma\) are always closed.}

To prove (5'), suppose \(x\) is a \(\beta\)-point of \(A_\alpha\) and \(U_x\) an arbitrary neighborhood. \(U_x\) contains infinitely many points of \(A_\alpha\). If these are all points of \(A\), then \(U_x\) contains infinitely many points of \(A\). If one of them, \(y\), does not belong to \(A\), it belongs to \(A_\beta\) by (2); there is then a neighborhood \(U_y\subseteqq U_x\) that contains infinitely many points of \(A\). In this case too, and therefore in every case, \(U_x\) contains infinitely many points of \(A\), so \(x\) is a \(\beta\)-point of \(A\). Thus \(A_{\alpha\beta}\subseteqq A_\beta\), while by cogredience (since \(A_\alpha\supseteqq A\)) we also have \(A_{\alpha\beta}\supseteqq A_\beta\), and this proves (5').

The set \(A_\beta\) is thus the set of accumulation points not only of \(A\) but also of \(A_\alpha\). If \(A\) is dense in itself, then \(A_\alpha\) is perfect, and conversely.

\NFolio{224}There are also certain iteration formulas for the splitting into accumulation points and isolated points, namely
\[A_{jh}=0,\quad A_{jj}=A_j.\tag{6}\]
For since \(A_j\subseteqq A\), we have \(A_{j\beta}\subseteqq A_\beta\), so
\[A_{jh}=\gD(A_j,A_{j\beta})\subseteqq\gD(A_j,A_\beta)=0.\]
The set \(A_j\) of isolated points of an arbitrary set is thus itself an isolated set. By contrast, we need not have \(A_{hj}=0\), and \(A_h\) is in general not a set dense in itself; for the points of \(A_h\), though they are accumulation points of \(A\), need not be accumulation points of \(A_h\) (accumulation points of accumulation points).

\emph{Behavior under sums and intersections.} Let \(A,B,\ldots\) again be the sets of a finite or infinite complex, and let
\[S=\gS(A,B,\ldots),\quad D=\gD(A,B,\ldots).\]
Then cogredience gives
\[\left\{\begin{aligned}S_\alpha&\supseteqq\gS(A_\alpha,B_\alpha,\ldots),&D_\alpha&\subseteqq\gD(A_\alpha,B_\alpha,\ldots)\\S_\beta&\supseteqq\gS(A_\beta,B_\beta,\ldots),&D_\beta&\subseteqq\gD(A_\beta,B_\beta,\ldots)\\S_\gamma&\supseteqq\gS(A_\gamma,B_\gamma,\ldots),&D_\gamma&\subseteqq\gD(A_\gamma,B_\gamma,\ldots).\end{aligned}\right.\tag{7}\]
For two (or finitely many) sets and their sum \(S=\gS(A,B)\), however, we have equality:
\[S_\alpha=\gS(A_\alpha,B_\alpha),\quad S_\beta=\gS(A_\beta,B_\beta),\quad S_\gamma=\gS(A_\gamma,B_\gamma).\tag{8}\]
To prove the first of these equations, by (7) we need to show that \(S_\alpha\subseteqq\gS(A_\alpha,B_\alpha)\), or that a point that belongs to neither \(A_\alpha\) nor \(B_\alpha\) does not belong to \(S_\alpha\) either; and similarly for the other two formulas.

If \(x\) belongs to neither \(A_\alpha\) nor \(B_\alpha\), there is a neighborhood \(U_x\) that contains \emph{no point} of \(A\) and a neighborhood \(V_x\) that contains \emph{no point} of \(B\). By axiom (B), the intersection \(\gD(U_x,V_x)\) then in turn contains as a subset a neighborhood of \(x\), and this contains \emph{no point} of \(S\), so \(x\) does not belong to \(S_\alpha\) either.

If we replace the index \(\alpha\) here by \(\beta\) or \(\gamma\), and the emphasized words \emph{no point} by the words \emph{at most finitely many points} or \emph{at most countably many points}, respectively, we have the proof of the other two formulas.

From the cogredience of \(A_h\) with \(A\) it further follows that
\[S_h\supseteqq\gS(A_h,B_h,\ldots),\quad D_h\subseteqq\gD(A_h,B_h,\ldots),\tag{9}\]
and from this (just as formula (5) in \Go{en-K7-2}{§ 2} follows from (3)) that
\[S_j\subseteqq\gS(A_j,B_j,\ldots),\quad D_j\supseteqq\gD(A_j,B_j,\ldots).\tag{10}\]

\NFolio{225}These formulas for sums and intersections again give us several theorems:

I. \emph{The intersection of arbitrarily many closed sets and the sum of finitely many closed sets are again closed.}

II. \emph{The sum of arbitrarily many sets dense in themselves is again dense in itself.}

\emph{Proof of} I. If \(A_\beta\subseteqq A\), \(B_\beta\subseteqq B\), \(\ldots\), then by (7)
\[D_\beta\subseteqq\gD(A_\beta,B_\beta,\ldots)\subseteqq\gD(A,B,\ldots)=D,\]
so \(D\) is also closed. For two sets (or finitely many), it follows from (8) that
\[S_\beta=\gS(A_\beta,B_\beta)\subseteqq\gS(A,B)=S,\]
so \(S\) is also closed.

Or: if \(A_\alpha=A\), \(B_\alpha=B\), \(\ldots\), then by (7) \(D_\alpha\subseteqq D\), while we always have \(D_\alpha\supseteqq D\), so \(D_\alpha=D\), and by (8) \(S_\alpha=S\).

\emph{Proof of} II. If \(A_\beta\supseteqq A\), \(B_\beta\supseteqq B\), \(\ldots\), then by (7)
\[S_\beta\supseteqq\gS(A_\beta,B_\beta,\ldots)\supseteqq\gS(A,B,\ldots)=S,\]
so \(S\) too is dense in itself.

Or: if \(A_j=B_j=\ldots=0\), then by (10) \(S_j=0\) as well.

The intersection of arbitrarily many isolated sets is again isolated, but this is trivial, for every subset of an isolated set is already isolated.

\KlA
The sum of infinitely many closed sets need not be closed, not even the sum of countably many. On the straight line, the set of points with abscissas \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\) is not closed, but it is the sum of countably many closed sets, namely sets that consist of one point each.

Even the intersection of just two sets dense in themselves need not be dense in itself. For example, the straight lines in the plane are point sets dense in themselves; the intersection of two straight lines that cross consists only of the point of intersection, so it is not a set dense in itself.

Even the sum of just two isolated sets need not be isolated. The linear point set consisting of the points \(1,\penalty300 \frac{1}{2},\penalty300 \frac{1}{3},\penalty300 \ldots\) is isolated; the set consisting of the single point \(0\) is isolated; their sum is not isolated, since it has the accumulation point \(0\), which belongs to the set.

\KlE
By Theorems I and II, and in view of the remarks in \Go{en-K7-2}{§ 2}, we can define the following sets:

\emph{The smallest closed set \(\supseteqq A\).} Since \(A\) is always a subset of a closed set (for example, \(E\)), \NFolio{226}this set certainly exists; but it is nothing new: it is identical with \(A_\alpha\). For if we call it \(M\), then from \(M\supseteqq A\) we have \(M=M_\alpha\supseteqq A_\alpha\); on the other hand, since \(A_\alpha\) is itself closed, \(M\subseteqq A_\alpha\), and hence \(M=A_\alpha\).

\emph{The largest subset of \(A\) that is dense in itself.} This too always exists, since \(A\) has at least the subset \(0\), which is dense in itself. It is of great importance in the theory of point sets; we call it the \emph{kernel} of \(A\) and denote it by \(A_k\). Its points are called \emph{kernel points}, the remaining points of \(A\) are called \emph{separated} points, and their set \(A_s\) is called the \emph{separated part} of \(A\). We thus have a further decomposition besides the earlier ones:
\[A=A_k+A_s.\tag{11}\]
\emph{Here the kernel \(A_k\) is the sum of all subsets of \(A\) that are dense in themselves.}

If \(A\) is already dense in itself, then \(A_k=A\), \(A_s=0\).

If \(A\) contains no subset dense in itself (apart from \(0\)), then \(A_k=0\), \(A_s=A\). Such a set is called \emph{separated}.

Obviously, we have the iteration formulas
\[\left\{\begin{aligned}A_{kk}&=A_k,&A_{ks}&=0,\\A_{sk}&=0,&A_{ss}&=A_s.\end{aligned}\right.\tag{12}\]

For \(A_k\) is dense in itself, so it is identical with its kernel. On the other hand, \(A_{sk}\) is dense in itself, so by II, \(A_k+A_{sk}\) is a subset of \(A\) dense in itself; but since \(A_k\) is the largest such subset, we must have \(A_{sk}=0\). It follows that the separated part of an arbitrary set is always a separated set.

The relation of the decomposition we are now considering to the splitting into accumulation points and isolated points is as follows. Every subset of \(A\) that is dense in itself is also a subset of \(A_h\), for from
\[B\subseteqq A,\quad B\subseteqq B_\beta\subseteqq A_\beta\]
it follows that
\[B\subseteqq\gD(A,A_\beta)=A_h.\]
The kernel of \(A\) is thus also the kernel of \(A_h\), and consequently of \(A_{hh}\), of \(A_{hhh}\), and so on; conversely, the separated points of \(A\) include not only the isolated points (the set \(A_j\)) but also the isolated points of \(A_h\) (\(A_{hj}\)), of \(A_{hh}\) (\(A_{hhj}\)), and so on. Thus, if we consider finite iterations of this splitting, we have
\[\begin{aligned}A_k&\subseteqq\gD(A,A_h,A_{hh},A_{hhh},\ldots)\\A_s&\supseteqq A_j+A_{hj}+A_{hhj}+A_{hhhj}+\ldots.\end{aligned}\]
In \Go{en-K8-4}{Chap. VIII, § 4} we will see how the \emph{infinitely} continued \NFolio{227}removal of the isolated points eventually leaves the kernel.\Fn{G. Cantor calls \(A_h\) the coherence and \(A_j\) the adherence of \(A\); \(A_{hh}\) the second coherence, and so on, so that \(A_k\) then becomes the “last coherence.”}

An isolated set is also separated, but not conversely.

\KlA
\emph{Example.} On the straight line let \(A\) be the set of points whose abscissas are of the form \(\frac{1}{p}+\frac{1}{q}\), where \(p\) and \(q\) are natural numbers and we may assume \(p\leqq q\). If, for fixed \(p\), we denote the set of numbers \(\frac{1}{p}+\frac{1}{q}\) by \(A_p\), so that
\[A_p=\left\{\frac{1}{p}+\frac{1}{p},\frac{1}{p}+\frac{1}{p+1},\frac{1}{p}+\frac{1}{p+2},\ldots\right\},\]
then
\[A=\gS(A_1,A_2,A_3,\ldots).\]
The set \(A_p\) has the point \(\frac{1}{p}\) as its only accumulation point; so these points \(\frac{1}{p}\), and the point \(0\), which is after all an accumulation point of the points \(\frac{1}{p}+\frac{1}{p}=\frac{2}{p}\), are accumulation points of \(A\). The set \(A\) has no further accumulation points. For if \(x\) is to be an accumulation point, obviously \(x\) cannot be negative; \(x=0\) is an accumulation point; for positive \(x\) we can choose a natural number \(p>\frac{2}{x}\), so that \(\frac{2}{p}<x\). We then put
\[\begin{gathered}B=\gS(A_1,A_2,\ldots,A_{p-1}),\quad C=\gS(A_p,A_{p+1},\ldots),\\A=\gS(B,C),\quad A_\beta=\gS(B_\beta,C_\beta).\end{gathered}\]
Now all the numbers of the set \(A_p\) are at most \(\frac{2}{p}\), and the same holds for the numbers of the set \(C\), so \(x\) is not an accumulation point of \(C\) and must therefore be a point of the set
\[B_\beta=\left\{1,\frac{1}{2},\ldots,\frac{1}{p-1},\right\}\]
which consists of the (only) accumulation points of \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_{p-1}\).

This proves that \(A\) has no accumulation points besides those named, so
\[A_\beta=\left\{0,1,\frac{1}{2},\frac{1}{3},\ldots\right\}.\]
Since the points \(\frac{1}{p}=\frac{1}{2p}+\frac{1}{2p}\) belong to \(A\), we have
\[A_h=\left\{1,\frac{1}{2},\frac{1}{3},\ldots,\right\}\]
and this set is isolated, since its only accumulation point \(0\) does not belong to \NFolio{228}it. Thus \(A_{hh}=0\) and \(A_k=0\), and the set \(A\) is separated. We see here how the points of \(A_h\) are indeed accumulation points of \(A\), but become isolated points in \(A_h\).

The reader may examine the set \(A\) of numbers \(\frac{1}{p}+\frac{1}{q}+\frac{1}{r}\) (\(p,q,r\) natural numbers) and show that here we have to go as far as \(A_{hhh}=0\); this set too is therefore separated.

\KlE
We still have to connect this section with the previous one. If \(A\) is an arbitrary set and \(B\) its \emph{complement}, so that
\[E=A+B,\]
there are only two possibilities for an arbitrary point \(x\) of \(E\): either there is a neighborhood \(U_x\) that contains no point of \(A\), or there is no such neighborhood. In the first case this neighborhood \(U_x\) is contained in \(B\), so \(x\) is an interior point of \(B\); in the second, every \(U_x\) contains at least one point of \(A\), so \(x\) is an \(\alpha\)-point of \(A\). The sets \(A_\alpha\) and \(B_i\) are therefore complements:
\[E=A_\alpha+B_i=A_i+B_\alpha.\tag{13}\]
\emph{The interior of a set and the set of points of contact of its complement are complements.}

If in particular \(A_\alpha=A\), then \(B_i=B\), that is, if \(A\) is closed, then \(B\) is a region, and vice versa.

\emph{The complement of a closed set is a region, and the complement of a region is a closed set.}

Thus either of the theorems \Go{en-K7-2}{§ 2}, I and \Go{en-K7-3}{§ 3}, I can be deduced from the other by the principle of duality (\Go{en-K1-4}{Chap. I, § 4}). Closed sets and regions are the most important and simplest objects of the theory of point sets.

The set \(E\) and the empty set are at once closed sets and regions (we will see that in Euclidean space these are the only closed regions).

If we now compare (13) with the formula
\[E=A_i+A_r+B_i+B_r=A+B_i+B_r=A_i+A_r+B,\]
we get
\[A_\alpha=A+B_r,\quad B_\alpha=B+A_r;\]
the set \(A_\alpha-A\) of accumulation points of \(A\) that do not belong to \(A\) is thus identical with the border \(B_r\) of the complement.

The boundary \(A_g=A_r+B_r\) of an arbitrary set is always closed, since its complement \(A_i+B_i\), being the sum of two regions, is a region, or alternatively because \(A_g=\gD(A_\alpha,B_\alpha)\) is the intersection of closed sets.

\NFolio{229}If we look back over the sets \(A_i,\penalty300 A_r,\penalty300 A_g,\penalty300 A_\alpha,\penalty300 A_\beta,\penalty300 A_\gamma,\penalty300 A_h,\penalty300 A_j,\penalty300 A_k,\penalty300 A_s\) derived from a set \(A\) in the two preceding sections, we see that by forming sums, intersections, and differences (of finitely many sets) all these sets can be reduced to the three \(A_\beta,A_\gamma,A_k\) (the sets of accumulation points, condensation points, and kernel points). For \(A_\alpha\) is the sum of \(A\) and \(A_\beta\), \(A_h\) is their intersection, \(A_j\) is the complement \(A-A_h\), and \(A_s\) the complement \(A-A_k\); finally, by what we have just seen, the interior, border, and boundary can be expressed in terms of \(\alpha\)-sets.

Going still further, we can show that if we allow sums and intersections of infinitely many sets, all our sets can be expressed in terms of \(\alpha\)-sets. Specifically:

\(x\) is a \(\beta\)-point of \(A\) if and only if it is an \(\alpha\)-point of every subset \(A'\) that contains all but finitely many points of \(A\) (\(A-A'\) finite);

\(x\) is a \(\gamma\)-point of \(A\) if and only if it is an \(\alpha\)-point of every subset \(A''\) that contains all points of \(A\) with at most countably many exceptions (\(A-A''\) at most countable).

Indeed, we have
\[\begin{aligned}&(A-A')_\beta=0,\quad(A-A'')_\gamma=0:\\&A_\beta=\gS\left(A_\beta',(A-A')_\beta\right)=A_\beta'\subseteqq A_\alpha',\\&A_\gamma=\gS\left(A_\gamma'',(A-A'')_\gamma\right)=A_\gamma''\subseteqq A_\beta''\subseteqq A_\alpha''.\end{aligned}\]
A point \(x\) of \(A_\beta\) therefore belongs to every \(A_\alpha'\); conversely, if \(y\) is not an accumulation point of \(A\), it has a neighborhood \(U_y\) for which \(\gD(A,U_y)\) is finite, and it is not an \(\alpha\)-point of \(A'=A-\gD(A,U_y)\), so it does not belong to every \(A_\alpha'\). Hence \(A_\beta=\gD A_\alpha'\). --- Likewise, a point \(x\) of \(A_\gamma\) belongs to every \(A_\alpha''\); conversely, if \(y\) is not a \(\gamma\)-point of \(A\), there is a \(U_y\) with \(\gD(A,U_y)\) at most countable, and \(y\) is not an \(\alpha\)-point of \(A''=A-\gD(A,U_y)\), so it does not belong to every \(A_\alpha''\). Hence \(A_\gamma=\gD A_\alpha''\); incidentally, also \(A_\gamma=\gD A_\beta''\).

Ultimately, then, all our sets can be reduced to sets of \(\alpha\)-points (or, if we wish, to sets of interior points).

\UnitStart{K7-4}{2}{§ 4. Divergent, Compact and Convergent Sets}{0}
\SecTitle{§ 4. Divergent, Compact and Convergent Sets.}
From the definition of \(\beta\)- and \(\gamma\)-points it is easy to see that infinite sets without an accumulation point (\(A_\beta=0\)) and uncountable sets without a condensation point (\(A_\gamma=0\)) will play a special role. We will leave the latter aside, however, since \NFolio{230}they will turn out not to exist in most of the spaces we consider (\Go{en-K8-3}{Chap. VIII, § 3}, I). We call \emph{an infinite set without an accumulation point} \emph{divergent};\Fn{In this usage, divergence is not the contradictory opposite of convergence (see below), but only a special case of nonconvergence, which many authors call proper divergence. The set of rational points, for example, is neither convergent nor divergent.} this is a special case of an infinite isolated set (\(\gD(A,A_\beta)=0\)). In Euclidean space, for example, the set of points with integer coordinates is divergent; the set of points whose coordinates are reciprocals of integers is infinite and isolated.

We call \emph{a set with no divergent subset} (following M. Fréchet) \emph{compact}; of course we include the finite sets, including the empty set. Thus every infinite subset of a compact set \(A\) has at least one accumulation point (not necessarily belonging to \(A\)). Every subset of a compact set is compact; the sum of finitely many compact sets is again compact.\Fn{In Euclidean space, which is not itself compact, compact sets and bounded sets will turn out to be the same (\Go{en-K8-10}{Chap. VIII, § 10}).}

We add two very important theorems about \emph{compact closed} sets.\Fn{M. Fréchet calls these sets extremal, because every continuous real-valued function defined on them is bounded and has extrema (a maximum and a minimum) (\Go{en-K9-1}{Chap. IX, § 1}).}

I. (Cantor's intersection theorem). \emph{A descending sequence \(A_1\supseteqq A_2\supseteqq\ldots\) of compact, closed, nonempty sets has a nonempty intersection.}

We choose a point \(a_n\) from each set \(A_n\); let the set of distinct points among \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\) (which all lie in \(A_n\), of course) be \(B_n\subseteqq A_n\). If \(B_1\) is finite, then for infinitely many indices we have \(a_n=a\); the point \(a\) then belongs to infinitely many, and hence to all, of the sets \(A_n\), and so to their intersection \(D=\gD(A_1,A_2,\ldots)\). If, however, \(B_1\) is infinite, then as a subset of the compact set \(A_1\) it has at least one accumulation point \(a\); for every \(n\), \(a\) is then also an accumulation point of \(B_n\), hence also of \(A_n\). Since \(A_n\) is closed, \(a\) then belongs to \(A_n\) itself, and so again to \(D\).

\KlA
The hypothesis of compactness is essential, as, incidentally, are the others. On the straight line, the half-line \(A_n\) consisting of the points with abscissa \(x\geqq n\) is closed but not compact (bounded). All the other hypotheses are satisfied, and yet \(\gD(A_1,A_2,\ldots)=0\).

\KlE
\NFolio{231}II. (Borel's theorem). \emph{If a compact closed set is contained in the sum of a sequence of regions, then it is already contained in a sum of finitely many regions of that sequence.}

Let \(A\) be compact and closed, and let
\[A\subseteqq S=\gS(G_1,G_2,\ldots).\]
The assertion is that we already have, for some \(n\) (and of course for all subsequent ones),
\[A\subseteqq S_n=\gS(G_1,G_2,\ldots,G_n).\]
If we put
\[B_n=\gD(A,S_n),\quad A_n=A-B_n,\]
then
\[S_1\subseteqq S_2\subseteqq\ldots,\quad B_1\subseteqq B_2\subseteqq\ldots,\quad A_1\supseteqq A_2\supseteqq\ldots,\]
and moreover
\[\gS(S_1,S_2,\ldots)=\gS(G_1,G_2,\ldots)=S.\]
Intersecting with \(A\) gives
\[\gS(B_1,B_2,\ldots)=\gD(A,S)=A,\]
so
\[\gD(A_1,A_2,\ldots)=A-\gS(B_1,B_2,\ldots)=0.\]

Now each \(G_n\) and \(S_n\) is a region, \(E-S_n\) is closed, and \(A_n=\gD(A,E-S_n)\) is closed and compact. If we had \(A_n\supset 0\) for all indices, then by the preceding theorem their intersection too would have to be \(\supset 0\), but it is not. So there must be an \(n\) for which \(A_n=0\), and then \(A=B_n\), \(A=\gD(A,S_n)\), hence \(A\subseteqq S_n\).

A kind of converse holds for this theorem, but here we must begin by speaking of an arbitrary system or complex of regions rather than a sequence; both theorems will be sharpened in the next chapter.

III. (Converse of Borel's theorem). \emph{If for every system of regions whose sum contains the set \(A\), a sum of finitely many regions of that system already contains \(A\), then \(A\) is compact and closed.}

Let us first assume that \(A\) is not compact, so that it has a divergent subset \(B\). For every point \(a\) of \(A\), since it is not an accumulation point of \(B\), there is then a neighborhood \(U_a\) containing only finitely many points of \(B\) (perhaps none). The sum of all these neighborhoods (regions) \(U_a\) contains \(A\), but a sum of finitely many of them does not, since it contains only finitely many points of \(B\). This contradicts the assumption about \(A\), so \(A\) must be compact.

Second, suppose that \(A\) is not closed, so that it has an accumulation point \(x\) \NFolio{232}not belonging to \(A\). By the neighborhood axiom (D), for each point \(a\) of \(A\) there is a neighborhood \(U_a\) and a corresponding neighborhood of \(x\), depending on \(a\), that has no point in common with \(U_a\), so that \(x\) is not an \(\alpha\)-point of \(U_a\). By \Go{en-K7-3}{§ 3}, (8), \(x\) is not an \(\alpha\)-point of a sum of finitely many \(U_a\) either; such a sum therefore cannot contain \(A\), since \(x\) was supposed to be an accumulation point of \(A\). But the sum of all the \(U_a\) does contain \(A\). This contradicts the assumption about \(A\), so \(A\) is closed.

We now carry over two main concepts of elementary analysis to the theory of point sets, the concepts of limit and convergence.

\emph{The point \(x\) is called a limit of the infinite set \(A\) if every neighborhood \(U_x\) contains almost all the points} (that is, all but at most finitely many) \emph{of the set \(A\).}

The concept of a limit is thus a stronger form of the concept of an accumulation point; if \(x\) is a limit of \(A\), it is certainly a \(\beta\)-point of \(A\). In fact it is the only \(\beta\)-point of \(A\); for if \(y\neq x\) and by axiom (D) we choose \(U_x\) and \(U_y\) disjoint, then \(U_x\) contains almost all the points of \(A\), so \(U_y\) contains only finitely many of them (possibly none), and \(y\) is not an accumulation point of \(A\). It follows all the more that \(x\) is the only limit of \(A\). A set \(A\) thus has either a single limit \(x\) or none at all; in the first case we call it \emph{convergent} (it converges to \(x\)) and write
\[x=\lim A.\]
This entails the equation \(\{x\}=A_\beta\); conversely, however, a set with a single accumulation point need not be convergent (cf. Theorem IV), as, for example, on the straight line, the set of points \(1,\penalty300 2,\penalty300 \frac{1}{2},\penalty300 3,\penalty300 \frac{1}{3},\penalty300 \ldots.\)

By definition, \(x=\lim A\) is also a limit of every infinite subset \(A'\) of \(A\), so it is a point of \(A_\beta'\) or \(A_\alpha'\). Conversely, a point that is an \(\alpha\)-point (or a \(\beta\)-point) of every infinite subset \(A'\) of the infinite set \(A\) is a limit of \(A\); for if there were a \(U_x\) that did not contain almost all the points of \(A\), then \(A'=A-\gD(A,U_x)\) would be infinite and would not have \(x\) as an \(\alpha\)-point. The concept of a limit can thus also be reduced to the fundamental concept of an \(\alpha\)-point (cf. the end of \Go{en-K7-3}{§ 3}).

As we have just seen, a convergent set is compact, for every infinite subset has an accumulation point. Conversely, a compact set with a single accumulation point is convergent. For if \(A\) is compact, \(x\) is its only accumulation point, and \(U_x\) is a neighborhood, then \(A'=\gD(A,E-U_x)\) can only be finite; otherwise \(A'\) would have an accumulation point \(y\) that would have to be \NFolio{233}different from \(x\), since \(x\) is not even an \(\alpha\)-point of \(A'\). So \(U_x\) contains almost all the points of \(A\); \(x=\lim A\). We have thus \emph{proved} the identity of \emph{convergent sets} and \emph{compact sets with a single accumulation point}, or the following theorem:

IV. \emph{A convergent set \(A\) is compact and has a single accumulation point \(x=\lim A\). A compact set \(A\) with a single accumulation point \(x\) is convergent, and \(x=\lim A\).}

\UnitStart{K7-5}{2}{§ 5. Sequences of Points and of Sets}{0}
\SecTitle{§ 5. Sequences of Points and of Sets.}
A countable point set is not to be confused with a \emph{sequence of points}
\[\mathfrak{A}=(a_1,a_2,\ldots,a_n,\ldots),\]
that is, a complex of points whose argument is the set of natural numbers. Two points with different indices need not be distinct; the \emph{set} \(A\) of distinct points of the sequence \(\mathfrak{A}\) is finite or countable.

The concepts developed so far carry over directly from sets to sequences. We call \(x\) an \(\alpha\)-point of \(\mathfrak{A}\) if every neighborhood \(U_x\) contains at least one point of the sequence; a \(\beta\)-point or accumulation point if every neighborhood \(U_x\) contains infinitely many points of the sequence (that is, points corresponding to infinitely many indices).\Fn{If we wanted to treat complexes of points with an arbitrary argument in the same way, we would have to consider \(\gamma\)-points as well, which do not occur for sequences.} Let the sets of \(\alpha\)- and \(\beta\)-points be \(\mathfrak{A}_\alpha\), \(\mathfrak{A}_\beta\); obviously
\[\mathfrak{A}_\alpha=A_\alpha,\quad \mathfrak{A}_\beta\supseteqq A_\beta,\]
for an accumulation point of the set is also an accumulation point of the sequence, but not conversely. The sequence \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\), which consists entirely of equal points, has the point \(a\) as an accumulation point; the corresponding set \(\{a\}\) has none.

We call \(x\) a limit of the sequence \(\mathfrak{A}\) if every neighborhood \(U_x\) contains almost all the points of the sequence (all the points of a remainder sequence \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\)). A sequence has at most one limit; if it has one, it is called convergent and we again write \(x=\lim\mathfrak{A}\), and in this case also \(x=\lim a_n\) or, if there is a risk of misunderstanding, more precisely \(x=\lim_n a_n\). The sequence \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\) converges to \(a\). Every subsequence of a convergent sequence converges to the same limit. If the \NFolio{234}set \(A\) associated with a convergent sequence \(\mathfrak{A}\) is infinite, then \(A\) is a convergent set and \(\lim A=\lim\mathfrak{A}\). Conversely, if we write a convergent countable\Fn{From our standpoint so far it does not yet follow that a convergent set is always countable (cf. \Go{en-K8-2}{Chap. VIII, § 2}, I).} set \(A\) in the form of a sequence \(\mathfrak{A}\) by putting its points in one-to-one correspondence with the natural numbers, then \(\mathfrak{A}\) is a convergent sequence and \(\lim\mathfrak{A}=\lim A\). A sequence without an accumulation point is called divergent, and a sequence without a divergent subsequence compact. Compact sequences with a single accumulation point are convergent and vice versa. A set is compact if and only if all sequences formed from its points are compact or have at least one accumulation point.

To give an application of the last remark, we show that in a metric space, \emph{if \(A\) is compact, then so is \(A_\alpha\)}. Choose an arbitrary sequence of points \(x_n\) from \(A_\alpha\) and for each \(x_n\) find a point \(a_n\) in \(A\) at a distance \(\overline{a_nx_n}<\frac{1}{n}\). Since \(A\) is compact, the sequence of the \(a_n\) has at least one accumulation point \(x\); for a given positive \(\varrho\) we therefore have \(\overline{xa_n}<\varrho\), \(\overline{xx_n}<\varrho+\frac{1}{n}\) for infinitely many indices, and so we still have \(\overline{xx_n}<2\varrho\) for infinitely many. The sequence of the \(x_n\) has an accumulation point \(x\).

In a metric space the relation \(x=\lim a_n\) means that for every positive number \(\varrho\) almost all the distances \(\overline{xa_n}\) are less than \(\varrho\), or, in other words, that in the ordinary sense of convergence of sequences of numbers we have
\[\lim\overline{xa_n}=0.\]
Further, for another point \(y\) the triangle axiom gives
\[\begin{gathered}\overline{xy}-\overline{xa_n}\leqq\overline{ya_n}\leqq\overline{xy}+\overline{xa_n}:\\ \lim\overline{ya_n}=\overline{yx},\end{gathered}\]
and similarly, for two convergent sequences \(\lim a_n=x\), \(\lim b_n=y\), we have
\[\lim\overline{a_nb_n}=\overline{xy}.\]

Let us now consider a \emph{sequence of sets} \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_n,\penalty300 \ldots\) and first recall the concepts in \Go{en-K1-9}{Chap. I, § 9}, where all that mattered was membership of elements in sets. There we defined as the \emph{lower limit}
\[L=\Liminf A_n\tag{I}\]
the set of points that belong to \emph{almost all} the \(A_n\), and as the \emph{upper limit}
\[M=\Limsup A_n\tag{II}\]
\NFolio{235}the set of points that belong to \emph{infinitely many} of the \(A_n\). We must also give the representation of these sets once again here in a slightly different form.

Take
\[\begin{aligned}P&=\{p_1,p_2,\ldots\}\text{ a set of almost all the natural numbers,}\\ Q&=\{q_1,q_2,\ldots\}\text{ a set of infinitely many natural numbers,}\end{aligned}\]
and put
\[\begin{gathered}S_P=\gS_n^P A_n,\quad D_P=\gD_n^P A_n,\\ S_Q=\gS_n^Q A_n,\quad D_Q=\gD_n^Q A_n.\end{gathered}\]
It then follows from the definition that
\[L=\gS D_P,\quad M=\gS D_Q\tag{1}\]
(the sums are taken over all \(P\) and all \(Q\), respectively). We get two further formulas by duality, that is, by passing to the complements. \(L\) is the set of points that belong to only finitely many complements \(E-A_n\), so \(E-L\) is the set of those that belong to infinitely many \(E-A_n\), or
\[E-\Liminf A_n=\Limsup(E-A_n),\]
and similarly
\[E-\Limsup A_n=\Liminf(E-A_n).\]
If we represent these sets by (1) and take the complements again, we get
\[L=\gD S_Q,\quad M=\gD S_P\tag{2}\]
(the intersections are taken over all \(Q\) and all \(P\), respectively). At the time we derived only the first formula in (1) and the second in (2), since these require forming sums and intersections of only countably many sets, and it is enough, moreover, to consider just the remainder sequences \(n,\penalty300 n+1,\penalty300 n+2,\penalty300 \ldots\) instead of all the \(P\).

From our present topological standpoint there is now plenty of room to define new sets from the given sequence of sets. For example, we might consider the points that are \(\alpha\)-points of almost all the sets; their set is \(\Liminf A_{n\alpha}\) and is not the same as the set of \(\alpha\)-points of \(\Liminf A_n\), that is, as \(L_\alpha\). We can repeat similar constructions with \(\Limsup\) and with \(\beta\)-points, \(\gamma\)-points, interior points, and so on. Of all these sets the following four seem to be of particular importance.

\NFolio{236}Let \(x\) be a point such that every neighborhood \(U_x\) has points in common with almost all the sets \(A_n\). The set of these points \(x\),
\[\bar{L}=\overline{\Lim}\inf A_n,\tag{III}\]
is called the \emph{lower closed limit} of the sequence of sets.

Let \(x\) be a point such that every neighborhood \(U_x\) has points in common with infinitely many sets \(A_n\). The set of these points \(x\),
\[\bar{M}=\overline{\Lim}\sup A_n,\tag{IV}\]
is called the \emph{upper closed limit} of the sequence of sets.

Let \(x\) be a point with a neighborhood \(U_x\) that is contained in almost all the sets \(A_n\). The set of these points \(x\),
\[\underline{L}=\underline{\Lim}\inf A_n,\tag{V}\]
is called the \emph{lower limit region} of the sequence of sets.

Let \(x\) be a point with a neighborhood \(U_x\) that is contained in infinitely many sets \(A_n\). The set of these points \(x\),
\[\underline{M}=\underline{\Lim}\sup A_n,\tag{VI}\]
is called the \emph{upper limit region} of the sequence of sets.

That the sets (III) and (IV) are indeed closed and the sets (V) and (VI) are regions follows both from a simple argument and from the representation given below.

We have here, then, six formations of limits in all. It follows immediately from the definitions that
\[L\subseteqq M,\quad \bar{L}\subseteqq\bar{M},\quad \underline{L}\subseteqq\underline{M}.\]
If the corresponding lower and upper limits are equal, we call this set simply the limit, thus
\[\begin{gathered}L=M=\Lim A_n,\\ \bar{L}=\bar{M}=\overline{\Lim}A_n,\\ \underline{L}=\underline{M}=\underline{\Lim}A_n,\end{gathered}\]
that is, the limit, closed limit, and limit region of the sequence of sets, respectively.

Further, again as an immediate consequence of the definition,
\[\underline{L}\subseteqq L\subseteqq\bar{L},\quad \underline{M}\subseteqq M\subseteqq\bar{M};\]
in both cases the limit region is the smallest set, the closed limit the largest, and the limit lies between them. Since the underlined sets are regions and the overlined ones are closed, we have more precisely
\[\begin{gathered}\underline{L}\subseteqq L_i\subseteqq L\subseteqq L_\alpha\subseteqq\bar{L},\\ \underline{M}\subseteqq M_i\subseteqq M\subseteqq M_\alpha\subseteqq\bar{M},\end{gathered}\]
though \(\underline{L}=L_i\), and so on, need not hold.

\NFolio{237}Changing, omitting, or adding finitely many sets has no effect on the limit sets. If we take a subsequence \(A_{n_1},A_{n_2},\ldots\) of the sequence of sets and denote its six limits by appending the index 1, it follows at once that
\[\begin{gathered}L\subseteqq L_1\subseteqq M_1\subseteqq M,\\ \bar{L}\subseteqq\overline{L_1}\subseteqq\overline{M_1}\subseteqq\bar{M},\\ \underline{L}\subseteqq\underline{L}_1\subseteqq\underline{M}_1\subseteqq\underline{M},\end{gathered}\]
which shows that the existence of \(\Lim\), \(\overline{\Lim}\), or \(\underline{\Lim}\) for the whole sequence entails the existence of the same limit for the subsequence.

In representing the four new limits, we start with the limit regions. A point \(x\) of the set \(\underline{L}\) is obviously an interior point of one of the intersections \(D_P\) of almost all the \(A_n\)\Fn{It is not enough here that it be an interior point of almost all the \(A_n\).}, hence a point of \(D_{Pi}\), and conversely; similarly, \(\underline{M}\) is the set of interior points of the intersections \(D_Q\) of infinitely many of the \(A_n\). Thus
\[\underline{L}=\gS D_{Pi},\quad \underline{M}=\gS D_{Qi}.\tag{3}\]
We get the other two sets by taking complements again. If \(x\) is a point of \(\bar{L}\), then every neighborhood \(U_x\) is contained in only finitely many complements \(E-A_n\); a point \(y\) of \(E-\bar{L}\) thus has a neighborhood \(U_y\) contained in infinitely many \(E-A_n\), that is, \(E-\bar{L}\) is the upper limit region of the sets \(E-A_n\). For a point \(x\) of \(\bar{M}\), every neighborhood \(U_x\) has points in common with infinitely many \(A_n\); for a point \(y\) of \(E-\bar{M}\), then, there is a neighborhood \(U_y\) that has points in common with only finitely many \(A_n\) and so is contained in almost all the \(E-A_n\): \(E-\bar{M}\) is the lower limit region of the sets \(E-A_n\). So
\[\begin{gathered}E-\overline{\Lim}\inf A_n=\underline{\Lim}\sup(E-A_n),\\ E-\overline{\Lim}\sup A_n=\underline{\Lim}\inf(E-A_n).\end{gathered}\]
If we represent the sets on the right by (3) and take complements (in doing so, by \Go{en-K7-3}{§ 3}, besides making the other interchanges, we must replace the set of interior points by the set of \(\alpha\)-points), we get
\[\bar{L}=\gD S_{Q\alpha},\quad \bar{M}=\gD S_{P\alpha}.\tag{4}\]
These representations give us some of the facts already stated, for example, that the sets (3), as sums of regions, are again regions, and the sets (4), as intersections of closed sets, are again \NFolio{238}closed, and so on. The sums and intersections taken over \(P\) (where we can again restrict ourselves to remainder sequences) involve only countably many sets, while those taken over \(Q\) involve uncountably many; in this respect, then, the sets \(\underline{L}\) and \(\bar{M}\) are simpler than the other two.

It also follows from formulas (3), (4), or directly from the definition, that the sets \(A_n\) may be replaced, when forming the limit regions, by the largest regions \(A_{ni}\) they contain, and, when forming the closed limits, by the smallest closed sets \(A_{n\alpha}\) that contain them. For with
\[D=\gD(A_1,A_2,\ldots),\quad \Delta=\gD(A_{1i},A_{2i},\ldots),\]
we have \(D_i\subseteqq\Delta\subseteqq D\), hence \(D_i=\Delta_i\), so in (3) \(D_{Pi}\) and \(D_{Qi}\) are unchanged when the \(A_n\) are replaced by the \(A_{ni}\); further, with
\[S=\gS(A_1,A_2,\ldots),\quad \Sigma=\gS(A_{1\alpha},A_{2\alpha},\ldots),\]
we have \(S_\alpha\supseteqq\Sigma\supseteqq S\) and \(S_\alpha=\Sigma_\alpha\), from which the corresponding result for (4) follows. In forming the limit regions, each set \(A_n\) can be replaced by a set with the same interior points, and in forming the closed limits, by a set with the same \(\alpha\)-points.

\emph{Examples}.

(\(\alpha\)) For the sequence \(A,\penalty300 B,\penalty300 A,\penalty300 B,\penalty300 \ldots\) we always have \(S_P=\gS(A,B)\), \(D_P=\gD(A,B)\), whereas \(S_Q=\gS(A,B)\) or \(A\) or \(B\), and \(D_Q=\gD(A,B)\) or \(A\) or \(B\) are all possible. By (1) we have
\[L=\gD(A,B),\quad M=\gS\left(\gD(A,B),A,B\right)=\gS(A,B),\]
and by (2),
\[L=\gD\left(\gS(A,B),A,B\right)=\gD(A,B),\quad M=\gS(A,B);\]
by (3),
\[\begin{aligned}\underline{L}&=\gD(A,B)_i=\gD(A_i,B_i),\\ \underline{M}&=\gS\left(\gD(A,B)_i,A_i,B_i\right)=\gS(A_i,B_i),\end{aligned}\]
and by (4),
\[\begin{aligned}\bar{L}&=\gD\left(\gS(A,B)_\alpha,A_\alpha,B_\alpha\right)=\gD(A_\alpha,B_\alpha),\\ \bar{M}&=\gS(A,B)_\alpha=\gS(A_\alpha,B_\alpha).\end{aligned}\]
Thus
\[\begin{gathered}L=\gD(A,B),\quad M=\gS(A,B),\\ \underline{L}=\gD(A_i,B_i),\quad \underline{M}=\gS(A_i,B_i),\\ \bar{L}=\gD(A_\alpha,B_\alpha),\quad \bar{M}=\gS(A_\alpha,B_\alpha).\end{gathered}\]
Here we do have \(\underline{L}=L_i\), \(\bar{M}=M_\alpha\), but in general only \(\underline{M}\subseteqq M_i\), \(\bar{L}\supseteqq L_\alpha\).

For \(A=B\), when all the sets are thus identical, we have
\[L=M=A,\quad \underline{L}=\underline{M}=A_i,\quad \bar{L}=\bar{M}=A_\alpha.\]
\NFolio{239}Here we have given the representation by formulas (1)--(4) in detail; in the following examples we leave it, or the derivation of the limit sets from the definition, to the reader.

(\(\beta\)) Let the \(A_n\) form a descending sequence: \(A_1\supseteqq A_2\supseteqq\cdots\). Then
\[\begin{aligned}&L=M=\gD(A_1,A_2,\ldots)=D,\\ &\underline{L}=\underline{M}=D_i,\\ &\bar{L}=\bar{M}=\gD(A_{1\alpha},A_{2\alpha},\ldots)\supseteqq D_\alpha.\end{aligned}\]

(\(\gamma\)) Let the \(A_n\) form an ascending sequence: \(A_1\subseteqq A_2\subseteqq\cdots\). Then
\[\begin{aligned}&L=M=\gS(A_1,A_2,\ldots)=S,\\ &\underline{L}=\underline{M}=\gS(A_{1i},A_{2i},\ldots)\subseteqq S_i,\\ &\bar{L}=\bar{M}=S_\alpha.\end{aligned}\]

(\(\delta\)) If the \(A_n\) are pairwise disjoint, we have in any case
\[L=M=\underline{L}=\underline{M}=0.\]

(\(\varepsilon\)) Let \(A=\{a_1,a_2,\ldots\}\) be a countable set, and let \(A_n=\{a_n\}\) consist of the single point \(a_n\). Then \(\bar{M}=A_\beta\), whereas \(\bar{L}=\lim A\) or \(=0\), depending on whether the set \(A\) is convergent or not. The closed limit \(\bar{L}=\bar{M}\) exists if and only if the set \(A\) is convergent or divergent.

If instead we put \(A_n=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\}\), then \(\bar{L}=\bar{M}=A_\alpha\). Thus every closed set in which a countable set is dense (\Go{en-K7-8}{§ 8}) can be represented as the closed limit of finite sets.

Third, if we put \(A_n=\{a_n,a_{n+1},\ldots\}\), then \(\bar{L}=\bar{M}=A_\beta\).

To these examples of a general kind we add a few special ones.

(\(\zeta\)) In the Euclidean plane let \(A_n\) be the straight line \(x=\frac{1}{n}\); then \(\bar{L}=\bar{M}\) is the ordinate axis \(x=0\). For the sequence of straight lines \(x=1,\penalty300 2,\penalty300 \frac{1}{2},\penalty300 3,\penalty300 \frac{1}{3},\penalty300 \ldots\) we have \(\bar{L}=0\), and \(\bar{M}\) is the ordinate axis.

(\(\eta\)) Let \(A_n\) be the broken line \(ac_nb\) joining the points with rectangular coordinates \((-1,0)\), \((0,n)\), \((1,0)\). \(\bar{L}=\bar{M}\) consists of the two half-lines \(x=\pm1\), \(y\geqq0\).

\Figs{\HF{4}}
\UnitStart{K7-6}{2}{§ 6. Relative Concepts}{0}
\NFolio{240}\SecTitle{§ 6. Relative Concepts.}
The set \(A\) is called \emph{closed} \emph{in} \(M\) (relatively closed) if it is \emph{the intersection of \(M\) with a closed set \(F\)}:
\[A=\gD(M,F).\tag{1}\]
For this the condition
\[A=\gD(M,A_\alpha)\tag{2}\]
is necessary and sufficient. For (1) implies
\[\begin{gathered}A\subseteqq F,\quad A_\alpha\subseteqq F_\alpha=F,\\ A=\gD(A,A_\alpha)=\gD(M,F,A_\alpha)=\gD(M,A_\alpha),\end{gathered}\]
and from (2) it follows that \(A\) is the intersection of \(M\) with a closed set \(A_\alpha\).

Condition (2) is equivalent to
\[A\supseteqq\gD(M,A_\beta)\]
if we assume that \(A\) is a subset of \(M\), and says this: the subset \(A\) of \(M\) is closed in \(M\) if and only if \(A\) contains all its accumulation points that belong to \(M\), or if \(M-A\) contains no accumulation point of \(A\).

The following theorems are immediately evident:

\emph{The sum of finitely many sets closed in \(M\), and the intersection of arbitrarily many, are again closed in \(M\).}

Every set is closed in itself. If \(A\) is closed in \(B\) and \(B\) in \(C\), then \(A\) is closed in \(C\) as well. If \(A\subseteqq B\subseteqq C\) and \(A\) is closed in \(C\), then it is also closed in \(B\). If \(A\) is closed in \(B\) and \(B\) is closed (absolutely, that is, in \(E\)), then \(A\) is closed as well. If \(A\subseteqq B\) and \(A\) is closed, then \(A\) is also closed in \(B\).

\emph{The kernel of any set \(M\) is closed in \(M\).}

For if \(M=M_k+M_s\), with \(M_k\) the kernel or the largest subset of \(M\) dense in itself, then \(M-M_k=M_s\) cannot contain an accumulation point \(h\) of \(M_k\), since otherwise \(M_k+\{h\}\) would be dense in itself and \(\supset M_k\).

The kernel of a closed set is therefore itself closed and at the same time dense in itself, so:

\emph{The kernel of every closed set is perfect.}

The set \(B\) is called a \emph{relative region} of \(M\) if it is \emph{the intersection of \(M\) with a region} \(G\):
\[B=\gD(M,G).\tag{3}\]
Then \(F=E-G\) is closed, \(A=M-B=\gD(M,F)\) is closed in \(M\), and vice versa; that is, relative regions of \(M\) and \NFolio{241}sets closed in \(M\) are complements of one another (in \(M\)). Theorems for relative regions correspond to those for relatively closed sets, for example:

\emph{The intersection of finitely many relative regions of \(M\), and the sum of arbitrarily many, are again relative regions of \(M\).}

For the relative region (3), besides the general formulas for intersections in \Go{en-K7-3}{§ 3}, (7), we have the following:
\[B_\alpha\supseteqq\gD(M_\alpha,G),\quad B_\beta\supseteqq\gD(M_\beta,G),\quad B_\gamma\supseteqq\gD(M_\gamma,G).\tag{4}\]
For if \(A=\gD(M,F)\) is the complement of \(B\) in \(M\), so that
\[M=A+B,\quad E=F+G,\]
with \(G\) a region and \(F\) closed, then, since \(F=F_\alpha\supseteqq F_\beta\supseteqq F_\gamma\), we have
\[A_\alpha\subseteqq\gD(M_\alpha,F_\alpha)=\gD(M_\alpha,F),\]
and similarly:
\[A_\alpha\subseteqq\gD(M_\alpha,F),\quad A_\beta\subseteqq\gD(M_\beta,F),\quad A_\gamma\subseteqq\gD(M_\gamma,F).\]
The formulas (4) follow by a line of reasoning we have used several times already: a point of \(\gD(M_\alpha,G)\) is a point of \(M_\alpha=\gS(A_\alpha,B_\alpha)\) but not a point of \(A_\alpha\), since otherwise it would be a point of \(\gD(M_\alpha,F)\); hence it is a point of \(B_\alpha\), which proves the first formula (4).

\emph{A relative region of a set dense in itself is again dense in itself.}\Fn{In Euclidean space, regions are dense in themselves; however, the intersection of two sets dense in themselves need not in general be a set dense in itself.} For from \(M_\beta\supseteqq M\) we get \(B_\beta\supseteqq B\) by (4).

We can take a somewhat more systematic view of the concepts of a relative region and a relatively closed set by developing a whole \emph{theory of relativity} that takes as its underlying space not the set \(E\) but a subset of it.

Once we have a set \(E\) with a system of subsets (neighborhoods) \(U_x\) satisfying the four neighborhood axioms, the corresponding sets \(A_\alpha\), \(A_i\), and so on are defined for an arbitrary set \(A\subseteqq E\). If \(A\) is also a subset of another set \(M\), for whose points \(y\) a system of neighborhoods \(V_y\) satisfying the same axioms is given, then we get a new system of sets \(A_{(\alpha)}\), \(A_{(i)}\), and so on, and a new theory identical in form with the first, in which all the theorems of the original remain formally correct but can take on quite a different meaning. For example, the sum of regions is still a region, but a set can be a region in the first system and not in the \NFolio{242}second, namely when \(A=A_i\neq A_{(i)}\). Such considerations become necessary, for example, when we want to treat a plane point set at the same time as a point set in space.

The most important case is when, given a set \(E\) and specified neighborhoods \(U_x\), \(M\) is a \emph{subset} of \(E\) and the new neighborhoods are defined as the \emph{corresponding subsets} of the old ones; we thus assign to each point \(y\) of \(M\) the neighborhoods
\[V_y=\gD(U_y,M),\tag{5}\]
which evidently satisfy the four neighborhood axioms. If, for example, \(E\) is a metric space, then \(V_y\) is the neighborhood with the same radius \(\varrho\) as \(U_y\), namely the set of points of \(M\) whose distance from \(y\) is less than \(\varrho\).

Once the neighborhoods are fixed in this way, everything else depends only on the set \(M\), and to each such (nonvanishing) set \(M\) there corresponds a \emph{theory of relativity} in which \(M\) has taken over the role of the ambient space in place of \(E\). Thus, if \(A\) is a subset of \(M\), we call a point \(y\) of \(M\) a relative \(\alpha\)-, \(\beta\)-, or \(\gamma\)-point of \(A\) if every relative neighborhood \(V_y\) contains at least one, infinitely many, or uncountably many points of \(A\), respectively, or if
\[\gD(V_y,A)=\gD(U_y,M,A)=\gD(U_y,A)\]
is always nonempty, infinite, or uncountable, respectively. This means that \(y\) is an absolute \(\alpha\)-, \(\beta\)-, or \(\gamma\)-point of \(A\) (belonging to \(M\)), and for the sets of these points we thus have simply
\[A_{(\alpha)}=\gD(A_\alpha,M),\quad A_{(\beta)}=\gD(A_\beta,M),\quad A_{(\gamma)}=\gD(A_\gamma,M).\tag{6}\]
If we accordingly call \(A\) relatively closed, or closed in \(M\), when \(A=A_{(\alpha)}\), this agrees with our initial definition.

The set of relative accumulation points of \(A\) belonging to \(A\) is
\[A_{(h)}=\gD(A,A_{(\beta)})=\gD(A,M,A_\beta)=\gD(A,A_\beta)=A_h,\]
and so is independent of \(M\) and equal to the set of absolute accumulation points of \(A\) belonging to \(A\); we can also say that \(A_h\) is the relative derived set of \(A\) with respect to \(A\) itself. Accordingly, the definition of sets dense in themselves (\(A=A_h\)) is likewise independent of the ambient space \(M\), and hence so are the kernel \(A_k\) and the sets \(A_j\) and \(A_s\).

The point \(y\) of \(M\) is called a relative interior point of \(A\) if there is a neighborhood \(V_y\subseteqq A\). We find the set \(A_{(i)}\) of relative \NFolio{243}interior points by taking complements in the relative setting as follows. If we put
\[M=A+B,\quad E=A'+B,\]
so that
\[A'=A+(E-M),\]
then
\[A_{(i)}=M-B_{(\alpha)}=\gD(E-B_\alpha,M)=\gD(A_i',M).\tag{7}\]
Since \(A'\supseteqq A\), we have \(A_{(i)}\supseteqq\gD(A_i,M)\), so in general \(A_{(i)}\) is not the set of absolute interior points of \(A\) belonging to \(M\), but is larger; even absolute border points can become relative interior points.

If we call \(A\) a relative region of \(M\) when \(A=A_{(i)}\), so that the complement \(B=B_{(\alpha)}\) is closed in \(M\), this agrees with the definition given earlier.

We leave it to the reader to carry over the remaining concepts to the relative setting. For example, we will call \(A\) \emph{compact} \emph{in} \(M\) if every infinite subset of \(A\) has an accumulation point in \(M\) (so compact without qualification \(=\) compact in \(E\)); a set closed in \(M\) and compact in \(M\) is \emph{compact in itself} (for the converse cf. \Go{en-K8-2}{Chap. VIII, § 2}).

In the particular case where \(M=E_m\) is a Euclidean space of \(m\) dimensions contained in a Euclidean space \(E=E_n\) of \(n\) dimensions (\(n>m\)), if we take the usual definition of \(U_x\) (the interior of an \(n\)-dimensional ball of radius \(\varrho\)), then by (5) \(V_y\) also takes on its usual meaning (the interior of an \(m\)-dimensional ball of radius \(\varrho\)). The (absolute) theory of point sets in \(E_m\) then becomes, when we now consider these point sets as point sets in \(E_n\), the theory of relativity with respect to \(E_m\); what we call a closed set or a region from the \(m\)-dimensional standpoint is, from the \(n\)-dimensional standpoint, a set closed in \(E_m\) or a relative region of \(E_m\). There is also a special feature here: \(E_m\) is closed (in \(E_n\)), so for \(A\subseteqq E_m\) we have \(A_\alpha\subseteqq E_m\) as well, and hence by (6)
\[A_{(\alpha)}=A_\alpha,\quad A_{(\beta)}=A_\beta,\quad A_{(\gamma)}=A_\gamma.\]

In the present case, then, these sets do not depend on the space in which we consider \(A\); a set closed in \(E_m\) is also closed absolutely (in \(E_n\)). Not so for \(A_{(i)}\), which in general remains distinct from \(A_i=0\), a difference explained by formula (7), or for the definition of a region, which thus depends on the surrounding space; a subset \(A\) of \(E_m\) different from 0 is never a region in \(E_n\), but can be one in \(E_m\) (if \(E_m-A\) is closed; \(E_n-A\) is not closed).

\UnitStart{K7-7}{2}{§ 7. Connectedness}{0}
\NFolio{244}\SecTitle{§ 7. Connectedness.}
We define\Fn{There are various definitions of connectedness in use; the one given in the text coincides with none of them, but seems to us the most natural and the most general.}:

\emph{A nonempty set \(A\) is called connected if it cannot be split into two disjoint, nonempty subsets closed in \(A\).}

Thus to prove that a set \(A\) is connected, we must show that in every decomposition \(A=A_1+A_2\), where \(A_1\) and \(A_2\) are closed in \(A\), one of these subsets must vanish.

Since \(A_1\) is a relative region as the complement of \(A_2\), and likewise \(A_2\) as the complement of \(A_1\), we can also say: a set is called connected if it cannot be split into two (disjoint, nonempty) \emph{relative regions}.

In particular, a closed set is connected if it cannot be split into two closed sets, and a region is connected if it cannot be split into two regions.

In keeping with the definition, we regard a set containing only one point as connected.

We derive a few simple theorems, some of which state sufficient but not necessary conditions for connectedness. We will make repeated use of the observation that a decomposition
\[A=\gD(A,F_1)+\gD(A,F_2)=A_1+A_2\]
into two relatively closed sets induces, for every subset \(B\) of \(A\), a corresponding decomposition
\[\begin{aligned}B&=\gD(B,A_1)+\gD(B,A_2)\\ &=\gD(B,F_1)+\gD(B,F_2)=B_1+B_2\end{aligned}\]
into two relatively closed sets.

I. \emph{If any two points of \(A\) belong to a connected subset of \(A\), then \(A\) itself is connected.}

Suppose that \(A\) is not connected, so that \(A=A_1+A_2\) is a decomposition into two nonvanishing, relatively closed summands. If \(x_1\), \(x_2\) are any two points of \(A_1\), \(A_2\), respectively, then they belong to a connected subset \(B\) of \(A\); on the other hand, that decomposition of \(A\) gives a decomposition \(B=B_1+B_2\), where \(B_1\) and \(B_2\) are closed in \(B\) and nonempty (because they contain the points \(x_1\), \(x_2\)). But this contradicts \NFolio{245}the connectedness of \(B\); so we must reject the assumption that \(A\) is not connected.

\KlA
We will see later that, for example, a straight line segment is connected; it follows that every \emph{convex} set \(A\), that is, one in which any two points can be joined by a line segment belonging to \(A\), is connected, for example, the whole plane, the interior of a circle, and the like.

\KlE
II. \emph{The sum of two connected sets that have at least one point in common is itself connected.}

We can take the sets in the form \(A+D\), \(B+D\), where \(D\) is their nonempty intersection and \(A\), \(B\), \(D\) are pairwise disjoint; their sum is then
\[S=A+B+D.\]
Let \(S=S_1+S_2\) be a decomposition into two relatively closed sets, and let \(A=A_1+A_2\), \(B=B_1+B_2\), \(D=D_1+D_2\) be the corresponding decompositions. Then \(A_1+D_1\) and \(A_2+D_2\) are closed in \(A+D\), and since \(A+D=(A_1+D_1)+(A_2+D_2)\) was assumed to be connected, one of these summands must be zero, say \(A_1+D_1=0\), so \(A_1=D_1=0\). Since \(D\supset0\), we then have \(D_2\supset0\), and since one of the sets \(B_1+D_1\), \(B_2+D_2\) must likewise vanish, we must have \(B_1+D_1=0\), \(B_1=D_1=0\). Then \(S_1=0\), so a decomposition of \(S\) into two relatively closed sets requires one of them to vanish: \(S\) is connected.

III. \emph{The sum of arbitrarily many connected sets, any two of which have at least one point in common, is again connected.}

Let \(S=\gS(A,\penalty300 B,\penalty300 C,\penalty300 \ldots)\). Two points of \(S\) either belong to a summand \(A\), which is a connected set, or belong to two summands \(A\), \(B\), whose sum \(\gS(A,B)\) is also a connected set by II. In either case, then, they belong to a connected subset of \(S\), and by I, \(S\) itself is connected.

If, in particular, \(D=\gD(A,\penalty300 B,\penalty300 C,\penalty300 \ldots)\), the intersection of \emph{all} the connected sets \(A,\penalty300 B,\penalty300 C,\penalty300 \ldots\), is nonempty, then \(S\) is connected.

Let \(A\) be an arbitrary set different from 0. By a \emph{component} of \(A\) we mean a \emph{largest connected subset} of \(A\), that is, one not contained in any other. It is easy to infer from III that such subsets exist. For if \(p\) is a point of \(A\), there are certainly connected subsets that contain \(p\) (if \NFolio{246}no other, then at least the set \(\{p\}\) consisting of \(p\) alone). Let the sum of all the connected subsets containing \(p\) be \(P=A(p)\); then \(P\) is a component, for by III, \(P\) itself is connected, and every connected set \(\supseteqq P\) contains \(p\), so it is a summand of the sum \(P\) and is \(\subseteqq P\), hence \(=P\).

If two components \(P\), \(Q\) have a point in common, then they are identical. For by II their sum \(\gS(P,Q)\) is then also connected and is \(\supseteqq P\); it cannot be \(\supset P\), since otherwise \(P\) would not be a largest connected set, and so \(\gS(P,Q)=P=Q\). A point of \(A\) can therefore belong to at most one component, but by what we have just shown it does in fact belong to one. Accordingly \(A\) breaks up into components in such a way that, if we choose a point \(p\) from each component and these points form the subset \(B=\{p,q,\ldots\}\) of \(A\), then
\[A=\sum_p^B A(p)=A(p)+A(q)+\cdots=P+Q+\cdots.\]
Let us call the cardinality of the set \(B\) the \emph{number of components} of \(A\); it is 1 for a connected set and \(>1\) for a set that is not connected, in which case it can be finite or an aleph. We should bear in mind that the components can also consist of single points; in fact, we do not yet even know whether connected sets with more than one point really exist.

IV. \emph{If \(A\) is connected, then the set \(A_\alpha\) and every set between \(A\) and \(A_\alpha\) are also connected.}

In other words, by adding arbitrarily many accumulation points to a connected set we get another connected set.

Let \(A\subseteqq B\subseteqq A_\alpha\) and \(B=A+H\), so that \(H\) consists of accumulation points of \(A\) not belonging to \(A\). To a decomposition \(B=B_1+B_2\) into two relatively closed sets there correspond the decompositions \(A=A_1+A_2\), \(H=H_1+H_2\). Since the set \(A\) is connected, one of its summands must be zero, say \(A_1=0\), \(A_2=A\), so that
\[B=H_1+(A+H_2).\]
But then we must also have \(H_1=0\), for if \(H_1\supset0\), the set \(A+H_2\) would not be closed in \(B\), since some of its accumulation points would belong not to it but to \(B\). Consequently \(B_1=0\), and \(B\) is connected.

V. \emph{The components of a set \(A\) are closed in \(A\).}

For if \(P\) is a component of \(A\), then \(A-P\) cannot contain an accumulation point \NFolio{247}\(h\) of \(P\), since otherwise \(P+\{h\}\) would be connected by IV, so \(P\) would not be a largest connected subset.\Fn{On the other hand, \(A-P\) need not be closed in \(A\).}

VI. \emph{A connected set that contains more than one point is dense in itself.}

This is equivalent to saying that if \(A\) contains an isolated point \(a\) and also other points, then \(A\) is not connected. If \(U_a\) is a neighborhood that contains no point of \(A\) except \(a\), then
\[A=\gD(A,U_a)+\gD(A,E-U_a)=\{a\}+A_1.\]
Here \(A_1\) is closed in \(A\) because \(E-U_a\) is closed (as the complement of the region \(U_a\)); \(\{a\}\), being finite, is closed, so it is also closed in \(A\). Both sets are \(\supset0\), so \(A\) is not connected. This shows at the same time that \(\{a\}\) by itself is a component of \(A\).

A \emph{closed connected set} consisting of more than one point is \emph{perfect} by VI. The components of a closed set are closed by V, so they are either sets with a single point or perfect.

VII. \emph{If a connected set contains points of both complementary sets \(A\), \(B\) (\(E=A+B\)), then it also contains a point of the boundary \(A_g=B_g\).}

If \(C\) is this connected set, then
\[C=\gD(C,A)+\gD(C,B),\]
and both summands are nonempty. Now if
\[\gD(C,A_g)=\gD(C,A_r)+\gD(C,B_r)=0,\]
then \(\gD(C,A)=\gD(C,A_i)\) and \(\gD(C,B)=\gD(C,B_i)\) would be relative regions of \(C\), so \(C\) would not be connected.

\KlA
In the Euclidean plane every connected set containing more than one point has the cardinality of the continuum. For if \(a\) and \(b\) are two distinct points of \(C\), draw a straight line \(G\) so that \(a\) and \(b\) lie on opposite sides of \(G\); let \(A\) be the half-plane (including \(G\)) in which \(a\) lies, and \(B\) the half-plane (excluding \(G\)) in which \(b\) lies. Then \(A_r=G\), \(B_r=0\), \(A_g=B_g=G\), and so \(C\) must meet \(G\) in at least one point. Since we can draw a set of parallel straight lines of this kind equivalent to the continuum, \(C\) contains (at least and also at most) \(\aleph=2^{\aleph_0}\) points. It follows that every finite or countable set, except for sets consisting of a single \NFolio{248}point, is certainly not connected, and the components of such a set consist of its individual points. We can see how to carry the proof over from the plane to \(n\)-dimensional space \(E_n\); on the straight line \(E_1\), a connected set that contains two points contains every point between them as well.

\Figs{\HF{5}}
In a metric space a connected set that contains two distinct points \(a\), \(b\) also contains, for every positive number \(\varrho<\overline{ab}\), at least one point \(x\) with \(\overline{ax}=\varrho\), so it has at least the cardinality of the continuum. For otherwise it would split into two relative regions, namely the set of its points with \(\overline{ax}<\varrho\) and the set of those with \(\overline{ax}>\varrho\).

\KlE
Let \(A\) be a nonvanishing set and let
\[A=A_1+A_2=B_1+B_2=C_1+C_2=\cdots\]
stand for all decompositions of \(A\) into two disjoint, relatively closed sets (counting \(A+0\) as well). Let a particular point \(p\) belong to \(A_1,\penalty300 B_1,\penalty300 C_1,\penalty300 \ldots\). The set
\[A_p=\gD(A_1,B_1,C_1,\ldots),\]
which is again closed in \(A\), is the set of all points that belong to the same summand as \(p\) in \emph{every} decomposition; we call it the \emph{quasi-component} of \(A\) associated with \(p\).\Fn{A connected set has a single quasi-component, itself.} It is immediately clear that if \(p\) and \(p'\) always belong to the same summand, and so do \(p'\) and \(p''\), then so do \(p\) and \(p''\); hence every point of \(A\) belongs to one and only one quasi-component, and this gives a definite decomposition
\[A=A_p+A_q+\cdots\]
into quasi-components. A connected subset of \(A\) belongs to a single summand in every decomposition, since otherwise it would be split into two relatively closed subsets; in particular, the \emph{component} \(A(p)\) associated with \(p\) is contained in the \emph{quasi-component} \(A_p\) associated with \(p\): \(A(p)\subseteqq A_p\). Several components can, however, combine to form one quasi-component, as an example will show; the number of quasi-components is at most equal to the number of components. If the complement \(A-A_p\) of a quasi-component is closed in \(A\), then \(A_p\) is connected and so is a component; for if \(A_p=B+C\) were a decomposition into two nonvanishing summands closed in \(A_p\) and hence also in \(A\), then \(B\) and \(C+(A-A_p)\) would be closed in \(A\), and two points, one from each of \(B\), \(C\), would belong to different quasi-components. In particular, when the \NFolio{249}number of quasi-components is finite (and thus also when the number of components is finite), the quasi-components coincide with the components. If \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_n\) belong to pairwise distinct quasi-components, then there is a decomposition \(A=A_1+A_2+\cdots+A_n\) into sets that are all relatively closed, with \(p_1\) belonging to \(A_1\), \(\ldots\), \(p_n\) to \(A_n\). For this is true for \(n=2\) and carries over from \(n\) to \(n+1\): if \(p_0\) is an \((n+1)\)th point that belongs, say, to \(A_1\), and \(A=B_0+B_1\) is a decomposition in which \(p_0\) belongs to \(B_0\) and \(p_1\) to \(B_1\), then \(A=\gD(A_1,B_0)+\gD(A_1,B_1)+A_2+\cdots+A_n\) is a corresponding decomposition for \(n+1\).

\KlA
Here is an example in which quasi-components and components are not identical. In the plane let \(R_n\) be the perimeter of the rectangle determined by the straight lines \(x=\pm\frac{n}{n+1}\), \(y=\pm n\) (\(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\)); let \(A\) be the sum of these rectangles together with the two straight lines \(x=\pm1\). The components of \(A\) are the rectangles and the two straight lines taken individually. In a decomposition \(A=A_1+A_2\) into closed sets, one of the summands must contain infinitely many rectangles and their accumulation points, hence \emph{both} straight lines \(x=\pm1\); these therefore belong to \emph{one} quasi-component.

\Figs{\HF{6}}
\KlE
\UnitStart{K7-8}{2}{§ 8. Density}{0}
\SecTitle{§ 8. Density.}
Let us first recall a particular example. The set of rational points of the plane \(E\) penetrates every part of \(E\) so thoroughly that there are rational points in every circle, however small. It behaves in much the same way with respect to the set of irrational points: it has no point in common with that set, to be sure, but presses in everywhere among its points, so that there are always rational points arbitrarily close to an irrational point. This behavior, denoted by the word density, gives rise to the following general definition:

\emph{The set \(A\) is called dense with respect to \(B\) if every neighborhood of a point of \(B\) contains at least one point of \(A\).}

This means that every point of \(B\) is to be an \(\alpha\)-point of \(A\); the condition for \emph{\(A\) to be dense with respect to \(B\)} is therefore
\[A_\alpha\supseteqq B\tag{1}\]
or the obviously equivalent condition
\[A_\alpha\supseteqq B_\alpha.\tag{2}\]

\NFolio{250}If \(A\) is also a subset of \(B\), we say: \emph{\(A\) is dense in \(B\)}. Since then also \(A_\alpha\subseteqq B_\alpha\), the density of \(A\) in \(B\) is expressed by the formulas
\[A\subseteqq B,\quad A_\alpha=B_\alpha,\]
the second of which,
\[A_\alpha=B_\alpha,\]
by itself says that \(A\) and \(B\) are \emph{dense with respect to each other}.

If \(A\) is dense in the space \(E\) (\(A_\alpha=E\)), we may simply say that \(A\) is (absolutely) dense, distinguishing the general case as relative density.

We see at once that the following theorems are true:

Every set is dense in the set itself\Fn{“Dense in the set itself” is thus to be distinguished from “dense in itself” (\Go{en-f-221}{p. 221}).} and with respect to each of its subsets, in particular with respect to the empty set. If \(A\) is dense with respect to \(B\), then \(A\) is also dense with respect to \(B_\alpha\); \(A\) is dense in \(A_\alpha\). If \(A\) is dense with respect to \(B\), then every set \(\supseteqq A\) is dense with respect to every set \(\subseteqq B\). If \(A\) is dense with respect to \(B\) and \(B\) with respect to \(C\), then \(A\) is also dense with respect to \(C\) (transitive law).

Moreover, for arbitrarily many sets we have the \emph{law of sums}:

\emph{If \(A_1\) is dense with respect to \(B_1\), \(A_2\) with respect to \(B_2\), and so on, then \(A=\gS(A_1,A_2,\ldots)\) is also dense with respect to \(B=\gS(B_1,B_2,\ldots)\).}

For
\[A_\alpha\supseteqq\gS(A_{1\alpha},A_{2\alpha},\ldots)\supseteqq\gS(B_1,B_2,\ldots)=B.\]
If \(A\) and \(B\) are dense with respect to each other, we will call them \emph{congruent}\Fn{The sign \(\equiv\) for a symmetric, transitive relation is so convenient that no one will object to its repeated use in different senses.} (\(A\equiv B\)); this relation is transitive. Two congruent sets have the same points of contact, accumulation points, and isolated points; for from \(A_\alpha=B_\alpha\) it follows that \(A_{\alpha\beta}=B_{\alpha\beta}\), \(A_\beta=B_\beta\) and \(A_\alpha-A_\beta=B_\alpha-B_\beta\), \(A_j=B_j\). If one set is dense in itself, so is the other. A set \(A\) dense in itself is thus dense in a perfect set (namely \(A_\alpha\)), and conversely every set dense in a perfect set is dense in itself. In each class of congruent sets there is one and only one closed set (namely, in the class to which \(A\) belongs, the set \(A_\alpha\)); this is the largest set in the class, and all the other sets are dense in it. If \(A_1\) is congruent to \(B_1\), \(A_2\) to \(B_2\), and so on, then \(A=\gS(A_1,A_2,\ldots)\) is also congruent to \(B=\gS(B_1,B_2,\ldots)\).

In what follows it is convenient to bring in the otherwise unused set
\[A_e=E-A_\alpha=(E-A)_i\]
of \emph{exterior} points of \(A\) (the interior points of the complement); \NFolio{251}such a point has a neighborhood containing no point of \(A\). \(A\) is dense with respect to \(M\) if \(M\) contains no exterior point of \(A\).

We call \(A\) \emph{nondense} with respect to \(M\) if either\Fn{This convention of calling a set both dense and nondense with respect to the empty set is somewhat open to objection on linguistic grounds, but serves formal simplicity.} \(M=0\) or (for \(M\supset0\)) \(A\) is not dense with respect to \(M\); in the latter case, then, if \(M\) contains at least one exterior point of \(A\). Two stronger forms of nondensity deserve mention:

\emph{\(A\) is called nowhere dense with respect to \(M\) if \(A\) is nondense with respect to every relative region of \(M\)} (and thus dense with respect to no nonempty relative region of \(M\)).

\emph{\(A\) is called totally nondense with respect to \(M\) if \(A\) is nondense with respect to every subset of \(M\)} (and thus dense with respect to no nonempty subset of \(M\)).

So \(A\) is \emph{nowhere dense} with respect to \(M\) if every nonempty relative region of \(M\) contains an exterior point of \(A\), that is, \emph{if \(\gD(M,A_e)\) is dense in \(M\)}; \(A\) is totally nondense with respect to \(M\) if \(M\) consists only of exterior points of \(A\), or lies outside \(A\) (\(M\subseteqq A_e\)).

With respect to the empty set, \(A\) is at once dense, nondense, nowhere dense, and totally nondense.

The law of sums for all four relations is now immediately clear:

\emph{If \(A\) is dense, nondense, nowhere dense, or totally nondense with respect to all the sets \(M_1,M_2,\ldots\), then \(A\) is also dense, nondense, nowhere dense, or totally nondense, respectively, with respect to their sum \(M=\gS(M_1,M_2,\ldots)\).}

Only the relation of being nowhere dense may call for a word of explanation: if \(\gD(M_1,A_e)\) is dense in \(M_1\), \(\gD(M_2,A_e)\) in \(M_2\), and so on, then their sum \(\gD(M,A_e)\) is dense in \(M\).

It follows from this law of sums that the largest subsets of \(M\) to be discussed below exist.

The behavior of \(A\) with respect to \(M\) depends on the four sets \(P\), \(Q\), \(Q'\), \(P'\), which we define in turn by the equations:
\[P=\gD(M,A_\alpha)\tag{3}\]
\[Q=M-P=\gD(M,A_e)\tag{4}\]
\[Q'=\gD(M,Q_\alpha)\tag{5}\]
\[P'=M-Q'=\gD(M,Q_e).\tag{6}\]
\(P\) and \(Q'\) are closed in \(M\), and \(Q\) and \(P'\) are relative regions. These sets have the following meaning:

\NFolio{252}\emph{\(P\) is the largest subset of \(M\) with respect to which \(A\) is dense.}

\emph{\(Q\) is the largest subset of \(M\) with respect to which \(A\) is totally nondense.}

\emph{\(Q'\) is the largest subset of \(M\) with respect to which \(A\) is nowhere dense.}

\emph{\(P'\) is the largest relative region of \(M\) with respect to which \(A\) is dense.}

The first two theorems are evident, since the subsets in question must be contained in \(A_\alpha\) and \(A_e\), respectively.

The third follows this way: for \(A\) to be nowhere dense with respect to \(M_1\subseteqq M\), \(Q_1=\gD(M_1,A_e)\) must be dense in \(M_1\), so
\[M_1=\gD(M_1,Q_{1\alpha})\subseteqq\gD(M,Q_\alpha)=Q'.\]
On the other hand, for \(M_1=Q'\) we have
\[Q_1=\gD(Q',A_e)=\gD(M,Q_\alpha,A_e)=\gD(Q,Q_\alpha)=Q,\]
and \(Q\) is dense in \(Q'\), so \(A\) is nowhere dense with respect to \(Q'\).

Here is the proof of the fourth theorem. If \(\mathfrak{P}\) is to be a relative region of \(M\), so that \(\mathfrak{Q}=M-\mathfrak{P}\) is closed in \(M\), and if \(A\) is also to be dense with respect to \(\mathfrak{P}\), we have in succession
\[\begin{gathered}\mathfrak{P}\subseteqq P,\quad \mathfrak{Q}\supseteqq Q,\quad \mathfrak{Q}_\alpha\supseteqq Q_\alpha,\\ \mathfrak{Q}=\gD(M,\mathfrak{Q}_\alpha)\supseteqq Q',\quad \mathfrak{P}\subseteqq P';\end{gathered}\]
on the other hand, \(P'\) is itself a relative region and is \(\subseteqq P\) (since \(Q'\supseteqq Q\)), so \(A\) is dense with respect to \(P'\).

If \(A\) is dense with respect to \(M\), then
\[P=M,\quad Q=0,\quad P'=M,\quad Q'=0,\tag{7}\]
and each of these four equations entails the others.

If \(A\) is nowhere dense with respect to \(M\), then
\[P'=0,\quad Q'=M,\tag{8}\]
and \(Q\) is dense in \(M\).

If \(A\) is totally nondense with respect to \(M\), then
\[P=0,\quad Q=M,\tag{9}\]
which of course entails equations (8).

The preceding considerations may be a little easier to picture if we say that a set dense or totally nondense with respect to \(M\) \emph{fills} \(M\) or \emph{leaves it empty}, respectively. Then \(P\) is the largest subset of \(M\) filled by \(A\), \(Q\) the largest subset of \(M\) left empty by \(A\), and \(P'\) the largest relative region of \(M\) filled by \(A\); and if the part \(Q\) left empty by \(A\) in turn fills the set \(M\), then \(A\) is nowhere dense with respect to \(M\).

If \(A\) is closed in \(M\), then \(P=A\), \(Q=M-A\); thus \(A\) is dense in \(M\) only if it coincides with \(M\), and nowhere dense \NFolio{253}if its complement \(M-A\) is dense in \(M\). If, in addition, \(M\) is the space \(E\), we simply have (\(E=A+B\))
\[P=A,\quad Q=B,\quad Q'=B_\alpha,\quad P'=A_i.\]
A closed set is therefore nowhere dense (in \(E\)) if and only if it has no interior points; \emph{closed nowhere dense} sets are the same as \emph{closed border sets}, hence as \emph{boundaries of regions}. For a closed border set \(A\) is the boundary of the region \(E-A\), and the boundary of a region \(G\) is closed and is the border of \(E-G\). Further, closed nowhere dense sets are the complements of dense regions.

\KlA
\emph{Examples}. In Euclidean space regions are sets dense in themselves, so the interior of every set is contained in its kernel (\(A_i\subseteqq A_k\)), and a separated closed set (\(A_k=0\)) is therefore certainly nowhere dense. But closed sets with nonvanishing kernel, for example perfect sets, can also be nowhere dense. To form such a set on the straight line, let \(\Delta\) stand for an open segment (\(a<x<b\)), and let
\[G=\Delta_1+\Delta_2+\cdots=\sum\Delta_n\]
stand for a sum of countably many pairwise disjoint segments, hence a region on the line that, since it is not connected, is certainly not the whole straight line (\Go{en-K7-9}{§ 9}). To make the complement \(F\) perfect, we choose the segments \(\Delta_1,\Delta_2,\ldots\) in succession so that no two meet at a common endpoint, which would otherwise, of course, be an isolated point of \(F\); the figure shows the beginning of such a choice of segments. Finally, to make \(G\) dense, and hence \(F\) nowhere dense, we can arrange, for example, for \(G\) to contain the set \(R=\{r_1,r_2,\ldots\}\) of rational numbers; we choose all the \(\Delta_n\) with irrational endpoints, cover \(r_1\) with \(\Delta_1\), the first \(r_\beta\) (the one with the lowest index) not contained in \(\Delta_1\) with \(\Delta_2\), the first \(r_\gamma\) not contained in \(\Delta_1+\Delta_2\) with \(\Delta_3\), and so on. This gives \(R\subseteqq G\), so \(G\) is dense on the straight line. We will see that the perfect set \(F\) has the cardinality of the continuum; sets of such high cardinality can thus be nowhere dense. If \(\delta_n\) denotes the length of the segment \(\Delta_n\), we can even make the sum \(\sum\delta_n\) (the “linear measure” of \(G\)) convergent and arbitrarily small, which is quite compatible with the construction given; regions of arbitrarily small linear measure can densely fill the whole straight line.

\Figs{\HF{7}}
Of course we can vary this construction in many ways. Here is an \NFolio{254}example (in which \(\sum\delta_n\) does diverge): let the set \(F\) consist of the numbers that admit a decimal expansion
\[x=x_0.x_1x_2\ldots=x_0+\frac{x_1}{10}+\frac{x_2}{10^2}+\cdots\]
in which one of the digits 1--8 does not occur, say the digit 3; that is, \(x_0\) is an arbitrary integer, but \(x_n\) (for natural \(n\)) is one of the digits 0--9, excluding 3. The complement \(G\) consists of the segments bounded by the endpoints
\[\begin{array}{lll}x_0.3&\text{ and }&x_0.4\\ x_0.x_1\,3&\text{ and }&x_0.x_1\,4\\ x_0.x_1x_2\,3&\text{ and }&x_0.x_1x_2\,4\text{ and so on}\end{array}\]
(again with \(x_n\neq3\)), not counting the endpoints themselves (for example, the point \(0.3=0.2999\ldots\) belongs to \(F\)); so \(G\) is a region and \(F\) is closed, and in fact perfect and nowhere dense, since numbers that do not contain the digit 3 and numbers that do contain it come arbitrarily close to every number of \(F\), so that every point of \(F\) is an accumulation point of both \(F\) and \(G\). \(F\) has the cardinality \(\aleph_0\cdot9^{\aleph_0}=2^{\aleph_0}\) of the continuum. Of course we can reason in the same way for other digit representations of real numbers; the first example of this kind was given by G. Cantor, namely the set of numbers in whose triadic expansion
\[x=x_0+\frac{x_1}{3}+\frac{x_2}{3^2}+\cdots\]
the digit 1 does not occur.

It is trivial that closed nowhere dense sets of the plane can have the cardinality of the continuum, since the boundaries of regions in elementary geometry (for example, a straight line or the circumference of a circle) already provide such sets. But we can also carry the preceding considerations over to the plane by taking the \(\Delta_n\) to be the interiors of squares, rectangles, or the like, and thus construct a region of arbitrarily small plane measure that densely fills the plane.

\KlE
We still have the following theorems to add to the general theory:

\emph{If \(A\) is dense with respect to \(B\) and \(G\) is an arbitrary region, then \(\gD(A,G)\) is also dense with respect to \(\gD(B,G)\).}

For by the formulas in \Go{en-K7-6}{§ 6}, (4) we have
\[\gD(A,G)_\alpha\supseteqq\gD(A_\alpha,G)\supseteqq\gD(B,G).\]

\emph{If \(A_1\), \(A_2\) are relative regions of \(M\) and are dense in \(M\), then their intersection \(\gD(A_1,A_2)\) is also dense in \(M\).}

Let \(A_1=\gD(M,G_1)\), \(A_2=\gD(M,G_2)\), and let both be dense in \(M\). It follows from the preceding theorem that \(\gD(A_1,G_2)\) is dense in \(\gD(M,G_2)\), that is, that \(\gD(A_1,A_2)\) is dense \NFolio{255}in \(A_2\); since \(A_2\) is also dense in \(M\), it follows by the transitive law that \(\gD(A_1,A_2)\) is dense in \(M\).

In general, the intersection of two sets dense in \(M\) is by no means dense in \(M\), as the sets of rational and irrational points of the plane show.

\emph{If \(A_1\) and \(A_2\) are nowhere dense with respect to \(M\), then their sum is also nowhere dense with respect to \(M\).}

To see this, form from \(A_1\), \(A_2\), and \(A=\gS(A_1,A_2)\) the corresponding sets \(P_1\), \(P_2\), \(P\) and \(Q_1\), \(Q_2\), \(Q\) by formulas (3), (4); since \(A_\alpha=\gS(A_{1\alpha},A_{2\alpha})\), we have
\[P=\gS(P_1,P_2),\quad Q=\gD(Q_1,Q_2).\]
Now by assumption \(Q_1\) and \(Q_2\) are dense in \(M\), and both are also relative regions; by the preceding theorem, then, \(Q\) is also dense in \(M\), so \(A\) is nowhere dense with respect to \(M\).

The last two theorems carry over directly from two sets to a finite number of sets. For countably many sets, limited analogues of these theorems will come only later (\Go{en-K8-9}{Chap. VIII, § 9}).

\emph{For every set \(A\), the set \(A_j\) of isolated points is dense in the set \(A_s\) of separated points.} Recall from \Go{en-K7-3}{§ 3} the decompositions
\[A=A_h+A_j=A_k+A_s.\]

To prove the assertion \(A_s\subseteqq A_{j\alpha}\), suppose that \(x\) is not an \(\alpha\)-point of \(A_j\); then there is a neighborhood \(U_x\) that contains no isolated point of \(A\). The set \(B=\gD(A,U_x)\) is then dense in itself, for each of its points is an accumulation point of \(A\) and thus also of \(B\); or, since \(B\subseteqq A_\beta\), we have by \Go{en-K7-6}{§ 6}, (4)
\[B_\beta\supseteqq\gD(A_\beta,U_x)\supseteqq\gD(B,U_x)=B.\]
So \(B\) is contained in \(A_k\) and \(x\) is certainly not a point of \(A_s\); conversely, then, a point of \(A_s\) must be an \(\alpha\)-point of \(A_j\).

In particular, in a separated set (\(A=A_s\)) an isolated set is dense. Conversely, however, a set \(A\) in which an isolated set is dense (that isolated set, incidentally, must be \(A_j\), since it has the same isolated points as \(A\)) need not be separated. For example, in the Euclidean plane we can give an isolated set \(J\) (say the set of points with rectangular coordinates \(x=\frac{m}{n}\), \(y=\frac{1}{n}\), where \(m\) is an integer and \(n=1,\penalty300 2,\penalty300 4,\penalty300 8,\penalty300 \ldots\)) whose derived set \(J_\beta\) is the abscissa axis; then \(J\) is dense in the set \(A=J+J_\beta=J_\alpha\), whereas \(A_k=J_\beta\).

\Figs{\HF{8}}
\UnitStart{K7-9}{2}{§ 9. Sets of Real Numbers}{0}
\NFolio{256}\SecTitle{§ 9. Sets of Real Numbers.\Fn{On this cf. \Go{en-K1-11}{Chap. I, § 11}.}}
Partly to apply what we have done so far, partly to prepare for later developments, we end this chapter with a few observations on sets of real numbers (or point sets on the straight line); some basic concepts of analysis familiar to the reader also need to be seen in the light of set theory.

The distance between two real numbers is \(\overline{xy}=|x-y|\); the (spherical) neighborhood \(U_x\) of radius \(\varrho\) defined by this distance is the set of numbers \(y\) for which \(x-\varrho<y<x+\varrho\). The definitions of \(\alpha\)-points or \(\alpha\)-numbers, and so on, are then just as in the general theory. A convergent set is countable: for if \(x=\lim A\), the set \(A_n\) of numbers in \(A\) for which \(\overline{ax}\geqq\frac{1}{n}\) is finite, and \(A\) is the sum \(\gS(A_1,A_2,\ldots)\), with the number \(x\) itself added if necessary.

A set \(A\) of real numbers is called \emph{bounded below} if there is a number \(u\) less than every number in \(A\) (\(u<a\)); \emph{bounded above} if there is a number \(v\) greater than every number in \(A\) (\(v>a\)); and simply \emph{bounded} if both hold, so that all the numbers in \(A\) lie between two fixed numbers (\(u<a<v\)). Finite sets are bounded; we count the empty set as bounded too.

We will show that here the concepts \emph{bounded} and \emph{compact} coincide. To begin with, it is immediately clear that an unbounded set contains divergent subsets and so is not compact; hence a \emph{compact set is bounded}. For if, say, \(A\) is not bounded above, we can pick out from it a sequence of numbers according to the inequalities
\[a_2\geqq a_1+1,\quad a_3\geqq a_2+1,\ldots,\]
and the set \(\{a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\}\) obviously has no accumulation number. We will see later that, conversely, a bounded set is compact.

By Dedekind's definition of the irrational numbers, about which we have said what is needed in \Go{en-K4-5}{Chap. IV, § 5}, the naturally ordered set \(T\) of real numbers is \emph{continuous}; that is, if it is decomposed into two nonvanishing subsets \(T=U+V\) so that every number \(u\) (in \(U\)) is less than every number \(v\) (in \(V\)), then either \(U\) has a greatest number or \(V\) a least number. If we denote this number by \(x\), then \(x\) itself may be a \(u\) or a \(v\), but for every positive \(\varrho\), \(x-\varrho\) is a \(u\) and \(x+\varrho\) a \(v\). We say that the \NFolio{257}decomposition \(T=U+V\) \emph{determines} the number \(x\), and call such a decomposition (when \(U\), \(V\) do not vanish) a proper decomposition. To the improper decompositions \(0+T\), \(T+0\) we assign the improper numbers \(-\infty\), \(+\infty\); but we leave these aside in what follows.

If a set \(A\) of real numbers has a least number, we call it the minimum of \(A\) and denote it by \(\min A\); the definition of \(\max A\) is analogous.

Now if \(A\) is a set of real numbers, let \(u_\alpha\), \(u_\beta\), \(u_\gamma\) stand for any real number that exceeds none, only finitely many, or at most countably many numbers \(a\) of \(A\),\Fn{To say that \(b\) exceeds \(a\) is to say that \(b>a\).} respectively, and let \(v_\alpha\), \(v_\beta\), \(v_\gamma\) stand for any real number that does the opposite, that is, exceeds at least one, infinitely many, or uncountably many numbers \(a\), respectively. When such numbers exist we have
\[u_\alpha<v_\alpha,\quad u_\beta<v_\beta,\quad u_\gamma<v_\gamma,\]
and so we have three decompositions
\[T=U_\alpha+V_\alpha=U_\beta+V_\beta=U_\gamma+V_\gamma;\]
not all these kinds of numbers need exist, though, and the decompositions may be improper. Where the decompositions are proper, we denote the numbers they determine by \(\xi_\alpha\), \(\xi_\beta\), \(\xi_\gamma\) and will show that these are the \emph{least \(\alpha\)-number, \(\beta\)-number, and \(\gamma\)-number}, or the least contact number, accumulation number, and condensation number of \(A\), that is,
\[\xi_\alpha=\min A_\alpha,\quad \xi_\beta=\min A_\beta,\quad \xi_\gamma=\min A_\gamma.\]

For brevity, let \(A(x)\) be the set of numbers in \(A\) that are less than \(x\), let \(\varrho\) be a positive number, let \(\delta\) be one of the three indices \(\alpha\), \(\beta\), \(\gamma\), and let \(k_\delta\) be one of the three cardinal numbers
\[k_\alpha=1,\quad k_\beta=\aleph_0,\quad k_\gamma=\aleph_1.\]
Then \(\xi_\delta+\varrho\) is a \(v_\delta\) and \(\xi_\delta-\varrho\) a \(u_\delta\); so \(A(\xi_\delta+\varrho)\) has cardinality \(\geqq k_\delta\), \(A(\xi_\delta-\varrho)\) has cardinality \(<k_\delta\), and \(A(\xi_\delta+\varrho)-A(\xi_\delta-\varrho)\) has cardinality \(\geqq k_\delta\). This difference is contained in the neighborhood of \(\xi_\delta\) of radius \(2\varrho\). Since \(\varrho\) is arbitrary, every neighborhood of \(\xi_\delta\) contains at least \(k_\delta\) points of \(A\), so \(\xi_\delta\) is a point of \(A_\delta\). On the other hand, \(\xi_\delta-2\varrho\) is not a point of \(A_\delta\), for its neighborhood of radius \(\varrho\) is contained in \(A(\xi_\delta-\varrho)\) and contains fewer than \(k_\delta\) points of \(A\). So no point \(<\xi_\delta\) belongs to \(A_\delta\), and therefore \(\xi_\delta=\min A_\delta\).

\NFolio{258}Similar reasoning leads to the three numbers
\[\eta_\alpha=\max A_\alpha,\quad \eta_\beta=\max A_\beta,\quad \eta_\gamma=\max A_\gamma.\]
Here (where these numbers exist) we obviously have
\[\xi_\alpha\leqq\xi_\beta\leqq\xi_\gamma\leqq\eta_\gamma\leqq\eta_\beta\leqq\eta_\alpha,\]
since after all \(A_\alpha\supseteqq A_\beta\supseteqq A_\gamma\) and we always have \(\min A\leqq\max A\).

The names given to these numbers vary widely. For \(\xi_\alpha\) we find the names \emph{untere Schranke}, lower bound, of \(A\) (M. Pasch) and \emph{untere Grenze}, lower limit (K. Weierstrass); for \(\xi_\beta\), \emph{untere Grenze} (M. Pasch), \emph{untere Unbestimmtheitsgrenze}, lower limit of indeterminacy (P. du Bois-Reymond), \emph{unterer Limes} (A. Pringsheim), and so on, with corresponding names for \(\eta_\alpha\), \(\eta_\beta\). We follow M. Pasch's usage: \(\xi_\alpha\) is the greatest lower bound (\emph{untere Schranke}), \(\xi_\beta\) the lower limit (\emph{untere Grenze}) of \(A\).

The question remains when these numbers exist, or, to speak only of the \(\xi\), when the decompositions above are proper. We of course assume that the set \(A\) is nonempty. Numbers \(u_\alpha\) exist if and only if \(A\) is bounded below; numbers \(v_\alpha\) always exist. So the greatest lower bound \(\xi_\alpha\) exists if and only if \(A\) is bounded below; \emph{in particular, a closed set that is bounded below always has a minimum \(\min A_\alpha=\min A\).} The lower limit \(\xi_\beta\) exists if and only if \(A\) is bounded below and \(A_\beta\) is nonempty; for \(\xi_\gamma\) to exist it is necessary and sufficient that \(A_\gamma\) be nonempty and bounded below. The corresponding conditions (boundedness above) hold for the \(\eta\).

If \(A\) is bounded and infinite, then besides \(\xi_\alpha\) and \(\eta_\alpha\), both \(\xi_\beta\) and \(\eta_\beta\) certainly exist. For then every number \(\xi_\alpha-\varrho\) (\(\varrho>0\)) is a \(u_\beta\) and every number \(\eta_\alpha+\varrho\) a \(v_\beta\), so \(\xi_\beta\) exists, and the same holds for \(\eta_\beta\). In particular, this says:

(Bolzano–Weierstrass theorem) \emph{Every bounded infinite set of real numbers has at least one accumulation number.}

In other words, every bounded set is compact; bounded and compact sets are identical here.

Convergent sets, then, are bounded sets with a single accumulation number; for this it is necessary and sufficient that the two numbers exist and that \(\xi_\beta=\eta_\beta\).

We also write
\[\xi_\beta=\liminf A,\quad \eta_\beta=\limsup A\]
and, in case of equality, \(\xi_\beta=\eta_\beta=\lim A\).

\NFolio{259}It is evident how all these concepts carry over to \emph{sequences of numbers} \(\mathfrak{A}=(a_1,a_2,\ldots)\) and lead to the numbers (cf. \Go{en-K7-5}{§ 5})
\[\begin{gathered}\xi_\alpha=\min\mathfrak{A}_\alpha,\quad \eta_\alpha=\max\mathfrak{A}_\alpha,\\ \xi_\beta=\min\mathfrak{A}_\beta,\quad \eta_\beta=\max\mathfrak{A}_\beta.\end{gathered}\]
We then also write
\[\xi_\beta=\liminf\mathfrak{A}=\liminf a_n,\quad \eta_\beta=\limsup\mathfrak{A}=\limsup a_n.\]
For the sequence to converge, it is necessary and sufficient that these two numbers exist and be equal:
\[\xi_\beta=\eta_\beta=\lim\mathfrak{A}=\lim a_n.\]

We have already seen in \Go{en-K1-11}{Chap. I, § 11} the connection between the formation of these limits for sequences of numbers and that for sequences of sets; we leave it to the reader to reconcile the definitions of bounds and limits given there and here.

We are now also in a position, for the first time, to exhibit \emph{connected} sets that do not consist of just one point, namely:

\emph{An interval of real numbers is always connected.}

Let \(C\) be the set of numbers \(x\) in the interval \(a\leqq x\leqq b\) (\(a<b\)). Suppose \(C=P+Q\) is a decomposition into two nonvanishing closed sets; let \(a\) belong to \(P\), and let \(q=\min Q\) be the least number in \(Q\) (we established the existence of this minimum above). Then \(a<q\leqq b\); the numbers \(a\leqq x<q\) belong to \(P\), and \(q\) would be an accumulation number of \(P\), so \(P\) would not be closed, contrary to the hypothesis. The supposed decomposition is therefore impossible, and \(C\) is connected.

By \Go{en-K7-7}{§ 7}, I, a set \(C\) of real numbers is connected if any two distinct points \(a\), \(b\) of it lie in an interval contained in \(C\), that is, if every number between \(a\) and \(b\) also belongs to \(C\). But this condition is also necessary, for if \(x\) lies between \(a\) and \(b\) and does not belong to \(C\), then \(C\) splits into two relative regions, namely the set of its numbers \(<x\) and the set of its numbers \(>x\). Thus a connected set \(C\) of real numbers is identical with a \emph{piece} (\Go{en-K4-4}{Chap. IV, § 4}) of the naturally ordered set of numbers \(T\), and in the sense of addition of ordered sets we have a decomposition
\[T=B+C+D,\]
where \(B\) and \(D\) may or may not be empty. If we take \NFolio{260}the continuity of \(T\) into account as well, we see that the only connected linear sets are the following (in geometric terms):

\emph{the whole straight line} \(T\);

\emph{half-lines} with or without an endpoint, that is, the sets defined by
\[x\geqq a,\quad x>a,\quad x\leqq b,\quad x<b;\]

\emph{segments} with both endpoints, one endpoint, or neither, that is, the sets defined for \(a<b\) by
\[a\leqq x\leqq b,\quad a<x\leqq b,\quad a\leqq x<b,\quad a<x<b;\]

sets consisting of \emph{a single point}.

Connected linear \emph{regions} are \(T\) itself, the open half-lines (\(x>a\), \(x<b\)), and the open segments (\(a<x<b\)); connected \emph{closed sets} are \(T\), the half-lines with an endpoint, the segments with both endpoints, and the one-point sets.

Further properties of linear point sets will come up in the next chapter, in the theory of metric spaces, Euclidean spaces, and so on.

\UnitStart{K8}{1}{Chap. VIII. Point Sets in Special Spaces}{1}
\ChapNo{Eighth Chapter.}
\ChapTitle{Point Sets in Special Spaces.}
\UnitStart{K8-1}{2}{§ 1. Equivalent Systems of Neighborhoods}{2}
\SecTitle{§ 1. Equivalent Systems of Neighborhoods.}
If, besides the neighborhoods \(U_x\), there is in the set \(E\) a second system of neighborhoods \(V_x\) satisfying the four axioms (A) to (D) in \Go{en-K7-1}{Chap. VII, § 1}, the developments of the preceding chapter remain in force for these new neighborhoods too, but of course the new sets \(A_{(\alpha)}\) and so on need not be identical with the old \(A_\alpha\) and so on. But if, for every set \(A\), we have \(A_{(\alpha)}=A_\alpha\), then the reduction of all the concepts to the basic concept of an \(\alpha\)-point, discussed at the end of \Go{en-K7-3}{Chap. VII, § 3}, shows that we also have \(A_{(\beta)}=A_\beta\), \(A_{(\gamma)}=A_\gamma\), \(A_{(k)}=A_k\), and so on, so that the results of the preceding chapter not only hold formally but remain unchanged in substance. In this case we call the two neighborhood systems \emph{equivalent}. The condition for this can easily be put in the following \NFolio{261}form: \emph{the two systems of neighborhoods \(U_x\), \(V_x\) are equivalent if and only if every \(U_x\) contains a \(V_x\) and every \(V_x\) contains a \(U_x\) as a subset.} Indeed, if for every \(V_x\) there is a \(U_x\subseteqq V_x\), then \(A_\alpha\subseteqq A_{(\alpha)}\); for if \(x\) is an \(\alpha\)-point of \(A\), every \(U_x\), and hence every \(V_x\), contains at least one point of \(A\), so \(x\) is also an \((\alpha)\)-point of \(A\). If, conversely, for every \(U_x\) there is a \(V_x\subseteqq U_x\), then \(A_\alpha\supseteqq A_{(\alpha)}\), and if both hold, then \(A_\alpha=A_{(\alpha)}\). So the condition is sufficient; we see that it is also necessary as follows. If not every \(V_x\) has a \(U_x\subseteqq V_x\), let \(V\) be a \(V_x\) for which there is no \(U_x\subseteqq V\). Then for every \(U_x\) we have \(\gD(U_x,V)\neq U_x\), and \(\gD(U_x,E-V)\) is nonempty; but that means that \(x\) is an \(\alpha\)-point of \(E-V\), though it is not an \((\alpha)\)-point of this set. So whenever our condition fails, there are sets for which \(A_{(\alpha)}\neq A_\alpha\).

The requirement just stated, together with the neighborhood axioms for the \(V_x\), leads directly to the following necessary and sufficient condition for equivalence: \emph{the \(V_x\) must} (by the old definition based on the \(U_x\)) \emph{be regions containing the point \(x\), and every \(U_x\) must contain a \(V_x\) as a subset.}

We give a few examples.

(1) In Euclidean space \(E_n\), let \(V_x\) be the set of points \(y\) that, for a positive \(\varrho\), satisfy the inequalities
\[|x_1-y_1|<\varrho,\quad |x_2-y_2|<\varrho,\quad \ldots,\quad |x_n-y_n|<\varrho,\]
and so the interior of an \(n\)-dimensional \emph{cube} with center \(x\) and edges parallel to the coordinate axes. These cubic neighborhoods are equivalent to the spherical \(U_x\); incidentally, like the latter, they can be defined by distances if we take the distance \(\overline{xy}\) to be the maximum of the \(n\) quantities \(|x_i-y_i|\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n\)). Ellipsoidal neighborhoods and the like behave similarly.

(2) In \(E_n\), let \(V_x\) be the set of points \(y\) that, for a positive \(\varrho\), satisfy the conditions
\[|x_1-y_1|<\varrho,\quad x_2=y_2,\quad \ldots,\quad x_n=y_n,\]
and so the interior of a \emph{segment} parallel to the first coordinate axis. Since (for \(n>1\)) these \(V_x\) are not regions in the ordinary sense, they are not equivalent to the spherical neighborhoods \(U_x\). Indeed, here, for example, a straight line \(A\) parallel to the second coordinate axis has no accumulation point, so \(A_{(\beta)}=0\), whereas \(A_\beta=A\).

The next two examples are more general in character and very important for what follows.

\NFolio{262}(3) If \(E\) is a metric space and \(U_x\) is a spherical neighborhood, let \(V_x\) mean a spherical neighborhood with \emph{rational} radius. In this system of the \(V_x\), which is equivalent to that of the \(U_x\), the set of neighborhoods of a given point \(x\) is \emph{at most countable}.

(4) If \(E\) is a metric space \emph{in which a countable set \(R\) is dense} (as the set of rational points is in Euclidean space), consider now only the balls \(U_r\) with a center \(r\) belonging to \(R\) and with rational radius \(\varrho\); let the neighborhoods \(V_x\) of a point \(x\) be all those \(U_r\) that contain the point \(x\). We show that these \(V_x\) are equivalent to the \(U_x\). First, every \(V_x\) is a region containing \(x\). Next, to prove that every \(U_x\) contains a \(V_x\), let \(U_x\) be a ball with center \(x\) and radius \(\xi\). There is then a point \(r\) for which \(\overline{xr}<\frac{1}{2}\xi\). If, further, \(\varrho\) is a rational number such that \(\overline{xr}<\varrho<\frac{1}{2}\xi\), and \(U_r\) is the ball with center \(r\) and radius \(\varrho\), then \(U_r\) contains the point \(x\) (\(\overline{rx}<\varrho\)) and is contained in \(U_x\), since from \(\overline{ry}<\varrho\) it follows that
\[\overline{xy}\leqq\overline{xr}+\overline{ry}<2\varrho<\xi.\]
So this \(U_r\) is a \(V_x\subseteqq U_x\).

In this example it is not only the set of all \(V_x\) for fixed \(x\), as in the last example, but the set of \emph{all distinct} \(V\) that is at most countable. In fact, it is countably infinite, since by \Go{en-K7-2}{Chap. VII, § 2}, (6), a space with finitely many neighborhoods also has only finitely many points (and conversely), whereas here \(E\supseteqq R\) is assumed infinite.

We will now take a large step toward ordinary space and the sets most closely related to it if, in keeping with the last examples, we add to the assumptions of the preceding chapter that the system of neighborhoods \(U_x\) is equivalent to a system of neighborhoods \(V_x\) that either is countable as a whole (example (4)) or at least assigns to each individual point at most countably many neighborhoods (example (3)). Since we have not committed ourselves to any particular meaning of the \(U_x\), we can give the system of the \(U_x\) itself the properties just mentioned. We prefer to postulate first the more general property, then the more special one, each on its own, and to develop their consequences, thus distinguishing two stages in the \emph{relations to the countable} that we are about to impose on the space. So, retaining the theory of neighborhoods in all other respects (without specializing to a metric), we distinguish the two

\NFolio{263}\Center{\textbf{Axioms of countability:}}
(E) \textbf{For each point \(x\), the set of its distinct neighborhoods \(U_x\) is at most countable.}

(F) \textbf{The set of all distinct neighborhoods \(U\) is countable.}

\UnitStart{K8-2}{2}{§ 2. The First Axiom of Countability}{0}
\SecTitle{§ 2. The First Axiom of Countability.}
The consequences of this weaker axiom concern mainly convergent sets and sequences, which only now begin to play a more important part.

I. \emph{Every convergent set is countable.}

The set of distinct neighborhoods of a point \(x\) is finite or countable; so that we need not keep distinguishing the two cases, let us put these neighborhoods into a sequence \(V_1,V_2,\ldots\), writing one of them infinitely often if need be. The intersection of all these neighborhoods consists of \(x\) alone (\Go{en-f-217}{p. 217}), so
\[\begin{gathered}\{x\}=\gD(V_1,V_2,\ldots),\\ E-\{x\}=\gS(E-V_1,E-V_2,\ldots).\end{gathered}\]
Intersecting this with \(A\) when \(\lim A=x\), we get \(A\) or \(A-\{x\}\) on the left, and on the right the sum of the intersections \(\gD(A,E-V_n)\), each of which is finite by the definition of convergence, so that the sum is at most countable. Thus \(A\) is at most countable and, since it is infinite, countably infinite.

We also have the important theorem on the \emph{separability of accumulation points}:

II. \emph{If \(x\) is an accumulation point of \(B\), then \(B\) has a subset \(A\) converging to \(x\) (\(\lim A=x\)).}

Let \(V_1,V_2,\ldots\) again be the neighborhoods of \(x\), and put
\[G_n=\gD(V_1,V_2,\ldots,V_n)\quad (G_1\supseteqq G_2\supseteqq\cdots).\]
Each \(G_n\) is a region and contains \(x\), hence contains a neighborhood of \(x\) and therefore infinitely many points of \(B\). From these choose a point \(a_n\) at each step so that \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) are pairwise distinct; let \(A\) be the set of these points. Every neighborhood of \(x\) contains almost all points of \(A\), for \(V_n\) contains \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\); so \(x=\lim A\).

Likewise, a sequence with \(x\) as an accumulation point has a subsequence converging to \(x\).

It follows in passing that there certainly are infinite isolated sets if the whole space \(E\) is infinite. For \(E\) itself may be isolated (which our assumptions so far would not rule out); if it is not, let \(x\) be a point of \(E_\beta\) and \(A\) a set constructed as above, converging to \(x\) and not containing the point \(x\) \NFolio{264}itself. This set is isolated because it does not contain its only accumulation point.

It also follows from II that a set \(B\) that is \emph{compact in itself} (that is, every infinite subset of it has at least one accumulation point in \(B\)) is \emph{closed}. For if \(x\) is an accumulation point of \(B\) and \(A\) a subset converging to \(x\), then \(A\) must have an accumulation point in \(B\), and since \(x\) is the only point of \(A_\beta\), \(x\) belongs to \(B\). Closed compact sets and sets compact in themselves are identical.

\KlA
Let us give a counterexample here to show that Theorem II need not hold without the first axiom of countability. Let \(E\) be a Euclidean space and the \(U_x\) the ordinary spherical neighborhoods. We define new neighborhoods \(V_x\) as the sets formed by omitting finitely or countably many points from the \(U_x\) (but retaining the point \(x\)). The \(V_x\) also satisfy the neighborhood axioms. Obviously, an accumulation point with respect to the new neighborhoods is now a condensation point in the ordinary sense, and conversely. In \Go{en-K8-3}{§ 3} we will see that a set in Euclidean space has either no condensation points or uncountably many; under our present convention, then, sets with a single accumulation point, and in particular convergent sets, do not exist.

\KlE
We go on to prove:

III. \emph{The \(\alpha\)-points of a set are exactly the limits of convergent sequences of points of the set.}

Indeed, if \(B\) is any set and \(\mathfrak{A}\) a convergent sequence of points from \(B\), then \(x=\lim\mathfrak{A}\) is an \(\alpha\)-point of \(B\), as is immediately clear. Conversely, an \(\alpha\)-point \(x\) of \(B\) can be represented as the limit of such a sequence \(\mathfrak{A}\). For if \(x\) belongs to \(B\) itself, it is the limit of the sequence \((x,\penalty300 x,\penalty300 x,\penalty300 \ldots)\); if \(x\) does not belong to \(B\) and thus belongs to \(B_\beta\), then by II there is a subset \(A\subseteqq B\) converging to \(x\) and thus countable by I, and if we write it as a sequence \(\mathfrak{A}\), then \(x=\lim\mathfrak{A}\).

We leave it to the reader to see that the \(\beta\)-points of \(B\) are the limits of convergent sequences of \emph{pairwise distinct} points of the set \(B\).

The \emph{closed limits of a sequence of sets} (\Go{en-K7-5}{Chap. VII, § 5}) can now also be defined using convergent sequences: namely, \(\bar{L}=\overline{\Lim}\inf A_n\) as the set of all points \(\lim\mathfrak{P}\), and \(\bar{M}=\overline{\Lim}\sup A_n\) as the set of all points \(\lim\mathfrak{Q}\). As before, let \(P=\{p_1,p_2,\ldots\}\) be a sequence of almost all the natural numbers and \(Q=\{q_1,q_2,\ldots\}\) a sequence of infinitely many of them; let
\[\mathfrak{P}=(a_{p_1},a_{p_2},\ldots)\text{ and }\mathfrak{Q}=(a_{q_1},a_{q_2},\ldots)\]
\NFolio{265}be the corresponding \emph{convergent} sequences of points, with \(a_n\) a point of \(A_n\). Indeed, we see at once that every neighborhood of \(x=\lim\mathfrak{P}\) has points in common with almost all the sets \(A_n\), while every neighborhood of \(x=\lim\mathfrak{Q}\) has points in common with infinitely many of them, so that \(x\) belongs to \(\bar{L}\) or to \(\bar{M}\), respectively. To prove the converse as well, we again denote all the neighborhoods of \(x\) by \(V_1,V_2,\ldots\) and introduce the regions \(G_n\) as in the proof of II. First, if \(x\) belongs to \(\bar{L}\), then each \(G_m\) has points in common with almost all the \(A_n\), that is, for \(n\geqq n_m\), and we may assume \(n_1<n_2<\cdots\). Accordingly, for \(n_m\leqq n<n_{m+1}\), let \(a_n\) be a point of \(\gD(G_m,A_n)\). In the sequence
\[\mathfrak{P}=(a_{n_1},a_{n_1+1},a_{n_1+2},\ldots),\]
all the points \(a_n\) for \(n\geqq n_m\) then lie in \(V_m\supseteqq G_m\), so \(x=\lim\mathfrak{P}\). Next, if \(x\) belongs to \(\bar{M}\), then each \(G_m\) contains points of infinitely many \(A_n\), and we can choose the numbers \(q_1<q_2<q_3<\cdots\) so that \(G_m\) contains at least one point \(a_{q_m}\) of \(A_{q_m}\). In the sequence
\[\mathfrak{Q}=(a_{q_1},a_{q_2},a_{q_3},\ldots),\]
\(V_m\) then contains all the points \(a_n\) for \(n\geqq q_m\), so \(x=\lim\mathfrak{Q}\).

If all the \(A_n\) differ from 0, we can also say: \(\bar{L}\) is the set of all limits and \(\bar{M}\) the set of all accumulation points of sequences \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots)\).

In this section we have seen the importance of convergent sequences. Here our treatment also meets M. Fréchet's general set theory, based on the \emph{concept of a limit} (cf. \Go{en-K7-1}{Chap. VII, § 1}), to which we must devote a few words. In this theory there is initially no talk of distances or neighborhoods; instead, the sequences \(\mathfrak{A}=(a_1,a_2,\ldots)\) of elements (points) of the set \(E\) are the source of all relations. Let there be, then, a function \(x=f(\mathfrak{A})\) that assigns points \(x\) of \(E\) to certain (not all) sequences \(\mathfrak{A}\). Call a sequence to which a point is assigned \emph{convergent}, and call the assigned point \(x=f(\mathfrak{A})\) the \emph{limit} of \(\mathfrak{A}\), denoted by
\[x=\lim\mathfrak{A}=\lim a_n;\]
and let this assignment satisfy the two \emph{axioms of convergence}:

(\(\mathfrak{A}\)) \emph{A sequence \((a,\penalty300 a,\penalty300 a,\penalty300 \ldots)\) consisting of equal points is convergent and has limit \(a\).}

(\(\mathfrak{B}\)) \emph{Every subsequence \((a_{n_1},a_{n_2},\ldots)\) of a convergent sequence \((a_1,a_2,\ldots)\), where \(n_1,n_2,\ldots\) are thus increasing natural numbers, is again convergent and has the same limit.}

\NFolio{266}We now define, using our own notation, the \(\alpha\)-, \(\beta\)-, and \(\gamma\)-points of a set \(A\subseteqq E\) once again:

\(x\) is called an \(\alpha\)-point of \(A\) if it is the limit of a convergent sequence consisting of points of \(A\).

\(x\) is called a \(\beta\)-point of \(A\) if it is an \(\alpha\)-point of every subset \(A'\) of \(A\) that contains all but finitely many points of \(A\) (\(A-A'\) finite).

\(x\) is called a \(\gamma\)-point of \(A\) if it is an \(\alpha\)-point of every subset \(A''\) of \(A\) that contains all but at most countably many points of \(A\) (\(A-A''\) at most countable).\Fn{At the end of \Go{en-K7-3}{Chap. VII, § 3}, we reduced the \(\beta\)- and \(\gamma\)-points to the \(\alpha\)-points in the same way.}

Among the sequences converging to a \(\beta\)-point (accumulation point) \(x\) of \(A\) there must be some that contain infinitely many \emph{distinct} points. For if \(x\) does not belong to \(A\), then \(a_n\neq x\); infinitely many \(a_n\) cannot then be equal (\(a_{n_1}=a_{n_2}=\cdots=a\)), since otherwise by (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) we would have \(\lim a_n=a\neq x\), and so the sequence contains infinitely many distinct \(a_n\). But if \(x\) belongs to \(A\), then after all \(x\) must also be an \(\alpha\)-point of \(A-\{x\}\), and the argument ends as before. Taking (\(\mathfrak{B}\)) into account, we can therefore represent an accumulation point as \(x=\lim a_n\) with \emph{pairwise distinct} \(a_n\), and conversely such a point is always an accumulation point. An accumulation point can accordingly be defined as the limit of a convergent sequence consisting of pairwise distinct points of \(A\) (as Fréchet does, without using the concept of an \(\alpha\)-point). The preceding argument also proves the equation
\[A_\alpha=\gS(A,A_\beta).\]
A \(\gamma\)-point can also be defined as a \(\beta\)-point of every set \(A''\) (\(A-A''\) at most countable).

A set is called closed if \(A\supseteqq A_\beta\) or \(A=A_\alpha\), and so on.

We will not pursue this theory further here. In one respect our theory of neighborhoods is more general than the theory of limits, since at first we assume no relation to the countable (that comes in only with axiom (E)); in another respect it is the other way around, since the axioms of limits (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) still say very little and leave a good deal of room for further possibilities. In this respect we may note a considerable difference: \emph{on the two axioms (\(\mathfrak{A}\)), (\(\mathfrak{B}\)) alone, a set \(A_\alpha\) need not be closed.} There is an interesting example of this, to which we will return later. \NFolio{267}The elements (points) here are the real functions \(x=x(t)\) of a real variable \(t\). Let the definition of the limit be
\[x=\lim x_n\]
if, for each individual \(t\), in the ordinary sense of convergence of sequences of numbers,
\[x(t)=\lim x_n(t).\]
If now, say, \(F\) is the set of \emph{continuous} functions \(f(t)\), then \(G=F_\alpha\) is the set of limits
\[g(t)=\lim f_n(t)\]
defined by convergent sequences of continuous functions, and \(H=G_\alpha=F_{\alpha\alpha}\) is the set of functions
\[h(t)=\lim g_n(t)\]
defined by convergent sequences of functions \(g(t)\). Now the functions \(g(t)\) may be discontinuous, but, as we will see later (\Go{en-K9-4}{Chap. IX, § 4}), they always have points of continuity as well. The functions \(h(t)\), on the other hand, can already be discontinuous everywhere, and hence \(H\supset G\), so \(G=F_\alpha\) is not closed. For example, the function
\[g(t)=\lim\frac{1}{1+nt^2}\]
is zero everywhere except for \(g(0)=1\); if we now arrange the rational numbers in a sequence \(r_1, r_2, \ldots\), then the function
\[g_n(t)=g(t-r_1)+g(t-r_2)+\ldots+g(t-r_n)\]
still belongs to the system \(G\), while the function
\[h(t)=\lim g_n(t)=g(t-r_1)+g(t-r_2)+\ldots\]
is one at every rational argument and zero at the irrational ones, and so is discontinuous everywhere. Another representation (Dirichlet) of the same function as a limit of limits of continuous functions is
\[h(t)=\lim_m\lim_n(\cos m!\,\pi t)^{2n}.\]

It is instructive, by way of contrast, to consider the same case with a different definition of the limit. If, allowing only \emph{bounded} functions \(x=x(t)\) for simplicity, we define the distance \(\overline{xy}\) as the least upper bound\Fn{Cf. \Go{en-K7-9}{Chap. VII, § 9}. The least upper bound of a function is the least upper bound of the \emph{set} of its values.} of \(|x(t)-y(t)|\), then the distance axioms (\Go{en-f-211}{p. 211}) hold, and the neighborhoods \(U_x\) defined by this distance satisfy the neighborhood axioms. If we restrict ourselves to rational “radii” \(\varrho\) (in the condition \(\overline{xy}<\varrho\)), then the first axiom of countability (E) holds as well, and so does Theorem III, which says that \NFolio{268}the elements of \(A_\alpha\) are the limits of convergent sequences of elements from \(A\). But the convergence condition is now different from the one we just used: we have
\[x=\lim x_n\]
if almost all the \(x_n\) lie in every neighborhood \(\overline{xy}<\varrho\), and the necessary and sufficient condition for this is that for every positive number \(\varrho\), from a certain index on,
\[|x_n(t)-x(t)|<\varrho\]
holds \emph{for all} \(t\). This is more than mere convergence of \(x_n(t)\) to \(x(t)\) for each individual \(t\): it is \emph{uniform} convergence. If \(F\) is now the set of continuous functions \(f(t)\), then \(F_\alpha\) is the set of limit functions defined by uniformly convergent sequences of continuous functions, and these are, as we know, continuous again (cf. also \Go{en-K9-4}{Chap. IX, § 4}); so \(F_\alpha=F\), and accordingly \(F_\alpha\) is closed, as it must be in the theory of neighborhoods.

\UnitStart{K8-3}{2}{§ 3. The Second Axiom of Countability}{0}
\SecTitle{§ 3. The Second Axiom of Countability.}
We now examine the scope of the stronger axiom (F), by which the set of all distinct neighborhoods \(U\) is only countable. We accordingly denote them by \(U_1,\penalty300  U_2,\penalty300  \ldots,\penalty300  U_n,\penalty300  \ldots\). As before, let \(U_x\) mean a neighborhood of the point \(x\) (not all the \(U_n\) that contain \(x\) need be defined as neighborhoods of \(x\)). By (F), the set of distinct \(U_x\) is at most countable, so (E) follows from (F). We note that in admitting (F) we assume that the whole space \(E\) is an \emph{infinite} set.

First, \emph{condensation points} or \(\gamma\)-points, which until now we have taken into account only formally, without knowing anything positive about them, begin to play an essential part. We now see that if no point of the set \(A\) is a \(\gamma\)-point (\(\gD(A,A_\gamma)=0\)), then for every point \(a\) of the set \(A\) we can specify a neighborhood \(U_a\) that contains at most countably many points of \(A\). The set of all \emph{distinct} \(U_a\) is at most countable, so their sum too contains at most countably many points of \(A\). But since \(A\) is entirely contained in this sum, \(A\) itself is at most countable. So whereas before we knew only that for an at most countable \(A\) the set \(A_\gamma\) vanishes, we now have the (stronger) converse:

I. \emph{If \(\gD(A,A_\gamma)=0\), then \(A\) is at most countable.}

An uncountable set, then, certainly has condensation points, even among its own points; as a counterpart to this, \NFolio{269}we proved (\Go{en-K8-2}{§ 2}, II) that there certainly are infinite sets with \(\gD(A,A_\beta)=0\). Without axiom (F), Theorem I is not true, as example (2) in \Go{en-K8-1}{§ 1} shows, where a whole straight line does not have even one accumulation point; the neighborhoods defined there are not equivalent to any countable system.

We now put
\[A_v=\gD(A,A_\gamma),\quad A=A_v+A_u,\]
so that \(A_v\) is the set of condensation points of \(A\) belonging to \(A\), and \(A_u\) the set of the remaining, \emph{uncondensed} points of \(A\). We now have to consider the relation among the three decompositions
\[A=A_h+A_j,\quad A_h=\gD(A,A_\beta),\tag{1}\]
\[A=A_k+A_s,\tag{2}\]
\[A=A_v+A_u,\quad A_v=\gD(A,A_\gamma),\tag{3}\]
where \(A_h\) is the set of accumulation points belonging to \(A\), \(A_j\) the set of isolated points, \(A_k\) the kernel or largest subset of \(A\) that is dense in itself, and \(A_s\) the set of separated points (\Go{en-K7-3}{Chap. VII, § 3}).

Since the points of \(A_u\) are not condensation points of \(A\), and hence not of \(A_u\) either, \(A_u\) is \emph{at most countable} by I. It follows that \(A_{u\gamma}=0\), so by (3)
\[\begin{gathered}A_\gamma=\gS(A_{v\gamma},A_{u\gamma})=A_{v\gamma},\\ A_v\subseteqq A_\gamma=A_{v\gamma}\subseteqq A_{v\beta},\end{gathered}\]
or \(A_v\) is \emph{dense in itself}. Since \(A_k\) is the largest subset of \(A\) that is dense in itself and, by our earlier reasoning, was \(\subseteqq A_h\), it follows that
\[A_h\supseteqq A_k\supseteqq A_v,\]
hence
\[A_j\subseteqq A_s\subseteqq A_u,\]
and accordingly the last three sets are all at most countable. This gives the theorem:

II. \emph{The sets of isolated, separated, and uncondensed points of a set \(A\) are each at most countable. The set of condensation points of \(A\) that belong to \(A\) is dense in itself and hence is a subset of the kernel of \(A\).}

In particular, isolated, separated, and uncondensed sets are at most countable. If \(A\) is uncountable, so are \(A_v\), \(A_k\), \(A_h\), \(A_\gamma\), \(A_\beta\), \(A_\alpha\). Sets with an at most countable derived set are at most countable; convergent and divergent sets are countable (we already know this for convergent sets).

Notice how the formal parallel between \(\alpha\)-, \(\beta\)-, and \(\gamma\)-points that prevailed in the preceding chapter is broken \NFolio{270}by the axioms of countability. Among uncountable sets there is no counterpart to divergent and convergent sets, that is, there is no uncountable set without a condensation point or with a single condensation point.

We can now also complete the iteration formulas of \Go{en-K8-3}{§ 3}, (5), in the preceding chapter. If a set is contained in the set of its condensation points (\(B\subseteqq B_\gamma\)), then, since \(B_\gamma\) is closed,
\[B_\gamma\subseteqq B_{\gamma\gamma}\subseteqq B_{\gamma\beta}\subseteqq B_{\gamma\alpha}=B_\gamma,\]
hence
\[B_\gamma=B_{\gamma\alpha}=B_{\gamma\beta}=B_{\gamma\gamma}.\]
Now by \(A_v\subseteqq A_\gamma=A_{v\gamma}\) this applies to \(B=A_v\), and since in this case \(B_\gamma=A_\gamma\), we have for any set \(A\)
\[A_\gamma=A_{\gamma\alpha}=A_{\gamma\beta}=A_{\gamma\gamma},\]
which means that \(A_\gamma\) is \emph{perfect}.

From the equation
\[A_\alpha=\gS(A,A_\beta),\]
by taking the sets of \(\beta\)- and \(\gamma\)-points, we get the already familiar equation
\[A_{\alpha\beta}=\gS(A_\beta,A_{\beta\beta})=A_\beta\quad(\text{since }A_{\beta\beta}\subseteqq A_{\beta\alpha}=A_\beta)\]
and the new one
\[A_{\alpha\gamma}=\gS(A_\gamma,A_{\beta\gamma})=A_{\beta\gamma}\quad(\text{since }A_\gamma=A_{\gamma\gamma}\subseteqq A_{\beta\gamma}).\]
This gives us the following table of the nine sets \(A_{\alpha\alpha}\ldots A_{\gamma\gamma}\), in which the only sets that cannot in general be expressed as sets with a single index are \(A_{\beta\beta}\) and \(A_{\alpha\gamma}=A_{\beta\gamma}\):
\[\left\{\begin{aligned}&A_{\alpha\alpha}=A_\alpha,&&A_{\alpha\beta}=A_\beta,&&A_{\alpha\gamma}=A_{\beta\gamma},\\&A_{\beta\alpha}=A_\beta,&&A_{\beta\beta}=A_{\beta\beta},&&A_{\beta\gamma}=A_{\alpha\gamma},\\&A_{\gamma\alpha}=A_\gamma,&&A_{\gamma\beta}=A_\gamma,&&A_{\gamma\gamma}=A_\gamma.\end{aligned}\right.\tag{4}\]
Further iteration, as we can see at once from the table, would yield no new sets apart from the higher derived sets \(A_{\beta\beta\beta}\) and so on. Each set contains as subsets the one below it and the one to its right, so
\[A_\alpha\supseteqq A_\beta\supseteqq A_{\beta\beta}\supseteqq A_{\alpha\gamma}=A_{\beta\gamma}\supseteqq A_\gamma.\]

Further consequences of (F) concern regions and closed sets.

III. \emph{A set of pairwise disjoint regions is at most countable.}

For if we set aside the empty region, should it belong to the set, we can assign to each \(G\) in the set a \(U_n\subseteqq G\); these \(U_n\) are pairwise distinct and their set is at most countable.

\NFolio{271}We also saw in \Go{en-K7-2}{Chap. VII, § 2}, (7) that every nonempty region can be written as the sum of the neighborhoods it contains; here this gives the formula
\[G=\gS(U_m,U_n,\ldots),\tag{5}\]
where \(m, n, \ldots\) are natural numbers. This representation, which includes all the neighborhoods contained in \(G\), is not, incidentally, the only one. Thus to each (nonempty) set of natural numbers \(m, n, \ldots\) there corresponds a (nonempty) region, and conversely to each region there correspond one or more sets of natural numbers. The set of all sets of natural numbers has the cardinality \(2^{\aleph_0}=\aleph\) of the continuum, and so there are at most \(\aleph\) distinct regions and, as their complements, at most \(\aleph\) distinct closed sets. On the other hand, there are at least that many.\Fn{In Euclidean space we could simply appeal to the set of concentric balls with arbitrary radii.} For let \(A\) be an infinite isolated set; the existence of such sets is assured by \Go{en-K8-2}{§ 2}, and by II, \(A\) is countable,
\[A=\{a_1,a_2,\ldots,a_n,\ldots\}.\]
For each point \(a_n\) we can specify a neighborhood \(U_{a_n}=V_n\) that contains no point of \(A\) other than \(a_n\). To each set of natural numbers \(m, n, \ldots\) there then corresponds a region
\[G=\gS(V_m,V_n,\ldots)\]
that has in common with \(A\) exactly the points \(a_m, a_n, \ldots\), and distinct sets of numbers give distinct regions. Thus:

IV. \emph{The set of distinct regions and the set of distinct closed sets have the cardinality of the continuum.}

In particular, there are at most \(\aleph\) finite sets and at most \(\aleph\) points (cf. also \Go{en-f-272}{p. 272}).

\KlA
In Euclidean space, then, the regions and closed sets make up only a small part of all point sets, since the set of all point sets has, after all, cardinality \(2^{\aleph}>\aleph\); and we see how enormously it restricts the generality of a set to require it to be closed or to be a region. Sets dense in themselves, on the other hand, in a sense the counterpart of closed sets (compare the defining requirements \(A\supseteqq A_\beta\) and \(A\subseteqq A_\beta\)), form a system of the same cardinality \(2^{\aleph}\) as the system of all point sets. For example, the set \(R\) of rational points plus an arbitrary subset \(J'\) of the set \(J\) of irrational points is a set dense in itself, \NFolio{272}and since \(J\) has cardinality \(\aleph\), the \(J'\) form a system of cardinality \(2^{\aleph}\).

As the reader may show with the help of the formula \(\aleph^{\aleph_0}=\aleph\), there are also only \(\aleph\) countable and \(\aleph\) at most countable point sets, hence \(\aleph\) isolated, separated, uncondensed sets, and so on.

\KlE
By \Go{en-K7-2}{Chap. VII, § 2}, (6), the intersection of all the neighborhoods of \(x\) consists of the point \(x\) alone, which gives a formula of the form
\[\{x\}=\gD(U_m,U_n,\ldots).\tag{6}\]
The same reasoning as for (5) again shows that \(E\), as a set of points, has at most the cardinality of the continuum. Of course, we cannot claim in general that it has exactly this cardinality, since by the theory of relativity every infinite subset of \(E\) is itself a space with the second axiom of countability.

We also have the theorem:

V. \emph{The sum of an arbitrary system of regions can always be replaced by a sum of at most countably many regions of the system.}

Let regions \(G_i\supset 0\) be assigned to the elements \(i\) of a set \(J\), and let \(S=\gS_i G_i\). If we write each \(G_i\) as a sum of neighborhoods by (5), then by the associative law, keeping only distinct summands, we have
\[S=\gS(U_m,U_n,\ldots)=\gS(V_1,V_2,\ldots),\]
where each \(V_n\) is contained in at least one \(G_{i_n}\). Hence
\[S\subseteqq\gS(G_{i_1},G_{i_2},\ldots)\subseteqq\gS_i G_i=S,\]
so \(S=\gS(G_{i_1},G_{i_2},\ldots)\), with at most countably many summands.

We can therefore strengthen Borel's theorem and its converse (\Go{en-K7-4}{Chap. VII, § 4}, II III): in the former the sequence of regions may be replaced by an arbitrary system of regions, and in the latter, conversely, the system by a sequence. They then read:

VI (Borel's theorem). \emph{If a compact closed set is contained in the sum of an arbitrary system of regions, then it is already contained in a sum of finitely many regions of this system.}

VII (Converse of Borel's theorem). \emph{If, for every sequence of regions in whose sum the set \(A\) is contained, \(A\) is already contained in a sum of finitely many} \NFolio{273}\emph{regions of that sequence, then \(A\) is compact and closed.}

A final consequence of (F) concerns relative density (\Go{en-K7-8}{Chap. VII, § 8}). Recall first that the neighborhoods defined by \emph{distances} in a space in which a countable set is dense are equivalent to a countable system of neighborhoods (\Go{en-K8-1}{§ 1}, example (4)). Conversely, without using the concept of distance, we can conclude from (F) that a countable set is dense in the space, or, more generally:

VIII. \emph{For any set \(B\) there is a set \(A\) that is at most countable and dense with respect to \(B\); in particular, there is such a set that is a subset of \(B\) (and thus dense in \(B\)).}

For if (apart from the trivial case \(B=0\)) \(U_m, U_n, \ldots\) are the distinct neighborhoods of all points of \(B\), and we choose arbitrary points \(a_m, a_n, \ldots\) from them, then the set \(A\) of distinct points so chosen is at most countable. Every neighborhood of a point of \(B\) contains a point of \(A\), so \(A\) is dense with respect to \(B\). In particular, the \(a_m, a_n, \ldots\) can be chosen as points of \(B\) itself. In this case \(A\subseteqq B\), \(A_\alpha=B_\alpha\), \(A_\beta=B_\beta\); so every set \(B_\alpha\), that is, every closed set, can be represented as the set of \(\alpha\)-points of an at most countable set \(A\), and every derived set \(B_\beta\) as the derived set of an at most countable set \(A\). That every closed set is also a derived set can be proved only under a further restriction (IX).

If \(U_m\) also contains points of \(E-B\), then \(a_m\) can be chosen from among them. In the extreme case it is even possible to choose \(A\) dense with respect to \(B\) and disjoint from \(B\) (\(\gD(A,B)=0\)): this is possible if and only if every neighborhood of a point of \(B\) also contains a point of \(E-B\), that is, if \(E-B\) is dense with respect to \(B\), or, what comes to the same thing, if \(E-B\) is absolutely dense (in \(E\)).

In a \emph{metric} space we can add a few things to Theorem VIII.

IX. \emph{In a metric space \(E\) with a countable dense subset, every closed set \(\subseteqq E_\beta\) is a derived set.}

First let \(A=\{a_1,a_2,\ldots\}\) be a countable set \(\subseteqq E_\beta\). To each point \(a_n\) we assign a spherical neighborhood \(V_n\) of radius \(\frac{1}{n}\), and in each \(V_n\) we place a set \(B_n\) converging to \(a_n\), which is possible since \(a_n\) is assumed to be an accumulation point of \(E\). For the (countable) set \(B=\gS(B_1,B_2,\ldots)\) we first have \(B_\beta\supseteqq A\). On the other hand, \(B_\beta\subseteqq A_\alpha\), that is, a point \(y\) not belonging to \(A_\alpha\) does not belong to \(B_\beta\) either. For \(y\) has a \NFolio{274}neighborhood \(U_y\), of radius \(2\varrho\), that contains no point of \(A\); for \(\frac{1}{n}\leqq\varrho\), the distance of \(y\) from all points of \(V_n\) or of \(B_n\) is \(>\varrho\). So \(y\) is not an accumulation point of \(\gS(B_n,B_{n+1},\ldots)\), nor is it one of \(\gS(B_1,\penalty300 B_2,\penalty300 \ldots,\penalty300 B_{n-1})\), since this set has only the accumulation points \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_{n-1}\); therefore \(y\) is not an accumulation point of \(B\). From \(A\subseteqq B_\beta\subseteqq A_\alpha\), on taking the \(\alpha\)-sets, we get \(A_\alpha=B_{\beta\alpha}=B_\beta\); \(A_\alpha\) is the derived set of \(B\). Now every closed infinite set can be represented as \(A_\alpha\) with countable \(A\); hence every closed infinite set \(\subseteqq E_\beta\) can be represented as \(B_\beta\).

If \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m\}\) is finite and \(B_n\) a set converging to \(a_n\), we have at once \(A=B_\beta\) with \(B=\gS(B_1,\penalty300 B_2,\penalty300 \ldots,\penalty300 B_m)\). This proves Theorem IX in all cases.

The set \(B_n\) can obviously be taken from any set of which \(a_n\) is an accumulation point. If, for example, \(H\) is the boundary of the region \(G\), and \(A\) is at most countable and dense in \(H\) (\(A_\alpha=H\)), then each point \(a_n\) is an accumulation point of the region \(G\); so \(B_n\) and \(B\) can be taken from \(G\). The boundary of the region \(G\) can therefore be represented as the derived set of a subset \(B\) of \(G\) (\(H=B_\beta\)); \(B\) is an isolated set, since \(\gD(B,B_\beta)=\gD(B,H)=0\). This is often used in the theory of functions, among other things to prove Weierstrass's \emph{existence theorem}: for a plane (connected) region \(G\) there is always a function regular in \(G\) that cannot be continued beyond \(G\) (a single-valued analytic function with region of existence \(G\)). For we impose the points of \(B\) on this function as zeros and so make the points of the boundary \(H\) singular points.

X. \emph{In every compact set of a metric space there is an at most countable set dense in it.}

If we assign to each point \(a\) of the compact set \(A\) a neighborhood \(U_a\) of fixed radius \(\varrho\), then \(A\) lies in a finite number of these neighborhoods.\Fn{This does not follow from Borel's Theorem VI, even if we assume \(A\) is closed, for of course Theorem X is to be proved independently of the second axiom of countability.} For otherwise we could choose a sequence of points \(a_n\) so that \(a_2\) did not lie in \(U_{a_1}\), \(a_3\) lay in neither \(U_{a_1}\) nor \(U_{a_2}\), and so on; these points would then have pairwise distances \(\geqq\varrho\), and their set would obviously have no accumulation point. --- So the centers of these finitely many neighborhoods form a finite set \(A_\varrho\subseteqq A\) such that for every point of \(A\) there is a point of \(A_\varrho\) at distance \(<\varrho\). If we take \NFolio{275}\(\varrho=1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\) in this construction, then the at most countable set \(\gS(A_1,\penalty300 A_{\frac{1}{2}},\penalty300 A_{\frac{1}{3}},\penalty300 \ldots)\) is dense in \(A\).

Thus every compact set of a metric space has at most the cardinality of the continuum (\Go{en-f-272}{p. 272}).

\UnitStart{K8-4}{2}{§ 4. Point Sets and Ordinal Numbers}{0}
\SecTitle{§ 4. Point Sets and Ordinal Numbers.}
In G. Cantor's theory of point sets, the theory of \emph{ordinal numbers} plays an essential part; indeed, it was probably developed in the first place for just this purpose. E. Lindelöf realized that the concept of condensation points (which, incidentally, already occurs in Cantor) lets us dispense with ordinal numbers, and our treatment follows this course by defining at a stroke the \emph{kernel} \(A_k\), which appears in Cantor as the final member of a well-ordered series of sets, as the largest subset of \(A\) that is dense in itself. Nevertheless, ordinal numbers will keep their place in the theory of point sets, for reasons both historical and mathematical. They allow us to analyze the structure of given sets more finely by distinguishing accumulation points of different orders: an analysis that has been of valuable service, for instance, in investigations in the theory of functions (as in Mittag-Leffler's existence proofs for functions with prescribed singular points), though it brings us not one step nearer to the cardinality problem for point sets than the other, more summary treatment of the uncountable. Of course, we do not mean to build up the theory of point sets all over again with ordinal numbers; instead, we fit the relation between the two into our system. To come as close as possible to Cantor's theory, we assume a space in which the \emph{second axiom of countability} (F) holds, though we note that our argument could also be carried through without this assumption (the least cardinality \(\aleph_\sigma\) of a system of neighborhoods equivalent to the originally given system of the \(U_x\) would then play the part that the cardinal number \(\aleph_0\) plays in what follows).

Under this assumption we have the following fundamental theorem:

I. \emph{An ascending or descending well-ordered set of distinct regions or closed sets is at most countable.}

The theorem contains four assertions.

First, let an ascending well-ordered set of regions \NFolio{276}be given; that is, let the ordinal numbers \(0,\penalty300  1,\penalty300  \ldots,\penalty300  \xi,\penalty300  \ldots\) (\(\xi<\lambda\)), whose set we denote as before by \(W(\lambda)\) or, more briefly, by \(W\), be assigned regions \(G_0,\penalty300  G_1,\penalty300  \ldots,\penalty300  G_\xi,\penalty300  \ldots\) in such a way that
\[G_\xi\subset G_\eta\text{ for }\xi<\eta.\]
The assertion is that \(W\) is at most countable (so \(\lambda<\omega_1\), and \(\lambda\) is a finite number or one belonging to \(Z(\aleph_0)\)). It is obviously enough to prove this for the case where \(W\) has no last element (\(\lambda\) a limit number).

Using the formula
\[G=\gS(U_m,U_n,\ldots),\]
let us write each region as the sum of the neighborhoods contained in it. If \(G\subset G'\), then all the summands of \(G\) are also summands of \(G'\), but not conversely; there is thus at least one \(U_n\) contained in \(G'\) but not in \(G\). So we assign to each index \(\xi\) a \(U_n=V_\xi\) contained in \(G_{\xi+1}\) but not in \(G_\xi\). For \(\xi<\eta\), \(V_\xi\) and \(V_\eta\) are then distinct: for \(V_\xi\subseteqq G_{\xi+1}\subseteqq G_\eta\), while \(V_\eta\) is not contained in \(G_\eta\). Since the set of all distinct neighborhoods is countable by (F), the set of the \(V_\xi\) is at most countable, so the set of the \(G_\xi\) is at most countable as well.

If, second, we have a descending well-ordered set of regions, so that
\[G_\xi\supset G_\eta\text{ for }\xi<\eta,\]
let \(V_\xi\) now be a \(U_n\) contained in \(G_\xi\) but not in \(G_{\xi+1}\). For \(\xi<\eta\) we have \(V_\eta\subseteqq G_\eta\subseteqq G_{\xi+1}\), while \(V_\xi\) is not contained in \(G_{\xi+1}\), so \(V_\xi\neq V_\eta\), and the rest is as before.

Passing to \emph{complements}, we see that an ascending or descending set of regions corresponds to a descending or ascending set of closed sets, which completes the proof of Theorem I.

The theorem also holds for relative regions and relatively closed subsets of a set \(M\); for if we develop the theory of relativity (\Go{en-K7-6}{Chap. VII, § 6}) with \(M\) as the ambient space, the relative neighborhoods in question are the sets \(\gD(M,\penalty300 U_1),\penalty300  \gD(M,\penalty300 U_2),\penalty300  \ldots\), and the distinct ones among them form an at most countable system. Thus:

II. \emph{An ascending or descending well-ordered set of distinct relative regions of \(M\) or of distinct sets closed in \(M\) is at most countable.}

Let us denote the sets in question by \(A_\xi\) and now drop only the assumption that they are distinct, thus replacing the \NFolio{277}relations \(A_\xi\subset A_\eta\), \(A_\xi\supset A_\eta\) by \(A_\xi\subseteqq A_\eta\), \(A_\xi\supseteqq A_\eta\), respectively. Then if the set \(W(\lambda)\) of indices is uncountable (so for \(\lambda\geqq\omega_1\)), at most countably many of the \(A_\xi\) can be distinct. There is therefore an ordinal number \(\eta<\omega_1\) such that
\[A_\eta=A_{\eta+1}=\ldots=A_\zeta=\ldots\quad(\zeta>\eta),\]
that is, after \emph{at most countably many} steps we reach a \emph{last set} \(A_\eta\), in the sense that all subsequent sets agree with it.

We apply this as follows. Suppose some law assigns to every set \(M\) a set \(\varphi(M)\) \emph{closed} \emph{in} \(M\). For all finite or countable ordinal numbers \(\xi<\omega_1\), we then define a set \(A_\xi\) by induction as follows:

\emph{Let \(A_0\) be an arbitrary given set \(A\), and for \(\eta>0\) let}
\[A_\eta=\gD_\xi\varphi(A_\xi)\quad(\xi<\eta).\tag{1}\]
Much as with the normal functions defined by iteration (\Go{en-f-116}{p. 116}), we see at once that for \(\xi<\eta\) we have
\[\varphi(A_\eta)\subseteqq A_\eta\subseteqq\varphi(A_\xi)\subseteqq A_\xi,\]
so the \(A_\xi\) and \(\varphi(A_\xi)\) form a descending well-ordered series of sets (not necessarily distinct). It follows that
\[A_{\xi+1}=\varphi(A_\xi),\tag{2}\]
hence that
\[A_\eta=\gD_\xi A_{\xi+1}\quad(\xi<\eta)\]
and, for a limit number \(\eta\), also that
\[A_\eta=\gD_\xi A_\xi\quad(\xi<\eta);\tag{3}\]
the first of these sets are
\[\begin{aligned}&A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots\\&A_\omega=\gD(A_0,A_1,A_2,\ldots),\quad A_{\omega+1}=\varphi(A_\omega),\ldots.\end{aligned}\]

It follows by induction from (1) that all these sets are \emph{closed} in \(A\); for if \(A_\xi\) is closed in \(A\), then \(\varphi(A_\xi)\) is closed in \(A_\xi\) and hence in \(A\), and the same holds for \(A_\eta\) as an intersection of such sets.

By II we now reach a last (smallest) set \(A_\eta\) with which all subsequent sets agree, and this happens as soon as \(A_\eta=A_{\eta+1}\); we take \(\eta\) to be the least number\Fn{If \(A_\eta=0\) and \(A\) is a closed compact set, then \(\eta\) is not a limit number. This follows from Cantor's intersection theorem (\Go{en-K7-4}{Chap. VII, § 4}, I), since as a limit number \(\eta\) would be cofinal with \(\omega\).} for which \NFolio{278}this equation holds, so that for \(\xi<\eta\) we have \(A_\xi\supset A_{\xi+1}\). If we also put
\[R_\xi=A_\xi-A_{\xi+1}=A_\xi-\varphi(A_\xi),\tag{4}\]
we have the decomposition
\[A=\sum_\xi R_\xi+A_\eta\quad(\xi<\eta).\tag{5}\]
For a point of \(A\) either belongs to \(A_\eta\) or it does not; in the latter case let \(A_\zeta\) (\(\zeta\leqq\eta\)) be the set of least index to which it does not belong. Then \(\zeta>0\), and by (3) it is not a limit number; so, putting \(\zeta=\xi+1\) (\(\xi<\eta\)), we see that the point in question still belongs to \(A_\xi\) but no longer belongs to \(A_{\xi+1}\), and thus belongs to \(R_\xi\).

\Figs{\HF{9}}
\emph{First example: Coherences.} Let
\[\varphi(M)=\gD(M,M_\beta)=M_h\tag{A}\]
be the set of accumulation points of \(M\) that belong to \(M\); since \(M_\beta\) is closed, this is a set closed in \(M\), which G. Cantor called the (first) \emph{coherence} of \(M\). The difference
\[M-\varphi(M)=M_j=M_\alpha-M_\beta\]
is the set of isolated points of \(M\) and so is at most countable; it is, incidentally, a difference of closed sets (the \emph{adherence} of \(M\)). Thus this process leads, by splitting off the isolated points each time, to the coherences
\[A_0=A,\quad A_1=A_h,\quad A_2=A_{hh},\quad A_3=A_{hhh},\ldots,\]
then to
\[A_\omega=\gD(A,A_h,A_{hh},\ldots),\quad A_{\omega+1}=A_{\omega h},\ldots,\]
and so on to the \emph{last coherence} \(A_\eta\), which agrees with \(A_{\eta+1}=A_{\eta h}\) and hence is \emph{dense in itself} (but may be empty). \emph{This last coherence is the kernel of \(A\)}, that is, the largest subset of \(A\) that is dense in itself or, as we defined it, the sum of all subsets of \(A\) that are dense in themselves. For a subset of \(M\) that is dense in itself is also a subset of \(M_h\); thus a subset of \(A\) that is dense in itself is contained, as we see at once, in all the coherences, and accordingly \(A_k\) is contained in \(A_\eta\), but \(A_\eta\), being dense in itself, is also contained in \(A_k\). In the decomposition (5), then, \(A_\eta\) is the kernel, and the other part, or the sum of the adherences
\[\sum R_\xi=\sum A_{\xi j}=A_s,\]
is the separated part of \(A\). So we see how these sets, which we \NFolio{279}defined at a stroke\Fn{In return, as we noted at the outset, here we have a finer analysis of the set \(A\) and its separated part \(A_s\); we can classify the sets by the index \(\eta\) of the last coherence, and the like.}, can also be reached by successively splitting off the isolated points (but carrying the process on into the infinite). From the last formula G. Cantor also inferred what we already know from another argument, that \(A_s\) is at most countable, since \(A_s\) appears as the sum of at most countably many isolated, hence at most countable, sets \(R_\xi\).

If the set \(A\) is, in particular, \emph{closed}, the coherences become the \emph{derived sets}
\[A_0=A,\quad A_1=A_\beta,\quad A_2=A_{\beta\beta},\ldots,\]
and we reach a \emph{last derived set} \(A_\eta\), which is the kernel \(A_k\) (perfect in this case).

Let us consider the coherences of an arbitrary set \(A\) and at the same time those of \(B=A_\alpha\):
\[\begin{aligned}&A_0=A,\quad A_1=A_h,\quad A_2=A_{hh},\ldots,\\&B_0=B,\quad B_1=B_h,\quad B_2=B_{hh},\ldots.\end{aligned}\]
The latter are the derived sets of \(B\), and hence, since \(B_\beta=A_{\alpha\beta}=A_\beta\), also of \(A\), that is,
\[B_1=A_\beta,\quad B_2=A_{\beta\beta},\ldots.\]
The last \emph{coherence} of \(A\) is the kernel \(A_k\); the last \emph{derived set} of \(A\) is the kernel \(B_k\), with \(A_k\subseteqq B_k\). If the last derived set vanishes, so does the last coherence, but not conversely.

If, for example (as on \Go{en-f-255}{p. 255}), \(A\) is an isolated plane set whose derived set is the axis of abscissas or some other perfect set, then already the first coherence \(A_h=0\), while all the derived sets \(A_\beta=A_{\beta\beta}=\ldots\) are nonempty.

The \emph{well-ordered linear sets} (sets of real numbers) show that there really are sets whose last coherence \(A_\eta\) is reached only after an infinite series of steps, and even with arbitrarily large index \(\eta\) (\(<\omega_1\)). A set of real numbers, taken in order of magnitude, is an ordered set; by \Go{en-K4-7}{Chap. IV, § 7}, I, the dense set of all real numbers contains countable sets of arbitrary type, in particular of well-ordered type. Conversely, incidentally, a well-ordered set \(A=\{a_1,a_2,\ldots\}\) of real numbers is at most countable, since the corresponding half-lines (\(x\geqq a_1, x\geqq a_2, \ldots\)) form a descending series of closed sets. To avoid exceptional cases, let us restrict ourselves to sets \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_\lambda\}\) with a last element; \(A\) is similar to the \NFolio{280}set \(W=\{1,\penalty300 2,\penalty300 \ldots,\penalty300 \lambda\}\).\Fn{For \(\lambda=0\) we take \(W\) and \(A\) to be the empty set, as should be kept in mind in what follows.} Then \(A_\beta\) is similar to the set of limit numbers contained in \(W\). For if \(x\) (\(\leqq a_\lambda\)) is an accumulation number of \(A\), and \(\eta\) the least index for which \(x\leqq a_\eta\), so that \(a_\xi<x\leqq a_\eta\) for \(\xi<\eta\), then \(\eta\) must be a limit number and \(x\) must be identical with the least number \(x_\eta\) that exceeds all the \(a_\xi\). Now the set of limit numbers contained in \(W\) is \(W_1=\{\omega 1,\penalty300 \omega 2,\penalty300 \ldots,\penalty300 \omega\mu\}\), where \(\mu\) is the number determined by \(\omega\mu\leqq\lambda<\omega(\mu+1)\) (\Go{en-K5}{Chap. V}, \Go{en-f-109}{p. 109}), and \(A_\beta=\{x_{\omega 1},\penalty300 x_{\omega 2},\penalty300 \ldots,\penalty300 x_{\omega\mu}\}\) is similar to \(W_1\) or \(W'=\{1,\penalty300 2,\penalty300 \ldots,\penalty300 \mu\}\); for \(\mu=0\) all these sets vanish. Conversely, this gives a way, for a prescribed \(\mu\), to construct a \emph{closed} linear set \(A_\beta\) similar to \(W'\) (by choosing \(\lambda=\omega\mu\), for example); accordingly we will assume straight away that \(A\) is closed, and \(A_\beta=\{a_{\omega 1},\penalty300 a_{\omega 2},\penalty300 \ldots,\penalty300 a_{\omega\mu}\}\) is then the set of those \(a\) whose indices are limit numbers, or, in other words, run through the set \(W_1\). If we write this as \(A_\beta=\{b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_\mu\}\), then \(A_{\beta\beta}=\{b_{\omega 1},\penalty300 b_{\omega 2},\penalty300 \ldots,\penalty300 b_{\omega\nu}\}\) is the set of those \(b\) whose indices are limit numbers, or of those \(a\) whose indices are multiples of \(\omega^2\), that is, run through the set \(W_2=\{\omega^2 1,\penalty300 \omega^2 2,\penalty300 \ldots,\penalty300 \omega^2\nu\}\); here \(\nu\) is determined by \(\omega^2\nu\leqq\lambda<\omega^2(\nu+1)\). In general we assert: \emph{the \(\xi\)th derived set \(A_\xi\) is the set of those \(a\) whose indices are multiples of \(\omega^\xi\)}, and thus run through the set
\[W_\xi=\{\omega^\xi 1,\omega^\xi 2,\ldots,\omega^\xi\lambda_\xi\},\]
where \(\omega^\xi\lambda_\xi\leqq\lambda<\omega^\xi(\lambda_\xi+1)\); for \(\lambda_\xi=0\), \(W_\xi\) and \(A_\xi\) vanish. This assertion is easy to prove by recursion: the step from \(\xi\) to \(\xi+1\) is plain, and for a limit number \(\eta\) we have \(W_\eta=\gD_\xi W_\xi\), that is, a number that is a multiple of every \(\omega^\xi\) (for \(\xi<\eta\)) is also a multiple of \(\omega^\eta\) (if \(\alpha=\omega^\eta\beta+\gamma\), \(\gamma<\omega^\eta\), we cannot always have \(\gamma\geqq\omega^\xi\); so if \(\gamma<\omega^\xi\) for some \(\xi\), then \(\alpha=\omega^\xi\cdot\omega^{-\xi+\eta}\beta+\gamma\) is divisible by \(\omega^\xi\) only for \(\gamma=0\), that is, if \(\alpha\) is divisible by every \(\omega^\xi\), it is also divisible by \(\omega^\eta\)).

Thus, for example, for \(\lambda\geqq\omega^\xi\) the set \(A\), of type \(\lambda+1\), has a \(\xi\)th derived set that certainly does not vanish; on the other hand, for \(\omega^\eta>\lambda\) the \(\eta\)th derived set is empty, and so the last derived set, which is empty, is not reached until an index \(>\xi\). For \(\lambda=\omega^\xi\), \(A_\xi\) consists of \(a_\lambda\) alone, and the next derived set \(A_{\xi+1}\) is zero.

\emph{Second example: Residua.} Let
\[\psi(M)=M_\alpha-M\]
\NFolio{281}be the set of accumulation points of \(M\) that do not belong to \(M\) (the border of the complement \(E-M\)), and let
\[\varphi(M)=\psi\left(\psi(M)\right)\tag{B}\]
be the set formed by applying \(\psi\) twice. While \(\psi(M)\) is disjoint from \(M\), \(\varphi(M)\) is a set \emph{closed in \(M\)}; for if we put
\[\psi(M)=N,\quad\varphi(M)=M',\]
so that
\[M_\alpha=M+N,\quad N_\alpha=M'+N,\]
then \(N\subseteqq M_\alpha\), hence \(N_\alpha\subseteqq M_\alpha\), and consequently \(M'\subseteqq M\) and
\[M'=\gD(M,N_\alpha).\]
We note also that, as in the preceding process,
\[M-\varphi(M)=M_\alpha-N_\alpha\]
is a \emph{difference of closed sets}, but need no longer be finite or countable.

By definition \(\psi(M)\subseteqq M_\beta\), hence \(\varphi(M)\subseteqq M_{\beta\beta}\) and in any case \(\varphi(M)\subseteqq M_h\); so this process too frees \(M\) of its isolated points. But in general it is much more vigorous than forming coherences, since, for instance, it splits off all the interior points as well. For \(\psi(M)\) is contained in the \emph{boundary} \(M_g\), and \(\varphi(M)\) in its derived set; since \(M_g\) is closed, we also have \(\varphi(M)\subseteqq M_g\), so \(\varphi(M)\subseteqq M_r\). A closed set or a region is at once reduced to zero by this process. We call \(\varphi(M)\) the (first) \emph{residuum} of \(M\).

If, as above, we start with an arbitrary set \(A\) and define the series of residua
\[A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots,\]
we again reach, for an index \(\eta<\omega_1\), a \emph{last residuum} \(A_\eta\), for which, then, \(A_\eta=\varphi(A_\eta)\). This set, which we will denote by \(A_l\) to show its dependence on \(A\), is, by what we have said, \emph{dense in itself} (so \(A_l\subseteqq A_k\)) and is a \emph{border set}. If it is zero, we call \(A\) \emph{reducible}\Fn{G. Cantor calls, in a much narrower sense, the separated part of a closed set a “reducible” set.}. By (5), \(A\) consists of \(A_l\) and a sum of at most countably many differences (\(R_\xi\)) of closed sets; a reducible set is itself such a sum.

The reducible sets include the separated sets, but many others as well, such as the closed sets and the regions. In general, all sets \emph{that arise from closed sets} \NFolio{282}\emph{by repeatedly taking differences}, that is, the sets of the smallest field over the ring of closed sets (\Go{en-K1-7}{Chap. I, § 7}), are \emph{reducible}, and here the last residuum \(A_\eta=0\) is reached after only finitely many steps (\(\eta<\omega\)). Indeed, by the passage cited, such a set \(A\) can be written as a difference chain
\[A=P_1-P_2+P_3-P_4+\ldots\]
with a finite number \(n\) of terms, where \(P_1\supseteqq P_2\supseteqq\ldots\supseteqq P_n\) are closed sets. If we intersect with \(A_\alpha\), the distributive law gives
\[A=\gD(A,A_\alpha)=Q_1-Q_2+Q_3-Q_4+\ldots,\]
where \(Q_m=\gD(P_m,A_\alpha)\) is again closed. Moreover, \(A\subseteqq P_1\), \(A_\alpha\subseteqq P_1\), so \(Q_1=A_\alpha\), and by the meaning of difference chains,
\[\psi(A)=A_\alpha-A=Q_2-Q_3+Q_4-\ldots\]
is a difference chain of \(n-1\) terms (or fewer if we leave out any that vanish). The next step gives \(\varphi(A)\) as a difference chain of at most \(n-2\) terms, so zero appears in the series of residua after finitely many repetitions. Conversely, a reducible set with finite index of the last residuum is a sum of finitely many sets \(R_\xi\) and so belongs to the field just mentioned.

To find still more reducible sets, we note: if \(M\) is \emph{closed in \(A\), then \(\psi(M)\) is closed in \(\psi(A)\) and \(M_l\) is closed in \(A_l\).} For
\[\psi(M)=M_\alpha-M=\gD(M_\alpha,A_\alpha-A)\]
is closed in \(\psi(A)\); next, \(\psi\psi(M)=\varphi(M)\) is closed in \(\psi\psi(A)=\varphi(A)\), and so, as follows at once by induction, each residuum \(M_\xi\) is closed in the corresponding residuum \(A_\xi\). Accordingly, \emph{every set closed in a reducible set is itself reducible.} This does not hold for arbitrary subsets; if it did, then since the space \(E\) is reducible, every set would be reducible, whereas, for example, the set \(R\) of rational points of Euclidean space agrees with \(\varphi(R)\) and hence with \(R_l\).

If \(M\) is closed in \(A\) and \(M=\varphi(M)\), then \(M=M_l\) is closed in \(A_l\); accordingly the last residuum \(A_l\) is the \emph{largest subset closed in \(A\)} for which \(M=\varphi(M)\).

If \(A+B=C\) is closed and \(M\) is closed in \(A\), then \(\psi(M)=\gD(M_\alpha,B)\) is closed in \(B\). So \(\psi(A_l)\) is closed in \(B\), and since \(\varphi\psi(A_l)=\psi\psi\psi(A_l)=\psi\varphi(A_l)=\psi(A_l)\), \(\psi(A_l)\) is also closed in \(B_l\), and likewise \(\psi(B_l)\) is closed in \(A_l\). But on the other hand, \NFolio{283}\(\psi\psi(A_l)\) is also closed in \(\psi(B_l)\), or in other words \(A_l\) is closed in \(\psi(B_l)\), so finally
\[A_l=\psi(B_l),\quad B_l=\psi(A_l).\]
Accordingly, \emph{the complement of a reducible set in a closed set is itself reducible.} For example, the sets \(A\), \(E-A\), and \(\psi(A)\) are either all reducible or none is.

Let us also indicate how to introduce the last residuum, like the last coherence, without ordinal numbers. If we start with an arbitrary but fixed set \(A\) and its complement \(B=E-A\) and define the function \(\chi(M)\) by
\[N=\gD(M_\alpha,B),\quad\chi(M)=\gD(N_\alpha,A),\]
then \(\chi(M)\) is \emph{cogredient} with \(M\) (that is, for \(M_1\subseteqq M\) we also have \(\chi(M_1)\subseteqq\chi(M)\), which does not hold for \(\varphi(M)\)). It follows at once that a sum of arbitrarily many sets \(M\) for which \(M\subseteqq\chi(M)\) again has the same property, just as a sum of arbitrarily many sets dense in themselves is dense in itself, and that on this basis we can define \emph{the largest subset \(M\) of \(A\)} with this property. But this is the last residuum, as we can easily show once we note that for every set \(M\) closed in \(A\) we have \(\chi(M)=\varphi(M)\).

To construct sets with arbitrarily high index of the last residuum as well, let \(M\) be a separated closed set (for example, a well-ordered closed set of real numbers, \Go{en-f-280}{p. 280}), let \(M_\xi\) be its derived sets, and let
\[\begin{aligned}A&=(M-M_1)+(M_2-M_3)+\ldots+(M_\omega-M_{\omega+1})+\ldots\\&=\sum_\xi(M_{2\xi}-M_{2\xi+1})\end{aligned}\]
be the sum of its adherences of even order. Put
\[A=M-B=(M-M_1)+A'.\]
Since \(M-M_1\subseteqq A\subseteqq M\) and the set \(M-M_1=M_j\) of isolated points of \(M\) is dense in \(M\) (\Go{en-f-255}{p. 255}), \(A\) too is dense in \(M\) and \(A_\alpha=M\), hence
\[\psi(A)=M-A=B=M_1-A'.\]
Further, \(M-M_1\subseteqq A\subseteqq(M-M_1)+M_2\), so \(M_1-M_2\subseteqq B\subseteqq M_1\), and by the same reasoning
\[\psi(B)=M_1-B=A',\]
or
\[\varphi(A)=(M_2-M_3)+(M_4-M_5)+\ldots.\]
It follows by induction that the \(\xi\)th residuum of \(A\) is
\[A_\xi=\sum_\eta(M_{2\eta}-M_{2\eta+1})\quad(\eta\geqq\xi)\]
\NFolio{284}and is nonempty whenever the \(2\xi\)th adherence of \(M\) does not vanish, which, as we know, can be achieved for arbitrarily large \(\xi\) (\Go{en-f-280}{p. 280}); the last residuum \(A_\eta\) is zero. For more on reducible sets, see the appendix.

\emph{Third example: Components.} If \(M\) is a nonvanishing set that is not connected, let \(\varphi(M)\) now mean a nonvanishing set closed in \(M\) whose complement \(M-\varphi(M)\) is also closed in \(M\) and is nonempty; if \(M\) is connected or zero, let \(\varphi(M)=M\). The series
\[A_0=A,\quad A_1=\varphi(A_0),\quad A_2=\varphi(A_1),\ldots\]
then leads to a last set \(A_\eta=\varphi(A_\eta)\), which is either connected or zero. If it is connected, it is a \emph{component} of \(A\); for since a component of \(M\) is either \(\subseteqq\varphi(M)\) or \(\subseteqq M-\varphi(M)\), the component \(C\) of \(A\) that has points in common with \(A_\eta\), and hence with all the \(A_\xi\), must be contained in all the \(A_\xi\). From this we get both \(C\subseteqq A_\eta\) and \(C\supseteqq A_\eta\), and hence \(C=A_\eta\). The case \(A_\eta=0\) can occur (if \(A\) does not vanish) only for a limit number \(\eta\), and we can prevent it by requiring each \(A_\xi\) to contain a given point \(a\) of \(A\); it certainly does not occur, however we choose among the possible sets \(A_\xi\), if the set \(A\) is closed, compact, and nonempty.

\UnitStart{K8-5}{2}{§ 5. Sets with the Character of a Space}{0}
\SecTitle{§ 5. Sets with the Character of a Space.}
Before we specialize our discussion further, this may be a good place to give some examples of sets whose “points” and neighborhoods sometimes differ considerably from those of Euclidean space and which nevertheless satisfy all or some of our assumptions so far. The corresponding theorems of our theory therefore hold for such sets. The \emph{interpretation} of these theorems calls for a separate investigation in each case, which for the most part we shall forgo; we have to determine, for example, what it means for a sequence to converge (\(\lim a_n=x\) or, in a metric space, \(\lim\overline{xa_n}=0\)), under what conditions a set is compact, and so on.

I. \emph{Partially metric spaces.}

We call \(E\) a partially metric space (by analogy with partially ordered sets) if distances are assigned to some of its pairs of points, not necessarily to all, and, wherever they exist, satisfy the distance axioms (\Go{en-f-211}{p. 211}). It is convenient here to give the triangle axiom the following \NFolio{285}form: \emph{if the distances \(\overline{xy}\) and \(\overline{yz}\) are defined, then \(\overline{xz}\) is also defined and \(\leqq\overline{xy}+\overline{yz}\).} By this stipulation, two points that have a distance from a third also have a distance from one another; the set \(E(x)\) of points that have a distance from \(x\) is a metric space, and \(E\) splits into a sum of pairwise disjoint metric spaces \(E(x)+E(y)+\ldots\). If we now again define a spherical neighborhood \(U_x\) of radius \(\varrho\) as the set of points \(y\) with \(\overline{xy}<\varrho\), we see at once that the neighborhood axioms still hold (for (D), if \(x\), \(y\) have a distance, the proof is as before, \Go{en-f-214}{p. 214}; if \(x\), \(y\) have no distance, then \(\gD(U_x,U_y)=0\) always). The consequences of the first axiom of countability likewise remain valid, as do those of the second if a countable set \(R\) is dense in \(E\). Convergence of a sequence of points, \(\lim a_n=x\), now means that for almost all \(n\) the distance \(\overline{xa_n}\) is defined and converges to zero as \(\frac{1}{n}\) tends to zero.

II. \emph{Adjoining ideal points.}

To a metric space \(E\) with spherical neighborhoods \(U_x\) we add one more element, which we denote by \(\infty\), giving the set \(E_\infty=E+\{\infty\}\). In this set \(E_\infty\) the \(U_x\) are still to be the neighborhoods of points \(x\) of the set \(E\); by a neighborhood \(U_\infty\), however, we mean the \emph{exterior} of a ball, namely the set of points \(y\) with \(\overline{ay}>\varrho\) (where \(a\) is a fixed point of \(E\) and \(\varrho\) is a positive number), together with the point \(\infty\) itself. This is, after all, how function theory completes the ordinary plane by adding the “point at infinity.” We see that the neighborhood axioms and the first axiom of countability continue to hold. If a countable set \(R\) is dense in \(E\), these neighborhoods are again equivalent to a system of neighborhoods that also satisfies the second axiom of countability, namely the system of neighborhoods of points of the set \(R+\{\infty\}\) with rational radii.

III. \emph{Non-Archimedean distances.}

Let distances \(\overline{xy}\) be defined in a set \(E\), except that they are no longer real numbers but elements of a non-Archimedean system of magnitudes (\Go{en-K6-11}{Chap. VI, § 11}), which we shall assume contains, with each magnitude \(\alpha\), its \(n\)th part \(\frac{1}{n}\alpha\). The magnitudes \(\overline{xy}\) must of course be \(\geqq 0\) and satisfy the distance axioms. By repeating the reasoning of \Go{en-K7-1}{Chap. VII, § 1} almost word for word, we see that the neighborhoods \(U_x\) defined by \NFolio{286}\(\overline{xy}<\varrho\) with positive \(\varrho\) again satisfy the neighborhood axioms (the arguments depend on there being, between two magnitudes \(\alpha<\beta\) of the system, a third, for example \(\frac{1}{2}(\alpha+\beta)\)). We get the simplest case, corresponding to linear sets, if we take \(E\) to be the non-Archimedean system of magnitudes itself and define the distance \(\overline{xy}\) to be the absolute value \(|x-y|\), where of course \(|\alpha|\) means whichever of the two magnitudes \(\pm\alpha\) is \(\geqq 0\). The neighborhood \(U_x\) of radius \(\varrho\) then consists of those points (magnitudes) \(y\) for which \(x-\varrho<y<x+\varrho\).\Fn{Finally, we can dispense with the metric altogether here and, in an ordered set \(E\) (with no first or last element), take the \(U_x\) to be the middle segments containing the point \(x\) (\Go{en-f-214}{p. 214}).}

The set of positive magnitudes of the system, since by assumption it has no least element, is coinitial with the inverse of a regular initial number \(\omega_\sigma\); that is, there is a set of positive magnitudes
\[\varrho_0>\varrho_1>\varrho_2>\ldots>\varrho_\xi>\ldots\quad(\xi<\omega_\sigma)\]
with no positive magnitude smaller than all of them.\Fn{In other words, the magnitude \(0\), and with it every magnitude of the system, is an \(\omega_\sigma^*\)-limit and at the same time an \(\omega_\sigma\)-limit.} Obviously, the first axiom of countability holds if and only if for this initial number we have \(\omega_\sigma=\omega\).

For the system of magnitudes \(E\), let us take the simplest case: let it consist of all lexicographically ordered complexes of real numbers
\[x=(x_0,x_1,\ldots,x_\lambda,\ldots)\quad(\lambda<\mu)\]
with the well-ordered argument \(W(\mu)\), that is, the set of ordinal numbers \(<\mu\). We must assume that the ordinal number \(\mu\) is \(>1\), since for \(\mu=1\) we would be back at the set of real numbers. According as \(\mu\) has a predecessor \(\mu-1\) or is a limit number, the set of positive complexes is coinitial with \(\omega^*\) or \(\mu^*\): in the first case with the set of complexes that have at the last place \(\mu-1\) one of the numbers \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\) and zeros everywhere else, and in the second with the set of those that have a one at just one place and zeros everywhere else. Thus the first axiom of countability holds if and only if \(\mu\) has a predecessor or is cofinal with \(\omega\). --- The second axiom of countability never holds, because a set \(A\) dense in \(E\) is never countable. For \(A\) must, for every real number \(x_0\), contain a complex lying between \((x_0,-1,\ldots)\) and \((x_0,+1,\ldots)\) and thus beginning with \(x_0\), so it must have at least the cardinality of the continuum.

\NFolio{287}Let the reader consider the case \(\mu=2\), where the complexes \(x=(x_0,x_1)\) can again be interpreted as points of the plane, but the neighborhoods have quite a different shape from the usual one: they are parallel strips with one half of each bounding straight line, or segments parallel to the axis \(x_0=0\), according as the “radius” \(\varrho=(\varrho_0,\varrho_1)\) has a positive or vanishing \(\varrho_0\) (in the latter case a positive \(\varrho_1\)). A straight line \(x_1=\text{const}\) has no accumulation point, as in the example in \Go{en-K8-1}{§ 1}, (2).

IV. \emph{The space with infinitely many dimensions.}

Let the elements of the set \(E\) be sequences of real numbers
\[x=(x_1,x_2,\ldots,x_n,\ldots)\]
for which the sum
\[x_1^2+x_2^2+\ldots+x_n^2+\ldots\]
converges. For two such sequences \(x\), \(y\) we put
\[f_n(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2\]
and, if this sequence converges,
\[f(x,y)=\lim f_n(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots.\]

We have
\[\sqrt{f_n(x,y)}\leqq\sqrt{f_n(x,z)}+\sqrt{f_n(y,z)}\]
when the roots are taken to be \(\geqq 0\); this is nothing but the triangle inequality in Euclidean space \(E_n\). In particular, if we take \(z\) to be the zero sequence, we have
\[\sqrt{f_n(x,y)}\leqq\sqrt{x_1^2+x_2^2+\ldots+x_n^2}+\sqrt{y_1^2+y_2^2+\ldots+y_n^2}\]
and from the assumed convergence of the sums of squares it follows that
\[\sqrt{f_n(x,y)}\leqq\sqrt{x_1^2+x_2^2+\ldots}+\sqrt{y_1^2+y_2^2+\ldots}\]
and from this that the (ascending, bounded) sequence \(f_n(x,y)\) converges. Thus \(f(x,y)\) always exists, and by passing to the limit in the triangle inequality for \(E_n\) we have
\[\sqrt{f(x,y)}\leqq\sqrt{f(x,z)}+\sqrt{f(y,z)}.\]
So if we define the distance by \(\overline{xy}=\sqrt{f(x,y)}\), the distance axioms are satisfied, and \(E\) is a metric space, which by analogy we can call a Euclidean space with countably many dimensions; it is also called Hilbert space. The spherical neighborhoods of its points therefore satisfy the neighborhood axioms.

A countable set is dense in it, namely the set \(R\) of points
\[r=(r_1,r_2,\ldots,r_n,0,0,0,\ldots)\]
\NFolio{288}whose coordinates are rational and eventually vanish.\Fn{The set of sequences of rational numbers, without the last condition, is not countable but has the cardinality of the continuum (\(\aleph_0^{\aleph_0}=\aleph\)).} For if \(x\) is an arbitrary point and \(\varrho\) a positive number, we can choose \(n\) so that
\[x_{n+1}^2+x_{n+2}^2+\ldots<\frac{1}{2}\varrho^2\]
and then, by the density of the set of rational points in \(E_n\), choose the rational numbers \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_n\) so that
\[(x_1-r_1)^2+(x_2-r_2)^2+\ldots+(x_n-r_n)^2<\frac{1}{2}\varrho^2.\]
Adding gives, for \(r=(r_1,\penalty300 \ldots,\penalty300 r_n,\penalty300 0,\penalty300 0,\penalty300 \ldots)\),
\[f(x,r)<\varrho^2,\quad\overline{xr}<\varrho;\]
that is, every neighborhood \(U_x\) contains a point of \(R\). As a metric space with a countable dense subset, \(E\) therefore satisfies both axioms of countability as well (after the spherical neighborhoods are replaced by equivalent ones), and everything so far remains in force.

If we want to avoid restricting ourselves to sequences with a convergent sum of squares, we again define the distance as \(\overline{xy}=\sqrt{f(x,y)}\) \emph{in the case of convergence} of \(f(x,y)=(x_1-y_1)^2+(x_2-y_2)^2+\ldots\), and so arrive at a \emph{partially metric space} in the sense of I. Everything remains valid except for the consequences of the second axiom of countability, which is not satisfied here.

In a different way, namely by defining distance by the always convergent series
\[\overline{xy}=\sum\frac{1}{n!}\frac{|x_n-y_n|}{1+|x_n-y_n|},\]
M. Fréchet has brought all sequences together into a metric space in which the countable set \(R\) defined above is again dense. An equally admissible definition of distance for \(x\neq y\) is the reciprocal \(\frac{1}{n}\) of the first place at which the two sequences of numbers differ; this can be extended to sequences of elements from an arbitrary set.

There is no shortage of modifications and generalizations that might be added here; we suggest a few to the reader as exercises:

Sequences of numbers with only finitely many numbers different from zero, or points of Hilbert space with eventually vanishing coordinates.

Complexes of numbers \(x=(x_0,\penalty300 x_1,\penalty300 \ldots,\penalty300 x_\omega,\penalty300 \ldots)\) of type \(\omega_1\), with the condition that at most countably many coordinates differ from zero and that their sum of squares converges; let the square of the \NFolio{289}distance again be defined by \((x_0-y_0)^2+(x_1-y_1)^2+\ldots+(x_\omega-y_\omega)^2+\ldots\). In this “Euclidean space of \(\aleph_1\) dimensions” no countable set is dense, but the set \(R\) of points with only finitely many nonvanishing rational coordinates is dense, and here it has cardinality \(\aleph_1\).

Sequences of numbers with cubical neighborhoods: let \(U_x\) be the set of sequences \(y\) for which the \emph{least upper bound} of the absolute values \(|x_n-y_n|\) is less than a positive number \(\varrho\).\Fn{If we were to replace this condition by \(|x_n-y_n|<\varrho\), the neighborhoods would not satisfy axiom (C) (\Go{en-f-213}{p. 213}).} By defining this bound, when it exists, as the distance \(\overline{xy}\), we get a partially metric space with the spherical neighborhoods \(U_x\). Obviously this carries over to real functions \(x=x(t)\) of an arbitrary variable. The elements \(a_1, a_2, \ldots\) converge to \(x\) if the functions \(a_1(t), a_2(t), \ldots\) converge uniformly to \(x(t)\). (Cf. the next example.)

Sequences of numbers with “rectangular boxes” for neighborhoods: let \(U_x\) be defined by the inequalities \(|x_n-y_n|<\varrho_n\) with positive \(\varrho_1, \varrho_2, \ldots\). This can be extended to sequences of elements \(x=(x_1,x_2,\ldots)\) whose elements \(x_n\) range over arbitrary topological spaces \(E_n\); if \(U_n\) is a neighborhood of \(x_n\), let the product \(U_1U_2\ldots\) (the set of all sequences \(y=(y_1,y_2,\ldots)\) in which \(y_n\) is a point of \(U_n\)) be a neighborhood of \(x\). Here too we can pass to functions of an arbitrary variable.

V. \emph{Continuous functions.}

Let the elements \(x\) of \(E\) now be real functions \(x=x(t)\) of a real variable \(t\), continuous on the interval \(0\leqq t\leqq 1\). We define the distance by
\[\overline{xy}=\max|x(t)-y(t)|,\]
the maximum of the absolute value of the difference of the two functions on the interval. The distance axioms are satisfied, and so are the neighborhood axioms for the spherical neighborhoods \(U_x\). Once again there is a countable set \(R\) dense in \(E\). For by a well-known theorem of Weierstrass, for every such function \(x(t)\) and every positive number \(\varrho\) there is a \emph{polynomial}
\[r(t)=a_0+a_1t+\ldots+a_nt^n\]
such that \(|x(t)-r(t)|<\varrho\) throughout the interval; and once there is such a polynomial at all, a little thought shows that we can take its coefficients to be rational. The countable set \(R\) of \emph{polynomials with rational coefficients} is therefore dense in \(E\); hence both axioms of countability hold for a \NFolio{290}system equivalent to the spherical neighborhoods, and all the earlier results remain valid.

Another admissible definition of distance is the nonnegative square root of
\[\int_0^1[x(t)-y(t)]^2dt;\]
let us denote it by \(\overset{\frown}{xy}\) and the spherical neighborhoods defined by it by \(V_x\) (the \(U_x\) correspond to the cubical neighborhoods of ordinary space, the \(V_x\) to its spherical neighborhoods). By a familiar estimate for integrals, if \(\overline{xy}<\varrho\) then \(\overset{\frown}{xy}<\varrho\), so every \(V_x\) contains a \(U_x\). Conversely, however, no \(V_x\) is contained in a \(U_x\), for the integral can be arbitrarily small and yet the integrand can be arbitrarily large at individual points. Thus the \(U_x\) and \(V_x\) are not equivalent and define different sets \(A_\alpha\) and so on; but for both, all our earlier theorems remain in force, since the set \(R\) named above is dense in \(E\) also when we use the \(V_x\).

We shall meet another example of the kind treated in this section in \Go{en-K8-6}{§ 6}, when we take the subsets of a metric space as the elements of a new space.

\UnitStart{K8-6}{2}{§ 6. Metric Spaces: Distances and Connectedness}{0}
\SecTitle{§ 6. Metric Spaces: Distances and Connectedness.}
We think we have now reached the point where taking the theory of neighborhoods any further would mean a loss of simplicity. A metric space, in particular, has something that is cumbersome to describe in purely topological terms, namely the relation that equal radii establish between neighborhoods of different points. In a metric space, which is what we shall assume from now on, the neighborhood axioms hold and (on replacing the neighborhoods by equivalent ones) so does the first axiom of countability, while the second characterizes metric spaces with a countable dense subset.

A set \(A\) is \emph{bounded} if the distances of its points from one another have a least upper bound \(d(A)\); this is called the \emph{width} of \(A\). Finite sets are bounded; we count the empty set among the bounded sets as well, though we assign it no width. Subsets of a bounded set are bounded; a sum of finitely many bounded sets is bounded. Compact sets are bounded, for an unbounded set obviously has divergent subsets.

\NFolio{291}The distances \(\varrho=\overline{ab}\) for pairs of points from two nonvanishing sets \(A\), \(B\) always have a greatest lower bound, the \emph{lower distance} between \(A\), \(B\),
\[\delta(A,B)=\delta(B,A)\geqq 0\]
and, if both sets are bounded, a least upper bound, the \emph{upper distance}
\[d(A,B)=d(B,A).\]
The upper distance of a set from itself is its width \(d(A,A)=d(A)\). We denote the greatest lower bound and the least upper bound of the distances \(\overline{ab}\), when \(a\) runs through the set \(A\) and \(b\) is a fixed point, by
\[\delta(A,b)=\delta(b,A),\quad d(A,b)=d(b,A)\]
instead of \(\delta(A,\{b\})\) and so on.\Fn{To avoid a clash here, we must again assume, as in previous cases (\Go{en-f-43}{pp. 43}, 85), that elements and subsets of \(E\), points and point sets, are different things, except perhaps for equations of the form \(x=\{x\}\).}

The upper distances satisfy a relation analogous to the triangle axiom:
\[d(A,B)+d(B,C)\geqq d(A,C).\tag{1}\]
For if we choose \(a\) and \(c\) so that \(\overline{ac}>d(A,C)-\varepsilon\), for an arbitrarily prescribed positive \(\varepsilon\), then for every point \(b\) we have
\[\begin{gathered}d(A,B)+d(B,C)\geqq\overline{ab}+\overline{bc}\geqq\overline{ac}>d(A,C)-\varepsilon,\\d(A,B)+d(B,C)>d(A,C)-\varepsilon\end{gathered}\]
and the last inequality, which holds for every positive \(\varepsilon\), gives (1).

The lower distances do not satisfy the triangle inequality (choose, for example, \(A\) and \(C\) with positive lower distance, and for \(B\) a set that meets both, so that \(\delta(A,B)=\delta(B,C)=0\), \(\delta(A,C)>0\)). It holds only when the middle set reduces to a point:
\[\delta(A,b)+\delta(b,C)\geqq\delta(A,C).\tag{2}\]
For if we choose \(a\) and \(c\) so that \(\overline{ab}<\delta(A,b)+\varepsilon\) and \(\overline{bc}<\delta(b,C)+\varepsilon\), then
\[\delta(A,b)+\delta(b,C)+2\varepsilon>\overline{ab}+\overline{bc}\geqq\overline{ac}\geqq\delta(A,C).\]
Special cases of (1) and (2) are
\[d(A,b)+\overline{bc}\geqq d(A,c)\tag{3}\]
and
\[\delta(A,b)+\overline{bc}\geqq\delta(A,c).\tag{4}\]
Formula (3), together with the one we get by interchanging \(b\), \(c\), says that the absolute value of the difference \(d(A,b)-d(A,c)\) is at most \NFolio{292}\(\overline{bc}\). So if \(b_n\) converges to \(c\), then \(d(A,b_n)\) converges to \(d(A,c)\), and likewise \(\delta(A,b_n)\) to \(\delta(A,c)\); in the usual language (\Go{en-K9}{Chap. IX}), \(d(A,x)\) and \(\delta(A,x)\) are \emph{continuous} functions of \(x\).

We have
\[\delta(A,B)=\delta(A_\alpha,B),\quad d(A,B)=d(A_\alpha,B);\tag{5}\]
that is, these distances are unchanged when we add to the set \(A\) its accumulation points. To prove this for \(d\), for example, let \(\varepsilon>0\) be arbitrary, \(x\) a point of \(A_\alpha\), \(a\) a point of \(A\) with \(\overline{ax}<\varepsilon\), and finally \(b\) an arbitrary point of \(B\). Then
\[\overline{xb}<\overline{ab}+\varepsilon\leqq d(A,B)+\varepsilon\]
so the \(\overline{xb}\) are bounded (that is, if \(A\) is bounded, so is \(A_\alpha\)), and \(d(A_\alpha,B)\leqq d(A,B)+\varepsilon\), hence \(d(A_\alpha,B)\leqq d(A,B)\). Since \(A_\alpha\supseteqq A\), we have on the other hand \(d(A_\alpha,B)\geqq d(A,B)\), so the two numbers are equal.

We can also say: \(A\) and \(A'\) have the same distances from \(B\) if \(A_\alpha=A'_\alpha\), that is, if (\Go{en-K7-8}{Chap. VII, § 8}) the sets \(A\), \(A'\) are \emph{dense with respect to one another} or, as we put it then, \emph{congruent} (\(A\equiv A'\)). In the lower and upper distances any set can be replaced by a congruent set.

I. \emph{If the sets \(A\), \(B\) are closed and compact, the distances \(\overline{ab}\) between their pairs of points form a closed, bounded set of numbers.}

For if \(P\) is this set and \(\sigma\) is an \(\alpha\)-number of \(P\), there is a sequence of pairs of points with \(\lim\overline{a_nb_n}=\sigma\). The sequence of the \(a_n\) then has at least one accumulation point \(a\) belonging to \(A\), so that \(\lim a_p=a\) for a suitable sequence of natural numbers \(p\), and likewise \(\lim b_q=b\) for a suitable subsequence of this sequence. Then \(\sigma=\lim\overline{a_qb_q}=\overline{ab}\), so \(\sigma\) is a distance actually attained, or a number in \(P\), which shows that this set is closed. In exactly the same way we show that \(\lim\overline{a_nb_n}=+\infty\) can never hold, so that \(P\) is bounded, which, incidentally, we already know. In particular, in this case there is a minimum and a maximum of the distances
\[\min\overline{ab}=\delta(A,B),\quad\max\overline{ab}=d(A,B);\]
the bounds on the distances are actually attained.

The assumption of compactness is just as essential as that of closedness. A branch of a hyperbola and one of its asymptotes are closed, but the lower distance zero is not attained. Nor is it enough for both sets to be \NFolio{293}\emph{bounded} and closed (cf. \Go{en-K8-8}{§ 8}). In Hilbert space (\Go{en-f-287}{p. 287}) let \(A\) be the set of points
\[\begin{aligned}a_1&=(1,0,0,0,\ldots)\\a_2&=(0,1,0,0,\ldots)\\a_3&=(0,0,1,0,\ldots)\quad\text{and so on};\end{aligned}\]
if \(b=(\beta_1,\penalty300 \beta_2,\penalty300 \beta_3,\penalty300 \ldots)\) is another point with all its coordinates positive and \(\beta^2=\beta_1^2+\beta_2^2+\beta_3^2+\ldots\), then
\[\overline{a_nb}^2=1-2\beta_n+\beta^2\]
and these numbers have least upper bound \(1+\beta^2\) but do not attain it. If the \(\beta_n\) are all negative, the numbers in question do not attain their greatest lower bound \(1+\beta^2\). The set \(A\) is bounded and closed, but not compact (it is divergent).

This raises the question whether we cannot assign to the (nonvanishing) subsets of the metric space \(E\) \emph{distances} \(\overline{AB}\) that themselves satisfy the distance axioms. Neither the lower distances, which violate the triangle axiom, nor the upper ones, for which \(d(A,A)\) is in general not zero, will do. But we arrive at such distances as follows.

We consider the lower distance \(\delta(A,b)\) and let \(b\) run through the set \(B\). If these distances have a least upper bound\Fn{For this it is not necessary that \(A\) and \(B\) be bounded, as the case of two parallel straight lines shows.}, we denote it by \(\overrightarrow{AB}\); the order matters here, however, and the numbers \(\overrightarrow{AB}\) and \(\overrightarrow{BA}\), if both exist, may be different. To ensure the symmetry axiom, we define the distance \(\overline{AB}\) as the \emph{greater}\Fn{Their arithmetic mean would serve essentially the same purpose.} of the two numbers
\[\overline{AB}=\max\overrightarrow{AB},\overrightarrow{BA},\]
provided both exist.

The distance obviously lies between the lower and upper distances; that is, if \(\overline{AB}\) exists, then \(\overline{AB}\geqq\delta(A,B)\), and if \(d(A,B)\) exists, then the distance exists too, with \(\overline{AB}\leqq d(A,B)\). Two bounded sets always have a distance, two unbounded sets may have one, a bounded and an unbounded set never do.

If \(B=\{b\}\) consists of a single point, then \(\overrightarrow{Ab}=\delta(A,b)\), \(\overrightarrow{bA}=d(A,b)\), so \(\overline{Ab}=d(A,b)\); in this case the distance is the upper distance.

\NFolio{294}\emph{If \(\overrightarrow{AB}<\varrho\), then for every point \(b\) there is a point \(a\) with \(\overline{ab}<\varrho\); if, conversely, for every point \(b\) there is a point \(a\) with \(\overline{ab}<\varrho\), then \(\overrightarrow{AB}\leqq\varrho\).} This easily proved remark, which could also serve to define \(\overrightarrow{AB}\), is particularly convenient in applications.

If \(\overrightarrow{AB}\) and \(\overrightarrow{BC}\) exist, then \(\overrightarrow{AC}\) exists too, and
\[\overrightarrow{AB}+\overrightarrow{BC}\geqq\overrightarrow{AC}.\tag{6}\]

For if we put \(\overrightarrow{AB}=\varrho\), \(\overrightarrow{BC}=\sigma\), then for an arbitrary positive \(\varepsilon\) and for each point \(c\) there is a point \(b\) with \(\overline{bc}<\sigma+\varepsilon\), and for this point a point \(a\) with \(\overline{ab}<\varrho+\varepsilon\), so \(\overline{ac}<\varrho+\sigma+2\varepsilon\), and consequently
\[\overrightarrow{AC}\leqq\varrho+\sigma+2\varepsilon\text{ and }\overrightarrow{AC}\leqq\varrho+\sigma.\]

From this it follows at once that if \(\overline{AB}\) and \(\overline{BC}\) exist, then \(\overline{AC}\) exists too and
\[\overline{AB}+\overline{BC}\geqq\overline{AC}.\tag{7}\]
For the left-hand side is
\[\geqq\overrightarrow{AB}+\overrightarrow{BC}\geqq\overrightarrow{AC}\text{ and }\geqq\overrightarrow{CB}+\overrightarrow{BA}\geqq\overrightarrow{CA}.\]

Thus the distances satisfy the triangle axiom for a \emph{partially metric space} (\Go{en-f-285}{p. 285}).

The coincidence axiom is not yet satisfied; it is true that \(\overline{AA}=0\), but \(\overline{AB}\) can vanish in other cases too. The equation \(\overrightarrow{AB}=0\) says that for every point \(b\), \(\delta(A,b)=0\) (or that for every \(b\), given any positive \(\varrho\), there is an \(a\) with \(\overline{ab}<\varrho\)); that is, \(b\) is always an \(\alpha\)-point of \(A\), and \(A\) is \emph{dense with respect to} \(B\), the converse of which is obviously true as well. Thus \(\overline{AB}\) vanishes if and only if \(A\) and \(B\) are \emph{dense with respect to one another (congruent)}, from which it follows (by the triangle axiom) that any set can be replaced by a congruent one without changing the distance. So to retain the coincidence axiom we must either regard congruent sets as not distinct (giving the concept of equality a broader meaning) or admit only one set from each class of congruent sets, most simply the closed (largest) set in the class. We can therefore say:

II. \emph{The nonvanishing closed subsets of a metric space \(E\) themselves form a partially metric space \(\mathfrak{E}\).}

The system of \emph{bounded} closed sets is one of the metric subspaces into which the space of sets \(\mathfrak{E}\) splits. Of these, the \emph{compact} closed sets in turn form a metric subspace \(\mathfrak{C}\). If a countable set \(R\) is \NFolio{295}dense in \(E\), then a countable set is dense in \(\mathfrak{C}\) too, namely the system of \emph{finite} subsets of \(R\). Indeed, let \(A\) be closed and compact and \(\varrho\) a positive number, and enclose each point \(a\) of \(A\) in its neighborhood \(U_a\) of radius \(\varrho\). By Borel's theorem, \(A\) is already contained in finitely many of these neighborhoods, whose centers may be \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_n\). For each of these points \(a_i\) (\(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 n\)) there is a point \(r_i\) of \(R\) with \(\overline{a_ir_i}<\varrho\); the points \(r_i\) form a finite subset \(R_0\) of \(R\). For each point \(r_i\) of \(R_0\) there is a point \(a_i\) of \(A\) with \(\overline{r_ia_i}<\varrho\), so \(\overrightarrow{AR_0}<\varrho\). For each point \(a\) of \(A\) there is a point \(a_i\) with \(\overline{aa_i}<\varrho\) and a point \(r_i\) with \(\overline{ar_i}<2\varrho\), so \(\overrightarrow{R_0A}\leqq 2\varrho\). Thus \(\overline{AR_0}\leqq 2\varrho\); there is an \(R_0\) arbitrarily close to any \(A\).

In the whole space of sets \(\mathfrak{E}\), no countable set is dense in general, even if \(E\) has this property. If, for example, \(E\) is the Euclidean plane, the distinct straight lines through one point already give a family with no distance between any two of them\Fn{With this definition of distance, then, the sequence of straight lines \(y=a_nx+b_n\) does not in general converge to the straight line \(y=ax+b\) when \(a_n\) converges to \(a\) and \(b_n\) to \(b\); only parallel straight lines have a distance.}, and \(\mathfrak{E}\) splits into at least \(\aleph\) different metric spaces (and, incidentally, no more, since there are only \(\aleph\) closed sets in all, \Go{en-K8-3}{§ 3}, IV). A set dense in \(\mathfrak{E}\) therefore has the cardinality of the continuum.

Let us consider a \emph{sequence of nonvanishing sets} \(A_1, A_2, \ldots\) and recall from \Go{en-K7-5}{Chap. VII, § 5} the two closed limits
\[L=\overline{\Lim}\inf A_n,\quad M=\overline{\Lim}\sup A_n\]
which, when they are equal, we called the \emph{closed limit} \(L=M=\overline{\Lim}A_n\).\Fn{We now omit the bars over \(L\), \(M\), since we are not concerned here with the other limits.} On the other hand, using the distances between sets, we can define accumulation elements \(X\) and any limit \(X\) the sequence of sets may have in the usual way: for an arbitrary \(\varrho>0\), the inequality \(\overline{XA_n}<\varrho\) holds for infinitely many or for almost all \(n\), respectively. Since any congruent set could take the place of \(X\), we shall make it definite by requiring it to be closed. The following theorem connects these notions of limit:

III. \emph{If \(\lim\overrightarrow{A_nX}=0\), then \(X\subseteqq L\); if \(\lim\overrightarrow{YA_n}=0\), then \(Y\supseteqq M\)} (\(X\), \(Y\) assumed closed).

\NFolio{296}For given any positive \(\varrho\), we have \(\overrightarrow{A_nX}<\varrho\) for almost all \(n\), so for each point \(x\) of \(X\) there is a point \(a_n\) of \(A_n\) with \(\overline{xa_n}<\varrho\); that is, every neighborhood of \(x\) has points in common with almost all the \(A_n\), so \(x\) is a point of \(L\), and \(X\subseteqq L\). On the other hand, let \(m\) be a point of \(M\); every neighborhood of \(m\) has points in common with infinitely many \(A_n\), or in other words, for infinitely many \(n\) there is a point \(a_n\) of \(A_n\) with \(\overline{ma_n}<\varrho\). If we choose among these an \(n\) large enough that \(\overrightarrow{YA_n}<\varrho\), then corresponding to \(a_n\) there is a point \(y\) with \(\overline{ya_n}<\varrho\), hence \(\overline{my}<2\varrho\). Thus \(m\) is an \(\alpha\)-point of \(Y\); \(M\subseteqq Y_\alpha=Y\).

If now \(X=\lim A_n\), then \(\lim\overline{XA_n}=0\), so by III
\[X\subseteqq L\subseteqq M\subseteqq X,\quad L=M=X:\]

IV. \emph{If the sequence of sets converges to \(X\), then \(X\) is also its closed limit.}

We cannot say as much in the other direction. If \(X\) is an accumulation element of the sequence of sets, then by the theorem on separating out accumulation points (\Go{en-K8-2}{§ 2}), which holds here, there is a subsequence \(A_p\) converging to \(X\), so its closed limits are identical with \(X\). Hence (\Go{en-f-237}{p. 237}) \(L\subseteqq X\subseteqq M\); all accumulation elements of the sequence lie between \(L\) and \(M\). \emph{In particular, if the sequence of sets has a closed limit \(L=M\), it cannot have an accumulation element different from it.} But of course we cannot in general infer from this that the sequence converges.

There is, however, a case in which we can say more, namely when the sets \(A_n\) are subsets of one and the same \emph{compact} set or, what comes to the same thing, when their sum \(S=\gS(A_1,A_2,\ldots)\) is compact. For we have the following counterpart to III:

V. \emph{If the sets \(A_n\) have a compact sum, then \(\lim\overrightarrow{MA_n}=0\) and, if \(L\) does not vanish, \(\lim\overrightarrow{A_nL}=0\).}

If \(S\) is compact, so are (\Go{en-f-234}{p. 234}) \(S_\alpha\) and its subsets \(L\), \(M\), \(A_n\). It is certain that \(M\) does not vanish, since any sequence of points \(a_n\) taken from \(A_n\) is sure to have an accumulation point that by definition belongs to \(M\) (after all, the \(A_n\) were assumed to be \(\supset 0\)). All the distances \(\overline{MA_n}\) and, if \(L\supset 0\), all the distances \(\overline{LA_n}\) exist.

Now if \(\lim\overrightarrow{MA_n}=0\) did not hold, then for some positive \(\varrho\) and for infinitely many \(n\) we would have \(\overrightarrow{MA_n}>\varrho\), and hence, for suitable points \(a_n\), \(\delta(M,a_n)>\varrho\). But these points \(a_n\) have an accumulation point \(m\) in \(M\), so for infinitely many of them \(\overline{ma_n}<\varrho\) and \(\delta(M,a_n)<\varrho\), a contradiction.

\NFolio{297}Second, if, with \(L\supset 0\), we did not have \(\lim\overrightarrow{A_nL}=0\), then for some \(\varrho\) and for infinitely many \(n\) we would have \(\overrightarrow{A_nL}>2\varrho\), and hence, for suitable points \(l_n\) of \(L\), \(\delta(A_n,l_n)>2\varrho\). But these points \(l_n\) have an accumulation point \(l\) in \(L\), and for infinitely many of them \(\overline{ll_n}<\varrho\), so \(\delta(A_n,l)\geqq\delta(A_n,l_n)-\overline{ll_n}>\varrho\). But then the neighborhood of \(l\) of radius \(\varrho\) would fail to meet infinitely many \(A_n\), contrary to the definition of \(L\).

From V it now follows:

VI. \emph{If the sequence of sets has a compact sum and a closed limit \(L=M\), it converges to that limit.}

\emph{Examples} (cf. \Go{en-K7-5}{Chap. VII, § 5}).

The sequence \(A,\penalty300  B,\penalty300  A,\penalty300  B,\penalty300  \ldots\), where we assume \(A\) and \(B\) are closed and \(\supset 0\), gives \(L=\gD(A,B)\), \(M=\gS(A,B)\). For convergence it is necessary, but also sufficient, that \(L=M\), \(A=B\).

In example (\(\eta\)) in the passage cited, the sequence of sets is divergent; its only possible accumulation element would be the pair of half-lines, but that has no distance from any \(A_n\). We see from this that Theorem VI no longer holds if only the individual \(A_n\) are compact.

Let \(A_n\) be the axis of ordinates, crossed by the horizontal segment \(y=n\), \(-1\leqq x\leqq 1\). Here \(L=M\) is the axis of ordinates; it is at distance \(1\) from every \(A_n\); the sequence of sets is divergent.

\Figs{\HF{10}}
Parallel straight lines at distances \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots\) from a fixed straight line converge to that line; regular polygons inscribed in or circumscribed about a circle converge to the circle, and so on.

To draw one more consequence from V, we first note the inequality
\[d(B,B')-d(A,A')\leqq\overrightarrow{AB}+\overrightarrow{A'B'},\]
which we prove as follows. Given a positive \(\varepsilon\), choose two points \(b\), \(b'\) with \(\overline{bb'}>d(B,B')-\varepsilon\), then two points \(a\), \(a'\) with
\[\overline{ab}<\overrightarrow{AB}+\varepsilon,\quad\overline{a'b'}<\overrightarrow{A'B'}+\varepsilon;\]
then we have
\[\begin{gathered}\overrightarrow{AB}+\overrightarrow{A'B'}+d(A,A')+3\varepsilon\\>\overline{ab}+\overline{a'b'}+\overline{aa'}+\varepsilon\geqq\overline{bb'}+\varepsilon>d(B,B').\end{gathered}\]
In exactly the same way we get
\[\delta(A,A')-\delta(B,B')\leqq\overrightarrow{AB}+\overrightarrow{A'B'}\]
if we first choose \(\overline{bb'}<\delta(B,B')+\varepsilon\) and proceed as before.

\NFolio{298}From this we get:

VII. \emph{If the sets \(A_n\) and \(A_n'\) have compact sums, then}
\[d(M,M')\geqq\limsup d(A_n,A_n'),\quad\delta(M,M')\leqq\liminf\delta(A_n,A_n')\]
\emph{and, if \(L\), \(L'\) do not vanish,}
\[d(L,L')\leqq\liminf d(A_n,A_n'),\quad\delta(L,L')\geqq\limsup\delta(A_n,A_n').\]
For we have
\[d(A_n,A_n')-d(M,M')\leqq\overrightarrow{MA_n}+\overrightarrow{M'A_n'}\]
and from this (by passing from \(x_n\leqq y_n\) to \(\limsup x_n\leqq\limsup y_n\)), since by V the right-hand side has \(\lim=\limsup\) equal to zero, we get the first of the stated formulas; the others follow in exactly the same way.

If the closed limits \(L=M=X\), \(L'=M'=X'\) exist, then it follows that
\[d(X,X')=\lim d(A_n,A_n'),\quad\delta(X,X')=\lim\delta(A_n,A_n'),\]
for example, for constant, closed \(A_n'=X'\),
\[d(X,X')=\lim d(A_n,X'),\quad\delta(X,X')=\lim\delta(A_n,X'),\]
or, if we take the two sequences of sets to be the same (\(A_n'=A_n\)),
\[d(X)=\lim d(A_n);\]
the width of \(A_n\) converges to the width of the closed limit.

The theory of \emph{connectedness} (\Go{en-K7-7}{Chap. VII, § 7}) can be developed a little further in a metric space, by introducing a kind of gradation, in which even a set that is not connected can still have a coarser connectedness, and falls into parts only when we look more sharply, as a nebula dissolves into stars. For a positive number \(\varrho\), let us call a nonvanishing set \(A\) \emph{\(\varrho\)-connected} if in every decomposition \(A=P+Q\) into two nonvanishing summands their lower distance satisfies \(\delta(P,Q)\leqq\varrho\), and similarly \emph{\(0\)-connected} if in every such decomposition \(\delta(P,Q)=0\) (so that \(A\) is \(\varrho\)-connected for every positive \(\varrho\)).\Fn{A set consisting of a single point is to be considered \(\varrho\)-connected and \(0\)-connected.} A set that is connected in the ordinary sense is \(0\)-connected, since in every decomposition \(A=P+Q\) at least one of the sets contains an accumulation point of the other; we shall see from examples that the converse does not hold in general.

VIII. \emph{A sum of arbitrarily many \(\varrho\)-connected sets with pairwise lower distances \(\leqq\varrho\) is again \(\varrho\)-connected. A sum of} \NFolio{299}\emph{arbitrarily many \(0\)-connected sets with pairwise lower distance \(0\) is \(0\)-connected.}

For if \(A=\gS A_i\) is decomposed into two nonvanishing subsets as \(A=P+Q\), then either at least one summand \(A_i=\gD(A_i,P)+\gD(A_i,Q)=P_i+Q_i\) is likewise decomposed into two nonvanishing subsets, and then \(\delta(P,Q)\leqq\delta(P_i,Q_i)\leqq\varrho\); or every summand lies wholly in one of the sets \(P\), \(Q\), and if then \(A_i\subseteqq P\), \(A_k\subseteqq Q\), we have \(\delta(P,Q)\leqq\delta(A_i,A_k)\leqq\varrho\). The second theorem follows at once from the first (or is proved in exactly the same way with \(\varrho=0\)).

By a \emph{\(\varrho\)-component} or \emph{\(0\)-component} of \(A\) we mean a largest (contained in no other) \(\varrho\)-connected or \(0\)-connected subset of \(A\), respectively. Their existence follows from VIII: the sum of all \(\varrho\)-connected subsets of \(A\) that contain the fixed point \(p\) is a \(\varrho\)-component. Two distinct \(\varrho\)-components \(P\neq Q\) are not merely disjoint but even have a lower distance \(\delta(P,Q)>\varrho\), since otherwise \(\gS(P,Q)\supset P\) or \(\supset Q\) and the sum would still be \(\varrho\)-connected; a \(\varrho\)-component \(P\) (not identical with \(A\) itself) has a lower distance \(\geqq\varrho\) from its complement \(A-P\), and both are closed in \(A\). Two distinct \(0\)-components have positive lower distance; a \(0\)-component (but not, in general, its complement) is closed in \(A\). We denote the \(\varrho\)-component and the \(0\)-component containing the point \(p\) by \(P_\varrho\) and \(P_0\), the ordinary component by \(P\), and the quasi-component (\Go{en-f-248}{p. 248}) by \(P_q\); in addition, let
\[P_{\varrho+0}=\gD_\sigma P_\sigma\quad(\sigma>\varrho),\quad P_{0+0}=\gD_\sigma P_\sigma\quad(\sigma>0)\]
be the set of points that belong with \(p\) to the same \(\sigma\)-component for every \(\sigma>\varrho\) or for every \(\sigma>0\), respectively. Since, of the properties of being connected, \(0\)-, \(\varrho\)-, \(\sigma\)-connected, for \(0<\varrho<\sigma\) each implies the next, we have
\[P\subseteqq P_0\subseteqq P_{0+0}\subseteqq P_\varrho\subseteqq P_{\varrho+0}\subseteqq P_\sigma;\]
for the above intersections we can obviously substitute intersections of sequences of sets, for example \(P_{0+0}=\gD(P_1,\penalty300 P_{\frac{1}{2}},\penalty300 P_{\frac{1}{3}},\penalty300 \ldots)\).

The quasi-component \(P_q\) was the intersection of all sets containing the point \(p\) that, together with their complements, are closed in \(A\); since the \(\varrho\)-components are among them, \(P\subseteqq P_q\subseteqq P_{0+0}\), while the relation of \(P_q\) to \(P_0\) remains undetermined in general.

As a (not strictly necessary) supplement to these considerations \NFolio{300}we add one more definition: let \(A\) be called \emph{\((\varrho-0)\)-connected}\Fn{If we call a finite complex of points \((a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) a \emph{\(\varrho\)-chain} when the distances between consecutive points \(\overline{a_0a_1},\penalty300  \overline{a_1a_2},\penalty300  \ldots,\penalty300  \overline{a_{n-1}a_n}\) are all \(\leqq\varrho\), and a \emph{\((\varrho-0)\)-chain} when they are all \(<\varrho\), the reader will readily see that the following theorems are true: a set \(A\) in which any two points \(a\), \(b\) can be joined by a \(\varrho\)-chain \((a,\ldots,b)\) of points in \(A\) is \(\varrho\)-connected (but in general not conversely); a set in which any two points can be joined by a \((\varrho-0)\)-chain is \((\varrho-0)\)-connected, and conversely. G. Cantor has on occasion called a set connected if any two of its points can be joined by a \(\varrho\)-chain for every \(\varrho>0\); in our terminology it is then only \(0\)-connected.} if in every decomposition \(A=P+Q\) the lower distance satisfies \(\delta(P,Q)<\varrho\) (rather than \(\leqq\varrho\) as in \(\varrho\)-connectedness). As above it follows that the sum of arbitrarily many such sets with pairwise lower distances \(<\varrho\) is again \((\varrho-0)\)-connected, and from this follows the existence of \((\varrho-0)\)-components of a set \(A\). For the \((\varrho-0)\)-component containing the point \(p\) we have
\[P_{\varrho-0}\subseteqq P_\varrho,\quad P_{\varrho-0}=\gS_\pi P_\pi\quad(0<\pi<\varrho),\]
of which only the second formula needs proof. Call the right-hand side \(S\); then in any case \(P_{\varrho-0}\supseteqq S\). But suppose \(P_{\varrho-0}\supset S\), so that \(P_{\varrho-0}=S+T\), \(\delta(S,T)<\varrho\), and thus for suitable points \(\overline{st}<\varrho\). Then \(s\) belongs to a certain set \(P_\pi\) and to all those that follow it; we may therefore assume that \(\overline{st}\leqq\pi<\varrho\). But then \(P_\pi+\{t\}\) would still be \(\pi\)-connected, so \(P_\pi\) would not be the largest \(\pi\)-connected subset of \(A\) containing the point \(p\).

\KlA
\emph{Examples.} A branch of a hyperbola and an asymptote are connected and have lower distance \(0\); their sum is \(0\)-connected but not connected.

A pair of points at distance \(1\) is \(1\)-connected but not \((1-0)\)-connected. The linear set of points with abscissas
\[0,\frac{1}{2},\frac{1}{2}+\frac{2}{3},\frac{1}{2}+\frac{2}{3}+\frac{3}{4},\ldots\]
is \((1-0)\)-connected. The set of points \(0,\penalty300  \frac{1}{2},\penalty300  \frac{2}{3},\penalty300  \frac{3}{4},\penalty300  \ldots,\penalty300  2\) is \(1\)-connected, though the point \(2\) cannot be joined to any other by a \(1\)-chain; that becomes possible only when we also add its accumulation point \(1\) to the set.

The set of rational numbers is \(0\)-connected but not connected; its components and quasi-components each consist of a single element, so \(P_0\supset P_q\).

If \(A\) is the sum of the rectangles and the two straight lines on \Go{en-f-249}{p. 249}, and \(p\) is a \NFolio{301}point on one of the lines, then \(P_{0+0}=P_q\) is the pair of lines, and \(P_0=P\) is the straight line through \(p\). Here \(P_0\subset P_q\); in addition, \(P_0\subset P_{0+0}\), that is, two points that belong to the same \(\varrho\)-component for every \(\varrho\) need not belong to the same \(0\)-component.

\KlE
Matters become simpler for a \emph{compact closed} set \(A\). Such a set, if \(0\)-connected, is also connected; for if it is not connected and can be decomposed into two closed summands \(\supset 0\), their lower distance (which is actually attained in this case) is positive, and for any smaller \(\varrho\) the set is no longer \(\varrho\)-connected. The number of \(\varrho\)-components is finite for every \(\varrho\) (if \(\varrho\) exceeds the width of \(A\), then \(A\) is \(\varrho\)-connected); for if we choose an arbitrary point from each, these points have pairwise distances \(>\varrho\), hence no accumulation point, and so there can be only finitely many of them. There are only finitely many decompositions \(A=P+Q\) with \(\delta(P,Q)>\varrho\), for in each of them the \(\varrho\)-components are left intact, and the decomposition is merely a division of the \(\varrho\)-components into two classes. Thus among all decompositions of a set that is not connected, the numbers \(\delta(P,Q)\) have a maximum \(\varrho>0\), and at that value the set is still \(\varrho\)-connected but no longer \((\varrho-0)\)-connected; it is \(\sigma\)-connected for \(\sigma\geqq\varrho\) and not \(\pi\)-connected for \(\pi<\varrho\). A \((\varrho-0)\)-connected set is also \(\pi\)-connected for certain numbers \(\pi<\varrho\), so that for the components we have \(P_\pi=P_{\varrho-0}\).

Above all, however, under certain conditions we can now infer from the connectedness of the sets in a sequence that its upper closed limit is connected. The following theorem holds:

IX. \emph{If the \(\varrho\)-connected sets \(A_n\) have a compact sum and a nonvanishing lower closed limit \(L\), their upper closed limit \(M\) is likewise \(\varrho\)-connected.}

Suppose \(M\) is not \(\varrho\)-connected, so that \(M=P+Q\) with \(\delta(P,Q)=\sigma>\varrho\); we put \(\sigma-\varrho=3\varepsilon\). Let \(p\) be a point of \(L\), say one that belongs to \(P\), and \(q\) an arbitrary point of \(Q\). The neighborhood \(U_p\) of radius \(\varepsilon\) has points in common with almost all of the \(A_n\), and the neighborhood \(U_q\) of radius \(\varepsilon\) with infinitely many; moreover, by V, \(\overrightarrow{MA_n}<\varepsilon\) for almost all \(n\). Thus all three assertions hold for infinitely many \(A_n\), one of which we call \(A\). So \(A\) has two points \(a\), \(b\) with \(\overline{ap}<\varepsilon\), \(\overline{bq}<\varepsilon\), and \(\overrightarrow{MA}<\varepsilon\).

\NFolio{302}We must now take account of the \(\varrho\)-connectedness of \(A\). We divide the points of \(A\) into three classes:

(\(\alpha\)) the set \(X\) of points \(x\) for which \(\delta(P,x)<\varepsilon\), so that by (2)
\[\delta(Q,x)\geqq\delta(P,Q)-\delta(P,x)>\sigma-\varepsilon=\varrho+2\varepsilon;\]
the point \(a\) belongs here.

(\(\beta\)) the set \(Y\) of points \(y\) for which \(\delta(Q,y)<\varepsilon\), so likewise \(\delta(P,y)>\varrho+2\varepsilon\); \(b\) belongs here.

(\(\gamma\)) the set \(Z\) of the remaining points \(z\), for which we have both \(\delta(P,z)\geqq\varepsilon\) and \(\delta(Q,z)\geqq\varepsilon\), hence \(\delta(M,z)\geqq\varepsilon\).

There must be points \(z\) of this last kind as well. For any two points \(x\), \(y\) have a distance \(\overline{xy}\geqq\delta(P,y)-\delta(P,x)>\varrho+\varepsilon\), so \(\delta(X,Y)\geqq\varrho+\varepsilon>\varrho\), and if \(Z=0\), then \(A=X+Y\) would not be \(\varrho\)-connected. But if there are such points, then \(\overrightarrow{MA}\geqq\delta(M,z)\geqq\varepsilon\), contrary to our finding above that \(\overrightarrow{MA}<\varepsilon\). This proves the theorem.

X. \emph{If the connected sets \(A_n\) have a compact sum and a nonvanishing lower closed limit \(L\), their upper closed limit \(M\) is likewise connected.}

For by IX, \(M\) is \(\varrho\)-connected for every \(\varrho\), hence \(0\)-connected and, as a closed compact set, connected. (We can also take \(\varrho=0\) directly in the proof above.)

Without compactness of the \emph{sum} of the sets, this theorem need not hold even if the individual \(A_n\) are compact, as the broken lines on \Go{en-f-239}{p. 239} or the rectangles on \Go{en-f-249}{p. 249} show. That it need not hold for \(L=0\) is shown already by the sequence \(A,\penalty300 B,\penalty300 A,\penalty300 B,\penalty300 \ldots\), where (for closed \(A,B\)) \(L=\gD(A,B)\) and \(M=\gS(A,B)\); this example also shows that we cannot assert the connectedness of \(L\).

If a sequence of connected sets with a compact sum has a closed limit, or if the limit \(X=\lim A_n\) exists (where, as we recall, \(X\) was assumed closed), then this limit is connected. Every accumulation element of a sequence of connected sets with a compact sum is connected.

These theorems enlarge the class of connected sets by the formation of limits; they also underlie the way of treating Euclidean point sets that relies on approximating broken lines and the like.

For a descending sequence \(A_1\supseteqq A_2\supseteqq\ldots\) of closed, compact, nonvanishing sets, \(L=M=A=\gD(A_1,A_2,\ldots)\); if the \(A_n\) are \(\varrho\)-connected, their intersection is \(\varrho\)-connected. \NFolio{303}If the \(A_n\) are \(\varrho_n\)-connected and \(\lim\varrho_n=\varrho\), the intersection is \(\varrho\)-connected; indeed, for every \(\sigma>\varrho\), \emph{eventually} (for almost all \(n\)) \(\varrho_n<\sigma\), and \(A=\gD(A_n,A_{n+1},\ldots)\) is \(\sigma\)-connected. Likewise, if \(\lim\varrho_n=0\), it follows that \(A\) is connected. For the components of a closed compact set it follows that the intersection \(P_{\varrho+0}\) considered earlier (\Go{en-f-299}{p. 299}) is \(\varrho\)-connected, so \(P_{\varrho+0}=P_\varrho\), and likewise that \(P_{0+0}=P_0=P\), that is,
\[P=P_q=P_0=P_{0+0}.\]

\emph{For a compact closed set, then, components, quasi-components, and \(0\)-components are identical}, and the points that belong to the same \(\varrho\)-component for every \(\varrho\) belong to the same component.

We can now define a distance between the components of a closed compact set \(A\) in a way different from the general one given above (\Go{en-f-293}{p. 293}). Two distinct components \(P\), \(Q\) do not belong to the same \(\varrho\)-component for every \(\varrho\), but they do for sufficiently large \(\varrho\); thus there is a number \(\varrho\) that separates the two cases, so that
\[P_\sigma=Q_\sigma\text{ for }\sigma>\varrho,\quad P_\pi\neq Q_\pi\text{ for }\pi<\varrho.\]
Then we also have \(P_{\varrho+0}=Q_{\varrho+0}\) or \(P_\varrho=Q_\varrho\), and \(\varrho\) is the least number for which \(P\), \(Q\) still belong to the same \(\varrho\)-component. We denote this number by
\[\varrho=\underline{PQ}>0,\]
while setting \(\underline{PP}=0\), and call it, say, the \emph{separation}\Fn{The separation also depends on the set \(A\); if \(P\), \(Q\) are at the same time components of another closed compact set \(A'\), they may have a different separation in that set. In \(P+Q\) they have the separation \(\delta(P,Q)\).} between \(P\) and \(Q\). It is easy to see that these separations satisfy the distance axioms; this is clear at once for the coincidence and symmetry axioms, and if \(P\), \(Q\), \(R\) are three components of \(A\), which we may take to be all distinct, and if \(\varrho\) is the maximum of the two separations \(\underline{PQ}\), \(\underline{QR}\), then \(P_\varrho=Q_\varrho=R_\varrho\), hence \(\underline{PR}\leqq\varrho\), and all the more
\[\underline{PQ}+\underline{QR}\geqq\underline{PR},\]
so the triangle axiom is satisfied.

The separation is at most the lower distance; for if \(\delta(P,Q)=\varrho\), then \(P+Q\) is \(\varrho\)-connected, \(P\) and \(Q\) belong to the same \(\varrho\)-component, so \(\underline{PQ}\leqq\varrho\), or \(\underline{PQ}\leqq\delta(P,Q)\).

\NFolio{304}Now, given a sequence of components \(P_n\), choose a point \(p_n\) from each; in the compact closed set \(A\) the sequence of these points is sure to have an accumulation point \(p\), say in the component \(P\). Then for a suitable subsequence of natural numbers \(m\), \(\lim\overline{pp_m}=0\), \(\lim\delta(P,P_m)=0\), \(\lim\underline{PP_m}=0\). But this means that for every sequence of components there is a component that is (in the sense of the separations) an accumulation element of the sequence, so:

XI. \emph{The set of components of a closed compact set is itself, in the sense of the separations, a closed compact set.}\Fn{In the sense of the distances \(\overline{PQ}\) this is not true; the accumulation elements of sequences of components may be connected \emph{subsets} of components, as the simplest examples show.}

Incidentally, an accumulation element in the sense of the separations is also one in the sense of the \emph{lower} distances; that is, as \(\underline{PP_n}\) converges to zero, so does \(\delta(P,P_n)\), the converse being trivial because \(\underline{PQ}\leqq\delta(P,Q)\). For given the sequence of components \(P_n\), there is, as we have just seen, a component \(Q\) with \(\lim\delta(Q,P_m)=\lim\underline{QP_m}=0\), from which, since \(\lim\underline{PP_m}=0\), we get first \(\underline{PQ}=0\), \(Q=P\). Thus \(\lim\delta(P,P_m)=0\), so \(P\) is an accumulation element of the sequence in the sense of the lower distances; and since this holds for every subsequence as well, we must have \(\lim\delta(P,P_n)=0\). Now let \(\mathfrak{M}=\{P,Q,\ldots\}\) be any set of components of \(A\) (not necessarily all of them) with sum \(M=P+Q+\ldots\). Then \(P\) is an \emph{isolated} element or an \emph{accumulation element} of \(\mathfrak{M}\) according as the separations \(\underline{PQ}\) or the lower distances \(\delta(P,Q)\) from the other components have a \emph{positive} or \emph{vanishing} greatest lower bound, that is, according as the complement \(M-P\) is closed in \(M\) or not. This distinction, then, if \(P,Q,\ldots\) are at the same time the components of another closed compact set \(A'\), does not depend on whether the separations are taken with respect to \(A\) or \(A'\).

\UnitStart{K8-7}{2}{§ 7. Metric Spaces: Borel Sets}{0}
\SecTitle{§ 7. Metric Spaces: Borel Sets.}
An important special feature of a metric space is that closed sets can be represented by \emph{sequences} of regions, and conversely. First let us recall the formal considerations of \Go{en-K1-10}{Chap. I, § 10}; as before, we denote by
\[A_\sigma=\gS(A_1,A_2,\ldots),\quad A_\delta=\gD(A_1,A_2,\ldots)\]
the sum and the intersection of a sequence of sets \(A\) that \NFolio{305}belong to a certain system of sets \(\mathfrak{A}\); the \(A_\sigma\) form the smallest \(\sigma\)-system \(\mathfrak{A}_\sigma\), and the \(A_\delta\) the smallest \(\delta\)-system \(\mathfrak{A}_\delta\), over \(\mathfrak{A}\). We also discussed how to continue these processes; for example, the intersections \(A_{\sigma\delta}\) of sequences of sets \(A_\sigma\) form the smallest \(\delta\)-system over \(\mathfrak{A}_\sigma\). What we have since learned about ordinal numbers also allows us to form the smallest system \(\mathfrak{A}_{(\sigma\delta)}\) over \(\mathfrak{A}\) that contains both the sum and the intersection of every sequence of its sets: if, for example, we put \(\varphi(\mathfrak{A})=\mathfrak{A}_{\sigma\delta}\) and define for each ordinal number \(\eta<\omega_1\), by induction,
\[\mathfrak{A}_0=\mathfrak{A},\quad \mathfrak{A}_\eta=\gS_\xi\varphi(\mathfrak{A}_\xi)\quad(\xi<\eta),\]
then \(\mathfrak{A}_{(\sigma\delta)}=\gS_\eta\mathfrak{A}_\eta\) \((\eta<\omega_1)\), though this does not rule out the possibility that the process comes to an end earlier. If the system \(\mathfrak{A}\) has the cardinality \(\aleph\) of the continuum, as happens, for example, with the closed sets or regions of a space with the second axiom of countability (\Go{en-K8-3}{§ 3}, IV), then \(\mathfrak{A}_\sigma\) has the same cardinality \(\aleph^{\aleph_0}=\aleph\), as does \(\mathfrak{A}_{\sigma\delta}\) and, finally, the whole system \(\mathfrak{A}_{(\sigma\delta)}\). Thus in Euclidean space the sets that arise from closed sets or regions by forming sums or intersections of sequences still form a vanishingly small part of the system of all point sets.

As we have often done, we denote closed sets by \(F\) (ensemble fermé) and regions by \(G\). The \(F_\delta\) are again closed, since even the intersection of arbitrarily many closed sets is closed; the \(F_\sigma\), which include among others the countable sets, are not in general closed. Likewise the \(G_\sigma\) are again regions, the \(G_\delta\) are not. Next to the \(F\) and \(G\) themselves, the \(F_\sigma\) and \(G_\delta\) are the most important and simplest point sets; after them come the \(F_{\sigma\delta}\) and \(G_{\delta\sigma}\), and so on. We shall call all these sets \emph{Borel sets}. The \(F\) and \(G\), the \(F_\sigma\) and \(G_\delta\), the \(F_{\sigma\delta}\) and \(G_{\delta\sigma}\) are complements of one another; moreover, all these sets form \emph{rings} \(\mathfrak{F},\penalty300 \mathfrak{G},\penalty300 \mathfrak{F}_\sigma,\penalty300 \mathfrak{G}_\delta,\penalty300 \ldots\).

We now want to enclose an arbitrary set \(A\) in a \(G_\delta\), first in the following special way: we choose a decreasing sequence of positive numbers converging to zero, \(\varrho_1>\varrho_2>\varrho_3>\ldots\), for example \(\varrho_n=\frac{1}{n}\), and assign to each point \(a\) of \(A\) the neighborhood with center \(a\) and radius \(\varrho_n\); the sum of these neighborhoods is a region \(G_n\supseteqq A\). We claim that the intersection of this sequence of regions is given by
\[A_\alpha=\gD(G_1,G_2,\ldots)=G_\delta.\tag{1}\]
Indeed, if \(x\) is an \NFolio{306}\(\alpha\)-point of \(A\), then for every \(n\) there is a point \(a_n\) of \(A\) with \(\overline{xa_n}<\varrho_n\); so \(x\) belongs to the neighborhood of \(a_n\) of radius \(\varrho_n\), hence to the region \(G_n\), and thus \(A_\alpha\subseteqq G_\delta\). Conversely, if \(y\) is not a point of \(A_\alpha\) and \(U_y\) is a neighborhood of radius \(\varrho\) containing no point of \(A\), then \(\overline{ya}\geqq\varrho\) for every \(a\), and for \(\varrho_n\leqq\varrho\) the point \(y\) no longer belongs to \(G_n\), hence not to \(G_\delta\), so \(G_\delta\subseteqq A_\alpha\).

If we denote the complements of \(A\), \(G_n\), \(G_\delta\) by \(B\), \(F_n\), \(F_\sigma\), then
\[B_i=\gS(F_1,F_2,\ldots)=F_\sigma.\tag{2}\]
Equations (1), (2), in which \(A_\alpha\) can be any closed set and \(B_i\) any region, say:

\emph{In a metric space every closed set can be represented as the intersection of a sequence of regions, and every region as the sum of a sequence of closed sets.}

Or: every \(F\) is a \(G_\delta\), every \(G\) an \(F_\sigma\).

\KlA
For example, the closed disk (interior with circumference) of radius \(\varrho\) is the intersection of the circular regions (interior without circumference) with radii \(\frac{2}{1}\varrho,\penalty300 \frac{3}{2}\varrho,\penalty300 \frac{4}{3}\varrho,\penalty300 \ldots\); the circular region of radius \(\varrho\) is the sum of the closed disks with radii \(\frac{1}{2}\varrho,\penalty300 \frac{2}{3}\varrho,\penalty300 \frac{3}{4}\varrho,\penalty300 \ldots\).

\KlE
A difference of two closed sets or of two regions, or an intersection \(\gD(F,G)\), is both an \(F_\sigma\) and a \(G_\delta\); for the \(F\) and \(G\) are both, and as we know the \(F_\sigma\) and \(G_\delta\) form rings. The sets of the smallest field \(\mathfrak{F}_\varkappa=\mathfrak{G}_\varkappa\) too, that is, the sets formed from closed sets or regions by taking differences finitely many times, are both \(F_\sigma\) and \(G_\delta\) sets. A sum of at most countably many differences of closed sets is an \(F_\sigma\). In a metric space with a countable dense subset, this applies (\Go{en-K8-4}{§ 4}) to the sets \(A-A_l\) that remain of an arbitrary set after its last residuum is removed, and in particular to the reducible sets; but since the complement of a reducible set is itself reducible, \emph{a reducible set is both an \(F_\sigma\) and a \(G_\delta\)}. In particular, a separated set is not only an \(F_\sigma\) (indeed, it is at most countable) but also a \(G_\delta\).

In formula (1) we took \(G_n\) to be the sum of all neighborhoods of points \(a\) with \emph{constant radius} \(\varrho_n\) (independent of \(a\)). If we drop this assumption, the intersection of regions \(G_\delta\supseteqq A\) need no longer agree with \(A_\alpha\). So if to each point \(a\) and each natural \NFolio{307}number \(n\) we assign a positive number \(\varrho_{an}\), take \(U_{an}\) to be the neighborhood of \(a\) with radius \(\varrho_{an}\), and put
\[G_n=\gS_a^A U_{an},\quad G_\delta=\gD(G_1,G_2,\ldots),\]
then in general we can say nothing beyond \(G_\delta\supseteqq A\). But:

If for fixed \(n\) the \(\varrho_{an}\) have a \emph{positive greatest lower bound}, so that \(\varrho_{an}\geqq\varrho_n>0\), then obviously the inequality
\[G_\delta\supseteqq A_\alpha,\quad F_\sigma\subseteqq B_i\tag{3}\]
still holds (as before let \(B\), \(F_n\), \(F_\sigma\) be the complements of \(A\), \(G_n\), \(G_\delta\)).

If, on the other hand, for fixed \(n\) the \(\varrho_{an}\) \emph{have a least upper bound that converges to zero as \(\frac{1}{n}\) tends to zero}, so that \(\varrho_{an}\leqq\varrho_n\) and \(\lim\varrho_n=0\), then in the other direction we still have
\[A\subseteqq G_\delta\subseteqq A_\alpha,\quad B\supseteqq F_\sigma\supseteqq B_i.\tag{4}\]
In fact, a slight modification shows that a point \(y\) of \(E-A_\alpha=B_i\) not only eventually belongs to \(E-G_n=F_n\) but becomes an interior point of this set (for example, for \(\varrho_n\leqq\frac{1}{2}\varrho\), if \(U_y\) of radius \(\varrho\) contains no point of \(A\)). So in this case we have in addition
\[B_i\subseteqq\gS(F_{1i},F_{2i},\ldots),\quad A_\alpha\supseteqq\gD(G_{1\alpha},G_{2\alpha},\ldots),\]
which together with (4) gives the equations
\[A_\alpha=G_{\delta\alpha}=\gD(G_{1\alpha},G_{2\alpha},\ldots),\quad B_i=F_{\sigma i}=\gS(F_{1i},F_{2i},\ldots).\tag{5}\]

We may ask how to choose the radii so as to make \(G_\delta\) as small as possible and \(F_\sigma\) as large as possible. There is, to be sure, in general no smallest set \(G_\delta\) above \(A\), since the intersection of \emph{arbitrarily} many \(G_\delta\) need not be a \(G_\delta\) again (it is easy to see that there is always a \(G\) or \(G_\delta\supseteqq A\) that does not contain a prescribed point of \(E-A\); thus the smallest \(G_\delta\) above \(A\) could only be \(A\) itself, and exists only if \(A\) is itself a \(G_\delta\)). The question thus has no precise meaning; still, we might, for example, set ourselves the task, if \(A\) and hence \(G_\delta\) are dense in the space, of making the complement \(F_\sigma\) dense as well.

For an application to function theory, which we take from E. Borel, we assume that \(A=\{a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_p,\penalty300 \ldots\}\) is countable, assign to the point \(a_p\) a neighborhood of radius \(\varrho_p\), and define their sum as \(G_1\), while \(G_n\) is to be the sum of the neighborhoods with radii \(\frac{1}{n}\varrho_p\). If the radii \(\varrho_1,\varrho_2,\ldots\) have a positive greatest lower bound, (3) holds; if they have a least upper bound, (4) and (5) hold.

\NFolio{308}In the complex plane (without the point at infinity) let \(A=\{a_1,a_2,\ldots\}\) be a countable set; we consider the series
\[\frac{c_1}{x-a_1}+\frac{c_2}{x-a_2}+\ldots=\sum\frac{c_p}{x-a_p}\tag{\(\alpha\)}\]
with a sequence of \emph{nonvanishing} complex coefficients \(c_p\), arbitrary for now, with \(\gamma_p=|c_p|\) for their absolute values. The set \(B=E-A\) splits into the set \(C\) of points \(x\) at which the series converges and so represents a function \(f(x)\), and the set \(D\) of those at which it does not converge (in \(A\) the series loses all meaning). Leaving a more precise determination of such a convergence set \(C\) for a later investigation, we can at any rate establish that \(C\) contains a certain \(F_\sigma\) as a subset. We choose a sequence of positive numbers \(\varrho_p\) so that the series
\[\sum\frac{\gamma_p}{\varrho_p}\tag{\(\beta\)}\]
converges (for example \(\varrho_p=2^p\gamma_p\)), and with these as radii form the region \(G_1\) and the other sets defined above. For a point \(x\) of \(F_n\) and every \(p\) we then have
\[|x-a_p|\geqq\frac{1}{n}\varrho_p,\quad\left|\frac{c_p}{x-a_p}\right|\leqq n\frac{\gamma_p}{\varrho_p};\]
by familiar theorems it follows that the series (\(\alpha\)) converges absolutely and uniformly in \(F_n\), and so represents a function \(f(x)\) that is continuous in \(F_n\) and regular in its interior \(F_{ni}\). The convergence set \(C\) therefore contains at least \(F_\sigma\), and \(f(x)\) is regular in \(\gS(F_{1i},F_{2i},\ldots)\).

Admittedly, we could have \(F_\sigma=0\), in which case this argument would have achieved nothing. But if the \(\varrho_p\) can be taken to be \emph{bounded}, for which it is necessary and sufficient that the series
\[\sum\gamma_p\tag{\(\gamma\)}\]
converge, then equations (4) and (5) hold and \(f(x)\) is regular in \(B_i\), that is, in the largest region in which it is defined at all. This region is nonvanishing if \(A_\alpha\) differs from \(E\), that is, if \(A\) is not dense in \(E\). We can make \(B_i\) a prescribed region \(G\) by taking for \(A\) a countable set dense in \(F=E-G\) (if \(F\) happens to be finite, the whole argument reduces to a triviality). It is true that in general we cannot infer, from the fact that the poles \(a_p\) of the individual terms of the series (\(\alpha\)) are dense in \(F\), that \(f(x)\) cannot be continued beyond \(G\); but if this is so, as it is, admittedly, only under certain conditions that we shall not discuss here, we have a second proof of Weierstrass's existence theorem for single-valued functions with a prescribed region of regularity \(G\) (cf. \Go{en-f-274}{p. 274}).

\NFolio{309}If the set \(A\) is dense in \(E\), say the set of rational points, then \(B_i=0\) and no regular function comes of it. Even so, \(F_\sigma\) may still be nonvanishing, indeed may itself be dense in \(E\), and the series (\(\alpha\)) then has the remarkable behavior that both the set \(C\) of points where it converges and the set \(A+D\) of points where it is meaningless or does not converge are dense throughout the plane. To keep \(F_\sigma\) from vanishing, we must in any case not choose the \(\varrho_p\) with a positive greatest lower bound, for otherwise (3) would hold. A sufficient condition, as we see from later considerations on the content of point sets (\Go{en-K10}{Chap. X}), is to arrange that the contents of the disks forming the region \(G_1\) have a convergent sum \(\tau=\pi\cdot\sum\varrho_p{}^2\); then the “plane measure” of \(G_1\) is at most \(\tau\), that of \(G_n\) is at most \(\frac{1}{n^2}\tau\), and that of \(G_\delta\) is zero, so \(G_\delta\) has no interior points and \(F_\sigma\) is dense (it even has the cardinality of the continuum). But for the \(\varrho_p\) to be chosen so that both (\(\beta\)) and \(\sum\varrho_p{}^2\) converge, it is necessary and sufficient that
\[\sum\gamma_p{}^{\frac{2}{3}}\tag{\(\delta\)}\]
converge. For if \(\alpha,\beta\) are two positive numbers and \(\alpha+\beta=1\), it is elementary to see that \(\alpha u+\beta v\geqq u^\alpha v^\beta\) for positive \(u,v\); so from the convergence of the series \(\sum u_p\), \(\sum v_p\) with positive terms we get that of the series \(\sum u_p^\alpha v_p^\beta\). Thus from the convergence of \(\sum\frac{\gamma_p}{\varrho_p}\) and \(\sum\varrho_p{}^2\) we get that of \(\sum\left(\frac{\gamma_p}{\varrho_p}\right)^{\frac{2}{3}}(\varrho_p{}^2)^{\frac{1}{3}}=\sum\gamma_p{}^{\frac{2}{3}}\). Conversely, if (\(\delta\)) converges, the \(\varrho_p\) can be chosen as required, for example \(\varrho_p=\gamma_p{}^{\frac{1}{3}}\).

The whole argument can be made in exactly the same way in the real case; the only change is that we shall choose \(\sum\varrho_p\) rather than the sum of squares to be convergent, for which it is necessary and sufficient that
\[\sum\gamma_p{}^{\frac{1}{2}}\tag{\(\varepsilon\)}\]
converge. If here \(A\) is the set of rational numbers, however, we can also make \(F_\sigma\) dense in a different way, by using a lower bound found by Liouville for the approximation of \emph{algebraic numbers} by rational ones; here, admittedly, there is no assurance that \(F_\sigma\) will attain as high a cardinality as before.

For if \(x\) is a (real) algebraic number of degree \(h>1\), that is, a root of an irreducible equation
\[\varphi(x)=g_0x^h+g_1x^{h-1}+\ldots+g_{h-1}x+g_h=0\]
with rational integer coefficients, then there is a positive number \(M_x\) \NFolio{310}depending only on \(x\) such that for \emph{every} rational number \(\frac{p}{q}\) (with positive denominator) we have
\[\left|x-\frac{p}{q}\right|\geqq 1:M_xq^h.\tag{\(\zeta\)}\]
Indeed, if we first take \(\frac{p}{q}\) in the interval \(J=(x-1,x+1)\), then
\[\varphi(x)-\varphi\left(\frac{p}{q}\right)=\left(x-\frac{p}{q}\right)\cdot\varphi'(\xi),\]
where \(\xi\) lies between \(x\) and \(\frac{p}{q}\), and hence in \(J\) as well, so since \(\varphi(x)=0\) we have
\[\left|\varphi\left(\frac{p}{q}\right)\right|=\left|x-\frac{p}{q}\right|\cdot|\varphi'(\xi)|\leqq\left|x-\frac{p}{q}\right|\cdot M_x\]
if \(M_x\) is chosen to be at least as large as the maximum of \(|\varphi'(\xi)|\) over the whole interval \(J\). Further, \(\varphi\left(\frac{p}{q}\right)=(g_0p^h+\ldots+g_hq^h):q^h\) is a nonvanishing rational number with denominator \(q^h\), so \(\left|\varphi\left(\frac{p}{q}\right)\right|\geqq 1:q^h\), which gives inequality (\(\zeta\)) for the interval \(J\); if we also take \(M_x\geqq 1\), it holds outside \(J\) too, where \(\left|x-\frac{p}{q}\right|>1\).

Now, for example, assign to each rational number, which we take to be written in reduced form \(\frac{p}{q}\) with positive denominator, a neighborhood of radius \(\frac{1}{q^k}\) (\(k\) a fixed natural number \(>1\)); let these neighborhoods make up the region \(G_1\), and those with radii \(\frac{1}{n}\frac{1}{q^k}\) the region \(G_n\). If \(x\) is an algebraic number of degree \(h\) \((1<h\leqq k)\), then for \(n\geqq M_x\) and every rational number \(\frac{p}{q}\) we have
\[\left|x-\frac{p}{q}\right|\geqq\frac{1}{M_xq^h}\geqq\frac{1}{nq^h}\geqq\frac{1}{nq^k};\]
so \(x\) belongs not to the region \(G_n\) but to the complement \(F_n\) and the sum \(F_\sigma\). With this choice of radii, then, \(F_\sigma\) contains at least all algebraic numbers of degrees \(2,\penalty300 3,\penalty300 \ldots,\penalty300 k\) and is a dense set.

With a still faster decrease of the radii, \(F_\sigma\) can contain all algebraic numbers (apart from the rational ones), so that \(G_\delta\) consists only of rational and transcendental numbers. For example, if for the first region \(G_1\) we choose the neighborhood of \(\frac{p}{q}\) with radius \(\vartheta^q\), where \(0<\vartheta<1\), then for an algebraic number \(x\) of degree \(h\) and every \(\frac{p}{q}\) we have
\[\left|x-\frac{p}{q}\right|\geqq\frac{1}{M_xq^h}\geqq\frac{1}{n}\vartheta^q\]
\NFolio{311}as soon as \(n\) is chosen large enough, namely \(n\geqq M_x\cdot q^h\vartheta^q\) for \(q=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\), and this can be done because \(q^h\vartheta^q\) converges to zero as \(\frac{1}{q}\) tends to zero. Thus \(x\) belongs not to \(G_n\) but to \(F_n\) and \(F_\sigma\).

\UnitStart{K8-8}{2}{§ 8. Metric Spaces: Conditions for Compact Sets}{0}
\SecTitle{§ 8. Metric Spaces: Conditions for Compact Sets.}
We must now turn to the question of the conditions under which a set is compact.

We called a set \emph{bounded} if the distances between pairs of its points have an upper bound, or, what amounts to the same thing, if the set lies in a ball (by which we mean the spherical neighborhood \(U_x\) of a point of \(E\) with some radius \(\varrho\)). In Euclidean space, compact sets and bounded sets will turn out to be the same. We see at once that in general boundedness is not a \emph{sufficient} condition for compactness if we take \(E\) to be the set of rational numbers; a set \(A\) of rational numbers that converges to an irrational number, for example the set of the numbers \(\left(1+\frac{1}{n}\right)^n\), has no accumulation point in \(E\), although it is bounded. The way we remedy this by introducing the irrational numbers will serve as our model later.

In any case, as we shall see in a moment, boundedness, and indeed a still stronger condition, is \emph{necessary} for a compact set. We call a set \emph{totally bounded} \emph{if for every positive \(\varrho\) it is contained in a sum of finitely many balls of radius \(\varrho\)}. A totally bounded set is certainly bounded; for if, for a particular \(\varrho\), \(\sigma\) is the maximum distance between the (finitely many) centers of the balls, then by the triangle axiom every pair of points of the set is at a distance \(<2\varrho+\sigma\).

Every subset of a totally bounded set is totally bounded. Every finite set is totally bounded.

The following theorem is useful in applying this concept:

I. \emph{A set is totally bounded if and only if every infinite subset of it contains pairs of points at arbitrarily small distances apart.}

Here, of course, a pair of points is understood to consist of two distinct points.

For if \(A\) is an infinite, totally bounded set and \(\varrho\) an arbitrarily small positive number, at least one of the \NFolio{312}finitely many balls of radius \(\frac{\varrho}{2}\) that cover \(A\) must contain two (in fact, infinitely many) distinct points of \(A\), and their distance apart is \(<\varrho\). Thus an infinite, totally bounded set contains pairs of points at arbitrarily small distances, and so does every infinite subset of a totally bounded set. If, conversely, every infinite subset of \(A\) contains pairs of points at arbitrarily small distances, let \(a_1\) be any point of \(A\), \(a_2\) another with \(\overline{a_1a_2}\geqq\varrho\), \(a_3\) a third with \(\overline{a_1a_3}\geqq\varrho\), \(\overline{a_2a_3}\geqq\varrho\), and so on. By the hypothesis this procedure must come to a stop, that is, for some \(n\) there is no further point \(a_{n+1}\) at a distance \(\geqq\varrho\) from all the preceding points. But then \(A\) is contained in the sum of the \(n\) balls with centers \(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\) and radii \(\varrho\); since this can be done for every \(\varrho\), \(A\) is totally bounded.

We saw that a totally bounded set is also bounded. \emph{In Euclidean space, conversely, every set bounded in the ordinary sense is also totally bounded}; this follows quite simply (if we work with cubes instead of balls, counting the boundary, incidentally, as part of each cube) from the fact that we can decompose a cube into finitely many subcubes in which the maximum distance between two points is as small as we please. But in a general metric space, total boundedness by no means follows from mere boundedness. We can see this already from the fact that any metric space can be made bounded by changing the definition of distance, for example by replacing the distance \(\varrho\) by \(\varrho'=\frac{\varrho}{1+\varrho}<1\).\Fn{These distances too satisfy the triangle axiom: from \(\varrho+\sigma\geqq\tau\) it follows that \(\varrho'+\sigma'\geqq\tau'\).} The integer points on a straight line now have pairwise distances \(\geqq\frac{1}{2}\), so by I they do not form a totally bounded set, though they do form a bounded one. Another example is given by the points
\[(1,0,0,0,\ldots)\quad(0,1,0,0,\ldots)\quad(0,0,1,0,\ldots)\quad\ldots\]
of a Hilbert space (\Go{en-K8-5}{§ 5}, IV), whose pairwise distance is \(\sqrt{2}\).

A set with an accumulation point certainly contains pairs of points at arbitrarily small distances apart (whether or not the accumulation point belongs to the set); it follows that:

II. \emph{Every compact set is totally bounded.}

We saw this already in the proof of \Go{en-K8-3}{§ 3}, X. \NFolio{313}That II cannot be reversed, so that total boundedness is only a necessary, not a sufficient, condition for compactness, is still plain from the set of rational numbers (taken as the space \(E\)). We shall now show, however, that an assumption analogous to the introduction of the irrational numbers makes Theorem II reversible, and that, if this assumption is not met to begin with, we can make it hold by a subsequent “completion” of the space. Plainly, nothing more can be forced without destroying the metric of the space: by I a set that is not totally bounded retains this character as long as we do not change the distances between its pairs of points, and is not compact in any metric space. (The Euclidean plane \(E\) becomes compact by \Go{en-K8-5}{§ 5}, II when we add a point at infinity, but \(E+\{\infty\}\) is not a metric space.)

Among the totally bounded sets we single out certain ones as \emph{fundamental sets}: by a fundamental set we mean an \emph{infinite set of which, for every positive \(\varrho\), almost all the points lie in a ball of radius \(\varrho\)}. That a fundamental set is totally bounded needs no proof. A convergent set is a fundamental set, for a ball with its limit as center contains almost all the points of the set, whatever its radius. Conversely, for now we can assert only that a fundamental set \(A\) is either convergent or divergent. For if it is not divergent, let \(x\) be one of its accumulation points. For a particular \(\varrho\), let \(y\) be the center of a ball of radius \(\varrho\) that contains almost all points \(a\) of the set \(A\). Now \(\overline{xa}<\varrho\) for infinitely many \(a\), and \(\overline{ya}<\varrho\) for almost all, so that both still hold for infinitely many; hence we must have \(\overline{xy}<2\varrho\). But then \(\overline{xa}<3\varrho\) for almost all \(a\), so \(x=\lim A\).

III. \emph{Every infinite, totally bounded set contains a fundamental set as a subset.}

Let \(A\) be infinite and totally bounded; let \(\varrho_1>\varrho_2>\ldots\) be a decreasing sequence of positive numbers converging to \(0\). As we saw, there is a ball \(U_1\) of radius \(\varrho_1\) that contains an infinite subset \(A_1\) of \(A\); let \(a_1\) be a point of \(A_1\). Likewise, since \(A_1-\{a_1\}\) is still infinite and totally bounded, there is a ball \(U_2\) of radius \(\varrho_2\) that contains an infinite subset \(A_2\) of that set; if we again take \(a_2\) to be a point of \(A_2\), there is a ball \(U_3\) of radius \(\varrho_3\) that contains an infinite subset \(A_3\) of \(A_2-\{a_2\}\), and so on. By this construction, then, \(U_n\) is a ball of radius \(\varrho_n\) that contains an infinite subset \(A_n\) \NFolio{314}of \(A\); moreover, \(A_1\supset A_2\supset A_3\supset\ldots\) and \(a_n\) is a point of \(A_n-A_{n+1}\). The points \(a_n\) are pairwise distinct and form a fundamental set. For if \(\varrho\) is arbitrary and \(n\) is so large that \(\varrho_n\leqq\varrho\), almost all the points of this set, namely \(a_n,\penalty300 a_{n+1},\penalty300 a_{n+2},\penalty300 \ldots\), are contained in \(U_n\), hence also in a ball of radius \(\varrho\).

Now if Theorem II is to be reversible, so that every totally bounded set is compact, then in particular every fundamental set must be compact, hence convergent. Conversely, if every fundamental set is convergent, every totally bounded set is compact; for every infinite subset \(A\) of it contains a fundamental set, and the limit of that fundamental set is an accumulation point of \(A\). So we see:

IV. \emph{For every totally bounded set to be compact, it is necessary and sufficient that every fundamental set converge.}

This can also be put in a more usual form by using \emph{sequences of points}. We call \((a_1,a_2,\ldots)\) a \emph{fundamental sequence} if for every positive \(\varrho\) almost all its points lie in a ball of radius \(\varrho\), that is, if for every \(\varrho\) there is a point \(x\) and a number \(n\) such that \(a_n,a_{n+1},\ldots\) are at a distance \(<\varrho\) from \(x\). All these points are then at a distance \(<2\varrho\) from one another, so we can also define a fundamental sequence by the second condition\Fn{Or: for every \(\varrho\) there is to be an \(n\) such that \(\overline{a_na_p}<\varrho\) for \(p>n\). Or: for every sequence of natural numbers \(p_1<p_2<\ldots\), we are to have \(\lim\overline{a_na_{p_n}}=0\). If the \(a_n\) form a fundamental sequence and \(\lim\overline{a_nb_n}=0\), the \(b_n\) also form a fundamental sequence.}: for every positive \(\varrho\) there is to be a number \(n\) such that \(\overline{a_pa_q}<\varrho\) for \(p\geqq n,q\geqq n\). As above, we see that a convergent sequence is a fundamental sequence and, conversely, that a fundamental sequence can only be convergent or divergent. A moment’s thought turns IV into the following theorem:

V. \emph{For every totally bounded set to be compact, it is necessary and sufficient that every fundamental sequence converge.}

For the countable subsets of a divergent fundamental set give divergent fundamental sequences, and the set of distinct points of a divergent fundamental sequence gives a divergent fundamental set. Thus the convergence of all fundamental sets amounts to the same thing as the convergence of all fundamental sequences.

\NFolio{315}We saw (\Go{en-K7-9}{Chap. VII, § 9}) that in one-dimensional Euclidean space, or in the set \(T\) of real numbers, every bounded set, and thus all the more every totally bounded set, is compact. It follows that in \(T\) every fundamental sequence converges:

VI (Cauchy’s convergence theorem). \emph{A sequence of real numbers converges if and only if it is a fundamental sequence.}

This is indeed what is known as the general criterion for convergence, due to Cauchy.

We call a metric space \emph{complete} \emph{if every fundamental sequence converges}.\Fn{M. Fréchet says that the space “admits a generalization of Cauchy’s theorem.”} \emph{In a complete space, then, compact sets and totally bounded sets are the same.}

Finally, we show how any metric space \(E\) can always be \emph{extended to a complete space} or, more precisely, mapped one-to-one and in a distance-preserving way onto a subset of a complete space \(\mathsf{E}\). The procedure is modeled exactly on the method of G. Cantor and Ch. Méray for defining the irrational numbers by fundamental sequences of rational numbers\Fn{Of course, as long as only the rational numbers exist and the irrational numbers have yet to be created, certain precautions are necessary that our present standpoint spares us.}, and consists simply in taking the fundamental sequences \(\alpha=(a_1,a_2,\ldots)\) of points of the space \(E\) in turn as elements of a second space \(\mathsf{E}\).

If \(\alpha=(a_1,a_2,\ldots)\), \(\beta=(b_1,b_2,\ldots)\) are two fundamental sequences, the distances \(\varrho_n=\overline{a_nb_n}\) between corresponding points form a fundamental sequence of real numbers. Indeed, given any positive \(\varepsilon\), there is a number \(n\) such that, for \(p,q\geqq n\), we have both \(\overline{a_pa_q}\) and \(\overline{b_pb_q}<\varepsilon\). Then
\[\overline{a_pb_p}\leqq\overline{a_pa_q}+\overline{a_qb_q}+\overline{b_qb_p}<\overline{a_qb_q}+2\varepsilon,\]
so \(\varrho_p-\varrho_q<2\varepsilon\) and, on interchanging \(q\) and \(p\), \(|\varrho_p-\varrho_q|<2\varepsilon\), which proves the assertion. By Cauchy’s theorem, then, \(\lim\varrho_n\) exists, and we define this number to be the distance
\[\overline{\alpha\beta}=\lim\overline{a_nb_n}\]
between the two fundamental sequences. It satisfies the triangle axiom, since passing to the limit in \(\overline{a_nb_n}+\overline{b_nc_n}\geqq\overline{a_nc_n}\) gives \(\overline{\alpha\beta}+\overline{\beta\gamma}\geqq\overline{\alpha\gamma}\); to make the coincidence axiom hold, we must, as in an earlier case (\Go{en-K8-6}{§ 6}), adopt a convention for two fundamental sequences \NFolio{316}at vanishing distance, either by admitting only one of them into \(\mathsf{E}\) or, for \(\overline{\alpha\beta}=0\), by simply defining \(\alpha=\beta\) with an extended meaning for the equality sign.

Among the fundamental sequences, the \emph{constant} ones \((a,a,\ldots)\), made up entirely of equal points, are distinguished; their set is in one-to-one, distance-preserving correspondence with \(E\), since the distance between the sequences \((a,a,\ldots)\) and \((b,b,\ldots)\) is \(\overline{ab}\). It is therefore permissible, and desirable for the sake of simpler notation, to identify the constant sequence \((a,a,\ldots)\) directly with \(a\), so that \(E\) becomes a subset of \(\mathsf{E}\). \(E\) is dense in \(\mathsf{E}\). For every fundamental sequence \(\alpha=(a_1,a_2,\ldots)\) and any \(\varrho\), there is a point \(x\) such that, for sufficiently large \(n\), \(\overline{xa_n}<\varrho\); hence \(\lim\overline{xa_n}\leqq\varrho\) or \(\overline{x\alpha}\leqq\varrho\), that is, the fundamental sequence \(\alpha\) and the constant sequence \(x\) are at a distance \(\leqq\varrho\). But if we now consider the constant sequences \(a_n=(a_n,a_n,\ldots)\), we have \(\overline{\alpha a_n}\leqq\overline{\alpha x}+\overline{xa_n}<2\varrho\) for sufficiently large \(n\), so \(\lim\overline{\alpha a_n}=0\). If, for clarity, we call sequences of elements of \(\mathsf{E}\) successions, we can therefore say: if the \(a_n\) in \(E\) form a fundamental sequence \(\alpha\), the constant sequences \(a_n\) in \(\mathsf{E}\) form a convergent succession with limit \(\alpha\).

It is now easy to prove that \(\mathsf{E}\) is complete. We saw (\Go{en-f-314}{p. 314}, note) that for two successions \(\alpha_1,\alpha_2,\ldots\) and \(\beta_1,\beta_2,\ldots\) with \(\lim\overline{\alpha_n\beta_n}=0\), one is a fundamental succession if and only if the other is. Now if \(\alpha_1,\alpha_2,\ldots\) is a fundamental succession, the density of \(E\) in \(\mathsf{E}\) lets us choose, for each \(\alpha_n\), a constant sequence \(x_n\) with \(\overline{\alpha_nx_n}<\frac{1}{n}\) or \(\lim\overline{\alpha_nx_n}=0\). Then the \(x_n\) also form a fundamental succession, hence in \(E\) a fundamental sequence\Fn{Because distances are preserved: use the second definition of a fundamental sequence.} \(\xi=(x_1,x_2,\ldots)\), and we have \(\lim\overline{\xi x_n}=0\), hence also \(\lim\overline{\xi\alpha_n}=0\). That is, the fundamental succession \(\alpha_1,\alpha_2,\ldots\) is convergent with limit \(\xi\).

The passage from \(E\) to \(\mathsf{E}\) is the metric analogue of filling the gaps in ordered sets (\Go{en-K4-5}{Chap. IV, § 5}); Dedekind’s theory of irrational numbers is the model for the latter, Cantor’s for the former.

The most important class of complete spaces is that of \emph{Euclidean} spaces. If in \(E_n\) the points \(a_1,a_2,\ldots\) form a fundamental sequence and \(a_{p1},\penalty300 a_{p2},\penalty300 \ldots,\penalty300 a_{pn}\) are the coordinates of \(a_p\), then it follows from \NFolio{317}the definition of distance that the first coordinates \(a_{11},a_{21},\ldots\) also form a fundamental sequence (because \(|a_{p1}-a_{q1}|\leqq\overline{a_pa_q}\)) and so have a limit \(x_1\); the same holds for the remaining coordinates, which converge to limits \(x_2,\ldots,x_n\). But then for the point \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) we have \(\lim\overline{xa_p}=0\), so \(x=\lim a_p\). Thus \(E_n\) is a complete space; compact sets and totally bounded sets are therefore the same, and so too (\Go{en-f-312}{p. 312}) are totally bounded sets and sets bounded in the ordinary sense; hence compact sets and bounded sets are the same.

Hilbert space (\Go{en-K8-5}{§ 5}, IV) is also complete. If the points \(a_1,a_2,\ldots\) form a fundamental sequence and
\[a_p=(a_{p1},a_{p2},\ldots,a_{pn},\ldots),\]
it follows as above that \(\lim_p a_{pn}=x_n\) exists. For every positive \(\varrho\) we can give a number \(m\) such that for \(p\geqq m\), \(q\geqq m\), we have
\[\overline{a_pa_q}<\varrho,\quad\sum_n(a_{pn}-a_{qn})^2<\varrho^2.\]
Then for every natural number \(N\) we also have
\[\sum_1^N{}^n(a_{pn}-a_{qn})^2<\varrho^2.\]
From this it follows, for \(\lim\frac{1}{q}=0\), that
\[\sum_1^N{}^n(a_{pn}-x_n)^2\leqq\varrho^2,\]
and from that, for \(\lim\frac{1}{N}=0\), that
\[\sum_n(a_{pn}-x_n)^2\leqq\varrho^2.\]
Thus the sequence of numbers \(x=(x_1,x_2,\ldots)\) has a distance from \(a_p\) (that is, \(x\) belongs to Hilbert space, \(\sum x_n{}^2\) converges), and \(\overline{xa_p}\leqq\varrho\) for \(p\geqq m\), so \(\lim\overline{xa_p}=0\): the fundamental sequence converges to \(x\).

The “space” of continuous functions (\Go{en-K8-5}{§ 5}, V) is complete under the first definition of distance; for a fundamental sequence converges \emph{uniformly} to a limit, which is therefore again a continuous function (we can leave the details to the reader).

Every closed set in a complete space is itself a complete space. A compact metric space is a fortiori complete; every compact closed set of a metric space is a compact metric space, hence complete. Of course, in passing from a space to a subset, we understand that the distances are left unchanged.

\UnitStart{K8-9}{2}{§ 9. Complete Spaces}{0}
\NFolio{318}\SecTitle{§ 9. Complete Spaces.}
The most important property of a complete space is that it lets us make a statement about the \emph{cardinality} of certain sets. First we have the following theorem:

I. \emph{In a complete space, a descending sequence of bounded, closed sets \(A_1\supseteqq A_2\supseteqq\ldots\) different from zero, whose widths converge to zero, always has one and only one common point.}

By the width of a bounded set we meant the least upper bound of the distances between pairs of its points. That \(\gD(A_1,A_2,\ldots)\) cannot contain two distinct points if the width \(\varrho_n\) of \(A_n\) converges to \(0\) is self-evident. On the other hand, let \(a_n\) be a point of \(A_n\); the points \(a_1,a_2,\ldots\) then form a fundamental sequence, since the points \(a_n,a_{n+1},\ldots\) belonging to \(A_n\) are all at a distance \(\leqq\varrho_n\) from \(a_n\), and this distance can be made arbitrarily small. So \(x=\lim a_n\) exists; it is an \(\alpha\)-point of every \(A_n\), hence a point of \(A_n\) itself and thus of \(\gD(A_1,A_2,\ldots)\).

Theorem I is very like Cantor’s intersection theorem (\Go{en-K7-4}{Chap. VII, § 4}, I); but it is at once more general, since it deals with bounded sets, which after all need not be compact in a complete space\Fn{The example on \Go{en-f-312}{p. 312} gave a bounded but not totally bounded, and therefore not compact, set in the complete Hilbert space.}, and more special, in that it adds the condition that the widths converge to zero.

We shall apply the theorem in particular to \emph{closed balls} \(V_x\): by this we mean the set of points \(y\) at a distance \(\leqq\varrho\) from a point \(x\), while \(U_x\) still means the set of points with \(\overline{xy}<\varrho\). That \(E-V_x\) is a region and hence \(V_x\) is closed needs no proof. Let us call \(U_x\), \(V_x\) with the same center and radius \emph{corresponding}; note, incidentally, that in general, unlike in Euclidean space, \(U_x\) need not be identical with the set \(V_{xi}\) of interior points of \(V_x\), nor \(V_x\) with \(U_{x\alpha}\). If \(\varrho'<\varrho<\varrho''\), then \(V_x'\subseteqq U_x\subseteqq V_x\subseteqq U_x''\). Every point \(x\) of a region also has a closed neighborhood \(V_x\) contained in the region.

II (Cantor’s theorem). \emph{In a complete space, a closed set with a nonvanishing kernel has at least the cardinality of the continuum.}

\NFolio{319}III (Young’s theorem). \emph{In a complete space, a set \(G_\delta\) (the intersection of a sequence of regions) with a nonvanishing kernel has at least the cardinality of the continuum.}

We prove the two theorems together; moreover, II is a special case of III, since every closed set in a metric space is a \(G_\delta\) (\Go{en-K8-7}{§ 7}).

First let \(A\) be a nonvanishing set dense in itself, and let \(a_1\) and \(a_2\) be two of its points, which we surround with closed balls \(V_1\) and \(V_2\) that have no point in common. In the ball interior \(U_1\) corresponding to \(V_1\) there are infinitely many points of this set, since \(a_1\) is an accumulation point of \(A\); we surround two of them, \(a_{11}\) and \(a_{12}\), with closed balls \(V_{11}\) and \(V_{12}\) that lie in \(V_1\) and have no point in common. We do the same with \(V_2\): we surround two points \(a_{21}\) and \(a_{22}\) belonging to \(A\) and lying in \(U_2\) with closed balls \(V_{21}\) and \(V_{22}\) that are disjoint and lie in \(V_2\). We continue in this way: since \(a_{11}\) is an accumulation point of \(A\) and infinitely many points of \(A\) lie in the \(U_{11}\) corresponding to \(V_{11}\), we can surround two of these points, \(a_{111}\) and \(a_{112}\), with closed, disjoint balls \(V_{111}\) and \(V_{112}\) lying in \(V_{11}\), and so on. For every sequence of digits \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) formed from the digits \(1\), \(2\), we thus get a sequence of closed balls
\[V_p\supseteqq V_{pq}\supseteqq V_{pqr}\supseteqq\ldots,\]
whose centers \(a_p,\penalty300 a_{pq},\penalty300 a_{pqr},\penalty300 \ldots\) are points of \(A\); and in each of the pairs \(V_1\) and \(V_2\), \(V_{p1}\) and \(V_{p2}\), \(V_{pq1}\) and \(V_{pq2},\ldots\) the two balls have no point in common.

In this construction nothing prevents us from choosing the radii of \(V_1\) and \(V_2\) less than, say, \(1\), those of \(V_{11}\), \(V_{12}\), \(V_{21}\), \(V_{22}\) less than \(\frac{1}{2}\), those of the next eight balls less than \(\frac{1}{3}\), and so on. For each of the sequences of balls just mentioned, the radii, or the widths, of the balls then converge to zero; so each such sequence determines an intersection
\[\{x\}=\gD(V_p,V_{pq},V_{pqr},\ldots)\]
that reduces to a single point, and since \(V_1\) and \(V_2\) are disjoint, and so on, distinct sequences of numbers \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) give distinct points \(x\). Thus the set of these points of intersection has the cardinality \(2^{\aleph_0}=\aleph\) of the continuum.

This lets us finish the proof of the theorems in question as follows:

If \(A\) is contained in a closed set \(F\), then each \(x\), as the limit of the fundamental sequence \((a_p,\penalty300 a_{pq},\penalty300 a_{pqr},\penalty300 \ldots)\), is an \(\alpha\)-point \NFolio{320}of \(A\) and hence a point of \(F\); \(F\) has at least the cardinality of the continuum.

If \(A\) is contained in a set \(G_\delta=\gD(G_1,G_2,\ldots)\), we impose a further condition on the \(V\): since \(a_1\) and \(a_2\) are points of the region \(G_1\), we can take \(V_1\) and \(V_2\) to lie in \(G_1\), and likewise \(V_{11}\), \(V_{12}\), \(V_{21}\), \(V_{22}\) to lie in \(G_2\), the next eight balls in \(G_3\), and so on. Then
\[\gD(V_p,V_{pq},V_{pqr},\ldots)\subseteqq\gD(G_1,G_2,G_3,\ldots),\]
so every \(x\) is a point of \(G_\delta\), and \(G_\delta\) has at least the cardinality \(\aleph\).

This proves the theorems; we take the more general Theorem III as the starting point for what follows. A little more is immediate: \(V_1\) too contains at least \(2^{\aleph_0}\) points \(x\), and since \(V_1\) can have an arbitrarily small radius, \(a_1\) is a condensation point of \(G_\delta\). Here \(a_1\) is an arbitrary point of \(A\), and \(A\) is a subset of \(G_\delta\) dense in itself. \emph{The kernel of the set \(G_\delta\) is therefore contained in the set of its condensation points.}

These results take on particular significance in a complete space \emph{with a countable dense subset}, where the consequences of the second axiom of countability (\Go{en-K8-3}{§ 3}) also come into play. We saw there that for every set \(A\) the set
\[A_v=\gD(A,A_\gamma)\]
of its condensation points belonging to it is dense in itself, hence contained in the kernel \(A_k\) (\(A_v\subseteqq A_k\)). On the other hand, if \(A\) is a set \(G_\delta\), we just found that \(A_k\subseteqq A_\gamma\) or \(A_k\subseteqq A_v\); together these give \(A_k=A_v\). In particular, for a closed set \(A\) we have \(A_k=A_\gamma\), and for a perfect set, which is of course its own kernel, \(A=A_\gamma\). (Conversely, that a set \(A\) for which \(A=A_\gamma\) is perfect could already be proved in the previous chapter: it is then closed and dense in itself, since \(A_\gamma\) is closed and \(A\subseteqq A_\beta\).) Furthermore, \(A-A_v\) is at most countable, and finally \(E\) itself, and hence every point set, has at most the cardinality of the continuum. This gives the following result:

IV. \emph{In a complete space with a countable dense subset, every set \(A\) that is a \(G_\delta\) (the intersection of a sequence of regions) has the cardinality of the continuum if it has a nonvanishing kernel, and otherwise is at most countable. The kernel \(A_k\) is identical with the set \(A_v=\gD(A,A_\gamma)\) of condensation points belonging to \(A\); for a closed set, \(A_k=A_\gamma\), and for a perfect set, \(A=A_\gamma\).}

\KlA
\emph{Applications.} A perfect set that is not zero has the cardinality of the continuum.

\NFolio{321}A set can be split into a perfect part and an at most countable part in at most one way. For if \(A=P+Q\), with \(P\) perfect and \(Q\) at most countable, then \(P_\gamma=P\), \(Q_\gamma=0\), so \(A_\gamma=\gS(P_\gamma,Q_\gamma)=P\); the perfect part is \(A_\gamma\). The decomposition is therefore possible if and only if \(A\supseteqq A_\gamma\) (such a set need be neither closed nor dense in itself).

A countable set with a nonvanishing kernel (for example, the set of rational points of a Euclidean space) is not a \(G_\delta\), but, like every countable set, it is an \(F_\sigma\). The complement of such a set (for example, the set of irrational points) is not an \(F_\sigma\), but it is a \(G_\delta\). Since every separated set is a \(G_\delta\) (\Go{en-f-306}{p. 306}), a countable set is a \(G_\delta\) if and only if it is separated.

If we knew for \emph{all} sets in a Euclidean space what by IV we know for closed sets \(F\) or sets \(G_\delta\), namely that they are finite, countable, or of cardinality \(\aleph\), then \(\aleph\) would be the next cardinality above \(\aleph_0\), and the continuum problem would thus be settled in favor of Cantor’s conjecture \(\aleph=\aleph_1\). But to see how far we still are from this goal, we need only recall that the system of sets \(F\) or \(G_\delta\) forms only a vanishingly small part of the system of all point sets (\Go{en-f-305}{p. 305}).

Clearly, every set \(F_\sigma=\gS(F_1,F_2,\ldots)\) is also finite, countable, or of cardinality \(\aleph\), since either all the \(F_n\) are at most countable or at least one has cardinality \(\aleph\); the same holds for the sets \(G_{\delta\sigma}\). But for these sets it is no longer the vanishing or nonvanishing of the kernel that decides the cardinality; a set \(F_\sigma\) with a nonvanishing kernel can be countable (for example, the set of rational points).

\KlE
Every infinite compact set \(A\) of a metric space can be viewed as a subset of the compact, hence complete, space \(A_\alpha\), which has a countable dense subset (\Go{en-K8-3}{§ 3}, X); if it is closed or a \(G_\delta\), then it is countable or of cardinality \(\aleph\), depending on whether or not its kernel vanishes. By \Go{en-K8-6}{§ 6}, XI, the components of a compact closed metric set again form such a set in the sense of separations; \emph{a compact closed set therefore has either at most countably many components or \(\aleph\) components}, depending on whether or not the kernel of the set of components vanishes. (The kernel is to be determined on the basis of the separations, which, as we recall, can in a certain sense be replaced by the lower distances.)

In proving Theorems II and III we used a (special) set \(X\) of the following kind: let \(A_1,\penalty300 A_2,\penalty300 A_{11},\penalty300 A_{12},\penalty300 A_{21},\penalty300 A_{22},\penalty300 \ldots\) \NFolio{322}be nonvanishing closed bounded sets; for every sequence \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) formed from the digits \(1\), \(2\), let
\[A_p\supset A_{pq}\supset A_{pqr}\supset\ldots,\]
and let the widths of these sets converge to \(0\); finally, let \(A_1\) be disjoint from \(A_2\), \(A_{p1}\) from \(A_{p2}\), \(A_{pq1}\) from \(A_{pq2}\), and so on. Let \(X\) be the set of points of intersection, or the sum of the intersections
\[\{x\}=\gD(A_p,A_{pq},A_{pqr},\ldots)\]
of these descending sequences, in place of which we can also take the intersection of the sums
\[X=\gD(\sum A_p,\sum A_{pq},\sum A_{pqr},\ldots).\]
Such a set \(X\), which for short we call a \emph{dyadic} set, is closed, obviously also perfect, and has the cardinality of the continuum. It is also \emph{punctiform}, by which we mean that all its components consist of single points. For a connected subset of \(X\) is also a connected subset of \(\sum A_p,\sum A_{pq},\ldots\) and must each time lie entirely in one summand, hence belong to a single sequence \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\).

\Figs{\HF{11}}
If \(x\), \(x'\) are two distinct points of \(X\) and \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\), \((p',\penalty300 q',\penalty300 r',\penalty300 \ldots)\) the corresponding distinct sequences of digits, this determines a natural number \(k=k(x,x')\) such that the sequences agree in their first \(k-1\) digits but not in the \(k\)th. If we fix \(x\) and its sequence of digits \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) and set
\[\begin{aligned}\delta_1&=\delta(A_1,A_2),&d_1&=d(A_1,A_2)\\ \delta_2&=\delta(A_{p1},A_{p2}),&d_2&=d(A_{p1},A_{p2})\leqq d(A_p)\\ \delta_3&=\delta(A_{pq1},A_{pq2}),&d_3&=d(A_{pq1},A_{pq2})\leqq d(A_{pq})\text{ and so on},\end{aligned}\]
where, as before, \(\delta(A,B)\), \(d(A,B)\) denote the lower and upper distances of the sets \(A\), \(B\), and \(d(A)\) the width of \(A\), then obviously
\[\text{for }k(x,x')=k:\quad\delta_k\leqq\overline{xx'}\leqq d_k.\]
From this it follows immediately that if \(x_n\) runs through a sequence of points of \(X\) different from \(x\) and we set \(k(x,x_n)=k_n\), then from \(\lim\overline{xx_n}=0\) we get \(\lim\delta_{k_n}=0\), hence \(\lim k_n=\infty\) (because the \(\delta_k\) are positive), and conversely from \(\lim k_n=\infty\) we get \(\lim d_{k_n}=0\), hence \(\lim\overline{xx_n}=0\) (because the widths of \(A_p,A_{pq},\ldots\) converge to \(0\)). If, then, we now associate two dyadic sets \(X\), \(Y\) (of the same \NFolio{323}space or of different spaces) by making points \(x,y\) with the same sequence of digits \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) correspond, this functional relation has the property that \(\lim\overline{xx_n}=0\) always implies \(\lim\overline{yy_n}=0\), and conversely; in the usual terminology (\Go{en-K9}{Chap. IX}), we can thus map \emph{two dyadic sets one-to-one and continuously in both directions} onto one another.

Let us now consider a general set of the same kind, except that instead of repeated division in two we allow an arbitrary number of subsets, which may also vary arbitrarily. Thus: let there be \(\pi\) pairwise disjoint sets \(A_p\) (\(p=1,\penalty300 2,\penalty300 \ldots,\penalty300 \pi\)); for fixed \(p\), let there be \(\varkappa_p\) pairwise disjoint sets \(A_{pq}\) (\(q=1,\penalty300 2,\penalty300 \ldots,\penalty300 \varkappa_p\)); for fixed \(p,q\), let there be \(\varrho_{pq}\) pairwise disjoint sets \(A_{pqr}\) (\(r=1,\penalty300 2,\penalty300 \ldots,\penalty300 \varrho_{pq}\)), and so on. Let these numbers be \(\geqq 2\), and let all the sets be bounded, closed, and different from zero; for each sequence of digits \((p,\penalty300 q,\penalty300 r,\penalty300 \ldots)\) defined in this way, let us again have \(A_p\supset A_{pq}\supset A_{pqr}\supset\ldots\) with widths converging to zero, and let \(X\) be defined as above. We want to show that this \(X\) is nevertheless nothing but a dyadic set, by grouping the \(A\) in a certain way and splitting them again. Let \(\xi\), for short, denote a finite complex of digits \(pqr\ldots\) (that is, \(p,pq,pqr\), and so on), with complexes of the same number of digits taken in lexicographic order, and let \(\eta\) denote a finite complex formed from the digits \(1\), \(2\). We then define the sets \(B_1,\penalty300 B_2,\penalty300 B_{11},\penalty300 \ldots\) by induction as follows:
\[B_1=A_1+A_3+\ldots,\quad B_2=A_2+A_4+\ldots.\tag{\(\alpha\)}\]
(\(\beta\)) If \(B_\eta\) has already been defined as a sum of at least two sets \(A_\xi\) with the same number of digits, and if in lexicographic order
\[B_\eta=A_\xi{}^{\mathrm{I}}+A_\xi{}^{\mathrm{II}}+A_\xi{}^{\mathrm{III}}+A_\xi{}^{\mathrm{IV}}+\ldots,\]
let
\[B_{\eta1}=A_\xi{}^{\mathrm{I}}+A_\xi{}^{\mathrm{III}}+\ldots,\quad B_{\eta2}=A_\xi{}^{\mathrm{II}}+A_\xi{}^{\mathrm{IV}}+\ldots.\]
(\(\gamma\)) If \(B_\eta\) is equal to a single \(A_\xi\), let
\[B_{\eta1}=A_{\xi1}+A_{\xi3}+\ldots,\quad B_{\eta2}=A_{\xi2}+A_{\xi4}+\ldots.\]

If, for example, the following sets \(A\) are given:
\[\begin{gathered}A_1\quad A_2\quad A_3;\\ A_{11}\quad A_{12}\quad A_{13},\quad A_{21}\quad A_{22}\quad A_{23}\quad A_{24},\quad A_{31}\quad A_{32};\text{ and so on},\end{gathered}\]
we are to set
\[\begin{array}{llll}B_1=A_1+A_3,&&B_2=A_2;&\\ B_{11}=A_1,&B_{12}=A_3,&B_{21}=A_{21}+A_{23},&B_{22}=A_{22}+A_{24};\\ B_{111}=A_{11}+A_{13},&B_{112}=A_{12},&B_{121}=A_{31},&B_{122}=A_{32},\\ B_{211}=A_{21},&B_{212}=A_{23},&B_{221}=A_{22},&B_{222}=A_{24};\text{ and so on}.\end{array}\]
\NFolio{324}It follows directly from this definition that every \(B_\eta\) is either an \(A_\xi\) or a sum of such sets with the same number of digits; it is bounded, closed, and different from zero; \(B_{\eta1}\) is disjoint from \(B_{\eta2}\) (and \(B_1\) from \(B_2\)); \(B_\eta\supseteqq B_{\eta1}+B_{\eta2}\), so \(B_\eta\supset B_{\eta1}\) and \(B_\eta\supset B_{\eta2}\). Every sequence \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) contains a subsequence \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\); the widths of the \(B\) do not increase, so they converge to \(0\) along with the widths of the \(A\), and the \(B\) generate a dyadic set \(Y\); since the intersection of a descending sequence is the same as that of a subsequence, every point \(y\) is also a point \(x\). Conversely, every \(A_\xi\) is a \(B_\eta\), so every point \(x\) is a point of intersection of a descending sequence of sets \(B_\eta\), and this in turn is a subsequence of a sequence \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\); hence every point \(x\) is also a point \(y\). Thus \(X=Y\), and the set \(X\) is dyadic.

\emph{Every compact perfect punctiform set in a metric space is dyadic.} For with sufficiently small \(\varrho\) it decomposes into at least two \(\varrho\)-components (\Go{en-f-301}{p. 301}) \(A=A_1+A_2+\ldots+A_\pi=\sum A_p\); with sufficiently small \(\varrho_1<\varrho\) it decomposes into \(\varrho_1\)-components in such a way that each individual \(A_p=\sum_q A_{pq}\) likewise contains at least two of them, and so on. It follows further from \Go{en-K8-6}{§ 6}, VII, that the widths of a descending sequence of compact closed nonvanishing sets converge to the width of their intersection; in our case the widths of \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\) therefore converge to \(0\), since their intersection is a component of \(A\), that is, consists of a single point. The set
\[A=\gD(\sum A_p,\sum A_{pq},\ldots)\]
is therefore dyadic. Two such sets are thus always single-valued continuous images of one another.

The set of components \(\mathfrak{A}\) of a closed compact set \(A\) is punctiform; for if \(P\), \(Q\) are two distinct components, then, since the components are also quasi-components, there is a decomposition into two closed sets
\[A=X+Y,\quad X=P+P'+\ldots,\quad Y=Q+Q'+\ldots,\]
and to this corresponds, in the sense of separations, a decomposition
\[\mathfrak{A}=\mathfrak{X}+\mathfrak{Y},\quad\mathfrak{X}=\{P,P',\ldots\},\quad\mathfrak{Y}=\{Q,Q',\ldots\}\]
into two sets of components that are likewise closed, since the lower distance from each element of \(\mathfrak{X}\) to each element of \(\mathfrak{Y}\) is \(\geqq\delta(X,Y)\). Thus \(P\), \(Q\) do not belong to any connected subset \(\{P,Q,\ldots\}\) of \(\mathfrak{A}\).

Two closed compact sets with \emph{perfect} sets of components, that is, without isolated components, can therefore be put into one-to-one correspondence \NFolio{325}\emph{component by component}, continuously in both directions. That is, to each component \(P\) of one corresponds a component \(Q\) of the other in such a way that \(\lim\delta(P,P_n)=0\) implies \(\lim\delta(Q,Q_n)=0\), and conversely.

On the straight line, every connected set that does not consist of a single point contains a segment, hence interior points; here a border set is always punctiform. (Conversely, a punctiform set is a border set in every Euclidean space, since the interior of a ball is connected, \Go{en-K8-10}{§ 10}.) Our examples of perfect nowhere dense sets (\Go{en-f-253}{p. 253}) thus also give examples of punctiform sets; at the time, admittedly, we paid no attention to boundedness, which can easily be secured by intersecting with a suitable interval. To construct them as dyadic sets, we can simply take the \(A_p,A_{pq},\ldots\) to be closed intervals \((a,b)\) (that is, the set of numbers \(x\) with \(a\leqq x\leqq b\), \(a<b\)). If, for example, we take \(A_{\xi1}\), \(A_{\xi2}\) to be the left and right thirds of \(A_\xi\) and start with
\[A_1=(0,\frac{1}{3}),\quad A_2=(\frac{2}{3},1),\]
continuing with
\[A_{11}=(0,\frac{1}{9}),\quad A_{12}=(\frac{2}{9},\frac{1}{3}),\quad A_{21}=(\frac{2}{3},\frac{7}{9}),\quad A_{22}=(\frac{8}{9},1)\text{ and so on},\]
then \(X\) is Cantor’s set of numbers
\[x=\frac{x_1}{3}+\frac{x_2}{3^2}+\frac{x_3}{3^3}+\ldots\quad(x_n=0,2)\]
in whose triadic expansion the digit one does not occur. If we denote the length of the interval \(A_\xi\) by \(\delta_\xi\) and call the limit of the decreasing numbers \(\sum\delta_p,\sum\delta_{pq},\ldots\) the “linear measure” of the set \(X\) (cf. \Go{en-K10}{Chap. X}), then for Cantor’s set this is \(0\), the limit of \(\frac{2}{3},\penalty300 (\frac{2}{3})^2,\penalty300 (\frac{2}{3})^3,\penalty300 \ldots\); but it is evident, and we noted it at the time, that we can also get positive linear measure by letting the lengths of the intervals decrease slowly enough, for example by taking any decreasing sequence of positive numbers \(\varrho_n\) converging to \(\varrho>0\) and choosing the intervals \(A_p,\penalty300 A_{pq},\penalty300 A_{pqr},\penalty300 \ldots\) with lengths \(\frac{1}{2}\varrho_1,\penalty300 \frac{1}{4}\varrho_2,\penalty300 \frac{1}{8}\varrho_3,\penalty300 \ldots\).

The same holds in the plane; if, for example (\Go{en-fig-12}{Fig. 12}), we draw at the corners of a square\Fn{By this we mean the surface of the square, interior and perimeter.} \(A\) four smaller squares \(A_1\), \(A_2\), \(A_3\), \(A_4\) that do not fill the large square but leave a cross uncovered, and in each \(A_p\) again four such squares \(A_{pq}\), and in each \(A_{pq}\) four more squares \(A_{pqr}\), and so on, then the punctiform set \(X\) gets positive plane measure if the sides of the squares decrease slowly enough, or if the crosses left uncovered are narrow enough, for example by taking the sides of the squares as above, \(=\frac{1}{2}\varrho_1,\penalty300 \frac{1}{4}\varrho_2,\penalty300 \frac{1}{8}\varrho_3,\penalty300 \ldots\). This is even more surprising than the fact that a nowhere dense set (which, after all, need not be punctiform in the plane) can have positive plane measure.

\Figs{\HF{12}}
\NFolio{326}In a complete space we can also round out the results of \Go{en-K7-8}{Chap. VII, § 8} on relative density. We saw there that if \(A_1\), \(A_2\) are relative regions of \(M\) and are dense in \(M\), then their intersection is still dense in \(M\); and if the two arbitrary sets \(A_1\), \(A_2\) are nowhere dense with respect to \(M\), then their sum is still nowhere dense with respect to \(M\). We can now extend this to sequences of sets as follows.

V. \emph{In a complete space let \(A_1,A_2,\ldots\) be a sequence of sets, each dense with respect to the preceding one. If \(G_n\) is then a region \(\supseteqq A_n\), the set \(G_\delta=\gD(G_1,G_2,\ldots)\) is still dense with respect to \(A_1\).}

We surround a point \(a_1\) of \(A_1\) with a closed ball \(V_1\). The corresponding \(U_1\) surely contains a point \(a_2\) of \(A_2\); we surround it with a closed ball \(V_2\subseteqq V_1\). The corresponding \(U_2\) surely contains a point \(a_3\) of \(A_3\), which we surround with a closed ball \(V_3\subseteqq V_2\), and so on. If we let the radii of these balls converge to zero and at the same time choose \(V_1\subseteqq G_1,V_2\subseteqq G_2,\ldots\), then \(\gD(V_1,V_2,\ldots)\) reduces to a point \(x\) belonging to \(G_\delta\). Since \(V_1\) can be chosen arbitrarily small, every neighborhood of \(a_1\) contains a point \(x\) of \(G_\delta\); \(G_\delta\) is dense with respect to \(A_1\).

VI. \emph{In a complete space let \(A_1,A_2,\ldots\) be a sequence of pairwise congruent (dense with respect to one another) \(G_\delta\) sets; then their intersection \(A=\gD(A_1,A_2,\ldots)\) is still congruent to them.}

Let \(A_p=\gD(G_{p1},G_{p2},\ldots)\); by the familiar diagonal procedure we turn the double sequence of regions \(G_{pq}\) into a single sequence
\[G_1=G_{11},\quad G_2=G_{12},\quad G_3=G_{21},\ldots,\quad G_n=G_{pq},\ldots,\]
and set \(B_n=A_p\), so that \(G_n\supseteqq B_n\) and \(A=\gD(G_1,G_2,\ldots)\). The pairwise congruent \(B_n\) more than meet the hypothesis of the preceding theorem on the \(A_n\); thus \(A\) is dense with respect to \(B_1=A_1\), which is the same as saying that it is dense in \(A_1\), or that it is congruent to \(A_1\).

\NFolio{327}We can also say: if the \(A_n\) are congruent to one and the same set \(M\), then \(A\) is still congruent to \(M\), and in particular, if the \(A_n\) are dense in a set \(M\), then \(A\) is still dense in \(M\). We note the following special case:

VII. \emph{If \(M\) is a set \(G_\delta\) in a complete space and \(A_1,A_2,\ldots\) form a sequence of relative regions dense in \(M\), their intersection \(A=\gD(A_1,A_2,\ldots)\) is still dense in \(M\).}

For the sets \(A_n\) are then themselves of the form \(G_\delta\). That the theorem need not hold without the assumption \(M=G_\delta\) is shown by the example of the set \(M=\{r_1,r_2,\ldots\}\) of rational points of a Euclidean space: here \(A_n=M-\{r_n\}\) is dense in \(M\) and is a relative region, being the complement of a finite and hence closed set, and yet \(\gD(A_1,A_2,\ldots)=0\). In this case \(M\) is simply not a set \(G_\delta\).

The intersection \(A\) in VII is a \(G_\delta\) dense in \(M\). Now for an \(A\) dense in \(M\) we can conclude, at least when the set \(M_j\) of isolated points of \(M\) is not dense in \(M\), that the kernel \(A_k\) does not vanish (for if \(A\) is separated and dense in \(M\), then \(M_j=A_j\) is dense in \(A\), hence also in \(M\)); for example, when \(M\) is dense in itself and different from zero. Under this restriction, then, \(A\) still has at least the cardinality of the continuum.

From VII we now have:

VIII. \emph{If \(M\) is a set \(G_\delta\) in a complete space and \(A_1,A_2,\ldots\) form a sequence of sets nowhere dense in \(M\), the complement \(M-A\) of the sum \(A=\gS(A_1,A_2,\ldots)\) is still dense in \(M\).}

Let us recall from \Go{en-K7-8}{Chap. VII, § 8} the sets associated with two sets \(A\), \(M\):
\[P=\gD(M,A_\alpha),\quad Q=M-P.\]
To say that \(A\) is nowhere dense with respect to \(M\) is equivalent to saying that \(Q\) is dense in \(M\). \(P\) is closed in \(M\), and \(Q\) is a relative region in \(M\). If \(A\subseteqq M\), then \(A\subseteqq P\). Now, under the hypotheses of VIII, if we denote the sets corresponding to \(A_n\) by \(P_n\), \(Q_n\) and set
\[P=\gS(P_1,P_2,\ldots),\quad Q=\gD(Q_1,Q_2,\ldots)=M-P,\]
the \(Q_n\) are relative regions dense in \(M\), so \(Q\) is still dense in \(M\); moreover, \(A_n\subseteqq P_n\), \(A\subseteqq P\), \(M-A\supseteqq Q\), so \(M-A\) is dense in \(M\) as well.

The reader should note carefully that we have not asserted, and cannot assert, that the sum \(A\) is still nowhere dense in \(M\) (as it is when the number of summands is finite); it may even \NFolio{328}be dense in \(M\), but in any case its complement \(M-A\) is dense in \(M\). If, for example, \(A=\{r_1,r_2,\ldots\}\) is the set of rational points of a Euclidean space \(E\), then \(A_n=\{r_n\}\) is nowhere dense in \(E\), \(A\) is dense in \(E\), but so, in any case, is \(E-A\).

If \(M\) in VIII is not zero, then \(A\) is never identical with \(M\); if \(M_j\) is not dense in \(M\), then, as follows from the corresponding remark about VII, \(M-A\) still has at least the cardinality of the continuum.

We call (after R. Baire) the sum of a sequence of sets nowhere dense in \(M\) a \emph{set of the first category} with respect to \(M\), and a subset of \(M\) that is not of the first category a \emph{set of the second category}. We write \(M_1\), \(M_2\) for short. Every subset of an \(M_1\) is again an \(M_1\); the sum of finitely or countably many \(M_1\) is again an \(M_1\). If the whole set \(M\) is of the first category with respect to itself, then all its subsets are sets \(M_1\), and there is no \(M_2\). Conversely, if \(M\) is an \(M_2\), then \(M-M_1\) is always an \(M_2\) as well. In this notation, Theorem VIII says that in a complete space a set \(M\) that is a \(G_\delta\) and is not zero is always an \(M_2\), and that \(M-M_1\) is always an \(M_2\) and dense in \(M\).

If \(A=\gS(A_1,A_2,\ldots)\subseteqq M\) and \(M-A\) is dense in \(M\), and if, furthermore, the sets \(A_n\) are closed in \(M\), then \(A\) is an \(M_1\). For the sets \(P_n\), \(Q_n\) defined above are then \(=A_n,M-A_n\), respectively, and since \(M-A_n\supseteqq M-A\) is dense in \(M\), \(A_n\) is nowhere dense in \(M\). We can put this as follows: if \(A\) is the intersection of \(M\) with a set \(F_\sigma\) and \(M-A\) is dense in \(M\), then \(A\) is of the first category with respect to \(M\).\Fn{We shall see that the set of points of discontinuity of a function defined in \(M\) is always a set \(A=\gD(M,F_\sigma)\); if the function is only “pointwise” discontinuous, that is, if the set \(M-A\) of its points of continuity is dense in \(M\), then \(A\) is of the first category with respect to \(M\).}

A sum \(A\) of countably many \emph{closed border sets} \(A_n\) (which, as we know from \Go{en-f-253}{p. 253}, are nowhere dense) is of the first category with respect to the space \(E\); if \(E\) is complete, then \(E-A\) is dense, so \(A\) is still a border set. If the \(A_n\) are not closed, this by no means holds; even the sum of two border sets can have interior points (\Go{en-f-217}{p. 217}).

\UnitStart{K8-10}{2}{§ 10. Euclidean Spaces}{0}
\SecTitle{§ 10. Euclidean Spaces.}
In a Euclidean space \(E=E_n\), that is, in the set of complexes of real numbers \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) with distances
\[\overline{xy}=\sqrt{(x_1-y_1)^2+(x_2-y_2)^2+\ldots+(x_n-y_n)^2}\geqq 0,\]
\NFolio{329}\emph{all} the results derived so far hold. For \(E\) is a metric space, so its spherical neighborhoods satisfy axioms (A) through (D) and, when we restrict the radii to rational numbers, the first axiom of countability (E). There is a countable dense set in \(E\), so if we replace the spherical neighborhoods by equivalent ones, the second axiom of countability (F) holds. Finally, \(E\) is complete, and here compact, totally bounded, and bounded sets are the same (the identity of totally bounded sets and sets bounded in the ordinary sense rests on the possibility of dividing a cube, \Go{en-f-312}{p. 312}), so that in the \(n\)-dimensional space as in the one-dimensional one the following theorem holds:

I (Bolzano-Weierstrass theorem). \emph{Every bounded infinite set in a Euclidean space has at least one accumulation point.}

What chiefly characterizes the structure of a space is its connected subsets. Since we have already stated many theorems about connectedness, but so far know actual connected sets consisting of more than a single point only on the straight line (\Go{en-K7-9}{Chap. VII, § 9}), it is understandable that \emph{straight lines} and \emph{segments} should play an important part in Euclidean space too. What we mean by these is of course evident: if \(a=(a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n)\) and \(b=(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n)\) are two distinct points, then the \emph{straight line} they determine is the set of points \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\) that can be represented, with real \(t\), in the form
\[x_i=ta_i+(1-t)b_i\quad(i=1,2,\ldots,n),\]
and the (closed) \emph{segment} they determine, which we call simply \((a,b)\), is the set of points of that line for which \(0\leqq t\leqq 1\). For \(b=a\), let the segment \((a,a)\) consist of the single point \(a\). Every segment \((a,b)\) is connected, for it is certainly connected as a subset of its own straight line, and by our considerations on relativity (\Go{en-K7-6}{Chap. VII, § 6}) it is connected as a subset of \(E\) as well.\Fn{It is easy to see how to define straight lines and segments in Hilbert space and in spaces of functions (\Go{en-K8-5}{§ 5}) as well, and so extend the considerations in the text to them.}

It follows that every \emph{convex} set, that is, one that with two distinct points \(a,b\) also contains all points of the segment \((a,b)\), is connected, first and foremost the entire space \(E\) itself. So a closed set is never a region (except for \(E\) and the empty set), for otherwise its complement would be closed and \(E\) could be decomposed into two closed sets. Next, \NFolio{330}\emph{every spherical neighborhood (the interior of a ball) is connected}, and this observation, simple as it is, has far-reaching consequences. First we have:

II. \emph{In Euclidean space the components of a region are themselves regions; every nonvanishing region is the sum of finitely or countably many pairwise disjoint connected regions.}

For if \(x\) is a point of the region \(G\) and \(U_x\) a neighborhood \(\subseteqq G\), then \(U_x\) is itself connected, hence a subset of the component to which \(x\) belongs, so the point is an interior point of that component. The rest follows from \Go{en-K8-3}{§ 3}, III.

This theorem completely settles the structure of the regions \(G\) in the one-dimensional space \(E_1=T\), and with it that of the closed sets \(F\). If \(G\) is neither \(0\) nor \(T\), it is a sum of finitely or countably many pairwise disjoint open segments, possibly with one or two open half-lines in addition. \(F=T-G\) is the most general closed set (\(\neq 0,T\)); it is perfect if and only if no two segments of \(G\) abut at an endpoint (which would be an isolated point of \(F\)). We know examples from \Go{en-K7-8}{Chap. VII, § 8}.

If in Euclidean space we know any decomposition
\[G=G_1+G_2+\ldots\]
of the region \(G\) into pairwise disjoint connected regions \(G_n\), then these are the components of \(G\). For a connected set \(C\subseteqq G\) cannot have points in common with two of these regions, say \(G_1\) and \(G_2\), since \(\Gamma_1=G-G_1\) is itself a region and \(C=\gD(C,G_1)+\gD(C,\Gamma_1)\) would be a decomposition into two relative regions. Likewise, the decomposition \(G=G_1+\Gamma_1\) into two regions, or two relatively closed sets, shows that \(G_1\) and \(G_2\) belong to different \emph{quasi-components} (\Go{en-f-248}{p. 248}) of \(G\), so that for a region too, just as for closed compact (bounded) sets, components and quasi-components are identical.

III. \emph{If \(H\) is the boundary of the connected region \(G\), then \(G\) is a component of \(E-H\).}

For \(G+H\) is closed and \(E-(G+H)\) is a region; if its decomposition into components is \(G_1+G_2+\ldots\), then \(E-H=G+G_1+G_2+\ldots\), and \(G\) is a component of \(E-H\). A connected region is thus determined by specifying one of its points together with its boundary \(H\): it is the component of \(E-H\) containing the specified point.

\NFolio{331}The connectedness of the interior of a ball also lets us complete some earlier formulas (\Go{en-K7-2}{Chap. VII, § 2}, (5) and (11)) for the border and boundary of a sum of sets. We have:

IV. \emph{The border of a set is the sum of the borders of its components.}

In fact, let
\[A=P+Q+\ldots\]
be the decomposition of \(A\) into (finitely or infinitely many) components. As we saw then,
\[A_r\subseteqq P_r+Q_r+\ldots.\]
On the other hand, let \(p\) be a border point of \(P\); we claim that it is also a border point of \(A\). For if it were an interior point of \(A\) and \(U_p\subseteqq A\), the \emph{connected} set \(U_p\) would lie in a component of \(A\), hence in \(P\), and \(p\) would be an interior point of \(P\). Thus \(P_r\subseteqq A_r\) and
\[A_r\supseteqq P_r+Q_r+\ldots,\]
so
\[A_r=P_r+Q_r+\ldots.\]
This is the formula we claimed, from which we also get, for the interior points,
\[A_i=P_i+Q_i+\ldots.\]

If \(B\) is the complement of \(A\) (we assume \(A\) different from \(0\) and \(E\)) and \(P\) a component of \(A\), then by the last formulas, since \(B_\alpha=B+A_r\), we have
\[\gD(P,B_\alpha)=\gD(P,A_r)=P_r=P-P_i,\]
and, since \(P\) is closed in \(A\),
\[\gD(B,P_\alpha)=\gD(E-A,P_\alpha)=P_\alpha-P.\]
These two sets cannot vanish at the same time, for otherwise \(P\) would be both closed and a region, which is incompatible with \(0\subset P\subset E\). So at least one of the two sets \(B\), \(P\) must contain accumulation points of the other. If in particular \(B\) is connected (as \(P\) is), then \(B+P\) is connected too; and if we denote by \(P,\penalty300 P',\penalty300 P'',\penalty300 \ldots\) any finitely or infinitely many components of \(A\), then
\[\gS(B+P,B+P',B+P'',\ldots)=B+P+P'+P''+\ldots\]
is also connected, as a sum of connected sets with nonvanishing intersection. Thus:

V. \emph{A connected set remains connected if we add arbitrarily many components of its complement to it.}

\NFolio{332}Furthermore, if
\[G=G_1+G_2+\ldots\]
is a sum of pairwise disjoint regions (which need not be the components of \(G\)), and if we denote the complements of these regions by \(F\), \(F_n\), and their boundaries by \(H\), \(H_n\), then in place of the earlier inequality
\[H\supseteqq S=\gS(H_1,H_2,\ldots)\]
we now have the exact formula
\[H=S_\alpha.\]
For let \(x\) be a point of \(H\); a neighborhood \(U_x\) therefore contains a point of \(G\), say of \(G_1\), and since it also contains a point not belonging to \(G_1\) (\(x\)) and is \emph{connected}, it must also contain a point of the boundary \(H_1\), hence of \(S\). Thus \(x\) is an \(\alpha\)-point of \(S\), \(H\subseteqq S_\alpha\), and from \(S\subseteqq H\subseteqq S_\alpha\) it follows, by forming the \(\alpha\)-set, that \(H=S_\alpha\), since \(H\) is closed. So:

VI. \emph{The boundary of a sum of pairwise disjoint regions consists of the boundary points of the individual regions and the accumulation points of those boundary points.}

For a finite sum of regions \(G=G_1+G_2+\ldots+G_n\), we have \(H=\gS(H_1,\penalty300 H_2,\penalty300 \ldots,\penalty300 H_n)\).

For example, on the line every region \(G\) is the sum of open \emph{segments} \(G_n\) (which may also include one or two half-lines), \(H_n\) is the pair of endpoints of that segment (or the single endpoint of the half-line), and the boundary of \(G\) is the set of these endpoints and their accumulation points.

By a \emph{broken line} \((a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) we mean the sum of the segments \((a_1,\penalty300 a_2),\penalty300 (a_2,\penalty300 a_3),\penalty300 \ldots,\penalty300 (a_{m-1},\penalty300 a_m)\); such a set, too, is connected, for by \Go{en-K7-7}{Chap. VII, § 7}, II, \((a_1,a_2,a_3)\), \((a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4)\), and so on are connected in turn. \emph{A set in which any two points can be joined by a broken line contained in the set is connected.} For regions the converse also holds:

VII. \emph{In a connected region \(G\), any two points can be joined by a broken line contained in \(G\).}\Fn{Weierstrass makes this property part of the definition of a region.}

If \(a_0\) is a point of \(G\), we distinguish in \(G\) the points \(a\) that can be joined to \(a_0\) by a broken line \((a_0,\ldots,a)\) contained in \(G\) from the points \(b\) that cannot \NFolio{333}be so joined. Let the corresponding sets be \(A\) and \(B\), so \(G=A+B\). Both sets are regions. For if \(x\) is a point of \(U_a\subseteqq G\), then \((a_0,\penalty300 \ldots,\penalty300 a,\penalty300 x)\) is a broken line joining \(a_0\) to \(x\), so \(U_a\) is contained in \(A\), and \(A\) is a region. Conversely, if \(y\) is a point of \(U_b\subseteqq G\) and \(y\) were joined to \(a_0\) by \((a_0,\ldots,y)\), then \(b\) too could be joined to \(a_0\) by \((a_0,\penalty300 \ldots,\penalty300 y,\penalty300 b)\); since that cannot be, \(y\) is a point of \(B\), \(U_b\subseteqq B\), and \(B\) is a region. Now since \(A\supset 0\) (because it contains the point \(a_0\)), for a connected region we must have \(B=0\), that is, all points can be joined to \(a_0\) and hence to one another.

We give some sets whose connectedness can be proved by means of broken lines. In the plane (or in a space of more than two dimensions, but not on the straight line), the set of irrational points, or more generally any set \(E-R\) formed by removing an at most countable set \(R\), is connected. For if \(a,b\) are two points of \(E-R\), among the \(\aleph\) straight lines through \(a\) at most countably many meet a point of \(R\), so there are still \(\aleph\) such lines lying entirely in \(E-R\); two such intersecting straight lines through \(a,b\) give a broken line \((a,x,b)\) joining these points. The interior of a circle also remains connected after an at most countable set is removed. Three-dimensional space remains connected after finitely or countably many straight lines are removed; for if \(a,b\) are two points of the remaining set, among the \(\aleph\) planes through \(a,b\) at most countably many contain one of the straight lines in its entirety, so there are still \(\aleph\) planes that meet each line in at most one point, and in one of these planes we can join \(a,b\) by a broken line.

A connected set in a space of at least two dimensions remains connected after an \emph{interior} point is removed. For suppose \(A-\{a\}=P+Q\) could be decomposed into two relatively closed sets. There is a neighborhood \(U_a\) contained in \(A\); \(U_a-\{a\}\) is still connected, so it lies in one of the summands, say in \(P\); but then \(P+\{a\}\) and \(Q\) would also be closed in \(A\), since \(a\) is not an accumulation point of \(Q\). Removing two or finitely many\Fn{Even countably many, as we note without proof; indeed, a closer look reveals much more general sets whose removal does not break up a connected set.} interior points \(a,b,\ldots\) likewise does not destroy the connectedness of \(A\), since \(b\) is still an interior point of \(A-\{a\}\), and so on.

\NFolio{334}We say that the two distinct points \(x,y\) are \emph{joined} by \(C\) if \(C\) is connected and contains \(x,y\). We say that a set \(D\) \emph{not containing the points \(x,y\) themselves} \emph{separates} \(x\) and \(y\) if every set joining \(x\) and \(y\) meets \(D\) (that is, has at least one point in common with it); thus it \emph{does not separate} them if there is a set that joins the points \(x,y\) and does not meet \(D\). The points \(x,y\) are separated by \(D\) if they belong to two different components of \(E-D\), and not if they belong to the same component.

For example, on the straight line a set consisting of a single point (between them) already separates two points; in the plane it takes a straight line, a closed polygon, a circle, or the like. (If we take \(E\) to be the circumference of a circle, a set of at least two points is necessary and sufficient for separation.)

If a \emph{closed} set \(F\) does not separate the points \(x,y\), then \(x,y\) belong to a component of \(E-F\), hence to a connected region \(\subseteqq E-F\), and by VII they can be joined by a broken line \(S\) that does not meet \(F\). From the fact that \(S\) is a closed bounded set, it follows that:

VIII. \emph{If the closed sets \(F_1\supseteqq F_2\supseteqq\ldots\) separate the points \(x,y\), so does their intersection \(F=\gD(F_1,F_2,\ldots)\).}

For otherwise \(x,y\) could be joined by a broken line \(S\) that does not meet \(F\), whereas \(S\), as a connected set, must meet every \(F_n\). The closed bounded sets \(\gD(F_n,S)\) are therefore different from zero and form a descending sequence; but then by Cantor’s theorem (\Go{en-f-230}{p. 230}) their intersection \(\gD(F,S)\) too would have to be different from zero, that is, \(S\) would meet the set \(F\) after all.

Clearly this also holds for every set of closed sets \emph{well-ordered in descending order} (\Go{en-K8-4}{§ 4}).

If \(A\), \(B\) are two disjoint nonvanishing sets, then any two interior points, one from each, are separated by the boundary \(A_g\) or by the boundary \(B_g\) (\Go{en-K7-7}{Chap. VII, § 7}, VII). In particular, if \(A\), \(B\) are regions, then any two points, one from each, are separated by one of these boundaries (or by the complement \(E-(A+B)\), or by its border, that is, by the boundary of the region \(A+B\)).

For two disjoint nonvanishing sets \(A\), \(B\) that are closed in \(A+B\), neither of which therefore contains an accumulation point of the other, there is likewise a closed \NFolio{335}set that separates any point of one from any point of the other. For we can enclose \(A\) and \(B\) in two disjoint regions \(G\supseteqq A\), \(H\supseteqq B\), after which the boundary of either one or the complement \(E-(G+H)\) does what is required. Indeed, the lower distance from a point \(a\) to \(B\) is always positive; if we set \(\delta(a,B)=2\varrho_a\), and likewise \(\delta(b,A)=2\varrho_b\), then the neighborhoods \(U_a\), \(U_b\) with radii \(\varrho_a\), \(\varrho_b\) have no point in common, because
\[\overline{ab}\geqq 2\varrho_a,\quad \overline{ab}\geqq 2\varrho_b,\quad \overline{ab}\geqq\varrho_a+\varrho_b;\]
and the regions \(G=\gS_a U_a\), \(H=\gS_b U_b\) are disjoint.

If one of the sets, say \(A\), is bounded, we can arrange for the separating set to be bounded too, by adding to \(B\), before forming those regions, the exterior of a ball in whose interior \(A\) lies.

In what follows we prefer to confine ourselves to the \emph{plane}. Extending these considerations to three or more dimensions presents some considerable difficulties, because the part played in the plane by \emph{polygons} falls there to the much less simple polyhedra and polytopes. Even in the plane we shall find that the apparently most plausible assertions of “intuition” call for rather laborious proofs. Matters are drawn out somewhat if only because noncompact sets, here therefore unbounded sets, behave differently from bounded ones in many respects, and less regularly at that. A radical remedy would be to adjoin a point “at infinity,” as in function theory; but this destroys the character of a metric space, and if we then remove this difficulty by mapping stereographically onto the sphere, we lose in exchange certain advantages the plane has in elementary geometry. So we must try to put up as best we can with the “dreary infinities of homaloidal space,” as Clifford says.

\UnitStart{K8-11}{2}{§ 11. The Euclidean Plane}{0}
\SecTitle{§ 11. The Euclidean Plane.}
We have defined a broken line \(S=(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) as the sum of the closed segments \((a_0,a_1)\), \((a_1,a_2)\), \(\ldots\), \((a_{m-1},a_m)\). We set aside the case where \(S\) reduces to a single point, and may assume that the endpoints of each segment are distinct \((a_{i-1}\neq a_i)\). Any set that is a broken line at all can always be represented as such in infinitely many ways,
\[S=(a_0,a_1,\ldots,a_m)=(b_0,b_1,\ldots,b_n)=\ldots;\]
\NFolio{336}we call the least of the numbers \(m,n,\ldots\) that occur here the number of segments of \(S\). If \(S\) “does not cross itself” or, more precisely, if for each \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m-1\) the broken lines \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_i)\) and \((a_i,\penalty300 a_{i+1},\penalty300 \ldots,\penalty300 a_m)\) have only the point \(a_i\) in common, then \(S\) is called a \emph{simple} broken line or a \emph{path}, and we count the case of a single segment \(S=(a_0,a_1)\) as well. If a path with number of segments \(m\) is represented in the form \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_m)=(b_0,\penalty300 b_1,\penalty300 \ldots,\penalty300 b_m)\), then the points \(b\) are identical with the points \(a\) in the same or the reverse order. They are called the vertices, with \(a_0\), \(a_m\) in particular called the endpoints of the path, and are pairwise distinct; three consecutive vertices \(a_{i-1}\), \(a_i\), \(a_{i+1}\) do not lie on a straight line. If \(x\), \(y\) are two distinct points of a broken line \(S\), and among the broken lines \(S'\subseteqq S\) that contain \(x\), \(y\) we choose one \(W\) with the smallest number of segments, then \(W\) is a path, and there is in any case such a path with endpoints \(x\), \(y\). We can therefore also state Theorem VII of \Go{en-K8-10}{§ 10} as follows: in a connected region, any two points \(x\), \(y\) can be joined by a path \((x,\ldots,y)\).

Two paths \((a_0,\penalty300 a_1,\penalty300 \ldots,\penalty300 a_m)\) and \((a_m,\penalty300 a_{m+1},\penalty300 \ldots,\penalty300 a_{n-1},\penalty300 a_0)\) that have only their endpoints \(a_0\), \(a_m\) in common give as their sum a (simple, closed) \emph{polygon}
\[P=(a_0,a_1,\ldots,a_m,a_{m+1},\ldots,a_{n-1},a_0);\]
if for all integers we set \(a_i=a_k\) whenever \(i\equiv k\) (mod \(n\)), then we also have
\[P=(a_i,a_{i+1},\ldots,a_{i+n}).\]
We take from elementary geometry the fact that every polygon divides the plane into two connected regions \(J\) and \(A\), that is,
\[E-P=J+A\text{ or }E=J+P+A;\]
one of these regions \((J)\) is bounded and is called the \emph{interior}\Fn{This departs from our usual notation, in which we called \(P_i\) the interior of \(P\); here \(P_i=0\).} of \(P\); the other \((A)\) extends to infinity and is called the \emph{exterior} of \(P\). Moreover, every point of the polygon is an accumulation point of both \(J\) and \(A\), so the polygon is the common boundary of the two regions:
\[P=J_g=A_g.\]
We write
\[E=M+N+P\]
if we wish to leave open whether \(M=J\), \(N=A\) or, conversely, \(M=A\), \(N=J\).

\NFolio{337}If \(P\), \(P'\) are two polygons,
\[E=J+P+A=J'+P'+A',\]
and \(P\) and \(P'\) are disjoint, then \(P\), being a connected set, must lie wholly in \(J'\) or in \(A'\), and \(P'\) wholly in \(J\) or in \(A\). To treat at once all four cases that seem possible at first, we write
\[P\subseteqq M',\quad P'\subseteqq M.\]
Then
\[\begin{aligned}N&=\gD(N,M')+\gD(N,N'),\\ N'&=\gD(M,N')+\gD(N,N').\end{aligned}\]
Since \(N\) and \(N'\) are connected, each of these decompositions must have a vanishing summand, and in fact we must have
\[\gD(N,N')=0;\]
otherwise we would have \(N=N'=\gD(N,N')\) and \(N_g=N_g'\), hence \(P=P'\), although the two polygons are distinct. Thus
\[N=\gD(N,M'),\quad N'=\gD(M,N')\]
or
\[P+N\subseteqq M',\quad P'+N'\subseteqq M\]
and
\[E=P+P'+N+N'+\gD(M,M').\]
The case \(N=A\), \(N'=A'\) is ruled out, since \(\gD(A,A')\) contains all sufficiently distant points of the plane and therefore cannot vanish. This leaves the cases
\[P+J\subseteqq A',\quad P'+J'\subseteqq A,\quad E=P+P'+J+J'+\gD(A,A');\tag{1}\]
\[P+J\subseteqq J',\quad P'+A'\subseteqq A,\quad E=P+P'+J+A'+\gD(A,J');\tag{2}\]
\[P+A\subseteqq A',\quad P'+J'\subseteqq J,\quad E=P+P'+A+J'+\gD(J,A'),\tag{3}\]
in which \(P\) and \(P'\) lie outside one another, \(P\) lies inside \(P'\), or \(P'\) lies inside \(P\), respectively.

\Figs{\HF{13}\HF{14}\HF{15}}
We will also take it as evident that a polygon \(P'\) enclosing the polygon \(P\) (case (2)) can be drawn so that the distance \(\overline{PP'}\) between the two polygons (\Go{en-f-293}{p. 293}) does not exceed a prescribed positive number \(\varrho\) (\Go{en-fig-16}{Fig. 16}). If \(P\) belongs to a \NFolio{338}region \(G\) and we choose \(\varrho\) smaller than the positive minimum distance\Fn{Such a distance exists between two closed bounded sets, but obviously also when only one of the sets is bounded.} between the closed sets \(P\) and \(E-G\), then \(P'\) still lies in \(G\), so \(P'\subseteqq\gD(G,A)\). Likewise we can find a polygon enclosed by \(P\) and arbitrarily close to it.

\Figs{\HF{16}}
I. \emph{Every connected region \(G\) is divided into two connected regions by a polygon \(P\) lying in it.}

We claim, then, that in the formula
\[G=\gD(G,J)+\gD(G,P)+\gD(G,A)=J_0+P+A_0\]
the two regions \(J_0\) and \(A_0\) are connected. To begin with, neither is \(0\), since every neighborhood of a point of \(P\) contains points of \(J\) as well as of \(A\). Now let \(a\), \(b\) be two points of \(A_0\) (\Go{en-fig-17}{Fig. 17}), and join them in \(G\) by a path \(W=(a,\ldots,b)\); if it does not meet \(P\), and so lies wholly in \(A\) or \(A_0\), we already have what we want. Otherwise we draw a polygon \(P'\subseteqq A_0\) enclosing \(P\) so close to \(P\) that \(a\), \(b\) still lie outside \(P'\) (in \(A'\)). Then \(W\) meets \(P\subseteqq J'\), and hence also \(P'\). The closed set \(\gD(W,P')\) has on the path \(W\), oriented from \(a\) to \(b\)\Fn{Assign to each point \(x\) of \(W\) in the evident way the length \(l_x\) of the piece of the path \((a,\ldots,x)\), and define \(x\lessgtr y\) according as \(l_x\lessgtr l_y\).}, a first point \(u\) and a last point \(v\) \((a<u<v<b)\), just as on a straight segment (\Go{en-f-258}{p. 258}). The piece \((a,\ldots,u)\) of the path contains no point of \(P'\) except \(u\), and hence no point of \(J'\) and none of \(P+J\subseteqq J'\); it lies wholly in \(A\), and thus in \(\gD(A,G)=A_0\). The same holds for \((v,\ldots,b)\), and if we go from \(u\) to \(v\) along one half of the polygon \(P'\) instead of along the path \(W\), we have joined \(a\), \(b\) by a path lying wholly in \(A_0\). This proves the connectedness of \(A_0\), and the same holds for \(J_0\).

\Figs{\HF{17}}
\NFolio{339}We can also give Theorem I the following form:

II. \emph{If \(G\) is a connected region whose boundary \(H\) does not meet the polygon \(P\), then each of the regions \(\gD(G,J)\) and \(\gD(G,A)\) is connected if it is not zero.}

For \(P\), being a connected set, either lies wholly in \(G\), in which case I applies, or lies wholly in \(E-G\), in which case \(G=\gD(G,J)+\gD(G,A)\), so one summand is zero and the other \(=G\).

Theorem II in turn immediately implies the following:

III. \emph{If \(F\) is a closed set that does not meet the polygon \(P\), and two points \(x\), \(y\) are separated neither by \(F\) nor by \(P\), then they are not separated by \(F+P\) either.}

For \(x\), \(y\) belong to a component \(G\) of \(E-F\), and the boundary \(H\) of this component lies in \(F\) (\Go{en-f-332}{p. 332}), so it does not meet \(P\). Likewise \(x\), \(y\) belong to the same component \(M\) (\(J\) or \(A\)) of \(E-P\), so they belong to the connected region \(\gD(G,M)\subseteqq E-(F+P)\) and are not separated by \(F+P\).

By repeated application it follows that two points are not separated by \(F+P_1+P_2+\ldots+P_n\) either, if they are separated neither by the closed set \(F\) nor by any of the polygons \(P_1,\penalty300 P_2,\penalty300 \ldots,\penalty300 P_n\).

To go further, we must try to replace the polygon \(P\) of Theorem III by a second closed set. For this we approximate a bounded set by a figure bounded by polygons.

Imagine a family of parallel, equally spaced straight lines drawn in the plane, and a second family perpendicular to the first and with the same spacing, forming a square grid. By a square \(Q_1\) of the grid we mean the whole square (interior and border); let \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\) be a sum of finitely many distinct squares. We impose the following condition: if two squares meeting only at a corner (like the two marked 1 in the figure) belong to \(Q\), then at least one more square with that corner (like the one marked 2) must also belong to \(Q\). If \(Q\) does not yet satisfy this condition, we can add a finite number of further squares \(Q_{m+1},\ldots,Q_n\), each sharing a side with one already present, so that \(Q^*=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_n)\) satisfies \NFolio{340}the condition. Let us mark the squares of \(Q\) with 1 (\Go{en-fig-19}{Fig. 19}) and arrange them in rows from top to bottom, considering only those horizontal rows of squares in the plane in which there actually are squares marked 1. We leave the top row of \(Q\) unchanged. If a square in the second row meets one in the first row diagonally, we add the square in the second row adjacent to both, unless it is itself already a square marked 1 or there is already a square in the first row adjacent to both, and we mark the added squares with 2. (So we certainly add nothing of this sort if the second row is not directly below the first but a horizontal row of squares is left empty between them.) The first two rows then satisfy the condition; for if a square marked 2 meets one of the squares marked 1 diagonally, a square adjacent to both is always already present, namely the square marked 1 above 2. Besides, each square marked 2 has a square marked 1 as its left or right neighbor. We now treat the third row in the same way, taking account of the second row as already completed, then the fourth row taking account of the completed third, and so on. The figure shows the passage from \(Q\) to \(Q^*\) in the case of four rows; each newly added square marked 2 shares a side with a neighboring square marked 1 to its left or right.

\Figs{\HF{18}\HF{19}}
Now let \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\) be a sum of squares (\Go{en-fig-20}{Fig. 20}) with the required property. We claim that the border (or boundary) of \(Q\) consists of finitely many pairwise disjoint polygons. We prove this by inference from \(m\) to \(m+1\). We add (Figs. 21--27) another square \(Q_0\) and form \(Q'=\gS(Q,Q_0)\); let the borders of these figures be \(R'\), \(R\) and \(R_0=(a,\penalty300 b,\penalty300 c,\penalty300 d,\penalty300 a)\). The set \(\gD(R,R_0)\) where \(Q_0\) meets the set \(Q\) already present is either empty, in which case \(R'=R+R_0\), or nonempty, in which case it can consist of 1, 2, 3, or 4 sides of \(R_0\) (but not, for example, of a corner alone). If \(Q_0\) meets \(Q\) along one side \((a,b)\) or two adjacent sides \((a,b,c)\) or three sides \NFolio{341}\((a,\penalty300 b,\penalty300 c,\penalty300 d)\), then in passing from \(R\) to \(R'\) these parts of \(R\) are replaced by \((a,\penalty300 d,\penalty300 c,\penalty300 b)\), \((a,d,c)\), or \((a,d)\), respectively, so that one of the existing polygons is turned into another.

\Figs{\HF{20}\HFs{.87}{21}\HFs{.87}{22}\HFs{.87}{23}\HFs{.87}{24}\HFs{.87}{25}\HFs{.87}{26}\HFs{.87}{27}}
If \(Q_0\) meets \(Q\) along two opposite sides \((a,b)\), \((c,d)\), these border segments disappear from the new figure \(Q'\) and \((a,d)\) and \((b,c)\) take their place, so that either two existing polygons are turned \NFolio{342}into one or, conversely, one is turned into two. Finally, if \(Q_0\) meets \(Q\) along all four sides, then \(R'=R-R_0\); the square \(R_0\) drops out.

Now let \(A\) be any \emph{bounded} set. There is then a sum of squares \(Q\) of the kind just considered that encloses the set \(A\) in its interior \((A\subseteqq Q_i)\) and is at an arbitrarily small distance \(\overline{AQ}\) from it (\Go{en-K8-6}{§ 6}). We lay a square grid of side length \(\sigma\) over the plane, and let \(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_l\) be the grid squares that contain a point of \(A\) (as agreed, in the interior or on the border). The sum of these squares already contains every point \(a\) as an interior point, for if \(a\) lies on a side or at a corner of a square, it belongs to two or four squares and is an interior point of the corresponding rectangle or square of double side length. By adding further squares if necessary, as shown above, we get a sum of squares \(Q=\gS(Q_1,\penalty300 Q_2,\penalty300 \ldots,\penalty300 Q_m)\) that satisfies the condition on squares meeting diagonally and whose border is therefore a sum of pairwise disjoint polygons: \(Q_r=P_1+P_2+\ldots+P_n\). Each of the squares of \(Q\) either contains a point of \(A\) itself or shares a side with one that does, so for every point \(q\) there is a point \(a\) with
\[\overline{aq}\leqq\sqrt{5}\sigma<3\sigma.\]
Thus (\Go{en-f-293}{p. 293}) \(\overrightarrow{AQ}<3\sigma\) and \(\overrightarrow{QA}=0\) (since \(A\subseteqq Q\)), so \(\overline{AQ}<3\sigma\).

If \(B\) is another set with positive lower distance \(\delta(A,B)\) and we choose \(\sigma\) small enough, say \(3\sigma<\delta(A,B)\), then \(Q\) and \(B\) have no point in common. \emph{Thus, given two sets \(A\), \(B\) with positive lower distance, one of which, \(A\), is bounded, we can find a sum of squares \(Q\) that encloses \(A\) and excludes \(B\), and whose border is a sum of pairwise disjoint polygons:}
\[A\subseteqq Q_i,\quad B\subseteqq E-Q,\quad Q_r=P_1+P_2+\ldots+P_n.\]

We can now prove the theorem:

IV. \emph{If \(F_1\), \(F_2\) are two disjoint closed bounded\Fn{It is enough for one set (in the proof, \(F_1\)) to be bounded; some of the following theorems too can be generalized a little in this sense. We can go no further without using more complicated figures (ones with infinitely many segments) in place of paths and polygons.} sets, and two points are separated neither by \(F_1\) nor by \(F_2\), then they are not separated by \(F_1+F_2\) either.}

Since \(x\), \(y\) are not separated by \(F_1\), there is (\Go{en-fig-28}{Fig. 28}) a \NFolio{343}path \(W_2\) joining them that does not meet \(F_1\). We find a sum of squares \(Q\) that encloses \(F_1\) and excludes \(\gS(F_2,W_2)\):
\[F_1\subseteqq Q_i,\quad \gS(F_2,W_2)\subseteqq E-Q.\]
The points \(x\), \(y\) themselves belong to \(E-Q\). Since \(W_2\) does not meet the set \(Q\), \(x\), \(y\) are not separated by \(Q\) or by \(Q_r=P_1+P_2+\ldots+P_n\), so by III they are not separated by \(F_2+Q_r\) either. There is therefore a path \(W\) joining \(x\), \(y\) that meets neither \(F_2\) nor \(Q_r\). But it cannot meet \(F_1\) either, since it would then join a point \(x\) of \(E-Q\) to a point of \(F_1\subseteqq Q\) and would thus have to meet the boundary \(Q_g=Q_r\). Since \(W\) does not meet \(F_1+F_2\), the points are not separated by this set.

\Figs{\HF{28}}
From Theorem IV, which generalizes III, we can work back to a corresponding generalization of II:

V. \emph{Two connected regions whose boundaries are bounded and do not meet have a connected or vanishing intersection.}

Let the regions be \(G_1\), \(G_2\), with boundaries \(H_1\), \(H_2\). If \(G=\gD(G_1,G_2)\) is not zero, then any two of its points, as points of \(G_1\), are not separated by \(H_1\), and as points of \(G_2\) are not separated by \(H_2\), hence not by \(H_1+H_2\) either. They can thus be joined by a path \(W\) that meets neither \(H_1\) nor \(H_2\). This path must then lie wholly in \(G_1\), and likewise wholly in \(G_2\), so it lies wholly in \(G\); \(G\) is connected.

Conversely, IV follows just as directly from V: if two points are not separated by either \(F_1\) or \(F_2\), then they belong to a component \(G_1\) of \(E-F_1\) with boundary \(H_1\subseteqq F_1\) and to a component \(G_2\) of \(E-F_2\) with boundary \(H_2\subseteqq F_2\). Hence by V they belong to the connected region \(G=\gD(G_1,G_2)\subseteqq E-(F_1+F_2)\) and are not separated by \(F_1+F_2\).

Both theorems extend directly from two closed sets or regions to finitely many. In conjunction with \Go{en-K8-10}{§ 10}, VIII, they also allow an extension to the countable case, which we put in the following form:

VI. \emph{If two points are separated by the bounded closed set \(F\), then they are also separated by a component of \(F\).}

For if \(F=F_0\) is not connected and can therefore be decomposed into two closed summands, one of them, say \NFolio{344}\(F_1\subset F_0\), must separate the given points. If \(F_1\) is still not connected, then a closed set \(F_2\subset F_1\) again separates the points, and so on. If we have not reached a connected set \(F_\nu\) for a finite \(\nu\), then \(F_\omega=\gD(F_0,\penalty300 F_1,\penalty300 F_2,\penalty300 \ldots)\) still separates the points, and we can continue the process. By \Go{en-K8-4}{§ 4}, after at most countably many steps we reach a last set \(F_\eta\) that still separates the points but for which there is no smaller set \(F_{\eta+1}\subset F_\eta\) with the same property. Thus \(F_\eta\) is connected, and the points are separated by \(F_\eta\) or by the component \(\supseteqq F_\eta\). Incidentally, if we use the decomposition into \(\varrho\)-components (\Go{en-K8-6}{§ 6}), we can arrange for the process to stop no later than \(F_\omega\).

Example: the complement of a bounded punctiform (\Go{en-f-322}{p. 322}) set \(C\) is connected. For if we had a decomposition \(E-C=A+B\) into two relatively closed sets, then by \Go{en-f-335}{p. 335} there would be a closed set \(F\subseteqq C\) separating two points, one in \(A\) and the other in \(B\). A component of \(F\), that is, a set consisting of a single point \(c\), would then have to separate the two points, but since \(E-\{c\}\) is connected, it does not.

The following specialization of the theorems so far plays the leading role in the applications that follow.

VII. \emph{Two points belonging to different components of the bounded closed set \(H\) can be separated by a polygon \(P\) that does not meet \(H\). If, in particular, \(H\) is the boundary of the connected region \(G\), then the polygon \(P\) lies in the region \(G\).}

Let the two points be \(h_1\), \(h_2\). Since the components and quasi-components of a bounded closed set are identical (\Go{en-f-303}{p. 303}), there is a decomposition \(H=H_1+H_2\) into closed sets in which \(h_1\) belongs to \(H_1\) and \(h_2\) to \(H_2\). If we choose a sum of squares \(Q\) with
\[H_1\subseteqq Q_i,\quad H_2\subseteqq E-Q,\]
then \(h_1\), \(h_2\) are separated by \(Q_r=P_1+P_2+\ldots+P_n\), so by III one of these polygons separates them (it need not, of course, be the same for all such pairs of points). --- To prove the second part of the theorem, we note that there are points of \(G\) both inside and outside the polygon, namely in sufficiently small neighborhoods of \(h_1\) and \(h_2\). Since the region \(G\) is connected, it also has points in common with \(P\). So the polygon \(P\) meets \(G\); if it also met \(E-G\), it would, as a connected set, have to meet the boundary \(H\). Since it does not, \(P\) lies wholly in \(G\).

\NFolio{345}VIII. \emph{If the bounded boundary \(H\) of a connected region \(G\) is contained in a connected subset of \(F=E-G\), then it is itself connected.}\Fn{We recall in passing that the boundary of a region is a border set and is nowhere dense, and that a connected boundary of a region is perfect (unless it consists of a single point).}

Let \(H\subseteqq C\subseteqq F\), with \(C\) connected. If \(H\) were not connected, then by VII there would be a polygon \(P\) lying in \(G\) with points of \(H\), and thus of \(C\), both inside and outside it. So \(C\) would have to meet the polygon, yet \(C\) and \(G\) have no point in common.

Special cases of this theorem are:

IX. \emph{If \(F\) is closed and connected, and \(G_1\) is a component of \(G=E-F\) with bounded boundary \(H_1\), then \(H_1\) is connected.}

For we have \(H_1\subseteqq H\subseteqq F\subseteqq F_1\), and \(H_1\), as a subset of \(F\), is connected.\Fn{Unless the context indicates otherwise, \(F\) always denotes the complement and \(H\) the boundary of the region \(G\); likewise with indices or primes.} Cf. \Go{en-fig-29}{Fig. 29}.

\Figs{\HF{29}}
X. \emph{If \(G\) is a connected region and \(F_1\) a component of \(F=E-G\) with bounded border \(H_1\), then \(H_1\) is connected.}

To see this, let \(F=F_1+F_2+F_3+\ldots\) be the decomposition of \(F\) into its (finitely, countably, or uncountably many) components. Since a connected set remains connected when we add any number of components of its complement (\Go{en-f-331}{p. 331}), \(G_1=G+F_2+F_3+\ldots\) is connected, so by VIII \(H_1\), as a subset of the connected set \(F_1\), is itself connected.

If all the \(H_n\) are bounded and hence connected, then they are the components of \(H\), since a connected subset of \(H\) is also a subset of \(F\) and so cannot have points in common with two distinct \(F_n\) or \(H_n\). This gives in particular the theorem:

XI. \emph{If \(G\) is a connected region with bounded boundary \(H\), then this boundary has as many components as \(F=E-G\).}

We close this series of arguments with the theorem:

\NFolio{346}XII. \emph{If \(G_1\), \(G_2\) are two disjoint connected regions with boundaries \(H_1\), \(H_2\), and \(H_1\) is bounded and contained in \(H_2\), then \(H_1\) is connected.}

For \(G_2+H_1\) is connected as a set between \(G_2\) and \(G_2+H_2\), and \(H_1\subseteqq G_2+H_1\subseteqq E-G_1\), so \(H_1\) is connected. In particular, for \(H_1=H_2\), the common boundary of two disjoint connected regions is always connected.

A special role is played by those bounded closed sets \(H\) that are the common boundary of all the components of \(E-H\), so that
\[E-H=G_1+G_2+\ldots,\quad H=H_1=H_2=\ldots;\]
by XII such a set \(H\) is connected, provided \(E-H\) has at least two components.\Fn{That more than two components can occur under the stated assumptions is hard for ordinary intuition to picture; L. E. J. Brouwer has given an example.} If there are exactly two components, so that \(E-H\) falls into two connected regions with the common boundary \(H\), then \(H\) is (following A. Schoenflies) \emph{called a closed curve}; a closed curve is in any case a bounded, perfect, connected set with no interior points. The simplest closed curves are polygons (\(E-P=J+A\), \(P=J_g=A_g\)) and, by Jordan’s theorem, which we will prove below, their one-to-one continuous images.

It is easy to see that closed curves behave exactly like polygons in decomposing the plane into regions. If \(P\) is a closed curve, then the exterior of a circle containing \(P\) in its interior is connected and belongs to one of the components of \(E-P\). So we can again put \(E-P=A+J\), where \(A\) contains all sufficiently distant points of the plane and \(J\) is bounded (\(A\) the exterior, \(J\) the interior of \(P\)). For the relative positions of two disjoint closed curves, the same considerations (\Go{en-f-337}{p. 337}) apply word for word as for polygons. By V, Theorem I also holds if \(P\) is replaced by a closed curve. A set of pairwise disjoint closed curves \(P,P',\ldots\), none of which separates the others, is at most countable: for if all the curves except \(P\) lie in \(M\) (\(M=J\) or \(A\)), all except \(P'\) in \(M'\), and so on, and we again put \(E=M+P+N=M'+P'+N'=\ldots\), then \(\gD(N,N')=0\), and so on. Thus the regions \(N,N',\ldots\) are pairwise disjoint and their set is at most countable.

If \(H\) is a bounded closed \emph{border set} whose \NFolio{347}complement \(E-H=G_1+G_2\) falls into two components, then \(H=(G_1+G_2)_g=\gS(H_1,H_2)\) need not be a closed curve, but \(\mathfrak{H}=\gD(H_1,H_2)\) is one. For if we put
\[\begin{gathered}\mathfrak{G}_1=G_1+(H_1-\mathfrak{H}),\quad \mathfrak{G}_2=G_2+(H_2-\mathfrak{H}),\\ H=(H_1-\mathfrak{H})+(H_2-\mathfrak{H})+\mathfrak{H},\end{gathered}\]
then
\[\begin{aligned}E&=G_1+G_2+H=\mathfrak{G}_1+\mathfrak{G}_2+\mathfrak{H}\\ &=\mathfrak{G}_1+G_2+H_2=\mathfrak{G}_2+G_1+H_1.\end{aligned}\]
Since \(G_1+H_1=G_{1\alpha}\) is closed, \(\mathfrak{G}_2\) is a region, and so is \(\mathfrak{G}_1\); the two are disjoint. Moreover, \(G_1\subseteqq\mathfrak{G}_1\subseteqq G_{1\alpha}\), so \(\mathfrak{G}_1\) (and \(\mathfrak{G}_2\)) is connected, and \(\mathfrak{G}_{1\alpha}=G_{1\alpha}=G_1+H_1=\mathfrak{G}_1+\mathfrak{H}\), so \(\mathfrak{H}\) is the boundary of \(\mathfrak{G}_1\) (and \(\mathfrak{G}_2\)). Thus \(E-\mathfrak{H}=\mathfrak{G}_1+\mathfrak{G}_2\) falls into two components with the common boundary \(\mathfrak{H}\), and \(\mathfrak{H}\) is a closed curve.

Example: let \(H\) be the sum of the segments in the adjoining figure; \(\mathfrak{H}\) is the polygon contained in \(H\), and \(\mathfrak{G}_1\) and \(\mathfrak{G}_2\) are its exterior and interior. The segments that previously belonged to the boundary of only one region have joined that region.

\Figs{\HF{30}}
A point \(h\) of the boundary \(H\) of the connected region \(G\) is called \emph{rectilinearly accessible} from \(G\) if it can be joined to a point \(g\) of \(G\) by a path \((g,\ldots,h)\) lying in \(G\) except for the point \(h\). We can obviously then join it in the same way to any point \(g'\) of \(G\), by joining \(g'\) to \(g\) by a path and reducing the broken line \((g',\penalty300 \ldots,\penalty300 g,\penalty300 \ldots,\penalty300 h)\) to a path (\Go{en-f-336}{p. 336}). For example, all the points of a polygon or a circle are rectilinearly accessible from both \(J\) and \(A\). A straight line and a circle touching it, on the other hand, bound a region from which the point of contact is not rectilinearly accessible.

\emph{The set of rectilinearly accessible points is dense in \(H\).} For if \(h\) is any point of the boundary, then for an arbitrarily small positive \(\varrho\) there is a point \(g\) of the region with \(\overline{hg}<\varrho\). If \(h'\) is the point of the (closed) set \(H\) nearest to \(g\), then \(\overline{gh'}\leqq\overline{gh}<\varrho\), so \(\overline{hh'}\leqq\overline{hg}+\overline{gh'}<2\varrho\). Since the segment \((g,h')\) contains no point of \(H\) except \(h'\) and otherwise lies in \(G\), \(h'\) is rectilinearly accessible, and in every neighborhood of a point \(h\) there is a rectilinearly accessible point \(h'\).

We also call \(h\) simply \emph{accessible} from \(G\) if we can join it to a point \(g\) of \(G\) by a \emph{closed connected} set that, except for \(h\), \NFolio{348}lies in \(G\). The accessible points of course include the rectilinearly accessible ones, so the set of accessible points is certainly dense in \(H\) as well. The simplest example of a region boundary \(H\) whose points are not all accessible is the x-axis together with the perpendiculars drawn upward to height 1 at the points \(x=0,\penalty300 \pm 1,\penalty300 \pm\frac{1}{2},\penalty300 \pm\frac{1}{4},\penalty300 \pm\frac{1}{8},\penalty300 \ldots\). The points \(h\) of the perpendicular \((h_0,h_1)\) at \(x=0\), except for the upper endpoint \(h_1\), are not accessible from the region \(G\) bounded by \(H\) (in the upper half-plane). For if we imagine the straight line \(y=1\) drawn, infinitely many rectangles appear, and the connected set \(C\) that has \(h\) as an accumulation point and belongs to \(G\) except for \(h\) must contain interior points of infinitely many of these rectangles. So, to get from one to another, it must meet the straight line \(y=1\) at infinitely many points having \(h_1\) as an accumulation point. But since we also assumed \(C\) closed, it would have to contain the point \(h_1\) just mentioned (as well as every point of the vertical segment between \(h\) and \(h_1\)), contrary to what is required.

\Figs{\HF{31}}
By a \emph{crosscut} of the connected region \(G\) we mean a path \(W=(a,\ldots,b)\) lying in \(G\) except for its endpoints, which belong to \(F=E-G\) and thus obviously to the boundary \(H\) of the region. We denote the crosscut without its endpoints by
\[V=\gD(W,G)=W-\{a,b\}\]
and the set left after removing \(V\) by
\[G'=G-V=\gD(G,E-W);\]
it is again a region.

Obviously \(G'\) is dense in \(G\), so
\[G_\alpha'=G_\alpha=G+H=G'+H+V,\]
and hence the boundary of the new region is \(H'=H+V\); it consists of the old boundary and the crosscut.

The main question now is whether the crosscut divides \(G\) or not, that is, whether \(G'\) is not connected or is connected. We first show that \(G'\) can fall into at most two components. We can join every point \(x\) of \(G'\) to some point of \(V\) by a path \(W_x\) lying in \(G\). If we orient \(W_x\) starting at \(x\), \NFolio{349}the closed set \(\gD(W_x,W)=\gD(W_x,V)\) has a first point \(v\) on \(W_x\). Depending on whether the path \((x,\ldots,v)\) approaches the path \(W\) (also oriented, say, from \(a\) to \(b\)) from its left or its right side, we call \(x\) a point \(x_\lambda\) or \(x_\varrho\), though \(x\) may belong to both classes, depending on the choice of path \(W_x\). By replacing a piece of the path \(W\) by a nearby one (cf. the analogous remark on nearby polygons, \Go{en-f-337}{p. 337}), we can then also join two points \(x_\lambda\), \(y_\lambda\) by a path in \(G\) that does not meet \(W\) and hence lies in \(G'\). Conversely, a point \(y\) that can be joined to \(x_\lambda\) in \(G'\) is a point \(y_\lambda\). So the set \(G_\lambda\) of points \(x_\lambda\) is a component of \(G'\), and so is the set \(G_\varrho\) of points \(x_\varrho\), and \(G'=\gS(G_\lambda,G_\varrho)\). Thus either
\[G'=G_\lambda=G_\varrho\]
(if there are points \(x\) that can be joined to both the left and the right side of \(W\)), or
\[G'=G_\lambda+G_\varrho.\]
For the boundaries \(H_\lambda\), \(H_\varrho\) we have in the second case (and, for that matter, in the first as well) the formulas
\[\begin{gathered}\gS(H_\lambda,H_\varrho)=H'=H+V=\gS(H,W),\\ \gD(H_\lambda,H_\varrho)\supseteqq W,\end{gathered}\]
the second of which says that the points of the crosscut are accumulation points both of the points \(x_\lambda\) and of the points \(x_\varrho\).

\Figs{\HF{32}}
Taking the boundary \(H\) to be bounded, we show next that the first or the second case occurs according as the endpoints \(a\), \(b\) of the crosscut belong to different \emph{components} of \(H\) or to the same one.

If \(a\), \(b\) belong to different components, then by VII they can be separated by a polygon \(P\) lying in \(G\). The path \(W\), which joins a point inside \(P\) to a point outside it, must then meet \(P\), and a simple argument (from the elements of the “theory of characteristics”) shows that \(P\) joins the left side of \(W\) to the right, so that in this case \(G'=G_\lambda=G_\varrho\) is connected. For by replacing \(P\) with a nearby polygon if necessary, we can arrange that \(W\) and \(P\) have no segment in common and cross at each of their points of intersection, that is, \(W\) passes from one side of \(P\) \NFolio{350}to the other and \(P\) from one side of \(W\) to the other. The number \(n\) of points of intersection is then odd; let \(p_1,\penalty300 p_2,\penalty300 \ldots,\penalty300 p_n\) be these points, ordered along the polygon after we give it a sense of circulation. At least one of the paths \(P_{12}=(p_1,\ldots,p_2)\), \(P_{23},\ldots,P_{n1}\) thus determined on the polygon must lead from the left to the right side of \(W\) or vice versa. Otherwise, if, say, \(P_{12}\) led from \(\lambda\) to \(\lambda\), then \(P_{23}\) would lead from \(\varrho\) to \(\varrho\), \(P_{34}\) again from \(\lambda\) to \(\lambda\), finally \(P_{n1}\) from \(\lambda\) to \(\lambda\), and then \(P_{12}\) again from \(\varrho\) to \(\varrho\), which gives a contradiction. So if, for example, \(P_{12}\) leads from \(\lambda\) to \(\varrho\), then \(P_{12}\) without its endpoints is a connected set lying in \(G'\) that joins an \(x_\lambda\) to an \(x_\varrho\). If there should be only a single point of intersection \(p_1\), then \(P-\{p_1\}\) is such a set.

Conversely, if \(G'\) is connected, we can join two points \(x_\lambda\), \(x_\varrho\) chosen sufficiently near a point of \(V\) by a path in \(G'\), and also join them directly by crossing \(V\). This gives, after we discard any superfluous segments, a polygon \(P\) in \(G\) crossed once by \(W\), so that it separates the points \(a\), \(b\). There is therefore a decomposition \(H=\gD(H,J)+\gD(H,A)=H_a+H_b\) into two closed sets, with \(a\) and \(b\) in separate sets; these points thus belong to different components of \(H\).

We have therefore proved the theorem:

XIII. \emph{A connected region with bounded boundary \(H\) is divided by a crosscut \((a,\ldots,b)\) into two connected regions if the endpoints \(a\), \(b\) belong to the same component of \(H\); it remains connected if \(a\), \(b\) belong to different components of \(H\).}

Let us look a little more closely at the second case, first noting that there really are such crosscuts in a region whose boundary is not connected. If \(H=H_1+H_2\) is a splitting into two closed sets, then the set \(K\) of rectilinearly accessible points, being dense in \(H\), must have points in common with both \(H_1\) and \(H_2\) (if \(K\subseteqq H_1\), we would have \(K_\alpha\subseteqq H_1\), whereas \(K_\alpha=H\)); two such points belong to different components and can be joined by a crosscut. Now let
\[H=A+B+C+D+\ldots\]
be the decomposition of \(H\) into components, and let the crosscut \(W=(a,\ldots,b)\), whose endpoints lie on \(A\) and \(B\), turn \(G\) into the still connected region \(G'\) with boundary
\[H'=H+V=(A+V+B)+C+D+\ldots.\]
\NFolio{351}It is easy to see that the connected sets \(A+V+B=\gS(A,\penalty300 W,\penalty300 B),\penalty300 C,\penalty300 D,\penalty300 \ldots\) are the components of \(H'\).\Fn{The proof is needed only when the number of components is infinite. We recall once more that components and quasi-components coincide here.} For there is a decomposition \(H=H_a+H_b+H_c+H_d\) into closed sets containing \(A,\penalty300 B,\penalty300 C,\penalty300 D\), respectively, as subsets, and then the decomposition \(H'=\gS(H_a+H_b,W)+H_c+H_d\) shows that \(A+V+B,C,D\) belong to different components of \(H'\) and are therefore themselves components. Thus the crosscut joins two components of \(H\) into one of \(H'\), while the others remain; the number of components of \(H'\) is one less than that of \(H\).

\Figs{\HF{33}}
We call a connected region with bounded boundary\Fn{This definition is more convenient here; from the standpoint of invariance under one-to-one continuous mapping (\Go{en-K9}{Chap. IX}), a different convention is preferable for unbounded regions.} \emph{\(k\)-fold connected} if its boundary (or, by XI, its complement) has \(k\) components. If we rule out the whole plane, then by \Go{en-f-321}{p. 321} \(k\) is either a natural number or \(\aleph_0\) or \(\aleph\), the cardinality of the continuum. So for \(k>1\) we can turn a \(k\)-fold connected region \(G\) into a \((k-1)\)-fold connected region \(G'\) by a suitable crosscut \(W\) (joining two different components of the boundary \(H\)), taking, of course, \(k-1=k\) for \(k=\aleph_0\) or \(k=\aleph\). If we still have \(k-1>1\), we can use a suitable crosscut \(W'\) (whose endpoints belong to different components of \(H'\); one may also lie on the preceding crosscut \(W\)) to turn \(G'\) into a \((k-2)\)-fold connected region \(G''\), and, if possible, use another suitable crosscut \(W''\) to turn this in turn into a \((k-3)\)-fold connected region \(G'''\), and so on. If \(k\) is a natural number, we can therefore draw \(k-1\) crosscuts in succession without, as we say, cutting the region into pieces, but no more than \(k-1\), for the region \(G^{k-1}\) we now have is simply connected, and after any further crosscut it is no longer connected. If, on the other hand, \(k\) is infinite, we can draw arbitrarily many successive crosscuts \(W,\penalty300 W',\penalty300 W'',\penalty300 \ldots\) without cutting \(G\) into pieces; the regions \(G',\penalty300 G'',\penalty300 G''',\penalty300 \ldots\) that remain are still all \(k\)-fold connected. But it would be wrong to say that we can draw infinitely many crosscuts \NFolio{352}without cutting \(G\) into pieces, for the set \(\gD(G,\penalty300 G',\penalty300 G'',\penalty300 \ldots)\) finally left need not be a region, nor need it be connected.

Example: the unshaded region (\Go{en-fig-34}{Fig. 34}) inside the large square has a boundary with 4 components and is 4-fold connected; the dotted lines show three crosscuts that turn it into a simply connected region.

\Figs{\HF{34}}
A simply connected region \(G\) (that is, one with bounded connected boundary \(H\)) is cut into pieces by every crosscut\Fn{If \(H\) consists of just one point, so that \(G\) is the whole plane except for one point, then there is no crosscut in the sense used so far, that is, with two distinct endpoints; we exclude this trivial case.}; the resulting regions \(G_\lambda\), \(G_\varrho\) are likewise simply connected. Indeed, by VIII, \(H_\lambda\) is connected as a subset of the connected set \(H'=\gS(H,W)\subseteqq E-G_\lambda\).

Let \(A\) and \(B\) be two disjoint bounded closed \emph{connected} sets and let
\[G=E-(A+B)=G_0+G_1+G_2+\ldots\]
be the decomposition of the complementary region into components. For the boundaries we have \(H_n\subseteqq H=(A+B)_r\); \(H_n\) lies in \(A+B\). Now if we draw (\Go{en-fig-35}{Fig. 35}) the shortest segment \((a,b)\) between \(A\) and \(B\), it lies, except for its endpoints, in a component of \(G\), say \(G_0\), and \emph{the boundary \(H_0\) therefore meets both \(A\) and \(B\)}. We claim that only this one component \(G_0\) (which we will call the \emph{intermediate region} of \(A\) and \(B\)) has this property, while the boundaries \(H_n\) of the other \(G_n\) lie wholly in either \(A\) or \(B\). For if we draw a polygon \(P\) that, without meeting \(A+B\), separates two points of that set, then one of the sets \(A\), \(B\) lies wholly inside \(P\) and the other wholly outside it. Thus \(P\) meets the segment \((a,b)\), hence meets \(G_0\) and lies wholly in \(G_0\). Every other component \(G_n\) then lies wholly outside or wholly inside \NFolio{353}the polygon, and its boundary \(H_n\) can have points in common only with \(A\) or only with \(B\).

\Figs{\HF{35}}
The intermediate region \(G_0\) is doubly connected. For if \(G_1,G_3,\ldots\) are the \(G_n\) whose boundaries lie in \(A\), and \(G_2,G_4,\ldots\) those whose boundaries lie in \(B\), then
\[A+G_1=\gS(A,G_{1\alpha})\]
is connected, as is
\[A+G_1+G_3+\ldots=\gS(A+G_1,A+G_3,\ldots),\]
and so is \(B+G_2+G_4+\ldots\). So the sum of the last two sets, \(E-G_0\), has at most two components. By XI, \(H_0\) too has at most two components; since \(H_0\) is not connected, it has exactly two.\Fn{The other \(G_n\) are simply connected, as follows in much the same way. The small changes needed if not all the \(G_n\) exist are obvious.}

Now imagine a finite number of paths \(W_i=(a_i,\penalty300 \ldots,\penalty300 b_i)=\{a_i,\penalty300 b_i\}+V_i\) whose endpoints lie on \(A\), \(B\), while the \(V_i\) meet neither one another nor \(A+B\) \((i=1,2,\ldots)\); the pairwise disjoint \(V_i\) therefore lie in the intermediate region of \(A\) and \(B\), which we now call \(G\). We take these paths in a definite order. \(W_1\) is a crosscut of \(G\) joining two different components of the boundary, so \(G-V_1\) is simply connected. \(W_2\) is a crosscut of this region, so \(G-(V_1+V_2)\) falls into two simply connected regions. One of them contains \(V_3\), and \(W_3\) in turn cuts it into two connected regions, so that \(G-(V_1+V_2+V_3)\) falls into three simply connected regions, and so on. In general we have a decomposition into \(n\) simply connected regions (with a new meaning for \(G_1,G_2,\ldots\)):
\[G-(V_1+V_2+\ldots+V_n)=G_1+G_2+\ldots+G_n.\]
For \(n\geqq 2\), the last \(V_n\) lies in a component of the preceding decomposition and cuts it into two of the present ones, so with suitable labeling we have
\[\begin{gathered}G-(V_1+\ldots+V_{n-1})=G_1+\ldots+G_{n-2}+G_{n-1}',\\ G_{n-1}'-V_n=G_{n-1}+G_n.\end{gathered}\]
If \(H_i\) denotes the boundary of \(G_i\), then \(V_n\) is disjoint from \(H_1,\ldots,H_{n-2}\) but is a subset of \(H_{n-1}\), \(H_n\) (by the formulas for \(H_\lambda\) and \(H_\varrho\), \Go{en-f-349}{p. 349}), and \(V_n+G_{n-1}+G_n\) is a region. Dropping this particular assignment of indices, we have in general (since we can take any \(W_i\) as the last path) that \(V_i\) is contained in two boundaries \(H_k\), \(H_l\) and is disjoint from the rest, \NFolio{354}and that \(\Gamma_i=V_i+G_k+G_l\) is a region. Conversely, it follows that each boundary \(H_i\) must contain two sets \(V_p\), \(V_q\) and be disjoint from the rest. For \(H_1\) cannot be disjoint from every \(V_i\); otherwise
\[\gS(\Gamma_1,\Gamma_2,\ldots,\Gamma_n,G_2,\ldots,G_n)=V_1+V_2+\ldots+V_n+G_2+\ldots+G_n\]
would be a region, and \(G\) would thus be represented as the sum of two regions and so would not be connected. Nor can \(H_1\) contain just a single \(V_1\) and be disjoint from the others; otherwise \(V_2+\ldots+V_n+G_2+\ldots+G_n\) would again be a region and \(G-V_1\) would not be connected. So each \(H\) must contain at least two \(V\); but if one \(H\) contained more than two \(V\), then some \(V\) would have to be contained in more than two \(H\), contrary to what we have just proved. Thus each \(V\) is contained in two \(H\) and each \(H\) contains two \(V\); we can therefore evidently order the paths and the regions \emph{cyclically}, say as follows:
\[G-(V_1+V_2+\ldots+V_n)=G_{12}+G_{23}+\ldots+G_{n-1n}+G_{n1},\]
so that the boundary \(H_{ik}\) of \(G_{ik}\) contains the sets \(V_i\), \(V_k\) (or the paths \(W_i\), \(W_k\)). For \(n=3\) we can also order them as follows:
\[G-(V_1+V_2+V_3)=G_1+G_2+G_3,\]
so that \(H_i\supseteqq V_k\) (or \(H_i\supseteqq W_k\)) for \(i\neq k\). The figures show this for the case where \(A\), \(B\) are two circumferences with a bounded intermediate region (\(A\) in the interior of \(B\)).

\Figs{\HF{36}\HF{37}}
XIV. (C. Jordan’s \emph{theorem}.) \emph{The one-to-one continuous image of a circle is a closed curve.}

To avoid having to take up the arguments of this section again later, we prove this theorem here, although we do not develop the concept of continuous mapping until the next chapter and must describe it here by stating its simplest properties. We assume that a bounded point set \(C\) in the plane is put in one-to-one correspondence with a circumference \(C_0\) \NFolio{355}(a polygon could take its place), that is, to every point \(a_0\) of the circle there corresponds one and only one point \(a\) of \(C\). We require (and this is just what continuity expresses) that to every \emph{closed} subset of \(C_0\) there correspond a \emph{closed} subset of \(C\), and conversely, and to every \emph{connected} subset of \(C_0\) a \emph{connected} subset of \(C\), and conversely.\Fn{So \(C\) itself is closed and connected.} If we give the circle a definite sense of circulation, then each ordered pair \(a_0,b_0\) of distinct points determines a closed circular arc (including its endpoints) \(\overset{\frown}{a_0b_0}\), distinct from \(\overset{\frown}{b_0a_0}\); we call the corresponding closed set \(\overset{\frown}{ab}\) an \emph{arc} of \(C\). Much as on the straight line, it is easy to see that if a connected set on the circle contains \(a_0,b_0\), it must contain either the whole arc \(\overset{\frown}{a_0b_0}\) or \(\overset{\frown}{b_0a_0}\), and that this condition is also sufficient. The only closed connected sets \(\subseteqq C_0\), apart from single points and \(C_0\) itself, are the circular arcs, and the only closed connected sets \(\subseteqq C\), apart from single points and \(C\) itself, are the arcs. An \emph{open arc} without its endpoints is still connected; we denote such an arc by \(\underset{\smile}{ab}\). Since removing two distinct points \(a,b\) leaves the set \(C-\{a,b\}\) not connected, by \Go{en-f-333}{p. 333} \(a,b\) cannot be interior points of \(C\). Thus \(C\) is a \emph{border set} and is identical with the boundary \(H\) of its complementary region \(G=E-C\), and what Jordan’s theorem now asserts is that this region falls into two components with the common boundary \(C=H\).

We give here what is in substance the astonishingly simple proof of L. E. J. Brouwer. First it is clear that if the boundary \(H_1\) of a connected region \(G_1\) is a subset of \(H\) and in turn contains the arc \(\overset{\frown}{ab}\), then there are points on this arc that are rectilinearly accessible from \(G_1\). For a point \(c\) of the arc distinct from \(a,b\) is at a positive minimum distance \(\varrho\) from the complementary arc \(\overset{\frown}{ba}\). Now every neighborhood of \(c\) contains rectilinearly accessible points, so there are some that belong not to \(\overset{\frown}{ba}\) but to \(\overset{\frown}{ab}\). Thus if \(H_1\) contains two arcs \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), a point of one can be joined to a point of the other by a path lying in \(G_1\) except for its endpoints.

\((\alpha)\) \emph{Every component of \(G\) has the boundary \(H\).}

If \(G=E-H\) is itself connected, this is true. Otherwise let \(G_1\) be a component of \(G\); its boundary \(H_1\subseteqq H\) \NFolio{356}is connected by IX, and by \Go{en-K8-10}{§ 10}, III, \(G_1\) is also a component of \(E-H_1\supseteqq E-H\supset G_1\). Thus the region \(E-H_1\) has other components. Let \(G_2\) be one, with its boundary \(H_2\subseteqq H_1\subseteqq H\), again connected. So if we can show that \(H_2=H\), then \(H_1=H\) as well, and the assertion \((\alpha)\) is proved. Let \(H_2\subset H\). Then \(H_2\), since it cannot of course consist of a single point, is an arc \(\overset{\frown}{ad}\). We insert two of its points \(b,c\) and get the arcs \(\overset{\frown}{ab}\), \(\overset{\frown}{bc}\), \(\overset{\frown}{cd}\). Since the arcs \(\overset{\frown}{ab}\) and \(\overset{\frown}{cd}\) belong to \(H_1\) and \(H_2\), they can be joined by paths \(W_1\) and \(W_2\) that lie, except for their endpoints, in \(G_1\) and \(G_2\), respectively. On the other hand, these paths also lie, except for their endpoints, in the \emph{intermediate region} \(\Gamma\) of \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) and divide it into two connected regions \(\Gamma_1\), \(\Gamma_2\). Every point of \(V_1\) (\(=W_1\) minus its endpoints) is an accumulation point of both \(\Gamma_1\) and \(\Gamma_2\) and at the same time a point of \(G_1\). Thus \(G_1\) has points in common with both \(\Gamma_1\) and \(\Gamma_2\), and the same holds for \(G_2\). Since \(\Gamma_1\) has points in common with both \(G_1\) and \(G_2\), it must also meet the boundary \(H_2\), that is, the open arc \(\underset{\smile}{bc}\), and the same holds for \(\Gamma_2\). So the open arc \(\underset{\smile}{bc}\) meets the regions \(\Gamma_1\), \(\Gamma_2\), and, since it is connected, would also have to meet the boundary of \(\Gamma_1\). But this boundary lies in the sum of the sets \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), \(W_1\), \(W_2\), and so is not met by \(\underset{\smile}{bc}\). The assumption \(H_2\subset H\) has thus led to a contradiction; we have \(H_2=H\) and \(H_1=H\).

\Figs{\HF{38}}
\((\beta)\) \emph{\(G\) has at most two components.}

Suppose \(G\) has at least three components \(G_1\), \(G_2\), \(G_3\), each with the boundary \(H\). We decompose \(H\) into four arcs \(\overset{\frown}{ab}\), \(\overset{\frown}{bc}\), \(\overset{\frown}{cd}\), \(\overset{\frown}{da}\) and join \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\) by three paths \(W_1\), \(W_2\), \(W_3\) lying, except for their endpoints, in \(G_1\), \(G_2\), \(G_3\), respectively. Except for their endpoints these paths also lie in the intermediate region \(\Gamma\) of \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), and they divide it into three connected regions \(\Gamma_1\), \(\Gamma_2\), \(\Gamma_3\), in such a way that (with suitable numbering, \Go{en-f-354}{p. 354}) \(W_1\) belongs to the boundaries of \(\Gamma_2\) and \(\Gamma_3\), and so on. Then \(G_1\) has points in common with \(\Gamma_2\), \(\Gamma_3\), and \(\Gamma_1\) has points in common with \(G_2\), \(G_3\), and so on. So each of the regions \(\Gamma_1\), \(\Gamma_2\), \(\Gamma_3\) must meet \(H\), that is, one of the open arcs \(\underset{\smile}{bc}\), \(\underset{\smile}{da}\). At least one of these open arcs, say \(\underset{\smile}{bc}\), must therefore meet two regions, say \(\Gamma_1\), \(\Gamma_2\), which gives the same contradiction as before, since the open connected \NFolio{357}arc \(\underset{\smile}{bc}\) does not meet the sets \(\overset{\frown}{ab}\), \(\overset{\frown}{cd}\), \(W_1\), \(W_2\), \(W_3\) and hence does not meet the boundary of \(\Gamma_1\) (or \(\Gamma_2\)).

\Figs{\HF{39}}
\((\gamma)\) \emph{\(G\) has at least two components.}

Suppose \(G\) is connected; then so is every set between \(G\) and \(G+H=E\). We join two separate arcs of \(H\) by a path lying in \(G\) except for its endpoints,
\[W=(a,\ldots,b)=\{a,b\}+V;\]
this is a crosscut of \(G\) and divides it into two connected regions
\[G-V=G_1+G_2.\]
But \(W\) is also a crosscut in the connected region \(\Gamma=G+\underset{\smile}{ba}=E-\overset{\frown}{ab}\) and divides it into two connected regions
\[\Gamma-V=\Gamma_1+\Gamma_2,\]
from which it follows that
\[\Gamma_1+\Gamma_2=G_1+G_2+\underset{\smile}{ba}.\]
Each of the connected sets on the right is contained in one on the left, say
\[\Gamma_1=G_1+\underset{\smile}{ba},\quad \Gamma_2=G_2.\]
It follows that the points of the open arc \(\underset{\smile}{ba}\) are not accumulation points of \(G_2\); \(\underset{\smile}{ba}\) is disjoint from \(H_2\). Third, we take \(W\) as a crosscut in \(G+\underset{\smile}{ab}\) and find in the same way that the open arc \(\underset{\smile}{ab}\) is disjoint from one of the boundaries \(H_1\), \(H_2\). Thus the intersection \(\gD(H_1,H_2)\) contains no point of \(\underset{\smile}{ab}+\underset{\smile}{ba}\). Since, on the other hand,
\[\gS(H_1,H_2)=\gS(H,W),\quad \gD(H_1,H_2)\supseteqq W,\]
we have \(\gD(H_1,H_2)=W\). But by \Go{en-f-347}{p. 347} this intersection would have to be a closed curve, since \(\gS(H,W)\) is a closed border set and \(G_1\), \(G_2\) are the components of its complement; and that cannot be right, since \(E-W\) is connected. So the assumption that \(G\) is connected cannot stand, and with \((\alpha)\) \((\beta)\) \((\gamma)\) Jordan’s theorem is proved.

\Figs{\HF{40}}
We note one more point: the one-to-one continuous image \(H\) of a \emph{segment}\Fn{Or of a circular arc; but of course we cannot take it for granted that an image of a circular arc is also an arc of an image of a circle, that is, that the one-to-one continuous mapping of a circular arc can be extended to such a mapping of the whole circle. In that case the assertion in the text would follow directly from Jordan’s theorem.} has as its complement a \emph{connected} \NFolio{358}region \(G=E-H\) with the boundary \(H\). For the proof that every component of \(G\) has the boundary \(H\) goes word for word just like the proof of \((\alpha)\) above, and the same argument, with \(\overset{\frown}{ad}\) now taken to mean the whole set \(H\), also shows that \(G\) cannot have even two components.

\UnitStart{K9}{1}{Chap. IX. Mappings or Functions}{1}
\ChapNo{Ninth Chapter.}
\ChapTitle{Mappings or Functions.}
\UnitStart{K9-1}{2}{§ 1. Continuous Functions}{2}
\SecTitle{§ 1. Continuous Functions.}
We know the general formalism of functional relations between sets from \Go{en-K2-4}{Chap. II, § 4}; here we confine ourselves to \emph{single-valued} functions and their inverses. To each point \(x\) of a set \(A\) let there correspond one and only one point \(y=f(x)\), which we call the \emph{image} of \(x\); this \emph{defines a (single-valued) function \(f(x)\) in \(A\).} Let \(B\) be the set of these images; to each point \(y\) of \(B\) there correspond one or more points \(x=\varphi(y)\) of \(A\) whose image is \(y\) and which we call \emph{preimages} of \(y\); the inverse function \(\varphi(y)\) is thus in general many-valued. If \(\varphi(y)\) too is single-valued, that is, if each point \(y\) has a single preimage, each of the two functions is called one-to-one. If \(P\) is an arbitrary set \(\subseteqq A\), we call the set \(F(P)\) of the images of \emph{all} points of \(P\) the image\Fn{If necessary, we can distinguish the images of points and sets as \emph{image points} and \emph{image sets}.} of \(P\); likewise, for \(Q\subseteqq B\), let \(\Phi(Q)\) be the set of \emph{all} preimages of \emph{all} points of \(Q\), the preimage of \(Q\). We recall the formulas from that discussion:
\[\Phi(F(P))\supseteqq P,\quad F(\Phi(Q))=Q;\tag{1}\]
\[\left\{\begin{aligned}F(\gS(P_1,P_2,\ldots))&=\gS(F(P_1),F(P_2),\ldots),\\ F(\gD(P_1,P_2,\ldots))&\subseteqq\gD(F(P_1),F(P_2),\ldots),\\ \Phi(\gS(Q_1,Q_2,\ldots))&=\gS(\Phi(Q_1),\Phi(Q_2),\ldots),\\ \Phi(\gD(Q_1,Q_2,\ldots))&=\gD(\Phi(Q_1),\Phi(Q_2),\ldots)\end{aligned}\right.\tag{2}\]
Sometimes it is useful to say explicitly that \(x\) is to range over the set \(A\); we then write \(f(x|A)\) instead of \(f(x)\). If we let \(x\) range over only a subset \(A'\) of \(A\), we have picked out a \emph{restriction} \(f(x|A')\) of the whole function.

\NFolio{359}As is well known, a real function \(f(x)\) of a real variable is called \emph{continuous} at \(a\) if, for every prescribed \(\sigma>0\), we can choose \(\varrho>0\) so that \(|x-a|<\varrho\) always implies \(|f(x)-f(a)|<\sigma\). These two inequalities define the \emph{neighborhood} \(U_a\) of the point \(a\) with radius \(\varrho\) and a part of the neighborhood \(V_b\) of the point \(b=f(a)\) with radius \(\sigma\); the continuity requirement thus says that, given \(V_b\), we can choose a \(U_a\) such that the images of all points of \(U_a\) lie in \(V_b\). We take this, too, as the general definition of continuity, so that for now we need only assume that \(A\), \(B\) are topological spaces in which the neighborhood axioms hold.

\emph{Definition. The function \(y=f(x)\) is called continuous at the point \(a\) if for every neighborhood \(V_b\) of the point \(b=f(a)\) there is a neighborhood \(U_a\) of the point \(a\) whose image lies in \(V_b\): \(F(U_a)\subseteqq V_b\).}

First a point of principle: if we take \(A\), \(B\) themselves to be the spaces in which \(x\), \(y\) range, we pay no attention to any other points there may be; \(U_a\) denotes a subset of \(A\), and \(V_b\) one of \(B\). On the other hand, for example when we consider several functions, we may have to take \(A\) as a subset of a space \(E_x\) and \(B\) as a subset of the same space or of another space \(E_y\). What we are now doing then becomes a \emph{theory of relativity} with respect to \(A\) and \(B\) (\Go{en-K7-6}{Chap. VII, § 6}); by \(U_a\) we then mean a relative neighborhood, that is, the intersection of an absolute neighborhood (one lying in \(E_x\)) with \(A\), and by a closed subset of \(A\) we mean a set closed in \(A\), and so on. To state our theorems so that there is no room for misunderstanding on this score, we shall add the appropriate qualification (closed in \(A\), and so on) where it seems desirable.

At an \emph{isolated} point \(a\) of \(A\) every function is continuous, for here there is a neighborhood \(U_a=\{a\}\) consisting of \(a\) alone, whose image \(\{b\}\) lies in every \(V_b\). Thus only an accumulation point of \(A\) places a restriction on a function continuous there.

If \(A'\) is a subset of \(A\) containing the point \(a\) and the whole function \(f(x|A)\) is continuous at \(a\), then the restriction \(f(x|A')\) is also continuous at \(a\).

If \(z=g(y)\) is a function defined in \(B'\supseteqq B\), then
\[z=h(x)=g(f(x))\]
is a function defined in \(A\); we can obviously assume \(B'=B\) here, since only the restriction \(g(y|B)\) comes into play. If \NFolio{360}\(f(x)\) is continuous at \(a\) and \(g(y)\) at \(b=f(a)\), the composite function \(h(x)\) is continuous at \(a\); for to an arbitrary neighborhood \(W_c\) there corresponds a neighborhood \(V_b\), and to this a neighborhood \(U_a\), such that
\[G(V_b)\subseteqq W_c,\quad F(U_a)\subseteqq V_b,\quad H(U_a)=G(F(U_a))\subseteqq W_c.\]
In short: a continuous function of a continuous function is again a continuous function.

By (1) the continuity requirement \(F(U_a)\subseteqq V_b\) is equivalent to \(U_a\subseteqq\Phi(V_b)\); for the first formula gives
\[U_a\subseteqq\Phi(F(U_a))\subseteqq\Phi(V_b)\]
and the second gives \(F(U_a)\subseteqq F(\Phi(V_b))=V_b\). In this new form it says that the preimage of every neighborhood \(V_b\) must have the point \(a\) as an interior point, or:

I. \emph{The function \(f(x)\) is continuous at \(a\) if and only if to each subset \(Q\) of \(B\) that has the point \(b=f(a)\) as an interior point there corresponds a preimage set \(\Phi(Q)\) that has the point \(a\) as an interior point.}

Conversely, we can recast this in the following form:

II. \emph{The function \(f(x)\) is continuous at \(a\) if and only if to each subset \(P\) of \(A\) that has the point \(a\) as an \(\alpha\)-point there corresponds an image set \(F(P)\) that has the point \(b=f(a)\) as an \(\alpha\)-point.}

To prove this, we must show that the \(Q\) condition in I and the \(P\) condition in II are equivalent.

Suppose the \(Q\) condition holds, and let \(P\) be a set that has \(a\) as an \(\alpha\)-point. Put \(Q=F(P)\); by (2) we have
\[A=\Phi(B)=\Phi(Q)+\Phi(B-Q)\]
and by (1) we have \(\Phi(Q)\supseteqq P\), so \(\Phi(B-Q)\subseteqq A-P\). Now if \(b\) were not an \(\alpha\)-point of \(Q\), it would be an interior point of \(B-Q\), so \(a\) would be an interior point of \(\Phi(B-Q)\) and hence of \(A-P\), and accordingly not an \(\alpha\)-point of \(P\). Thus \(b\) is an \(\alpha\)-point of \(Q\); the \(P\) condition follows from the \(Q\) condition.

Suppose the \(P\) condition holds, and let \(Q\) be a set that has \(b\) as an interior point. Put \(P=\Phi(Q)\), so \(A-P=\Phi(B-Q)\) and again by (1), \(F(A-P)=B-Q\). Now if \(a\) were not an interior point of \(P\), it would be an \(\alpha\)-point of \(A-P\), so \(b\) would be an \(\alpha\)-point of \(B-Q\) and not an interior point of \(Q\). Thus \(a\) is an interior point of \(P\); the \(Q\) condition follows from the \(P\) condition.

We call the function \(f(x)\) simply \emph{continuous} (more precisely, continuous in \(A\)) if it is continuous at every point of \(A\); we then call \(B\) a \emph{continuous image} of \(A\). The necessary and sufficient condition for this is therefore:

\NFolio{361}by I, that the preimages of the interior points of \(Q\) be interior points of the preimage \(\Phi(Q)\), for every subset \(Q\) of \(B\), so
\[\Phi(Q_i)\subseteqq\Phi(Q)_i;\tag{3}\]

by II, that the images of the \(\alpha\)-points of \(P\) be \(\alpha\)-points of the image \(F(P)\), for every subset \(P\) of \(A\), so
\[F(P_\alpha)\subseteqq F(P)_\alpha.\tag{4}\]

This allows a more convenient formulation:

III. \emph{The function \(f(x)\) is continuous if and only if the preimage of every relative region of \(B\) is a relative region of \(A\), or the preimage of every set closed in \(B\) is a set closed in \(A\).}

For if \(f(x)\) is continuous and \(Q=Q_i\) is a region, then \(\Phi(Q)\subseteqq\Phi(Q)_i\), or \(\Phi(Q)=\Phi(Q)_i\), so \(\Phi(Q)\) too is a region. Conversely, if to every region \(Q\) there corresponds a region \(\Phi(Q)\), then for an arbitrary set \(Q\) the set \(\Phi(Q_i)\) is a region contained in \(\Phi(Q)\), so \(\Phi(Q_i)\subseteqq\Phi(Q)_i\) and \(f(x)\) is continuous. The second form of the theorem follows by taking complements, since \(\Phi(B-Q)=A-\Phi(Q)\), or from formula (4). Notice carefully: the condition does not say that a set closed in \(A\) is to have as its image a set closed in \(B\), but the other way around.

Here is an \emph{application to real functions} of Theorem III (cf. also \Go{en-K9-5}{§ 5}). Let \(f(x)\) be a \emph{real} function continuous in \(A\), let \(b\) be a real number, and let \(L\), \(M\), \(N\) be the sets of those points \(x\) of \(A\) at which \(f(x)\) is less than, equal to, or greater than \(b\) \((A=L+M+N)\). It follows from III that the sets \(M\), \(L+M\), \(M+N\) are closed in \(A\); for example, \(L+M\) is the preimage of the set of real numbers belonging to \(B=F(A)\) that are \(\leqq b\), and this set is closed in \(B\). If we take \(A\) to be the space of the points \(x\) and leave the qualification implicit, the sets just mentioned are (absolutely) closed, and their complements \(L\), \(N\), \(L+N\) are regions.\Fn{Apart from this feature of the sets involved, which depends on the continuity of \(f(x)\), what follows also holds for discontinuous functions.} A point \(a\) of \(M\), where we thus have \(f(a)=b\), is called a \emph{point of constancy} of the function if there is a neighborhood \(U_a\) throughout which \(f(x)=b\), that is, if \(a\) is an interior point of \(M\); the set of points of constancy belonging to this value of the function is the region \(M_i\). Further, \(a\) is called a \emph{maximum point} if there is a neighborhood \(U_a\) in which \(f(x)\leqq b\) but \(f(x)=b\) does not hold throughout; in particular, it is a \emph{strict maximum point} if there is a neighborhood \(U_a\) in which, for \(x\neq a\), \(f(x)<b\). The corresponding definitions hold for minima. To describe the \NFolio{362}sets of these points (belonging to the function value \(b\)), we put
\[\begin{gathered}L_1=\gD(M,L_\beta),\quad M_1=\gD(M,M_\beta),\quad N_1=\gD(M,N_\beta),\\ \begin{aligned}M&=L_1+L_2&&=M_1+M_2&&=N_1+N_2\\ &=L_0&&=M_0&&=N_0\end{aligned}\end{gathered}\]
and
\[M_{\lambda\mu\nu}=\gD(L_\lambda,M_\mu,N_\nu)\quad (\lambda,\mu,\nu=0,1,2).\]
Then we have:
\[\begin{array}{lccclc}M_{122}&\text{the}&\text{set}&\text{of}&\text{strict}&\text{maximum points,}\\ M_{112}&\Dito&\Dito&\Dito&\text{non-strict}&\Dito\\ M_{102}&\Dito&\Dito&\Dito&\text{all}&\Dito\\ M_{221}&\Dito&\Dito&\Dito&\text{strict}&\text{minimum points,}\\ M_{211}&\Dito&\Dito&\Dito&\text{non-strict}&\Dito\\ M_{201}&\Dito&\Dito&\Dito&\text{all}&\Dito\\ M_{202}&\Dito&\Dito&\Dito&\text{points of constancy\Fn{It is easy to see that this agrees with \(M_i\).},}&\\ M_{101}&\Dito&\Dito&\Dito&\text{ordinary}&\text{points,}\end{array}\]
that is, those that are neither maximum points nor minimum points nor points of constancy. In fact, the strict maximum points are those points of \(M\) that are accumulation points of \(L\) but not of \(M\) or \(N\) (and hence belong to \(L_1\), \(M_2\), \(N_2\) at the same time); the non-strict maximum points are accumulation points of \(L\) and \(M\) but not of \(N\); maximum points in general are accumulation points of \(L\) but not of \(N\); points of constancy are accumulation points of neither \(L\) nor \(N\), and ordinary points are accumulation points of both \(L\) and \(N\). (Of course, any isolated points of \(A\) that lie in \(M\) are also counted as points of constancy.) All these sets are \emph{differences of closed sets}; for the sets with index 1 are closed (in \(M\) or absolutely), and those with index 2 are relative regions of \(M\); so if, as usual, \(F\) denotes closed sets and \(G\) regions, \(M_{\lambda\mu\nu}\) is either an \(F\) or of the form \(\gD(F,G)=F-F'\). The set of all \emph{extremum points}
\[M_{102}+M_{201}=\gD(L_1,N_2)+\gD(L_2,N_1)=\gS(L_1,N_1)-\gD(L_1,N_1)\]
and still other sets that can be formed by combining the sets above are differences of closed sets as well.

All this concerned a single function value \(b\), and of course some of the sets we have defined may vanish, or all of them (if \(M=0\)). Only when there really is a maximum point \(a\) with \(f(a)=b\), so that \(M_{102}\) does not vanish, do we call \(b\) a maximum value or a maximum of the function, and correspondingly a value of constancy, a strict maximum value, and so on. \NFolio{363}Now it is easy to see that the set of maximum values of the function is \emph{at most countable} if the second axiom of countability holds in the space \(A\). For if \(b_1\) and \(b_2\) are two different maximum values, \(a_1\) and \(a_2\) two corresponding maximum points, and \(U_{a_1}\), \(U_{a_2}\) neighborhoods of these points in which \(f(x)\leqq b_1\) and \(f(x)\leqq b_2\) hold, respectively, then these neighborhoods must be different: otherwise \(a_1\) would belong to \(U_{a_2}\), so that \(b_1=f(a_1)\leqq b_2\), and at the same time we would likewise have \(b_2\leqq b_1\), and hence necessarily \(b_1=b_2\). We can therefore assign to each maximum value \(b\) a neighborhood \(U_a\) in \(A\) so that different maximum values correspond to different neighborhoods, and the set of values \(b\) is at most countable. The \emph{set of all maximum points} of \(f(x)\) is therefore a sum of at most countably many differences of closed sets (an \(F_\sigma\) in a metric space), and the same holds for strict maximum points, points of constancy, and so on. The set of ordinary points is a \(G_\delta\) if \(A\) is metric.

After this excursion, let us return to the general theory.

IV. \emph{The continuous image of a connected set is again connected. The continuous image of an arbitrary set has no more components or quasi-components than the set itself.}

If \(f(x)\) is continuous, to a decomposition \(B=Q+Q'\) into two relatively closed, nonvanishing subsets there must correspond a decomposition \(A=\Phi(Q)+\Phi(Q')=P+P'\) of the same kind; so if \(A\) is connected, that is, if no such decomposition is possible, then \(B\) too is connected. Since \(f(x)\) remains continuous if we let \(x\) range over only a subset of \(A\), to every connected set \(\subseteqq A\) there corresponds a connected set \(\subseteqq B\); a component \(P\) of \(A\) has a corresponding image \(Q=F(P)\) that lies wholly in one component of \(B\), though of course several such images may quite well belong to the same component of \(B\); thus the number of components of \(B\) is at most\Fn{It can of course be smaller, and in particular the continuous image of a set that is not connected can itself be connected; for example, when \(f(x)\) is constant and \(B\) reduces to a single point.} that of \(A\). If two points \(q\), \(q'\) of \(B\) belong to different quasi-components, so that in one of the decompositions \(B=Q+Q'\) above, \(q\) belongs to \(Q\) and \(q'\) to \(Q'\), then every preimage \(p=\varphi(q)\) belongs to \(P\) and every \(p'=\varphi(q')\) to \(P'\); \(p\) and \(p'\) belong to different quasi-components of \(A\). The image of a quasi-component of \(A\) thus lies in one quasi-component of \(B\); \(B\) has no more quasi-components than \(A\).

\NFolio{364}A special case of IV is the familiar theorem that a \emph{real} function \(f(x)\) continuous in a connected set \(A\) (for example, in an interval of real numbers) takes every value between any two of its values; for the connected set \(B\) of real numbers has this property (\Go{en-f-259}{p. 259}).

If \(f(x)\) is one-to-one and \emph{continuous in both directions} (that is, if \(f(x)\) and \(\varphi(y)\) are continuous), then to each component of \(A\) there corresponds a component of \(B\) and conversely, and likewise for each quasi-component; the two sets have the same numbers of components and quasi-components.

V. \emph{The continuous image of a set compact in itself is again compact in itself.}

Let \(A\) be compact (in the space \(A\), that is, in itself; every infinite subset of \(A\) has an accumulation point in \(A\)). If \(Q\) is an infinite subset of \(B\), we consider a single preimage \(p=\varphi(q)\) of each of its points \(q\); these form the set \(P\) in one-to-one correspondence with \(Q\), where \(Q=F(P)\). Now \(P\) has an accumulation point \(a\); this is an \(\alpha\)-point of \(P\) and of every subset \(P'\) formed by leaving out finitely many of its points. By II, \(b=f(a)\) has the same property with respect to \(Q\), so it is an accumulation point of \(Q\). (Or, using the original definition of continuity: if \(V_b\) is arbitrary and \(F(U_a)\subseteqq V_b\), then \(U_a\) contains infinitely many points of \(P\), so \(V_b\) contains infinitely many points of \(Q\).) Thus \(B\) is compact in itself.

If, for example, \(f(x)\) is a real continuous function and \(A\) is a set compact in itself (that is, closed and bounded) in Euclidean space, then \(B\) is a set of real numbers compact in itself (that is, closed and bounded), so it has a maximum and a minimum (Weierstrass).

If we now add the \emph{first axiom of countability} (\Go{en-K8-2}{Chap. VIII, § 2}) for the spaces \(A\), \(B\), the \(\alpha\)-points of a set are precisely the limits of convergent sequences of points from that set, and we can state the theorem that is sometimes used as the \emph{definition} of continuity:

VI. \emph{The function \(f(x)\) is continuous at \(a\) if and only if to every sequence of points \(a_n\) converging to \(a\) there corresponds a sequence of image points \(b_n=f(a_n)\) converging to \(b=f(a)\).}

For this limit condition implies the condition in II; on the other hand, if \(f(x)\) is continuous at \(a\) and \(\lim a_n=a\), then \(a\) is an \(\alpha\)-point of the sequence \(a_n\) and of every subsequence, so \(b\) is likewise an \(\alpha\)-point of the sequence \(b_n\) and of every subsequence, that is, \(b=\lim b_n\) (or: if \(V_b\) is an \NFolio{365}arbitrary neighborhood and \(F(U_a)\subseteqq V_b\), then almost all \(a_n\) lie in \(U_a\), so almost all \(b_n\) lie in \(V_b\)).

VII. \emph{We know a function \(f(x)\) continuous in \(A\) if we know the images of the points of a subset \(P\) dense in \(A\).}

For since \(A=P_\alpha\), we can express every point of \(A\) as the limit of a convergent sequence of points from \(P\) \((a=\lim p_n)\); then \(f(a)=\lim f(p_n)\) is uniquely determined.

For example, a continuous function of a real variable is determined by its values at the rational points.

If \(A\) and \(P\) have cardinalities \(\mathfrak{a}\), \(\mathfrak{p}\), and we consider all functions \(f(x)\) defined in \(A\) for which \(f(x)\) is an element of a set \(C\) of cardinality \(\mathfrak{c}\), the totality of these functions has cardinality \(\mathfrak{c}^{\mathfrak{a}}\), but the totality of continuous functions has only a cardinality \(\leqq\mathfrak{c}^{\mathfrak{p}}\) (after all, not every function \(f(x)\) defined in \(P\) need extend to a function continuous in \(A\); for this it is in any case necessary that \(f(x)\) be continuous in \(P\)). Thus in a space \(A\) with a countable dense subset, the set of all functions continuous in \(A\) has cardinality at most \(\mathfrak{c}^{\aleph_0}\). So the set of all real continuous functions of a real variable has only the cardinality \(\aleph^{\aleph_0}=\aleph\) (\(\aleph\) is the cardinality of the continuum), while the set of all functions (even those that can take only two values) has cardinality \(\aleph^{\aleph}=2^{\aleph}>\aleph\). Continuity is thus a restriction on functions analogous to closedness for sets.

VIII. \emph{If \(B\) is a one-to-one continuous image of the set \(A\) compact in itself, then \(A\) too is a continuous image of \(B\).}

For if \(y=f(x)\) and \(x=\varphi(y)\) are single-valued functions and \(A\) is compact, to every subset \(P\) of \(A\) that is closed, and hence compact in itself, there corresponds, by V, a subset \(Q\) of \(B\) that is compact in itself, and hence closed (cf. \Go{en-f-264}{p. 264}), so by III the function \(\varphi(y)\) is continuous.

If \(A\), \(B\) are \emph{metric} spaces, as we shall assume from now on, the condition for continuity at \(a\) is that whenever the distance \(\overline{ax_n}\) tends to zero, so does the distance \(\overline{by_n}\) between the images. If this holds for every \(a\), the function is continuous in \(A\); if it holds not only with \(a\) fixed but also with \(a\) varying, that is, if as \(\overline{a_nx_n}\) tends to zero, \(\overline{b_ny_n}\) does too, then \(f(x)\) is \emph{uniformly} continuous (see below). This is the case if we can prove a relation of the form \(\overline{by}\leqq\sigma(\overline{ax})\), where \(\sigma(\xi)\) is a \NFolio{366}positive function that tends, along with the positive variable \(\xi\), to \(0\), for example \(\sigma(\xi)=\xi,2\xi,\sqrt{\xi}\) and the like.

\KlA
\emph{Examples.} Think of \(A\), \(B\) as subsets of metric spaces \(E_x\), \(E_y\). The lower distance \(y=\delta(x,M)\) from a point \(x\) in \(A\) to an arbitrary nonvanishing set \(M\subseteqq E_x\) is a continuous function of \(x\), for by \Go{en-K8-6}{Chap. VIII, § 6}, (4), we have
\[\overline{yy'}=|y'-y|=|\delta(x',M)-\delta(x,M)|\leqq\overline{xx'}.\]
Several earlier theorems about the case of a closed compact set \(A\) now appear as special cases of V.

In Euclidean space the \emph{orthogonal projection} of a set \(A\) onto a straight line, a plane, and so on gives a continuous image of \(A\), since here too \(\overline{yy'}\leqq\overline{xx'}\). Every rectangular coordinate of the point \(x\) is a continuous function of \(x\).

If \(y=f(x)\) is continuous and \(E_y\) is an \(n\)-dimensional Euclidean space, the coordinates of \(y\) are continuous functions of \(y\), hence of \(x\); so \(y=f(x)\) represents \(n\) real continuous functions of \(x\):
\[y_1=f_1(x),\quad y_2=f_2(x),\quad \ldots,\quad y_n=f_n(x).\]

If \(y=f(x)\) is a real continuous function and \(E_x\) is an \(m\)-dimensional Euclidean space, we take \(f(x)\) as a function of the complex of real numbers \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m)\) and call
\[y=f(x_1,x_2,\ldots,x_m)\]
a continuous function of the real variables \(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_m\) defined in \(A\). If we give the variables \(x_2,\ldots,x_m\) constant values \(a_2,\ldots,a_m\), that is, if we consider a straight line \(T\) parallel to the first coordinate axis, then, if points of \(A\) lie on this line, \(f(x_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_m)\) is a continuous function of \(x_1\) defined in \(A'=\gD(A,T)\); the function is continuous in each variable \emph{separately}. Conversely, we cannot infer joint continuity from continuity in each individual variable; for the fact that \(f(x)\) always tends to \(f(a)\) when \(x\) tends to \(a\) along a straight line parallel to one of the axes of course by no means implies that the same will hold for arbitrary convergence of \(x\) to \(a\).

A continuous function \(y=f(x)\), where \(E_x\) is \(m\)-dimensional and \(E_y\) is \(n\)-dimensional, represents \(n\) real continuous functions of \(m\) real variables.

If \(E_x\) is a Hilbert space, we get continuous functions of countably infinitely many real variables \(x_1,x_2,\ldots\). But our general discussion also covers the case in which the elements of \(E_x\) are point sets or functions; if, for example, the \(x=x(t)\) are real continuous functions of the \NFolio{367}real variable \(t\) defined on the interval \(\alpha\leqq t\leqq\beta\), and if we define (\Go{en-f-289}{p. 289}) the distance \(\overline{xx'}\) as the maximum of \(|x(t)-x'(t)|\), then
\[y=f(x)=\int_\alpha^\beta x(t)dt\]
is a continuous function of \(x\). For we have
\[|y-y'|\leqq\int_\alpha^\beta|x(t)-x'(t)|dt\leqq\overline{xx'}.(\beta-\alpha),\]
so whenever \(\overline{xx'}\) tends to zero, \(\overline{yy'}\) does too.

\KlE
\emph{Uniform continuity.} If \(A\), \(B\) are metric spaces and \(y=f(x)\) is a continuous function, we can compare the neighborhoods of different points (by their radii), and thus compare continuity at different points. If \(\sigma\) is a prescribed positive number, for each \(x\) there is a neighborhood \(U_x\) of radius \(\varrho_x\) whose image lies in the neighborhood \(V_y\) of radius \(\sigma\). This radius \(\varrho_x\) gives a measure of the degree of continuity, so to speak, at the point \(x\): continuity at \(x\) is greater or less according as, for a prescribed \(\sigma\), we can choose \(\varrho_x\) larger or have to choose it smaller. If one and the same \(\varrho_x=\varrho\) suffices for all points \(x\), and this holds for every \(\sigma\), then \(f(x)\) is called \emph{uniformly continuous} in \(A\); thus for every prescribed \(\sigma>0\) we can find a \(\varrho>0\) such that \(\overline{xx'}<\varrho\) always implies \(\overline{yy'}<\sigma\), no matter which points \(x\), \(x'\) of \(A\) we choose. We have a theorem analogous to VI:

IX. \emph{The function \(f(x)\) is uniformly continuous if and only if to every sequence of pairs of points \(x_n\), \(x_n'\) whose distance tends to zero there corresponds a sequence of pairs of images \(y_n\), \(y_n'\) whose distance tends to zero.}

We need prove only that this condition is sufficient. If \(f(x)\) is not uniformly continuous, then for some \(\sigma\) there is no \(\varrho\) of the kind required above, that is, for this \(\sigma\) and every \(\varrho\) there is at least one pair of points with \(\overline{xx'}<\varrho\) whose image satisfies \(\overline{yy'}\geqq\sigma\). So for each natural number \(n\) there is a pair of points with \(\overline{x_nx_n'}<\frac{1}{n}\), \(\overline{y_ny_n'}\geqq\sigma\), and then we have \(\lim\overline{x_nx_n'}=0\) but not \(\lim\overline{y_ny_n'}=0\).

X. \emph{If \(A\) is compact in itself, then a function continuous in \(A\) is uniformly continuous.}

Take a sequence of pairs of points with \(\lim\overline{x_nx_n'}=0\). \NFolio{368}The sequence of the \(x_n\) has an accumulation point \(x\) in \(A\); for a suitable subsequence of natural numbers \(p\) we have \(\lim x_p=x\), so also \(\lim x_p'=x\). For the images we then have \(\lim y_p=\lim y_p'=y\), \(\lim\overline{y_py_p'}=0\). The sequence of the \(\overline{y_ny_n'}\) thus has a subsequence converging to zero, and since the same is true of every subsequence, \(\lim\overline{y_ny_n'}=0\); by IX, \(f(x)\) is uniformly continuous in \(A\).

For example, a function continuous in a closed interval of numbers \((\alpha\leqq x\leqq\beta)\) is uniformly continuous, which, as we know, plays a part in proving that the definite integral exists. The function \(f(x)=x^2\) in the unbounded set of real numbers and the function \(f(x)=\frac{1}{x}\) in the nonclosed interval \(0<x\leqq 1\) are continuous, but not uniformly.

We saw (VII) that a function \(f(a)\) continuous in \(A\) is determined by its values \(f(p)\) at the points of a subset \(P(P_\alpha=A)\) dense in \(A\); conversely, let us ask when a function \(f(p)\) given in \(P\) can be extended to a function \(f(a)\) continuous in \(A=P_\alpha\). For this it is \emph{necessary} that \(f(p)\) be continuous in \(P\); it is \emph{sufficient}, as we now show, that \(f(p)\) be \emph{uniformly continuous} in \(P\); moreover, this second condition too is necessary if \(A\) is compact in itself, because by X the desired function is then uniformly continuous in \(A\) and of course in every subset. To show that a uniformly continuous function in \(P\) can be extended to a continuous one in \(A\), we must assume that the space \(E_y\) in which the image points \(q=f(p)\) lie is \emph{complete}, or first enlarge it to such a space (\Go{en-f-315}{p. 315}). If \(a=\lim p_n\) is an arbitrary point of \(A\), then for an arbitrary sequence of increasing natural numbers \(\lambda_1<\lambda_2<\ldots\) we have \(\lim\overline{p_np_{\lambda_n}}=0\), and therefore, for the images, by the uniform continuity of \(f(x)\) in \(P\), we have \(\lim\overline{q_nq_{\lambda_n}}=0\). The sequence \(q_n\) is thus a fundamental sequence and by Cauchy's theorem has a limit \(b=\lim q_n\) in the complete space \(E_y\); we define this as the image of \(a\): \(b=f(a)\). That this defines only a single \(f(a)\) follows again from uniform continuity: if we also have \(a=\lim p_n'\), then \(\lim\overline{p_np_n'}=0\), hence \(\lim\overline{q_nq_n'}=0\), and so \(\lim q_n'=\lim q_n\). If \(a=p\) itself belongs to the set \(P\), then \(\lim q_n=q=f(p)\), so the new definition of \(f(a)\) agrees with the old one. We have thus defined a single-valued function \(f(a)\) in \(A\) of which \(f(p)\) is a restriction. It remains to show that \(f(a)\) is continuous, that is, that for \(\lim a_m=a\) we also have \(\lim b_m=b\). Let \(a_m=\lim_n p_{mn}\), \(b_m=\lim_n q_{mn}\). Then for each \(m\) we can specify an index \(n\) (depending on \(m\)) so that the point \(p_{mn}=p_m\) and its image \(q_{mn}=q_m\) \NFolio{369}satisfy the conditions \(\overline{a_mp_m}<\frac{1}{m}\), \(\overline{b_mq_m}<\frac{1}{m}\) at the same time. Then \(\lim\overline{a_mp_m}=\lim\overline{b_mq_m}=0\), so
\[a=\lim a_m=\lim p_m,\]
and consequently \(b=\lim q_m=\lim b_m\).

\UnitStart{K9-2}{2}{§ 2. Curves. Number of Dimensions}{0}
\SecTitle{§ 2. Curves. Number of Dimensions.}
We assume \(A\), \(B\) are point sets in Euclidean spaces \(E_x\), \(E_y\). Consider first the continuous image of a \emph{segment} \(A\), which we may take to be the interval of real numbers \(0\leqq x\leqq 1\); let \(y=f(x)\) be the continuous function, which when split into coordinates represents \(n\) real functions continuous in \(A\):
\[y_1=f_1(x),\ldots,y_n=f_n(x).\tag{1}\]
By the theorems of \Go{en-K9-1}{§ 1} the image \(B\) of the segment is a bounded, closed, connected set, which is therefore perfect if it does not consist of a single point.

Such a set is usually called a \emph{continuous curve}.\Fn{We give no definition of the concept of a curve; the sets that traditionally go by this name are so heterogeneous in nature that no reasonable collective concept covers them. It would make sense, at any rate, to call plane point sets curves only if they have no interior points; the continuous image of a segment is then in general not a curve.} But this concept takes in a host of shapes that are worlds away from the picture of a “curve” in elementary geometry. \emph{A continuous curve can contain pieces of a surface}: this is one of the most remarkable facts in set theory, and we owe its discovery to G. Peano. We show (following D. Hilbert's geometric presentation) that the single-valued continuous image of a segment can be, for example, a whole square.

Let \(B\) be a square of side length 1 (here and in what follows, by a square we mean the closed area, interior and border, and by a segment we mean a closed segment). By bisecting the sides we get four subsquares, which we number so that squares next to one another in the arrangement \(B_1\ B_2\ B_3\ B_4\) are \emph{adjacent}, that is, have a side in common. Again, by bisecting the sides we divide each \(B_i\) into four squares \(B_{ik}\) so that in the lexicographic arrangement
\[B_{11}\ B_{12}\ B_{13}\ B_{14}\quad B_{21}\ B_{22}\ B_{23}\ B_{24}\quad B_{31}\ B_{32}\ B_{33}\ B_{34}\quad B_{41}\ B_{42}\ B_{43}\ B_{44}\]
squares next to one another are adjacent; then each \(B_{ik}\) in turn \NFolio{370}into four squares \(B_{ikl}\) so that in the lexicographic arrangement of the 64 \(B_{ikl}\) squares next to one another are adjacent, and so on.

In the top row the figures show the numbering for the first two subdivisions by digits written in the squares; in the bottom row they show it for the first three subdivisions by a broken line joining the centers of the squares.

\Figs{\HF{41}\HF{42}\unskip\par\leavevmode \HF{43}\HF{44}\HF{45}}
That the prescribed numbering is always possible as the procedure continues indefinitely scarcely needs proof. If the first \(Q_1\) of the four subsquares of a square \(Q\) is prescribed, there are still two possible numberings, with \(Q_4\) either in the same horizontal or in the same vertical row as \(Q_1\); if this is to make the connection to a given neighboring square \(R\), only one of these two numberings is permissible, and it determines \(R_1\) as well. (In the figures \(R\) lies to the right of \(Q\); otherwise, imagine them turned accordingly.) So for \(B_1\), \(B_{11}\), \(B_{111}\), \(\ldots\) we have a choice among four each time, and then for \(B_{44}\), \(B_{444}\), \(\ldots\) a choice between two possible cases; the first squares can be chosen at the lower left and the last at the lower right.

\Figs{\HF{46}}
\NFolio{371}We divide the segment \(A\) into four equal subsegments \(A_1\ A_2\ A_3\ A_4\), which we simply let follow one another from left to right, and likewise divide each \(A_i\) from left to right into \(A_{i1}\ A_{i2}\ A_{i3}\ A_{i4}\), and so on.

Now let \(x\) be a point of \(A\), first one that is not a division point (\(x\) is thus not a dyadic rational number between 0 and 1). Then \(x\) belongs to a definite segment \(A_i\), then to a definite \(A_{ik}\), then to a definite \(A_{ikl}\), and so on; thus \(x\) determines a certain sequence of numbers \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\) from the digits 1, 2, 3, 4 such that
\[\{x\}=\gD(A_i,A_{ik},A_{ikl},\ldots);\]
for these segments, since their lengths tend to 0, have only the one point \(x\) in common. The corresponding squares \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) form a descending sequence of bounded closed sets, so by Cantor's theorem (\Go{en-f-230}{p. 230}, cf. also \Go{en-f-318}{p. 318}) they have one point \(y\) in common, and only one, since their sides tend to 0:
\[\{y\}=\gD(B_i,B_{ik},B_{ikl},\ldots).\]
We define this point as the image of \(x\), \(y=f(x)\).

If \(x\) is a division point (thus dyadic rational, excluding 0 and 1, for which the preceding argument applies), then from a certain subdivision on it belongs to two adjacent segments; for example, the point \(\frac{3}{16}\) belongs to
\[A_1,\quad A_{13}\ A_{14},\quad A_{134}\ A_{141},\quad A_{1344}\ A_{1411},\quad A_{13444}\ A_{14111},\ldots.\]
It then gives two such sequences of numbers \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\), one ending in all fours, the other in all ones. Even so, the prescription above gives only one point \(y\) here too, for the squares in the corresponding pairs are adjacent and so form rectangles, which again occur in a descending sequence and, because their sides tend to 0, have a single point of intersection. Thus the function \(y=f(x)\) is single-valued.

Here \(y\) ranges over the entire square, for, conversely, every point \(y\) determines at least one sequence \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) of squares containing it, and hence an \(x=\varphi(y)\). This inverse function, however, is many-valued, since adjacent squares do not always correspond to adjacent segments. A closer look shows, quite simply, that \(\varphi(y)\) can have one, two, or four values.

The function \(y=f(x)\) is \emph{continuous}: we show that as \(\overline{xx'}\) tends to zero, so does \(\overline{yy'}\). Assume already that \(\overline{xx'}<\frac{1}{4}\), and choose the natural number \(n\) so that \(\frac{1}{4^n}>\overline{xx'}\geqq\frac{1}{4^{n+1}}\). At the \(n\)th subdivision the subsegments have length \(\frac{1}{4^n}\), so the segment \((x,x')\) can have points in common with at most two such (adjacent) subsegments, \NFolio{372}and its image with at most two adjacent subsquares of side length \(\frac{1}{2^n}\). Consequently \(\overline{yy'}\) is at most the length of the diagonal of a rectangle formed from two such squares, \(\overline{yy'}\leqq\frac{\sqrt{5}}{2^n}\), so
\[\overline{yy'}^2\leqq\frac{5}{4^n}=\frac{20}{4^{n+1}}\leqq 20\cdot\overline{xx'}.\]

This shows that the square can be a continuous image of the segment; if we interpret \(x\) as time, a point moving continuously can trace a path that fills an entire area.\Fn{If we project the square onto one of its sides, we get a motion that traces a segment but passes through each of its points \(\aleph\) times (\(\aleph\) is the cardinality of the continuum).}

We can vary this argument by dividing the sides of the square into 3 or more parts instead of 2 (division into an odd number of parts even leads to a relatively simple arithmetic representation of the function \(f(x)\), which we shall not go into); it is also evident that we can put the three- or higher-dimensional \emph{cube} in place of the square.

Things are quite different if we assume that \(B\) is a \emph{one-to-one}, continuous image of the segment \(A\).\Fn{For the functions (1) one must then require that the equations \(f_1(x')=f_1(x),\ldots,f_n(x')=f_n(x)\) all hold together only for \(x'=x\).} By \Go{en-K9-1}{§ 1}, VIII, \(A\) is then also a continuous image of \(B\); to every connected subset of either set there corresponds a connected subset of the other. Since \(A\) ceases to be connected when we remove a point (other than one of its two endpoints), the same holds for \(B\); this set, considered as a set in a space of at least two dimensions, therefore has no interior points (\Go{en-f-333}{p. 333}). It is called an \emph{unclosed Jordan curve} or a \emph{Jordan arc}; any two such arcs are single-valued continuous images of one another.

The one-to-one continuous image \(B\) of a polygon or \emph{circle}\Fn{The equations of the preceding note may then hold together only for \(x'=x\) and, in addition, for the endpoints \(x=0\), \(x'=1\) of the interval. It is then clear how to extend the functions \(f_1(x),\ldots,f_n(x)\) as \emph{periodic} functions (with period 1) for all real \(x\); they must be continuous everywhere and jointly one-to-one for \(0\leqq x<1\).} \(A\) is called a \emph{closed Jordan curve}; here too \(A\) is a continuous image of \(B\), and \(B\) is bounded. \(B\) cannot be a linear set, for it would then cease to be connected on the removal of just \emph{one} suitable point (lying between two others); \NFolio{373}it therefore belongs to an \(E_n\) \((n\geqq 2)\). Since \(B\) ceases to be connected on the removal of two points, it has no interior points. To every closed and every connected subset of \(A\) there corresponds a like subset of \(B\) and conversely, and so the assumptions on which we based the proof of Jordan's theorem in the plane (\Go{en-f-354}{p. 354}) are met. \emph{Thus for a closed Jordan curve \(B\) lying in the plane \(E\), the set \(E-B\) breaks up into two connected regions whose common boundary is \(B\).}

For a Jordan arc \(B\), \(E-B\) is a connected region with boundary \(B\).

We emphasize that not every closed curve is a Jordan curve. The broken line shown in the figure below,
\[S=(a_0,a_1,a_2,a_3,a_4,b_1,c_1,c_2,b_2,b_3,c_3,c_4,b_4,\ldots),\]
consisting of countably infinitely many segments whose endpoints have the rectangular coordinates
\[\begin{array}{lccccccc}\text{Point:}&a_0&a_1&a_2&a_3&a_4&b_n&c_n\\ \text{Abscissa:}&0&0&0&2&2&\frac{1}{n}&\frac{1}{n}\\ \text{Ordinate:}&0&1&2&2&0&0&1,\end{array}\]
is a closed curve; the interior region is the upper half of the interior of the square \(a_0\ a_2\ a_3\ a_4\) together with the rectangular tongues attached below (such as \(c_2\ b_2\ b_3\ c_3\)), the exterior region is the exterior of the square with the tongues reaching up (such as \(b_1\ c_1\ c_2\ b_2\)), and every point of \(S\) is a boundary point of both regions. But \(S\) is not a Jordan curve, since it remains connected after we remove the two points \(a_0\), \(a_1\) or, more generally, arbitrarily many points of the segment \(T=(a_0,a_1)\). For \(S-T\), the broken line \((a_1,a_2,\ldots)\) without the point \(a_1\), is still connected and has the points of \(T\) as accumulation points, so \((S-T)_\alpha=S\) and every set between \(S-T\) and \(S\) is connected.\Fn{This is related to the fact that the points of the segment \(T\), apart from \(a_1\), are not accessible from the interior region (\Go{en-f-347}{p. 347}). A. Schoenflies proved, though with a somewhat more narrowly defined notion of accessibility, that a closed curve is a Jordan curve if and only if all its points are accessible from both the interior and the exterior regions.}

\Figs{\HF{47}}
\NFolio{374}If we vary the example by giving \(c_n\) the coordinates \(\frac{1}{n}\), \(\frac{1}{n}\), then \(S\) becomes a Jordan curve that we can (by replacing \((b_1,\penalty300 c_1,\penalty300 c_2,\penalty300 b_2)\) with \((b_1,b_2)\), and so on) map one-to-one and continuously onto the square \((a_0,\penalty300 a_2,\penalty300 a_3,\penalty300 a_4,\penalty300 a_0)\).

\Figs{\HF{48}\HF{49}}
\emph{There are Jordan curves and arcs that have positive plane measure.}\Fn{It goes without saying that a Jordan curve bounds an interior region of positive plane measure; the point here is that the curve itself, though it has no interior points, can have positive plane measure.} We show this by passing an arc through the punctiform set constructed on \Go{en-f-326}{p. 326} (\Go{en-fig-12}{Fig. 12}), which, as we know, can be given positive plane measure. In the square \(B\) we place four squares leaving a cross free, which we now denote (in the order lower left, upper left, lower right, upper right) by \(B_1\), \(B_3\), \(B_5\), \(B_7\); if we now join the upper right vertex of each square to the lower left vertex of the next, we get three segments \(B_2\), \(B_4\), \(B_6\) that, apart from their endpoints, run in the cross-shaped region.\Fn{By segments we mean closed segments, and by squares, closed square areas.} To continue the procedure, we agree that \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) are to run through the digits \NFolio{375}1, 3, 5, 7, \(t\) through the digits 2, 4, 6, and finally \(i,\penalty300 k,\penalty300 l,\penalty300 \ldots\) through all the digits \(1,\penalty300 2,\penalty300 \ldots,\penalty300 7\). In each square \(B_p\) we place four smaller squares \(B_{pq}\), leaving the central cross free, together with the three joining segments \(B_{pt}\), and in each square \(B_{pq}\) four squares \(B_{pqr}\) with the three joining segments \(B_{pqt}\), and so on. We also divide each segment \(B_t\) into seven equal subsegments \(B_{tk}\), which we label \(B_{t1},\penalty300 B_{t2},\penalty300 \ldots,\penalty300 B_{t7}\), counting from the point of intersection with \(B_{t-1}\) toward the point of intersection with \(B_{t+1}\); in the same way we divide each segment \(B_{pt}\) and \(B_{tk}\) into seven segments \(B_{ptl}\) and \(B_{tkl}\), and so on. The intersection
\[Y=\gD(\gS B_i,\gS B_{ik},\gS B_{ikl},\ldots),\]
which comprises the punctiform perfect set
\[\gD(\sum B_p,\sum B_{pq},\sum B_{pqr},\ldots),\]
is then a Jordan arc. To map it onto the unit segment \(A\), we divide the latter into seven equal subsegments \(A_i\) (from left to right: \(A_1,\ldots,A_7\)), each of these again into seven subsegments \(A_{ik}\), and so on. Now observe: the sets \(B_i\) are pairwise disjoint, except that any two that are lexicographically adjacent (\(B_i\) and \(B_{i+1}\)) have exactly one point in common; likewise the sets \(B_{ik}\), except for two that are lexicographically adjacent (\(B_{ik}\) and \(B_{i(k+1)}\) or \(B_{i7}\) and \(B_{(i+1)1}\)), and so on. If we denote the length of the diagonal of the square \(B\) by \(\frac{\delta}{2}\), then the widths of the sets \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) are less than \(\frac{\delta}{2},\penalty300 \frac{\delta}{2^2},\penalty300 \frac{\delta}{2^3},\penalty300 \ldots\). Accordingly, if we assign to the intersection point \(x\) of a sequence \(A_i,\penalty300 A_{ik},\penalty300 A_{ikl},\penalty300 \ldots\) the intersection point \(y\) of the sequence \(B_i,\penalty300 B_{ik},\penalty300 B_{ikl},\penalty300 \ldots\) as its image, this relation is one-to-one, even for points that belong to two such lexicographically adjacent sequences of sets (for example, the lower left vertex of the square \(B_3\) belongs to the sequences of sets \(B_2,\penalty300 B_{27},\penalty300 B_{277},\penalty300 \ldots\) and \(B_3,\penalty300 B_{31},\penalty300 B_{311},\penalty300 \ldots\), so it corresponds to the left endpoint of the segment \(A_3\)). Finally the function \(y=f(x)\) is continuous; for if \(\frac{1}{7^n}>\overline{xx'}\geqq\frac{1}{7^{n+1}}\), then \(y,y'\) belong to one or two adjacent sets \(B_{ikl}\ldots\) with \(n\) digits, and their distance is at most the sum of the widths of two such sets, so \(\overline{yy'}<\frac{2\delta}{2^n}\) and
\[\overline{yy'}^3<\frac{8\delta^3}{8^n}<56\delta^3\overline{xx'}.\]

\Figs{\HF{50}\HF{51}}
To see Jordan's theorem in its proper light, we note that if \emph{two entire planes \(E_x\), \(E_y\) are single-valued continuous images of one another}, then for this mapping Jordan's theorem and a good deal more are a \NFolio{376}matter of course. Every closed set in either plane corresponds to a closed set in the other,\Fn{That a closed set \(\subseteqq E_x\) corresponds to a closed set \(\subseteqq E_y\) follows from the continuity of the function \(\varphi(y)\) by \Go{en-K9-1}{§ 1}, III; from the continuity of \(f(x)\) it would follow, by \Go{en-K9-1}{§ 1}, V, only for bounded closed sets.} and every region in either to a region in the other; connectedness and the number of components are unchanged. The image of a \(k\)-fold connected region is another such region, the image of a closed curve is again a closed curve, and the like. All this applies likewise to a one-to-one mapping between arbitrary Euclidean spaces that is continuous in both directions.

It is much harder to prove theorems of the following kind: the one-to-one continuous image of a set \(A\) of a certain kind is a set \(B\) of a certain kind. Here we assume only a one-to-one function \(f(x)\) continuous in \(A\) itself (not in the whole plane \(E_x\)), and we may have the further problem of proving that the inverse function \(\varphi(y)\) is continuous too (cf. the theorem in \Go{en-K9-1}{§ 1}, VIII and Theorem II in this section). Jordan's theorem is of this kind: it takes as given only a one-to-one function continuous on the circle. And the theorems above on the invariance of regions, of \(k\)-fold connected regions,\Fn{For unbounded regions, special conventions have to be made here.} of closed curves, and so on, become theorems of the same kind if it is just these sets themselves, not the whole plane, that we map one-to-one and continuously. The study of those properties and relations of point sets that remain invariant under a one-to-one mapping continuous (in both directions) usually goes by the name \emph{Analysis situs}; if we assign the same \emph{geometric type} to sets that are single-valued continuous images of one another, just as we assign the same order type to similarly ordered sets, then Analysis situs is the theory of geometric types, and it falls to this theory to enumerate and classify them, and so on. But in our opinion the theory is still nowhere near the simplicity and completeness one would wish for; we cannot go very far into it here, and we shall prove only some of the invariance assertions made above, which will give us occasion to apply Jordan's theorem.

The most important of these applications is the proof of the \emph{invariance of the number of dimensions} under a one-to-one mapping \NFolio{377}continuous in both directions. We first recall that a straight line, a plane, space, a segment, a square, a cube, and so on have the same cardinality \(\aleph\) (that of the continuum), so they can be mapped one-to-one onto one another. In \Go{en-K3-5}{Chap. III, § 5} we gave such a mapping (due in principle to G. Cantor) of the square \((0<x,y\leqq 1)\) onto the segment \((0<z\leqq 1)\) by means of the formulas
\[\begin{aligned}z&=[c_1,c_2,c_3,c_4,\ldots]=\left(\frac{1}{2}\right)^{c_1}+\left(\frac{1}{2}\right)^{c_1+c_2}+\left(\frac{1}{2}\right)^{c_1+c_2+c_3}+\ldots,\\ x&=[c_1,c_3,c_5,\ldots],\quad y=[c_2,c_4,c_6,\ldots].\end{aligned}\]
But these functions \(x=f(z)\), \(y=g(z)\), \(z=\varphi(x,y)\) are by no means continuous. For example, for \(z_0=\frac{1}{2}=[2,\penalty300 1,\penalty300 1,\penalty300 1,\penalty300 \ldots]\) we get \(x_0=\frac{1}{2}\), \(y_0=1\). For \(z>\frac{1}{2}\), \(z=[1,\penalty300 c_2,\penalty300 c_3,\penalty300 \ldots]\), we get \(x=[1,\penalty300 c_3,\penalty300 c_5,\penalty300 \ldots]\), \(y=[c_2,\penalty300 c_4,\penalty300 c_6,\penalty300 \ldots]\). If we now let \(z\) decrease to \(\frac{1}{2}\), then \(c_2\) grows beyond all bounds, while \(c_3,c_4,\ldots\) can vary quite arbitrarily; as this happens \(y\) tends to 0, while \(x\) can oscillate arbitrarily between \(\frac{1}{2}\) (excluded) and 1 (included), so both functions are discontinuous at \(z=\frac{1}{2}\). Much the same happens in every interval for \(z\), no matter how small, and holds for the inverse function \(z=\varphi(x,y)\) as well.

On the other hand, Peano's curve shows that the square can even be a single-valued continuous image of the segment; but here the inverse function was not single-valued. Cantor's mapping and Peano's together suggest that the concept of dimension, now shaken, will recover if we require a one-to-one mapping continuous in both directions. We state this conjecture more precisely in the following theorem on the \emph{invariance of the number of dimensions}:

I. \emph{Let the set \(A\) belong to an \(m\)-dimensional Euclidean space and the set \(B\) to an \(n\)-dimensional one \((n>m)\), and let \(B\) have interior points. If \(A\) and \(B\) are then mapped one-to-one onto one another, \(A\) is in any case not a continuous image of \(B\).}

The means at our disposal allow us to prove the theorem only in the lowest cases \(m=1\) and \(m=2\).

For \(m=1\), \(A\) is a linear set, or a set of real numbers. Let \(b\), \(b_1\), \(b_2\) be three interior points of \(B\), and \(a\), \(a_1\), \(a_2\) their images; let their order by size be \(a_1<a<a_2\). The set \(B-\{b\}\) is still connected, but the set \(A-\{a\}\) is not, so \(A\) cannot be a continuous image of \(B\).

For \(m=2\), \(A\) is a plane set. Consider an interior point of \(B\) and a neighborhood of it contained in \(B\); by confining ourselves to this neighborhood, we may \NFolio{378}take \(B\) itself to be the interior of a ball of three or more dimensions. By cutting \(B\), say, with a family of parallel planes, we can specify \emph{uncountably} many circles \(Q,\penalty300 Q_1,\penalty300 Q_2,\penalty300 \ldots\) lying in \(B\) and not meeting one another. If \(A\) were a continuous image of \(B\), their images \(P,\penalty300 P_1,\penalty300 P_2,\penalty300 \ldots\) would be uncountably many pairwise disjoint Jordan curves in a plane. It is impossible for none of them to separate the others (\Go{en-f-346}{p. 346}); suppose, then, that \(P_1\) lies in the interior and \(P_2\) in the exterior of \(P\). The set \(B-Q\) is obviously still connected, but the set \(A-P\) is not, for it breaks up into two nonvanishing relative regions \(A_1\) (the set of its points in the interior of \(P\)) and \(A_2\) (the set of its points in the exterior of \(P\)). So \(A\) cannot be a continuous image of \(B\).

Extending this proof to \(m>2\) would depend on extending Jordan's theorem to \(m\)-dimensional space. On this point we refer the reader to the papers of L. E. J. Brouwer.

A slight modification of Peano's mapping shows that under the assumptions of I, \(B\) can quite well be a continuous image of \(A\). If for each point \(b\) of the square we keep only a single one of its preimages \(a=\varphi(b)\), then the square \(B\) becomes a continuous one-to-one image of a certain linear point set \(A'\).

If, under the assumptions of I, \(A\) is closed and bounded, then \(B\) cannot be a continuous image of \(A\) either, for otherwise by \Go{en-K9-1}{§ 1}, VIII \(A\) would also be a continuous image of \(B\). Thus in a one-to-one mapping of the segment onto the square (both taken to be closed), neither set is a continuous image of the other.

To take another step in the theory of mappings of plane point sets, consider a closed \emph{disk} with center \(a\) and radius \(\tau\), mapped one-to-one and continuously onto a plane point set. Let \(P_\varrho\) be the \emph{circle} with center \(a\) and radius \(\varrho\leqq\tau\); its image is a Jordan curve \(Q_\varrho=F(P_\varrho)\) which, by continuity, runs arbitrarily close to the image point \(b=f(a)\) for sufficiently small \(\varrho\). We conclude that \(Q_\tau\) lies outside (in the exterior region of) \(Q_\varrho\) for sufficiently small \(\varrho<\delta\).\Fn{Draw a small circle with center \(b\) outside which \(Q_\tau\) lies; \(Q_\varrho\), however, eventually lies inside this circle.} On the other hand, for \(\varrho<\sigma<\tau\), \(Q_\sigma\) and \(Q_\tau\) cannot be separated by \(Q_\varrho\); for \(P_\sigma\) and \(P_\tau\) can be joined by a connected set (say a piece of a radius) that does not meet \(P_\varrho\), and the same holds for their images. Thus \(Q_\sigma\) and \(Q_\tau\) lie on the same side of \(Q_\varrho\), both outside or both inside; \NFolio{379}for \(\varrho<\sigma<\delta\), then, \(Q_\sigma\) also lies outside \(Q_\varrho\). For the same reason \(b\) and \(Q_\varrho\) lie on the same side of \(Q_\sigma\). Now if \(b\) lay outside all those Jordan curves, \(Q_\varrho\) too would lie outside \(Q_\sigma\), and we would have uncountably many Jordan curves, each lying outside the others; since this cannot happen (\Go{en-f-346}{p. 346}), \emph{there must be at least one \(Q_\varrho\) with \(b\) in its interior.} If we replace \(\tau\) by a smaller value in this argument, we see that there are such \(Q_\varrho\) with arbitrarily small \(\varrho\).

After this preliminary argument we show that the \emph{interior} points of such a disk are mapped to \emph{interior} points of the image set. With a slight change of notation, let \(A=P+M\) be a disk, \(P\) the circle bounding it, and \(M\) its interior; from it, by a one-to-one function \(f(x)\) continuous in \(A\), let us form the plane point sets
\[B=F(A),\quad Q=F(P),\quad N=F(M);\quad B=Q+N.\]

The set \(B\) is bounded and closed, and its border \(B_r\) is the boundary of the region \(E-B=G+G'+\ldots\), whose components we have thus made explicit; if their boundaries are denoted by \(H,H',\ldots\) and we put \(S=\gS(H,H',\ldots)\), then (\Go{en-f-332}{p. 332}) \(B_r=S_\alpha\). We first show that \(N\) and \(H\) have no point in common. If \(b=f(a)\) were such a point, so that \(a\) is a point of \(M\), consider a closed disk contained in \(M\) with center \(a\), and the concentric circles \(P_\varrho\) that lie in it; by the argument just given, their images include a Jordan curve \(Q_\varrho\) lying in \(N\), running arbitrarily close to \(b\), and containing \(b\) in its interior. Since \(b\) is an accumulation point of the connected region \(G\), and we can choose \(\varrho\) so small that \(G\) no longer lies within \(Q_\varrho\) although there are certainly points of \(G\) within \(Q_\varrho\), the region \(G\) would have to meet the curve \(Q_\varrho\), a contradiction since \(Q_\varrho\subseteqq N\subseteqq B\). Thus \(H\) and \(N\) have no point in common, and since \(H\) belongs to the border of \(B=Q+N\), we have \(H\subseteqq Q\). The same holds for \(H',H'',\ldots\), so we have \(S\subseteqq Q\), \(S_\alpha\subseteqq Q\) (\(Q\) is closed), \(B_r\subseteqq Q\), and \(B_i\supseteqq N\): the points of \(N\), or the image points of the interior of the disk, are interior points of the image \(B\).

\Figs{\HF{52}}
This gives at once:

II. (E. Jürgens's theorem.) \emph{If the plane point set \(B\) is a one-to-one continuous image of the plane region \(A\), then \(B\) too is a region and \(A\) is a continuous image of \(B\).}

\NFolio{380}For if we surround an arbitrary point \(a\) of \(A\) with a closed disk \(A'\subseteqq A\), its image point \(b\) is an interior point of \(B'\), hence of \(B\) as well. Since to every relative region of \(A\) (that is, every region \(\subseteqq A\)) there now also corresponds a relative region of \(B\), by \Go{en-K9-1}{§ 1}, III \(A\) too is a continuous image of \(B\).

From this it is easy to establish the invariance of certain other figures, for example: \emph{a Jordan curve and its interior, under a one-to-one continuous mapping} (onto a plane point set), \emph{go over to a Jordan curve and its interior.} For if \(P+M\) is a Jordan curve and its interior and \(Q+N\) is a one-to-one continuous image of this set, then \(Q\) is a Jordan curve and \(N\) is a connected region; further, let \(N_1\), \(N_2\) be the interior and exterior regions of \(Q\), in either order. The whole of \(N\) must belong to one or the other of these regions, say \(N\subseteqq N_1\); now since \(Q+N\) is closed (\Go{en-K9-1}{§ 1}, V), \(\gD(N_1,Q+N)=N\) is closed in \(N_1\), and \(N_1-N\) is a relative region of \(N_1\), or an absolute region. The decomposition \(N_1=N+(N_1-N)\) into two regions thus shows, by the connectedness of \(N_1\), that the second summand must vanish. Hence \(N=N_1\), so \(N\) is one of the regions left by \(Q\), and it is the interior region, since \(Q+N\) is bounded. --- The theorem does not hold for a Jordan curve and its exterior, because the image set \(Q+N\) need not then be closed; for example, inversion can, after all, map a circle and its exterior one-to-one and continuously onto the same circle and its interior without the center.

In much the same way we show that two Jordan curves, one lying in the interior of the other, together with the annular intermediate region they bound, go over under a one-to-one continuous mapping to another such figure. For if \(P_1+P_2+M\) goes over to \(Q_1+Q_2+N\), then \(N\) is again a connected region, while the two Jordan curves \(Q_1\), \(Q_2\) leave three connected regions \(N_1\), \(N_2\), \(N_3\) (\Go{en-f-338}{pp. 338}, 346); as before, \(N\) is identical to one of these. It must, in fact, be the intermediate region, since both Jordan curves \(Q_1\), \(Q_2\) form its boundary, and since \(N\) is bounded, one of these curves must lie in the interior of the other.

III. \emph{The bounded plane image, under a one-to-one continuous mapping, of a bounded \(k\)-fold connected plane region is again a \(k\)-fold connected region.}

The regions in question\Fn{We can take them to belong to the same plane \(E\).} are \(A\), \(B\); we have to show that \NFolio{381}their (bounded) boundaries \(C\), \(D\) have the same number of components. To begin with, we get a relation between the points \(c\), \(d\) of these boundaries, in general many-valued in both directions, as follows. For a boundary point \(c\), choose a set \(X=\{a_1,a_2,\ldots\}\) in the region \(A\) that converges to it. The image set \(Y=\{b_1,b_2,\ldots\}\), which belongs to the bounded region \(B\), has at least one accumulation point in \(B_\alpha\); but it cannot be a point \(b\) of the region \(B\) itself, since such a point would correspond to a point \(a\) of \(A\) that would have to be an accumulation point of \(X\) (because, by II, \(A\) too is a continuous image of \(B\)). Thus the accumulation point in question is a point \(d\) of the boundary \(D\), and for a suitable subsequence we have \(c=\lim a_p\), \(d=\lim b_p\). In other words, to each point \(c\) there corresponds at least one point \(d=f(c)\) such that a set \(X\subseteqq A\) converges to \(c\) and its image set \(Y\subseteqq B\) at the same time converges to \(d\), and conversely, to a point \(d\) there corresponds in the same way at least one point \(c=\varphi(d)\); but in general both functions are many-valued.\Fn{If we map the interior of a circle of radius 1 onto that of another by the equations in polar coordinates
\[r'=r,\quad\varphi'=\varphi+\frac{r}{1-r},\]
then every point of either circumference corresponds to all points of the other.} Now what is characteristic is that the \emph{components} of the two boundaries are assigned to one another one-to-one, on the strength of the following fact, which we must prove first: \emph{if \(c_1\), \(c_2\) belong to two different components of \(C\), then any two corresponding points \(d_1\), \(d_2\) belong to different components of \(D\).} Indeed, by Theorem VII in \Go{en-K8-11}{Chap. VIII, § 11} there is a polygon \(P\) lying in \(A\) that separates \(c_1\) and \(c_2\); let \(M_1\), \(M_2\) be the components of \(E-P=M_1+M_2\), and let \(c_1\) lie in \(M_1\) and \(c_2\) in \(M_2\). In the decomposition
\[A-P=A_1+A_2=\gD(A,M_1)+\gD(A,M_2)\]
the two regions \(A_1\), \(A_2\) are connected (\Go{en-f-338}{p. 338}), and by \Go{en-f-346}{p. 346} this would still be true if we replaced the polygon by a closed curve, for example a Jordan curve. The image of \(P\) is a Jordan curve \(Q\) in \(B\), so it gives the analogous decomposition
\[B-Q=B_1+B_2=\gD(B,N_1)+\gD(B,N_2),\]
where \(N_1\), \(N_2\) are the components of \(E-Q=N_1+N_2\); it follows, moreover, that the decompositions \(B_1+B_2=F(A_1)+F(A_2)\) into two connected regions must be identical, so with a suitable numbering \NFolio{382}\(B_1\), \(B_2\) are the images of \(A_1\), \(A_2\). Finally, let \(X_1\), \(X_2\), \(Y_1\), \(Y_2\) be sets that converge to \(c_1\), \(c_2\), \(d_1\), \(d_2\), in that order. Except for finitely many points, \(X_1\) lies on the same side of \(P\) as \(c_1\), thus in \(M_1\) and in \(A_1\); so, leaving out finitely many points if necessary, we can assume \(X_1\subseteqq A_1\), \(X_2\subseteqq A_2\). Then the image sets \(Y_1\), \(Y_2\) lie in \(B_1\), \(B_2\), and hence in \(N_1\), \(N_2\). The limit \(d_1\) of \(Y_1\) lies in \(N_{1\alpha}=N_1+Q\), and therefore in \(N_1\), since \(Q\) and \(D\) do not meet; likewise \(d_2\) lies in \(N_2\), and so
\[D=\gD(D,N_1)+\gD(D,N_2)=D_1+D_2\]
gives a decomposition into two relative regions or two closed sets, one of which contains \(d_1\) and the other \(d_2\). Thus \(d_1\) and \(d_2\) belong to different components of \(D\).

So if \(c_1\), \(c_2\) belong to different components of \(C\), then \(d_1\), \(d_2\) belong to different components of \(D\), and conversely (since \(A\) too is a continuous image of \(B\)). This puts the components of the two boundaries in one-to-one correspondence and proves Theorem III, in which \(k\) can be finite or \(\aleph_0\) or \(\aleph\). We shall not go into the modifications (adjoining a point \(\infty\)) needed if the theorem is to hold for unbounded regions as well.

\UnitStart{K9-3}{2}{§ 3. Discontinuous Functions}{0}
\SecTitle{§ 3. Discontinuous Functions.}
Depending on whether or not the function \(f(x)\) defined in \(A\) is continuous at the point \(a\), we call \(a\) a point of continuity or a point of discontinuity; let \(C\) be the set of points of continuity and \(D\) the set of points of discontinuity, so \(A=C+D\). So far we have dealt with the case in which \(f(x)\) is continuous everywhere in \(A\) \((C=A,D=0)\); the other extreme would be for \(f(x)\) to be discontinuous everywhere \((C=0,D=A)\), for example Dirichlet's function of a real variable, which at rational points is \(=1\) and at irrational points \(=0\) (\Go{en-f-267}{p. 267}). Between these extremes lie the cases in which there are points of continuity as well as points of discontinuity. When the set of points of continuity is dense in \(A\), the function is said to be (at most) \emph{pointwise discontinuous} in \(A\); this includes the case of a function continuous in \(A\).

If \(f(x)\) is continuous at \(a\), then for every neighborhood \(V_b\) of the image point \(b=f(a)\) there is a neighborhood \(U_a\) whose image lies in \(V_b\), or, if we assume metric spaces (at least the image set \(B\) is to be metric), for each positive \(\varepsilon\) there is a \(U_a\) such that for all\Fn{We again take \(A\), \(B\) to be the underlying spaces.} its points \(x\) the distance satisfies \(\overline{by}<\varepsilon\). For \NFolio{383}any two points \(x\), \(x'\) in \(U_a\), the distance between their images then satisfies \(\overline{yy'}<2\varepsilon\), and so we can also express continuity at \(a\) by saying that for every \(\varepsilon\) there is a \(U_a\) such that the images of all its pairs of points are at a distance \(<\varepsilon\). Let \(A(\varepsilon)\) be the set of points \(a\) of \(A\) that have such a neighborhood \(U_a\) for a specified \(\varepsilon\). Then the set \(C\) of points of continuity is the intersection of all \(A(\varepsilon)\) as \(\varepsilon\) ranges over all positive numbers; but since obviously \(A(\varepsilon)\subseteqq A(\varepsilon')\) for \(\varepsilon<\varepsilon'\), it suffices to let \(\varepsilon\) run through a decreasing sequence tending to zero, for example
\[C=\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right).\]

Now it is immediately clear that every \(A(\varepsilon)\) is a region (a relative region in \(A\)); for if \(a\) is a point of \(A(\varepsilon)\) and \(U_a\) its neighborhood as specified above, then for any point \(x\) of \(U_a\) we can give a neighborhood \(U_x\subseteqq U_a\) whose pairs of points likewise have images at a distance \(<\varepsilon\), that is, \(x\) is itself a point of \(A(\varepsilon)\), so \(a\) is an interior point of \(A(\varepsilon)\). So the preceding formula for \(C\), and the one for the complement \(D=A-C\), give the theorem:

\emph{The set of points of continuity of a function defined in \(A\) is (with respect to the space \(A\)) the intersection of a sequence of regions, and the set of points of discontinuity is the sum of a sequence of closed sets.}

Thus \(C\) is a \(G_\delta\) and \(D\) an \(F_\sigma\) in our usual notation; if instead of referring to \(A\) we wish to refer to a space \(E_x\supseteqq A\), then \(C\) is a set of the form \(\gD(A,G_\delta)\) and \(D\) a set of the form \(\gD(A,F_\sigma)\).

For a \emph{pointwise discontinuous} function this brings us back to the discussion at the end of \Go{en-K8-9}{Chap. VIII, § 9}. Here \(C\) is dense in \(A\), so \(D\) is a set of the \emph{first category} with respect to \(A\), that is, the sum of a sequence of sets nowhere dense in \(A\). Thus if \(A\) is of the second category with respect to itself, say a set of the form \(G_\delta\) in a complete space (for example, a region or a closed set in Euclidean space), then \(C\) is likewise of the \emph{second category} with respect to \(A\); the sets of points of continuity and of discontinuity are therefore quite different in character. For example, a function of a real variable can indeed be discontinuous at rational points and continuous at irrational points, but not the other way around; for the set of rational numbers is an \(F_\sigma\) and of the first category, and the set of irrational numbers is a \(G_\delta\) and of the second category, with respect to the set of real numbers. As an example, define, say, \(f(x)=0\) for irrational \(x\); for \NFolio{384}rational \(x=\frac{p}{q}\), where \(p\), \(q\) are relatively prime and \(q\) is positive, let \(f(x)=\frac{1}{q}\). Another example is the one given by Riemann,
\[f(x)=\frac{(x)}{1^2}+\frac{(2x)}{2^2}+\frac{(3x)}{3^2}+\cdots,\]
where \((x)\) is the excess of \(x\) over the greatest integer \(\leqq x\).

\UnitStart{K9-4}{2}{§ 4. Convergent Sequences of Functions}{0}
\SecTitle{§ 4. Convergent Sequences of Functions.}
Let a sequence of functions \(y_n=f_n(x)\) be given, all defined on the same set \(A\), with all the image points belonging to the same metric space \(E_y\). Suppose that for each \(x\) the sequence of image points converges and that
\[y=f(x)=\lim y_n=\lim f_n(x),\tag{1}\]
which defines a new function \(y=f(x)\) on \(A\). At the same time we consider the sequence of real (nonnegative) functions given by the distances
\[\eta_n=\varphi_n(x)=\overline{yy_n},\tag{2}\]
which converges on the whole set \(A\), with \(\lim\varphi_n(x)=0\).

The first question that arises here is whether we can infer from the continuity of all the functions \(f_n(x)\) that the limit function \(f(x)\) is continuous. Familiar simple examples, such as \(f_n(x)=\frac{1}{1+nx^2}\) for real \(x\), with \(f(x)=0\) for \(x\neq 0\) and \(f(0)=1\), show that the answer is no. But we shall see that under certain assumptions about \(A\) the function \(f(x)\) is at most pointwise discontinuous.

Let us first recall the notion of \emph{uniform} convergence. Since \(\eta_n\) converges to 0, for every positive \(\varepsilon\) and every \(x\) there is a natural number \(\nu_x\) such that \(\eta_n<\varepsilon\) for \(n\geqq\nu_x\). If the same \(\nu_x=\nu\) will do for all \(x\), so that
\[\eta_n<\varepsilon\text{ for }n\geqq\nu\text{ and all }x,\tag{3}\]
and if such a \(\nu\) can be found for every \(\varepsilon\), the sequence of functions is called uniformly convergent on \(A\).

The following condition requires less; for lack of a generally accepted name, we shall call it \emph{equable} convergence. We call the sequence of functions\Fn{Here and in what follows we always assume that it converges on \(A\); taken by itself, for example, condition (4) is already satisfied if \(f(x)=f_1(x)\), no matter how the other functions behave. Incidentally, the German name used here, “uniforme Konvergenz,” clashes with the usage of French and other languages, where it means uniform convergence in the ordinary sense.} equably convergent on \(A\) \NFolio{385}if for every \(\varepsilon\) there is at least one natural number \(\nu\) such that
\[\eta_\nu<\varepsilon\text{ for all }x.\tag{4}\]
It is evident that uniform convergence is a special case of equable convergence.

We carry these notions over from the whole set \(A\) to its individual points. The sequence of functions is called uniformly convergent at the point \(a\) (or \(a\) a point of uniform convergence) if for every positive \(\varepsilon\) there are a neighborhood \(U_a\) and a natural number \(\nu\) such that
\[\eta_n<\varepsilon\text{ for }n\geqq\nu\text{ and all }x\text{ in }U_a;\tag{5}\]
it is called equably convergent at \(a\) (\(a\) a point of equable convergence) if for every positive \(\varepsilon\) there are a neighborhood \(U_a\) and a natural number \(\nu\) such that
\[\eta_\nu<\varepsilon\text{ for all }x\text{ in }U_a.\tag{6}\]
Points of uniform convergence are also points of equable convergence. Now it follows from these definitions, just as for the set of points of continuity of a function, that with respect to the space \(A\) both the set of points of uniform convergence and the set of points of equable convergence are of the form \(G_\delta\). Indeed, if we denote by \(A(\varepsilon)\) the set of points \(a\) for which condition (5) can be satisfied for a fixed \(\varepsilon\), then, as in \Go{en-K9-3}{§ 3},
\[\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right)\]
is the set of points of uniform convergence; and, as there, it is easy to see that every \(x\) in \(U_a\) is itself a point of \(A(\varepsilon)\), so that \(a\) is an interior point of this set and \(A(\varepsilon)\) is therefore a region. The same holds for equable convergence. So we note:

I. \emph{The set of points of uniform convergence and the set of points of equable convergence are intersections of sequences of regions; the set of points of nonuniform convergence and the set of points of nonequable convergence are sums of sequences of closed sets.}

Here, as when we separate the points of continuity from the points of discontinuity, \(A\) splits into two Borel sets (\Go{en-f-305}{p. 305}): \(A=G_\delta+F_\sigma\). If the sequence of functions converges uniformly on \(A\), then all points of \(A\) are points of uniform convergence. The converse is not true; we cannot even infer that a point \(a\) of uniform convergence has a \NFolio{386}neighborhood \(U_a\) in which \(f_n(x)\) converges uniformly, for of course in formula (5), as \(\varepsilon\) decreases, the corresponding neighborhood \(U_a\) may also shrink indefinitely, so that the intersection of all the \(U_a\) consists only of the point \(a\). The same holds for equable convergence.

If, however, the set \(A\) is compact in itself and has a countable dense subset, then by Borel’s theorem we can assert \emph{that the sequence of functions converges uniformly on \(A\) if it converges uniformly at every point of \(A\).} For a finite sum of the neighborhoods \(U_a\) that satisfy inequality (5) for a given \(\varepsilon\) contains the set \(A\); if we take the largest of the finitely many corresponding numbers \(\nu\) and denote it by \(\nu\), then inequality (3) holds, so the sequence of functions converges uniformly on \(A\). For equable convergence we cannot draw the corresponding conclusion; all we can assert is that (if every point of \(A\) is a point of equable convergence) the inequality \(\eta_\nu<\varepsilon\), for a prescribed \(\varepsilon\), can be secured for all \(x\) by a finite set of numbers \(\nu\).

With these preparations we can answer the question whether a sequence of continuous functions converges to a function that is again continuous by the following theorem, due in principle to C. Arzelà:

II. \emph{If all \(f_n(x)\) are continuous at \(a\), then \(f(x)\) is continuous at \(a\) if and only if \(a\) is a point of equable convergence.}

Proof. As always, we put
\[b=f(a),\quad y=f(x),\quad b_n=f_n(a),\quad y_n=f_n(x).\]

Now if \(a\) is a point of equable convergence, then for a prescribed \(\varepsilon\) there are a \(\nu\) and a \(U_a\) such that, for every \(x\) in \(U_a\), we have \(\eta_\nu\) or \(\overline{yy_\nu}<\varepsilon\), and in particular \(\overline{bb_\nu}<\varepsilon\). By the continuity of \(f_\nu(x)\) at \(a\), we may assume, shrinking \(U_a\) if necessary, that \(\overline{b_\nu y_\nu}<\varepsilon\) as well. These three inequalities give \(\overline{by}<3\varepsilon\) when \(x\) lies in \(U_a\), so \(f(x)\) is continuous at \(a\).

Conversely, if \(f(x)\) is continuous at \(a\), first use convergence to choose a \(\nu\) such that \(\overline{bb_\nu}<\varepsilon\), then use the continuity of \(f(x)\) and \(f_\nu(x)\) to choose a neighborhood \(U_a\) at whose points \(\overline{by}<\varepsilon\) and \(\overline{b_\nu y_\nu}<\varepsilon\). These three inequalities give \(\overline{yy_\nu}<3\varepsilon\) when \(x\) lies in \(U_a\), that is, equable convergence at \(a\).

Thus, if the \(f_n(x)\) are continuous on the whole set \(A\), the limit function \(f(x)\) is continuous at the points of equable convergence and only \NFolio{387}at these points; note how our Theorem I confirms the theorem of \Go{en-K9-3}{§ 3}: the set of points of continuity, like the set of points of equable convergence, has the form \(G_\delta\). Special cases of Theorem II, which give only sufficient criteria, not necessary ones, are:

III. \emph{If the \(f_n(x)\) are continuous on \(A\), then \(f(x)\) is also continuous on \(A\) if every point \(a\) has a neighborhood \(U_a\) in which the sequence of functions converges equably (in particular, uniformly); or if the sequence of functions converges equably (in particular, uniformly) on \(A\).}

These criteria, most often the most special one of all, uniform convergence on the whole set \(A\), are what we generally use to establish the continuity of a limit function defined by a convergent sequence of continuous functions. The reader will be familiar with applications of them from elementary differential calculus and function theory.

We now assume that the set \(A\) on which the functions \(f_n(x)\) are defined is a set \(G_\delta\) in a complete space \(E_x\),\Fn{But the neighborhoods \(U_a\) mentioned below are, as always, relative to \(A\) (not \(E_x\)) as the ambient space.} and hence, by \Go{en-K8-9}{Chap. VIII, § 9} at the end, a set of the second category with respect to itself, that is, \(A\) is not the sum of a sequence of sets that are nowhere dense in \(A\). We want to show, then, that if all the \(f_n(x)\) are continuous on \(A\), the limit function \(f(x)\) is at most pointwise discontinuous, or that the set of points of equable convergence is dense in \(A\). We shall show that even the set of points of uniform convergence is dense in \(A\).

For a fixed positive \(\varepsilon\), let \(A_\nu\) be the set of points \(x\) of \(A\) at which \(\eta_n<\varepsilon\) for \(n\geqq\nu\). We have \(A_1\subseteqq A_2\subseteqq A_3\subseteqq\ldots\), and each \(x\) belongs to some set \(A_\nu\) (and to all that follow), so
\[A=\gS(A_1,A_2,A_3,\ldots).\]
By hypothesis the sets \(A_\nu\) cannot all be nowhere dense in \(A\); take an \(A_\nu\), then, that is not nowhere dense in \(A\), that is, let \(A_\nu\) be dense with respect to a nonvanishing relative region \(A'\) of \(A\), so that every neighborhood \(U_a\) of a point \(a\) of \(A'\) contains points of \(A_\nu\).

If \(a\) is a point of \(A'\), then by convergence of the sequence of functions there is a natural number \(p\geqq\nu\) such that \(\overline{bb_p}<\varepsilon\). If, further, \(n\) is an arbitrary natural number \(\geqq\nu\), then by the continuity of \(f_p(x)\) and \(f_n(x)\) we can specify a neighborhood \(U_a\) at \NFolio{388}whose points \(\overline{b_py_p}<\varepsilon\) and \(\overline{b_ny_n}<\varepsilon\). In particular, let us choose for \(x\) a point of \(A_\nu\) lying in \(U_a\); then we also have \(\overline{yy_p}<\varepsilon\) and \(\overline{yy_n}<\varepsilon\). These five inequalities give \(\overline{bb_n}<5\varepsilon\).

If we replace \(\varepsilon\) by \(\frac{1}{5}\varepsilon\), then for a given \(\varepsilon\) we can specify a natural number \(\nu\) and a nonvanishing relative region \(A'\) of \(A\) such that \(\overline{bb_n}<\varepsilon\) at every one of its points whenever \(n\geqq\nu\). Since all the points of a sufficiently small neighborhood \(U_a\) also have this property (namely, if \(U_a\subseteqq A'\)), \(a\) is a point of the set \(A(\varepsilon)\) at whose points condition (5) can be satisfied. So this set is in any event nonvanishing for arbitrary \(\varepsilon\).

If we apply the same reasoning not to \(A\) but to any nonvanishing relative region of \(A\), which is of course again a set \(G_\delta\) in \(E_x\), it follows that this region too contains at least one point of \(A(\varepsilon)\), that is, the set \(A(\varepsilon)\) is dense in \(A\). By \Go{en-K8-9}{Chap. VIII, § 9}, VII, the intersection
\[\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right),\]
that is, the set of points of uniform convergence, is still dense in \(A\). This is what we set out to show, and the theorem is proved:

IV. \emph{If \(A\) is a set \(G_\delta\) in a complete space, and the sequence of functions \(f_n(x)\) continuous on \(A\) converges to \(f(x)\), then the set of points of uniform convergence is dense in \(A\). The set of points of equable convergence is thus certainly dense in \(A\), that is, the function \(f(x)\) is at most pointwise discontinuous.}

It follows that a function discontinuous everywhere on \(A\), for example \emph{Dirichlet’s function} of a real variable, which is one for rational \(x\) and zero for irrational \(x\), cannot be represented by a convergent sequence of continuous functions.

Without the assumption that \(A\) is a \(G_\delta\) of a complete space, the theorem need not hold. Let \(A=\{a_1,a_2,\ldots\}\) be, for example, the set of rational numbers, which is not such a \(G_\delta\) (\Go{en-f-321}{p. 321}). Here any (real) function \(f(x)\) can be represented as the limit of a sequence of continuous functions, for if \(f(a_p)=b_p\) is prescribed arbitrarily, we can always choose a continuous function \(f_n(x)\), for example a polynomial, that takes the values \(b_1,\penalty300 b_2,\penalty300 \ldots,\penalty300 b_n\) for \(x=a_1,\penalty300 a_2,\penalty300 \ldots,\penalty300 a_n\). Then \(f_n(a_p)=b_p\) for \(n\geqq p\), so \(\lim f_n(a_p)=b_p\). Yet \(f(x)\) can be made discontinuous everywhere on \(A\), for example by prescribing \(f(x)=0\) at the dyadic rational places and \(f(x)=1\) at the others.

By IV (under the assumption made about \(A\)), for \(f(x)\) to be representable as the limit of a sequence of continuous \NFolio{389}functions it is \emph{necessary} that \(f(x)\) be at most pointwise discontinuous. A simple argument about cardinality already shows that this condition is by no means sufficient. If \(A\) is infinite and the space \(E_x\supseteqq A\) and the image space \(E_y\) to which the function values belong are both Euclidean, then the set of functions continuous on \(A\) has the cardinality \(\aleph\) of the continuum (\Go{en-f-365}{p. 365}); there are then also only \(\aleph^{\aleph_0}=\aleph\) sequences of continuous functions and \(\aleph\) limit functions of convergent sequences of continuous functions. On the other hand, for a suitable \(A\) there are \(2^\aleph>\aleph\) pointwise discontinuous functions. For example, let \(A=E_x\), let \(F\) be a nowhere dense closed set of cardinality \(\aleph\), and let \(G\) be the complementary, dense region;\Fn{For example, let \(A\) be the set of real numbers and \(F\) the set of numbers whose triadic expansion has only zeros and twos (cf. \Go{en-f-254}{p. 254}).} if we then define a function \(f(x)\) that is zero on \(G\) and different from zero on \(F\), then \(f(x)\) is continuous at the points of \(G\) and discontinuous at those of \(F\) (the latter because every point of \(F\) is an accumulation point of \(G\)). So the function is pointwise discontinuous, and since its values on \(F\) are arbitrary, there are \(2^\aleph\) such functions.

We can also easily strengthen the necessary conditions for \(f(x)\) to be a limit of continuous functions. If \(P\) is closed in \(A\), hence also of the form \(G_\delta\), and we restrict the variation of \(x\) to \(P\), then the restriction \(f(x|P)\) can obviously be at most pointwise discontinuous on \(P\) as well, and this must hold for every such set \(P\). That this condition is then also sufficient was proved --- though under less general assumptions than ours --- by R. Baire.

The following classification of the functions that arise by the formation of limits is also due to Baire; it follows Cantor’s ordinal numbers. Imagine a system \(\Phi\) of functions \(y=f(x)\), all defined on the same set \(A\), with \(y\) a point of a space \(E_y\). Let this system be \emph{closed} in the sense that the limit \(f(x)=\lim f_n(x)\) of a convergent sequence of functions in the system again belongs to the system, and let \(\Phi\) be the \emph{smallest} closed system over the system \(\Phi_0\) of continuous functions. (There are closed systems, for example the system of all functions, and the intersection of all closed systems \(\supseteqq\Phi_0\) is the system \(\Phi\).) This system can now be built up by transfinite induction, in the same way as a \((\sigma\delta)\)-system of sets (\Go{en-f-305}{p. 305}), as follows: let \(\Phi_1\) consist of the limit functions of sequences of continuous functions, \(\Phi_2\) of the limit functions of functions of the system \(\Phi_1\), and so on; in general let, \NFolio{390}for \(0<\eta<\omega_1\), \(\Phi_\eta\) consist of the limit functions of convergent sequences of functions of the system \(\gS_\xi\Phi_\xi\) \((\xi<\eta)\). Then \(\Phi=\gS_\eta\Phi_\eta\), although the process may break off at an earlier stage, with \(\Phi_\eta=\Phi_{\eta+1}=\ldots=\Phi\) already holding for a particular \(\eta\). Note incidentally that under the same assumptions as before the system \(\Phi\) has only the cardinality of the continuum, so it comprises only a tiny fraction of the set of all discontinuous functions.

For example, the derivative of a differentiable function \(f(x)\) belongs to the system \(\Phi_1\), for \(f'(x)=\lim n\left[f\left(x+\frac{1}{n}\right)-f(x)\right]\) is the limit of continuous functions. Dirichlet’s function belongs to the system \(\Phi_2-\Phi_1\) (\Go{en-f-267}{p. 267}).

The \emph{Baire functions}, as we shall call the functions of the system \(\Phi\), have, if \(A\) is again a set \(G_\delta\) in a complete space, this property in common\Fn{Further properties of a similar character rest on Lebesgue’s measure theory (\Go{en-K10-4}{Chap. X, § 4}).}: for each of them there is a set \(P\) of the form \(G_\delta\), dense in \(A\), such that the restriction \(f(x|P)\) to \(P\) is continuous. Since this obviously holds for continuous functions (with \(P=A\)), we need only show that the property is preserved by the formation of limits. If \(f(x)=\lim f_n(x)\) and \(f_n(x|P_n)\) is continuous, where \(P_n\) is of the form \(G_\delta\) and dense in \(A\), then the intersection \(D=\gD(P_1,P_2,\ldots)\) is also a \(G_\delta\) and dense in \(A\) (\Go{en-f-326}{p. 326}). Further, all the functions \(f_n(x|D)\) are continuous, so \(f(x|D)\) is at most pointwise discontinuous, and the set \(P\) of points of continuity of this function is a \(G_\delta\) dense in \(D\). Since \(P\) is dense in \(D\) and \(D\) is dense in \(A\), \(P\) is also dense in \(A\) and \(f(x|P)\) is continuous. --- For example, Dirichlet’s function, discontinuous everywhere, when restricted to the irrational places, which of course form a dense set \(G_\delta\), is constant \(=0\), hence continuous.

\UnitStart{K9-5}{2}{§ 5. Classes of Functions}{0}
\SecTitle{§ 5. Classes of Functions.}
We can connect our discussion of convergent sequences directly with that of \Go{en-K1-11}{Chap. I, § 11}, to begin with for \emph{real functions}. There we said that a real function \(f(x)\) defined on \(A\) was of class \((M,N)\) if, for every real \(u\), the set of points \(x\) where \(f(x)>u\) is a set \(M\), and the set of points \(x\) where \(f(x)\geqq u\) is a set \(N\); we took \(M\) and \(N\) to range over certain systems of sets. Under the assumption, which we shall retain in what follows, \emph{that the \(M\) form a \(\sigma\)-ring,} \NFolio{391}\emph{the \(N\) a \(\delta\)-ring, and that they are complements of one another} (\(A-M\) is an \(N\), \(A-N\) an \(M\)), we found that the limit of a convergent sequence of functions of class \((M,N)\) is itself of class \((N_\sigma,M_\delta)\). Since the sets \(N_\sigma\), \(M_\delta\) also meet the assumptions about \(M\), \(N\), the limit of a convergent sequence of functions of class \((N_\sigma,M_\delta)\) is a function of class \((M_{\delta\sigma},N_{\sigma\delta})\), and so on. Now by Theorem III of \Go{en-K9-1}{§ 1} the continuous functions are of class \((G,F)\), where \(G\) means a region and \(F\) a closed set (both with respect to the space \(A\)); for in the set \(B\) of real numbers \(f(x)\), the set \(B'\) of those that are \(>u\) is a relative region, so its preimage \(A'\), that is, the set of points \(x\) of \(A\) where \(f(x)>u\), is a relative region in \(A\), and the corresponding statement holds for the inequality \(f(x)\geqq u\). The sets \(G\), \(F\) satisfy the assumptions above on \(M\), \(N\); so a limit function of continuous functions, that is, a Baire function of the system \(\Phi_1\), is of class \((F_\sigma,G_\delta)\), a function of the system \(\Phi_2\) of class \((G_{\delta\sigma},F_{\sigma\delta})\), and so on: the Borel sets correspond to the Baire functions. It would be interesting to see whether these criteria can be reversed (we shall see in a moment that a function of class \((G,F)\) is continuous).

We recast the notion of class a little so that in its new form it can be applied to arbitrary functions. A real function is of class \((M,N)\) if and only if every relative region of the image set \(B\) has a set \(M\) as its preimage and every set closed in \(B\) has a set \(N\) as its preimage. For if \(f(x)\) is of class \((M,N)\), then the sets of \(x\) where
\[f(x)>u,\quad f(x)<v,\quad u<f(x)<v\]
are, in that order, an \(M\), an \(A-N=M\), and a \(\gD(M,M)=M\); and since every region on the line is the sum of open segments, possibly half-lines, at most countably many in all, the preimage of every relative region of \(B\) is a set \(M\), or \(M_\sigma=M\); the preimage of every set closed in \(B\) is a set \(A-M=N\). That proves the assertion; in particular, by \Go{en-K9-1}{§ 1}, III, a function of class \((G,F)\) is continuous.

Accordingly, we call an arbitrary function \(y=f(x)\) of class \((M,N)\) if every relative region of the image set \(B\) has a set \(M\) as its preimage and every set closed in \(B\) has a set \(N\) as its preimage. The functions of class \((G,F)\) are the continuous functions. To derive the result analogous to the earlier one about the limit of a convergent sequence, we assume that all the function values, or image points, belong to a \emph{metric space \(E_y\) with an (at most) countable dense subset}. \NFolio{392}If \(a\) is a fixed point and \(x\) a variable point of \(A\), and \(f(x)\) is a function of class \((M,N)\), then the distance \(\varphi(x)=\overline{by}\) of the image points, considered as a function of \(x\), is obviously of the same class; for the inequality \(\varphi(x)>u\) defines a relative region in \(B\), hence a set \(M\) in \(A\) (similarly for \(\varphi(x)\geqq u\)). But conversely, if the function \(\varphi(x)\) is always of class \((M,N)\), for every point \(a\), then \(f(x)\) is of this class as well; for since the inequality \(\varphi(x)<u\) with positive \(u\) defines a set \(M\) in \(A\) and a neighborhood \(V_b\) in \(B\), each \(V_b\) has a preimage \(M\), and each relative region of \(B\), as a sum of at most countably many neighborhoods, has a preimage \(M\) or \(M_\sigma=M\). So for the limit \(f(x)=\lim f_n(x)\) of a convergent sequence of functions of class \((M,N)\), we find by considering the corresponding functions
\[\varphi(x)=\overline{by},\quad\varphi_n(x)=\overline{b_ny_n},\quad\varphi(x)=\lim\varphi_n(x)\]
that \(f(x)\) is of class \((N_\sigma,M_\delta)\); thus the Baire functions here too are of the classes \((G,F)\), \((F_\sigma,G_\delta)\), \((G_{\delta\sigma},F_{\sigma\delta})\), \(\ldots\).

We add the following observation (the analogue of the one about the sum of two functions, \Go{en-f-29}{p. 29}). If \(y_1=f_1(x)\), \(y_2=f_2(x)\) are two functions of class \((M,N)\), then the distance \(\varphi(x)=\overline{y_1y_2}\) of the image points, considered as a function of \(x\), is also of this class, again provided that the image sets \(B_1\), \(B_2\) lie in a metric space with an at most countable dense subset, or that they have at most countable dense subsets \(C_1\), \(C_2\). For if the inequality \(\overline{y_1y_2}>u\) holds, we can choose a natural number \(n\) and two points \(c_1\), \(c_2\) from \(C_1\), \(C_2\) such that
\[\overline{c_1y_1}<\frac{1}{n},\quad\overline{c_2y_2}<\frac{1}{n},\quad\overline{c_1c_2}>u+\frac{2}{n};\]
to do so, first make \(\frac{4}{n}<\overline{y_1y_2}-u\), then choose \(c_1\) and \(c_2\) at distances \(<\frac{1}{n}\) from \(y_1\) and \(y_2\), and then we have
\[\overline{c_1c_2}\geqq\overline{y_1y_2}-\overline{c_1y_1}-\overline{c_2y_2}>u+\frac{4}{n}-\frac{1}{n}-\frac{1}{n}.\]
Conversely, the three inequalities above imply the inequality \(\overline{y_1y_2}>u\). So the set of points \(x\) where \(\varphi(x)>u\) is found as follows: for any complex \(c_1\), \(c_2\), \(n\) take the set of points \(x\) where both \(\overline{c_1y_1}<\frac{1}{n}\) and \(\overline{c_2y_2}<\frac{1}{n}\) hold; since these inequalities define relative regions in \(B_1\), \(B_2\), this is the intersection of two sets \(M\) and so is itself an \(M\); then form \NFolio{393}the sum over all complexes having the property \(\overline{c_1c_2}>u+\frac{2}{n}\), which gives at most countably many summands and hence a set \(M_\sigma=M\). In the same way we show that a set \(M\) corresponds to the inequality \(\varphi(x)<u\), and hence a set \(A-M=N\) to the inequality \(\varphi(x)\geqq u\): \(\varphi(x)\) is of class \((M,N)\).

If in particular the functions \(f_1(x)\), \(f_2(x)\) are continuous, then neither the reasoning above nor the assumption about \(E_y\) (that it has an at most countable dense subset) is needed to prove the continuity of \(\varphi(x)\). For every point \(a\) and every \(\varepsilon>0\) there is a neighborhood \(U_a\) in which \(\overline{b_1y_1}<\varepsilon\), \(\overline{b_2y_2}<\varepsilon\), and hence \(|\overline{y_1y_2}-\overline{b_1b_2}|<2\varepsilon\); \(\varphi(x)\) is continuous at \(a\).

We add a few more observations about \emph{real functions}. If the set of places where \(f(x)>u\) is always an \(M\), then the set of places where \(f(x)\geqq u\) is certainly an \(M_\delta\) (as the intersection of the sets \(f(x)>u-1,\penalty300 u-\frac{1}{2},\penalty300 u-\frac{1}{3},\penalty300 \ldots\)); so, in a readily understood notation, a function of class \((M,*)\) is of class \((M,M_\delta)\), and likewise a function of class \((*,N)\) is of class \((N_\sigma,N)\). If for each \(x\) the functions \(f_1(x),f_2(x),\ldots\) of class \((M,*)\) form a sequence of numbers bounded above with least upper bound \(f(x)\), then \(f(x)\) is also of class \((M,*)\); for the set \(f(x)>u\) is the sum of the sets \(f_1(x)>u,f_2(x)>u,\ldots\). This holds for arbitrarily many (even uncountably many) functions if the sum of arbitrarily many \(M\) is again an \(M\), in particular for regions; \emph{the least upper bound of arbitrarily many functions of class \((G,*)\) is again of class \((G,*)\), and the greatest lower bound of functions of class \((*,F)\) is again of class \((*,F)\).}

The continuity requirement at the point \(a\) was that for every positive \(\varepsilon\) there is a neighborhood \(U_a\) in which
\[-\varepsilon<f(x)-f(a)<\varepsilon.\]
Functions for which we require only one of these two inequalities are called \emph{semicontinuous}, following R. Baire: \(f(x)\) is called \emph{lower semicontinuous} at the place \(a\) if for every positive \(\varepsilon\) there is a suitable \(U_a\) in which
\[f(x)>f(a)-\varepsilon;\]
\emph{upper semicontinuous} if in the same sense
\[f(x)<f(a)+\varepsilon.\]
\emph{The functions that are lower semicontinuous on \(A\) are the same as those of class \((G,*)\), and those that are upper semicontinuous on \(A\) the same as those of class \((*,F)\).} For if \(f(x)\) is lower semicontinuous and \(f(a)>u\), then \(f(x)>u\) still holds in some neighborhood \(U_a\), so \(a\) is an interior point of the set \(f(x)>u\) and this set \NFolio{394}is a region (with respect, as always, to the space \(A\)). Conversely, if \(f(x)\) is of class \((G,*)\), then the set of \(x\) where \(f(x)>f(a)-\varepsilon\) is a region that contains the point \(a\) and hence some neighborhood \(U_a\). The corresponding statement holds for upper semicontinuous functions. It follows that the least upper bound of lower semicontinuous functions is again lower semicontinuous, and the greatest lower bound of upper semicontinuous functions is again upper semicontinuous.

The behavior of a function \(f(x)\) near the place \(a\) suggests the following further definitions. Let \(v\) be a real number that exceeds all the values \(f(x)\) in a suitable neighborhood \(U_a\), and \(u\) a number that does not. There are certainly numbers \(u\), for example \(f(a)\); if there are numbers \(v\) as well, that is, if \(f(x)\) is bounded above in a neighborhood \(U_a\), then \(u<v\) and this cut in the set of numbers determines a number \(\varphi(a)\geqq f(a)\), which we shall call the \emph{upper limit} of \(f(x)\) at the point \(a\).\Fn{If there are no numbers \(v\), we leave \(\varphi(a)\) undefined or, if desired, set \(\varphi(a)=+\infty\). \(\varphi(a)\) is not identical to \(\limsup_{x=a}f(x)\), which is defined with the place \(a\) excluded (see below).} Thus for every positive \(\varepsilon\) we can specify a \(U_a\) in which
\[f(x)<\varphi(a)+\varepsilon,\]
whereas on the other hand every \(U_a\) contains points with
\[f(x)>\varphi(a)-\varepsilon.\]
The \emph{lower limit} \(\psi(a)\leqq f(a)\) of \(f(x)\) at the point \(a\) is defined correspondingly if \(f(x)\) is bounded below in a neighborhood of \(a\).

If \(f(x)\) is upper semicontinuous at \(a\), then \(\varphi(a)=f(a)\), and vice versa; the difference \(\varphi(a)-\psi(a)\), which is called the \emph{oscillation} of the function at the point \(a\), is zero or positive, depending on whether \(a\) is a point of continuity or a point of discontinuity of \(f(x)\).

Let us assume that \(\varphi(x)\) exists everywhere on \(A\); it is then an upper semicontinuous function. For in a suitable \(U_a\) we have
\[f(x)<\varphi(a)+\varepsilon;\]
if further \(U_x\subseteqq U_a\), then there is a point \(y\) in \(U_x\) with
\[f(y)>\varphi(x)-\varepsilon,\]
and since \(f(y)<\varphi(a)+\varepsilon\), it follows that
\[\varphi(x)<\varphi(a)+2\varepsilon.\]
Moreover, \(\varphi(x)\) is the \emph{smallest} upper semicontinuous function \(\geqq f(x)\); for if \(f'(x)\geqq f(x)\) is to be upper semicontinuous, then \(\varphi'(x)\geqq\varphi(x)\), that is, \(f'(x)\geqq\varphi(x)\). We can also arrive at the definition of \NFolio{395}\(\varphi(x)\) this way; for if there are any upper semicontinuous functions \(\geqq f(x)\) at all, their greatest lower bound is again upper semicontinuous and hence the smallest upper semicontinuous function \(\geqq f(x)\).

Likewise \(\psi(x)\) is the largest lower semicontinuous function \(\leqq f(x)\). The difference \(\varphi(x)-\psi(x)\) is upper semicontinuous, hence of class \((F_\sigma,F)\); so the set of places where \(\varphi(x)-\psi(x)>0\), that is, of points of discontinuity of \(f(x)\), is an \(F_\sigma\), and the set of points of continuity a \(G_\delta\), as we already know.

The same considerations apply to a point \(a\) that does not belong to the argument \(A\) of the function \(f(x)\) at all, but is an accumulation point of \(A\) in a space \(E_x\supseteqq A\). Here the numbers \(\varphi(a)\), \(\psi(a)\) are denoted by
\[\limsup_{x=a}f(x),\quad\liminf_{x=a}f(x),\]
or, when they are equal, by \(\lim_{x=a}f(x)\). Or, to leave no room for doubt:

Let \(U_a\) be the intersection of a neighborhood of \(a\) (in the space \(E_x\)) with the set \(A\); \(U_a\subseteqq A\) contains infinitely many points \(x\), all different from \(a\). Let \(v\) be a real number that exceeds all the values \(f(x)\) on a suitable set \(U_a\), and \(u\) a number that does not. If there are both numbers \(v\) and numbers \(u\),\Fn{Here even the existence of numbers \(u\) is not certain. If there is no \(v\) or no \(u\), it is customary to set \(\limsup_{x=a}f(x)=+\infty\) or \(-\infty\), respectively.} then \(u<v\) and the cut determines, by definition, the number \(\limsup_{x=a}f(x)\).

Finally, if \(a\) belongs to the set \(A\) and is also an accumulation point, we can consider, on the one hand, \emph{including} \(a\), the numbers \(\varphi(a)\), \(\psi(a)\), and on the other, \emph{excluding} \(a\), thus for the restriction \(f(x|A-\{a\})\), the numbers \(\limsup_{x=a}f(x)\), \(\liminf_{x=a}f(x)\), where obviously
\[\begin{aligned}\varphi(a)&=\max f(a),\limsup f(x),\\ \psi(a)&=\min f(a),\liminf f(x).\end{aligned}\]
The function is upper semicontinuous at \(a\) if \(f(a)\geqq\limsup f(x)\), lower semicontinuous if \(f(a)\leqq\liminf f(x)\), and continuous if \(f(a)=\lim f(x)\).

We shall also determine the class of the \emph{derivatives} of a function \(f(x)\) continuous on the closed interval \((a,b)\); we imagine the function extended to the left of \(a\) by \(f(x)=f(a)\) and to the right of \(b\) by \(f(x)=f(b)\), and let \(x\) range over all real numbers. If \(f(x)\) is differentiable, we have already seen \NFolio{396}(\Go{en-f-390}{p. 390}) that \(f'(x)\), as a limit of continuous functions, is of class \((F_\sigma,G_\delta)\). If we denote the difference quotients by
\[f(x,\xi)=\frac{f(\xi)-f(x)}{\xi-x}\]
and take \(h\) to be a \emph{positive} variable, then the numbers
\[\limsup_{h=0}f(x,x+h),\quad\liminf_{h=0}f(x,x+h),\]
if they exist, are called the \emph{upper} and \emph{lower right derivatives} of \(f(x)\) at the place \(x\), and the numbers
\[\limsup_{h=0}f(x,x-h),\quad\liminf_{h=0}f(x,x-h)\]
the \emph{upper} and \emph{lower left derivatives.} If the two right (left) derivatives agree, we call their common value the right (left) derivative; if all four agree, we get the derivative without qualification.

Consider, say, the upper right derivative
\[g(x)=\limsup_{h=0}f(x,x+h);\]
we assume that it exists everywhere. Thus for fixed \(x\), with a sufficiently small \(k\) (depending on \(x\)), \(f(x,x+h)\) is bounded above for \(h<k\); but since \(f(x)\) is bounded, with \(|f(x)|\leqq\mu\), for \(h\geqq k\) we also have the bound \(|f(x,x+h)|\leqq\frac{2\mu}{k}\), so for fixed \(x\), \(f(x,x+h)\) is bounded above for all \(h\). Now let \(k\) be constant and let \(F(x,k)\) be the least upper bound of \(f(x,x+h)\) for \(h<k\); since for fixed \(h\) the function \(f(x,x+h)\) is continuous in \(x\), \(F(x,k)\) is a lower semicontinuous function of \(x\), of class \((G,G_\delta)\). Finally, as is easy to see, \(g(x)\) is the greatest lower bound of all \(F(x,k)\) for \(k>0\), or, since this function decreases monotonically as \(k\) does,
\[g(x)=\lim_nF\left(x,\frac{1}{n}\right),\]
and is of class \((G_{\delta\sigma},G_\delta)\).

The two upper derivatives are thus of class \((G_{\delta\sigma},G_\delta)\), and the two lower ones of class \((F_\sigma,F_{\sigma\delta})\). If a right (left) derivative or a single derivative exists, it is of class \((F_\sigma,G_\delta)\). This holds first in the absolute sense, with respect to the set of all real numbers, and then of course in the relative sense, with respect to the interval \((a,b)\).

\UnitStart{K9-6}{2}{§ 6. The Points of Convergence of a Sequence of Functions}{0}
\SecTitle{§ 6. The Points of Convergence of a Sequence of Functions.}
If the sequence of functions \(f_n(x)\) does not converge everywhere on \(A\), let \(C\) be the set of points where it converges and \(D\) the set of those where it does not, so \(A=C+D\). In general, of course, we can say nothing about these \NFolio{397}sets, since we can assign an arbitrary sequence of points \(f_n(x)\) to each point \(x\). If, however, the functions \(f_n(x)\) are continuous or Baire functions, then on cardinality grounds alone we can predict that the sets \(C\), \(D\) have some special character.

For a sequence of \emph{real} functions of class \((M,N)\) we know from \Go{en-K1-11}{Chap. I, § 11}, keeping the familiar assumptions about the sets \(M\) and \(N\), that \(C\) is an \(N_{\sigma\delta}\) and \(D\) an \(M_{\delta\sigma}\). \emph{For a sequence of real functions continuous on \(A\), the points of convergence thus form a set \(F_{\sigma\delta}\) and the other points a set \(G_{\delta\sigma}\),} with respect to the space \(A\).

The answer to the natural question whether this result can be simplified further is no, as the following examples of functions of a real variable show.

\((\alpha)\) The sequence
\[y_1=\sin 2\pi x,\quad y_2=\sin 4\pi x,\quad y_3=\sin 8\pi x,\ldots,\quad y_n=\sin 2^n\pi x,\ldots\]
converges for all dyadic rational numbers \(x\), since in that case \(y_n=0\) from some index onward. We show that it converges for no other \(x\). By
\[y_{n+1}^2=4y_n^2(1-y_n^2),\quad y_{n+2}=2y_{n+1}(1-2y_n^2),\]
if \(y=\lim y_n\) exists we must have
\[3y^2-4y^4=0,\quad y-4y^3=0,\]
hence \(y=0\). Now if \(x\) is not a dyadic rational, each of the two digits 0, 1 occurs infinitely often in its dyadic expansion
\[x=x_0+\frac{x_1}{2}+\frac{x_2}{2^2}+\frac{x_3}{2^3}+\ldots;\]
so for infinitely many \(n\) we have both \(x_{n+1}=0\) and \(x_{n+2}=1\), and therefore
\[2^nx=k+\frac{0}{2}+\frac{1}{2^2}+\frac{x_{n+3}}{2^3}+\ldots=k+\vartheta,\]
where \(k\) is an integer and \(\frac{1}{4}<\vartheta<\frac{1}{2}\). It follows that
\[\sin 2^n\pi x=(-1)^k\sin\pi\vartheta,\quad|y_n|=\sin\pi\vartheta>\frac{1}{\sqrt{2}},\]
and since this inequality holds infinitely often, \(y_n\) does not converge to 0, so it does not converge at all.

Here, then, \(C\), the set of points of convergence, is the set of dyadic rational numbers, that is, a countable set dense in itself, hence not a set \(G_\delta\), and \(D\) is not an \(F_\sigma\).

\((\beta)\) Using the preceding example, let
\[z_n=(-1)^n:(1+y_1^2+y_2^2+\ldots+y_n^2).\]
\NFolio{398}If \(x\) is a dyadic rational, then for some index we have
\[z_n=-z_{n+1}=z_{n+2}=-z_{n+3}=\ldots\neq 0;\]
the sequence does not converge. If \(x\) is not a dyadic rational, then since \(y_n^2>\frac{1}{2}\) holds infinitely often, \(\lim z_n=0\). Here, then, \(C\) and \(D\) have exchanged roles from the preceding example; \(C\) is not an \(F_\sigma\) and \(D\) is not a \(G_\delta\).

The set of points of convergence, then, need not be a set \(F_\sigma\) or \(G_\delta\) (and of course still less need it be a closed set \(F\) or a region \(G\)), and the result that it is always an \(F_{\sigma\delta}\) is unlikely to admit any simplification.

For sequences of real Baire functions of the system \(\Phi_1\), the convergence set is a \(G_{\delta\sigma\delta}\), and so on.

To carry these results too from real functions over to general ones, we assume first that the image points \(y_n=f_n(x)\) belong to a \emph{complete} space \(E_y\). Under this assumption we get the following representation of the convergence set \(C\). Let \(\varphi_{mn}(x)=\overline{y_my_n}\) and, for positive \(\varepsilon\), let \(A_{mn}(\varepsilon)\) be the set of points \(x\) where \(\varphi_{mn}(x)\leqq\varepsilon\);\Fn{Not ruling out equality brings a simplification here, as we shall see in a moment.} then put
\[A_m(\varepsilon)=\gD_nA_{mn}(\varepsilon)\text{ for }n=m+1,m+2,\ldots\]
and
\[A(\varepsilon)=\gS\left(A_1(\varepsilon),A_2(\varepsilon),\ldots\right).\]
Then
\[C=\gD\left(A(1),A\left(\frac{1}{2}\right),A\left(\frac{1}{3}\right),\ldots\right).\]

This is Cauchy’s convergence criterion in formulas: the sequence \(y_n\) converges if and only if for every \(\varepsilon\) there is a natural number \(m\) such that \(\overline{y_my_n}\leqq\varepsilon\) for \(n>m\) (cf. \Go{en-f-314}{p. 314}); or, in other words, if for every \(\varepsilon\) the point \(x\) belongs to some set \(A_m(\varepsilon)\), and hence to \(A(\varepsilon)\). Accordingly \(C\) is the intersection of all the \(A(\varepsilon)\); since \(A(\varepsilon)\subseteqq A(\varepsilon')\) for \(\varepsilon<\varepsilon'\), once again, as in earlier cases, \(\varepsilon\) need not range over all positive numbers, but only over a sequence converging to zero.

If, to begin with, the functions \(f_n(x)\) are continuous, then (by \Go{en-f-393}{p. 393}) each \(\varphi_{mn}(x)\) is continuous; so \(A_{mn}(\varepsilon)\) is an \(F\), \(A_m(\varepsilon)\) an \(F_\delta=F\), \(A(\varepsilon)\) an \(F_\sigma\), and \(C\) an \(F_{\sigma\delta}\). Thus the theorem that for a sequence of functions continuous on \(A\) the points of convergence form an \(F_{\sigma\delta}\) and the other points a \(G_{\delta\sigma}\) also holds when the function values belong to a complete space.

If in defining \(A_{mn}(\varepsilon)\) we had used the inequality \(\varphi_{mn}(x)<\varepsilon\) instead of \(\leqq\varepsilon\), we would have found this set \NFolio{399}to be a \(G\), \(A_m(\varepsilon)\) a \(G_\delta\), \(A(\varepsilon)\) a \(G_{\delta\sigma}\), and \(C\) a \(G_{\delta\sigma\delta}\): a less precise result than the one above.

If the functions \(f_n(x)\) are of class \((M,N)\) and their values belong to a complete space with an at most countable dense subset, then it follows again from \Go{en-f-392}{p. 392} that the functions \(\varphi_{mn}(x)\) are of class \((M,N)\); then \(A_{mn}(\varepsilon)\) is an \(N\), \(A_m(\varepsilon)\) an \(N_\delta=N\), \(A(\varepsilon)\) an \(N_\sigma\), and \(C\) an \(N_{\sigma\delta}\): the points of convergence form a set \(N_{\sigma\delta}\) and the others a set \(M_{\delta\sigma}\), just as for real functions.

\UnitStart{K10}{1}{Chap. X. Contents of Point Sets}{1}
\ChapNo{Tenth Chapter.}
\ChapTitle{Contents of Point Sets.}
\UnitStart{K10-1}{2}{§ 1. The Problem of Determining Content}{2}
\SecTitle{§ 1. The Problem of Determining Content.}
Already in elementary geometry, and then in integral calculus, certain point sets \(A\) of Euclidean space \(E_3\) are assigned a \emph{volume} \(f_3(A)\), certain ones an \emph{area} \(f_2(A)\), and certain ones a \emph{length} \(f_1(A)\). Sets with nonvanishing volume are called \emph{solids} and have no (or, if you like, “infinitely large”) area and no length; sets with nonvanishing area are called \emph{surfaces} and have no length, but do have vanishing volume; sets with nonvanishing length are called \emph{lines} or curves and have vanishing area and vanishing volume. All this seems quite clear for sets of an elementary character; but even a set such as that of the rational points of a cube leaves us at a loss, since it bears little resemblance to solids, surfaces, or lines. Set theory must therefore try to see whether, and to what extent, we can assign to an arbitrary set \(A\) numerical measures \(f_1(A)\), \(f_2(A)\), \(f_3(A)\) that have their ordinary meaning for ordinary point sets. If we add \(f_4(A)=f_5(A)=\ldots=0\) and generalize the problem in the obvious way, we shall try to define, for a point set \(A_n\) in \(n\)-dimensional space, its \emph{\(m\)-dimensional content} \(f_m(A_n)\) at least from a certain index \(m\) onward, allowing or expecting \(f_{m+1}\) to vanish if \(f_m\) is defined. The most important of these contents, and the ones on which the others are based, are the \(n\)-dimensional contents \(f_n(A_n)\) of sets in \(n\)-dimensional space, that is, the lengths of point sets on a line, the areas \NFolio{400}of point sets in the plane, the volumes of point sets in space, and so on; we shall consider these alone and call them simply contents \(f(A)\).

The fundamental importance of the notion of content rests above all on its connection with the \emph{notion of the integral} (\Go{en-K10-5}{§ 5}): the integral of a positive function is simply \emph{defined} as the content of a certain point set.

The theory of content developed in two stages, best characterized by two laws of \emph{additive} behavior. The notion of content at the earlier stage, based on beginnings made by G. Cantor and H. Hankel and completed by G. Peano and C. Jordan, satisfies the equation
\[f(A+B)=f(A)+f(B)\]
for two (or finitely many) pairwise disjoint sets; the notion of content at the later stage, which we owe to E. Borel and H. Lebesgue, satisfies the equation
\[f(A+B+C+\ldots)=f(A)+f(B)+f(C)+\ldots\]
for finitely or countably many summands. The earlier stage corresponds to Riemann’s notion of the integral, the later to Lebesgue’s. The passage from the finite to the countable in the newer theory of content and integration may be called one of the greatest advances in mathematics, for the very simple reason that \emph{sequences} (of numbers, functions, points, sets) are, after all, the foundation of analysis: the stronger sum law lets us carry the notion of content straight over from sequences of sets to their sum and intersection, and likewise the notion of the integral from sequences of functions to their limit.

We shall treat the notion of content \emph{constructively}, that is, we shall define the numbers \(f(A)\) by a definite rule and develop their properties. In choosing this rule we are guided, of course, by certain requirements on content. H. Lebesgue attempted an \emph{axiomatic} treatment based on such requirements alone, but did not bring it to completion. We will in any case postulate the finite sum law and, if possible, the countable one as well, and further require that \emph{congruent}\Fn{This notion is to be understood here in the sense of elementary geometry; the sets in question can be put into one-to-one, distance-preserving correspondence.} sets have equal content; finally, to determine a factor of proportionality common to all contents, and in particular to rule out the vanishing \NFolio{401}of all contents, we will fix the unit of volume, that is, assign content 1 to an \(n\)-dimensional cube with side length 1. Accordingly Lebesgue formulates the problem as that of assigning to every (bounded) set \(A\) of the space \(E_n\) a number \(f(A)\geqq 0\) as its content, under the following conditions:

\((\alpha)\) Congruent sets have the same content.

\((\beta)\) The unit cube has content 1.

\((\gamma)\) We have \(f(A+B)=f(A)+f(B)\).

\((\delta)\) We have \(f(A+B+C+\ldots)=f(A)+f(B)+f(C)+\ldots\) for a bounded sum of countably many sets.

\emph{This problem} (with the countable sum axiom \((\delta)\) retained and the problem extended to all bounded sets) \emph{is, however, insoluble}, already for sets on a line, and all the more so for \(n\)-dimensional sets.\Fn{A determination of \(n\)-dimensional content meeting the requirements above would also give one of \((n-1)\)-dimensional content. To each \((n-1)\)-dimensional set \(B\) let us assign the \(n\)-dimensional cylindrical solid \(A\) with base \(B\) and height 1, that is, the set of points \(x=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1},\penalty300 x_n)\) for which \(y=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1})\) is a point of \(B\) and \(0\leqq x_n\leqq 1\), and define \(f_{n-1}(B)=f_n(A)\).} We prove this by splitting the unit segment \(A\) \((0\leqq x<1)\), which is supposed to have content \(f(A)=1\), into countably many congruent (more precisely, equal by decomposition) summands that would therefore have to have equal content and thus overturn axiom \((\delta)\). First let \(x\) range over all real numbers and assign the same point of \(A\) to two numbers whose difference is an integer: geometrically speaking, we wind the straight line in which \(A\) lies around the circumference of a circle of radius \(\frac{1}{2\pi}\), which is thus put in one-to-one correspondence with \(A\). Two sets of the form
\[A_0=\{x,y,z,\ldots\},\quad A_1=\{x+\alpha,y+\alpha,z+\alpha,\ldots\}\]
are directly congruent on the circle, since \(A_1\) comes from \(A_0\) by a translation through the arc \(\alpha\). On the unit segment they are equal by decomposition. For if we assume \(0<\alpha<1\), as we obviously may, and decompose \(A_0\) according to the inequalities \(0\leqq x<1-\alpha\) and \(1-\alpha\leqq x<1\) into \(A_0=B_0+C_0\), and \(A_1\) according to the inequalities \(0\leqq x<\alpha\) and \(\alpha\leqq x<1\) into \(A_1=C_1+B_1\), then \(B_1\) comes from \(B_0\) by translation by \(\alpha\) and \(C_1\) from \(C_0\) by translation by \(\alpha-1\); \(B_1\) is congruent to \(B_0\) and \(C_1\) to \(C_0\). So by the requirements \((\alpha)(\gamma)\), \(A_0\) and \(A_1\) have the same content.

Now if \(\alpha\) is an \emph{irrational} number, each point \(x\) has a corresponding countable set
\[P_x=\{\ldots,x-2\alpha,x-\alpha,x,x+\alpha,x+2\alpha,\ldots\},\]
\NFolio{402}something like the set of vertices of a regular polygon inscribed in the circle, except that it has infinitely many sides and does not close; two distinct sets \(P_x\), \(P_y\) have no point in common. We now choose exactly one point \(x\) from each set \(P_x\) and call the set of these points \(A_0=\{x,y,\ldots\}\), and further, for integral \(m\), let
\[A_m=\{x+m\alpha,y+m\alpha,\ldots\}\]
be the set that comes from \(A_0\) on the circle by translation through the arc \(m\alpha\). Then
\[A=\sum_mA_m=A_0+A_1+A_{-1}+A_2+A_{-2}+\ldots,\]
and all the \(A_m\) have the same content \(f(A_m)=f(A_0)\). The finite sum axiom \((\gamma)\), since for every natural number \(n\) we have
\[1=f(A)\geqq f(A_1)+f(A_2)+\ldots+f(A_n)=n\cdot f(A_0),\]
would then require \(f(A_0)=0\), and that violates the countable sum axiom \((\delta)\).

Curiously, even without requirement \((\delta)\) the problem of content has no solution for all bounded sets, at least in space of three or more dimensions (cf. the Appendix).

We shall touch only briefly on the \emph{preliminary stage in elementary geometry} on which the later notions of content rest. As our elementary figure we use on the straight line the \emph{segment}, in the plane the \emph{triangle}, in space the \emph{tetrahedron}, and in \(n\)-dimensional space the “simplex” determined by \(n+1\) points \(a,\penalty300 b,\penalty300 \ldots,\penalty300 l\), namely the set of points \(x\) whose rectangular coordinates are given by
\[x_i=\alpha a_i+\beta b_i+\ldots+\lambda l_i\quad(i=1,2,\ldots,n),\]
where the numbers \(\alpha,\penalty300 \beta,\penalty300 \ldots,\penalty300 \lambda\) are \emph{nonnegative} and
\[\alpha+\beta+\ldots+\lambda=1.\]
To this set\Fn{It is the smallest convex set (cf. \Go{en-f-329}{p. 329}) that contains the points \(a,\penalty300 b,\penalty300 \ldots,\penalty300 l\).} we assign as content the absolute value of the determinant
\[\left|\begin{array}{cccc}a_1&b_1&\ldots&l_1\\ a_2&b_2&\ldots&l_2\\ \cdot&\cdot&\ldots&\cdot\\ a_n&b_n&\ldots&l_n\\ 1&1&\ldots&1\end{array}\right|,\]
divided by \(n!\); with this invariant under motions as the basis of all that follows, Lebesgue’s requirement \((\alpha)\) for congruent sets, as \NFolio{403}well as requirement \((\beta)\) for the unit cube, is guaranteed from the outset.

For convenience of expression we choose the terms for the case of the \emph{plane}. The sets just described are then (closed) \emph{triangles} \(D\) (including the boundary), which may reduce to segments or points; we also count the empty set among them. Let a sum
\[P=\gS(D_1,D_2,\ldots,D_n)\]
of finitely many such triangles be called a (closed) \emph{polygon}.\Fn{It may break up into several disjoint polygons, contain segments jutting out into the complementary region, and in general take a great variety of other shapes. Note that we now call polygonal surfaces polygons, whereas in \Go{en-K8-11}{Chap. VIII, § 11} we used the term for polygonal outlines.} Since the intersection of two triangles is a polygon, the sum and intersection of two polygons are again polygons; the polygons form a ring. In particular, the representation above can be made so that no two triangles have any interior points in common; in that case we define the content of the polygon as the sum of the contents of the triangles
\[f(P)=f(D_1)+f(D_2)+\ldots+f(D_n).\]
It remains to show, in the familiar way, that this number does not depend on the decomposition into triangles. If \(P\), \(Q\) are closed polygons with intersection \(R\) and sum \(S\), they can be represented as
\[P=\gS(R,P'),\quad Q=\gS(R,Q'),\quad S=\gS(R,P',Q'),\]
where \(P'\), \(Q'\) are also closed polygons with no interior point in common with one another or with \(R\); from the equations \(f(P)=f(R)+f(P')\) and so on, we then have
\[f(P)+f(Q)=f(R)+f(S).\]
We shall call this the \emph{symmetry formula} for polygon contents, recalling that \(S\), \(R\) are the elementary symmetric sets of \(P\), \(Q\) (\Go{en-K1-6}{Chap. I, § 6}).

\UnitStart{K10-2}{2}{§ 2. The Peano–Jordan Content}{0}
\SecTitle{§ 2. The Peano–Jordan Content.}
In what follows we are concerned only with bounded sets. We define:

\emph{The outer content \(\varphi(A)\) of a set \(A\) is the greatest lower bound of the contents of the polygons that enclose it.}

Thus if \(P\) denotes a closed polygon \(\supseteqq A\), \NFolio{404}we always have \(f(P)\geqq\varphi(A)\), whereas for every positive \(\varepsilon\) we can specify at least one \(P\) such that
\[f(P)<\varphi(A)+\varepsilon;\]
we shall call this the \(\varepsilon\)-condition for \(P\).

For a polygon itself, \(\varphi(P)=f(P)\).

If every polygon \(P\) that encloses \(A\) also encloses \(A'\), then \(\varphi(A)\geqq\varphi(A')\). In particular, this is the case for \(A\supseteqq A'\). But it also holds for \(A'=A_\alpha\), since the \(P\) are closed sets; so \(\varphi(A)\geqq\varphi(A_\alpha)\) and at the same time \(\varphi(A_\alpha)\geqq\varphi(A)\), hence
\[\varphi(A)=\varphi(A_\alpha).\]
\emph{The outer content of a set remains unchanged when its accumulation points are added.} For example, the set of rational points of the unit square has outer content 1.

Let \(A_1\), \(A_2\) be two bounded sets, and let
\[A=\gS(A_1,A_2),\quad A'=\gD(A_1,A_2).\]
We enclose \(A_1\), \(A_2\) in polygons \(P_1\), \(P_2\) according to the \(\varepsilon\)-condition and put
\[P=\gS(P_1,P_2),\quad P'=\gD(P_1,P_2).\]
Since \(P\supseteqq A\), \(P'\supseteqq A'\), the symmetry formula for polygon contents gives
\[\begin{aligned}\varphi(A_1)+\varphi(A_2)+2\varepsilon&>f(P_1)+f(P_2)\\&=f(P)+f(P')\\&\geqq\varphi(A)+\varphi(A'),\end{aligned}\]
hence
\[\varphi(A)+\varphi(A')<\varphi(A_1)+\varphi(A_2)+2\varepsilon\]
for every positive \(\varepsilon\), and therefore
\[\varphi(A)+\varphi(A')\leqq\varphi(A_1)+\varphi(A_2),\tag{1}\]
which we may again call the \emph{symmetry formula for outer contents}.

We single out a case in which equality holds. If \(A_1\), \(A_2\) can be enclosed in polygons \(Q_1\), \(Q_2\) with no interior point in common, enclose \(A\) in a polygon \(P\) according to the \(\varepsilon\)-condition; the polygons \(P_1=\gD(P,Q_1)\), \(P_2=\gD(P,Q_2)\) enclose \(A_1\), \(A_2\) and have no interior point in common. Since \(P\supseteqq\gS(P_1,P_2)\), we have
\[\varphi(A)+\varepsilon>f(P)\geqq f(P_1)+f(P_2)\geqq\varphi(A_1)+\varphi(A_2),\]
so \(\varphi(A)\geqq\varphi(A_1)+\varphi(A_2)\) and, together with (1),
\[\varphi(A)=\varphi(A_1)+\varphi(A_2).\]
In particular, this holds if \(A_1\) lies in a polygon \(P\) with which \NFolio{405}\(A_2\) has no point in common (\(A_1\subseteqq P\), \(A_2\subseteqq E-P\)). Thus if \(A\subseteqq B\) are two sets with a polygon between them (\(A\subseteqq P\subseteqq B\)), then
\[\begin{gathered}B-A=(B-P)+(P-A),\\\varphi(B-A)=\varphi(B-P)+\varphi(P-A),\end{gathered}\]
in particular (for \(A=0\))
\[\varphi(B)=\varphi(B-P)+\varphi(P),\]
so
\[\varphi(B)-\varphi(B-A)=\varphi(P)-\varphi(P-A).\]
This formula shows that the expression
\[\psi(A)=\varphi(P)-\varphi(P-A),\]
where \(P\) is a polygon above \(A\), is independent of \(P\); for if \(P\), \(P'\) are two such polygons and \(B\supseteqq\gS(P,P')\), then
\[\varphi(P)-\varphi(P-A)=\varphi(P')-\varphi(P'-A)=\varphi(B)-\varphi(B-A).\]
This number \(\psi(A)\), which depends only on \(A\), is called the \emph{inner content} of \(A\); since by (1) \(\varphi(P)\leqq\varphi(A)+\varphi(P-A)\), we have \(\psi(A)\leqq\varphi(A)\), so the inner content is at most equal to the outer content.

For a polygon \(P\), if we enclose it in itself, \(\psi(P)=\varphi(P)-\varphi(0)=\varphi(P)=f(P)\). In general, when outer and inner content coincide, we define
\[f(A)=\varphi(A)=\psi(A)\]
as the \emph{content} without qualification and call the set \(A\) \emph{measurable} (in the Peano–Jordan sense).

Let \(A_1\), \(A_2\) again be two arbitrary sets, \(A\) their sum and \(A'\) their intersection, and let \(B_1\), \(B_2\), \(B\), \(B'\) be the complements of these sets with respect to a polygon \(P\) enclosing \(A\), so that \(B\) is the intersection and \(B'\) the sum of \(B_1\), \(B_2\). Then the symmetry formula for outer contents
\[\varphi(B)+\varphi(B')\leqq\varphi(B_1)+\varphi(B_2)\]
gives, on subtraction from \(2\varphi(P)\), the \emph{symmetry formula for inner contents}
\[\psi(A)+\psi(A')\geqq\psi(A_1)+\psi(A_2).\tag{2}\]
For two disjoint sets \(A_1\), \(A_2\) we have the \emph{sum formulas}
\[\left\{\begin{aligned}\varphi(A_1+A_2)&\leqq\varphi(A_1)+\varphi(A_2)\\\varphi(A_1+A_2)&\geqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\leqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\geqq\psi(A_1)+\psi(A_2),\end{aligned}\right.\tag{3}\]
the first and fourth of which are special cases of the symmetry formulas. We get the middle ones as follows. We \NFolio{406}enclose \(A_1+A_2\) in a polygon \(P\) and let \(P=A_1+A_2+A_3\). By the relation between outer and inner content and the two formulas (3) already proved, we have
\[\begin{aligned}\varphi(A_1+A_2)-\varphi(A_2)&=\psi(A_1+A_3)-\psi(A_3)\geqq\psi(A_1),\\\psi(A_1+A_2)-\psi(A_1)&=\varphi(A_2+A_3)-\varphi(A_3)\leqq\varphi(A_2).\end{aligned}\]
Two more sum formulas follow from the middle ones by interchanging the indices 1, 2.

Now if \(A_1\), \(A_2\) are two \emph{measurable} sets with sum \(A\) and intersection \(A'\), the symmetry formulas give
\[\psi(A)+\psi(A')\geqq f(A_1)+f(A_2)\geqq\varphi(A)+\varphi(A'),\]
so, since \(\psi\leqq\varphi\) always, \(A\) and \(A'\) are measurable and we have the \emph{symmetry formula for contents}
\[f(A)+f(A')=f(A_1)+f(A_2).\]
\emph{The sum and intersection of two} (or finitely many) \emph{measurable sets are measurable.}

If, further, \(A_1+A_2\) is measurable, then the middle sum formulas give
\[f(A_1+A_2)=\psi(A_1)+\varphi(A_2)=\varphi(A_1)+\psi(A_2),\]
which first of all generalizes the formula that defined inner content:
\[\psi(A)=f(M)-\varphi(M-A),\]
if \(M\) denotes a measurable set \(\supseteqq A\). Besides, if \(A_1\) is measurable, it follows that \(A_2\) is measurable too: \emph{a difference of measurable sets is measurable. The measurable sets form a field.}

If \(A_1\) is measurable, the sum formulas give
\[\varphi(A_1+A_2)=f(A_1)+\varphi(A_2),\quad\psi(A_1+A_2)=f(A_1)+\psi(A_2).\]
In particular, two sets whose difference has (outer) content zero have the same outer content and the same inner content.

A closed triangle \(D\) has the same content as its interior \(\Delta=D_i\), since the border \(D_r\) has content zero (it is a polygon that has degenerated into a sum of segments). We call the \(\Delta\) (including the empty set) \emph{triangular regions} and their sums
\[\Pi=\gS(\Delta_1,\Delta_2,\ldots,\Delta_n)\]
\emph{polygonal regions}; since the intersection of two \(\Delta\) is a \(\Pi\), the polygonal regions too form a ring. They are measurable, and their contents, like those of all measurable sets, of course satisfy the symmetry formula.

\NFolio{407}Removing a \(\Delta\) from a \(D\) gives, as is easy to see, a closed polygon; \(D-\Delta\) is a \(P\), and likewise \(\Delta-D\) is a \(\Pi\). \(D-\Pi\) is an intersection of sets \(D-\Delta\), hence a \(P\), and \(\Delta-P\) is a \(\Pi\). \(P-\Pi\), or more generally \(P-\gD(P,\Pi)\), is a \(P\), being the intersection \(\gD(P,D-\Pi)\) for any \(D\supseteqq\gS(P,\Pi)\); \(\Pi-P\), or \(\Pi-\gD(P,\Pi)\), is a \(\Pi\).

It is now easy to see that the \emph{inner content \(\psi(A)\) of a set is the least upper bound of the contents of all polygonal regions enclosed in it}, a property that could also have served as the definition. For if we enclose \(A\) in a triangular region \(\Delta\) and put \(\Delta=A+B\), then \(\psi(A)=f(\Delta)-\varphi(B)\). If we enclose \(B\) in a \(P\) with \(f(P)<\varphi(B)+\varepsilon\), then
\[\Pi=\Delta-\gD(\Delta,P)\subseteqq A\]
is a polygonal region and
\[f(\Pi)\geqq f(\Delta)-f(P)>\psi(A)-\varepsilon,\]
while on the other hand for every \(\Pi\subseteqq A\) we have \(\psi(A)\geqq\psi(\Pi)=f(\Pi)\); so \(\psi(A)\) is the least upper bound of the \(f(\Pi)\). Since every polygonal region \(\subseteqq A\) also lies in the interior \(A_i\) of \(A\), the analogue of the formula \(\varphi(A)=\varphi(A_\alpha)\) is the formula
\[\psi(A)=\psi(A_i).\]
\emph{The inner content remains unchanged when the border points are left out}; a set without interior points (a border set) always has inner content zero. For example, the set of rational points of the unit square has inner content 0; since it had outer content 1, it is not measurable. The same holds for the set of irrational points. Since every region is dense in itself, and hence \(A_i\) is contained in the \emph{kernel} \(A_k\) of \(A\), we also have \(\psi(A_k)=\psi(A)\); the coherences \(A_h\), \(A_{hh}\), \(\ldots\) and, in the case of a closed set, the derived sets all have the same inner content as \(A\) itself.\Fn{In the case of a closed set this holds for outer content as well (cf. \Go{en-f-414}{p. 414}).} Since, further, every interior point of \(A\) is also a condensation point, and hence \(A_i\) is contained in the set \(A_v=\gD(A,A_\gamma)\), we also have \(\psi(A_v)=\psi(A)\); an at most countable set always has inner content zero.

A polygonal region \(\Pi\) has the same content as the closed polygon \(\Pi_\alpha\) that arises from \(\Pi\) by adding its accumulation points, and a closed polygon \(P\) has the same content as its interior, the polygonal region \(P_i\).\Fn{For \(\Pi=\gS\Delta_m\), \(\Pi_\alpha=\gS\Delta_{m\alpha}\) is a closed polygon. That \(P_i\) is a polygonal region cannot be inferred so directly, since from \(P=\gS D_m\) we can conclude only that \(P_i\supseteqq\gS D_{mi}\). But if we enclose \(P\) in a \(\Delta\) and put \(\Delta-P=\Pi\), then \(P_i=\Delta-\gD(\Delta,\Pi_\alpha)\) is a polygonal region.} On the other hand, for \NFolio{408}every \(D\) there is an enclosing \(\Delta\) with arbitrarily small \(f(\Delta-D)\), so for every \(P=\gS D_m\) there is an enclosing
\[\Pi=\gS\Delta_m,\quad\Pi-P\subseteqq\gS(\Delta_m-D_m)\]
with arbitrarily small \(f(\Pi-P)\), and likewise for every \(\Pi\) there is an enclosed \(P\) with arbitrarily small \(f(\Pi-P)\). Thus we can approximate a \(P\) exactly by an enclosed \(\Pi\) and arbitrarily closely by an enclosing \(\Pi\), and analogously a \(\Pi\) by an enclosing or an enclosed \(P\). So the \(P\) and \(\Pi\) can stand in for one another; \(\varphi(A)\) is also the greatest lower bound of the contents of the enclosing \(\Pi\), and \(\psi(A)\) the least upper bound of the contents of the enclosed \(P\).

\UnitStart{K10-3}{2}{§ 3. The Lebesgue Measure}{0}
\SecTitle{§ 3. The Lebesgue Measure.}
Still working with bounded sets, we give a second definition of the numbers \(\varphi(A)\), \(\psi(A)\), which we now call the \emph{outer} and \emph{inner measure} and, when they are equal, the \emph{measure} \(f(A)\) of the set \(A\). The contents defined in the preceding section will from now on be denoted by \(\varphi_0(A)\), \(\psi_0(A)\), \(f_0(A)\), though the index 0 on \(f_0(A)\) may also be omitted. The sets for which \(f(A)\) exists are called \emph{measurable} (in Lebesgue's sense).

To determine the outer measure we now use sums of sequences of polygons in place of polygons, and here we shall use polygonal regions. By
\[G=\gS(\Pi_1,\Pi_2,\ldots)=\gS\Pi_n\]
we mean the bounded sum of a sequence of \emph{ascending} polygonal regions \(\Pi_1\subseteqq\Pi_2\subseteqq\ldots\); such a polygonal sum is a \emph{region}, and conversely every region can be represented as the sum of the triangular regions with rational vertices that it contains, hence as the sum of a sequence of triangles \(G=\gS(\Delta_1,\Delta_2,\ldots)\) and thus, with \(\Pi_n=\gS(\Delta_1,\penalty300 \Delta_2,\penalty300 \ldots,\penalty300 \Delta_n)\), as the sum of an ascending sequence of polygonal regions. We assign to such a polygonal sum the number
\[g=\lim\pi_n=\lim f(\Pi_n),\]
though of course we do not yet know whether it depends only on the set \(G\) and not also on the representation chosen for the sum. We define:

\emph{The outer measure \(\varphi(A)\) is the greatest lower bound of the numbers \(g\) for all regions \(G\) that contain the set \(A\).}

\NFolio{409}Thus for \(G\supseteqq A\) we always have \(g\geqq\varphi(A)\), whereas for every positive \(\varepsilon\) we can specify a \(G\) with
\[g<\varphi(A)+\varepsilon.\]

For \(A\supseteqq A'\) we obviously have \(\varphi(A)\geqq\varphi(A')\).

We always have
\[\varphi(A)\leqq\varphi_0(A):\]
the outer measure is at most equal to the outer content. For since \(\varphi_0(A)\) is also the greatest lower bound of all the \(f(\Pi)\) for \(\Pi\supseteqq A\) (end of \Go{en-K10-2}{§ 2}), we can find a \(\Pi\supseteqq A\) with \(f(\Pi)<\varphi_0(A)+\varepsilon\); the polygonal sum \(\gS(\Pi,\penalty300 \Pi,\penalty300 \Pi,\penalty300 \ldots)\) then gives \(f(\Pi)\geqq\varphi(A)\), so that \(\varphi_0(A)+\varepsilon>\varphi(A)\) and hence the asserted inequality.

\emph{For a closed set \(A\) we have \(\varphi(A)=\varphi_0(A)\).}

For let us choose \(G\supseteqq A\) according to the \(\varepsilon\)-condition. The set \(A\) is contained in \(\gS(\Pi_1,\Pi_2,\ldots)\), hence, by Borel's theorem, already in a finite sum \(\gS(\Pi_1,\penalty300 \Pi_2,\penalty300 \ldots,\penalty300 \Pi_n)=\Pi_n\), so that
\[\varphi_0(A)\leqq\pi_n\leqq\lim\pi_n<\varphi(A)+\varepsilon.\]
Thus \(\varphi_0(A)\leqq\varphi(A)\), which together with the general formula gives the equality sign.

In particular, for a closed polygon,
\[\varphi(P)=\varphi_0(P)=f(P)\]
is equal to the elementary content.

If \(A_1\), \(A_2\) are two sets with sum \(A\) and intersection \(A'\), we enclose them in two regions
\[G_1=\gS\Pi_{1n},\quad G_2=\gS\Pi_{2n}\]
according to the \(\varepsilon\)-condition and set
\[\begin{aligned}G&=\gS(G_1,G_2),\quad&G'&=\gD(G_1,G_2),\\\Pi_n&=\gS(\Pi_{1n},\Pi_{2n}),\quad&\Pi_n'&=\gD(\Pi_{1n},\Pi_{2n}).\end{aligned}\]
Then
\[G=\gS\Pi_n,\quad G'=\gS\Pi_n';\]
the first formula is evident, and the second comes from
\[G'=\gS\gD(\Pi_{1m},\Pi_{2n})\]
by omitting the terms that, because the sequences \(\Pi_{1n}\), \(\Pi_{2n}\) are ascending, are contained in the terms \(\Pi_n'\).

Now since the \(\Pi_n\), \(\Pi_n'\) again form ascending sequences, the symmetry formula for the contents of polygonal regions gives
\[\begin{aligned}\varphi(A_1)+\varphi(A_2)+2\varepsilon&>\lim(\pi_{1n}+\pi_{2n})\\&=\lim(\pi_n+\pi_n')\\&\geqq\varphi(A)+\varphi(A'),\end{aligned}\]
\NFolio{410}so here too we have the \emph{symmetry formula for outer measures}
\[\varphi(A)+\varphi(A')\leqq\varphi(A_1)+\varphi(A_2).\tag{1}\]

Again we show that in a certain case the equality sign holds. If \(A_1\), \(A_2\) can be enclosed in polygonal regions \(\Gamma_1\), \(\Gamma_2\) with no point in common, enclose \(A\) in a region \(G=\gS\Pi_n\) according to the \(\varepsilon\)-condition. If we set
\[\Pi_{1n}=\gD(\Pi_n,\Gamma_1),\quad\Pi_{2n}=\gD(\Pi_n,\Gamma_2),\]
these polygonal regions form ascending sequences whose sums contain \(A_1\) and \(A_2\); thus
\[\varphi(A)+\varepsilon>\lim\pi_n\geqq\lim(\pi_{1n}+\pi_{2n})\geqq\varphi(A_1)+\varphi(A_2)\]
and accordingly
\[\varphi(A)=\varphi(A_1)+\varphi(A_2).\]
This formula still holds if \(A_1\) lies in a closed polygon \(P\) with which \(A_2\) has no point in common (\(A_1\subseteqq P\), \(A_2\subseteqq E-P\)). For the set \(B=\gD(A_1,P_r)\) of points of \(A_1\) that lie on the border of \(P\) has outer content 0 and all the more has outer measure 0; by (1), \(\varphi(A)\leqq\varphi(A-B)+\varphi(B)=\varphi(A-B)\), so \(\varphi(A-B)=\varphi(A)\) and likewise \(\varphi(A_1-B)=\varphi(A_1)\). The set \(A_1-B=\gD(A_1,P_i)\) lies in the polygonal region \(P_i\), and \(A_2\) in the polygonal region \(\Delta-P\), which is disjoint from it, if \(\Delta\) is a triangular region \(\supseteqq P+A_2\); thus
\[\begin{aligned}\varphi(A-B)&=\varphi(A_1-B)+\varphi(A_2),\\\varphi(A)&=\varphi(A_1)+\varphi(A_2).\end{aligned}\]
It now follows, just as in \Go{en-K10-2}{§ 2}, that the expression
\[\psi(A)=\varphi(P)-\varphi(P-A),\]
where \(P\) is a closed polygon above \(A\), is independent of \(P\); we call it the \emph{inner measure} of \(A\). Comparing it with the inner content
\[\psi_0(A)=\varphi_0(P)-\varphi_0(P-A),\]
where \(\varphi(P)=\varphi_0(P)\) and \(\varphi(P-A)\leqq\varphi_0(P-A)\), gives \(\psi(A)\geqq\psi_0(A)\); the inner measure is at least equal to the inner content. Furthermore, by (1), \(\psi(A)\leqq\varphi(A)\), so the four numbers we have defined stand in the relation
\[\psi_0(A)\leqq\psi(A)\leqq\varphi(A)\leqq\varphi_0(A).\]
Thus the measure certainly exists when the content exists, and all sets measurable in the Peano–Jordan sense are also measurable in Lebesgue's sense; the converse, however, as we shall see, does not hold, so Lebesgue's way of determining measure really does extend the range of measurable sets.

\NFolio{411}Word for word as in \Go{en-K10-2}{§ 2}, we also prove the \emph{symmetry formula for inner measures}
\[\psi(A)+\psi(A')\geqq\psi(A_1)+\psi(A_2)\tag{2}\]
and the sum formulas
\[\left\{\begin{aligned}\varphi(A_1+A_2)&\leqq\varphi(A_1)+\varphi(A_2)\\\varphi(A_1+A_2)&\geqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\leqq\psi(A_1)+\varphi(A_2)\\\psi(A_1+A_2)&\geqq\psi(A_1)+\psi(A_2),\end{aligned}\right.\tag{3}\]
since all this depends, after all, not on the meaning of \(\varphi(A)\), but only on the symmetry formula (1) and the formula defining \(\psi(A)\). \emph{The sum, intersection, and difference of two measurable sets are again measurable; the measurable sets form a field.}

But now something new comes in: the measurable sets form a \(\sigma\)-system (at least in the sense that the \emph{bounded} sum of a sequence of measurable sets is again measurable) and a \(\delta\)-system. For we have:

\emph{If \(A=\gS A_m\) is the sum of an ascending sequence \(A_1\subseteqq A_2\subseteqq\ldots\), then}
\[\varphi(A)=\lim\varphi(A_m).\tag{4}\]
To begin with, we certainly have \(\varphi(A)\geqq\varphi(A_m)\), so \(\varphi(A)\geqq\lim\varphi(A_m)\). Now let us enclose \(A_m\) in a region \(G_m=\gS(\Pi_{m1},\Pi_{m2},\ldots)\) with
\[g_m=\lim_n\pi_{mn}<\varphi(A_m)+\varepsilon.\]
We claim that the sets \(\Pi_{mn}\) can be chosen to be ascending not only in the index \(n\) but also in the index \(m\) (\(\Pi_{1n}\subseteqq\Pi_{2n}\subseteqq\ldots\)). Once \(G_1\) has been chosen, enclose \(A_2\) in \(G_2\) with the inequality
\[g_2<\varphi(A_2)+[\varphi(A_1)+\varepsilon-g_1]\]
and again set
\[G=\gS(G_1,G_2),\quad G'=\gD(G_1,G_2),\]
and so on, as in the proof of the symmetry formula (1). Here
\[G\supseteqq\gS(A_1,A_2)=A_2,\quad G'\supseteqq\gD(A_1,A_2)=A_1,\]
so
\[\begin{aligned}g+\varphi(A_1)&\leqq g+g'=g_1+g_2\\&<\varphi(A_1)+\varphi(A_2)+\varepsilon,\\g&<\varphi(A_2)+\varepsilon.\end{aligned}\]
The region \(G=\gS\Pi_n\) with \(\Pi_n=\gS(\Pi_{1n},\Pi_{2n})\) therefore meets the requirements we wanted to impose on \(G_2\): it contains \(A_2\) with \(g<\varphi(A_2)+\varepsilon\), and \(\Pi_{1n}\subseteqq\Pi_n\). If we change the notation \NFolio{412}and now call \(G\) by the name \(G_2\), we have \(g_2<\varphi(A_2)+\varepsilon\) and \(\Pi_{1n}\subseteqq\Pi_{2n}\). If we proceed with \(G_3\) relative to \(G_2\) as we did with \(G_2\) relative to \(G_1\), and continue in this way, the claim above is proved.

The sum of all the \(G_m\) can now be written, after omitting redundant terms, in the form
\[G=\gS G_m=\gS\Pi_{mn}=\gS\Pi_{mm},\]
where the \(\Pi_{mm}\) again form an ascending sequence. We have
\[\pi_{mm}\leqq\lim_n\pi_{mn}<\varphi(A_m)+\varepsilon\]
and, since \(A\subseteqq G\),
\[\varphi(A)\leqq\lim\pi_{mm}\leqq\lim\varphi(A_m)+\varepsilon.\]
Thus \(\varphi(A)\leqq\lim\varphi(A_m)\), and together with the reverse inequality this gives the asserted equation (4). The proof, as we see, is once again a “diagonal procedure” that turns a double sequence into a single sequence.

For the inner measures of our sets we have \(\psi(A)\geqq\psi(A_m)\) and
\[\psi(A)\geqq\lim\psi(A_m);\]
here the inequality sign cannot in general be dispensed with, as we shall see from an example (\Go{en-f-419}{p. 419}). Now if the sets \(A_m\) are measurable, it follows that
\[\varphi(A)=\lim f(A_m)\leqq\psi(A),\]
and from this we get the measurability of \(A\) along with \(f(A)=\lim f(A_m)\).

By taking complements with respect to a polygon or a measurable set, we get, dually, the theorem:

\emph{If \(A=\gD A_m\) is the intersection of a descending sequence \(A_1\supseteqq A_2\supseteqq\ldots\), then}
\[\psi(A)=\lim\psi(A_m).\tag{5}\]
At the same time
\[\varphi(A)\leqq\lim\varphi(A_m),\]
from which, if the sets \(A_m\) are measurable, we again infer the measurability of \(A\) along with \(f(A)=\lim f(A_m)\). Thus:

\emph{The} (bounded) \emph{sum and the intersection of a sequence of measurable sets are measurable.}

This theorem marks the great advance of Lebesgue's way of determining measure over Peano and Jordan's way of determining content.

Every region is measurable, for \(G=\gS\Pi_n\) is the sum of a sequence of measurable sets (polygonal regions). At the same time, for ascending \(\Pi_n\), we have \(f(G)=\lim f(\Pi_n)\); the numbers \(g\) used before thus turn out to be \NFolio{413}the measures of the corresponding regions, and the outer measure \(\varphi(A)\) is the greatest lower bound of the measures of the regions containing \(A\).

Every closed set \(F\) is measurable, for with respect to an enclosing triangular region its complement \(\Delta-F=G\) is a region, and \(F\) is a difference of regions. We see in the same way that the closed sets are precisely the intersections \(\gD P_n\) of descending sequences of closed polygons, that for \(F=\gD P_n\) we have \(f=f(F)=\lim p_n=\lim f(P_n)\), and that the inner measure \(\psi(A)\) is the least upper bound of the numbers \(f\) for \(F\subseteqq A\), or the least upper bound of the measures of the closed sets contained in \(A\).

For a closed set we found \(f(F)=\varphi(F)=\varphi_0(F)\), the measure equal to the outer content; if we enclose a region \(G\) in a \(D\), so that \(D-G=F\) is closed, then \(f(G)=f(D)-\varphi_0(F)=\psi_0(G)\), the measure of a region equal to its inner content. Thus we get the following summary (Young):

outer content \(=\) greatest lower bound of the contents of the enclosing polygons,

inner content \(=\) least upper bound of the contents of the enclosed polygons,

outer measure \(=\) greatest lower bound of the inner contents of the enclosing regions,

inner measure \(=\) least upper bound of the outer contents of the enclosed closed sets.

The measurable sets also include all those formed from the \(F\) and \(G\) by taking sums and intersections of sequences, that is, the Borel sets (or, as we also say, the sets measurable in Borel's sense) \(F_\sigma\), \(G_\delta\), \(F_{\sigma\delta}\), \(G_{\delta\sigma}\), \(\ldots\).

A countable set, as the sum of an ascending sequence of finite sets, has measure zero. The set of rational points in the unit square has measure 0, that of irrational points measure 1; both sets are measurable in Lebesgue's sense, but not in the Peano–Jordan sense.

Every set \(A\) can be approximated exactly from above by a set \(G_\delta\supseteqq A\) and exactly from below by a set \(F_\sigma\subseteqq A\), that is, so that
\[\varphi(A)=f(G_\delta),\quad\psi(A)=f(F_\sigma).\]
For if we choose a \(G_n\supseteqq A\) with \(f(G_n)<\varphi(A)+\frac{1}{n}\), the intersection \(G_\delta\) of this sequence of regions has measure \(\varphi(A)\); \(F_\sigma\) is formed analogously.

\NFolio{414}A set of positive inner measure has the cardinality of the continuum, since the approximating \(F_\sigma\) can be neither finite nor countable (\Go{en-f-321}{p. 321}).

Since \(A_\alpha-A_i=A_g\) is the \emph{boundary} of \(A\) and is closed, we have
\[\begin{aligned}\varphi_0(A)&=\varphi_0(A_\alpha)=f(A_\alpha),\\\psi_0(A)&=\psi_0(A_i)=f(A_i),\\\varphi_0(A)-\psi_0(A)&=f(A_g)=\varphi_0(A_g);\end{aligned}\]
the difference between the outer and inner content of \(A\) is the measure or outer content of the boundary of \(A\). A set has content when its boundary has measure or content zero.

If \(F\) is closed and \(A\subseteqq F\) is at most countable, then
\[\varphi_0(F)=f(F)=f(F-A)\leqq\varphi_0(F-A)\leqq\varphi_0(F),\]
so \(\varphi_0(F)=\varphi_0(F-A)\). The outer content of a \emph{closed} set does not change when finitely or countably many points are omitted, and so (like the inner content) it equals the outer content of all its derived sets and of its kernel.

For the (bounded) sum \(S=\gS(A_1,A_2,\ldots)\) of an arbitrary sequence of sets we have, since \(S\) is the sum of the ascending sequence of sets \(\gS(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_n)\),
\[\begin{aligned}\varphi(S)&=\lim\varphi\left(\gS(A_1,A_2,\ldots,A_n)\right)\\&\leqq\lim[\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)],\end{aligned}\]
\[\varphi(S)\leqq\varphi(A_1)+\varphi(A_2)+\ldots,\tag{6}\]
a formula which of course makes sense only when the right-hand side converges. For \emph{pairwise disjoint} sets \(A_n\) we also have
\[\begin{aligned}\psi(S)&\geqq\lim\psi(A_1+A_2+\ldots+A_n)\\&\geqq\lim[\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n)],\end{aligned}\]
\[\psi(S)\geqq\psi(A_1)+\psi(A_2)+\ldots.\tag{7}\]
Thus, for measurable sets \(A_n\),
\[f(A_1+A_2+\ldots)=f(A_1)+f(A_2)+\ldots.\]

Furthermore, in the general case we have for the upper and lower limits of the sequence of sets (\Go{en-f-21}{p. 21})
\[M=\Limsup A_n=\gD(S_1,S_2,\ldots),\quad L=\Liminf A_n=\gS(D_1,D_2,\ldots)\]
with
\[S_n=\gS(A_n,A_{n+1},\ldots),\quad D_n=\gD(A_n,A_{n+1},\ldots),\]
so, since the \(S_n\) form a descending sequence and the \(D_n\) an ascending one,
\[\psi(M)=\lim\psi(S_n),\quad\varphi(L)=\lim\varphi(D_n).\]
If, for example, \(M=0\) or the set has inner measure zero, it follows that \(\lim\psi(S_n)=0\) and all the more that \(\lim\psi(A_n)=0\).

\NFolio{415}We ask next when the inequalities for the outer and inner measures of a sum become equations. Let us call the intersection of \(A\) with a measurable set a \emph{set measurable in \(A\)}; this concept of relative measurability is analogous to relative closedness and other relative concepts. Now if \(M\) is a measurable set, \(D=\gD(A,M)\) is measurable in \(A\), and \(S=\gS(A,M)=M+(A-D)\), then by the symmetry and sum formulas
\[\begin{aligned}\varphi(A)+\varphi(M)&\geqq\varphi(D)+\varphi(S)\\&\geqq\varphi(D)+\varphi(A-D)+\psi(M).\end{aligned}\]
Thus, since \(M\) is measurable, \(\varphi(A)\geqq\varphi(D)+\varphi(A-D)\) and finally
\[\varphi(A)=\varphi(D)+\varphi(A-D);\]
likewise
\[\psi(A)=\psi(D)+\psi(A-D).\]
It follows that:

\emph{If \(A=A_1+A_2+\ldots\) is decomposed into finitely or countably many pairwise disjoint sets \(A_n\) measurable in \(A\), then}
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\ldots,\\\psi(A)&=\psi(A_1)+\psi(A_2)+\ldots.\end{aligned}\]
For if \(A_n=\gD(A,M_n)\) is measurable in \(A\), we have first
\[\varphi(A)=\varphi(A_1)+\varphi(A-A_1),\]
then, since \(A_2=\gD(A-A_1,A_2)=\gD(A-A_1,M_2)\) is also measurable in \(A-A_1\),
\[\varphi(A-A_1)=\varphi(A_2)+\varphi(A-A_1-A_2),\]
and, continuing in this way, for \(B_n=A_1+A_2+\ldots+A_n\):
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)+\varphi(A-B_n),\\\psi(A)&=\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n)+\psi(A-B_n).\end{aligned}\]
This proves the assertion for finitely many terms; for countably many we infer on the one hand
\[\varphi(A)\geqq\varphi(A_1)+\varphi(A_2)+\ldots,\]
and in combination with (6) the equality sign, and on the other hand
\[\psi(A)=\psi(A_1)+\psi(A_2)+\ldots,\]
since the descending sequence of the \(A-B_n\) has intersection 0 and by (5) \(\lim\psi(A-B_n)=0\).

Part of this theorem has a converse: \emph{if}
\[\varphi(A)=\varphi(A_1)+\varphi(A_2)+\ldots,\]
\emph{then the sets \(A_n\) are measurable in \(A\).}

\NFolio{416}Take first the case of two terms, \(A=A_1+A_2\). Then by \Go{en-f-413}{p. 413} there is a measurable set (for example a \(G_\delta\)) \(M_1\supseteqq A_1\) with \(f(M_1)=\varphi(A_1)\) and likewise an \(M_2\supseteqq A_2\) with \(f(M_2)=\varphi(A_2)\). If we again set \(M=\gS(M_1,M_2)\), \(M'=\gD(M_1,M_2)\), then
\[\varphi(A)=f(M_1)+f(M_2)=f(M)+f(M')\geqq\varphi(A)+f(M'),\]
so \(f(M')=0\), and \(M'\) and its subsets have measure zero. Thus \(\gD(M_1,A_2)\subseteqq\gD(M_1,M_2)\) has measure 0, and
\[A_1=\gD(A-A_2,M_1)=\gD\left(A,M_1-\gD(M_1,A_2)\right)\]
is the intersection of \(A\) with a measurable set.

For arbitrarily many terms it follows from the assumed equation, by the sum formulas, that
\[\begin{aligned}\varphi(A)&=\varphi(A_1)+\varphi(A_2)+\varphi(A_3)+\ldots\\&\geqq\varphi(A_1)+\varphi(A_2+A_3+\ldots)\geqq\varphi(A),\end{aligned}\]
hence \(\varphi(A)=\varphi(A_1)+\varphi(A-A_1)\), and therefore \(A_1\) and every \(A_n\) are relatively measurable.

Thus the equation \(\varphi(A)=\sum\varphi(A_n)\) entails the equation \(\psi(A)=\sum\psi(A_n)\), whereas the converse does not hold (cf. \Go{en-f-419}{p. 419}).

To bring the \emph{unbounded} sets into consideration as well (we could also have allowed for them from the outset by making suitable modifications), we define for an arbitrary set \(A\) the numbers \(\varphi_0(A)\), \(\psi_0(A)\), \(\varphi(A)\), \(\psi(A)\) as the least upper bounds of the numbers \(\varphi_0(B)\), \(\psi_0(B)\), \(\varphi(B)\), \(\psi(B)\) for all bounded sets \(B\) contained in \(A\), provided that these least upper bounds exist (that is, are finite). If the plane is represented as the sum \(E=\gS E_n\) of an ascending sequence of bounded sets \(E_n\) in such a way that every bounded set is contained in some \(E_n\) (for example, as the sum of concentric disks with radii \(n\)), then, with \(A_n=\gD(A,E_n)\), we have \(A=\gS A_n\), and we easily see that the equations
\[\varphi_0(A)=\lim\varphi_0(A_n)\]
and so on hold, provided that the limits on the right exist. Everything so far, the symmetry formulas, the sum formulas, and so on, thus carries over almost unchanged to those unbounded sets whose outer contents or measures exist.

We may add that some theorems about the measure of point sets may look more familiar when expressed in the language of \emph{probability theory}. If two sets \(P\) and \(M\) are measurable and, in particular, \(M\) has positive measure, we can define, for \(P\subseteqq M\), the quotient \(f(P):f(M)\) or, \NFolio{417}in the general case, the quotient \(f\left(\gD(P,M)\right):f(M)\) as the \emph{probability} that a point of \(M\) belongs to the set \(P\). If we consider only subsets of a fixed set \(M\) of measure 1, then \(f(P)=p\) is the probability that a point belongs to the set \(P\). If \(P=\gS(P_1,P_2)\) and \(P'=\gD(P_1,P_2)\), then \(p+p'=p_1+p_2\); \(p\) is the probability that a point belongs to \(P_1\) or \(P_2\), and \(p'\) the probability that a point belongs to both \(P_1\) and \(P_2\). If \(P_1\), \(P_2\) have no point in common, then \(p=p_1+p_2\). Furthermore, \(p'=p_1\cdot\frac{p'}{p_1}\) (for \(p_1>0\)); the probability that a point belongs to both \(P_1\) and \(P_2\) is the probability that it belongs to \(P_1\) multiplied by the probability that a point of \(P_1\) belongs to \(P_2\). The formula \(p'=p_1p_2\), which holds for so-called “independent” events, is of course not correct here in general. It also goes without saying that under this definition (arbitrary, after all, in its entirety), probability 0 does not express impossibility, nor probability 1 certainty; for 0 is the probability that a point belongs to a set of measure zero (which can still have the cardinality of the continuum).

\UnitStart{K10-4}{2}{§ 4. Examples and Applications}{0}
\SecTitle{§ 4. Examples and Applications.}
I. \emph{Linear regions and closed sets.} The measure of a bounded linear region \(G\supset 0\) is very easy to determine; \(G\) is a sum (\Go{en-f-330}{p. 330}) of finitely or countably many connected regions, that is, open intervals (\(a<x<b\)), and if \(\delta=b-a\) denotes the length of such an interval \(\Delta=[a,b]\), then
\[G=\Delta_1+\Delta_2+\ldots,\quad f(G)=\delta_1+\delta_2+\ldots.\]
We find the measure of a bounded closed set \(F\) by taking a complement: enclose \(F\) in an open interval \(\Delta\); then \(\Delta-F=G\) is a region and \(f(F)=\delta-f(G)\).

If we represent \(G=\gS(\Delta_1,\Delta_2,\ldots)\) as the sum of intervals that are not pairwise disjoint, then \(f(G)\leqq\delta_1+\delta_2+\ldots\).

We already know \emph{that a region dense} in, for example, the unit segment \(\Delta(0<x<1)\) \emph{can have arbitrarily small measure}; if \(R=\{r_1,r_2,\ldots\}\) is a countable set dense in \(\Delta\), say the set of rational numbers between 0 and 1, and if for \(r_n\) we choose an enclosing interval \(\Delta_n\subseteqq\Delta\), then the region \(G=\gS\Delta_n\), dense in \(\Delta\), has measure \(f(G)\leqq\sum\delta_n\), and this sum can be chosen to converge and to be arbitrarily small. If \(D(0\leqq x\leqq 1)\) is the closed unit segment, then the closed set \NFolio{418}\(F=D-G\) is \emph{nowhere dense} in \(D\), and yet its measure can come arbitrarily close to 1. The measure \(f(G)=\psi_0(G)\) is the inner content of \(G\), and the measure \(f(F)=\varphi_0(F)\) is the outer content of \(F\), while the outer content is \(\varphi_0(G)=1\) and the inner content \(\psi_0(F)=0\).

Cantor's nowhere dense perfect set \(F\), consisting of the numbers in \(D\) that have a triadic expansion without ones (\Go{en-f-254}{p. 254}), has measure zero; for the region \(G=D-F\) is the sum of pairwise disjoint intervals, one of length \(\frac{1}{3}\), two of length \(\frac{1}{9}\), four of length \(\frac{1}{27}\), and so on, and has measure \(\frac{1}{3}\{1+\frac{2}{3}+(\frac{2}{3})^2+\ldots\}=1\). The construction can easily be changed so that \(F\) has positive measure. For example, if
\[G=\left[\frac{1}{3},\frac{2}{3}\right]+\left[\frac{4}{27},\frac{5}{27}\right]+\left[\frac{22}{27},\frac{23}{27}\right]+\ldots,\]
that is, if \(G\) is formed by taking the middle third of the unit segment, the middle ninths of the remaining segments, then the middle \(27\)ths, and so on, then
\[f(G)=\frac{1}{3}+\frac{2}{3}\frac{1}{9}+\frac{2\cdot 8}{3\cdot 9}\frac{1}{27}+\frac{2\cdot 8\cdot 26}{3\cdot 9\cdot 27}\frac{1}{81}+\ldots<\frac{1}{3}+\frac{1}{9}+\frac{1}{27}+\ldots=\frac{1}{2};\]
\(G\) is dense in \(D\) and the remaining nowhere dense perfect set \(F=D-G\) has measure \(>\frac{1}{2}\).

One more thing about Cantor's perfect set \(F\) of measure zero: all subsets of \(F\) of course also have measure zero, and since \(F\) is of cardinality \(\aleph\), that of the continuum, the system of these subsets is of cardinality \(2^{\aleph}\). \emph{Thus there are just as many measurable sets \((2^{\aleph})\) as there are sets altogether.}

\emph{On the other hand, there are also \(2^{\aleph}\) nonmeasurable sets.} We split the unit segment \(A\) (\Go{en-f-402}{p. 402}) into
\[A=\sum A_m=\ldots+A_{-1}+A_0+A_1+\ldots\]
in such a way that the \(A_m\) were pairwise equal by decomposition (actually congruent when \(A\) is wound around the circumference of a circle). It is easy to see that all these sets must have the same outer and the same inner measure; for example, we had \(A_0=B_0+C_0\), \(A_1=B_1+C_1\), with \(B_0\) congruent to \(B_1\) and \(C_0\) to \(C_1\); moreover, \(B_0\) and \(C_0\) were \emph{relatively measurable} in \(A_0\), namely intersections of \(A_0\) with intervals (bounded on one side), and likewise \(B_1\) and \(C_1\) were measurable in \(A_1\). Thus
\[\varphi(A_1)=\varphi(B_1)+\varphi(C_1)=\varphi(B_0)+\varphi(C_0)=\varphi(A_0),\]
and likewise \(\psi(A_1)=\psi(A_0)\). The sets \(A_m\) are nonmeasurable; by \(1=f(A)\geqq\sum\psi(A_m)\) their inner measure is zero; their outer measure is positive, for otherwise \(f(A)\leqq\sum\varphi(A_m)\) would also vanish. We formed one of these sets, \(A_0\), by choosing one point from each of \(\aleph\) pairwise disjoint, \NFolio{419}countable sets, the \(P_x\) of that discussion, and this choice can be made in \(\aleph_0^{\aleph}=2^{\aleph}\) ways.

With the natural number \(n\) fixed, the sets \(A_{m+1}+A_{m+2}+\ldots+A_{m+n}\) are also pairwise equal by decomposition in the same way as above (congruent on the circle) and have the same outer as well as the same inner measure; the latter again turns out to be \(=0\). Thus
\[\psi(A_1+A_2+\ldots+A_n)=\psi(A_1)+\psi(A_2)+\ldots+\psi(A_n),\]
whereas the equation
\[\varphi(A_1+A_2+\ldots+A_n)=\varphi(A_1)+\varphi(A_2)+\ldots+\varphi(A_n)\]
certainly cannot remain correct beyond a certain \(n\), since the left-hand side stays \(\leqq 1\) (cf. \Go{en-f-416}{p. 416}).

If we now set
\[P_n=A_0+A_1+A_{-1}+\ldots+A_n+A_{-n},\]
then \(A=\gS(P_1,P_2,\ldots)\) is the sum of an ascending sequence of sets, and accordingly \(\varphi(P_n)\) converges to \(\varphi(A)=1\), whereas \(\psi(P_n)=0\) does not converge to \(\psi(A)=1\). In the same way we can form a descending sequence of sets whose outer measure does not converge to that of their intersection (cf. \Go{en-f-412}{p. 412}).

By the first three of Lebesgue's postulates (\Go{en-f-401}{p. 401}), the sets \(A_m\) would have to be assigned content zero; we see that the reach of these requirements is by no means exhausted and that the question of a possible way of determining content that would cover still more sets remains open.

II. \emph{Sets of dyadic fractions.} Let us take an irrational\Fn{We restrict ourselves to these numbers because the dyadic expansion is unique; of course, it would also suffice to exclude the dyadic rational numbers or to give preference to one of their two dyadic expansions.} number \(x\) between 0 and 1 and expand it as a dyadic fraction:
\[x=\frac{x_1}{2}+\frac{x_2}{2^2}+\frac{x_3}{2^3}+\ldots=(x_1,x_2,x_3,\ldots)\quad(x_n=0,1).\]
Suppose there are \(p\) zeros and \(q=n-p\) ones among the first \(n\) digits. Then we have the theorem (E. Borel):

\emph{The set of \(x\) for which \(\lim\frac{p}{n}=\frac{1}{2}\) has measure 1.}

Or: the complement, that is, the set of \(x\) for which \(\frac{p}{n}\) either does not converge at all or does not converge to \(\frac{1}{2}\), has measure 0. Thus there is a probability of 1 that \NFolio{420}the dyadic expansion of \(x\) has asymptotically as many zeros as ones.

This theorem is curious. On the one hand it looks like a plausible extension of the “law of large numbers” to infinity; on the other hand, the existence of a limit for a sequence of numbers, and a prescribed limit at that, is after all a very special case that one would judge a priori to be extremely improbable.

To prove the theorem, we first note that the set of \(x\) whose expansion begins with \(n\) given digits \(a_1\), \(a_2\), \(\ldots\), \(a_n\) is obviously the set of irrational points of the segment
\[\frac{a_1}{2}+\ldots+\frac{a_n}{2^n}<x<\frac{a_1}{2}+\ldots+\frac{a_n+1}{2^n},\]
so it has measure \(\frac{1}{2^n}\) (the set of rational points, being of measure 0, does not enter into consideration). The set of \(x\) for which there are \(p\) zeros and \(q\) ones among the first \(n\) digits consists of \(\binom{n}{p}=\frac{n!}{p!q!}\) such pairwise disjoint segments, and therefore has measure \(\binom{n}{p}\frac{1}{2^n}\).

Next let \(\varepsilon\) be a positive number and let \(M(n,\varepsilon)\) be the set of those \(x\) for which \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\). The measure of this set, which is still made up of a finite number of the sets just considered, is
\[m(n,\varepsilon)=\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n},\]
with the sum \(\overset{*}{\sum}\) taken over those \(p\) for which \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\).

To estimate this number by elementary means, we repeatedly apply the differentiation operation \(x\frac{\partial}{\partial x}-y\frac{\partial}{\partial y}\) to the identity
\[\sum\binom{n}{p}x^py^q=(x+y)^n,\]
which holds for arbitrary \(x\), \(y\) (the sum is to run over all \(p=0,\penalty300 1,\penalty300 \ldots,\penalty300 n\) and \(q=n-p\)). If we set
\[u=x+y,\quad v=x-y,\]
it follows that
\[\begin{aligned}&\sum\binom{n}{p}x^py^q=u^n,\\&\sum\binom{n}{p}(p-q)x^py^q=nu^{n-1}v,\\&\sum\binom{n}{p}(p-q)^2x^py^q=nu^n+n(n-1)u^{n-2}v^2,\end{aligned}\]
\NFolio{421}\[\begin{aligned}\sum\binom{n}{p}(p-q)^3x^py^q&=n(3n-2)u^{n-1}v+n(n-1)(n-2)u^{n-3}v^3,\\\sum\binom{n}{p}(p-q)^4x^py^q&=n(3n-2)u^n+n(n-1)(6n-8)u^{n-2}v^2\\&\quad+n(n-1)(n-2)(n-3)u^{n-4}v^4.\end{aligned}\]
Thus for \(x=y=\frac{1}{2}\) we have
\[\sum\binom{n}{p}(p-q)^4\frac{1}{2^n}=3n^2-2n<3n^2\]
or
\[\sum\binom{n}{p}\frac{1}{2^n}\left(\frac{p}{n}-\frac{1}{2}\right)^4<\frac{3}{16}\frac{1}{n^2}.\]
From this it follows that
\[\begin{gathered}\frac{3}{16}\frac{1}{n^2}>\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n}\left(\frac{p}{n}-\frac{1}{2}\right)^4\geqq\varepsilon^4\cdot\overset{*}{\sum}\binom{n}{p}\frac{1}{2^n},\\m(n,\varepsilon)<\frac{3}{16\varepsilon^4}\cdot\frac{1}{n^2}.\end{gathered}\]
Now let \(M(\varepsilon)=\Limsup_n M(n,\varepsilon)\) be the set of \(x\) for which \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\) holds \emph{infinitely often}. Thus
\[\begin{gathered}M(\varepsilon)=\gD\left(S(1,\varepsilon),S(2,\varepsilon),\ldots\right),\\S(n,\varepsilon)=\gS\left(M(n,\varepsilon),M(n+1,\varepsilon),\ldots\right).\end{gathered}\]
The measure of \(S(n,\varepsilon)\) satisfies
\[s(n,\varepsilon)\leqq m(n,\varepsilon)+m(n+1,\varepsilon)+\ldots<\frac{3}{16\varepsilon^4}\left(\frac{1}{n^2}+\frac{1}{(n+1)^2}+\ldots\right);\]
since the series \(\sum\frac{1}{n^2}\) converges, the measure of \(M(\varepsilon)\) is therefore
\[m(\varepsilon)=\lim s(n,\varepsilon)=0.\]
The set \(M(\varepsilon)\) thus has measure zero, and so does the set
\[M=\gS_\varepsilon M(\varepsilon)=\gS\left(M(1),M(\frac{1}{2}),M(\frac{1}{3}),\ldots\right),\]
and this is precisely the set of those \(x\) for which it is not the case that \(\lim\frac{p}{n}=\frac{1}{2}\) (whether the limit does not exist or is not \(\frac{1}{2}\)), that is, those for which there is a positive number \(\varepsilon\) such that \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\) holds infinitely often. The complement of \(M\) therefore has measure 1, which proves Borel's theorem.

By going farther in the chain of identities above, or by bringing in integrals, as is usual in probability theory, we can even prove that with probability 1 the convergence of \(\frac{p}{n}\) to \(\frac{1}{2}\) has a certain strength; for example, for every number \(\vartheta<\frac{1}{2}\) the set of points for which \(\lim\left(\frac{p}{n}-\frac{1}{2}\right)\cdot n^\vartheta=0\) has measure 1.

\NFolio{422}It is evident that a theorem analogous to Borel's holds for triadic fractions and so on; for example, the set of decimal fractions between 0 and 1 that asymptotically contain each digit \(0,\penalty300 1,\penalty300 \ldots,\penalty300 9\) equally often has measure 1. The set of decimal fractions in which a digit is missing has measure zero; so does Cantor's perfect set of triadic fractions in which the digit 1 is missing.

III. \emph{Sets of continued fractions.} Every irrational number \(x\) between 0 and 1 can be expanded in one and only one way as a continued fraction
\[x=1:x_1+1:x_2+1:x_3+\ldots=(x_1,x_2,x_3,\ldots),\]
where the “partial denominators” \(x_n\) are natural numbers.

We want to find, or at least estimate, the measure of the set of those numbers \(x\) whose partial denominators are restricted by inequalities of the form
\[a_n\leqq x_n<b_n\text{ or }a_n\leqq x_n,\]
where the \(a_n\) are natural numbers and the \(b_n\) are natural numbers \(>a_n\) (and so in any case \(\geqq 2\)).

Let us denote the complex of the first \(n\) digits of the continued fraction by \(\xi_n=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)\); this is also to denote the value of the finite continued fraction
\[\xi_n=1:x_1+1:x_2+1:\ldots:x_{n-1}+1:x_n.\]
This \(n\)th convergent is, as is well known, \(\xi_n=\frac{u_n}{v_n}\), where
\[\begin{aligned}u_1&=1,\quad&u_2&=x_2,\quad&u_n&=x_nu_{n-1}+u_{n-2},\\v_1&=x_1,\quad&v_2&=x_2x_1+1,\quad&v_n&=x_nv_{n-1}+v_{n-2};\end{aligned}\]
to make the recurrence formulas for \(n>2\) apply to \(n=1,2\) as well, we must also set
\[\begin{aligned}u_{-1}&=1,\quad&u_0&=0,\\v_{-1}&=0,\quad&v_0&=1.\end{aligned}\]
In general, \(u_{n-1}v_n-u_nv_{n-1}=(-1)^n\).

The set \(M(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_n)=M(\xi_n)\) of the \(x\) that begin with \(n\) given digits is the set of irrational numbers in the interval with endpoints
\[(x_1,x_2,\ldots,x_n)=\xi_n=\frac{u_n}{v_n}\]
and
\[(x_1,x_2,\ldots,x_n,1)=(\xi_n,1)=\frac{u_n+u_{n-1}}{v_n+v_{n-1}}.\]
The length of this interval, or the measure of that set, is
\[m(\xi_n)=\left|\frac{u_n}{v_n}-\frac{u_n+u_{n-1}}{v_n+v_{n-1}}\right|=\frac{1}{v_n(v_n+v_{n-1})}=\frac{1}{v_{n-1}}\left(\frac{1}{v_n}-\frac{1}{v_n+v_{n-1}}\right),\]
\NFolio{423}or, if we bring out the dependence on the last digit \(x_n\),
\[m(\xi_n)=m(\xi_{n-1},x_n)=\frac{1}{v_{n-1}}\left(\frac{1}{x_nv_{n-1}+v_{n-2}}-\frac{1}{(x_n+1)v_{n-1}+v_{n-2}}\right).\]
The sets that appear below are finite or countable sums of such intervals (apart from the rational numbers), which for a given \(n\) are pairwise disjoint because the continued fraction representation is unique.

We now hold only the first \(n-1\) digits \(\xi_{n-1}=(x_1,\penalty300 x_2,\penalty300 \ldots,\penalty300 x_{n-1})\) fixed,\Fn{It is clear how this and what follows are to be understood for \(n=1\).} while we restrict \(x_n\) by the condition \(a\leqq x_n<b\) (\(a<b\) being natural numbers). Let the set of these numbers \(x\) be
\[P(\xi_{n-1})=M(\xi_{n-1},a)+M(\xi_{n-1},a+1)+\ldots+M(\xi_{n-1},b-1);\]
its measure, by the formula above, is
\[p(\xi_{n-1})=\frac{1}{v_{n-1}}\left(\frac{1}{av_{n-1}+v_{n-2}}-\frac{1}{bv_{n-1}+v_{n-2}}\right).\]
If the digit \(x_n\) is bounded on only one side by \(a\leqq x_n\), we get
\[P(\xi_{n-1})=M(\xi_{n-1},a)+M(\xi_{n-1},a+1)+\ldots\]
and
\[p(\xi_{n-1})=\frac{1}{v_{n-1}}\cdot\frac{1}{av_{n-1}+v_{n-2}};\]
there is no need to consider this case separately if we admit, in the usual way, the improper value \(b=\infty\). If finally \(a=1\) as well, we get back the set \(M(\xi_{n-1})\) of all continued fractions beginning with \(\xi_{n-1}\), with measure
\[m(\xi_{n-1})=\frac{1}{v_{n-1}}\cdot\frac{1}{v_{n-1}+v_{n-2}}.\]
From this it follows that
\[\frac{p(\xi_{n-1})}{m(\xi_{n-1})}=\frac{v_{n-1}+v_{n-2}}{av_{n-1}+v_{n-2}}-\frac{v_{n-1}+v_{n-2}}{bv_{n-1}+v_{n-2}}\]
or, with
\[\begin{gathered}\vartheta=\frac{v_{n-2}}{v_{n-1}}:\\\frac{p(\xi_{n-1})}{m(\xi_{n-1})}=\frac{1+\vartheta}{a+\vartheta}-\frac{1+\vartheta}{b+\vartheta}=\varphi(a,b,\vartheta).\end{gathered}\]
Now \(\vartheta\) lies between 0 and 1, since the numbers \(v_n\) increase with the index; so if we denote the minimum and maximum of the function \(\varphi(a,b,\vartheta)\) on the interval \(0\leqq\vartheta\leqq 1\) by
\[\varrho=\varrho(a,b),\quad\sigma=\sigma(a,b),\]
where \(0<\varrho\leqq\sigma\leqq 1\) by the meaning of this function, then
\[\varrho\cdot m(\xi_{n-1})\leqq p(\xi_{n-1})\leqq\sigma\cdot m(\xi_{n-1}).\]
\NFolio{424}Now we let the first \(n-1\) digits vary as well, while keeping the condition \(a\leqq x_n<b\) for \(x_n\) fixed; that is, we form the set
\[M=M(\xi_{n-1})+M(\eta_{n-1})+\ldots\]
of continued fractions whose complex of initial digits \(\xi_{n-1}\) ranges over a set \(\{\xi_{n-1},\eta_{n-1},\ldots\}\) prescribed in some way (at most countable, of course), while all subsequent digits vary freely, and the set
\[P=P(\xi_{n-1})+P(\eta_{n-1})+\ldots\]
of those continued fractions in \(M\) whose \(n\)th digit is also subject to \(a\leqq x_n<b\). Since the measures \(m\), \(p\) of these sets are the sums of the measures of the corresponding terms, we have
\[\varrho m\leqq p\leqq\sigma m,\quad\varrho\leqq\frac{p}{m}\leqq\sigma.\]

Finally, let \(M_n\) be the set of continued fractions for which we have simultaneously
\[a_1\leqq x_1<b_1,\quad a_2\leqq x_2<b_2,\ldots,\quad a_n\leqq x_n<b_n,\]
while the other digits vary freely. Then \(M_n\) stands to \(M_{n-1}\) in just the same relation as \(P\) did to \(M\) above, if \(a\), \(b\) are replaced by \(a_n\), \(b_n\), and for the measures \(m_n\) we find
\[\begin{gathered}\varrho_n\leqq\frac{m_n}{m_{n-1}}\leqq\sigma_n,\\\varrho_n=\varrho(a_n,b_n),\quad\sigma_n=\sigma(a_n,b_n).\end{gathered}\]
Here \(M_0\) is to mean the set of all continued fractions, so \(m_0=1\). Multiplying, we find
\[\varrho_1\varrho_2\ldots\varrho_n\leqq m_n\leqq\sigma_1\sigma_2\ldots\sigma_n.\]
The set \(M=\gD(M_1,M_2,\ldots)\) of continued fractions that satisfy the condition \(a_n\leqq x_n<b_n\) for every \(n\) has, as the intersection of a descending sequence, the measure \(m=\lim m_n\). On the other hand, the products \(\varrho_1\varrho_2\ldots\varrho_n\), which form a descending sequence because \(0<\varrho_n\leqq 1\), also converge to a certain limit \(\varrho_1\varrho_2\ldots\), and likewise the \(\sigma_1\sigma_2\ldots\sigma_n\) converge to \(\sigma_1\sigma_2\ldots\), and finally we have
\[\varrho_1\varrho_2\ldots\leqq m\leqq\sigma_1\sigma_2\ldots.\]
It only remains to determine \(\varrho\) and \(\sigma\). The derivative of the function \(\varphi(a,b,\vartheta)\) in question with respect to \(\vartheta\) has the sign of
\[(a-1)(b-1)-(1+\vartheta)^2,\]
so for \(a=1\) it is always negative, and for \(a>1\) it is always \(\geqq 0\) except in the two “singular” cases \(a=2\), \(b=3\) and \(a=2\), \(b=4\), where it changes sign within \NFolio{425}the interval. Apart from the singular cases, where we find
\[\begin{aligned}\varrho(2,3)&=\frac{1}{6},\quad&\sigma(2,3)&=3-2\sqrt{2},\\\varrho(2,4)&=\frac{1}{4},\quad&\sigma(2,4)&=2-\sqrt{3},\end{aligned}\]
the maximum and minimum of the function therefore occur at the endpoints of the interval, and for \(a=1\) we have
\[\varrho(1,b)=\frac{b-1}{b+1},\quad\sigma(1,b)=\frac{b-1}{b},\]
for \(a>1\)
\[\varrho(a,b)=\frac{1}{a}-\frac{1}{b},\quad\sigma(a,b)=\frac{2}{a+1}-\frac{2}{b+1};\]
in particular, for \(b=\infty\) (when the inequality \(a\leqq x\) takes the place of \(a\leqq x<b\)) and \(a\geqq 1\) we have
\[\varrho(a,\infty)=\frac{1}{a},\quad\sigma(a,\infty)=\frac{2}{a+1}.\]
We now ask in what case the set \(M\) has positive measure; for this it is \emph{necessary} that the product \(\sigma_1\sigma_2\ldots\) be positive, hence that the series \(\sum(1-\sigma_n)\) converge, and \emph{sufficient} that \(\varrho_1\varrho_2\ldots\) be positive, hence that the series \(\sum(1-\varrho_n)\) converge. Now for \(a>1\) we have in the general case
\[1-\sigma(a,b)=\frac{a-1}{a+1}+\frac{2}{b+1}\geqq\frac{1}{3},\]
and in the singular cases \(1-\sigma\) is a fixed positive number; these cases, then, must certainly not occur infinitely often if \(\sum(1-\sigma_n)\) is to converge, so almost all \(a_n=1\). For \(a=1\) we have \(1-\sigma(1,b)=\frac{1}{b}\), so the convergence of \(\sum\frac{1}{b_n}\) is also necessary. Since in this case \(1-\varrho(1,b)=\frac{2}{b+1}\) and \(\sum\frac{1}{b_n+1}\) converges along with \(\sum\frac{1}{b_n}\), the condition we have found is also sufficient. Thus:

\emph{The set \(M\) of continued fractions restricted by the inequalities \(a_n\leqq x_n<b_n\) has positive measure if and only if almost all \(a_n=1\) and the series \(\sum\frac{1}{b_n}\) converges.} If the one-sided inequality \(a_n\leqq x_n\) takes the place of such an inequality, we set \(\frac{1}{b_n}=0\), while the inequality \(x_n<b_n\) amounts to taking \(a_n=1\). If we take all \(a_n=1\), then the set \(M\) of continued fractions defined by the inequalities \(x_n<b_n\) has a measure that lies between
\[\prod\varrho_n=\prod\frac{b_n-1}{b_n+1}\text{ and }\prod\sigma_n=\prod\frac{b_n-1}{b_n}\]
\NFolio{426}and is positive if and only if the series \(\sum\frac{1}{b_n}\) converges.

We can put the meaning of the theorem above roughly as follows: growth of the partial denominators \(x_n\) that is too slow or too fast is assigned probability zero. For example, if we set all \(b_n=b\) and all \(a_n=1\), then the set of continued fractions whose partial denominators are all \(<b\) has measure 0; and the sum of these sets for \(b=2,\penalty300 3,\penalty300 4,\penalty300 \ldots\), or the set of all continued fractions with a \emph{bounded} sequence of digits, likewise has measure 0. This remains true if we set \(b_p=b\) only for a specified subsequence of natural numbers \(p\), and all the others \(=\infty\); the continued fractions for which a subsequence of the \(x_n\) (fixed in advance) is bounded likewise form a set of measure zero. --- On the other hand, if we set \(a_n=a_{n+1}=\ldots=2\), \(a_1=\ldots=a_{n-1}=1\), and all \(b_n=\infty\), then the set of continued fractions for which \(x_n,x_{n+1},\ldots\geqq 2\) has measure 0, and the sum of these sets for \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\), or the set of continued fractions with only finitely many ones, still has measure 0: thus there is a probability of 1 that infinitely many ones occur among the partial denominators (whereas the occurrence of nothing but ones in a subsequence fixed in advance had probability 0). By contrast, for example, the set of continued fractions for which \(x_n<kn^2\) (\(k\) a natural number \(>1\)) has positive measure, since the series \(\sum\frac{1}{n^2}\) converges, and this measure lies between the bounds
\[\prod\frac{kn^2-1}{kn^2+1}=\prod\left(1-\frac{1}{kn^2}\right):\prod\left(1+\frac{1}{kn^2}\right)=\sin\frac{\pi}{\sqrt{k}}:\operatorname{sh}\frac{\pi}{\sqrt{k}}\]
and
\[\prod\frac{kn^2-1}{kn^2}=\prod\left(1-\frac{1}{kn^2}\right)=\sin\frac{\pi}{\sqrt{k}}:\frac{\pi}{\sqrt{k}},\]
for example, for \(k=4\), between the bounds \(1:\operatorname{sh}\frac{\pi}{2}=2:\left(e^{\frac{\pi}{2}}-e^{-\frac{\pi}{2}}\right)\) and \(2:\pi\) (\(0.4345\ldots\) and \(0.6366\ldots\)).

IV. \emph{Measurable functions.} Let a real function \(f(x)\) be defined on the (bounded) Euclidean point set \(A\). This defines, for every real \(y\), the sets
\[\begin{aligned}A(y)&=\text{ set of places }x,\text{ where }f(x)\geqq y,\\A(y+0)&=\text{ set of places }x,\text{ where }f(x)>y\end{aligned}\]
that we have already treated in \Go{en-K1-11}{Chap. I, § 11} and \Go{en-K9-5}{IX, § 5}. With Lebesgue, we call the function \(f(x)\) \emph{measurable} if the set \(A(y)\) is measurable for every \(y\). Then the whole set
\[A=\gS_n A(-n)\quad(n=1,2,3,\ldots)\]
\NFolio{427}and every set
\[A(y+0)=\gS_n A\left(y+\frac{1}{n}\right)\]
are also measurable (there are no measurable functions on a nonmeasurable set). Thus, if we denote the measurable subsets of \(A\) by \(M\), the measurable functions on \(A\) are, in our terminology of that discussion, of class \((M,M)\), where the \(M\) form a \((\sigma\delta)\)-system and serve as one another's complements, that is, \(A-M\) is again an \(M\); \emph{it follows that the sum and difference of two measurable functions and the limit of a convergent sequence of measurable functions are again measurable functions.} Along with \(f(x)\), its absolute value \(|f(x)|\), its square \(f(x)^2\), its product \(c\cdot f(x)\) with a constant, and, if \(f(x)\) vanishes nowhere in \(A\), its reciprocal \(1:f(x)\) are measurable; the product of two measurable functions is measurable since with \(f\) and \(g\) we also have measurability of \(f\pm g\), \((f+g)^2-(f-g)^2=4fg\), and \(fg\). If we take \(A\) to be measurable, a function continuous or upper semicontinuous on \(A\) is measurable, for the sets \(A(y)\) are then closed in \(A\), or intersections of \(A\) with closed, that is, measurable sets (\Go{en-f-393}{p. 393}); so too are lower semicontinuous functions and all functions formed from continuous functions by taking limits, that is, the Baire functions. The four derivatives of a continuous function are measurable (\Go{en-f-396}{p. 396}). The measurability of a function is most closely connected with its integrability (\Go{en-K10-5}{§ 5}).

In connection with this, let us consider a sequence of measurable functions convergent on \(A\), whose limit \(f(x)=\lim f_n(x)\) is therefore again measurable. For a given positive \(\varepsilon\) let
\[\begin{aligned}A_n&=\text{ set of places where }|f_n(x)-f(x)|<\varepsilon,\\P_n&=\gD(A_n,A_{n+1},\ldots)\\&=\text{ set of places where }|f_p(x)-f(x)|<\varepsilon\text{ for }p\geqq n\end{aligned}\]
and
\[B_n=A-A_n,\quad Q_n=A-P_n=\gS(B_n,B_{n+1},\ldots).\]
Now since every point \(x\) belongs to almost all the sets \(A_n\), we have
\[\begin{aligned}A&=\Liminf A_n=\gS(P_1,P_2,\ldots),\\0&=\Limsup B_n=\gD(Q_1,Q_2,\ldots).\end{aligned}\]
These sets are measurable; the measure of \(Q_n\) (and all the more that of \(B_n\)) tends to zero as \(\frac{1}{n}\) tends to zero, and the measure of \(P_n\) (and all the more that of \(A_n\)) tends to the measure of \(A\).

Let us now indicate the dependence on \(\varepsilon\) as well, writing \(A(n,\varepsilon)\) instead of \(A_n\), and so on. Accordingly, for any prescribed positive numbers \(\varepsilon\), \(\sigma\) we can choose the natural number \(n\) large enough that \(f\left(Q(n,\varepsilon)\right)<\sigma\).

\NFolio{428}Let us choose a sequence of positive numbers \(\varepsilon_k\) converging to 0 and a sequence of positive numbers \(\sigma_k\) with convergent sum \(\sigma=\sigma_1+\sigma_2+\ldots\). For each index \(k\) we can choose \(n_k\) large enough that \(f\left(Q(n_k,\varepsilon_k)\right)<\sigma_k\). The set \(Q=\gS_k Q(n_k,\varepsilon_k)\) then has measure \(<\sigma_1+\sigma_2+\ldots=\sigma\), which we can accordingly make arbitrarily small. In the complementary set
\[P=A-Q=\gD_k P(n_k,\varepsilon_k)\]
we have, for every \(k\),
\[|f_n(x)-f(x)|<\varepsilon_k\text{ for }n\geqq n_k,\]
that is, the convergence is uniform in \(P\). \emph{Every convergent sequence of measurable functions converges uniformly except on a set of arbitrarily small measure.}

From this we infer that all Baire functions are continuous except on a set of arbitrarily small measure; that is, for every positive \(\sigma\) there is a set \(Q\) of measure \(<\sigma\) such that the restriction to \(P=A-Q\), \(f(x|P)\), is continuous.\Fn{This does not of course mean that the full function \(f(x|A)\) is continuous at the points of \(P\).} For this property passes from a convergent sequence of functions to its limit. Indeed, given \(\sigma=\sigma_1+\sigma_2+\ldots\), choose the set \(Q_n\) of measure \(<\sigma_n\) so that \(f_n(x|P_n)\) is continuous in \(P_n=A-Q_n\); the set \(Q'=\gS Q_n\) has measure \(<\sigma\), and in the set \(P'=A-Q'=\gD P_n\) all the functions \(f_n(x|P')\) are continuous. For a suitable set \(Q''\) of measure \(f(Q'')<\sigma-f(Q')\), convergence is uniform in \(P=P'-Q''=A-(Q'+Q'')\), so the limit \(f(x|P)\) is continuous, with \(Q=A-P=Q'+Q''\) of measure \(<\sigma\).

Let us also consider an \emph{iterated limit} of measurable functions
\[f(x)=\lim_p\lim_q f_{pq}(x)\]
or
\[f(x)=\lim_p f_p(x),\quad f_p(x)=\lim_q f_{pq}(x).\]
If \(A(p,q,\varepsilon)\), \(B(p,q,\varepsilon)\) denote the sets of places where
\[|f_{pq}(x)-f(x)|<\varepsilon\text{ or }\geqq\varepsilon,\]
we can make the measure of \(B(p,q,\varepsilon)\) arbitrarily small by choosing the numbers \(p\), \(q\) suitably; for by a suitable choice of \(p\) we can give the set where \(|f_p(x)-f(x)|\geqq\frac{1}{2}\varepsilon\) a measure \(<\frac{1}{2}\sigma\), and then by a suitable choice of \(q\) we can give the set where \(|f_{pq}(x)-f_p(x)|\geqq\frac{1}{2}\varepsilon\) a measure \(<\frac{1}{2}\sigma\), so that the sum of the two sets \NFolio{429}and the set \(B(p,q,\varepsilon)\) it contains have measure \(<\sigma\). Again choose the numbers \(\varepsilon_k\) converging to 0 and the numbers \(\sigma_k\) with convergent sum, then the numbers \(p_k\), \(q_k\) so that \(B_k=B(p_k,q_k,\varepsilon_k)\) has measure \(<\sigma_k\); in \(A_k=A(p_k,q_k,\varepsilon_k)\) we have \(|f_{p_kq_k}(x)-f(x)|<\varepsilon_k\). Then in the set \(P=\Liminf A_k\) we have \(\lim_k f_{p_kq_k}(x)=f(x)\). Set also
\[\begin{gathered}Q=A-P=\Limsup B_k=\gD(Q_1,Q_2,\ldots),\\Q_k=\gS(B_k,B_{k+1},\ldots).\end{gathered}\]
The set \(Q_k\) has measure \(<\sigma_k+\sigma_{k+1}+\ldots\), so its measure tends to 0 as \(\frac{1}{k}\) tends to 0, and \(Q\) accordingly has measure zero. Thus: \emph{except on a set of measure zero, the iterated limit of a double sequence of measurable functions \(f_{pq}(x)\) can also be represented as the limit of a single sequence of functions \(f_{p_kq_k}(x)\).}

From this we infer, much as before, that every Baire function is, except on a set of measure zero, a limit of continuous functions; if we disregard sets of measure zero, taking limits repeatedly takes us no farther than taking them once.

That there are \emph{nonmeasurable functions} follows directly from the existence of nonmeasurable sets. The splitting of the unit segment \(A=\sum A_m\) into nonmeasurable parts, mentioned several times (\Go{en-f-402}{pp. 402}, 418), gives a nonmeasurable function, for example, if we simply set \(f(x)=m\) on \(A_m\).

With H. Lebesgue we can make an interesting application of this. Zermelo's well-ordering procedure (\Go{en-f-136}{p. 136}) requires that we assign to each nonvanishing subset of \(A\) an element belonging to it. In particular, then, to each of the subsets
\[P_x=\{\ldots,x-\alpha,x,x+\alpha,\ldots\}\]
considered on \Go{en-f-401}{p. 401} there must correspond a point belonging to it,
\[f(x)=x-\alpha m(x),\]
where \(m(x)\) is an integer depending on \(x\); here we have again freed \(x\) from the restriction \(0\leqq x<1\), so that values of \(x\) that differ by an integer correspond to the same point of the unit segment \(A\). Now since the same point is to be assigned to all points of \(P_x\), \(f(x)\) may change only by integers when \(x\) changes by multiples of \(\alpha\), that is, \(f(x+\alpha)-f(x)\) must be an integer. Since \(\alpha\) is irrational, this gives
\[m(x+\alpha)=m(x)+1.\]
\NFolio{430}Thus the function \(m(x)\) takes every integer value in each set \(P_x\), and each value just once; we get exactly a decomposition \(A=\sum A_m\) of the kind we considered, with \(A_0\) the set of places in \(A\) where \(m(x)=0\), and \(A_m\) the set of those where \(m(x)=m\). The functions \(m(x)\) and \(f(x)\) are therefore not measurable, and this fact, that Zermelo's selection of distinguished elements leads to nonmeasurable and hence “analytically nonrepresentable” functions,\Fn{If we are to give the expression a precise meaning, analytic operations are presumably the four operations of arithmetic and finding the limit of a convergent sequence; analytically representable functions are those formed from \(x\) (or several variables) and constants by analytic operations. In any case, all these functions are Baire functions and hence measurable.} explains in a certain sense the inaccessibility of the well-ordering problem.

\UnitStart{K10-5}{2}{§ 5. The Lebesgue Integral}{0}
\SecTitle{§ 5. The Lebesgue Integral.}
We associate with a real nonnegative function, in a certain way, a point set, its “ordinate set,” and define the integral of the function as the content or measure of the point set; depending on which we use, we get the Riemann or the Lebesgue integral. The latter is distinguished by the far wider set of integrable functions and by the greater ease of passing from a sequence of functions to its limit: we shall confine ourselves to an introduction to this modern concept of the integral. We treat only \emph{single} integrals of functions of one real variable, so that \(f(x)\) is defined on a linear point set \(A\) and gives a plane ordinate set; incidentally, this restriction, which makes the exposition easier, is quite immaterial and can be removed with a stroke of the pen by taking \(A\) to be an \(n\)-dimensional Euclidean point set and \(B\) the corresponding \((n+1)\)-dimensional one. Multiple integrals (which are of course to be distinguished from repeated single integrals) thus present in principle no greater difficulty than single integrals. More substantial is the restriction we shall observe below to \emph{proper} integrals, where \(f(x)\) is a bounded function of a bounded argument and leads to a bounded ordinate set.

We denote the linear measures of linear sets by \(\varphi_1(A)\), \(\psi_1(A)\), \(f_1(A)\) (outer measure, inner measure, measure), and the plane measures of plane sets by \(\varphi_2(B)\), \(\psi_2(B)\), \(f_2(B)\).

We choose a system of perpendicular axes in a plane; \NFolio{431}let \(A\) be a bounded point set on the axis of abscissas, and \(f(x)\) a real, bounded, \emph{nonnegative} function \(\left(f(x)\geqq 0\right)\) defined on \(A\). By an ordinate \(B_x\) belonging to this function we mean the segment joining the two points \((x,0)\) and \(\left(x,f(x)\right)\), when \(x\) is a point of \(A\); we do not count the upper endpoint as part of the segment, so we define \(B_x\) as the set of points \((x,y)\) with \(x\) fixed and
\[0\leqq y<f(x).\]
\(B_x\) is nonempty only for positive \(f(x)\). We call the (bounded) sum
\[B=\sum_x^A B_x\]
of all these ordinates the \emph{ordinate set} belonging to the function (the reader knows it from elementary mathematics as “the piece of the plane bounded by the curve \(y=f(x)\), the axis of abscissas, and two ordinates,” when, that is, \(A\) is an interval). We then define as the \emph{upper} and \emph{lower integral}\Fn{We may safely write \(\int f(x)\) here instead of \(\int f(x)dx\) and omit specifying the argument \(A\) (the “region of integration”) as well.} of \(f(x)\) the \emph{outer} and \emph{inner measure} of \(B\):
\[\upint f(x)=\varphi_2(B),\quad\lowint f(x)=\psi_2(B),\]
and as the \emph{integral} without qualification the common value of the two when they are equal, that is, the \emph{measure} of \(B\):
\[\int f(x)=f_2(B).\]
When the integral exists, the function is called integrable or also summable.\Fn{This expression is meant to distinguish integrability in Lebesgue's sense from integrability in Riemann's sense.}

These definitions concerned the case of a nonnegative function. If \(f(x)\) is now an arbitrary but bounded function defined on \(A\), we set
\[f'(x)=\frac{1}{2}|f(x)|+\frac{1}{2}f(x),\quad f''(x)=\frac{1}{2}|f(x)|-\frac{1}{2}f(x),\]
so that
\[f(x)=f'(x)-f''(x).\]
The functions \(f'(x)\), \(f''(x)\) are nonnegative; \(f'(x)\) is \(=f(x)\) where \(f(x)\geqq 0\), and \(=0\) elsewhere, and the corresponding statement holds for \(f''(x)\). We \NFolio{432}then define, if \(B'\), \(B''\) are the ordinate sets of these functions, the upper and lower integrals of \(f(x)\) as
\[\begin{aligned}\upint f(x)&=\upint f'(x)-\lowint f''(x)=\varphi_2(B')-\psi_2(B''),\\\lowint f(x)&=\lowint f'(x)-\upint f''(x)=\psi_2(B')-\varphi_2(B''),\end{aligned}\]
from which it follows that
\[\upint f(x)-\lowint f(x)=[\varphi_2(B')-\psi_2(B')]+[\varphi_2(B'')-\psi_2(B'')],\]
so that the upper integral is no smaller than the lower. The two coincide if and only if \(B'\) and \(B''\) are each measurable and \(f'(x)\) and \(f''(x)\) integrable, and their common value is then defined as the integral of \(f(x)\):
\[\int f(x)=\int f'(x)-\int f''(x)=f_2(B')-f_2(B'').\]

The function \(|f(x)|\) corresponds to the ordinate set \(B=B'+B''\); thus if \(f(x)\) is integrable so is \(|f(x)|\) (not conversely). For the function \(-f(x)\), \(B'\) and \(B''\) exchange roles, so
\[\upint-f(x)=-\lowint f(x),\quad\lowint-f(x)=-\upint f(x).\]
If \(0\leqq f(x)\leqq g(x)\), the ordinate set of \(f(x)\) is contained in that of \(g(x)\), so
\[\upint f(x)\leqq\upint g(x),\quad\lowint f(x)\leqq\lowint g(x).\]
These inequalities still hold for \(f(x)\leqq g(x)\) of arbitrary sign, since then \(f'(x)\leqq g'(x)\) and \(f''(x)\geqq g''(x)\). In particular,
\[\upint\pm f(x)\leqq\upint|f(x)|,\quad\lowint\pm f(x)\leqq\lowint|f(x)|,\]
from which it follows that the absolute values of \(\upint f(x)\) and \(\lowint f(x)\) are at most equal to \(\upint|f(x)|\). If \(f(x)\) is integrable, then
\[\left|\int f(x)\right|\leqq\int|f(x)|.\]

Let us glance in passing at the Riemann integral, which we get by using not Lebesgue measures but Peano–Jordan contents for \(\varphi_2\), \(\psi_2\), \(f_2\); the upper and lower integrals are here also called the Darboux integrals. There is no need to explain why in passing from content to measure the upper integral \NFolio{433}(if it changes at all) decreases, the lower increases, and the two come closer together. The system of integrable functions expands as that of measurable sets does; a function with a Riemann integral also has a Lebesgue integral (with the same value), but it can have the latter without the former. The reader may like us to bring the definition of the Darboux integrals given here into complete agreement with the traditional one. Let us assume \(f(x)\geqq 0\) and take \(A\) to be a closed interval \((a,b)\) (this is allowed since we may add arbitrarily many places with \(f(x)=0\) to the original argument, as they contribute nothing to the ordinate set). Divide the interval by inserting intermediate points
\[a=x_0<x_1<x_2<\ldots<x_{n-1}<x_n=b\]
and erect over the subinterval \(x_{i-1}\leqq x\leqq x_i\) a (closed) rectangle \(R_i\); let the sum of these rectangles be
\[R=\gS(R_1,R_2,\ldots,R_n).\]
By quite elementary reasoning we see that \(\varphi_2(B)\) is the greatest lower bound of the contents \(f_2(R)\) of the sums of rectangles \(R\supseteqq B\), and \(\psi_2(B)\) the least upper bound of the contents \(f_2(R)\) of the sums of rectangles \(R\subseteqq B\) (that is, instead of the general polygons called for by the definition, we may use these particular polygons \(R\)). If we now choose the heights of the rectangles as small as possible in the first case and as large as possible in the second, this means that if \(\mu_i\) is the least upper bound and \(\lambda_i\) the greatest lower bound of \(f(x)\) on the interval \((x_{i-1},x_i)\) of length \(\delta_i=x_i-x_{i-1}\), then the upper Darboux integral \(\upint f(x)\) is the greatest lower bound of the sums \(\sum\mu_i\delta_i\) and the lower \(\lowint f(x)\) the least upper bound of the sums \(\sum\lambda_i\delta_i\), over all possible partitions of the interval. This is the familiar definition in its simplest form, and it remains correct for functions of arbitrary sign.

We now return to the Lebesgue integral. As in \Go{en-K10-4}{§ 4}, IV, we define for a real number \(y\)
\[A(y)=\text{ set of places }x,\text{ where }f(x)\geqq y\tag{1}\]
and call the function \(f(x)\) measurable if the set \(A(y)\) is linearly measurable for every \(y\), that is, if it has a linear measure \(f_1\left(A(y)\right)\).

\emph{Integrals of constant functions.} If \(h\) is a positive number and \(f(x)=h\) is constant on \(A\), then
\[\upint h=h\cdot\varphi_1(A),\quad\lowint h=h\cdot\psi_1(A).\tag{2}\]

\NFolio{434}Proof. First, if \(G\) is a linear region and \(H\) the associated ordinate set (corresponding to the constant function \(f(x)=h\)), then
\[f_2(H)=h\cdot f_1(G).\]
For \(G\) splits into (finitely or countably many) pairwise disjoint open segments, and \(H\) correspondingly into pairwise disjoint rectangles of height \(h\) (with part of their border). The linear measure of \(G\) is the sum of the lengths of the segments, and the plane measure of \(H\) is the sum of the areas of the rectangles, or of the lengths of the segments multiplied by \(h\).

Now if we enclose \(A\) in a linear region \(G\) with \(f_1(G)<\varphi_1(A)+\varepsilon\), then the ordinate set \(H\) of \(G\) contains the ordinate set \(B\) of \(A\), and we have
\[\varphi_2(B)\leqq f_2(H)=h\cdot f_1(G)<h\cdot\varphi_1(A)+h\varepsilon,\]
hence \(\varphi_2(B)\leqq h\cdot\varphi_1(A)\).

On the other hand, let \(B'\) be the set formed from \(B\) by adding the upper endpoints of the ordinates (\(0\leqq y\leqq h\)); \(B'\) differs from \(B\) by a set of plane measure zero, so \(\varphi_2(B')=\varphi_2(B)\). Let us enclose \(B'\) in a plane region \(H'\) with \(f_2(H')<\varphi_2(B')+\varepsilon\). For every point \(z\) of the ordinate \(B'_x\) there is a square neighborhood \(Q_z\subseteqq H'\) (the interior of a square with center \(z\) and sides parallel to the coordinate axes); since \(B'_x\) is closed, Borel's theorem tells us that finitely many \(Q_z\) suffice to cover \(B'_x\), and from these \(Q_z\) we get a rectangle \(H'_x\) without its border, lying in \(H'\) and containing \(B'_x\), with sides parallel to the coordinate axes. For this rectangle, which extends below the axis of abscissas and above the straight line \(y=h\), let \(G_x\) be its intersection with the axis of abscissas and \(H_x\) its intersection with the parallel strip \(0\leqq y<h\). Then \(G_x\) is an open segment, \(G=\gS G_x\) a linear region \(\supseteqq A\), and \(H=\gS H_x\subseteqq H'\) the ordinate set belonging to \(G\). Accordingly we have
\[\varphi_2(B)+\varepsilon>f_2(H')\geqq f_2(H)=h\cdot f_1(G)\geqq h\cdot\varphi_1(A),\]
hence \(\varphi_2(B)\geqq h\cdot\varphi_1(A)\) and finally \(\varphi_2(B)=h\cdot\varphi_1(A)\).

By taking complements (enclosing \(A\) in a segment and \(B\) in the corresponding rectangle), we find \(\psi_2(B)=h\cdot\psi_1(A)\), which proves equations (2). The integral \(\int h\) exists if and only if \(A\) is measurable, and is \(=h\cdot f_1(A)\); this also holds for negative \(h\).

\emph{Decomposition into horizontal strips.} For a \emph{nonnegative} function \(f(x)\) defined on \(A\), we intersect the ordinate set \(B=\sum B_x\) with the parallel strip \(h\leqq y<k\), where \(h\geqq 0\) is \NFolio{435}assumed; let the intersection be \(D=\sum D_x\). The intersection \(D_x\) on an ordinate is defined by the simultaneous inequalities
\[h\leqq y<k,f(x),\]
so it certainly vanishes when \(f(x)<h\) (and even when \(f(x)=h\)); and if we shift the axis of abscissas to \(y=h\), we can regard \(D\) as the ordinate set of a function that is defined only for \(f(x)\geqq h\), hence by (1) on the set \(A(h)\), and is equal to \(k-h\) on the set \(A(k)\) and elsewhere equal to
\[f(x)-h<k-h.\]
Thus \(D\) lies between two sets that can be regarded as ordinate sets of the constant function \(k-h\) with the arguments \(A(h)\) and \(A(k)\), and from this it follows that
\[\left\{\begin{aligned}(k-h)\varphi_1\left(A(k)\right)&\leqq\varphi_2(D)\leqq(k-h)\varphi_1\left(A(h)\right),\\(k-h)\psi_1\left(A(k)\right)&\leqq\psi_2(D)\leqq(k-h)\psi_1\left(A(h)\right).\end{aligned}\right.\tag{3}\]
From these formulas we get a necessary condition for integrability. If \(f(x)\) is integrable, then \(B\), and so \(D\), is measurable, \(\varphi_2(D)=\psi_2(D)\), and the last inequalities give
\[\varphi_1\left(A(k)\right)\leqq\psi_1\left(A(h)\right)\quad(0\leqq h<k).\]
If we hold \(k\) fixed and let \(h\) run through a sequence of positive, increasing numbers \(h_n\) converging to \(k\), then the sets \(A(h_n)\) form a descending sequence with intersection \(A(k)\), and (\Go{en-K10-3}{§ 3}, (5))
\[\psi_1\left(A(k)\right)=\lim\psi_1\left(A(h_n)\right)\geqq\varphi_1\left(A(k)\right),\]
so \(\psi_1\left(A(k)\right)=\varphi_1\left(A(k)\right)\), in other words:

\Figs{\HF{53}}
\emph{For \(f(x)\) to be integrable, every set \(A(y)\) for \(y>0\) must be linearly measurable.}

For the set \(A(0)=A\) this argument fails, quite naturally, since the places where \(f(x)=0\) contribute nothing to the ordinate set; for just the same reason, though, we can (after adding such places if necessary) \emph{assume} that \(A\) is measurable, for example, an interval. Since for negative \(y\) we also have \(A(y)=A\), it follows that \emph{an integrable function} (defined on a measurable set \(A\)) \emph{is measurable.}

\emph{If the integral of the nonnegative function \(f(x)\) is zero, then \(f(x)=0\) except on a set of measure zero.} For then \(\varphi_2(B)=0\), so that in (3), \(\varphi_2(D)=0\) and \(\varphi_1\left(A(k)\right)=0\); the set \(A(k)\) for positive \(k\), and consequently the set
\[\gS\left(A(1),A(\frac{1}{2}),A(\frac{1}{3}),\ldots\right)\]
of places where \(f(x)>0\), has linear measure zero.

\NFolio{436}To prove conversely that a measurable function is integrable, let \(d\) be the least upper bound of \(f(x)\) or a still larger number, so that the ordinate set lies in the horizontal strip \(0\leqq y<d\). We divide this strip into smaller strips by inserting numbers
\[0=y_0<y_1<y_2<\ldots<y_{n-1}<y_n=d,\]
and let \(B_i\) be the intersection of \(B\) with the strip
\[y_{i-1}\leqq y<y_i\quad(i=1,2,\ldots,n).\]
This decomposes \(B=\sum B_i\) into \emph{relatively measurable} sets, so that (\Go{en-f-415}{p. 415})
\[\varphi_2(B)=\sum\varphi_2(B_i),\quad\psi_2(B)=\sum\psi_2(B_i).\]
Using formulas (3), we then get
\[\sum(y_i-y_{i-1})\varphi_1\left(A(y_i)\right)\leqq\varphi_2(B)\leqq\sum(y_i-y_{i-1})\varphi_1\left(A(y_{i-1})\right)\]
and analogously for \(\psi\).

Since \(\varphi_1\left(A(y)\right)\) is a monotonically decreasing (more precisely, nonincreasing) function of \(y\) as \(y\) increases, and hence is integrable in Riemann's sense, the least upper bound of the left-hand side and the greatest lower bound of the right-hand side of the last formula, over all possible subdivisions into strips, both equal the Riemann integral of \(\varphi_1\left(A(y)\right)\), so in ordinary notation
\[\varphi_2(B)=\int_0^d\varphi_1\left(A(y)\right)dy,\quad\psi_2(B)=\int_0^d\psi_1\left(A(y)\right)dy.\tag{4}\]
This reduces Lebesgue integrals to ordinary integrals and plane measures to linear measures; at the same time it follows that \emph{a measurable function is integrable} and that its integral is
\[f_2(B)=\int_0^d f_1\left(A(y)\right)dy.\tag{5}\]
If \(f(x)\) vanishes except on a set of linear measure zero, so that \(f_1\left(A(y)\right)=0\) for positive \(y\), then \(\int f(x)=0\).

If, instead of a nonnegative function, we have a (bounded) function \(f(x)\) of arbitrary sign and take its argument \(A\) to be measurable, the definition of the integral (\Go{en-f-432}{p. 432}) tells us: if \(f(x)\) is integrable, then \(f'(x)\) and \(f''(x)\) are integrable, hence measurable, and \(f(x)=f'(x)-f''(x)\) is also measurable; if \(f(x)\) is measurable, then \(|f(x)|\), \(f'(x)\), and \(f''(x)\) are also measurable, so \(f'(x)\) and \(f''(x)\), and with them \(f(x)\), are integrable. Thus the identity of integrable and measurable (bounded) functions holds for functions of arbitrary sign.

\NFolio{437}\emph{Decomposition into vertical strips.} A function \(f(x)\) defined on \(A\) gives, for every subset \(P\) of \(A\), a restriction \(f(x|P)\) whose integrals (over the argument \(P\)) we denote by
\[\upint f(x|P),\quad\lowint f(x|P),\quad\int f(x|P).\]
For nonnegative \(f(x)\) these integrals are
\[\varphi_2(Q),\quad\psi_2(Q),\quad f_2(Q),\]
where \(Q=\sum_x^P B_x\) is the ordinate set corresponding to the restriction. If \(P\) is measurable in \(A\), then \(Q\) is measurable in \(B\); for if \(P=\gD(A,M)\), then \(Q=\gD(B,N)\), where \(N\) is an ordinate set erected over the linearly measurable set \(M\) with constant, sufficiently large height. If \(A\) is decomposed as \(A=A_1+A_2+\ldots\) into a finite or countable set of pairwise disjoint terms, this corresponds to a decomposition \(B=B_1+B_2+\ldots\) of the ordinate set, and by the formulas in \Go{en-K10-3}{§ 3}, (6), (7),
\[\upint f(x)\leqq\sum\upint f(x|A_n),\quad\lowint f(x)\geqq\sum\lowint f(x|A_n).\]
But if we take the \(A_n\) in particular to be \emph{measurable in \(A\)}, then the \(B_n\) are also measurable in \(B\) and we have the equations
\[\upint f(x)=\sum\upint f(x|A_n),\quad\lowint f(x)=\sum\lowint f(x|A_n),\tag{6}\]
which we see at once still hold for a function of arbitrary sign, with the series on the right converging absolutely. If \(f(x)\) is integrable, so is each \(f(x|A_n)\), and then
\[\int f(x)=\sum\int f(x|A_n).\tag{7}\]
In particular, all of this is true if \(A\) and the \(A_n\) are (absolutely) measurable.

To make an application of this, let us take \(A\) to be an interval \((a,b)\) and \(f(x)\) to be integrable; by \(\int_\alpha^\beta f(x)\) we mean the integral over a subinterval \((\alpha,\beta)\) for \(\alpha\leqq\beta\), and we set
\[\int_\beta^\alpha f(x)=-\int_\alpha^\beta f(x).\]
Whether we include the endpoints of the interval is of course immaterial, since individual ordinates have plane measure 0. If all these interval integrals (or only those with fixed lower and variable upper limits) are known, then \(\int f(x|P)\) is known for every measurable \NFolio{438}subset \(P\) of \(A\); for by (7) we get the integral over a region \(G\) as a sum of integrals over pairwise disjoint intervals, the integral over a closed set \(F\) as a difference of integrals over \(A\) and \(G\) (\(A-F\) is a \(G\), apart possibly from the endpoints of \(A\)), and the integral over a set \(F_\sigma\) again by (7), since we can assume, with ascending \(F_n\), that
\[F_\sigma=\gS(F_1,F_2,\ldots)=F_1+(F_2-F_1)+(F_3-F_2)+\ldots;\]
finally for an arbitrary measurable set \(P\), which we can after all decompose into an \(F_\sigma\) of the same measure and a set of measure zero, we have \(\int f(x|P)=\int f(x|F_\sigma)\). If in particular all interval integrals vanish, then so do all integrals over measurable subsets; but then \(f(x)\) must vanish except on a set of measure zero. For if \(P\) is the measurable set of places where \(f(x)>0\), it follows from the vanishing of \(\int f(x|P)\), by \Go{en-f-435}{p. 435}, that \(P\) must have measure zero, and the same holds for the set of places with \(f(x)<0\). Thus: \emph{a function \(f(x)\) integrable on \((a,b)\) whose integral vanishes on every subinterval itself vanishes except on a set of measure zero.}

Let us return to formulas (6); we now take \(A\) to be \emph{measurable} and assume a decomposition into finitely many \emph{measurable} sets
\[A=A_1+A_2+\ldots+A_n=\sum A_i;\]
for brevity we set
\[\delta_i=f_1(A_i),\quad\sum\delta_i=f_1(A).\]
If, further, \(\mu_i\) is the least upper bound and \(\lambda_i\) the greatest lower bound of \(f(x)\) on \(A_i\), then the inequality \(\lambda_i\leqq f(x|A_i)\leqq\mu_i\) gives, by integration over \(A_i\),
\[\lambda_i\delta_i\leqq\lowint f(x|A_i)\leqq\upint f(x|A_i)\leqq\mu_i\delta_i,\]
\[\sum\lambda_i\delta_i\leqq\lowint f(x)\leqq\upint f(x)\leqq\sum\mu_i\delta_i.\tag{8}\]
If we call \(\Phi\) the greatest lower bound of the upper sums \(\sum\mu_i\delta_i\) and \(\Psi\) the least upper bound of the lower sums \(\sum\lambda_i\delta_i\) over all possible decompositions, we therefore have
\[\upint f(x)\leqq\Phi,\quad\lowint f(x)\geqq\Psi.\tag{9}\]
We shall see later that the equality signs hold here, so that we can define the two Lebesgue integrals in a way formally similar to the Darboux integrals, except that instead of the particular decompositions into intervals we must consider the general ones into measurable sets.

\NFolio{439}If, to begin with, \(f(x)\) is measurable or integrable, the following is among the decompositions in question: if all the values of \(f(x)\) lie between \(c\) and \(d\), we again divide this interval by inserting intermediate points
\[c=y_0<y_1<y_2<\ldots<y_{n-1}<y_n=d\]
and set
\[A_i=A(y_{i-1})-A(y_i),\]
that is,
\[A_i=\text{ set of places where }y_{i-1}\leqq f(x)<y_i;\]
for these sets are measurable. Since then \(\mu_i\leqq y_i\) and \(\lambda_i\geqq y_{i-1}\), the difference of the upper and lower sums
\[\sum(\mu_i-\lambda_i)\delta_i\leqq\sum(y_i-y_{i-1})\delta_i\]
can be made arbitrarily small by choosing the subintervals \(y_i-y_{i-1}<\varepsilon\) (the sum is then \(<\varepsilon\cdot\sum\delta_i=\varepsilon\cdot f_1(A)\)). Thus for an integrable function we do indeed have
\[\int f(x)=\Phi=\Psi:\]
the integral is the greatest lower bound of the upper sums and at the same time the least upper bound of the lower sums.

If \(f(x)\) and \(g(x)\), and hence \(h(x)=f(x)+g(x)\), are integrable functions on \(A\), then for the respective bounds in any subset of \(A\) we have
\[\mu_h\leqq\mu_f+\mu_g,\quad\lambda_h\geqq\lambda_f+\lambda_g\tag{10}\]
and accordingly
\[\int h(x)\leqq\int f(x)+\int g(x),\quad\int h(x)\geqq\int f(x)+\int g(x),\]
so
\[\int(f(x)+g(x))=\int f(x)+\int g(x):\]
the integral of the sum is the sum of the integrals.

For a constant \(c\) we have
\[\int cf(x)=c\cdot\int f(x).\]
If the integrable functions \(f_n(x)\) defined on \(A\) are \emph{uniformly bounded}, that is, if an inequality
\[|f_n(x)|\leqq\mu\]
holds for all \(n\) and \(x\), and if \(f(x)=\lim f_n(x)\), then
\[\int f(x)=\lim\int f_n(x),\tag{11}\]
\emph{the integral of the limit equals the limit of the integral.}

\NFolio{440}For \(f(x)\) is also integrable (measurable), and with \(g_n(x)=|f_n(x)-f(x)|\) we have
\[\left|\int f_n(x)-\int f(x)\right|=\left|\int(f_n(x)-f(x))\right|\leqq\int g_n(x).\]
For a given \(\varepsilon>0\), let \(P_n\) be the set of places \(x\) where \(g_n(x)<\varepsilon\), and \(Q_n=A-P_n\) the set of those where \(g_n(x)\geqq\varepsilon\); in \(Q_n\), though, we at least have \(g_n(x)\leqq|f_n(x)|+|f(x)|\leqq2\mu\). Since \(P_n\) and \(Q_n\) are measurable, it follows that
\[\int g_n(x)\leqq\varepsilon\cdot f_1(P_n)+2\mu\cdot f_1(Q_n).\]
Now \(\Limsup Q_n=0\) (\Go{en-f-427}{p. 427}) and \(\lim f_1(Q_n)=0\), so for sufficiently large \(n\) the second term on the right is \(<\varepsilon\) and
\[\int g_n(x)<\varepsilon\cdot f_1(A)+\varepsilon,\quad\lim\int g_n(x)=0,\]
which proves formula (11).

The fact that a convergent sequence of integrable functions always gives an integrable function again, and the relatively slight restriction under which the integral and limit may be interchanged (so that in the case of a sum of functions we can integrate term by term), constitute a fundamental advantage of Lebesgue integrals over Riemann integrals, for which uniform convergence --- a condition that, admittedly, is also too restrictive --- is usually required.

To give some applications, let \(B\) be a bounded plane point set, no longer necessarily an ordinate set, \(B_x\) its intersection with the straight line through the abscissa \(x\) parallel to the axis of ordinates, and \(A\) the projection of \(B\) onto the axis of abscissas or a bounded subset of that axis containing the projection, say a sufficiently large interval, so that outside \(A\) we certainly have \(B_x=0\) and \(B=\sum_x^A B_x\). We seek a relation between the plane measure of \(B\) and the linear measures of the \(B_x\).

If \(B\) is first of all a polygon \(P\), then \(P_x\) is a sum of finitely many segments and
\[f_2(P)=\int f_1(P_x).\]
For the ordinate set for the function \(f_1(P_x)\) is obviously itself a polygon, whose equality in area with \(P\) can be proved by elementary geometry, by decomposition into right triangles with legs parallel to the coordinate axes.

If, next, \(G\) is a plane region, it can be represented as the sum of an ascending sequence \(P_1\subseteqq P_2\subseteqq\ldots\) of polygons; correspondingly, the linear region \(G_x\) is the sum of the sequence \NFolio{441}\(P_{1x}\subseteqq P_{2x}\subseteqq\ldots\). By the limit property of Lebesgue integrals,
\[\begin{aligned}f_2(G)&=\lim f_2(P_n)=\lim\int f_1(P_{nx})\\&=\int\lim f_1(P_{nx})=\int f_1(G_x).\end{aligned}\]
The corresponding result holds for a closed set \(F\), which, after all, can be represented as the intersection of a descending sequence of polygons. Thus we have
\[f_2(G)=\int f_1(G_x),\quad f_2(F)=\int f_1(F_x).\]
For an arbitrary set \(B\), choose a plane region \(G\supseteqq B\) with \(f_2(G)<\varphi_2(B)+\varepsilon\); \(G_x\supseteqq B_x\) is a linear region, so \(f_1(G_x)\geqq\varphi_1(B_x)\). This gives
\[\varphi_2(B)+\varepsilon>f_2(G)=\int f_1(G_x)=\upint f_1(G_x)\geqq\upint\varphi_1(B_x)\]
and the first of the inequalities
\[\varphi_2(B)\geqq\upint\varphi_1(B_x),\quad\psi_2(B)\leqq\lowint\psi_1(B_x);\tag{12}\]
the second follows by using a set \(F\subseteqq B\) in the corresponding way. If \(B\) is measurable, it follows that
\[\upint\varphi_1(B_x)\leqq\lowint\psi_1(B_x),\]
so these two integrals and the other two are equal; that is, \(\varphi_1(B_x)\) and \(\psi_1(B_x)\) are integrable, and
\[f_2(B)=\int\varphi_1(B_x)=\int\psi_1(B_x).\tag{13}\]

\emph{Approximation by integrable functions.} For every function \(f(x)\) there is an integrable function \(\bar{f}(x)\geqq f(x)\) and an integrable function \(\underline{f}(x)\leqq f(x)\) with
\[\upint f(x)=\int\bar{f}(x),\quad\lowint f(x)=\int\underline{f}(x).\tag{14}\]
For if \(f(x)\) is defined on \(A\) and is to begin with \(\geqq0\), choose for its ordinate set \(B\) a measurable set \(M\supseteqq B\) (for example, a \(G_\delta\)) with \(f_2(M)=\varphi_2(B)\). We can replace this \(M\) by any measurable set between \(M\) and \(B\), for example by the set (measurable in the plane if \(A\) is linearly measurable) \(\sum_x^A M_x\); the function
\[\varphi_1(M_x)\geqq\varphi_1(B_x)=f(x)\]
is integrable and its integral is \(=\varphi_2(B)\). Thus the first assertion, and analogously the second, holds for a nonnegative function \(f(x)\); it carries over directly to a function of arbitrary sign.

\NFolio{442}We can now see at once that the equality signs hold in formulas (9), so \(\upint f\) is the greatest lower bound \(\Phi\) of the upper sums \(\sum\mu_i\delta_i\), and \(\lowint f\) the least upper bound \(\Psi\) of the lower sums \(\sum\lambda_i\delta_i\). For \(\upint f=\int\bar{f}\) is the greatest lower bound of the upper sums \(\sum\bar{\mu}_i\delta_i\geqq\sum\mu_i\delta_i\), so it is \(\geqq\Phi\), which combined with (9) gives \(\upint f=\Phi\); likewise \(\lowint f=\Psi\).

From this, with the help of (10), or by using approximating integrable functions, we find the inequalities
\[\left\{\begin{aligned}\upint(f+g)&\leqq\upint f+\upint g,\\\lowint(f+g)&\geqq\lowint f+\lowint g.\end{aligned}\right.\tag{15}\]
If we replace \(g\) by \(-g\), the first gives
\[\upint(f-g)\leqq\upint f-\lowint g,\]
or, on replacing \(f\) by \(f+g\), the first of the two formulas
\[\left\{\begin{aligned}\upint(f+g)&\geqq\upint f+\lowint g,\\\lowint(f+g)&\leqq\upint f+\lowint g.\end{aligned}\right.\tag{16}\]
These sum formulas for functions correspond to those for sets (\Go{en-K10-3}{§ 3}, (3)), which, incidentally, is to be understood cum grano salis: if \(B_1\) and \(B_2\) are the ordinate sets of the nonnegative functions \(f_1(x)\) and \(f_2(x)\), then \(B=\gS(B_1,B_2)\) is the ordinate set not of \(f_1(x)+f_2(x)\), but of \(f(x)=\max[f_1(x),f_2(x)]\), and \(B'=\gD(B_1,B_2)\) is that of \(f'(x)=\min[f_1(x),f_2(x)]\).

We shall not go into the theory of \emph{improper} integrals, where the argument and function can be unbounded;\Fn{Here it is even convenient to allow the improper function values \(+\infty\), \(-\infty\); to the value \(+\infty\) there corresponds as ordinate a half-line \(y\geqq0\).} we note only that with the same definitions as on \Go{en-f-432}{p. 432}, if \(\int f(x)\) exists then so does \(\int|f(x)|\), so only the so-called \emph{absolutely convergent} integrals come into consideration in this way. The rest of the treatment is analogous to the one given here, though not everything can be carried over word for word; for example, in decomposing into horizontal and vertical strips we shall also have to allow countably many terms.

\UnitStart{K10-6}{2}{§ 6. Differentiation and Integration}{0}
\NFolio{443}\SecTitle{§ 6. Differentiation and Integration.}
Let a real function \(f(x)\) be defined on the closed interval \((a,b)\).\Fn{In this section the restriction to functions of one real variable is not merely a matter of form.} Divide the interval by inserting intermediate points
\[a=x_0<x_1<x_2<\ldots<x_{n-1}<x_n=b\]
and form the sum of the absolute values of the differences of the function values
\[v_0=\sum|f(x_i)-f(x_{i-1})|\quad(i=1,2,\ldots,n).\]
If these \(v_0\), for all partitions of the interval, form a bounded set, the function is said to be of \emph{bounded variation}; the least upper bound \(v\) of the \(v_0\) is called the (total) variation of \(f(x)\) on the interval \((a,b)\).

If we write \(p_0\) for the sum of the positive differences \(f(x_i)-f(x_{i-1})\) and \(-n_0\) for the sum of the negative ones (of course \(p_0=0\) if there are no positive differences), then
\[v_0=p_0+n_0,\quad f(b)-f(a)=p_0-n_0.\]
The least upper bounds \(p\), \(n\) of the numbers \(p_0\), \(n_0\) over all partitions of the interval are called the positive and negative variation of \(f(x)\). Since \(f(b)-f(a)\) is independent of the partition of the interval, it follows from
\[p_0=\frac{1}{2}v_0+\frac{1}{2}[f(b)-f(a)],\quad n_0=\frac{1}{2}v_0-\frac{1}{2}[f(b)-f(a)]\]
that these equations still hold when we pass to the least upper bounds, so
\[v=p+n,\quad f(b)-f(a)=p-n.\]
If \(f(x)\) is of bounded variation on the interval \((a,b)\), it is also of bounded variation on every interval \((a,x)\) for \(a\leqq x\leqq b\). If we denote the total, positive, and negative variation on this interval by \(v(x)\), \(p(x)\), \(n(x)\), these are obviously monotonically increasing functions, i.e., \(v(x)\leqq v(x')\) for \(x<x'\). It follows that a function of bounded variation
\[f(x)=f(a)+p(x)-n(x)\]
can be represented as the \emph{difference (or sum) of two monotonic functions}; incidentally, as we see at once, a continuous function of bounded variation can be represented as the difference of continuous monotonic functions. Conversely, a monotonic function is certainly of bounded variation, since in this case we always have \(v_0=|f(b)-f(a)|\), and the sum or difference of two functions of bounded variation is again a function of bounded variation.

\NFolio{444}Let us form a \emph{well-ordered, closed} set
\[X=\{x_0,x_1,\ldots,x_\xi,\ldots,x_\eta\}\]
with \(x_0=a\), \(x_\eta=b\). If \(f(x)\) is \emph{continuous and of bounded variation} \(v\) on \((a,b)\), then
\[f(b)-f(a)=\sum_\xi[f(x_{\xi+1})-f(x_\xi)]\quad(\xi<\eta).\tag{1}\]
For finite \(\eta\) this is evident. If \(\eta\) is infinite, it is countable, since every well-ordered linear point set is at most countable (\Go{en-f-279}{p. 279}). Now since the sum of the absolute values of any finite number of terms of the series on the right is always \(\leqq v\), this series is absolutely convergent, and so are its subseries. It is now easy to prove by induction that the asserted formula holds for the given set \(X\) of type \(\eta+1\) if it holds for all sets of type \(\xi+1\) \((\xi<\eta)\). The inference from \(\eta\) to \(\eta+1\) is evident. If, on the other hand, \(\eta\) is a limit number, namely the limit of the sequence \(0=\eta_0<\eta_1<\eta_2<\ldots\), then by splitting the series into subseries (as absolute convergence allows) we get
\[\sum_\xi=\sum_{\xi_1}+\sum_{\xi_2}+\ldots,\]
where these indices range according to the inequalities
\[\eta_0\leqq\xi_1<\eta_1,\ \eta_1\leqq\xi_2<\eta_2,\ldots,\]
so
\[\begin{aligned}\sum_\xi&=[f(x_{\eta_1})-f(x_{\eta_0})]+[f(x_{\eta_2})-f(x_{\eta_1})]+\ldots\\&=\lim f(x_{\eta_n})-f(x_0).\end{aligned}\]
Now since the set \(X\) was closed, \(\lim x_{\eta_n}=x_\eta\), and since \(f(x)\) was assumed continuous, \(\lim f(x_{\eta_n})=f(x_\eta)\), hence
\[\sum_\xi=f(x_\eta)-f(x_0)=f(b)-f(a).\]

Now let \(f(x)\) be a function defined on the interval \(A=(a,b)\) \emph{all of whose difference quotients}
\[f(\alpha,\beta)=\frac{f(\beta)-f(\alpha)}{\beta-\alpha}\]
\emph{form a bounded set}; \(f(x)\) is obviously continuous and of bounded variation. Its four derivatives (\Go{en-f-396}{p. 396}) are bounded and measurable, hence integrable. Let, for example,
\[g(x)=\limsup_{h=0}f(x,x+h)\quad(h>0)\]
be the upper right derivative (\(g(b)\) an arbitrary value); we want to show that
\[\int g(x)=f(b)-f(a).\tag{2}\]
\NFolio{445}By the definition of the upper limit, for each \(x\) other than \(b\) and each positive \(\varepsilon\) there are arbitrarily small (positive) values of \(h\) for which
\[f(x,x+h)>g(x)-\varepsilon,\]
while at the same time for all sufficiently small values of \(h\) we have
\[f(x,x+h)<g(x)+\varepsilon;\]
so there are arbitrarily small \(h\) that satisfy both inequalities.

Let us choose the positive number \(\mu\) so large that for all \(x\) we have
\[|g(x)|<\mu\]
and divide the interval \((-\mu,\mu)\) into \(n\) subintervals \((y_{i-1},y_i)\), of equal length for simplicity, with \(y_i=-\mu+\frac{i}{n}\cdot2\mu\); if \(A_i\) is the set of places where
\[y_{i-1}<g(x)\leqq y_i,\quad(i=1,2,\ldots,n),\]
then
\[\sum y_{i-1}f_1(A_i)\leqq\int g(x)\leqq\sum y_if_1(A_i).\tag{3}\]
Because
\[A=\sum A_i,\quad f_1(A)=\sum f_1(A_i)=b-a,\]
the two outer terms differ by \(\frac{2\mu}{n}(b-a)\), hence by arbitrarily little for sufficiently large \(n\). Next we enclose each set \(A_i\) in a linear region \(G_i\) with
\[f_1(G_i)<f_1(A_i)+\frac{1}{n^2}.\]
If \(a\leqq x<b\) and \(x\) belongs to \(A_i\), then, since \(y_{i-1}<g(x)<y_{i+1}\), there are arbitrarily small positive \(h\) with \(x+h\leqq b\) such that
\[y_{i-1}<f(x,x+h)<y_{i+1};\]
among these we choose an \(h=h(x)\) (depending on \(x\)) such that the interval
\[J(x)=\text{ set of points }u\text{ with }x\leqq u<x+h(x)\]
is still contained in the region \(G_i\). We also denote the right endpoint of this interval assigned to the point \(x\) by
\[\varphi(x)=x+h(x).\]
We can now cover the entire interval with a finite or countable set of \emph{pairwise disjoint} intervals \(J(x)\) as follows. We assign points of the interval \(A\) to certain ordinal numbers \(<\omega_1\) by the following inductive definition: \(x_0=a\) and for \(\eta>0\),
\[x_\eta=\text{ least upper bound of }\varphi(x_\xi)\text{ for }\xi<\eta,\]
provided that all \(x_\xi\) are defined and \(<b\). Arguments \NFolio{446}of the kind now familiar to the reader show that this defines a \emph{well-ordered closed} set
\[X=\{x_0,x_1,\ldots,x_\xi,\ldots,x_\eta\}\]
with \(x_0=a\) and \(x_\eta=b\); its beginning, if it is infinite, is
\[x_0=a,\ x_1=\varphi(x_0)>x_0,\ x_2=\varphi(x_1)>x_1,\ldots,x_\omega=\lim x_\nu,\ldots.\]
For \(\xi<\eta\), \(J(x_\xi)\) is the interval specified above, from \(x_\xi\) inclusive to \(\varphi(x_\xi)=x_{\xi+1}\) exclusive. If \(J_i\) denotes the sum of those intervals \(J(x_\xi)\) whose left endpoints \(x_\xi\) belong to \(A_i\), then
\[A-\{b\}=\sum_\xi J(x_\xi)=\sum_i J_i;\]
each \(J_i\), as a sum of intervals, is measurable, and
\[\sum f_1(J_i)=b-a.\]
Now by construction, if \(x_\xi\) belongs to \(A_i\), we have
\[\begin{gathered}y_{i-1}<f(x_\xi,x_{\xi+1})<y_{i+1},\\y_{i-1}(x_{\xi+1}-x_\xi)<f(x_{\xi+1})-f(x_\xi)<y_{i+1}(x_{\xi+1}-x_\xi).\end{gathered}\]
So, summing over all \(\xi<\eta\), which gives three absolutely convergent series, and using (1), we get
\[\sum y_{i-1}f_1(J_i)\leqq f(b)-f(a)\leqq\sum y_{i+1}f_1(J_i);\tag{4}\]
the two outer terms of this inequality differ by \(\frac{4\mu}{n}\cdot(b-a)\).

Finally, we compare the left-hand terms in (3) and (4) with each other and with \(\sum y_{i-1}f_1(G_i)\), bearing in mind that \(J_i\) and \(A_i\) are subsets of \(G_i\). Accordingly,
\[|\sum y_{i-1}[f_1(G_i)-f_1(A_i)]|\leqq\mu\cdot\sum[f_1(G_i)-f_1(A_i)]<\frac{\mu}{n},\]
and likewise
\[|\sum y_{i-1}[f_1(G_i)-f_1(J_i)]|\leqq\mu\cdot\sum[f_1(G_i)-f_1(J_i)]<\frac{\mu}{n},\]
so
\[|\sum y_{i-1}[f_1(J_i)-f_1(A_i)]|<\frac{2\mu}{n}.\]
For sufficiently large \(n\), then, all the quantities compared in (3) and (4) differ from one another by arbitrarily little, which proves equation (2).

This holds, of course, for each of the four derivatives. Thus:

\emph{If \(f(x)\) is a function defined on the interval \((a,b)\) with bounded difference quotients, and \(g(x)\) is one of its four derivatives, then}
\[\int_a^b g(x)=f(b)-f(a).\]
\NFolio{447}For any two of these derivatives, \(\int_a^b(g_1(x)-g_2(x))=0\), and since this holds \emph{also for every subinterval}, we have (\Go{en-f-438}{p. 438}) \(g_1(x)=g_2(x)\) except on a set of measure zero. Any two of these derivatives, and hence all four, agree except on a set of measure zero; except on a set of measure zero, then, \(f(x)\) has a single derivative \(f'(x)\); in other words, \emph{every function with bounded difference quotients is differentiable except on a set of measure zero.}

If \(f(x)\) is integrable on \((a,b)\), its integral
\[F(x)=\int_a^x f(x)\]
has bounded difference quotients, for the absolute value of \(F(\alpha,\beta)=\int_\alpha^\beta f(x):(\beta-\alpha)\) is at most the least upper bound of \(|f(x)|\) on the whole interval. If \(g(x)\) is one of the derivatives of \(F(x)\), then
\[\int_a^b g(x)=F(b)=\int_a^b f(x),\]
and it follows as above that, except on a set of measure zero, \(f(x)\) is the derivative of \(F(x)\). \emph{Every integrable or measurable} (bounded) \emph{function is, except on a set of measure zero, a derivative and hence the limit of a sequence of continuous functions}; compare this with the discussion of Baire functions in \Go{en-K10-4}{§ 4}, IV.

Of course these theorems become still more interesting once we free them from the assumptions imposed by the restriction to proper integrals. For the next-to-last theorem, on the differentiability of a function with bounded difference quotients, this generalization is possible without resorting to improper integrals and gives Lebesgue's beautiful theorem:

\emph{Every continuous function of bounded variation is differentiable except on a set of measure zero.}

It is enough to prove this for monotonic functions. If \(y=f(x)\) is continuous and monotonic (nondecreasing) on the interval \((x_0,x_1)\), with \(y'\geqq y\) for \(x'>x\), then, with an arbitrary positive constant \(\beta\),
\[t=x+\beta y\]
is also continuous and monotonic (increasing), with \(t'>t\) for \(x'>x\). If we introduce \(t\) as the independent variable, then \(x=x(t)\) and \(y=y(t)\) become \NFolio{448}functions of \(t\) on the interval \((t_0,t_1)\) with bounded difference quotients, for corresponding values give
\[\begin{gathered}t'-t=x'-x+\beta(y'-y),\\0\leqq\frac{x'-x}{t'-t}\leqq1,\quad0\leqq\frac{y'-y}{t'-t}\leqq\frac{1}{\beta}.\end{gathered}\]
Hence \(x(t)\) and \(y(t)\) are both differentiable except on a set \(T_0\) (of numbers \(t\)) of measure zero. If, further, \(\xi(t)\) is the lower right derivative of \(x(t)\), then
\[x_1-x_0=\int_{t_0}^{t_1}\xi(t),\]
and if \(T_1\) denotes the set of places \(t\) where \(\xi(t)=0\) and \(T_2\) the remaining places, so that \((t_0,t_1)=T_1+T_2\), then, since \(\xi(t)\leqq1\) everywhere, it follows that
\[x_1-x_0\leqq f_1(T_2)=t_1-t_0-f_1(T_1),\]
so \(T_1\) has linear measure
\[f_1(T_1)\leqq t_1-t_0-(x_1-x_0)=\beta(y_1-y_0).\]
Except on the set \(T=\gS(T_0,T_1)\) of measure \(\leqq\beta(y_1-y_0)\), then, both derivatives \(\frac{dx}{dt}>0\) and \(\frac{dy}{dt}\) exist, and so does the derivative \(\frac{dy}{dx}\). The set \(T\) has as its image under \(x=x(t)\) a set \(X\) of outer measure \(\varphi_1(X)\leqq f_1(T)\), as we see at once by enclosing \(T\) in a linear region and noting that to a \(t\)-interval there always corresponds an \(x\)-interval of at most the same length, \(x'-x\leqq t'-t\). The set of places \(x\) where \(\frac{dy}{dx}\) does not exist is \(\subseteqq X\), so it has outer measure \(\leqq\beta(y_1-y_0)\) and hence, since \(\beta\) is arbitrary, measure zero; the monotonic function \(y=f(x)\) is differentiable except on a set of measure zero.

\UnitStart{A}{1}{Appendix}{1}
\NFolio{449}\ChapNo{Appendix.}
\ChapTitle{Additions and Notes.}
The following are general accounts of set theory:

A. Schoenflies, Die Entwickelung der Lehre von den Punktmannigfaltigkeiten. Part One (Leipzig 1900), Part Two (Leipzig 1908). Jahresbericht der Deutschen Mathematiker-Vereinigung, vol. 8 and 2nd supplementary volume.\Fn{Cited as \emph{Bericht} I, II. In view of the readers this book is intended for, we should point out that Schoenflies's report is not suitable for beginners, while the critical reader will draw ample inspiration from it and give this astonishingly comprehensive account of so wide a field its due.}

A. Schoenflies, Entwickelung der Mengenlehre und ihrer Anwendungen, first half (Leipzig and Berlin 1913).\Fn{This reworking of the corresponding chapters of Bericht I appeared shortly before the typesetting of this book was finished and could still be taken into account, but only in this appendix; it is cited as \emph{Mengenlehre}.}

W. H. Young and Grace Chisholm Young, The theory of sets of points (Cambridge 1906).

We refer the reader to these works in particular to supplement our references.

\UnitStart{A1}{2}{First Chapter}{0}
\SecTitle{First Chapter.}
\Head{\SecMark{A1-1}{§ 1}\Go{en-K1-1}{§ 1}.}
\Go{en-f-1}{p. 1}. G. Cantor set out his researches in numerous shorter papers, some of which are collected (in French translation) in Acta math. \textbf{2} (1883). Those we will mention more often are the following, cited as \emph{Punktmengen} and \emph{Beiträge}:

Über unendliche lineare Punktmannigfaltigkeiten:

I. Math. Ann. \textbf{15} (1879).

II. Math. Ann. \textbf{17} (1880).

III. Math. Ann. \textbf{20} (1882).

IV. Math. Ann. \textbf{21} (1883).

V. Math. Ann. \textbf{21} (1883).

VI. Math. Ann. \textbf{23} (1884). \NFolio{450}V also appeared separately: Grundlagen einer allgemeinen Mannigfaltigkeitslehre (Leipzig 1883).

Beiträge zur Begründung der transfiniten Mengenlehre:

I. Math. Ann. \textbf{46} (1895).

II. Math. Ann. \textbf{49} (1897). The expression Paradoxieen des Unendlichen is the title of a work by B. Bolzano (Leipzig 1851, 2nd ed., Berlin 1889).

\Go{en-f-2}{p. 2}. E. Zermelo, Untersuchungen über die Grundlagen der Mengenlehre I, Math. Ann. \textbf{65} (1908). The real and alleged antinomies of set theory have given rise to extensive controversy. The paradox of the “set of all ordinal numbers” was noticed by C. Burali-Forti: Una questione sui numeri transfiniti, Rend. Palermo \textbf{11} (1897); the paradox of the “set of all sets that do not contain themselves,” more logical than mathematical in character, by B. Russell, The principles of mathematics I (Cambridge 1903), ch. X. Cf. the account in G. Hessenberg, Grundbegriffe der Mengenlehre (Göttingen 1906) and the posthumous work by J. König that has just appeared, Neue Grundlagen der Logik, Arithmetik und Mengenlehre (Leipzig 1914).

The much-debated question of when a mathematical object, say a number, a set, or a function, is to count as “defined” belongs here too (the question of the definition of a “definition”). We follow Cantor's liberal view (Punktmengen III) and do not require that the logical disjunction, whether or not a thing belongs to a set, actually be decidable by the means now at our disposal. A real number is either algebraic or transcendental, and so the set of transcendental numbers is “well defined,” even though at the time of Cantor's paper just mentioned it was not yet known that \(\pi\) belongs to it (F. Lindemann's famous paper, incidentally, appears later in the same volume of the Annalen), and even today we do not know whether, for example, \(\pi^\pi\) belongs to it. The function \(f(x)\) that equals 1 for rational \(x\) and 0 for irrational \(x\) is well defined, although we do not know the values \(f(2^e)\), \(f(2^\pi)\), \(f(\pi^\pi)\), and so on. This concept of a set and this concept of a function (Dirichlet's) are tied neither to “criteria that require only a finite number of trials” nor to “analytic representations” and the like. As is well known, L. Kronecker demanded the opposite, the narrowest possible restriction on mathematical definition, but no one has ever seriously carried it through.

\NFolio{451}\Head{\SecMark{A1-6}{§ 6}\Go{en-K1-6}{§ 6}.}
\Go{en-f-14}{p. 14}. \emph{On the problem of content.} The announcement at the end of the section referred to an account of the theory of content (\Go{en-K10}{Chap. X}) that we had originally planned. It has now been replaced by a different, shorter one, but the following details of it seem to deserve some attention.

Suppose the sets \(A\) of a ring \(\mathfrak{M}\) have already been assigned “contents” \(f(A)\) that satisfy the symmetry axiom (\Go{en-f-403}{p. 403}),\Fn{The empty set is to have content 0, so that the sum axiom \(f(X_1+X_2)=f(X_1)+f(X_2)\) follows as a special case of the symmetry axiom.} i.e., for
\[A_1=\gS(X_1,X_2),\quad A_2=\gD(X_1,X_2)\]
we have
\[f(X_1)+f(X_2)=f(A_1)+f(A_2).\]
Then in general: \emph{if \(X_1,\penalty300 X_2,\penalty300 \ldots,\penalty300 X_m\) are sets of the ring and \(A_1,\penalty300 A_2,\penalty300 \ldots,\penalty300 A_m\) their elementary symmetric sets, then}
\[f(X_1)+f(X_2)+\ldots+f(X_m)=f(A_1)+f(A_2)+\ldots+f(A_m).\]
We prove this by inference from \(m\) to \(m+1\). If we add an \((m+1)\)th set \(Y\) and denote the elementary symmetric sets of \(X_1,\penalty300 \ldots,\penalty300 X_m,\penalty300 Y\) by \(C_1,\penalty300 C_2,\penalty300 \ldots,\penalty300 C_{m+1}\), then by (5), \Go{en-f-12}{p. 12}, for \(i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m+1\) we have
\[C_i=\gS(A_i,\gD(A_{i-1},Y)),\]
where \(A_{m+1}=0\) and \(A_0\) is understood to be a set comprising the sets \(X_i\), \(Y\), say their sum. If we write \(\gD(A_i,Y)=D_i\), then
\[\gS(A_i,D_{i-1})=C_i,\quad\gD(A_i,D_{i-1})=D_i,\]
the latter because \(A_i\subseteqq A_{i-1}\). Thus
\[f(C_i)+f(D_i)=f(A_i)+f(D_{i-1}),\]
so
\[\begin{aligned}&f(C_1)+f(C_2)+\ldots+f(C_{m+1})\\={}&f(A_1)+f(A_2)+\ldots+f(A_{m+1})+f(D_0)-f(D_{m+1})\\={}&f(A_1)+f(A_2)+\ldots+f(A_m)+f(Y)\\={}&f(X_1)+f(X_2)+\ldots+f(X_m)+f(Y),\end{aligned}\]
since \(A_{m+1}=D_{m+1}=0\), \(D_0=Y\). So the theorem holds for \(m+1\) sets if it holds for \(m\) sets.

We can now show \emph{that contents can also be assigned, and in only one way, to the sets of the smallest field \(\mathfrak{K}=\mathfrak{M}_\varkappa\).} By \Go{en-f-16}{p. 16} these sets can be represented in the form
\[A=(Z_1-Y_1)+(Z_2-Y_2)+\ldots+(Z_m-Y_m),\]
\NFolio{452}where \(Z_i\) and \(Y_i\subseteqq Z_i\) are sets from \(\mathfrak{M}\). If a determination of content for \(\mathfrak{K}\) that leaves the contents of \(\mathfrak{M}\) unchanged and satisfies the sum axiom is to be possible, then \(A\) must in any case be given the content
\[f(A)=\sum[f(Z_i)-f(Y_i)];\]
but we have to show that this depends only on \(A\) and not on the representation chosen. Now if at the same time
\[A=(W_1-V_1)+(W_2-V_2)+\ldots+(W_n-V_n),\]
then we saw on \Go{en-f-14}{p. 14} that the two systems of sets \(Z_i\), \(V_k\) and \(Y_i\), \(W_k\) have the same elementary symmetric sets; so by the generalized law of symmetry
\[\sum f(Z_i)+\sum f(V_k)=\sum f(Y_i)+\sum f(W_k),\]
and thus indeed
\[\sum[f(Z_i)-f(Y_i)]=\sum[f(W_k)-f(V_k)].\]
Since we also have \(f(A)+f(B)=f(A+B)\), the contents of the sets of \(\mathfrak{K}\) obey the sum axiom and, since we are dealing with a field, the symmetry axiom as well.

To give some idea also of how the originally intended account of content was to proceed, let an outer content \(\varphi(A)\) and an inner content \(\psi(A)\) be assigned to each set \(A\) by “interpolation” with respect to a system \(\mathfrak{M}\) whose sets have already been given contents: namely, \(\varphi(A)\) as the greatest lower bound of the \(f(P)\) and \(\psi(A)\) as the least upper bound of the \(f(Q)\), where \(P\supseteqq A\) and \(Q\subseteqq A\) are sets from \(\mathfrak{M}\). These outer and inner contents satisfy the symmetry or sum formulas in \Go{en-K10-2}{Chap. X, § 2}, (1), (2), (3), depending on whether \(\mathfrak{M}\) is a ring or a field. Now let \(\mathfrak{F}_0\) be the ring of closed polygons, \(\mathfrak{G}_0\) the ring of polygonal regions, \(\mathfrak{K}_0\) the smallest field over \(\mathfrak{F}_0\) or \(\mathfrak{G}_0\); \(\mathfrak{F}\) the ring of (bounded) closed sets, \(\mathfrak{G}\) the ring of (bounded) regions, \(\mathfrak{K}\) the smallest field over \(\mathfrak{F}\) or \(\mathfrak{G}\). The determination of content for \(\mathfrak{F}_0\) (or \(\mathfrak{G}_0\)), defined by elementary geometry, can be extended to one for \(\mathfrak{K}_0\); the outer and inner contents \(\varphi_0(A)\), \(\psi_0(A)\) found by interpolation from \(\mathfrak{K}_0\) (or from \(\mathfrak{F}_0\) or \(\mathfrak{G}_0\) itself) correspond to the Peano–Jordan point of view. The outer contents \(\varphi_0(F)\) of closed sets, or the inner contents \(\psi_0(G)\) of regions, satisfy the symmetry axiom, and the resulting determination of content for \(\mathfrak{F}\) or \(\mathfrak{G}\) can now be extended to a determination of content for \(\mathfrak{K}\) (the same in both cases). Finally, the numbers \(\varphi(A)\), \(\psi(A)\) that result from interpolation from \(\mathfrak{K}\) are the outer and inner Lebesgue measure of \(A\); \(\mathfrak{K}\) can also be replaced by \(\mathfrak{G}\) when finding \(\varphi(A)\) and by \(\mathfrak{F}\) when finding \(\psi(A)\).

\NFolio{453}\Head{\SecMark{A1-8}{§ 8}\Go{en-K1-8}{§ 8}.}
\Go{en-f-18}{p. 18}. The expression “almost all” is from G. Kowalewski, Einführung in die Infinitesimalrechnung (Leipzig 1908), p. 14.

\Head{\SecMark{A1-9}{§ 9}\Go{en-K1-9}{§ 9}.}
\Go{en-f-21}{p. 21}. The sets \(\Limsup X_i\) and \(\Liminf X_i\) of course occur implicitly in many places in the set-theoretic literature; as I now see, E. Borel had already considered them in their own right and called them ensemble limite complet, ensemble limite restreint: Leçons sur les fonctions de variables réelles (Paris 1905), p. 18.

\UnitStart{A2}{2}{Second Chapter}{0}
\SecTitle{Second Chapter.}
\Head{\SecMark{A2-1}{§ 1}\Go{en-K2-1}{§ 1}.}
\Go{en-f-32}{p. 32}. The ordered pair \((a,b)\) is the natural basis of the functional relation. If we want to do without it and work only with sets, at first we can define a function \(b=f(a)\) only when the sets \(A\), \(B\) over which \(a\), \(b\) range have no element in common, and only by way of two such functions can we then handle the general case; this is what E. Zermelo does in Untersuchungen über die Grundlagen der Mengenlehre I, Math. Ann. \textbf{65} (1908). But since the order of \(a\), \(b\) matters even in the basic relation “\(a\) is an element of \(b\)” (\(a\varepsilon b\), Zermelo), it seems to me an illusion that the ordered pair can be dispensed with.

\UnitStart{A3}{2}{Third Chapter}{0}
\SecTitle{Third Chapter.}
\Head{\SecMark{A3-1}{§ 1}\Go{en-K3-1}{§ 1}.}
\Go{en-f-46}{p. 46}. These explanations of cardinality are found in Cantor, Beiträge I, p. 481, and B. Russell, The principles of mathematics I (Cambridge 1903), p. 115. In keeping with that double abstraction, Cantor denotes the cardinality of \(M\) by \(\overline{\bar{M}}\) and its order type by \(\bar{M}\). The so-called definition by abstraction (in which a symmetric, transitive relation is used to divide things into “classes,” and what the individuals in a class have in common is hypostatized as an independent object of thought) is typical of mathematics, but often suffers from a certain lack of clarity.

\Head{\SecMark{A3-2}{§ 2}\Go{en-K3-2}{§ 2}.}
\Go{en-f-48}{p. 48}. If, like Schoenflies (Bericht I, p. 15, Mengenlehre, p. 33), we take \(A'\), \(B'\) to be \emph{proper} subsets (\(A'\subset A\), \(B'\subset B\)), then we have to distinguish finite from infinite sets; \NFolio{454}for the former, case (1) is excluded and (4) gives equivalence, and for the latter the reverse holds (once the well-ordering theorem has been proved and we know that all sets are comparable). This is not the only reason why we consider it quite unsuitable to use the word subset in a way that does not count the set \(A\) itself among the subsets of \(A\).

For the literature on the equivalence theorem, cf. Schoenflies, Mengenlehre, p. 34.

\Head{\SecMark{A3-4}{§ 4}\Go{en-K3-4}{§ 4}.}
\Go{en-f-57}{p. 57}. J. König, Zum Kontinuumproblem, Math. Ann. \textbf{60} (1905).

\Head{\SecMark{A3-5}{§ 5}\Go{en-K3-5}{§ 5}.}
\Go{en-f-61}{p. 61}. Cantor, Über eine Eigenschaft des Inbegriffs aller reellen algebraischen Zahlen, Journ. f. Math. \textbf{77} (1874).

\Go{en-f-62}{p. 62}. The reader interested in further curiosities of the infinite may consult, for example, J. Richard, Sur la philosophie des mathématiques (Paris 1903).

\Go{en-f-64}{p. 64}. Cantor discovered the uncountability of the continuum as early as 1874 (reference for \Go{en-f-61}{p. 61}). The proof in the text is also his: Über eine elementare Frage der Mannigfaltigkeitslehre, Jahresber. d. Deutschen Math.-Vg. \textbf{1} (1892).

\Go{en-f-65}{p. 65}. Cantor, Ein Beitrag zur Mannigfaltigkeitslehre, Journ. f. Math. \textbf{84} (1878). Here the continuum hypothesis is first stated in the form that every infinite linear point set is either countable or of the cardinality of the continuum. The discovery that the plane and higher-dimensional space, too, have only the cardinality of the continuum is reported there as well.

\UnitStart{A4}{2}{Fourth Chapter}{0}
\SecTitle{Fourth Chapter.}
On the theory of ordered sets, cf. Cantor's Beiträge and also (especially for \Go{en-K6}{Chap. VI}) F. Hausdorff, Untersuchungen über Ordnungstypen I--V, Berichte der Sächs. Ges. d. Wiss. \textbf{58} (1906), \textbf{59} (1907); Grundzüge einer Theorie der geordneten Mengen, Math. Ann. \textbf{65} (1908), as well as more recent papers by P. Mahlo in the Leipzig Berichte just mentioned (since 1909).

\Head{\SecMark{A4-1}{§ 1}\Go{en-K4-1}{§ 1}.}
\Go{en-f-70}{p. 70}. It still seems doubtful here that a set can always be ordered, i.e., that there are functions \(f(p)\) or sets of pairs \(P\) of the kind indicated; but later (\Go{en-K5-7}{Chap. V, § 7}) it is proved that every set can even be well-ordered.

\Go{en-f-79}{p. 79}. For \(\omega+\omega\) Cantor at first writes \(2\omega\), and in the Beiträge \(\omega2\).

\NFolio{455}\Head{\SecMark{A4-5}{§ 5}\Go{en-K4-5}{§ 5}.}
\Go{en-f-90}{p. 90}. R. Dedekind, Stetigkeit und irrationale Zahlen (Braunschweig 1872).

\Head{\SecMark{A4-7}{§ 7}\Go{en-K4-7}{§ 7}.}
\Go{en-f-97}{p. 97}. The proof that \(T(\aleph_0)\geqq\aleph\) in cardinality is Cantor's; the proof that the cardinality is \(\leqq\aleph\) is F. Bernstein's; both proofs are given in Bernstein's dissertation, Untersuchungen aus der Mengenlehre (Halle 1901). The theorem can be generalized without difficulty: the class of types \(T(\aleph_\alpha)\) has cardinality \(2^{\aleph_\alpha}\); the number class \(Z(\aleph_\alpha)\) has cardinality \(\aleph_{\alpha+1}\leqq2^{\aleph_\alpha}\) (cf. \Go{en-f-122}{p. 122}).

\Go{en-f-99}{p. 99}. Theorem II of Cantor, Beiträge I, p. 504. Thus the set \(R_a\) of rational numbers \(>a\) always has type \(\eta\); a similarity mapping from \(R_0\) onto \(R_a\) can obviously be completed to a continuous, one-to-one mapping \(y=f(x)\) of the whole half-line \(x>0\) onto the half-line \(y>a\), under which \(y\) and \(x\) are either both rational or both irrational (as for rational \(a\) in the trivial mapping \(y=a+x\)).

If to an arbitrary sequence of natural numbers \(a_1,\penalty300 a_2,\penalty300 a_3,\penalty300 \ldots\) we assign on the one hand the infinite dyadic fraction
\[x=\left(\frac{1}{2}\right)^{a_1}+\left(\frac{1}{2}\right)^{a_1+a_2}+\left(\frac{1}{2}\right)^{a_1+a_2+a_3}+\ldots\]
and on the other the continued fraction
\[y=1:(a_1+1)-1:(a_2+1)-1:(a_3+1)-\ldots,\]
this defines (with the addition of \(f(0)=0\)) a continuous monotonic function \(y=f(x)\) on the interval \((0,1)\), under which a dyadic rational \(x\) is assigned a rational \(y\), and a rational but not dyadic \(x\) a quadratic irrational \(y\). Cf. H. Minkowski, Zur Geometrie der Zahlen, Verh. d. Heidelberger Kongr. (Leipzig 1905).

\UnitStart{A5}{2}{Fifth Chapter}{0}
\SecTitle{Fifth Chapter.}
On the theory of well-ordered sets, cf., besides Cantor's Beiträge, in particular G. Hessenberg, Grundbegriffe der Mengenlehre (Göttingen 1906), the first account to treat the subject in general.

\Head{\SecMark{A5-3}{§ 3}\Go{en-K5-3}{§ 3}.}
\Go{en-f-114}{p. 114}. More on normal functions in O. Veblen, Continuous increasing functions of finite and transfinite ordinals, Trans. Amer. Math. Soc. \textbf{9} (1908). We also refer the reader to E. Jacobsthal, Über den Aufbau der transfiniten Arithmetik, Math. Ann. \textbf{66} (1908); Zur Arithmetik der transfiniten Zahlen, Math. Ann. \textbf{67} (1909).

\NFolio{456}\Head{\SecMark{A5-5}{§ 5}\Go{en-K5-5}{§ 5}.}
\Go{en-f-127}{p. 127}. G. Hessenberg, Grundbegriffe der Mengenlehre, p. 593, gave the first (more cumbersome) proof of the equation \(\aleph_\alpha^2=\aleph_\alpha\); the proof based on the diagonal procedure was first published by Ph. Jourdain, On the multiplication of Alephs, Math. Ann. \textbf{65} (1908).

\Head{\SecMark{A5-7}{§ 7}\Go{en-K5-7}{§ 7}.}
E. Zermelo, Beweis, daß jede Menge wohlgeordnet werden kann, Math. Ann. \textbf{59} (1904); Neuer Beweis für die Möglichkeit einer Wohlordnung, Math. Ann. \textbf{65} (1908).

\UnitStart{A6}{2}{Sixth Chapter}{0}
\SecTitle{Sixth Chapter.}
\Head{\SecMark{A6-2}{§ 2}\Go{en-K6-2}{§ 2}.}
\Go{en-f-146}{p. 146}. I gave the existence proof for sets of prescribed species in Grundzüge einer Theorie der geordneten Mengen, Math. Ann. \textbf{65} (1908), § 21. The number of species and genera, § 22.

\Head{\SecMark{A6-3}{§ 3}\Go{en-K6-3}{§ 3}.}
\Go{en-f-158}{p. 158}. Every bounded, perfect, nowhere dense set of real numbers, ordered by numerical value, has type \(2^{\omega^*}\).

\Head{\SecMark{A6-10}{§ 10}\Go{en-K6-10}{§ 10}.}
Cf. here F. Hausdorff, Die Graduierung nach dem Endverlauf, Abhandl. der Sächs. Ges. d. Wiss. \textbf{31} (1909); Untersuchungen über Ordnungstypen V (Über Pantachietypen), Berichte der Sächs. Ges. d. Wiss. \textbf{59} (1907), where one also finds references and a critique of the often mistaken views of the problem of graduation.

\Head{\SecMark{A6-11}{§ 11}\Go{en-K6-11}{§ 11}.}
\Go{en-f-199}{p. 199}. H. Hahn, Über die nichtarchimedischen Größensysteme, Ber. d. Wiener Ak. d. Wiss. \textbf{116} (1907). Cf. also the works cited there, in particular G. Veronese, Fondamenti di geometria (Padua 1891), translated into German by A. Schepp (Leipzig 1894).

\UnitStart{A7}{2}{Seventh Chapter}{0}
\SecTitle{Seventh Chapter.}
\Head{\SecMark{A7-1}{§ 1}\Go{en-K7-1}{§ 1}.}
\Go{en-f-210}{p. 210}. M. Fréchet's theory, Sur quelques points du calcul fonctionnel, Thèse (Paris 1906) \(=\) Rend. Palermo \textbf{22} (1906), rests on the concept of a limit. I presented the main features of the theory of neighborhoods \NFolio{457}developed here in a lecture course on set theory at the University of Bonn in the summer semester of 1912.

\Go{en-f-211}{p. 211}. H. Weyl, Die Idee der Riemannschen Fläche (Leipzig and Berlin 1913).

\Go{en-f-214}{p. 214}. In an arbitrary ordered set (which may therefore also have a first or last element), all segments (including initial and final segments) that contain \(x\) are to be taken as neighborhoods of \(x\). With these two-sided neighborhoods, incidentally, the order would recede somewhat into the background. But the right-sided neighborhoods of \(x\), defined by \(x\leqq y\) or \(x\leqq y<b\), satisfy the neighborhood axioms too, as do the left-sided ones defined by \(y\leqq x\) or \(a<y\leqq x\). --- A. Haar and D. König, Über einfach geordnete Mengen, Journ. f. Math. \textbf{139} (1911), and H. Hahn, Über einfach geordnete Mengen, Ber. d. Wiener Ak. d. Wiss. \textbf{122} (1913), deal with the extension of the theory of point sets to ordered sets.

\Head{\SecMark{A7-3}{§ 3}\Go{en-K7-3}{§ 3}.}
\Go{en-f-229}{p. 229}. As a natural generalization we can consider the set \(D=\gD_P P_\alpha\), where \(P\) ranges over all sets of a certain kind contained in \(A\), or \(Q=A-P\) over all sets of the corresponding kind contained in \(A\). For example, to refer to passages later in the text: \(Q\) a set \(F_\sigma\), or \(Q\) a set of the first category with respect to \(A\). Under certain circumstances the criterion \(D=0\) is sufficient (and in any case necessary) for \(A\) itself to be a set \(Q\).

\Head{\SecMark{A7-4}{§ 4}\Go{en-K7-4}{§ 4}.}
\Go{en-f-230}{p. 230}. Theorem I is hinted at in Cantor, Punktmengen II.

\Go{en-f-231}{p. 231}. Many proofs, some of them incomprehensibly complicated, have been given for Borel's theorem; cf. Schoenflies, Mengenlehre, p. 234.

\Head{\SecMark{A7-5}{§ 5}\Go{en-K7-5}{§ 5}.}
\Go{en-f-234}{p. 234}. We hope to have brought some order to the formation of limits here; closed limits (which are joined in \Go{en-K8-6}{Chap. VIII, § 6} by the metric limit) have often been treated before, more or less clearly, for example in Schoenflies, Bericht II, p. 109, whereas for limit regions I know of only a beginning made by C. Carathéodory: Untersuchungen über die konformen Abbildungen von festen und veränderlichen Gebieten, Math. Ann. \textbf{72} (1912), p. 124.

\NFolio{458}\Head{\SecMark{A7-6}{§ 6}\Go{en-K7-6}{§ 6}.}
The relative concepts for an \emph{arbitrary} subset \(M\) of the space \(E\) play a systematic role in this book; their seeds are to be found elsewhere too, as a rule with unnecessary assumptions about \(M\) (e.g., that \(M\) is perfect or nowhere dense). For the relative derived set with respect to an arbitrary set \(M\) in Euclidean space, see Schoenflies, Mengenlehre, p. 262.

\Head{\SecMark{A7-7}{§ 7}\Go{en-K7-7}{§ 7}.}
\Go{en-f-244}{p. 244}. For the connectedness of a set, Cantor, Punktmengen V, p. 575, gives the definition mentioned here in the note on \Go{en-f-300}{p. 300}, which does not agree with ours, since by his definition, for example, the set of rational numbers is connected. Next, C. Jordan, Cours d'analyse I, 2nd ed. (Paris 1893), p. 25, and independently of him Schoenflies, Beiträge zur Theorie der Punktmengen I, Math. Ann. \textbf{58} (1904), define a closed (perfect) set as connected if it cannot be split into two closed subsets; further, E. Study, Geometrie der Dynamen (Leipzig 1903), p. 248, calls a point set a continuum if any two of its points belong to a closed connected subset of it. A continuum is connected in our sense too, but not conversely; for example, the point set \(B\) consisting of the points with \(x>0\), \(y=\sin\frac{1}{x}\), and of the origin \(x=y=0\), is connected but is not a continuum. The continuous image of a continuum need not be a continuum (though the contrary assertion in Schoenflies, Bericht II, p. 153, does hold if we work only with \emph{bounded} Euclidean sets). The point set \(A\) consisting of the points with \(x>0\), \(y=\frac{1}{x}\sin\frac{1}{x}\), and of the ordinate axis \(x=0\), is closed and connected; if we assign the point \((x,xy)\) as an image to each of its points \((x,y)\), the set \(B\) mentioned above becomes a continuous image of \(A\) without being a continuum.

\Head{\SecMark{A7-8}{§ 8}\Go{en-K7-8}{§ 8}.}
\Go{en-f-254}{p. 254}. Cantor, Punktmengen V, p. 590.

\Head{\SecMark{A7-9}{§ 9}\Go{en-K7-9}{§ 9}.}
\Go{en-f-259}{p. 259}. If, instead of a sequence of numbers, we take a complex of numbers or a real function \(f(x)\), then we would call \(y\) a number \(u_\alpha\), \(u_\beta\), \(u_\gamma\) if the inequality \(y>f(x)\) holds for no \(x\), only finitely many, or at most countably many, respectively; and a \NFolio{459}number \(v_\alpha\), \(v_\beta\), \(v_\gamma\) if this inequality holds for at least one \(x\), infinitely many, or uncountably many, respectively. Of the numbers \(\xi_\alpha\), \(\xi_\beta\), \(\xi_\gamma\) determined by the decompositions \(T=U_\alpha+V_\alpha=U_\beta+V_\beta=U_\gamma+V_\gamma\), in general only \(\xi_\alpha\), the greatest lower bound of the function, plays a role; it is also the greatest lower bound of the \emph{set} of numbers formed by the \emph{distinct} values of the function. By analogy the number \(\xi_\beta\) would be called \(\liminf f(x)\), but it has nothing to do with the \(\liminf_{x=a}f(x)\) otherwise used in analysis, which is based on the division of the real numbers described on \Go{en-f-395}{p. 395} (for \(\limsup\)).

\UnitStart{A8}{2}{Eighth Chapter}{0}
\SecTitle{Eighth Chapter.}
\Head{\SecMark{A8-3}{§ 3}\Go{en-K8-3}{§ 3}.}
Balls with rational centers and radii, or cubes with rational vertices, have already been used more than once (by F. Bernstein, L. E. J. Brouwer, and others) to simplify the theory of Euclidean point sets. Our account should show that the least cardinality of a set dense in the space, or of a system of neighborhoods equivalent to the given one, is of central importance and is the source of all the theorems on cardinality.

\Go{en-f-269}{p. 269}. Theorem II together with \Go{en-K8-9}{§ 9}, IV contains what is known as Cantor's main theorem (Punktmengen VI, p. 471), that a closed set \(A\) decomposes into an at most countable part and a perfect part (\(A=A_s+A_k=A_s+A_\gamma\)).

\Go{en-f-270}{p. 270}. Theorem III was proved by Cantor in Punktmengen III using the volumes of regions.

\Go{en-f-271}{p. 271}. Theorem IV is due to F. Bernstein, Untersuchungen aus der Mengenlehre (Halle 1901), p. 44.

\Go{en-f-272}{p. 272}. Theorems V, VI go back to W. H. Young, F. Bernstein, and E. Lindelöf; cf. Schoenflies, Mengenlehre, pp. 236, 244.

\Go{en-f-273}{p. 273}. Theorem IX, incidentally, holds for every metric space, even without the assumption of a countable dense subset.

\Head{\SecMark{A8-4}{§ 4}\Go{en-K8-4}{§ 4}.}
\Go{en-f-275}{p. 275}. E. Lindelöf, Remarques sur un théorème fondamental de la théorie des ensembles, Acta Math. \textbf{29} (1905).

G. Cantor, Über verschiedene Theoreme aus der Theorie der Punktmengen in einem \(n\)-fach ausgedehnten stetigen Raume \(G_n\), Acta Math. \textbf{7} (1885).

\NFolio{460}\Go{en-f-284}{p. 284}. \emph{Reducible sets.} The representation, mentioned on \Go{en-f-281}{p. 281}, of \(A-A_l\), or of the set \(A\) itself if it is reducible, as a sum of differences of closed sets is
\[A=\sum_\xi(M_{2\xi}-M_{2\xi+1}),\tag{1}\]
where
\[M_{2\xi}=A_{\xi\alpha},\quad M_{2\xi+1}=\psi(A_\xi)_\alpha;\]
this follows from the formula
\[M-\varphi(M)=M_\alpha-\psi(M)_\alpha,\]
from which it also follows, since \(M_\alpha\supseteqq\psi(M)_\alpha\supseteqq\varphi(M)_\alpha\), that the sets \(M_\xi\) are \emph{well-ordered in descending order}, i.e., \(M_\xi\supseteqq M_\eta\) for \(\xi<\eta\). Conversely, every set of the form (1) with closed \(M_\xi\) well-ordered in descending order is also reducible, and the sum may extend over all numbers \(\xi<\eta\) for arbitrary \(\eta\): in fact, after at most countably many steps the \(M_\xi\) become equal and the summands in (1) vanish. For if \(M\) is closed and \(A\) is closed in \(M-B\), then \(\psi(A)=\gD(A_\alpha,B)\) is closed in \(B\) (cf. the bottom of \Go{en-f-282}{p. 282}); thus if \(M\) and \(M'\) are closed, \(M\supseteqq M'\supseteqq C\), and \(A\) is closed in \(M-M'+C\), then \(\psi(A)\) is closed in \(M'-C\) and \(\varphi(A)\) in \(C\). Accordingly, if with descending, closed \(M_\xi\) we have equation (1), or
\[A=(M_0-M_1)+(M_2-M_3)+(M_4-M_5)+\ldots,\]
then \(\varphi(A)\) is closed in \((M_2-M_3)+(M_4-M_5)+\ldots\), \(\varphi\varphi(A)\) in \((M_4-M_5)+\ldots\), and so, by an easy proof by induction, every residuum \(A_\xi\) is closed in
\[(M_{2\xi}-M_{2\xi+1})+\ldots,\]
so that \(A_\xi\) eventually vanishes and \(A\) is reducible. \emph{The reducible sets, then, are precisely the sums of differences of closed sets well-ordered in descending order}; we may regard these sets as the natural extension to the countable of the finite \emph{difference chains} with an associative law (\Go{en-f-9}{p. 9}). But while every sum of finitely many differences of closed sets could also be represented as a finite difference chain with descending closed sets, the same is not true when there are infinitely many terms. For example, the set \(R\) of rational numbers can certainly be represented as a sum of countably many differences of closed sets (with a single point in each minuend and vanishing subtrahends), but not with closed sets well-ordered in descending order, since \(R\) is, after all, not reducible.

\NFolio{461}As an exercise the reader might represent the complement \(N-A\) with respect to a closed set \(N\) again as a difference chain: we have
\[\begin{gathered}N-A=\sum_\xi(N_{2\xi}-N_{2\xi+1}),\\N_0=N,\quad N_\eta=\gD_\xi M_\xi\quad(\xi<\eta),\end{gathered}\]
where, for simplicity, we assume \(M_0\subseteqq N\) and that the \(M_\xi\) eventually vanish (the first assumption can be met by intersecting \(A\) with \(N\); the second is evidently permissible).

\emph{The reducible sets form a field.} We first show that the intersection \(P=\gD(A,B)\) of reducible sets is again reducible. The last residuum \(P_l\) is closed in \(P\), the intersection of \(P\) with a closed set \(F\); \(P_l=\gD(P,F)\) is the intersection of \(\gD(A,F)\) and \(\gD(B,F)\), which are reducible along with \(A\) and \(B\). If we change the notation so that we again call the intersections of \(A\), \(B\), \(P\) with \(F\) by the names \(A\), \(B\), \(P\), what we have to show is that the intersection \(P=\gD(A,B)\) of reducible sets can satisfy the equation \(\varphi(P)=P\) only if it vanishes.

It follows in general from \(P=\gD(A,B)\), by a short calculation or a little thought, that \(\psi(P)\subseteqq\gS(\psi(A),\psi(B))\).

Now suppose that \(P\) does not vanish, and put \(\psi(P)=Q\), so that
\[P_\alpha=P+Q=Q_\alpha.\]
Then \(Q\subseteqq\gS(\psi(A),\psi(B))\), or
\[Q=\gS(A',B'),\quad A'=\gD(\psi(A),Q),\quad B'=\gD(\psi(B),Q).\]
We distinguish two cases:

(\(\alpha\)) Suppose \(A'\) and \(B'\) are both dense in \(Q\).

We claim that every residuum \(A_\xi\) of \(A\) then contains the subset \(P\): \(A_\xi\supseteqq P\). This is true for \(A_0=A\), and obviously also for every \(A_\eta\) with a limit number as index, if it holds for all \(\xi<\eta\); so the proof by induction can be confined to the inference from \(\xi\) to \(\xi+1\). If \(A_\xi\supseteqq P\), then \(A_{\xi\alpha}\supseteqq P_\alpha\supseteqq Q\supseteqq A'\). Now \(A_\xi\) and \(A'\) have no point in common, for \(A_\xi\subseteqq A\), \(A'\subseteqq\psi(A)\). So in removing \(A_\xi\) from \(A_{\xi\alpha}\) we remove no point of \(A'\), i.e., we still have
\[A_{\xi\alpha}-A_\xi\supseteqq A',\quad\psi(A_\xi)\supseteqq A'.\]
Now since \(A'\) is dense in \(Q\), it follows that
\[\psi(A_\xi)_\alpha\supseteqq A'_\alpha=Q_\alpha\supseteqq P.\]
\(\psi(A_\xi)\) has no point in common with \(P\); for \(P\subseteqq A\), \(\psi(A_\xi)\subseteqq\psi(A)\) \NFolio{462}(since \(A_\xi\) is closed in \(A\), \(\psi(A_\xi)\) is closed in \(\psi(A)\)). By the same reasoning as just now, we therefore still have
\[\psi(A_\xi)_\alpha-\psi(A_\xi)\supseteqq P,\quad\varphi(A_\xi)=A_{\xi+1}\supseteqq P.\]
This completes the proof by induction; but then \(A_l\supseteqq P\) and \(A\) would not be reducible.

(\(\beta\)) One of the sets \(A'\), \(B'\) is not dense in \(Q\).

Suppose, for example, that \(B'\) is not dense in \(Q\); i.e., there is a \emph{nonvanishing} relative region \(Q'=\gD(Q,G)\) that contains no point of \(B'\) and consequently lies entirely in \(A'\): \(Q'\subseteqq A'\). We also put \(P'=\gD(P,G)\) and recall (\Go{en-f-241}{p. 241}) the formulas
\[P'_\alpha\supseteqq\gD(P_\alpha,G),\quad Q'_\alpha\supseteqq\gD(Q_\alpha,G),\]
so
\[P'_\alpha\supseteqq P'+Q',\quad Q'_\alpha\supseteqq P'+Q';\]
\(P'\) does not vanish either.

We now claim that every residuum \(A_\xi\) contains the set \(P'\): again, all that is needed is the inference from \(\xi\) to \(\xi+1\), which goes just as before. From \(A_\xi\supseteqq P'\) it follows that \(A_{\xi\alpha}\supseteqq P_\alpha'\supseteqq Q'\), and since the sets on the left in \(A_\xi\subseteqq A\) and \(Q'\subseteqq A'\subseteqq\psi(A)\) have no point in common, we have \(\psi(A_\xi)\supseteqq Q'\). Next, \(\psi(A_\xi)_\alpha\supseteqq Q_\alpha'\supseteqq P'\), and since the sets on the left in \(P'\subseteqq A\) and \(\psi(A_\xi)\subseteqq\psi(A)\) have no point in common, \(\varphi(A_\xi)\supseteqq P'\). Here too, then, we would have \(A_l\supseteqq P'\) and \(A\) would not be reducible.

Now since the complement of a reducible set is again reducible, not only the intersection but also the sum and the difference of two reducible sets are again reducible; the reducible sets form a field.

We add the following here. In a metric space with a countable dense subset, a reducible set is both an \(F_\sigma\) and a \(G_\delta\) (\Go{en-f-306}{p. 306}). In a \emph{complete} space with a countable dense subset the converse holds, i.e., a set \(A\) that is both an \(F_\sigma\) and a \(G_\delta\) is reducible, so here the field of reducible sets is simply the intersection of the rings \(\mathfrak{F}_\sigma\), \(\mathfrak{G}_\delta\). Indeed, let \(A_l=P\) be the last residuum, let \(Q=\psi(P)\), and let
\[M=P_\alpha=P+Q=Q_\alpha;\]
this set is perfect, since \(P\) is dense in itself (\Go{en-f-281}{p. 281}), so if it does not vanish it is of the second category with respect to itself (\Go{en-f-328}{p. 328}). On the other hand, \(P\) is closed in \(A\) and so is itself both an \(F_\sigma\) and a \(G_\delta\), as is \(Q\), and both are dense in \(M\); thus \(P\), as an \(F_\sigma\) with dense complement, would have to be of the first category with respect to \(M\), and so would \(Q\), and \(M\) would be of the first category with respect to itself. This contradiction shows that \(P\) cannot be different from zero.

\NFolio{463}\Head{\SecMark{A8-5}{§ 5}\Go{en-K8-5}{§ 5}.}
\Go{en-f-287}{p. 287}. D. Hilbert, Grundzüge einer allgemeinen Theorie der linearen Integralgleichungen IV, Gött. Nachr. \textbf{8} (1906).

\Go{en-f-288}{p. 288}. The definition \(\overline{xy}=\frac{1}{n}\) brings R. Baire's investigations of sequences of elements within the scope of our theory; cf. Schoenflies, Mengenlehre, p. 386.

\Go{en-f-290}{p. 290}. If we call two functions \(x(t)\), \(y(t)\) that do not vanish identically \emph{orthogonal} when \(\int_0^1 x(t)y(t)dt=0\), then in this case
\[\overset{\frown}{xy}^2\geqq\int_0^1 x(t)^2dt>0,\]
so \(x\) is not an accumulation element of functions orthogonal to \(x\). Thus a set of pairwise orthogonal functions is isolated, hence at most countable. Cf. F. Riesz, Sur les ensembles de fonctions, Compt. r. \textbf{143} (1906), p. 738.

\Head{\SecMark{A8-6}{§ 6}\Go{en-K8-6}{§ 6}.}
\Go{en-f-293}{p. 293}. For the definition of \(\overline{AB}\), cf. D. Pompeiu, Sur la continuité des fonctions de variables complexes, Ann. Fac. Toulouse (2) \textbf{7} (1905).

\Go{en-f-298}{p. 298}. For what follows, cf. L. E. J. Brouwer, On the structure of perfect sets of points, Amsterdam Akad. Proc. \textbf{12} (1910).

\Head{\SecMark{A8-7}{§ 7}\Go{en-K8-7}{§ 7}.}
\Go{en-f-304}{p. 304}. E. Borel, Leçons sur les fonctions de variables réelles (Paris 1905), p. 17. Schoenflies calls only the sets \(G_\delta\) Borel sets (Mengenlehre, p. 350).

\Go{en-f-306}{p. 306}. That a separated set is a \(G_\delta\) seems to have been noticed first by W. H. Young, Theory of sets (Cambridge 1906), p. 67, Theorem 35a.

\Go{en-f-308}{p. 308}. E. Borel, Leçons sur la théorie des fonctions (Paris 1898), pp. 63, 93.

If \(A\) is dense in itself, the set \(D\) of places where the series (\(\alpha\)) does not converge is dense with respect to \(A\) (in the general case, dense with respect to the kernel \(A_k\)). To see this, choose the \emph{increasing} natural numbers \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) and the positive numbers \(\delta_p,\penalty300 \delta_q,\penalty300 \delta_r,\penalty300 \ldots\) as follows: \NFolio{464}\[\begin{aligned}p&\text{ arbitrary;}\\2\delta_p&<\gamma_p;\\q&\text{ such that }|a_q-a_p|<\delta_p;\\2\delta_q&<\gamma_q,\delta_p,|a_1-a_q|;\\r&\text{ such that }|a_r-a_q|<\delta_q;\\2\delta_r&<\gamma_r,\delta_q,|a_2-a_r|\text{ and so on}.\end{aligned}\]
Then the series
\[x=a_p+(a_q-a_p)+(a_r-a_q)+\ldots\]
converges, and in fact
\[|x-a_p|<\delta_p+\delta_q+\delta_r+\ldots<\delta_p(1+\frac{1}{2}+\frac{1}{4}+\ldots)=2\delta_p,\]
and likewise
\[\begin{aligned}&|x-a_q|<2\delta_q<|a_1-a_q|,\\&|x-a_r|<2\delta_r<|a_2-a_r|\text{ and so on},\end{aligned}\]
so \(x\) differs from \(a_1,a_2,\ldots\); further, for \(n=p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) we have
\[\left|\frac{c_n}{x-a_n}\right|>\frac{\gamma_n}{2\delta_n}>1,\]
so the series (\(\alpha\)) does not converge. Since \(p\) can be chosen arbitrarily and \(\delta_p\) arbitrarily small, there is a point of \(D\) in every neighborhood of a point of \(A\).

\Go{en-f-310}{p. 310}. The first example of such a series (\(\alpha\)) seems to be due to H. Bruns, Bemerkungen zur Theorie der allgemeinen Störungen, Astr. Nachr. \textbf{109} (1884): it is the series
\[\sum\frac{\alpha^p\beta^q}{qx-p}=\sum\frac{c_{pq}}{x-\frac{p}{q}},\quad c_{pq}=\frac{\alpha^p\beta^q}{q},\]
where \(\alpha\), \(\beta\) are two fixed positive numbers \(<1\), and \(p\), \(q\) range over all natural numbers. The set \(A\) is the set of positive rational numbers; the occurrence of each of them in infinitely many terms of the series is only an inessential formal difference from our representation. If we restrict ourselves to positive \(x\), the set \(D\) of places of nonconvergence is dense but has linear measure zero, because \(\sum c_{pq}^{\frac{1}{2}}\) converges; the set \(C\) of places of convergence comprises all irrational algebraic numbers, because \(\sum\frac{c_{pq}}{\vartheta^q}\) converges for a suitable \(\vartheta<1\) (namely \(\beta<\vartheta<1\)).

\Head{\SecMark{A8-8}{§ 8}\Go{en-K8-8}{§ 8}.}
\Go{en-f-315}{p. 315}. G. Cantor, Über die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen, Math. Ann. \textbf{5} (1872); E. Heine, Die Elemente der Funktionenlehre, Journ. f. Math. \textbf{74} (1872). Ch. Méray, Nouveau précis d'analyse infinitésimale (Paris 1872).

\NFolio{465}\Head{\SecMark{A8-9}{§ 9}\Go{en-K8-9}{§ 9}.}
\Go{en-f-318}{p. 318}. Cantor, Punktmengen VI, p. 488.

\Go{en-f-319}{p. 319}. W. H. Young, Theory of sets, p. 64, Theorem 31.

\Go{en-f-320}{p. 320}. The next sharpening of Young's theorem that can still be proved by the same means is as follows:

\emph{In a complete space with a countable dense subset, a set \(G_{\delta\sigma\delta}\), if uncountable, is of the cardinality of the continuum.}

Let the set in question be
\[P=\gD(A,B,C,\ldots),\]
where
\[\begin{aligned}A&=\gS(A_0,A_1,A_2,\ldots),&B&=\gS(B_0,B_1,B_2,\ldots),\ldots\\A_i&=\gD(A_{i1},A_{i2},\ldots),&B_k&=\gD(B_{k1},B_{k2},\ldots),\ldots\end{aligned}\]
and the sets \(A_{in},B_{kn},\ldots\) are regions. We may take the \(A_i\) to be ascending with their index (\(A_0\subseteqq A_1\subseteqq A_2\subseteqq\ldots\)), since otherwise we can replace \(A_i\) by \(\gS(A_0,\penalty300 A_1,\penalty300 \ldots,\penalty300 A_i)\), which, as a sum of finitely many \(G_\delta\), is again a \(G_\delta\). The same holds for the \(B_k,C_l,\ldots\). We also put
\[P_i=\gD(A_i,B,C,D,\ldots),\ P_{ik}=\gD(A_i,B_k,C,D,\ldots),\ldots.\]
Now if \(P=\gS_i P_i\) is uncountable, at least one of the sets \(P_i\) is uncountable. Since \(P_0\subseteqq P_1\subseteqq P_2\subseteqq\ldots\) and \(P=\gS(P_i,P_{i+1},\ldots)\), we can renumber if necessary and assume that \(P_0\) is already uncountable. Let \(x_1\), \(x_2\) be two condensation points of \(P_0\) that belong to \(P_0\) (their existence is assured by \Go{en-K8-3}{§ 3}, I). We surround them with closed balls \(V_1\), \(V_2\) that have no point in common and lie in the region \(G_1=A_{01}\supseteqq A_0\supseteqq P_0\); let \(U_1\), \(U_2\) be the corresponding ball regions, each with the same radius as its closed ball. In \(U_1\) there are uncountably many points of \(P_0=\gS_k P_{0k}\), hence uncountably many of at least one \(P_{0k}\); likewise in \(U_2\) there are uncountably many points of some \(P_{0k}\); since \(P_{00}\subseteqq P_{01}\subseteqq P_{02}\subseteqq\ldots\), we can again suppose that \(P_{00}\) already has uncountably many points in common with \(U_1\) and \(U_2\). Now let (for \(p=1,2\)) \(x_{p1}\), \(x_{p2}\) be two condensation points of \(\gD(P_{00},U_p)\) that belong to this set. We surround them with closed balls \(V_{p1}\), \(V_{p2}\) that have no point in common, lie in \(V_p\), and lie also in the region
\[G_2=\gD(A_{02},B_{01},B_{02})\supseteqq\gD(A_0,B_0)\supseteqq P_{00}.\]
In the ball interior \(U_{pq}\) corresponding to \(V_{pq}\) (\(p,q=1,2\)) there are uncountably many points of \(P_{00}=\gS_l P_{00l}\), hence of at least one \(P_{00l}\); once again we can assume that for all four \NFolio{466}combinations \(p\), \(q\) this already holds for \(P_{000}\). If now \(x_{pq1}\), \(x_{pq2}\) are two condensation points of \(\gD(P_{000},U_{pq})\) that belong to this set, we surround them with closed balls \(V_{pq1}\), \(V_{pq2}\) that have no point in common, lie in \(V_{pq}\), and lie also in the region
\[G_3=\gD(A_{03},B_{03},C_{01},C_{02},C_{03})\supseteqq\gD(A_0,B_0,C_0)\supseteqq P_{000},\]
and we continue in this way. For every sequence \(p,\penalty300 q,\penalty300 r,\penalty300 \ldots\) formed from the digits 1, 2, we then have
\[V_p\subseteqq G_1,\ V_{pq}\subseteqq G_2,\ V_{pqr}\subseteqq G_3,\ldots;\]
if, moreover, we let the radii of the \(V\) tend to 0, then the dyadic set \(\gD(\sum V_p,\penalty300 \sum V_{pq},\penalty300 \sum V_{pqr},\penalty300 \ldots)\) is a subset of the intersection
\[\gD(G_1,G_2,G_3,\ldots)=\gD(A_0,B_0,C_0,\ldots);\]
this intersection and the set
\[P=\gD(A,B,C,\ldots)\supseteqq\gD(A_0,B_0,C_0,\ldots)\]
thus have (at least and also at most) the cardinality of the continuum.

In a space without a countable dense subset this proof fails, because an uncountable set need not then have condensation points. For example, the space of \(\aleph_1\) dimensions mentioned on \Go{en-f-289}{p. 289}, with points
\[x=(x_0,x_1,\ldots,x_\omega,\ldots),\]
is complete, as is proved just as for Hilbert space (\Go{en-f-317}{p. 317}); the set of points with a single one and nothing but zeros for the other coordinates has cardinality \(\aleph_1\) and has no condensation point, not even an accumulation point, since its points are pairwise at distance \(\sqrt{2}\). So the proof does not apply to it, although all the other assumptions hold (the set is divergent, hence closed, hence a \(G_\delta\) and all the more a \(G_{\delta\sigma}\) or a \(G_{\delta\sigma\delta}\)); if the theorem held in this case too, the continuum problem in Cantor's sense would be solved.

Accordingly, in a complete space with a countable dense subset, \(G_{\delta\sigma\delta}\) sets and obviously \(G_{\delta\sigma\delta\sigma}\) sets as well are either finite, countable, or of the cardinality of the continuum; so this holds for the sets \(G\), \(G_\delta\), \(G_{\delta\sigma}\), \(G_{\delta\sigma\delta}\), \(G_{\delta\sigma\delta\sigma}\) and \(F\), \(F_\sigma\), \(F_{\sigma\delta}\), \(F_{\sigma\delta\sigma}\). The attempt to prove the same for all Borel sets, i.e., those that arise from regions or closed sets by forming sums and intersections over sequences, does not seem hopeless.

\NFolio{467}\Go{en-f-321}{p. 321}. In the Euclidean plane the set of points with rational \(x\) is an \(F_\sigma\) (the sum of a sequence of straight lines), but not a \(G_\delta\), since otherwise its intersection with a straight line \(y=\text{const}\) would be a linear \(G_\delta\). The set of points with irrational \(x\) is a \(G_\delta\) but not an \(F_\sigma\). The set of points with rational \(x\) and irrational \(y\) is neither an \(F_\sigma\) nor a \(G_\delta\), but is of the form \(\gD(F_\sigma,G_\delta)\), so it is both an \(F_{\sigma\delta}\) and a \(G_{\delta\sigma}\).

\Go{en-f-323}{p. 323}. Cf. the reference for \Go{en-f-298}{p. 298}.

\Go{en-f-328}{p. 328}. R. Baire, Sur les fonctions de variables réelles, Annali di Mat. (3) \textbf{3} (1899).

\Head{\SecMark{A8-11}{§ 11}\Go{en-K8-11}{§ 11}.}
\Go{en-f-343}{p. 343}. Without the assumptions about \(F\), Theorem VI can fail. The sum of the rectangles in \Go{en-fig-6}{Fig. 6}, \Go{en-f-249}{p. 249} (without the two straight lines), separates a point to its right from a point to its left, although no single rectangle does.

\Go{en-f-346}{p. 346}. L. E. J. Brouwer, Zur Analysis situs, Math. Ann. \textbf{68} (1910), p. 427.

\Go{en-f-354}{p. 354}. C. Jordan, Cours d'Analyse I (2nd ed., Paris 1893), p. 91. Many proofs have been given of Jordan's theorem, some under restrictive assumptions; cf. Schoenflies, Bericht II, p. 168; Young, Theory of sets, p. 225. The one reproduced here is by L. E. J. Brouwer, Beweis des Jordanschen Kurvensatzes, Math. Ann. \textbf{69} (1910); the closest to it in method is O. Veblen's, Theory of plane curves in non-metrical analysis situs, Trans. Amer. Math. Soc. \textbf{6} (1905).

\UnitStart{A9}{2}{Ninth Chapter}{0}
\SecTitle{Ninth Chapter.}
\Head{\SecMark{A9-1}{§ 1}\Go{en-K9-1}{§ 1}.}
\Go{en-f-363}{p. 363}. Schoenflies, Bericht I, p. 157, noticed that the set of maximum values is at most countable.

\Go{en-f-368}{p. 368}. For the extension of a function uniformly continuous in \(P\), see T. Brodén, Beiträge zur Theorie der stetigen Funktionen einer reellen Veränderlichen, Journ. f. Math. \textbf{118} (1897). The subject has often been treated, and in a particularly simple way by G. Faber, Über stetige Funktionen I, II, Math. Ann. \textbf{66} (1908) and \textbf{69} (1910).

\Head{\SecMark{A9-2}{§ 2}\Go{en-K9-2}{§ 2}.}
\Go{en-f-369}{p. 369}. G. Peano, Sur une courbe qui remplit toute une aire plane, Math. Ann. \textbf{36} (1890). D. Hilbert, Über die stetige Abbildung einer Linie auf ein Flächenstück, Math. Ann. 38 (1891). \NFolio{468}Schoenflies's general study of continuous curves is in Bericht II, Chap. VI.

\Go{en-f-373}{p. 373}. Schoenflies, Bericht II, Chap. V.

\Go{en-f-374}{p. 374}. The first examples were given by W. F. Osgood, A Jordan curve of positive area, Trans. Amer. Math. Soc. \textbf{4} (1903), and H. Lebesgue, Sur le problème des aires, Bull. Soc. Math. \textbf{31} (1903). According to F. Riesz, Sur les ensembles discontinus, Compt. r. \textbf{141} (1905), p. 650, one can draw a Jordan curve through every bounded punctiform closed set.

\Go{en-f-377}{p. 377}. On the problem of dimension, cf. Schoenflies, Bericht II, p. 164.

\Go{en-f-378}{p. 378}. L. E. J. Brouwer, Beweis der Invarianz der Dimensionenzahl, Math. Ann. \textbf{70} (1911); Beweis der Invarianz des \(n\)-dimensionalen Gebiets, Beweis des Jordanschen Satzes für den \(n\)-dimensionalen Raum, Über Jordansche Mannigfaltigkeiten, Math. Ann. \textbf{71} (1912); Beweis der Invarianz der geschlossenen Kurve, Math. Ann. \textbf{72} (1912), and others. The brevity of Brouwer's publications, which forces the reader to fill in so much on their own, is much to be regretted in the absence of any other sound and detailed account.

\Go{en-f-379}{p. 379}. E. Jürgens, Allgemeine Sätze über Systeme von zwei eindeutigen und stetigen reellen Funktionen von zwei reellen Veränderlichen (Leipzig 1879).

\Go{en-f-381}{p. 381}. The example in the note is due to E. Study, Vorlesungen über ausgewählte Gegenstände der Geometrie II (Konforme Abbildung einfach-zusammenhängender Bereiche) (Leipzig and Berlin 1913), p. 45.

\Head{\SecMark{A9-4}{§ 4}\Go{en-K9-4}{§ 4}.}
\Go{en-f-384}{p. 384}. If for each \(\varepsilon\) the inequality \(\eta_n<\varepsilon\) holds for \emph{infinitely many} \(n\) and all \(x\), we call the sequence \emph{simply uniformly} convergent; cf. U. Dini, Grundlagen für eine Theorie der Funktionen einer veränderlichen reellen Größe (German translation by J. Lüroth and A. Schepp, Leipzig 1892), p. 137. If \(f(x)\) is not identical to any \(f_n(x)\), simple uniform convergence and equable convergence are the same thing.

\Go{en-f-386}{p. 386}. C. Arzelà, Sulle serie di funzioni di variabili reali, Rend. Bologna (2) \textbf{7} (1903).

\Go{en-f-388}{p. 388}. In IV, theorems and proofs by Osgood, Baire, Van Vleck, and others have come together.

\Go{en-f-389}{p. 389}. R. Baire, Leçons sur les fonctions discontinues (Paris 1905); cf. also the reference for \Go{en-f-328}{p. 328}. The half of Baire's theorem not proved in the text comes down to this: for a \NFolio{469}function \(f(x)\) that is not a limit of continuous functions there is a set \(P\) closed in \(A\) on which \(f(x|P)\) is discontinuous everywhere. H. Lebesgue gave a particularly simple proof of this in Démonstration d'un théorème de M. Baire, Note II in E. Borel, Leçons sur les fonctions de variables réelles (Paris 1905).

\UnitStart{A10}{2}{Tenth Chapter}{0}
\SecTitle{Tenth Chapter.}
\Head{\SecMark{A10-1}{§ 1}\Go{en-K10-1}{§ 1}.}
\Go{en-f-400}{p. 400}. H. Hankel, Untersuchungen über die unendlich oft oszillierenden und unstetigen Funktionen, Math. Ann. \textbf{20} (1882). G. Cantor, Punktmengen VI, p. 473. G. Peano, Applicazioni geometriche del calcolo infinitesimale (Turin 1887), p. 153. C. Jordan, Remarques sur les intégrales définies, Journal de Math. (4) \textbf{8} (1892). E. Borel, Leçons sur la théorie des fonctions (Paris 1898), p. 46; Leçons sur les fonctions de variables réelles (Paris 1905), p. 16. H. Lebesgue, Intégrale, longueur, aire, Thèse (Paris 1902) \(=\) Annali di Mat. (3) \textbf{7} (1902); Leçons sur l'intégration (Paris 1904).

\Go{en-f-402}{p. 402}. \emph{The impossibility of solving the problem of content.} We show that it is not possible to assign to all point sets on a sphere \(K\) contents that meet requirements (\(\alpha\)), (\(\gamma\)) on \Go{en-f-401}{p. 401} and for which \(f(K)\) is positive. The proof rests on the remarkable fact \emph{that half a sphere and a third of a sphere can be congruent}, or that (apart from a countable set) \(K\) can be split into three sets \(A\), \(B\), \(C\) that are congruent both to one another and to \(B+C\). Now a countable set \(Q\) would in any case have to have content 0; for if we choose an axis of rotation that goes through no point of \(Q\) and an angle of rotation that is not equal to any of the differences in geographical longitude between two points of \(Q\), we get a rotation that takes \(Q\) into a subset of \(P=K-Q\), and by repeating this procedure we see that \(K\) has arbitrarily many pairwise disjoint subsets congruent to \(Q\), so \(f(Q)\leqq\frac{1}{n}f(K)\) for \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) and consequently \(f(Q)=0\). For the indicated decomposition
\[K=Q+A+B+C,\]
\(f(A)\) would thus have to be both \(=\frac{1}{2}f(K)\) and \(=\frac{1}{3}f(K)\), contrary to the assumption \(f(K)>0\).

To construct such a decomposition, let \(\varphi\) be a half-turn (through \(\pi\)) and \(\psi\) a third-turn (through \(\frac{2}{3}\pi\)) about an axis different from the first. They generate a group \(G\) \NFolio{470}of rotations whose elements we write in order of the number of factors (counting \(\varphi\), \(\psi\), \(\psi^2\) as single factors) as follows:
\[1|\varphi,\psi,\psi^2|\varphi\psi,\varphi\psi^2,\psi\varphi,\psi^2\varphi|\ldots.\tag{G}\]
If the axes of rotation are suitably chosen, there are no relations between \(\varphi\) and \(\psi\) apart from \(\varphi^2=\psi^3=1\). Since this is the nerve of the whole argument, we will prove it in detail. Products of two or more factors have one of the four forms
\[\begin{aligned}\alpha&=\varphi\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n}\\\beta&=\psi^{m_1}\varphi\psi^{m_2}\varphi\ldots\psi^{m_n}\varphi\\\gamma&=\varphi\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n}\varphi\\\delta&=\psi^{m_1}\varphi\psi^{m_2}\ldots\varphi\psi^{m_n},\end{aligned}\]
where \(n\) is a natural number and \(m_1,\penalty300 m_2,\penalty300 \ldots,\penalty300 m_n\) are 1 or 2. A relation \(\varrho=\sigma\) between two formally different products would imply \(\varrho\sigma^{-1}=1\), i.e., a product formally different from the identity 1 would in fact have to be \(=1\); this product would have to have at least two factors, and the relation in question could be taken to be of the form \(\alpha=1\) (from \(\beta=1\) we would get \(\varphi\beta\varphi=\alpha=1\), from \(\gamma=1\) likewise \(\varphi\gamma\varphi=\delta=1\), and finally from \(\delta=1\) we would get \(\psi^{-m_1}\delta\psi^{m_1}=\alpha'=1\)). So we have to show that, with a suitable choice of the two axes of rotation, all the products \(\alpha\) differ from 1.

If we put a system of rectangular axes through the center of the sphere, taking the \(\psi\)-axis as the \(z\)-axis and placing the \(\varphi\)-axis in the \(xz\)-plane, denote the angle between them by \(\frac{1}{2}\vartheta\), and set
\[\lambda=\cos\frac{2}{3}\pi=-\frac{1}{2},\quad\mu=\sin\frac{2}{3}\pi=\frac{\sqrt{3}}{2},\]
then the orthogonal transformations corresponding to our rotations are
\[\left\{\begin{aligned}x'&=x\lambda-y\mu\\y'&=x\mu+y\lambda\\z'&=z\end{aligned}\right.\tag{\(\psi\)}\]
\[\left\{\begin{aligned}x'&=-x\cos\vartheta+z\sin\vartheta\\y'&=-y\\z'&=x\sin\vartheta+z\cos\vartheta\end{aligned}\right.\tag{\(\varphi\)}\]
\[\left\{\begin{aligned}x'&=-x\lambda\cos\vartheta+y\mu+z\lambda\sin\vartheta\\y'&=-x\mu\cos\vartheta-y\lambda+z\mu\sin\vartheta\\z'&=x\sin\vartheta+z\cos\vartheta.\end{aligned}\right.\tag{\(\varphi\psi\)}\]
Replacing \(\mu\) by \(-\mu\) gives \(\psi^2\) in place of \(\psi\). Now let \(\alpha\) denote a product of \(n\) double factors \(\varphi\psi\) or \(\varphi\psi^2\), and \(\alpha'=\alpha\varphi\psi\) \NFolio{471}or \(\alpha'=\alpha\varphi\psi^2\) a product of \(n+1\) such factors; let the point with coordinates 0, 0, 1 be taken by \(\alpha\) to \(x\), \(y\), \(z\), and by \(\alpha'\) to \(x'\), \(y'\), \(z'\), so that the relation between these coordinates is given by equations (\(\varphi\psi\)) or by the equations (\(\varphi\psi^2\)) that result from replacing \(\mu\) by \(-\mu\) in them. We assert that \(\frac{x}{\sin\vartheta}\) and \(\frac{y}{\sin\vartheta}\) are polynomials of the \((n-1)\)th degree, and \(z\) a polynomial of the \(n\)th degree, in \(\cos\vartheta\), so
\[\begin{aligned}x&=\sin\vartheta(a\cos\vartheta^{n-1}+\ldots)\\y&=\sin\vartheta(b\cos\vartheta^{n-1}+\ldots)\\z&=c\cos\vartheta^n+\ldots.\end{aligned}\]
For this is true for \(n=1\), since \(\varphi\psi\) or \(\varphi\psi^2\) takes the point 0, 0, 1 to the point \(\lambda\sin\vartheta\), \(\pm\mu\sin\vartheta\), \(\cos\vartheta\), and it carries over from \(n\) to \(n+1\), since by equations (\(\varphi\psi\)) or (\(\varphi\psi^2\)) we have
\[\begin{aligned}x'&=\sin\vartheta(a'\cos\vartheta^n+\ldots)\\y'&=\sin\vartheta(b'\cos\vartheta^n+\ldots)\\z'&=c'\cos\vartheta^{n+1}+\ldots.\end{aligned}\]
The formulas for the leading coefficients are
\[\begin{gathered}a'=\lambda(c-a),\quad b'=\pm\mu(c-a),\quad c'=c-a,\\c'-a'=(1-\lambda)(c-a)=\frac{3}{2}(c-a),\end{gathered}\]
from which by repeated application we conclude that \(c-a=(\frac{3}{2})^n\). Thus a product \(\alpha\) consisting of \(n\) double factors transforms the \(z\)-coordinate of the point 0, 0, 1 into
\[z=\left(\frac{3}{2}\right)^{n-1}\cos\vartheta^n+\ldots,\]
and this certainly does not reduce identically (for all \(\vartheta\)) to the value 1. So there are only finitely many values of \(\cos\vartheta\) for which we could have \(\alpha=1\), and by avoiding at most countably many values we can choose the angle \(\vartheta\) so that no product \(\alpha\) equals 1.

We now distribute the rotations (G), which by the foregoing are pairwise distinct not just formally but in fact, among three classes \(A\), \(B\), \(C\), so that of two rotations \(\varrho\), \(\varrho\varphi\) one belongs to \(A\) and the other to \(B+C\), and of three rotations \(\varrho\), \(\varrho\psi\), \(\varrho\psi^2\) one belongs to each of \(A\), \(B\), \(C\). This distribution is possible. For if it has already been carried out successfully for products of at most \(n\) factors (as far as the rotations in question \(\varrho\), \(\varrho\varphi\), and so on have at most \(n\) factors), it can also be carried out for products of at most \(n+1\) factors; for a product of \(n+1\) factors is either \(=\varrho\varphi\), where \(\varrho\) is a product of \(n\) factors ending \NFolio{472}in \(\psi\) or \(\psi^2\), and is assigned to class \(B\), \(A\), or \(A\) according as \(\varrho\) belongs to class \(A\), \(B\), or \(C\); or it is \(=\sigma\psi\) or \(\sigma\psi^2\), where \(\sigma\) is a product of \(n\) factors ending in \(\varphi\), and then, according as \(\sigma\) belongs to \(A\), \(B\), or \(C\), we assign \(\sigma\psi\) to class \(B\), \(C\), or \(A\), and \(\sigma\psi^2\) to class \(C\), \(A\), or \(B\). There can be no clash between these assignments. The following table shows how the procedure begins (if we count the identity 1 as belonging to class \(A\)):
\[\begin{array}{c|c|r|r|r|c}A&1&&\psi\varphi,\psi^2\varphi,\varphi\psi^2&\varphi\psi\varphi\phantom{,\psi\varphi\psi,\psi^2\varphi\psi}&\ldots\\B&&\varphi,\psi&&\varphi\psi^2\varphi,\psi\varphi\psi,\psi^2\varphi\psi&\ldots\\C&&\psi^2&\varphi\psi&\psi\varphi\psi^2,\psi^2\varphi\psi^2&\ldots.\end{array}\]

Finally, let \(Q\) be the countable set of fixed points (poles of rotation) of the rotations in our group other than 1, and let \(K=P+Q\). The rotations (G) take a point \(x\) of \(P\) to the pairwise distinct points
\[x,x\varphi,x\psi,x\psi^2,\ldots;\]
let \(P_x\) be their set. Any two such sets \(P_x\), \(P_y\) are either identical or have no point in common. Choose exactly one point \(x\) from each set \(P_x\) and form in this way the set \(M=\{x,y,\ldots\}\); then
\[P=M+M\varphi+M\psi+M\psi^2+\ldots.\]
Finally, in accordance with the classification of the rotations above, \(P\) also splits into three sets, which we again call \(A\), \(B\), \(C\):
\[\begin{gathered}P=A+B+C,\\\begin{aligned}A&=M+M\psi\varphi+M\psi^2\varphi+M\varphi\psi^2+\ldots\\B&=M\varphi+M\psi+\ldots\\C&=M\psi^2+M\varphi\psi+\ldots,\end{aligned}\end{gathered}\]
and by construction
\[A\varphi=B+C,\quad A\psi=B,\quad A\psi^2=C,\]
so the sets \(A\), \(B\), \(C\), \(B+C\) are congruent, which completes the proof.

A determination of content that satisfies requirements (\(\alpha\)), (\(\beta\)), (\(\gamma\)) on \Go{en-f-401}{p. 401} and comprises all bounded sets is therefore impossible in three-dimensional (and higher-dimensional) Euclidean space, since otherwise it would be possible on the sphere as well (by assigning to a set on the sphere the volume of the corresponding conical solid as its content). For the straight line and the plane the question must remain open, since the structure of the group of motions in these cases does not allow the procedure above.

\NFolio{473}\Head{\SecMark{A10-4}{§ 4}\Go{en-K10-4}{§ 4}.}
\Go{en-f-418}{p. 418}. Examples of nonmeasurable sets in Schoenflies, Mengenlehre, p. 374; the first is due to G. Vitali, Sul problema della misura dei gruppi di punti di una retta (Bologna 1905).

\Go{en-f-419}{p. 419}. E. Borel, Les probabilités dénombrables et leurs applications arithmétiques, Rend. Palermo \textbf{27} (1909).

\Go{en-f-422}{p. 422}. The continued fraction problem has been treated by H. Gyldén, A. Wiman, T. Brodén, E. Borel, and F. Bernstein.

\Go{en-f-429}{p. 429}. M. Fréchet, Sur quelques points du calcul fonctionnel, Rend. Palermo \textbf{22} (1906). H. Lebesgue, Contribution à l'étude des correspondances de M. Zermelo, Bull. Soc. Math. \textbf{35} (1907).

\Head{\SecMark{A10-5}{§ 5}\Go{en-K10-5}{§ 5}.}
For what follows, cf. the works by H. Lebesgue cited for \Go{en-f-400}{p. 400}.

\UnitStart{R}{1}{Index}{1}
\NFolio{474}\ChapTitle{Index.}
\noindent\AtKey{\Here-f-475}\AtKey{\Here-f-476}\par\vskip-\baselineskip
\Center{(The numbers refer to the pages of the German print.)}
\begin{multicols}{2}
\IdxE{accessible, rectilinearly accessible \Go{en-f-347}{347}.}
\IdxE{accumulation point \Go{en-f-219}{219}.}
\IdxE{adherence \Go{en-f-227}{227}, \Go{en-f-278}{278}.}
\IdxE{adjacent \Go{en-f-83}{83}, \Go{en-f-87}{87}.}
\IdxE{aleph \Go{en-f-47}{47}, \Go{en-f-122}{122}.}
\IdxE{almost all \Go{en-f-18}{18}.}
\IdxE{analysis situs \Go{en-f-376}{376}.}
\IdxE{argument \Go{en-f-35}{35}, \Go{en-f-147}{147}.}
\IdxE{associative law \Go{en-f-6}{6}, \Go{en-f-9}{9}, \Go{en-f-19}{19}, \Go{en-f-39}{39}, \Go{en-f-76}{76}, \Go{en-f-80}{80}, \Go{en-f-158}{158}.}
\IdxE{axioms of countability \Go{en-f-263}{263}.}
\IdxGap
\IdxE{Baire function \Go{en-f-389}{389}.}
\IdxE{between \Go{en-f-4}{4}, \Go{en-f-83}{83}.}
\IdxE{border \Go{en-f-214}{214}, border element \Go{en-f-83}{83}, border point \Go{en-f-214}{214}, border set \Go{en-f-215}{215}.}
\IdxE{Borel set \Go{en-f-305}{305}, Borel's theorem \Go{en-f-231}{231}, \Go{en-f-272}{272}.}
\IdxE{bound, greatest lower and least upper \Go{en-f-26}{26}, \Go{en-f-258}{258}.}
\IdxE{boundary \Go{en-f-218}{218}, boundary point \Go{en-f-218}{218}.}
\IdxE{bounded \Go{en-f-26}{26}, \Go{en-f-256}{256}, \Go{en-f-290}{290}, totally bounded \Go{en-f-311}{311}.}
\IdxE{bounded variation \Go{en-f-443}{443}.}
\IdxE{broken line \Go{en-f-332}{332}, \Go{en-f-336}{336}.}
\IdxGap
\IdxE{cardinal number \Go{en-f-46}{46}, \Go{en-f-122}{122}.}
\IdxE{cardinality \Go{en-f-46}{46}, \Go{en-f-122}{122}, the first \Go{en-f-55}{55}, \Go{en-f-59}{59}, the second \Go{en-f-65}{65}, \Go{en-f-138}{138}, of the continuum \Go{en-f-47}{47}, \Go{en-f-62}{62}, of closed sets \Go{en-f-318}{318}.}
\IdxE{category, set of the first and of the second \Go{en-f-328}{328}.}
\IdxE{character \Go{en-f-143}{143}.}
\IdxE{class of a function \Go{en-f-30}{30}, \Go{en-f-390}{390}.}
\IdxE{class of types \Go{en-f-97}{97}.}
\IdxE{closed \Go{en-f-221}{221}.}
\IdxE{closed curve \Go{en-f-346}{346}.}
\IdxE{closed limit \Go{en-f-236}{236}, \Go{en-f-264}{264}.}
\IdxE{cofinal \Go{en-f-86}{86}.}
\IdxE{cogredience \Go{en-f-215}{215}.}
\IdxE{coherence \Go{en-f-227}{227}, \Go{en-f-278}{278}.}
\IdxE{coincidence axiom \Go{en-f-211}{211}.}
\IdxE{coinitial \Go{en-f-86}{86}.}
\IdxE{commutative law \Go{en-f-6}{6}, \Go{en-f-20}{20}, \Go{en-f-38}{38}.}
\IdxE{compact \Go{en-f-230}{230}.}
\IdxE{comparable \Go{en-f-51}{51}, \Go{en-f-105}{105}, \Go{en-f-122}{122}.}
\IdxE{complement \Go{en-f-4}{4}.}
\IdxE{complex \Go{en-f-35}{35}, of elements \Go{en-f-35}{35}, of numbers \Go{en-f-35}{35}, \Go{en-f-194}{194}, of sets \Go{en-f-36}{36}.}
\IdxE{component \Go{en-f-245}{245}, \Go{en-f-299}{299}.}
\IdxE{condensation point \Go{en-f-219}{219}.}
\IdxE{congruent \Go{en-f-13}{13}, \Go{en-f-96}{96}, \Go{en-f-152}{152}, \Go{en-f-250}{250}, \Go{en-f-400}{400}.}
\IdxE{connected \Go{en-f-244}{244}, \Go{en-f-298}{298}, \Go{en-f-351}{351}, \Go{en-f-380}{380}.}
\IdxE{content, outer \Go{en-f-403}{403}, inner \Go{en-f-405}{405}.}
\IdxE{continued fraction \Go{en-f-65}{65}, \Go{en-f-109}{109}, \Go{en-f-185}{185}, \Go{en-f-422}{422}.}
\IdxE{continuous curve \Go{en-f-369}{369}, function \Go{en-f-68}{68}, \Go{en-f-359}{359}, image \Go{en-f-360}{360}, set \Go{en-f-26}{26}, \Go{en-f-90}{90}, continuous in both directions \Go{en-f-364}{364}, uniformly continuous \Go{en-f-367}{367}.}
\IdxE{continuum problem \Go{en-f-65}{65}.}
\IdxE{convergent \Go{en-f-21}{21}, \Go{en-f-27}{27}, \Go{en-f-232}{232}, \Go{en-f-233}{233}, equably convergent \Go{en-f-384}{384}, uniformly convergent \Go{en-f-384}{384}.}
\IdxE{convex \Go{en-f-245}{245}, \Go{en-f-329}{329}.}
\IdxE{countable \Go{en-f-34}{34}, \Go{en-f-47}{47}, \Go{en-f-59}{59}, \Go{en-f-97}{97}.}
\IdxE{critical index \Go{en-f-148}{148}, \Go{en-f-161}{161}, critical number \Go{en-f-114}{114}.}
\IdxE{crosscut \Go{en-f-348}{348}.}
\IdxE{cut \Go{en-f-90}{90}.}
\IdxGap
\IdxE{degree \Go{en-f-157}{157}.}
\IdxE{dense \Go{en-f-84}{84}, \Go{en-f-89}{89}, \Go{en-f-249}{249}.}
\IdxE{dense in itself \Go{en-f-221}{221}.}
\IdxE{derivative of a function \Go{en-f-395}{395}.}
\IdxE{derived set \Go{en-f-220}{220}.}
\IdxE{diagonal procedure \Go{en-f-18}{18}, \Go{en-f-67}{67}.}
\IdxE{difference \Go{en-f-4}{4}, difference chain \Go{en-f-8}{8}, \Go{en-f-16}{16}.}
\IdxE{dimension \Go{en-f-65}{65}, number of dimensions \Go{en-f-377}{377}.}
\IdxE{Dirichlet's function \Go{en-f-267}{267}.}
\IdxE{discontinuous, pointwise \Go{en-f-382}{382}.}
\IdxE{disjoint \Go{en-f-5}{5}, pairwise disjoint \Go{en-f-6}{6}, \Go{en-f-19}{19}, \Go{en-f-36}{36}.}
\IdxE{distance (upper, lower) \Go{en-f-291}{291}, \Go{en-f-293}{293}, distance axioms \Go{en-f-211}{211}.}
\IdxE{distributive law \Go{en-f-6}{6}, \Go{en-f-19}{19}, \Go{en-f-41}{41}, \Go{en-f-80}{80}, \Go{en-f-81}{81}.}
\IdxE{divergent \Go{en-f-230}{230}.}
\IdxE{duality \Go{en-f-8}{8}.}
\IdxE{dyadic \Go{en-f-322}{322}.}
\IdxGap
\IdxE{element \Go{en-f-2}{2}, distinguished \Go{en-f-134}{134}.}
\IdxE{elementary symmetric set \Go{en-f-10}{10}, \Go{en-f-20}{20}.}
\IdxE{empty set \Go{en-f-3}{3}.}
\IdxE{equivalence \Go{en-f-33}{33}, \Go{en-f-46}{46}, equivalence theorem \Go{en-f-48}{48}.}
\IdxE{equivalent systems of neighborhoods \Go{en-f-260}{260}.}
\IdxE{eventually \Go{en-f-18}{18}.}
\IdxE{exponent \Go{en-f-150}{150}.}
\IdxE{exterior of a polygon \Go{en-f-336}{336}, of a closed curve \Go{en-f-346}{346}.}
\IdxE{exterior point \Go{en-f-250}{250}.}
\IdxGap
\IdxE{field \Go{en-f-15}{15}.}
\IdxE{filling \Go{en-f-92}{92}.}
\IdxE{final ordering \Go{en-f-191}{191}.}
\IdxE{full power, full product \Go{en-f-151}{151}.}
\IdxE{function \Go{en-f-33}{33}, \Go{en-f-43}{43}, \Go{en-f-358}{358}, partial function \Go{en-f-358}{358}.}
\IdxE{fundamental sequence \Go{en-f-314}{314}, fundamental set \Go{en-f-313}{313}.}
\IdxGap
\IdxE{gap \Go{en-f-90}{90}, symmetric gap \Go{en-f-142}{142}.}
\IdxE{genus \Go{en-f-144}{144}.}
\IdxGap
\IdxE{homogeneous \Go{en-f-173}{173}.}
\IdxGap
\IdxE{image, image set \Go{en-f-43}{43}, \Go{en-f-358}{358}.}
\IdxE{incomparable \Go{en-f-51}{51}, \Go{en-f-139}{139}.}
\IdxE{index \Go{en-f-35}{35}, \Go{en-f-147}{147}.}
\IdxE{induction \Go{en-f-113}{113}.}
\IdxE{initial number \Go{en-f-124}{124}, regular, singular \Go{en-f-130}{130}.}
\IdxE{initial ordering \Go{en-f-189}{189}.}
\IdxE{integrable \Go{en-f-431}{431}.}
\IdxE{integral (upper, lower) \Go{en-f-431}{431}.}
\IdxE{interior of a set \Go{en-f-214}{214}, of a polygon \Go{en-f-336}{336}, of a closed curve \Go{en-f-346}{346}.}
\IdxE{interior point \Go{en-f-214}{214}.}
\IdxE{intermediate region \Go{en-f-352}{352}.}
\IdxE{intersection \Go{en-f-5}{5}, \Go{en-f-19}{19}, \Go{en-f-36}{36}, intersection theorem \Go{en-f-230}{230}, \Go{en-f-318}{318}.}
\IdxE{interval \Go{en-f-84}{84}, \Go{en-f-89}{89}.}
\IdxE{inverse function \Go{en-f-33}{33}, inverse order \Go{en-f-71}{71}.}
\IdxE{irrational point \Go{en-f-212}{212}.}
\IdxE{isolated \Go{en-f-221}{221}, \Go{en-f-222}{222}.}
\IdxE{isomeric \Go{en-f-173}{173}.}
\IdxGap
\IdxE{join \Go{en-f-334}{334}.}
\IdxE{Jordan curve \Go{en-f-372}{372}, \Go{en-f-374}{374}, Jordan's theorem \Go{en-f-354}{354}.}
\IdxE{jump \Go{en-f-90}{90}.}
\IdxGap
\IdxE{kernel \Go{en-f-220}{220}, \Go{en-f-226}{226}, kernel point \Go{en-f-226}{226}.}
\IdxGap
\IdxE{lexicographic \Go{en-f-78}{78}, \Go{en-f-148}{148}.}
\IdxE{limit (upper, lower) of a sequence \Go{en-f-26}{26}, \Go{en-f-233}{233}, \Go{en-f-258}{258}, of a set \Go{en-f-87}{87}, \Go{en-f-232}{232}, of a sequence of sets \Go{en-f-21}{21}, \Go{en-f-234}{234}, \Go{en-f-295}{295}, symmetric limit \Go{en-f-142}{142}.}
\IdxE{limit number \Go{en-f-106}{106}, \Go{en-f-132}{132}.}
\IdxE{limit region \Go{en-f-236}{236}.}
\IdxGap
\IdxE{maximal power \Go{en-f-154}{154}, maximal product \Go{en-f-153}{153}.}
\IdxE{measurable function \Go{en-f-426}{426}, measurable set \Go{en-f-405}{405}, \Go{en-f-408}{408}.}
\IdxE{measure, outer \Go{en-f-408}{408}, inner \Go{en-f-410}{410}.}
\IdxE{monotonic \Go{en-f-114}{114}, \Go{en-f-443}{443}.}
\IdxGap
\IdxE{neighborhood, spherical neighborhood, neighborhood axioms \Go{en-f-213}{213}.}
\IdxE{non-Archimedean \Go{en-f-195}{195}.}
\IdxE{normal function \Go{en-f-114}{114}, normal type \Go{en-f-179}{179}.}
\IdxE{nowhere dense \Go{en-f-251}{251}.}
\IdxE{number class \Go{en-f-123}{123}.}
\IdxGap
\IdxE{one-to-one \Go{en-f-33}{33}.}
\IdxE{open \Go{en-f-83}{83}.}
\IdxE{order \Go{en-f-70}{70}, by first differences \Go{en-f-80}{80}, \Go{en-f-148}{148}.}
\IdxE{order type \Go{en-f-73}{73}.}
\IdxE{ordered \Go{en-f-71}{71}, partially ordered \Go{en-f-139}{139}.}
\IdxE{ordinal number \Go{en-f-102}{102}, rational \Go{en-f-185}{185}.}
\IdxGap
\IdxE{pair, ordered \Go{en-f-32}{32}, set of pairs \Go{en-f-71}{71}, \Go{en-f-139}{139}.}
\IdxE{partial complex \Go{en-f-162}{162}.}
\IdxE{partial product \Go{en-f-157}{157}.}
\IdxE{path \Go{en-f-336}{336}.}
\IdxE{Peano curve \Go{en-f-369}{369}.}
\IdxE{perfect \Go{en-f-221}{221}.}
\IdxE{piece \Go{en-f-87}{87}, initial, final \Go{en-f-88}{88}.}
\IdxE{point, \(\alpha\)-, \(\beta\)-, \(\gamma\)-point \Go{en-f-219}{219}, \Go{en-f-233}{233}.}
\IdxE{point of contact \Go{en-f-219}{219}.}
\IdxE{polygon \Go{en-f-336}{336}, \Go{en-f-403}{403}, \Go{en-f-406}{406}.}
\IdxE{power \Go{en-f-37}{37}, \Go{en-f-53}{53}, \Go{en-f-118}{118}, \Go{en-f-172}{172}, rules for powers \Go{en-f-40}{40}, \Go{en-f-53}{53}, \Go{en-f-118}{118}.}
\IdxE{preimage, preimage set \Go{en-f-43}{43}, \Go{en-f-358}{358}.}
\IdxE{principal complex, principal element \Go{en-f-153}{153}.}
\IdxE{probability \Go{en-f-417}{417}.}
\IdxE{product \Go{en-f-37}{37}, \Go{en-f-53}{53}, \Go{en-f-78}{78}, \Go{en-f-119}{119}, \Go{en-f-151}{151}, \Go{en-f-153}{153}, \Go{en-f-156}{156}, \Go{en-f-171}{171}.}
\IdxE{punctiform \Go{en-f-322}{322}.}
\IdxGap
\IdxE{quasi-component \Go{en-f-248}{248}.}
\IdxGap
\IdxE{rational point \Go{en-f-212}{212}.}
\IdxE{real function \Go{en-f-27}{27}, real number \Go{en-f-92}{92}.}
\IdxE{reducible \Go{en-f-281}{281}.}
\IdxE{region \Go{en-f-215}{215}.}
\IdxE{relative region \Go{en-f-240}{240}.}
\IdxE{relatively closed \Go{en-f-240}{240}, relatively measurable \Go{en-f-415}{415}.}
\IdxE{relativity, theory of \Go{en-f-241}{241}.}
\IdxE{remainder \Go{en-f-103}{103}, remainder sequence \Go{en-f-17}{17}.}
\IdxE{residuum \Go{en-f-281}{281}.}
\IdxE{ring \Go{en-f-14}{14}.}
\IdxGap
\IdxE{scattered \Go{en-f-95}{95}.}
\IdxE{section \Go{en-f-103}{103}.}
\IdxE{segment \Go{en-f-329}{329}, initial, final, middle \Go{en-f-83}{83}.}
\IdxE{semicontinuous, upper, lower \Go{en-f-393}{393}.}
\IdxE{separate \Go{en-f-334}{334}.}
\IdxE{separated \Go{en-f-226}{226}.}
\IdxE{separation \Go{en-f-303}{303}.}
\IdxE{sequence \Go{en-f-17}{17}, of numbers \Go{en-f-26}{26}, \Go{en-f-191}{191}.}
\IdxE{similar \Go{en-f-73}{73}.}
\IdxE{single-valued \Go{en-f-33}{33}, \Go{en-f-358}{358}.}
\IdxE{space, complete \Go{en-f-315}{315}, Euclidean \Go{en-f-212}{212}, Hilbert \Go{en-f-287}{287}, metric \Go{en-f-211}{211}, topological \Go{en-f-213}{213}.}
\IdxE{species \Go{en-f-144}{144}.}
\IdxE{subsequence \Go{en-f-17}{17}.}
\IdxE{subset \Go{en-f-3}{3}, proper \Go{en-f-4}{4}, largest ordered \Go{en-f-140}{140}.}
\IdxE{sum \Go{en-f-5}{5}, \Go{en-f-19}{19}, \Go{en-f-36}{36}, \Go{en-f-52}{52}, \Go{en-f-75}{75}.}
\IdxE{symmetry axiom \Go{en-f-211}{211}.}
\IdxE{system \Go{en-f-3}{3}, \Go{en-f-14}{14}, \(\delta\)-, \(\sigma\)-system \Go{en-f-23}{23}.}
\IdxGap
\IdxE{transitive law \Go{en-f-4}{4}.}
\IdxE{triangle axiom \Go{en-f-211}{211}.}
\IdxE{type \Go{en-f-73}{73}.}
\IdxGap
\IdxE{uncountable \Go{en-f-56}{56}.}
\IdxGap
\IdxE{vanish \Go{en-f-3}{3}.}
\IdxGap
\IdxE{well-ordered \Go{en-f-102}{102}, \Go{en-f-133}{133}.}
\IdxE{width \Go{en-f-290}{290}.}
\end{multicols}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English.\par\smallskip
\noindent The translation keeps Hausdorff's own system of words, also where today's names are different: his region is the open set of today, his sum is the union, his border is not the same as the boundary, and \emph{compact} has the meaning that Fréchet gave to it. The remarks give the word of today.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{German}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{german}{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{Ableitung (einer Menge)}{derived set}{220}{p.~220. \Go{ref-4}{[4] Hobson}, p.~71; \Go{ref-3}{[3] Young}, p.~23; \Go{ref-1}{[1] Blumberg}, p.~125 (\emph{derivative}). The set of the accumulation points.}
\TermRow{2}{abgeschlossen}{closed}{221}{p.~221. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~132; \Go{ref-1}{[1] Blumberg}, p.~125; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Closed set”}
\TermRow{3}{Abschnitt; Rest}{section; remainder}{103}{p.~103. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~141 (\emph{segment}); \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~142 (\emph{remainder}). Cantor's two parts of a well-ordered set. We keep “segment” for \emph{Strecke}.}
\TermRow{4}{abzählbar; höchstens abzählbar}{countable; at most countable}{34}{p.~34. \Go{ref-1}{[1] Blumberg}, p.~117; \Go{ref-3}{[3] Young}, p.~42; \Go{ref-1}{[1] Blumberg}, p.~127. A countable set is infinite in this book. “At most countable” adds the finite sets.}
\TermRow{5}{Abzählbarkeitsaxiom, erstes, zweites}{axiom of countability, first, second}{263}{p.~263. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “First axiom of countability”}
\TermRow{6}{Adhärenz; Kohärenz}{adherence; coherence}{227}{p.~227. \Go{ref-3}{[3] Young}, p.~57; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~73}
\TermRow{7}{ähnlich; Ordnungstypus}{similar; order type}{73}{p.~73. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~112; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Order type”}
\TermRow{8}{Anfangszahl; reguläre, singuläre}{initial number; regular, singular}{124}{p.~124. \Go{ref-1}{[1] Blumberg}, p.~122}
\TermRow{9}{äquivalent; Äquivalenz}{equivalent; equivalence}{33}{p.~33. \Go{ref-1}{[1] Blumberg}, p.~117; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~87}
\TermRow{10}{äußerer Punkt; Äußeres}{exterior point; exterior}{250}{p.~250}
\TermRow{11}{benachbart}{adjacent}{83}{p.~83. Of elements, of pieces of an ordered set, of squares.}
\TermRow{12}{Berührungspunkt, \(\alpha\)-Punkt}{point of contact, \(\alpha\)-point}{219}{p.~219. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Proximate point” (\emph{proximate point}). A point of which every neighborhood contains a point of the set. These points form the closure of today, his \(A_\alpha\).}
\TermRow{13}{beschränkte Variation}{bounded variation}{443}{p.~443. \Go{ref-4}{[4] Hobson}, p.~307; \Go{ref-1}{[1] Blumberg}, p.~128 (\emph{limited variation})}
\TermRow{14}{Borelsche Menge}{Borel set}{305}{p.~305. \Go{ref-1}{[1] Blumberg}, p.~127; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Borel set”}
\TermRow{15}{Breite}{width}{290}{p.~290. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Totally-bounded space” (\emph{diameter}). The least upper bound of the distances between the points of a set, the diameter of today.}
\TermRow{16}{Charakter; Spezies; Geschlecht}{character; species; genus}{143}{p.~143. \Go{ref-1}{[1] Blumberg}, p.~122 (\emph{characteristics}). Species and genus of a dense open set collect the characters of its elements and gaps.}
\TermRow{17}{dicht}{dense}{84}{p.~84. \Go{ref-1}{[1] Blumberg}, p.~121; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~133. He distinguishes \emph{in \(M\) dicht} (dense in \(M\)) and \emph{zu \(M\) dicht} (dense with respect to \(M\)).}
\TermRow{18}{Differenzenkette}{difference chain}{8}{p.~8. \Go{ref-1}{[1] Blumberg}, p.~119}
\TermRow{19}{Dimensionenzahl}{number of dimensions}{377}{p.~377}
\TermRow{20}{Distanz}{separation}{303}{p.~303. Our own rendering, since no established term was found. Of two components of a set. Not the same as \emph{Entfernung}, the distance.}
\TermRow{21}{Dualität, Prinzip der}{principle of duality}{8}{p.~8. \Go{ref-1}{[1] Blumberg}, p.~119}
\TermRow{22}{Durchschnitt}{intersection}{5}{p.~5. \Go{ref-1}{[1] Blumberg}, p.~126 (\emph{section}); \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Closed set”}
\TermRow{23}{Entfernung; obere, untere}{distance; upper, lower}{211}{p.~211. \Go{ref-1}{[1] Blumberg}, p.~127; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Hausdorff metric”. The distance \(\overline{AB}\) of two sets (p.~293) is the metric that bears his name.}
\TermRow{24}{erreichbar; geradlinig erreichbar}{accessible; rectilinearly accessible}{347}{p.~347}
\TermRow{25}{fast alle}{almost all}{18}{p.~18. All except finitely many. The word is Kowalewski's (p.~453).}
\TermRow{26}{fremd; paarweise fremd}{disjoint; pairwise disjoint}{5}{p.~5. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Component of a space”; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Jordan measure”}
\TermRow{27}{Fundamentalfolge}{fundamental sequence}{314}{p.~314. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~26 (\emph{fundamental series}). The Cauchy sequence of today.}
\TermRow{28}{Gebiet; Relativgebiet}{region; relative region}{215}{p.~215. \Go{ref-1}{[1] Blumberg}, p.~124; \Go{ref-1}{[1] Blumberg}, p.~126. A set without border points: the open set of today. A region need not be connected.}
\TermRow{29}{geordnet; teilweise geordnet}{ordered; partially ordered}{71}{p.~71. \Go{ref-1}{[1] Blumberg}, p.~122; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Partially ordered set”}
\TermRow{30}{geschlossene Kurve}{closed curve}{346}{p.~346. A bounded closed set that is the common boundary of the two components of its complement; wider than the Jordan curve.}
\TermRow{31}{gleichmäßig konvergent; uniform konvergent}{uniformly convergent; equably convergent}{384}{p.~384. Our own rendering, since no established term was found. He calls a sequence \emph{uniform} convergent under a weaker condition, one good index for every \(\varepsilon\), and says that his word clashes with the French one. It clashes with the English one too, so we write “equably”.}
\TermRow{32}{gleichwertig}{equivalent (systems of neighborhoods)}{260}{p.~260}
\TermRow{33}{Grenze, Grenzpunkt (einer Menge)}{boundary, boundary point}{218}{p.~218. \Go{ref-1}{[1] Blumberg}, p.~124; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Boundary”}
\TermRow{34}{Grenze, obere, untere (einer Folge)}{upper limit, lower limit}{26}{p.~26. \Go{ref-3}{[3] Young}, p.~44. \(\limsup\) and \(\liminf\).}
\TermRow{35}{größte geordnete Teilmenge}{largest ordered subset}{140}{p.~140. Our own rendering, since no established term was found. An ordered subset that is contained in no other: the maximal chain of today.}
\TermRow{36}{Größensystem}{system of magnitudes}{195}{p.~195}
\TermRow{37}{halbstetig; oberhalb, unterhalb stetig}{semicontinuous; upper, lower semicontinuous}{393}{p.~393. \Go{ref-4}{[4] Hobson}, p.~419; \Go{ref-4}{[4] Hobson}, p.~355}
\TermRow{38}{Häufungspunkt, \(\beta\)-Punkt}{accumulation point, \(\beta\)-point}{219}{p.~219. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Accumulation point”; \Go{ref-3}{[3] Young}, p.~17 (\emph{limiting point})}
\TermRow{39}{Hauptelement; Hauptkomplex}{principal element; principal complex}{153}{p.~153. Our own rendering, since no established term was found. In Cantor \emph{Hauptelement} has another meaning.}
\TermRow{40}{homogen; isomer}{homogeneous; isomeric}{173}{p.~173. Our own rendering, since no established term was found. All segments, or all middle segments, are similar.}
\TermRow{41}{Inhalt; äußerer, innerer}{content; outer, inner}{403}{p.~403. \Go{ref-4}{[4] Hobson}, p.~155; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Content”}
\TermRow{42}{innerer Punkt; Inneres}{interior point; interior}{214}{p.~214. \Go{ref-4}{[4] Hobson}, p.~74; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Interior of a set”; \Go{ref-1}{[1] Blumberg}, p.~124 (\emph{inner point})}
\TermRow{43}{insichdicht}{dense in itself}{221}{p.~221. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~132; \Go{ref-3}{[3] Young}, p.~18; \Go{ref-1}{[1] Blumberg}, p.~125}
\TermRow{44}{Jordansche Kurve}{Jordan curve}{372}{p.~372. \Go{ref-3}{[3] Young}, p.~167; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Jordan curve”}
\TermRow{45}{Kardinalzahl; Mächtigkeit}{cardinal number; cardinality}{46}{p.~46. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Cardinality”; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~86 (\emph{power}); \Go{ref-3}{[3] Young}, p.~36 (\emph{potency}). \emph{Mächtigkeit} is the older “power”. We need that word for \emph{Potenz}.}
\TermRow{46}{Kategorie, Menge erster, zweiter}{set of the first, second category}{328}{p.~328. \Go{ref-3}{[3] Young}, p.~70; \Go{ref-4}{[4] Hobson}, p.~129}
\TermRow{47}{Kern}{kernel}{226}{p.~226. \Go{ref-1}{[1] Blumberg}, p.~125. The largest subset that is dense in itself.}
\TermRow{48}{Kettenbruch}{continued fraction}{65}{p.~65. \Go{ref-1}{[1] Blumberg}, p.~128}
\TermRow{49}{koinitial; konfinal}{coinitial; cofinal}{86}{p.~86. \Go{ref-1}{[1] Blumberg}, p.~121; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Partially ordered set”}
\TermRow{50}{kompakt; in sich kompakt}{compact; compact in itself}{230}{p.~230. \Go{ref-1}{[1] Blumberg}, p.~125. After Fréchet: every infinite subset has an accumulation point, which need not belong to the set. A set that is compact and closed comes nearest to the compact set of today.}
\TermRow{51}{Komplex}{complex}{35}{p.~35. \Go{ref-1}{[1] Blumberg}, p.~117. A family of elements with an index, for instance a sequence. Two places may hold the same element.}
\TermRow{52}{Komponente; Quasikomponente}{component; quasi-component}{245}{p.~245. \Go{ref-1}{[1] Blumberg}, p.~126; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Component of a space”}
\TermRow{53}{kongruent; zerlegungsgleich}{congruent; equal by decomposition}{400}{p.~400. Our own rendering, since no established term was found.}
\TermRow{54}{Kontinuumproblem}{continuum problem}{65}{p.~65}
\TermRow{55}{Limes, oberer, unterer; abgeschlossener}{upper, lower limit; closed limit}{21}{p.~21. \Go{ref-1}{[1] Blumberg}, p.~125. Of a sequence of sets.}
\TermRow{56}{Limeszahl}{limit number}{106}{p.~106. \Go{ref-3}{[3] Young}, p.~155 (\emph{limiting number}); \Go{ref-1}{[1] Blumberg}, p.~128 (\emph{limiting number})}
\TermRow{57}{Maß; meßbar}{measure; measurable}{408}{p.~408. \Go{ref-3}{[3] Young}, p.~106; \Go{ref-4}{[4] Hobson}, p.~159; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Lebesgue measure”}
\TermRow{58}{Menge; Teilmenge; echte Teilmenge}{set; subset; proper subset}{1}{p.~1. \Go{ref-1}{[1] Blumberg}, p.~117; \Go{ref-1}{[1] Blumberg}, p.~118; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~85 (\emph{aggregate})}
\TermRow{59}{nirgendsdicht}{nowhere dense}{251}{p.~251. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Nowhere-dense set”; \Go{ref-3}{[3] Young}, p.~21 (\emph{dense nowhere})}
\TermRow{60}{Normalfunktion; kritische Zahl}{normal function; critical number}{114}{p.~114}
\TermRow{61}{Nullmenge; verschwinden}{empty set; to vanish}{3}{p.~3. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Closed set”; \Go{ref-1}{[1] Blumberg}, p.~126 (\emph{null-set}). A null set today is a set of measure zero. His sign is \(0\), and a set without elements “vanishes”.}
\TermRow{62}{Ordinatenmenge}{ordinate set}{430}{p.~430. Our own rendering, since no established term was found. The region under the graph of a function that is not negative.}
\TermRow{63}{Ordnungszahl; Zahlenklasse}{ordinal number; number class}{102}{p.~102. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~151; \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~59; \Go{ref-1}{[1] Blumberg}, p.~121}
\TermRow{64}{perfekt}{perfect}{221}{p.~221. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~132; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Perfect set”}
\TermRow{65}{Potenz}{power}{37}{p.~37. \Go{ref-1}{[1] Blumberg}, p.~120. See also cardinality.}
\TermRow{66}{Punkt, \(\alpha\)-, \(\beta\)-, \(\gamma\)-}{point, \(\alpha\)-, \(\beta\)-, \(\gamma\)-}{219}{p.~219. \Go{ref-1}{[1] Blumberg}, p.~125. Point of contact, of accumulation, of condensation.}
\TermRow{67}{punkthaft}{punctiform}{322}{p.~322. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Totally-disconnected space” (\emph{totally disconnected}). Every component is a single point.}
\TermRow{68}{punktweise unstetig}{pointwise discontinuous}{382}{p.~382. \Go{ref-4}{[4] Hobson}, p.~299; \Go{ref-3}{[3] Young}, p.~252. The points of continuity are dense.}
\TermRow{69}{Querschnitt}{crosscut}{348}{p.~348}
\TermRow{70}{Rand, Randpunkt, Randmenge}{border, border point, border set}{214}{p.~214. \Go{ref-1}{[1] Blumberg}, p.~124 (\emph{brink}). The points of the set itself that are not interior. The boundary contains points of the complement too.}
\TermRow{71}{Raum, metrischer, topologischer}{space, metric, topological}{211}{p.~211. \Go{ref-1}{[1] Blumberg}, p.~124; \Go{ref-1}{[1] Blumberg}, p.~127; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Hausdorff space”. His topological space is the Hausdorff space of today.}
\TermRow{72}{Raum, vollständiger}{complete space}{315}{p.~315. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Nowhere-dense set”}
\TermRow{73}{reduzibel}{reducible}{281}{p.~281. \Go{ref-1}{[1] Blumberg}, p.~127}
\TermRow{74}{Relativtheorie}{theory of relativity}{241}{p.~241. \Go{ref-1}{[1] Blumberg}, p.~126. The theory of subsets taken as spaces of their own.}
\TermRow{75}{Residuum}{residuum}{281}{p.~281. Our own rendering, since no established term was found.}
\TermRow{76}{Ring; Körper}{ring; field}{14}{p.~14. \Go{ref-1}{[1] Blumberg}, p.~119. Of sets: a ring contains the sum and the intersection of any two of its sets, a field also the difference.}
\TermRow{77}{schließlich}{eventually}{18}{p.~18. From a certain index on.}
\TermRow{78}{Schranke, obere, untere}{least upper, greatest lower bound}{26}{p.~26. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Partially ordered set”; \Go{ref-4}{[4] Hobson}, p.~60 (\emph{upper, lower boundary}). \emph{Obere Schranke} always means the least one here.}
\TermRow{79}{Schwankung}{oscillation}{394}{p.~394. \Go{ref-4}{[4] Hobson}, p.~284; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Oscillation of a function”}
\TermRow{80}{separiert}{separated}{226}{p.~226. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Scattered space” (\emph{scattered}). A point set whose kernel is empty.}
\TermRow{81}{Sprung; Lücke; Schnitt}{jump; gap; cut}{90}{p.~90. \Go{ref-1}{[1] Blumberg}, p.~121; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Totally ordered set”}
\TermRow{82}{stetig (Menge)}{continuous}{90}{p.~90. \Go{ref-1}{[1] Blumberg}, p.~121; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Totally ordered set”. An ordered set without jumps and gaps.}
\TermRow{83}{Strecke; Intervall}{segment; interval}{83}{p.~83. Our own rendering, since no established term was found. In ordered sets the segment lacks its end elements, and the interval has them.}
\TermRow{84}{Streckenzug; Weg}{broken line; path}{332}{p.~332. \Go{ref-4}{[4] Hobson}, p.~146; \Go{ref-3}{[3] Young}, p.~165 (\emph{polygonal line})}
\TermRow{85}{Stück; Anfangsstück, Endstück}{piece; initial piece, final piece}{87}{p.~87. Our own rendering, since no established term was found. A summand of an ordered set.}
\TermRow{86}{Summe}{sum}{5}{p.~5. \Go{ref-1}{[1] Blumberg}, p.~126. The union of today. The sign \(+\) stands only between disjoint sets.}
\TermRow{87}{symmetrische Grundmengen}{elementary symmetric sets}{10}{p.~10. Our own rendering, since no established term was found. After the elementary symmetric functions of algebra, which he names as his model.}
\TermRow{88}{total beschränkt}{totally bounded}{311}{p.~311. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Totally-bounded space”}
\TermRow{89}{total undicht}{totally nondense}{251}{p.~251. Our own rendering, since no established term was found. Dense with respect to no subset.}
\TermRow{90}{transfinite Induktion}{transfinite induction}{113}{p.~113}
\TermRow{91}{Umgebung; Umgebungsaxiome}{neighborhood; neighborhood axioms}{213}{p.~213. \Go{ref-1}{[1] Blumberg}, p.~123 (\emph{neighborhood postulates})}
\TermRow{92}{umkehrbar eindeutig, eineindeutig}{one-to-one}{33}{p.~33. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~88 (\emph{reciprocally univocal}); \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Cardinality”}
\TermRow{93}{unabzählbar}{uncountable}{56}{p.~56. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Condensation point of a set”; \Go{ref-3}{[3] Young}, p.~43 (\emph{more than countable})}
\TermRow{94}{Urbild}{preimage}{43}{p.~43}
\TermRow{95}{Verdichtungspunkt, \(\gamma\)-Punkt}{condensation point, \(\gamma\)-point}{219}{p.~219. \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Condensation point of a set”; \Go{ref-4}{[4] Hobson}, p.~124 (\emph{point of condensation})}
\TermRow{96}{Verknüpfung; Verknüpfungsgesetze}{operation; laws of operation}{1}{p.~1. \Go{ref-1}{[1] Blumberg}, p.~120}
\TermRow{97}{Vollprodukt; Maximalprodukt; Partialprodukt}{full product; maximal product; partial product}{151}{p.~151. Our own rendering, since no established term was found. Three ways of ordering a set of complexes, or a part of it.}
\TermRow{98}{wohlgeordnet}{well-ordered}{102}{p.~102. \Go{ref-2}{[2] Cantor, tr. Jourdain}, p.~137; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Well-ordered set”; \Go{ref-1}{[1] Blumberg}, p.~121 (\emph{normally ordered})}
\TermRow{99}{zerstreut}{scattered}{95}{p.~95. \Go{ref-1}{[1] Blumberg}, p.~121. An ordered set without dense subset. For point sets see \emph{separiert}.}
\TermRow{100}{Zusammenhang; zusammenhängend}{connectedness; connected}{244}{p.~244. \Go{ref-1}{[1] Blumberg}, p.~126; \Go{ref-5}{[5] Encyclopedia of Mathematics}, “Component of a space”}
\TermRow{101}{Zwischengebiet}{intermediate region}{352}{p.~352. Our own rendering, since no established term was found.}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in this book, and gives today's form. The links on the right open the printed page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left, as in the print. The notes at the foot of the page are numbered through each chapter; in the print the numbers begin again on every page. Words that the print spaces out are in italics here. The names of persons, which it often spaces out too, are in small capitals in the German text and in ordinary type in the translation. In Chapters VII to~IX the print sets many examples in smaller type, and so does this edition. The figures are new drawings and stand behind the paragraph that first uses them. A small circle in the German text marks a \Go{misprints}{misprint of the original}.
Decimal fractions have a comma in the German text and a point in the translation.\par
\Subhead{Sets}
\KSym{3}{\(0\)}{The empty set, today \(\varnothing\). \(A=0\) says that \(A\) has no element, \(A\supset0\) that it has one (\Go{en-f-4}{p.~4}).}
\KSym{3}{\(\subseteqq,\ \supseteqq;\quad\subset,\ \supset\)}{\(A\subseteqq B\): \(A\) is a subset of \(B\) and may be equal to \(B\). \(A\subset B\): \(A\) is a proper subset. The round signs stand between sets. The angular signs \(\leqq\) and \(<\) stand between numbers and between the elements of an ordered set.}
\KSym{4}{\(B-A\)}{The complement of \(A\) in \(B\). It is written only when \(A\subseteqq B\).}
\KSym{5}{\(\gS(A,B),\quad\gS_iA_i\)}{The sum of sets, today the union \(A\cup B\), \(\bigcup_iA_i\). The sign is a German S, for \emph{Summe}.}
\KSym{5}{\(A+B,\quad\sum_iA_i\)}{The same sum, written in this way only when no two of the sets have an element in common.}
\KSym{5}{\(\gD(A,B),\quad\gD_iA_i\)}{The intersection, today \(A\cap B\), \(\bigcap_iA_i\). The sign is a German D, for \emph{Durchschnitt}.}
\KSym{7}{\(\bar{A}\)}{In Chapter~I the complement of \(A\) in a fixed set. In later chapters a stroke over a letter has other meanings, which the text gives.}
\KSym{13}{\(\equiv\)}{Between two systems of sets: every element belongs to as many sets of the one system as of the other. Between two complexes, \(a\equiv b\): they differ only on a well-ordered set of indices (\Go{en-f-152}{p.~152}); \(a\equiv b\ (\mu)\): and the type of this set is smaller than \(\mu\) (\Go{en-f-156}{p.~156}).}
\KSym{21}{\(\Limsup X_i,\quad\Liminf X_i,\quad\Lim X_i\)}{Limits of a sequence of sets: the elements that belong to infinitely many of the \(X_i\), the elements that belong to all but finitely many of them, and the common value when the two sets are equal. With a small letter, \(\lim\) is a limit of numbers or points.}
\KSym{23}{\(\mathfrak{M}_\sigma,\ \mathfrak{M}_\delta;\quad M_\sigma,\ M_\delta\)}{The systems of all sums and of all intersections of sequences of sets of the system \(\mathfrak{M}\), and sets that belong to them. When \(F\) stands for closed sets and \(G\) for regions, this gives \(F_\sigma\), \(G_\delta\), \(F_{\sigma\delta}\) and so on (\Go{en-f-305}{p.~305}), names that are still in use.}
\KSym{33}{\(A\sim B\)}{The sets are equivalent: there is a one-to-one correspondence between their elements.}
\KSym{36}{\(\gS_i^JA_i,\quad\sum_i^JA_i\)}{The letter over the sign is the argument, the set through which the index \(i\) runs.}
\KSym{37}{\(\gP_i^JA_i,\quad A^J\)}{The product: the set of all complexes \((a_i,a_k,a_l,\ldots)\) with \(a_i\) in \(A_i\), \(a_k\) in \(A_k\) and so on; today the Cartesian product. The sign is a German P. The power \(A^J\) is the set of all functions on \(J\) with values in \(A\).}
\Subhead{Cardinal numbers and ordered sets}
\KSym{47}{\(\mathfrak{a},\ \mathfrak{b};\quad\aleph\)}{Cardinal numbers are small German letters; \(\mathfrak{a}\) belongs to the set \(A\). The sign \(\aleph\) without an index is the cardinality of the continuum, today \(2^{\aleph_0}\) or \(\mathfrak{c}\).}
\KSym{51}{\(\mathfrak{a}\parallel\mathfrak{b}\)}{The two cardinalities are incomparable. From Chapter~VI on (\Go{en-f-139}{p.~139}) the sign also stands between two elements of a partially ordered set.}
\KSym{72}{\(A\simeq B\)}{The ordered sets are similar: they have the same order type.}
\KSym{73}{\(A^*,\quad\alpha^*\)}{The same set, or type, in the reverse order.}
\KSym{79}{\(BA\)}{The product of two ordered sets: every element of \(A\) is replaced by a copy of \(B\). So \(\omega2=\omega+\omega\), whereas \(2\omega=\omega\).}
\KSym{83}{\(A^a,\quad A_a,\quad A_a^b\)}{The elements before \(a\), the elements after \(a\), and the elements between \(a\) and \(b\).}
\KSym{93}{\(\eta,\ \lambda,\ \vartheta\)}{The order types of the rational numbers, of the real numbers, and of an interval of real numbers with both its endpoints. The type of the natural numbers is \(\omega\) (\Go{en-f-74}{p.~74}).}
\KSym{104}{\(W(\alpha)\)}{The set of all ordinal numbers smaller than \(\alpha\). Its type is \(\alpha\).}
\KSym{122}{\(Z(\mathfrak{a}),\quad T(\mathfrak{a})\)}{The number class of \(\mathfrak{a}\), that is, the set of all ordinal numbers of this cardinality; and the set of all order types of this cardinality.}
\KSym{124}{\(\aleph_\alpha,\quad\omega_\alpha\)}{The alephs in their order, and the initial number of \(\aleph_\alpha\), the smallest ordinal number of this cardinality.}
\KSym{143}{\((\varrho,\sigma^*),\quad c_{\xi\eta}\)}{The character of a decomposition \(A=P+Q\) of an ordered set: \(P\) is cofinal with the regular number \(\varrho\), and \(Q\) is coinitial with \(\sigma^*\). For regular initial numbers \(c_{\xi\eta}\) is written in place of \((\omega_\xi,\omega_\eta^*)\) (\Go{en-f-144}{p.~144}).}
\KSym{150}{\(\prod_i^EA_i,\quad E=J^*\)}{The ordered product with its factors in the order of the exponent \(E\), which is the reverse of the argument \(J\).}
\KSym{153}{\((A,a),\quad(A,a)_\xi,\quad(M,m)_\xi^E\)}{The complexes of a product \(A\) that are congruent to the principal complex \(a\); with an index \(\xi\) at the foot, those that are congruent to it for \(\omega_\xi\) (\Go{en-f-157}{p.~157}). In a power of \(M\) the principal complex has the same element \(m\) in every place (\Go{en-f-154}{p.~154}).}
\KSym{162}{\(x_G,\quad[x_G]\)}{The part of a complex \(x\) that belongs to the indices in \(G\), and the set of all complexes of the product that have this part.}
\KSym{193}{\(a(<)b\)}{Between two sequences of positive numbers: \(\lim\frac{a_n}{b_n}=0\). Between two magnitudes: \(\alpha\) is infinitely small compared with \(\beta\) (\Go{en-f-197}{p.~197}).}
\Subhead{Point sets}
\KSym{211}{\(\overline{xy}\)}{The distance between the points \(x\) and \(y\).}
\KSym{212}{\(E_n,\quad U_x\)}{The Euclidean space of \(n\) dimensions, and a neighborhood of the point \(x\).}
\KSym{214}{\(A_i,\quad A_r,\quad A_g\)}{The interior of \(A\); its border (\emph{Rand}), the set of the other points of \(A\); and its boundary (\emph{Grenze}), which is the border of \(A\) together with the border of its complement (\Go{en-f-218}{p.~218}).}
\KSym{220}{\(A_\alpha,\quad A_\beta,\quad A_\gamma\)}{The sets of the points of contact, of accumulation and of condensation of \(A\). \(A_\alpha\) is the closure of today and \(A_\beta\) the derived set.}
\KSym{221}{\(A_h,\quad A_j\)}{The points of \(A\) that are accumulation points of \(A\), and those that are isolated: \(A=A_h+A_j\).}
\KSym{226}{\(A_k,\quad A_s\)}{The kernel, the largest subset of \(A\) that is dense in itself, and the separated part: \(A=A_k+A_s\).}
\KSym{236}{\(\overline{\Lim}\sup A_n,\quad\underline{\Lim}\inf A_n\)}{With a stroke over the sign, the closed limits of a sequence of sets; with a stroke under it, its limit regions.}
\KSym{290}{\(d(A);\quad d(A,B),\quad\delta(A,B)\)}{The width of a set, today its diameter; and the upper and the lower distance of two sets, that is, the least upper and the greatest lower bound of the distances between a point of \(A\) and a point of \(B\).}
\KSym{293}{\(\overrightarrow{AB},\quad\overline{AB}\)}{The least upper bound of the lower distances \(\delta(A,b)\) for the points \(b\) of \(B\); and the greater of the two numbers \(\overrightarrow{AB}\) and \(\overrightarrow{BA}\), the Hausdorff distance of today.}
\KSym{315}{\(\mathsf{E}\)}{The complete space that is made from the space \(E\). The print has an upright letter of another face.}
\KSym{328}{\(M_1,\quad M_2\)}{A subset of \(M\) of the first category, and one of the second.}
\KSym{355}{\(\overset{\frown}{ab},\quad\underset{\smile}{ab}\)}{An arc with its endpoints, and without them. On \Go{en-f-290}{p.~290} the first sign is a second distance in a space of functions.}
\KSym{389}{\(f(x|P)\)}{The function \(f(x)\) restricted to the set \(P\).}
\Subhead{Content, measure and integral}
\KSym{403}{\(\varphi(A),\quad\psi(A),\quad f(A)\)}{The outer content, the inner content and the content of \(A\). From \Go{en-f-408}{p.~408} on the same letters are the outer measure, the inner measure and the measure of Lebesgue, and the contents have the index \(0\). From \Go{en-f-430}{p.~430} on the indices \(1\) and \(2\) distinguish linear and plane sets.}
\KSym{406}{\(\Delta,\quad\Pi\)}{A triangular region and a polygonal region, both without their perimeters.}
\KSym{420}{\(\overset{*}{\sum}\)}{The sum over those \(p\) only for which \(\left|\frac{p}{n}-\frac{1}{2}\right|\geqq\varepsilon\).}
\KSym{426}{\(\operatorname{sh}\)}{The hyperbolic sine. \(\operatorname{arctg}\) (\Go{en-f-31}{p.~31}) is the arctangent.}
\KSym{431}{\(\int f(x),\quad\upint f(x),\quad\lowint f(x)\)}{The integral of \(f\) over its argument \(A\), written without \(dx\), and the upper and the lower integral.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The German text follows the print of 1914, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. Seven of the misprints were named by Henry Blumberg in his \Go{ref-1}{review of 1920} (p.~128); the notes say which. The wrong years in five references were found by comparison with the records of the journals at Crossref. The formula number (10), which stands twice in Chapter~VI, §~5 (\Go{de-f-165}{pp.~165} and \Go{de-f-166}{166}), is not marked.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.10\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.31\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{h01}{9}{\(\gD(A_3\;C)\)}{\(\gD(A_3,C)\)}{comma missing}
\Mis{h02}{11}{die Menge der Punkte von \(M\)}{die Menge der Elemente von \(M\)}{the set is arbitrary, not a point set; named by H.~Blumberg in 1920}
\Mis{h03}{18}{\(a_1,a_2\;\;a_3,a_4,\ldots\)}{\(a_1,a_2,a_3,a_4,\ldots\)}{comma missing}
\Mis{h04}{20}{\(\bar{B}_1,\bar{B}_2\ldots,\bar{B}_\infty\)}{\(\bar{B}_1,\bar{B}_2,\ldots,\bar{B}_\infty\)}{comma missing}
\Mis{h05}{28}{Auf Grund dieser Gleichungen}{Auf Grund dieser Relationen}{what precedes are inequalities; named by H.~Blumberg in 1920}
\Mis{h06}{58}{wo \(\mathfrak{b}_i\) die Menge \(B_i\) zu durchlaufen hat}{wo \(b_i\) die Menge \(B_i\) zu durchlaufen hat}{the elements \(b_i\) run through \(B_i\); \(\mathfrak{b}_i\) is its cardinal number}
\Mis{h07}{58}{Dann versteht man}{Denn versteht man}{the sentence gives the reason for what precedes; named by H.~Blumberg in 1920}
\Mis{h08}{59}{\(\subseteqq B_i\))}{(\(\subseteqq B_i\))}{the opening bracket has fallen out at the beginning of the line}
\Mis{h09}{62}{paarweiser fremder Strecken}{paarweise fremder Strecken}{}
\Mis{h10}{87}{diese beide Teilmengen}{diese beiden Teilmengen}{}
\Mis{h11}{94}{\(C=C_i+\sum_l^L A_i\)}{\(C=C_i+\sum_l^L A_l\)}{the index of summation is \(l\)}
\Mis{h12}{105}{Dann wäre \(\alpha>\beta\)}{Denn wäre \(\alpha>\beta\)}{the sentence gives the reason for what precedes; named by H.~Blumberg in 1920}
\Mis{h13}{115}{den trivalen Fall}{den trivialen Fall}{}
\Mis{h14}{129}{\(\{\mu_0,\mu_1,\mu_2,\ldots\)}{\(\{\mu_0,\mu_1,\mu_2,\ldots\}\)}{the bracket has fallen out at the end of the line}
\Mis{h15}{129}{\(W(\omega_\alpha\)}{\(W(\omega_\alpha)\)}{the bracket has fallen out at the end of the line}
\Mis{h16}{157}{Teilmenge \((A,a)_\xi\) von \(\mathfrak{P}\)}{Teilmenge \((A,a)_\xi\) von \(A\)}{the whole set is called \(A\) (pp.~152 and 156)}
\Mis{h17}{167}{\(A=\sum_k^{A_k}[a_k]\)}{\(A=\sum_{a_k}^{A_k}[a_k]\)}{as in (12) and (9')}
\Mis{h18}{169}{\(\gP_k^K(A_k,a_k)\)}{\(\gP_k^K(A_k,a_k)_\xi\)}{the degree \(\xi\) of the product, as in (2)}
\Mis{h19}{176}{\(W(i\omega+\omega)-W(i\omega)\)}{\(W(\omega i+\omega)-W(\omega i)\)}{the part with the number \(i\) begins at \(\omega i\); for finite \(i\) the product \(i\omega\) is only \(\omega\)}
\Mis{h20}{187}{Grenzwerth}{Grenzwert}{the spelling of the book in all other places}
\Mis{h21}{205}{\((\alpha-\beta)-(\alpha-\beta)=\beta'-\beta\)}{\((\alpha-\beta)-(\alpha-\beta')=\beta'-\beta\)}{the stroke has not printed; the place for it is empty}
\Mis{h22}{206}{haben wir zunächst zu zeigen, das}{haben wir zunächst zu zeigen, daß}{}
\Mis{h23}{216}{\(\gS(A_r,B_r,\ldots,)\)}{\(\gS(A_r,B_r,\ldots)\)}{a comma too many}
\Mis{h24}{229}{\(A_\gamma\;\;A_h\)}{\(A_\gamma,A_h\)}{comma missing}
\Mis{h25}{251}{oder für \(M\supset0\))}{oder (für \(M\supset0\))}{the opening bracket has fallen out at the beginning of the line}
\Mis{h26}{256}{größer ist als alle Zahlen von \(a\)}{größer ist als alle Zahlen von \(A\)}{the set is \(A\)}
\Mis{h27}{266}{nicht unendliche viele \(a_n\)}{nicht unendlich viele \(a_n\)}{}
\Mis{h28}{272}{\(\gS(G_{i^1},G_{i_2},\ldots)\)}{\(\gS(G_{i_1},G_{i_2},\ldots)\)}{the lowest index stands too high; named by H.~Blumberg in 1920}
\Mis{h29}{301}{den Zusammenhang ihrer oberen abgeschlossenen Limes}{den Zusammenhang ihres oberen abgeschlossenen Limes}{a sequence has one upper closed limit}
\Mis{h30}{310}{alle algebraische Zahlen}{alle algebraischen Zahlen}{}
\Mis{h31}{317}{\((a_{p1},a_{p2}\ldots,a_{pn},\ldots)\)}{\((a_{p1},a_{p2},\ldots,a_{pn},\ldots)\)}{comma missing}
\Mis{h32}{320}{mindestens \(2^{\aleph}\) Punkte \(x\)}{mindestens \(2^{\aleph_0}\) Punkte \(x\)}{the index has not printed; \(2^{\aleph_0}=\aleph\) is what is proved}
\Mis{h33}{339}{\(F+P_1+P_2\ldots+P_n\)}{\(F+P_1+P_2+\ldots+P_n\)}{plus sign missing}
\Mis{h34}{353}{\(G_1,G_2,\ldots\)}{\(G_1,G_3,\ldots\)}{the odd numbers belong to \(A\), the even ones to \(B\)}
\Mis{h35}{365}{fast alle \(b_n\) in \(b\)}{fast alle \(b_n\) in \(V_b\)}{the neighborhood of \(b\) is meant}
\Mis{h36}{366}{\(yy'\leqq xx'\)}{\(\overline{yy'}\leqq\overline{xx'}\)}{the strokes of the distances are missing}
\Mis{h37}{366}{nach § 6, (4)}{nach Kap. VIII, § 6, (4)}{the paragraph meant is in Chapter VIII; named by H.~Blumberg in 1920}
\Mis{h38}{424}{\(\varphi(\alpha,\beta,\vartheta)\)}{\(\varphi(a,b,\vartheta)\)}{the letters of the formula before}
\Mis{h39}{427}{\(f(x)=f_n(x)\)}{\(f(x)=\lim f_n(x)\)}{}
\Mis{h40}{442}{\(\sum\bar{\mu}_i\delta_i\geqq\mu_i\delta_i\)}{\(\sum\bar{\mu}_i\delta_i\geqq\sum\mu_i\delta_i\)}{named by H.~Blumberg in 1920}
\Mis{h41}{447}{\(\int_a^\beta f(x):(\beta-\alpha)\)}{\(\int_\alpha^\beta f(x):(\beta-\alpha)\)}{the interval is \((\alpha,\beta)\)}
\Mis{h42}{454}{Math. Ann. 60 (1904)}{Math. Ann. 60 (1905)}{the year of the volume; the lecture was given in 1904}
\Mis{h43}{454}{Journ. f. Math. 84 (1877)}{Journ. f. Math. 84 (1878)}{the year of the volume}
\Mis{h44}{457}{Journ. f. Math. 139 (1908)}{Journ. f. Math. 139 (1911)}{the year of the volume}
\Mis{h45}{458}{Math. Ann. 58 (1902)}{Math. Ann. 58 (1904)}{the year of the volume; the paper came out in 1903}
\Mis{h46}{468}{die Gleichung \(\eta_n<\varepsilon\)}{die Ungleichung \(\eta_n<\varepsilon\)}{}
\Mis{h47}{468}{Trans. Amer. Math. Soc. 4 (1902)}{Trans. Amer. Math. Soc. 4 (1903)}{the year of the volume}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They say where Hausdorff's quotations come from, and what became of some questions that he left open and of some ideas that are still in use.\par
\Subhead{Quotations and allusions}
\KSym{V}{Voltaire's well-known remark}{``Le secret d'ennuyer est celui de tout dire'': the way to be a bore is to say everything. \emph{Discours en vers sur l'homme}, sixth discourse (1738).}
\KSym{45}{This earthly remnant}{German \emph{Erdenrest}. In the last scene of Goethe's \emph{Faust}, Part Two, the angels who carry Faust's soul complain of it: ``Uns bleibt ein Erdenrest / Zu tragen peinlich'', an earthly remnant is left to us, painful to bear.}
\KSym{48}{Totum parte majus}{``The whole is greater than the part'', one of the common notions at the beginning of Euclid's \emph{Elements}.}
\KSym{62}{Giordano Bruno}{The infinitely many inhabited worlds are those of his dialogues \emph{De l'infinito, universo e mondi} (1584).}
\KSym{335}{Dreary infinities of homaloidal space}{W.~K.~Clifford, at the end of his lecture on the postulates of the science of space: ``I personally have often found relief from the dreary infinities of homaloidal space in the consoling hope that, after all, this other may be the true state of things.'' Homaloidal space is flat space; the other is a space of constant positive curvature, which is finite. \emph{Lectures and Essays}, volume~I (London: Macmillan, 1879), p.~323.}
\Subhead{What became of it}
\KSym{65}{The continuum problem}{Is there a cardinality between that of the natural numbers and that of the real numbers? Hausdorff returns to the question on pages \Go{en-f-127}{127}, \Go{en-f-128}{128}, \Go{en-f-321}{321} and \Go{en-f-466}{466}. The usual axioms of set theory, which go back to those of Zermelo that he mentions on \Go{en-f-2}{p.~2}, do not decide it: they cannot refute Cantor's conjecture \(\aleph=\aleph_1\) (K.~Gödel, \href{https://doi.org/10.1073/pnas.24.12.556}{Proc.\ Nat.\ Acad.\ Sci.\ 24 (1938), 556--557}), and they cannot prove it (P.~J.~Cohen, \href{https://doi.org/10.1073/pnas.50.6.1143}{the same journal, 50 (1963), 1143--1148}).}
\KSym{131}{Regular initial numbers with a limit index}{They have the ``exorbitant magnitude'' of which he speaks. Today the cardinal numbers that belong to them are called weakly inaccessible, and the usual axioms do not prove that there are any (\href{https://encyclopediaofmath.org/wiki/Cardinal_number}{\emph{Encyclopedia of Mathematics}}, Cardinal number).}
\KSym{140}{Largest ordered subsets}{Every ordered subset of a partially ordered set is contained in a largest one. This is the Hausdorff maximal principle. Later forms of it are those of K.~Kuratowski (\href{https://doi.org/10.4064/fm-3-1-76-108}{Fund.\ Math.\ 3 (1922), 76--108}) and M.~Zorn (\href{https://doi.org/10.1090/S0002-9904-1935-06166-X}{Bull.\ Amer.\ Math.\ Soc.\ 41 (1935), 667--670}), which is known as Zorn's lemma. P.~J.~Campbell has written its history (\href{https://doi.org/10.1016/0315-0860(78)90136-2}{Historia Math.\ 5 (1978), 77--89}).}
\KSym{183}{The cardinality of the types \(\eta_\xi\)}{He does not know whether the normal type \(\eta_\xi\) has the cardinality \(\aleph_\xi\). For \(\xi=1\) this is the continuum problem once more. The sum on this page has \(\aleph_1\) summands, none of them has more than \(2^{\aleph_0}\) elements, and the summand \(A_\omega\) has as many. So \(\eta_1\) has the cardinality \(2^{\aleph_0}\), and by Theorem~III no \(\eta_1\)-set has a smaller one.}
\KSym{213}{The neighborhood axioms}{A space with all four axioms is called a Hausdorff space today. For a topological space in the present sense of the word the first three are enough; the fourth, (D), separates the points.}
\KSym{399}{Content of lower dimension}{Here he leaves aside the \(m\)-dimensional content of sets in a space of more than \(m\) dimensions. Four years later he defined it, for numbers \(m\) as well that are not integers: \emph{Dimension und äußeres Maß}, \href{https://doi.org/10.1007/BF01457179}{Math.\ Ann.\ 79 (1918), 157--179}. The Hausdorff measure and the Hausdorff dimension come from that paper.}
\KSym{450}{The numbers \(2^e\), \(2^\pi\), \(\pi^\pi\)}{All three are transcendental if Schanuel's conjecture is true. It has to be applied to the numbers \(1,\ \log2,\ e\log2\), to \(\log2,\ i\pi,\ \pi\log2\) and to \(\log\pi,\ i\pi,\ \pi\log\pi\); that these are linearly independent over the rational numbers follows from the conjecture for the first two of each row. A proof of the conjecture, with a formalization in Lean, was published by OpenAI in December 2026 (\href{https://github.com/openai/math}{github.com/openai/math}); it was not examined for this edition. If it holds, the three values of Hausdorff's function \(f\) are \(0\).}
\KSym{466}{The cardinality of the Borel sets}{He proved two years later what ``does not seem hopeless'' to him here: every uncountable Borel set in a complete space with a countable dense subset has the cardinality of the continuum (\emph{Die Mächtigkeit der Borelschen Mengen}, \href{https://doi.org/10.1007/BF01475871}{Math.\ Ann.\ 77 (1916), 430--437}). P.~Alexandroff proved it in the same year (Comptes rendus Acad.\ Sci.\ Paris 162 (1916), 323--325).}
\KSym{472}{Content for all bounded sets}{For the line and the plane such a content does exist, as S.~Banach showed (\href{https://doi.org/10.4064/fm-4-1-7-33}{Fund.\ Math.\ 4 (1923), 7--33}). For space S.~Banach and A.~Tarski went further along the way that Hausdorff opens here: a ball can be divided into finitely many parts from which two balls of the same size can be put together (\href{https://doi.org/10.4064/fm-6-1-244-277}{Fund.\ Math.\ 6 (1924), 244--277}).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Henry Blumberg, \emph{Hausdorff's Grundzüge der Mengenlehre}, Bulletin of the American Mathematical Society~27 (1920), pp.~116--129. The review of this book, with many of its words put into English and some passages translated.\enspace\href{https://doi.org/10.1090/S0002-9904-1920-03378-1}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-33}{33}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-58}{58}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-73}{73}, \Go{g-74}{74}, \Go{g-76}{76}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-86}{86}, \Go{g-91}{91}, \Go{g-96}{96}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-100}{100}}
\GRef{2}{Georg Cantor, \emph{Contributions to the Founding of the Theory of Transfinite Numbers}, translated by Philip E.~B.~Jourdain (Chicago and London: Open Court, 1915). The words of Cantor that Hausdorff took over.\enspace\href{https://archive.org/details/contributionstof00cant}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-3}{3}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-17}{17}, \Go{g-27}{27}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-92}{92}, \Go{g-98}{98}}
\GRef{3}{W.~H.~Young and Grace Chisholm Young, \emph{The Theory of Sets of Points} (Cambridge: University Press, 1906). Hausdorff names it in his appendix.\enspace\href{https://archive.org/details/theoryofsetsofpo00youniala}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-34}{34}, \Go{g-38}{38}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-68}{68}, \Go{g-84}{84}, \Go{g-93}{93}}
\GRef{4}{E.~W.~Hobson, \emph{The Theory of Functions of a Real Variable and the Theory of Fourier's Series}, second edition, volume~I (Cambridge: University Press, 1921).\enspace\href{https://archive.org/details/theoryfunctreal01hobsrich}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-13}{13}, \Go{g-37}{37}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-46}{46}, \Go{g-57}{57}, \Go{g-68}{68}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-84}{84}, \Go{g-95}{95}}
\GRef{5}{\emph{Encyclopedia of Mathematics} (European Mathematical Society and Springer), read online in December 2026. The words of today; the title of the entry is given.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-5}{5}, \Go{g-7}{7}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-38}{38}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-52}{52}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-64}{64}, \Go{g-67}{67}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-88}{88}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-95}{95}, \Go{g-98}{98}, \Go{g-100}{100}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This edition contains the whole of Felix Hausdorff's \emph{Grundzüge der Mengenlehre} (Leipzig: Veit \& Comp., 1914), in German and in English: the title page with the dedication to Georg Cantor, the preface, the table of contents, the ten chapters, the appendix with additions and notes, and the index.\par

\Subhead{The book and its author}
\noindent Felix Hausdorff was born in Breslau on 8~November 1868. He was professor in Greifswald when the book came out; he had also published aphorisms, essays and a comedy under the name of Paul Mongré. He died in Bonn on 26~January 1942. He was a Jew, and was about to be interned; together with his wife and her sister he took his own life.\par
\noindent The second edition (\emph{Mengenlehre}, 1927) is a new and much shorter book. The third edition of it (1935) was translated into English as \emph{Set Theory} (New York: Chelsea, 1957). No earlier translation of the edition of 1914 into English is known to us. Henry Blumberg put some passages of it into English in his \Go{ref-1}{review of 1920}. The scholarly edition, with a commentary, is volume~II of Hausdorff's \emph{Gesammelte Werke} (Berlin: Springer, 2002). Neither \emph{Set Theory} nor the \emph{Gesammelte Werke} was used for this edition.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each section in both languages. The letters at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. References to pages, sections and figures of the book are links.\par

\Subhead{The German text}
\noindent The German text is an AI transcription of all 476 printed pages and the front matter, from photographs of the original leaves. Two AI models read every page independently of each other. On 413 of the 483 pages the two readings were identical. The 233 differences on the other pages were all decided on enlarged photographs. The two families of signs that Hausdorff keeps apart, the round ones between sets and the angular ones between numbers, were also compared by shape, by program, with the same signs elsewhere in the print, and the words were compared with the machine reading of the library. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections. In a few places the type is damaged in the copy that was photographed (pages 29, 31, 49, 115, 180, 206, 245 and 247), and the missing letters have been supplied.
\par

\Subhead{The figures}
\noindent Wilhelm Blaschke drew most of the figures of the print, as the preface says. He died in 1962, and his drawings are not reproduced here. All 53 figures, and the scheme on \Go{en-f-125}{p.~125}, are new drawings, made from the text and from descriptions of what each figure shows.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the German text of this edition. The model was asked to let the reader hear Hausdorff: his ease and his irony, the long balanced sentences of the introductions, the short ones of the proofs, his firm opinions about words, and the pleasure with which he tells an absurd thing in full detail. The formulas were not given to the model to write. A program carried them over from the German, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the German, paragraph by paragraph, and corrected. Titles of works stay in their own language. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 23~December 2026. Claude Opus 5.6 at effort low made the first reading of all pages, Claude Sonnet 5.6 at effort low the second. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the German text, wrote the page on Hausdorff's way of speaking that the translator received, compiled the glossary, the notation guide and the notes, and set the reader. Claude Opus 5.6 at effort high drew the figures. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Five more readers, Claude Opus 5.6 at effort high, read the whole translation beside the German; 135 corrections were made after that.
\par\smallskip
\noindent The photographs are those of the copy of the University of Toronto in the \href{https://archive.org/details/grundzgedermen00hausuoft}{Internet Archive}. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/hausdorff}{on GitHub}.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawings, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}